\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{Fast Fourier Transform in $O(N\sqrt{\log N})$ Arithmetic Operations}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eric Price and Eleanor M. Song for very helpful discussions.} \and Song Yue}

\newcommand{\E}{\mathbb E}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\begin{document}

\date{December 2, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle
\begin{abstract}
We give two Fourier transform algorithms for a finite abelian group $G$ of order $N$ over a field $K$. We assume that $N$ is invertible in $K$ and that $K$ contains a primitive root of unity of order $\exp(G)$.
\begin{itemize}
    \item The first algorithm uses $O(N\sqrt{\log N})$ binary linear gates in characteristic zero.
    \item The second algorithm achieves the $O(N \sqrt{\log N})$ bound uniformly in all positive characteristics.
\end{itemize}
Both algorithms improve on the upper bound of $O_{\epsilon}(N(\log N)^{1/2+\epsilon})$ obtained by OpenAI~\cite{o26d} for every fixed $\epsilon > 0$. The best previous lower bound for both problems are $\Omega(N \sqrt{\log N})$ which is due to OpenAI \cite{o26d}.
\end{abstract}

\newpage

\section{Introduction}\label{sec:introduction}

Let $N\geq2$ be an integer and let $\zeta$ be a primitive $N$-th root of unity in $\mathbb C$.
The discrete Fourier transform (DFT) of $x\in\mathbb C^N$ evaluates the polynomial $f(z):=\sum_{j=0}^{N-1}x_jz^j$ at all $N$-th roots of unity.
Its outputs are
\[
 \widehat{x}_i:=f(\zeta^i)=\sum_{j=0}^{N-1}\zeta^{ij}x_j,\qquad 0\leq i<N.
\]
Evaluating $f$ separately at each point takes $\Theta(N^2)$ arithmetic operations.
How much of this work can we share among the $N$ evaluations?

For even $N$, the roots occur in pairs $z,-z$.
Decomposing $f$ into its even and odd parts gives $f(z)=u(z^2)+zv(z^2)$, so both evaluations use the same values $u(z^2)$ and $v(z^2)$.
Thus two transforms of length $N/2$ and $O(N)$ additional operations suffice.
For powers of two, this gives the $O(N\log N)$ fast Fourier transform (FFT).
For $N=ab$, Cooley and Tukey~\cite{ct65} transformed the rows and columns of an $a\times b$ array with a diagonal scaling between the two steps.
For coprime $a,b$, Good~\cite{g58} had eliminated this scaling using the Chinese remainder theorem.
Cooley, Lewis and Welch~\cite{clw67} traced the history of these factorizations.

For prime $N$, Rader~\cite{r68} indexed the nonzero residues by powers of a generator and reduced the DFT to cyclic convolution of length $N-1$.
Bluestein~\cite{b70} observed that the identity $2ij=i^2+j^2-(i-j)^2$ allows one to scale the rows and columns of the Fourier matrix so that each entry depends only on $i-j$.
Padding the resulting convolution to a power of two gives an $O(N\log N)$ algorithm for every $N$.
Rabiner, Schafer and Rader~\cite{rsr69} used the same identity to evaluate a polynomial on a geometric progression.

Is the logarithmic factor necessary?
Morgenstern~\cite{m73} proved a lower bound of $\tfrac12N\log N$ additions when every scalar multiplier has modulus at most one.
The Fourier determinant has modulus $N^{N/2}$, and each addition can at most double the largest absolute determinant of $N$ available linear forms.
Normalizing the matrix by $N^{-1/2}$ reduces its determinant modulus to one.
For this transform, Ailon~\cite{a13} proved an $\Omega(N\log N)$ lower bound for in-place unitary operations on pairs of coordinates.
Ailon~\cite{a16} obtained an $\Omega(N\log N/R)$ bound for in-place rotations and scalings when every intermediate map has condition number at most $R$.
Papadimitriou~\cite{p79} proved optimality under restrictions on paths in the computation graph.
Winograd~\cite{w79} studied the number of multiplications when additions are free.

The Fourier matrix of a finite abelian group $G$ over $\mathbb C$ is its character table $(\chi(g))_{\chi,g}$, where $\chi$ ranges over the homomorphisms $G\to\mathbb C^\times$.
The groups $\mathbb Z/N\mathbb Z$ and $(\mathbb Z/2\mathbb Z)^m$ give the DFT and the Walsh--Hadamard transform, respectively.
The exponent $\exp(G)$ is the least positive integer $d$ such that $dg=0$ for all $g\in G$.

Valiant~\cite{v75,v77} related lower bounds for linear circuits of logarithmic depth to matrix rigidity, the minimum number of entries one must change to reduce a matrix to a prescribed rank.
For complex abelian character tables of order $N$, Dvir and Liu~\cite[Theorem~6.1]{dl20} achieved rank $o(N/\log\log N)$ by changing at most $N^{1+\epsilon}$ entries for any fixed $\epsilon>0$ and sufficiently large $N$.

In September 2026, OpenAI~\cite{o26b} used finite tensor constructions to obtain exact Fourier circuits of size $o(N\log N)$ for infinitely many lengths.
Using a network for integer multiplication~\cite[Proposition~8]{o26c}, OpenAI~\cite[Theorem~1.1]{o26a} obtained $O(N(\log N)^{1-\delta})$ for every $N$ and some absolute $\delta>0$.
In November 2026, OpenAI~\cite[Theorem~1.1 and the discussion on p.~2]{o26d} proved that the $N$-point complex DFT requires $\Omega(N\sqrt{\log N})$ arithmetic operations in the division-free circuit model and that $O_\epsilon(N(\log N)^{1/2+\epsilon})$ suffice for every fixed $\epsilon>0$.

\subsection{Our results}

We state our result as follows.

\begin{theorem}[Main result, informal version of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}]\label{thm:main_informal}
For every integer $N\geq2$, the $N$-point complex discrete Fourier transform and its inverse can each be computed exactly using
\[
 O(N\sqrt{\log N})
\]
binary linear gates. Each gate computes $au+bv$ from two previously available values $u,v$ with arbitrary constants $a,b\in\mathbb C$.

The same bound holds for the Fourier transform and its inverse on any finite abelian group $G$ of order $N$ over a field $K$ of characteristic zero containing a primitive root of unity of order $\exp(G)$, with gate coefficients in $K$.

For every integer $n\geq2$ and every field of characteristic zero, two polynomials of degree less than $n$ can be multiplied using $O(n\sqrt{\log n})$ additions, subtractions and multiplications, including multiplications by constants.
\end{theorem}

Our Theorem~\ref{thm:main_informal} unconditionally improves the upper bound of OpenAI~\cite[Theorem~1.1]{o26d} for Fourier transforms over $\mathbb C$ from $O_\epsilon(N(\log N)^{1/2+\epsilon})$, valid for every fixed $\epsilon>0$, to $O(N\sqrt{\log N})$.

\begin{table}[H]
\centering
\textbf{(a) Upper bounds}\par
\begin{tabular}{|c|l|l|l|}
\hline
Year & Authors & Reference & Upper bound \\
\hline
1965, 1970 & Cooley, Tukey, Bluestein & \cite{ct65,b70} & $O(N\log N)$ \\
2026 & OpenAI & \cite{o26b} & $o(N\log N)$ \\
2026 & OpenAI & \cite{o26a} & $O(N(\log N)^{1-\delta})$\\
2026 & OpenAI & \cite{o26d} & $O_\epsilon(N(\log N)^{1/2+\epsilon})$ \\
\hline
2026 & This work & Theorem~\ref{thm:main_informal} & $O(N\sqrt{\log N})$ \\
\hline
\end{tabular}
\par\smallskip
\textbf{(b) Lower bounds}\par
\begin{tabular}{|c|l|l|l|}
\hline
Year & Authors & Reference & Lower bound \\
\hline
2026 & OpenAI & \cite{o26d} & $\Omega(N\sqrt{\log N})$  \\
\hline
\end{tabular}
\caption{Upper and lower bounds for the $N$-point complex DFT. The $o(N\log N)$ bound holds for infinitely many $N$. The other upper bounds hold for every $N\geq 2$. Here $\delta>0$ is absolute and $\epsilon>0$ is arbitrary.}
\label{tab:complex_dft_bounds}
\end{table}

We state our second result as follows. The second theorem gives the same asymptotic bounds uniformly in positive characteristic.

\begin{theorem}[Positive characteristic, informal version of Theorem~\ref{thm:fourier_and_multiplication_in_positive_characteristic}]\label{thm:positive_informal}
Let $K$ be a field of characteristic $p>0$ and let $N\geq2$ be an integer.
Let $G$ be a finite abelian group of order $N$.
If $p\nmid N$ and $K$ contains a primitive root of unity of order $\exp(G)$, then the Fourier transform on $G$ and its inverse can each be computed exactly using at most
\[
 2^{167}N\sqrt{\log N}
\]
binary linear gates over $K$.

For every integer $n\geq2$ and every field of positive characteristic, without any root or coprimality condition, two polynomials of degree less than $n$ can be multiplied using at most $2^{167}n\sqrt{\log n}$ binary additions, subtractions and multiplications, including multiplications by constants, without division.

Both bounds hold unconditionally in the worst case, uniformly in the characteristic. The circuits are fixed before the input values are given.
\end{theorem}

Our Theorem~\ref{thm:positive_informal} unconditionally improves the upper bounds of OpenAI~\cite[Theorem~1.1 and Corollary~8.2]{o26d} in positive characteristic from $O_\epsilon(N(\log N)^{1/2+\epsilon})$ to $O(N\sqrt{\log N})$ for Fourier transforms and from $O_\epsilon(n(\log n)^{1/2+\epsilon})$ to $O(n\sqrt{\log n})$ for polynomial multiplication, where $\epsilon>0$ is arbitrary.
In particular, Theorem~\ref{thm:positive_informal} gives the polynomial multiplication bound over $\mathbf F_2$ for every $n\geq2$, although $\mathbf F_2$ has no root of unity of order greater than one.

\begin{table}[H]
\centering
\textbf{(a) Upper bounds}\par
\begin{tabular}{|c|l|l|l|}
\hline
Year & Authors & Reference & Upper bound \\
\hline
1965 & Cooley, Tukey & \cite{ct65} & $O(N\log N)$ for $N=2^k$ and $p\ne2$ \\
1991 & Cantor, Kaltofen & \cite{ck91} & $O(n\log n\log\log n)$ \\
2026 & OpenAI & \cite{o26d} & $O_\epsilon(N(\log N)^{1/2+\epsilon})$ and $O_\epsilon(n(\log n)^{1/2+\epsilon})$ \\
\hline
2026 & This work & Theorem~\ref{thm:positive_informal} & $O(N\sqrt{\log N})$ and $O(n\sqrt{\log n})$ \\
\hline
\end{tabular}
\par\smallskip
\textbf{(b) Lower bounds}\par
\begin{tabular}{|c|l|l|l|}
\hline
Year & Authors & Reference & Lower bound \\
\hline
2026 & OpenAI & \cite{o26d} & $\Omega(N\sqrt{\log N})$ and $\Omega(n\sqrt{\log n})$ \\
\hline
\end{tabular}
\caption{Bounds in characteristic $p>0$. For Fourier transforms on a group $G$ of order $N$, we assume $p\nmid N$ and that $K$ contains a primitive root of unity of order $\exp(G)$. Multiplication of two polynomials of degree less than $n$ requires neither assumption.}
\label{tab:positive_characteristic_bounds}
\end{table}

{\bf Future directions.}
There are two interesting future directions. The first is to get the optimal constant for the Fourier transform. The second is to generalize such ideas to the area of sparse Fourier transform \cite{pri13, son19}, which includes both discrete sparse Fourier transform \cite{hikp12a,hikp12b,ik14,ikp14,kap16,nsw19} and continuous sparse Fourier transform \cite{moi15,ps15,ckps16,z26}. Essentially, it should be possible to improve many of those $\widetilde{O}(k\log N)$ algorithm to $\widetilde{O}(k \sqrt{\log N})$, where $k \leq N$ is the sparsity.
\section{Fourier transforms and polynomial multiplication}\label{sec:fourier_and_multiplication_in_characteristic_zero}

\subsection{The bounds in characteristic zero}

\begin{theorem}[Formal version of Theorem~\ref{thm:main_informal}]\label{thm:fourier_and_multiplication_in_characteristic_zero}
Use binary logarithms. For $x>0$ put $\mathcal L_0(x):=x$ and $\mathcal L_{j+1}(x):=\log\mathcal L_j(x)$ whenever $\mathcal L_j(x)>0$. Let $\tau(x):=\min\{j\geq0:\mathcal L_j(x)\leq1\}$.
For a field $K$, let $C_K$ count binary linear gates $au+bv$ with $a,b\in K$ on previously available values.
An output may select and scale a value or be zero.
For finite abelian groups $G_1,\ldots,G_J$ of common order $N\geq2$, suppose $N$ is invertible in $K$ and $K$ contains a primitive root of order $\exp(G_i)$ for each $i$.
Let $T$ be the direct sum of their Fourier transforms, choosing the direction separately in each block.
The forward transform on $G$ has coordinate $\sum_{g\in G}\chi(g)x_g$ at the character $\chi$.
Let $M_K(n)$ be the minimum number of binary additions, subtractions and multiplications, including scalar multiplications, in a division-free circuit for the $2n-1$ coefficients of the product of two polynomials of degree less than $n$ over $K$.
The inputs are indeterminates $X_0,\ldots,X_{n-1},Y_0,\ldots,Y_{n-1}$ over $K$.
For each $0\leq k\leq 2n-2$ the circuit must compute $\sum_{i+j=k}X_iY_j$ as a formal polynomial in these indeterminates.
In particular $M_K(1)=1$.

In characteristic zero, the following exact computations cost at most $C_*N\sqrt{\log N}$ for transforms of length $N\geq2$ and $C_*n\sqrt{\log n}$ for polynomial multiplication with $n\geq2$.
\[
 \begin{array}{lr}
 \text{Problem}&C_*\\ \hline
 \text{Complex discrete Fourier transform or its inverse}&2^{149}\\
 \text{Polynomial multiplication in characteristic zero}&2^{152}\\
 \text{Finite abelian Fourier transform or its inverse in characteristic zero}&2^{153}
 \end{array}
\]
The first bound is for length $N$ over $\mathbb C$.
The multiplication bound holds over every field of characteristic zero.
The last bound is for a group of order $N$ over a field of characteristic zero containing the root specified above.
In particular $C_K(T)\leq 2^{153}JN\sqrt{\log N}$.
\end{theorem}
\begin{proof}
Set $H_W:=2^{134}$, $H_L:=2^{127}$, $H_M:=2^{130.75}$ and $C:=2^{152}$.
For polynomial multiplication put $T:=\lceil\log n\rceil$, $v:=\log T$, $S:=\sqrt{1+T}$, $U_0:=\operatorname{tow}_4(270)$ and $U:=\operatorname{tow}_6(512)$ with $\operatorname{tow}_i$ as in Theorem~\ref{thm:triangular_sparse_matrix_cost}.
Theorems~\ref{thm:walsh_bounds_for_all_widths} and~\ref{thm:weighted_transforms_for_small_exponent_cyclic_products} supply the transform bounds for Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}.
Here $H_L$ applies for $\log m\geq2^{100}$.
For $m\geq\operatorname{tow}_4(111)$ use the bound $2^{123}\sqrt m$ from Theorem~\ref{thm:walsh_bounds_for_all_widths}, and for $m\geq\operatorname{tow}_4(264)$ use its last bound.
For $v\geq268$ take $H,D,Q$ from the table in Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}.
Write $D_1,Q_1$ for its parameters on sides at most $64T$.
Using $\mu_K$ of Lemma~\ref{lem:upper_product_jets} and $L,r$ of Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals}, we have
\[
 M_K(n)/n\leq37(Q_1+6)HS+(R_1+9(v+14))\mu_{\mathbb Q}(6Lr).
\]
Here $R_1$ is the coefficient in Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}. By Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals},
\[
 T':=\lceil\log(6Lr)\rceil\leq20T^{.913},\qquad 6Lr<n .
\]
If $M_{\mathbb Q}(j)/j\leq B\sqrt{1+\lceil\log j\rceil}$ through $6Lr$ with $B\geq1$, the second term is at most $BS f(v)$, where
\[
 f(v):=4.48(R_1+9(v+14))2^{-.0435v}.
\]
Indeed $\mu_{\mathbb Q}(6Lr)\leq1+B\sqrt{1+T'}$ and
\[
 (1+\sqrt{1+T'})/S\leq
 (2^{-.4565v}+\sqrt{20+2^{-.913v}})2^{-.0435v}
 <4.48\cdot 2^{-.0435v}.
\]
For $268\leq v\leq2500$ use $R_1=5000$, so $f$ decreases there.
For $v>2500$ use $R_1\leq2^{65}$, giving $f(v)<.001$ by substitution at $2500$ and monotonicity of this upper bound.

For each column $(a,b,c)$ in the table below we prove through $v\leq a$ that
\[
 M_K(n)/n\leq 2^bS,\qquad M_K^{\rm lin}(n)/n\leq 2^cS.
\]
Here $M_K^{\rm lin}$ is the fixed-operand cost from Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}.
Through $v=711$ its recurrence gives the same estimate for the second term with the linear cost on shorter lengths, replacing $f(v)$ by
$f_0(v):=4.48(3558+6(v+14))2^{-.0435v}$.
Read each group of three rows from left to right.
\[
\begin{array}{c|rrrrrr}
 a&268&280&284&286&288&300\\
 b&144.84&144.84&145.54&146.29&147.12&147.39\\
 c&144.84&144.84&145.02&145.76&146.59&146.87\\ \hline
 a&306&308&322&332&346&358\\
 b&147.59&148.09&149.11&149.22&149.82&149.82\\
 c&146.87&147.04&148.06&148.06&148.25&148.25\\ \hline
 a&384&386&414&418&452&490\\
 b&149.82&150.01&150.01&150.01&150.01&150.01\\
 c&148.25&148.3&148.3&148.3&148.3&148.3\\ \hline
 a&530&550&587&638&692&711\\
 b&150.01&150.01&150.01&150.01&150.01&150.01\\
 c&148.3&148.3&148.3&148.3&148.3&148.3
\end{array}
\]
For $v\leq268$ use Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero}, taking linear parts by Lemma~\ref{lem:upper_grid} for the fixed operand, with at most one gate at $n=1$.
Through $v=711$ take $Q_1=1200$ and $H_W=2^{134}$.
For $v\leq384$ one can use $H_L=H_W=2^{120}$, since every required positive Walsh width $m\leq T+8$ has $\log m\leq385$.
Through $\log m\leq238$ use ordinary stages.
Otherwise use the split at $\lceil m/2^{10}\rceil$ and use Lemma~\ref{lem:walsh_small_last} on each, with the other part supplying the extra bits as in Lemma~\ref{lem:walsh_bounds_below_the_tree_threshold}.
Its proof gives $2^{118.65}$ in this range before the factor below $2^{.05}$ from splitting.
We have $37\cdot1206<2^{15.46}$ and $12.6\cdot1206<2^{13.90}$.
For successive columns $(a,b,c),(a',b',c')$ set $t:=4.33+.913a'$.
Take $d$ and $d_0$ to be the respective minima of the second and third entries in all earlier columns up to and including $(a,b,c)$ whose first entry is at least $t$.
If $t\leq268$, include $10.84+t/2$ in both minima by the last two estimates in Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero}, since $t\geq250$.
For $h:=120$ if $a'\leq384$ and $h:=134$ otherwise, substitution gives
\[
 t\leq a,\qquad 2^{h+15.46}+2^d f(a)<2^{b'},\qquad
 2^{h+13.90}+2^{d_0}f_0(a)<2^{c'}.
\]
For $a<v\leq a'$ all shorter lengths used here satisfy $\log\lceil\log j\rceil\leq t$ for $j\geq2$ since $\log20<4.33$.
Thus the second and third tests prove the two bounds by induction since both functions are decreasing.
This gives at most $.40CS$ and $.114CS$ per entry respectively through $v\leq711$, since $2^{150.01-152}<.40$ and $2^{148.30-152}<.114$.
For $711<v<10^8$ extend the arithmetic bound to $.40CS$ by strong induction.
For $711<v\leq2500$ use $Q_1=2100$, $H=H_W$ and $f(v)<.02$.
For $2500<v<10^8$ use $Q_1=3500$, $H=2^{133.31}$ and $f(v)<.001$.
Indeed
\[
 \max\{2106\cdot2^{-18},3506\cdot2^{-18.69}\}<.0083 .
\]
Both the arithmetic estimate and the bound $.114CS$ for one fixed operand now follow from
\[
 37\cdot.0083+.02\cdot.40<.40,\qquad
 12.6\cdot.0083+.02\cdot.40<.114 .
\]

For all $T$ with $v\geq268$ we have
\[
 (\max\{Q_1,Q\}+6)H\leq .02671 C,
\]
by the table and the bounds $C=2^{152}\geq\max\{2^{18}H_W,2^{18}\cdot2^{133.31},2^{25}H_L,2^{29}\cdot2^{123},2^{19.62}H_M\}$.

For $v\geq10^8$ strong induction with $B=.99 C$ gives $M_K(n)/n\leq.99CS$ simultaneously over all characteristic-zero fields by $37\cdot.02671+.99\cdot.001<.99$.
For one fixed operand Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} gives a linear circuit of size at most $.34 CnS$ since $12.6\cdot.02671+.99\cdot.001<.34$.
Since $S\leq1.01\sqrt{\log n}$ above $v=268$, this and Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero} prove the multiplication bound.
Taking $n=N$ in the estimates above, Lemmas~\ref{lem:initial_length_bounds_in_characteristic_zero} and~\ref{lem:compact_group} give coefficients $2^{-3}C=2^{149}$ and $2C=2^{153}$ for the complex and finite abelian transforms, respectively.
Sum the gate counts over the $J$ blocks for the direct sum.
\end{proof}

\subsection{Tensor powers of a shear}

\begin{lemma}\label{lem:upper_shear}
Put $U:=\begin{pmatrix}1&1\\0&1\end{pmatrix}$.
Over a field $K$ put $\ell:=2$ unless the characteristic is two, in which case put $\ell:=3$.
In characteristic two use the compositum of $K$ with $\mathbf F_{64}$ in an algebraic closure, and otherwise use $K$.
For a primitive $\ell$-th root $\zeta$ in this working field put
$D_\ell:=(\zeta^{xy})_{x,y\in\mathbf F_\ell}$.
For every integer $j\geq0$, the matrix $U^{\otimes j}$ and its inverse each admit a factorization into boundedly many layers.
The layers are monomial matrices and direct sums of $D_\ell^{\otimes k}$ with $0\leq k\leq\lfloor j/2\rfloor$, together with one layer of disjoint two-coordinate shears if $j$ is odd.
\end{lemma}
\begin{proof}
The working field has degree at most six over $K$ and contains the required root, since $3$ divides $63$ in the characteristic two case.
We first obtain an elementary shear on four coordinates from a bounded number of monomial matrices and Fourier matrices $D_\ell$ on $\ell$ coordinates, leaving the remaining coordinates fixed.
A monomial matrix permutes and scales the coordinates by nonzero scalars.
Inverses of Fourier matrices are allowed because they use a forward transform, a permutation and a scaling.

We construct a product $B$ of the allowed matrices such that
$u:=Be_1$ and $v^{\mathsf T}:=e_1^{\mathsf T}B^{-1}$ satisfy $u_1=0$ and $v_1\ne0$.
For $\ell=2$ first apply $D_2$ on coordinates $1,2$ and then on $2,3$.
At this point $u$ and $v$ for the partial product are $(1,1,1,0)^{\mathsf T}$ and $(1/2,1/4,1/4,0)^{\mathsf T}$.
Negate coordinate two and apply $D_2$ on $1,2$.
The required first entries are $0$ and $1/8$.
For $\ell=3$ choose $a\in\mathbf F_8\setminus\{0,1\}$.
On the first three coordinates take
\[
 B:=D_3\operatorname{diag}(1,a,1+a)D_3.
\]
We have $u_1=1+a+(1+a)=0$ and
$v_1=3^{-2}(1+a^{-1}+(1+a)^{-1})\ne0$, since $a^2+a+1\ne0$ in $\mathbf F_8$.

For an element $c\ne0,1$ of the working field write $D_i(c)$ for scaling position $i$ by $c$.
Conjugating $D_1(c)$ by $B$ gives $P:=I+(c-1)uv^{\mathsf T}$.
Since $D_1(c)u=u$ and $v^{\mathsf T}u=1$, we have
\[
 D_1(c)P D_1(c)^{-1}P^{-1}=I+\lambda u e_1^{\mathsf T},
 \qquad \lambda:=(c-1)(c^{-1}-1)v_1\ne0.
\]
Choose $i$ with $u_i\ne0$, necessarily $i\ne1$.
Conjugate the last shear by $D_i(c)$ and multiply by $(I+\lambda u e_1^{\mathsf T})^{-1}$.
The result is $I+\lambda(c-1)u_i e_i e_1^{\mathsf T}$.
A permutation and diagonal conjugation give any unit shear.
Thus $U^{\otimes2}=(U\otimes I_2)(I_2\otimes U)$ has a bounded factorization of the required kind.

For $j=2r$ tensor each factor $r$ times.
A monomial factor remains monomial.
For a Fourier factor, fix the positions outside the active Fourier blocks and the values at those positions.
The resulting direct summands are $D_\ell^{\otimes k}$ for $0\leq k\leq r$, with dimensions summing to $4^r$.
The case $j=0$ is the identity.
For odd $j$ act on the first $j-1$ bits and retain the final shear on the last bit separately.
That single shear can be effected directly, with bounded cost per entry.
The inverse uses the same construction since $U^{-1}$ is diagonally conjugate to $U$.
\end{proof}

\subsection{Geometric evaluation with temporary registers}

\begin{lemma}\label{lem:upper_newton}
Write $V_a(q):=(q^{ij})_{0\leq i,j<a}$. If $q\ne0$ and $1,q,\ldots,q^{a-1}$ are distinct, then $V_a(q)$ and its inverse are products of boundedly many invertible diagonal and triangular Toeplitz matrices.
\end{lemma}
\begin{proof}
Let $P$ have as column $j$ the coefficients of $\prod_{s=0}^{j-1}(X-q^s)$ in increasing degree order.
It is unit upper triangular.
Put $L:=V_a(q)P$ and $H_i:=\prod_{k=1}^i(1-q^k)$ with $H_0:=1$.
Evaluation gives $L_{ij}=0$ for $i<j$ and
\[
 L_{ij}=(-1)^j q^{\binom j2}\frac{H_i}{H_{i-j}}\qquad (i\geq j).
\]
Thus $L$ is diagonally equivalent to the lower triangular Toeplitz matrix with diagonals $1/H_i$.
With $\Delta:=\operatorname{diag}(L_{ii})$, the factorization
$V_a(q)=(L\Delta^{-1})\Delta P^{-1}$ has unit lower and upper factors.
By symmetry of $V_a(q)$ and uniqueness of this triangular decomposition,
$P^{-1}=(L\Delta^{-1})^{\mathsf T}$.
Hence $V_a(q)=L\Delta^{-1}L^{\mathsf T}$.
Invertible lower triangular Toeplitz matrices act by multiplication by units modulo $X^a$, so their inverses have the same form.
Transposition gives the upper triangular case.
\end{proof}

\begin{lemma}\label{lem:upper_lift}
Over a field $E$, a word is a sequence of monomial layers and shear layers.
A shear layer is a direct sum of blocks $U^{\otimes j}$, including singleton blocks with $j=0$, up to permutations.
A word for a matrix $T$ with restored temporary registers acts as $T\oplus I$ for all initial values of those registers.
Suppose $2a\leq b\leq6a$ and $E$ contains a primitive $b$-th root $u$.
Given a length-$D$ word for $F_b:=V_b(u)$ with restoration on at most $Cb$ registers, there is a length-$O(D+1)$ word with restoration on $O((C+1)a)$ registers for any invertible triangular Toeplitz matrix of side $a$, or any $V_a(q)$ of Lemma~\ref{lem:upper_newton} or its inverse.
\end{lemma}
\begin{proof}
Inverse words have length $O(D+1)$ since $U^{-1}$ is diagonally conjugate to $U$.
First implement the addition $y\gets y+Ax$ for any Toeplitz matrix $A$ of side $a$.
Write $A=RLJ$, where $J$ appends zeros to length $b$, $R$ keeps the first $a$ coordinates and $L$ is circulant.
Indeed, the $2a-1$ differences of row and column indices are distinct modulo $b$.
For $J$ and $R$ the corresponding additions are disjoint shears.
For $L$ transform both arrays by $F_b$, add the source scaled by the diagonal $F_b L F_b^{-1}$ to the destination, then apply both inverses.
A nonzero scaled shear is a diagonal conjugate of $U$.

The temporary registers need no initialization. For composable $A_1,A_2$ use the four updates
\[
 z\gets z+A_1x,\quad y\gets y+A_2 z,\quad z\gets z-A_1x,\quad y\gets y-A_2 z.
\]
They restore $z$ and add $A_2 A_1x$ to $y$.
Applying this rule twice gives the addition for $RLJ$ with the stated resources.

To replace the input by the result of a lower triangular Toeplitz matrix, normalize the constant diagonal to one.
Write its multiplier as $h(X)$ modulo $X^a$.
Choose $f(0)=1$ and solve $f(uX)=h(X)f(X)$ modulo $X^a$ in increasing coefficient order.
The coefficient of the next unknown is $u^i-1\ne0$ for $1\leq i<a$.
Let $S$ represent multiplication by $f$. For $D_u:=\operatorname{diag}(u^i)_{0\leq i<a}$ the desired map is $D_u S D_u^{-1} S^{-1}$.
The preceding additions implement
\[
 B:=\begin{pmatrix}I&S\\0&I\end{pmatrix}
 \begin{pmatrix}I&0\\-S^{-1}&I\end{pmatrix}
 \begin{pmatrix}I&S\\0&I\end{pmatrix}
 \begin{pmatrix}0&-I\\ I&0\end{pmatrix}
 =\operatorname{diag}(S,S^{-1}).
\]
Now $(D_u\oplus I)B(D_u^{-1}\oplus I)B^{-1}$ restores the second array.
Rescale the diagonal and reverse the coordinate order if the matrix is upper triangular.
For the geometric maps compose the factors of Lemma~\ref{lem:upper_newton} with the same temporary storage.
\end{proof}

\begin{lemma}\label{lem:upper_sync}
For $a_i\geq2$ suppose $T_i$ of side $a_i$ has a length at most $D$ word with restoration on at most $Ca_i$ registers.
With $B:=\prod_i a_i$, the tensor product of the $T_i$ has a word of length $O_C(D+1)$ with restoration on $O_C(B)$ registers.
\end{lemma}
\begin{proof}
Tensor products of monomial layers remain monomial.
Tensor products of shear layers are shear layers up to permutations, since exponents of the blocks add.
Thus words on disjoint arrays, or words tensored without extra registers, can be synchronized by allocating monomial and shear slots to each step, padding unused slots with identities.

Put $m:=\lceil C\rceil$ and $k:=1+\lceil\log m\rceil$.
For at least $k$ axes, partition them into groups of $k$ to $2k-1$ axes.
Within a group, an axis has at least $2^{k-1}\geq m$ fibers, obtained by fixing its other coordinates.
Partition the fibers into sets of $m$ to $2m$ members.
In each set process one fiber at a time, using the other fibers as temporary registers.
Restoration preserves previously computed outputs and unprocessed inputs.
Run all sets in parallel and iterate over the bounded number of axes in the group.
The resulting word needs exactly the data registers of that group.
Synchronize the tensor product over groups.
With fewer than $k$ axes, process them in sequence using $O_C(B)$ registers for all fibers at each step.
\end{proof}

\begin{lemma}\label{lem:upper_word}
Let $\ell\in\{2,3\}$ be invertible in $E$, and suppose $E$ contains primitive roots of all $\ell$-power orders up to $8B$.
A tensor of cyclic Fourier matrices of sides $a_i\leq B$ with the required roots in $E$ and orders invertible in $E$, or its inverse, has a word of length $O(\log(2+B))$ with restoration on $O(\prod_i a_i)$ registers.
\end{lemma}
\begin{proof}
For each $a_i\geq2$ take the least $\ell$-power $b\geq 2a_i$, so $b<6a_i$.
The transform of length $b$ has a word of length $O(\log b)$ on its own registers.
Indeed, writing an input index as $\ell j+r$ and an output index as $s+(b/\ell)t$, the exponent for a primitive root $u$, modulo $b$, is
$\ell js+rs+(b/\ell)rt$.
Thus one takes $\ell$ transforms of length $b/\ell$ in parallel, scales by $u^{rs}$, and takes disjoint transforms of length $\ell$.
Gaussian elimination gives a bounded word for each invertible transform of this fixed size.
Apply Lemma~\ref{lem:upper_lift} to the axis and Lemma~\ref{lem:upper_sync} across axes.
Singleton factors are identities.
\end{proof}

\subsection{Decomposition over the ground field}

\begin{lemma}\label{lem:upper_grid}
In the model of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}, write $N:=\prod_i a_i$ for the product of the cyclic orders of one group and $t:=\lceil\log N\rceil$.
The transform in either direction reduces to a tensor of geometric evaluations or their inverses over $K$.
Over any field $K$, an ordinary polynomial product of operand lengths at most $s$ with one operand fixed costs at most $M_K(s)$ binary linear gates, in the notation of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}.
Thus the axes longer than $N^{1/24}$ can be handled by a bounded number of fixed convolutions of length at most twice the axis length on each fiber, together with diagonal maps.

For sufficiently large $N$ the remaining nonsingleton axes can be partitioned into boundedly many groups, each of volume $B\leq N^{1/12}$.
Put $\ell$ as in Lemma~\ref{lem:upper_shear}.
For each axis of side $a$ in such a group there is an auxiliary length $2a\leq b_a<6a$ with pairwise coprime factors of size at most $3t^2$.
A single extension of degree at most $24t^2 B^4\leq N/B$ for the group contains primitive roots for these lengths and for every $\ell$-power up to $24t^2$.
\end{lemma}
\begin{proof}
Decompose the group into cyclic factors and write each character as a product of characters on these factors.
Since every $a_i$ divides the exponent, $K$ contains a primitive $a_i$-th root $q_i$.
Up to permutations the forward matrix is $\bigotimes_i V_{a_i}(q_i)$ and the inverse uses the inverse matrices.
Fix one operand in a circuit for the formal product over $K$.
This formal identity is essential over finite fields.
For example, $X^p$ and $X$ agree on $\mathbf F_p$ but have different linear parts.
After the specialization the output polynomials are homogeneous linear forms in the other operand.
The constant part of every intermediate wire is fixed in advance.
Computing the linear part of each wire in the remaining operand costs at most one binary linear gate per arithmetic gate, since the product of two wires with constant and linear parts $a_0,a_1$ and $b_0,b_1$ has linear part $a_0b_1+b_0a_1$.
This gives the fixed convolution bound by padding with zeros.
Apply Lemma~\ref{lem:upper_newton} on each of the at most $24$ long axes and implement a Toeplitz map of side $a$ by convolving with its $2a-1$ diagonals and reading the middle coefficients.

Omit singleton axes. Group the smaller axes until the product first reaches $N^{1/24}$, allowing a last smaller group.
Each of the boundedly many groups has volume $B\leq N^{1/12}$, with $h:=N/B$ independent input arrays.
For each axis of size $a$ in the group, take $\ell$ as in Lemma~\ref{lem:upper_shear} and list the primes in $[t,t^2]$ other than $\ell$ and the characteristic.
By the prime number theorem their product exceeds $2N$ for large $t$.
Take the longest prefix with product $P<2a$ and let $b_a:=P\ell^j$ with $j$ least such that $b_a\geq2a$.
Then $2a\leq b_a<6a$, and $\ell^j\leq3t^2$ since the next prime would suffice.
All coprime factors of this decomposition have side at most $3t^2$.

Adjoin a primitive root $\zeta_M$ of order $M$ equal to the least common multiple of these $b_a$ and the largest $\ell$-power at most $24t^2$.
For $E:=K(\zeta_M)$ and $e:=[E:K]$ we have
\[
 e\leq M\leq24t^2\prod_a b_a\leq24t^2 B^4\leq h,
\]
where the product is over axes, their number is at most $\log B$, and the last inequality holds for all sufficiently large $N$.
The Chinese remainder isomorphism on the cyclic group of order $b_a$ and its dual realizes the length-$b_a$ transform as a tensor on the coprime factors up to permutations.
\end{proof}

\subsection{The cyclic length and the coefficient field}

\begin{lemma}
\label{lem:upper_product_parameters}
For every field $K$ and all sufficiently large $n$, put $T:=\lceil\log n\rceil$ and take $\ell:=2$ unless $K$ has characteristic two, in which case take $\ell:=3$.
There is an absolute constant $C$ such that, for $B:=CT$, one can choose distinct odd primes $p_1,\ldots,p_d\leq B$, a finite extension $E=K(\xi)$ of degree $e$, and an integer $r\geq d$ with
\[
 N:=\prod_{i=1}^d p_i,\qquad
 8n\leq erN\leq9n,\qquad
 \log(6er)=O(T^{4/5}\log T).
\]
Every $p_i$ is invertible in $K$.
The field $E$ contains primitive roots of unity of all $\ell$-power orders at most $8B$.
In positive characteristic it contains a primitive $p_i$-th root for every $i$.
In characteristic zero it contains a primitive $(p_i-1)$-st root for every $i$.
The threshold for $n$ and the implied constant are absolute.
\end{lemma}
\begin{proof}
First form a longer list of primes.
For primes $q$ in the interval $[B^{1/5},B^{1/4}]$, count primes $p$ with $B/2<p\leq B$ and $p\equiv1\pmod q$.
Let $D_B:=\operatorname{Li}(B)-\operatorname{Li}(B/2)$, where $\operatorname{Li}$ is the logarithmic integral.
Writing $\pi(x;q,1)$ for the number of primes up to $x$ in this residue class, we have
\[
 \sum_q(\pi(B;q,1)-\pi(B/2;q,1))
 =D_B\sum_q\frac{1}{q-1}
 +O(B/(\log B)^2).
\]
The Bombieri--Vinogradov theorem gives the error estimate at both endpoints, since $B^{1/4}$ is below $x^{1/2}/(\log x)^c$ for either endpoint $x$ and any fixed $c$ once $B$ is large.
By Mertens' theorem for primes the sum of $1/q$ in this interval tends to $\ln(5/4)$.
Replacing $1/q$ by $1/(q-1)$ changes it by $o(1)$.
The count is therefore $\Omega(B/\log B)$.

Each $p$ occurs at most five times because the counted divisors of $p-1$ are distinct primes at least $B^{1/5}$.
Keep one copy of each $p$, omitting the characteristic if positive.
There are still $\Omega(B/\log B)$ primes, and their product exceeds $n^2$ upon fixing $C$ large enough.
For each such $p$ the selected divisor $q$ and the quotient $(p-1)/q$ are both at most $B^{4/5}$.
In the least common multiple $D_0$ of all the $p-1$, there are at most $B^{4/5}$ possible prime divisors and the largest power of each divides some $p-1$.
Hence
\[
 \log D_0=O(B^{4/5}\log B).
\]

Let $B_{\ast}$ be the largest $\ell$-power at most $8B$.
In characteristic zero take $\xi$ to be a primitive root of order $\operatorname{lcm}(B_{\ast},D_0)$ in an algebraic closure of $K$.
Then $e:=[K(\xi):K]\leq B_{\ast}D_0$.
In characteristic $b>0$, put $D:=D_0\varphi(B_{\ast})$, where $\varphi$ denotes Euler's totient.
The multiplicative order of $b$ modulo each listed prime $p$ divides $p-1$, and its order modulo $B_{\ast}$ divides $\varphi(B_{\ast})$.
Thus $b^{D}-1$ is divisible by $B_{\ast}$ and every listed prime.
The multiplicative group of the field with $b^{D}$ elements is cyclic, so it contains an element $\xi$ whose order is the least common multiple of these integers.
Take this field inside an algebraic closure of $K$.
The minimal polynomial of $\xi$ over the prime field has degree at most $D$, so $e:=[K(\xi):K]\leq D$.
In both cases $E:=K(\xi)$ contains the required roots and $\log e=O(B^{4/5}\log B)=o(T)$.

Take the longest prefix of the list whose product $N$ satisfies $eN\leq n/B$.
For sufficiently large $n$ the prefix is nonempty since $eB^2<n$, and a next prime exists since the full product exceeds $n^2$.
That prime is at most $B$ and violates the inequality, so
\[
 n/B^2<eN\leq n/B.
\]
For $r:=\lceil 8n/(eN)\rceil$ we get $8n\leq erN\leq8n+eN\leq9n$ and $d\leq B\leq r\leq9B^2$.
The bounds on $e$ and $r$ yield the stated bound on $\log(6er)$.
\end{proof}

\begin{lemma}
\label{lem:upper_product_packing}
Suppose $E=K(\xi)$ has degree $e$ and $8n\leq erN\leq9n$ for positive integers $r,N$.
Write $J_h:=E[z]/(z^h)$ for $h\geq1$.
One ordinary length-$n$ polynomial product over $K$ reduces to one multiplication in $J_r[X]/(X^N-1)$ and $O(erN)$ further gates over $K$.
\end{lemma}
\begin{proof}
The monomials $\xi^a z^b X^j$ with $0\leq a<e$, $0\leq b<r$, $0\leq j<N$ form a $K$-basis.
Set $E_0:=\lceil e/2\rceil$, $R:=\lceil r/2\rceil$ and $U:=\lceil N/2\rceil$.
Since $E_0RU\geq n$, every input index has a unique expansion
\[
 i=a+E_0 b+E_0R j,\qquad
 0\leq a<E_0,\quad 0\leq b<R,\quad 0\leq j<U.
\]
Place its coefficient at $\xi^a z^b X^j$ and put zeros elsewhere.
For every positive integer $u$, $2(\lceil u/2\rceil-1)<u$.
Applied to $e,r,N$, this shows that every product of occupied basis monomials adds the three exponents without any reduction.
Sum the product coordinates with the same value of $a+E_0 b+E_0R j$, retaining the values $0,\ldots,2n-2$.
This index is additive in the exponents, so the sum at each index is precisely the required coefficient.
Each of the $erN$ coordinates enters at most one sum.
\end{proof}

\subsection{Arithmetic over the base field}

\begin{lemma}
\label{lem:upper_product_jets}
Let $E=K(\xi)$ have degree $e$ and put $J_h:=E[z]/(z^h)$ for $h\geq1$.
For $M_K$ of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}, put
\[
 \mu_K(s):=1+\max_{1\leq j\leq s}M_K(j)/j\qquad (s\geq1).
\]
Every term of the maximum defining $\mu_K$ uses the formal product convention of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}.
Multiplication in $J_h$ costs $O(eh\mu_K(2eh))$ gates over $K$.
In characteristic zero, for fixed $c\in K$, the shift $P(z)\mapsto P(z+c)$ of a polynomial over $E$ of degree less than $h$ costs $O(eh\mu_K(h))$ gates over $K$.
\end{lemma}
\begin{proof}
Use the power basis of $\xi$ and represent the two inputs by polynomials over $K$ in $Y,z$ of degrees less than $e,h$ respectively in the two variables.
Substitute $Y=w$ and $z=w^{2e-1}$.
Each operand has length at most $2eh$ and the unreduced product has $Y$-degree at most $2e-2$.
Thus a single univariate product separates the coefficient polynomials in $Y$ for the different powers of $z$.

Keep the first $h$ coefficient polynomials and reduce each modulo the monic minimal polynomial $D$ of $\xi$.
For one such polynomial $V$, write $V=DQ+S$, where $\deg Q<e$ and $\deg S<e$.
For $\deg W\leq j$ let $\operatorname{rev}_j(W):=Y^jW(1/Y)$.
We have
\[
 \operatorname{rev}_{2e-1}(V)
 \equiv \operatorname{rev}_e(D)\operatorname{rev}_{e-1}(Q)
 \pmod{Y^e},
\]
where the reversed remainder is divisible by $Y^e$.
Since $\operatorname{rev}_e(D)$ has constant coefficient one, multiply by its fixed reciprocal modulo $Y^e$ and reverse to obtain $Q$.
Subtract $DQ$ to recover $S$.
After truncating the reversed input modulo $Y^e$, both products in this reduction have operand lengths at most $e+1\leq2e$.
The sum of all operand lengths, including the original product, is $O(eh)$ and none exceeds $2eh$.
The first bound follows from the definition of $\mu_K$.

For the shift, write $P(z)=\sum_{j=0}^{h-1}P_jz^j$.
The coefficient of $z^a$ in $P(z+c)$ is
\[
 \frac{1}{a!}\sum_{j=a}^{h-1}j!P_j\frac{c^{j-a}}{(j-a)!}.
\]
This is $1/a!$ times coefficient $h-1-a$ of the convolution of the reversed list $(j!P_j)_j$ with $(c^j/j!)_j$.
All factorials are invertible in characteristic zero and the second list lies in $K$.
Apply one fixed convolution of length $h$ to each of the $e$ base coordinates and include the scalar multiplications.
\end{proof}

\subsection{Prime axes in characteristic zero}

\begin{lemma}
\label{lem:upper_product_binomial}
Suppose the parameters of Lemma~\ref{lem:upper_product_parameters} are chosen in characteristic zero.
Set $L(T):=1+\log(2+T)$, $m_i:=p_i-1$ and $J_r:=E[z]/(z^r)$.
There are $\lambda_i\in E^\times$ and an isomorphism of $J_r$-algebras
\[
 J_r[X]/(X^N-1)\simeq\prod_{S\subseteq\{1,\ldots,d\}} T_S,
 \qquad
 T_S:=J_r[Y_i:i\in S]/(Y_i^{m_i}-\lambda_i:i\in S).
\]
Writing $W_S:=\prod_{i\in S}m_i$ for the rank of $T_S$ over $J_r$, we have $\sum_S W_S=N$.
The coordinate changes in either direction use $O(L(T))$ monomial and shear layers over $E$ on $O(N)$ registers, extended to $J_r$.
\end{lemma}
\begin{proof}
The map on monomials $X^j\mapsto\prod_i x_i^{j\bmod p_i}$ identifies the cyclic algebra with the tensor product over $J_r$ of the algebras $J_r[x_i]/(x_i^{p_i}-1)$.
Indeed, the Chinese remainder theorem makes this a permutation of bases, and both products add the exponents in the same residue groups.

Fix an axis and write $p:=p_i$, $m:=p-1$.
First work over $E$.
The coprime factors $x-1$ and $1+x+\cdots+x^{p-1}$ of $x^p-1$ give a scalar coordinate by evaluation at $1$ and a second coordinate in
\[
 A:=E[x]/(1+x+\cdots+x^{p-1}).
\]
Let $g$ generate the multiplicative group modulo $p$, and take a primitive $m$-th root $\omega\in E$.
The $m$ elements $x^{g^a}$ for $0\leq a<m$, with exponents read modulo $p$, form a basis of $A$.
They span since their sum is $-1$, and $\dim_E A=m$.
The automorphism $\sigma$ induced by $x\mapsto x^g$ permutes them cyclically.
The elements
\[
 \gamma_j:=\sum_{a=0}^{m-1}\omega^{-ja}x^{g^a}
 \qquad(0\leq j<m)
\]
form a basis by Fourier inversion and satisfy $\sigma(\gamma_j)=\omega^j\gamma_j$ and $\gamma_0=-1$.

Put $\gamma:=\gamma_1$.
The polynomial defining $A$ has no repeated roots, so $A$ has no nonzero nilpotents.
Thus $\gamma^m\ne0$ and $\gamma^m$ lies in the invariant line $E\cdot1$.
Write $\lambda:=\gamma^m\in E^\times$.
For $1\leq j<m$, $\gamma^j$ is nonzero and lies in the one-dimensional eigenspace of $\omega^j$, so $\gamma^j=\kappa_j\gamma_j$ for some $\kappa_j\in E^\times$.
The powers $1,\gamma,\ldots,\gamma^{m-1}$ are a basis, proving that $Y\mapsto\gamma$ identifies $E[Y]/(Y^m-\lambda)$ with $A$.

For input $v_*+\sum_{a=0}^{m-1}v_a x^{g^a}$ define $w_j:=\sum_{a=0}^{m-1}\omega^{ja}v_a$.
Fourier inversion gives $v_*+m^{-1}\sum_j w_j\gamma_j$ in $A$.
The scalar coordinate, the constant coefficient in the binomial factor and its coefficients at $Y^j$ for $1\leq j<m$ are respectively
\[
 v_*+w_0,\qquad v_*-w_0/m,\qquad w_j/(m\kappa_j).
\]
After the Fourier transform on the $m$ nonconstant input coordinates the only mixing is a two-coordinate map with determinant $-p/m\ne0$.
It and its inverse are bounded products of permutations, diagonal scalings and elementary shears by elimination.
A shear of nonzero weight is a diagonal conjugate of the unit shear.
All these identities extend to $J_r$ since they hold in the basis over $E$.

Tensor the coordinate changes and distribute the tensor product over the two factors at each axis.
This yields the stated blocks and $\sum_S W_S=\prod_i(1+m_i)=N$.
After permutations, the tensor of the initial maps that fix one coordinate and transform the other $m_i$ coordinates is a direct sum over $S$ of tensor Fourier transforms of volumes $W_S$.
Apply Lemma~\ref{lem:upper_word} to each summand.
Running the words in parallel and padding by identity layers gives $O(L(T))$ layers on $O(N)$ registers.
For the remaining bounded sequences on the individual axes use a monomial slot and a shear slot for each step, placing identities in unused slots.
Tensor products of monomial layers are monomial.
Tensoring shear blocks adds their exponents, so the tensor of shear layers is again a shear layer up to permutations.
This costs boundedly many additional layers on $N$ registers.
The same argument in reverse order gives the inverse change of coordinates.
\end{proof}

\begin{lemma}
\label{lem:upper_product_deformation}
In the setting of Lemma~\ref{lem:upper_product_binomial}, put $H:=2r+d\leq3r$ and $J_H:=E[z]/(z^H)$.
Multiplication in $T_S$ reduces to two forward and one inverse tensor Fourier transforms on the axes of lengths $m_{\nu}$ for $\nu\in S$ over $J_H$, $W_S$ multiplications in $J_H$, and boundedly many fixed scalings in $J_r$ or $J_H$ and polynomial shifts of length at most $H$ per basis monomial.
\end{lemma}
\begin{proof}
Use a single indeterminate $t$ and define
\[
 f_{\nu}(t):=1+(\lambda_{\nu}-1)t,\qquad
 \mathcal A:=E[t][Y_{\nu}:\nu\in S]/(Y_{\nu}^{m_{\nu}}-f_{\nu}(t):\nu\in S).
\]
The monomials $Y^a:=\prod_{\nu\in S}Y_{\nu}^{a_{\nu}}$ with $0\leq a_{\nu}<m_{\nu}$ form a basis over $E[t]$ by division by the separate monic relations.
The same basis works after substituting $t=1+z$ over $J_r$ or $t=z$ over $J_H$.

Choose units $u_{\nu}\in J_r$ and $v_{\nu}\in J_H$, both with constant term one, satisfying
\[
 u_{\nu}^{m_{\nu}}=f_{\nu}(1+z)/\lambda_{\nu},\qquad
 v_{\nu}^{m_{\nu}}=f_{\nu}(z).
\]
The right sides have constant term one.
At each successive positive degree, the unknown coefficient of the root occurs with multiplier $m_{\nu}$, invertible in $E$, and all other coefficients in the equation have already been determined.
This constructs the required units uniquely.
At $t=1+z$ the substitution $Y_{\nu}\mapsto u_{\nu}Y_{\nu}$ identifies the specialized algebra with $T_S$.
At $t=z$ the substitution $Y_{\nu}\mapsto v_{\nu}Y_{\nu}$ identifies it with
\[
 J_H[Y_{\nu}:\nu\in S]/(Y_{\nu}^{m_{\nu}}-1:\nu\in S).
\]
Indeed, these maps respect the respective relations and act on the displayed bases by multiplication by units.
The scalar for each monomial and its inverse can be prescribed in advance.

Apply the inverse of the first identification to the two inputs in $T_S$.
Represent each coefficient by its polynomial of degree less than $r$ in $z$, then substitute $z=t-1$.
This lifts both inputs to $\mathcal A$.
In a product $Y^aY^b$, reducing to the basis introduces the factor
\[
 \prod_{\substack{\nu\in S\\a_{\nu}+b_{\nu}\geq m_{\nu}}} f_{\nu}(t),
\]
because every exponent sum is less than $2m_{\nu}$.
Hence each coefficient of the product of the lifts has degree at most $2r-2+|S|<H$ in $t$.

To compute the product modulo $t^H$, pad the lifted coefficients to length $H$ and use the second identification.
Evaluation at powers of the primitive $m_{\nu}$-th roots on all axes is an algebra isomorphism from the resulting quotient to $W_S$ copies of $J_H$.
The defining relations vanish under evaluation, and the tensor Fourier matrix is invertible over $E$ and hence over $J_H$.
Transform both inputs, multiply at each point and apply the inverse transform.
Undo the second identification.
The degree bound shows that the representatives of these coefficients of degree less than $H$ are exactly the coefficient polynomials of the product in $\mathcal A$.
Substitute $t=1+z$ in these polynomials, truncate modulo $z^r$ and apply the first identification.
This gives the product in $T_S$, using only the stated shifts and scalings besides the transforms and pointwise products.
For $S=\varnothing$ the tensor transforms are identities.
\end{proof}

\section{Triangular batches for sparse matrices}\label{sec:triangular_batches_for_sparse_matrices}

\subsection{The logarithmic dependence on sparsity}

\begin{theorem}\label{thm:triangular_sparse_matrix_cost}
For $x,y\in\mathbf F_2^k$, the unnormalized Walsh matrix has entries $(D_2^{\otimes k})_{x,y}=(-1)^{x\cdot y}$. Put
\[
 \Xi(k):=\sup_K 2^{-k}C_K(D_2^{\otimes k}),\qquad
 \Psi(k):=\max_{1\leq i\leq k} \Xi(i)/\sqrt i,
\]
where the supremum is over fields of characteristic zero.
Put $\operatorname{tow}_0(x):=x$ and $\operatorname{tow}_{j+1}(x):=2^{\operatorname{tow}_j(x)}$ for $j\geq0$.
Over any such field, every $N$ by $N$ matrix having at most $\sigma\geq1$ nonzero entries per row and column admits a triangular batch as in Lemma~\ref{lem:composition_of_triangular_batches} with
\[
 O(\ell_\sigma \Psi(\lceil C \ell_\sigma^2\rceil))\quad\text{gates per entry},\qquad
 \ell_\sigma:=\lceil\log(2\sigma)\rceil,
\]
on at most $\operatorname{tow}_{d_0}((\log(2N))^{C})$ copies for absolute $d_0,C$.
\end{theorem}
\begin{proof}
By rounding down and decreasing $\sigma$ to $N$ if necessary, take $\sigma$ integral with $1\leq \sigma\leq N$.
We induct on $\ell_\sigma$, with direct evaluation for bounded $\ell_\sigma$.
Take $\nu:=2\lceil\log(\sigma^2)\rceil$, so $\nu\leq 4\ell_\sigma$ and $2^{\nu/2}$ is the dimension of the cube in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}.
For large $\ell_\sigma$ use Lemma~\ref{lem:sparse_binary_parity_checks} and choose a subspace of dimension $\nu/2$ in $\ker B$, possible by the row count of the check matrix $B$.
The cube construction in Lemma~\ref{lem:routing_bit_flips_through_matched_paths} uses the action at a specified initial state only to define a function on a finite group.
Lemma~\ref{lem:encoding_bit_flips_with_counters} reads the action from arbitrary group elements, and Lemma~\ref{lem:removing_counter_permutations_by_triangular_batches} removes the resulting counter motion on the diagonal.
Combine Lemmas~\ref{lem:triangular_sparse_maps_from_cube_flips}, \ref{lem:routing_bit_flips_through_matched_paths} and \ref{lem:color_translations_on_matched_paths}.
This costs $O(1)$ per entry besides a bounded number of Walsh and sparse calls with total relative volumes bounded by an absolute constant $C_4$.
The Walsh widths are at most $C_5\eta \ell_\sigma^2$ and the new logarithmic sparsities are at most $C_6\ell_\sigma/\eta$, with all three constants independent of $\eta$.
Choose $\eta$ fixed with $C_6/\eta<1$ and $C_4 C_6/\eta\leq1/2$, then $C\geq C_5\eta$.
The Walsh calls cost $O(\ell_\sigma \Psi(\lceil C \ell_\sigma^2\rceil))$ per entry by definition.
If the induction bound on smaller sparsities has constant $C_7$, the total cost from sparse calls is at most
$C_7 \ell_\sigma \Psi(\lceil C \ell_\sigma^2\rceil)/2$ by monotonicity.
Choose $C_7$ large enough to absorb the other work and the direct circuits for bounded $\ell_\sigma$.

For the copy count, use the same implementation of the cube at every site reduction for a given sparsity bound.
In the cube computation take a fresh factor for each of the bounded number of sparse calls of Lemma~\ref{lem:color_translations_on_matched_paths}, using their full direct sums as single matrices.
Put these factors before all the current indices in the verification order by Lemma~\ref{lem:composition_of_triangular_batches}.
The sparse calls inside a cube do not involve the original $N$-valued data coordinates of the site construction.
Their dimensions are bounded by $\operatorname{tow}_{a'}((1+\ell_\sigma)^{a'})$ for a fixed $a'$, from the register bound, $O(\nu^2+\Lambda\eta^2\nu)$ slot and color bits, $2^\nu$ or fewer data bits, and the additional bits in Lemma~\ref{lem:color_translations_on_matched_paths}.
This same bound applies at every later cube, since each reduces its own sparsity parameter.
Including the site copies of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} increases this bound by at most a fixed tower height, since $\sigma\leq N$ on the first call and all later sizes satisfy the preceding bound.
The recursion has bounded branching and depth $O(1+\log \ell_\sigma)$.
Multiplying the bounds over its polynomially many nodes gives the stated copy count after increasing the absolute constants.
\end{proof}

\subsection{Triangular batches}

\begin{lemma}\label{lem:composition_of_triangular_batches}
A triangular batch for a matrix $A$ on $\ell_{\mathrm{tri}}$ copies is a linear map that, in some ordered basis of the copy space, is block lower triangular with every diagonal block equal to $A$.
Its cost per entry counts all gates divided by the number of input coordinates including copies.
The same copy space and basis can be reused in any number of compositions.
For computations on different copy spaces their tensor product with lexicographic order suffices, with unchanged costs per entry.
In particular exact computations on extra occupied coordinates, meaning arbitrary independent inputs on which the net action is the identity, are allowed on the diagonal.
\end{lemma}
\begin{proof}
The diagonal blocks of a block lower triangular product multiply in the prescribed order.
Extend a computation to unused copy factors by the identity, running the circuit for each setting of those factors.
The resulting diagonal blocks have the required value and an off-diagonal block can only increase the affected label.
The basis on each factor is used only for verification.
\end{proof}

\subsection{An isolated family of paths}

\begin{lemma}\label{lem:path_isolate}
For a sufficiently large integer $\nu$, arrange $\nu^2$ slots in $\nu$ rows of $\nu$ slots and give each slot two bits.
A path $\pi$ chooses one slot per row.
Partition the rows as equally as possible into $b:=\lfloor \nu^{1/3}/2\rfloor$ blocks.
For every nonempty set of at most three blocks and every choice of one slot per row of their union, introduce one binary coordinate called a color, incident to precisely these slots.
Write $C_\pi$ for the set of colors specified by the restrictions of $\pi$ to these unions.
Let $D$ be the total number of colors and $p:=|C_\pi|$, independent of $\pi$.
Then
\[
 p\leq \nu/8,\qquad D\leq 2^{O(\nu^{2/3}\log \nu)} .
\]

A full move for $\pi$ changes the letters $00$ in its slots to $11$ and the colors of $C_\pi$ from zero to one, leaving everything else unchanged.
There is a family $\mathcal P$ of at most $4^\nu 2^p$ paths and a matching of full moves covering at least $c/\nu^2$ of all slot and color addresses on each side, for an absolute $c>0$.
Every matched source admits exactly one full move in $\mathcal P$ and every matched target has exactly one full predecessor.
All matched sources have the same number of one bits in the slots.
\end{lemma}
\begin{proof}
We have $p=\sum_{j=1}^3\binom bj\leq b^3$ and $D\leq p \nu^{3\lceil \nu/b\rceil}$.
For paths $\pi,\pi'$ let $u$ count their common slots and $v$ their common whole blocks.
The number of common colors satisfies
\[
 |C_\pi\cap C_{\pi'}|=\sum_{j=1}^3\binom vj\leq b^2v\leq u ,
\]
since each common block contributes at least $\lfloor \nu/b\rfloor\geq b^2$ common slots.

Take $M:=\lfloor c_0 4^\nu 2^p\rfloor$ independent uniform paths for an absolute small $c_0>0$.
For a uniform source the probability of a full move along a fixed sampled $\pi$ is $\theta:=4^{-\nu}2^{-p}$.
Given this event, the remaining bits are uniform and independent, at both the source and the resulting target.
A fixed other path $\pi'$ can act from this source, or backwards from the target, with probability at most
\[
 2\cdot 4^{-(\nu-u)}2^{-(p-|C_\pi\cap C_{\pi'}|)}
 \leq 2\theta 8^u .
\]
For a fresh sampled path $\pi'$, $u$ has the binomial distribution with $\nu$ trials and probability $1/\nu$.
Thus $\E[8^u]=(1+7/\nu)^\nu\leq e^7$.
A union bound gives probability at most $2M\theta e^7\leq1/2$ of any conflict, including repeated samples, conditional on the specified move.
Summing over samples gives an expected fraction at least $M\theta/2$ of sources with moves isolated at both ends, since such moves are disjoint on either side.
Fix a realization attaining at least this fraction and discard duplicate paths.
Retaining the most frequent of the $2\nu^2+1$ possible source weights gives the matching.
\end{proof}

\subsection{The middle operator}

\begin{lemma}\label{lem:path_middle}
Use the notation of Lemma~\ref{lem:path_isolate}.
Write $s$ for the word of slot letters and $\chi_\pi(s)$ for the indicator that every slot of $\pi$ carries either $01$ or $10$.
For a color $i$ write $\partial_i^+$ for the rise $e_1e_0^{\mathsf T}$ and $\varepsilon_i$ for the sign $\operatorname{diag}(1,-1)$ on that bit.
In characteristic zero, let $B$ be one plus the cost per entry of applying ordinary cube adjacency on the $D$ color bits to $2^l$ independent copies.
The map
\[
 L(s):=\sum_{\pi\in\mathcal P}\chi_\pi(s)\prod_{i\in C_\pi}\partial_i^+
\]
acting on colors and fixing $s$ has cost $O(pB)$ per entry with $l$ additional copy bits.
\end{lemma}
\begin{proof}
Put $Y:=\sum_{i=1}^D \partial_i^+$, $F(s):=\sum_\pi\chi_\pi(s)\prod_{i\in C_\pi}\varepsilon_i$ and $\operatorname{comm}_X(M):=XM-MX$.
The fixed diagonal $F(s)$ can be applied at constant cost per entry, since its entries are prescribed scalars.
We have
\[
 \operatorname{comm}_Y^p(F(s))=2^p p! L(s).
\]
Indeed the individual commutators commute, $\operatorname{comm}_{\partial_i^+}(\varepsilon_i)=2\partial_i^+$, and a second commutator at that index gives zero.
Every surviving term therefore uses each of the $p$ colors exactly once, in any order.
Expanding the left side gives
\[
 \sum_{j=0}^p(-1)^j\binom pj Y^{p-j}F(s)Y^j.
\]
Let $\mathcal Q$ be ordinary adjacency and $J$ the diagonal counting one bits.
The difference of the endpoint weights is one on a rise and minus one on a fall, so $Y=(\mathcal Q+\operatorname{comm}_J(\mathcal Q))/2$ costs $O(B)$ per entry.
On input $z_0$ start with $w_0:=F(s)z_0$ and set
\[
 z_j:=Yz_{j-1},\qquad
 w_j:=Yw_{j-1}+(-1)^j\binom pj F(s)z_j
 \quad(1\leq j\leq p).
\]
Expanding the recurrence gives precisely the displayed sum applied to $z_0$ at $j=p$.
Division by $2^p p!$ is valid in characteristic zero and the $2p$ applications of $Y$ use the same independent copies throughout.
\end{proof}

\subsection{Writing an address and undoing the auxiliary changes}

\begin{lemma}\label{lem:path_actions}
Use the notation of Lemma~\ref{lem:path_isolate}.
Write $S_v$ for translation by $v$ on binary words and $e_h$ for the unit vector at $h$. Let $x$ be the data bits indexed by $h\in\{0,1\}^\nu$, with flips $S_{e_h}$.
For each path $\pi'\in\mathcal P$ give a separate $\nu$-bit register $y_{\pi'}$ with bit flips $W_{\pi',i}$ for rows $i$.
Let $V_{\pi'}$ flip $x_{y_{\pi'}}$ and put $D_{\pi',i}:=V_{\pi'} W_{\pi',i} V_{\pi'}$.
At fixed colors $c$ define an operation $U_v(c)$ for slot $v$ in row $i$.
For every $\pi'$ containing $v$ take the factor
\[
 \begin{cases}
 W_{\pi',i} &\text{if all colors in $C_{\pi'}$ incident to $v$ are zero},\\
 D_{\pi',i} &\text{if all these colors are one},\\
 I &\text{otherwise}.
 \end{cases}
\]
Let $U_v(c)$ be their product.
For fixed $c$ these are commuting permutation involutions.
For a slot word $s$, set $U(s,c):=\prod_{v:s_v=10}U_v(c)$.

Suppose $c$ is zero on $C_\pi$ and $c'$ is obtained by changing precisely these colors to one.
Then $U(s,c')^{-1}U(s,c)$ depends on $s$ only through $\pi$'s slots.
If every such slot has letter $01$ or $10$, put $h_i:={\bf1}_{s_v=10}$ at the slot of $\pi$ in row $i$.
For fixed $\pi,c$ the product has the form
\[
 S_{e_{y_\pi}} S_{e_{y_\pi\oplus h}} T_h ,
\]
where the $T_h$ are commuting permutation involutions, independent of $x,y_\pi$ in their choice of flips.
They fix $y_\pi$, commute with every data flip, and after one common permutation of coordinates act only on the $y_{\pi'}$ with $\pi'\ne \pi$.
\end{lemma}
\begin{proof}
In a single path $\pi'$ any two slots share an incident color of $C_{\pi'}$, using the union of their row blocks.
They therefore cannot contribute opposite types at the same $c$.
All writes $W_{\pi',i}$ commute and all erasures $D_{\pi',i}$ commute by common conjugation.
Operations for distinct registers commute even when their data bits overlap, since they translate the data and their controls use only their own registers.
This proves the first assertion.

Every changed color is incident only to slots of $\pi$.
Factors at other slots are identical in the two products.
They cancel by moving them to the adjoining ends within their respective products, using the commutation just proved.

For $\pi'\ne \pi$ choose a row in which the paths differ.
Any two slots of $\pi\cap \pi'$, allowing repetition, share a color in $C_{\pi'}$ specified by their row blocks together with the block of the differing row.
This color is absent from $C_\pi$, so its value is unchanged.
Consequently among these common slots, even across the two color settings, there cannot be both a write and an erasure on $y_{\pi'}$.
All remaining factors for this register are of one type, fixed independently of $h$.
For registers of erasure type conjugate by $V_{\pi'}$ to make them writes.
These conjugations commute with one another and with all operations at other registers.
Their product is the required common permutation.
In particular the residual operations $T_h$ form a commuting family of involutions.

Finally on $y_\pi$ the first product to act writes $h$, and the second erases by conjugating this same translation by $V_\pi$.
On initial register value $y_\pi$ the two applications of $V_\pi$ flip data bits at $y_\pi\oplus h$ and $y_\pi$.
The register itself is restored, proving the formula.
\end{proof}

\begin{lemma}\label{lem:path_route}
Let $\Sigma$ be subset summation on the $2\nu^2$ slot bits, with $\Sigma_{s',s}={\bf1}_{s\subseteq s'}$ after identifying strings with their sets of ones.
With $U$ controlled by $s,c$ as in Lemma~\ref{lem:path_actions} and $L$ as in Lemma~\ref{lem:path_middle}, the map
\[
 \Sigma U^{-1} L U \Sigma^{-1}
\]
restricted from the matched sources of Lemma~\ref{lem:path_isolate} to the matched targets realizes an independent sum $\sum_h S_{e_h}$ for each matched pair and each address register setting, up to input and output permutations and signs.
\end{lemma}
\begin{proof}
Fix a source $(s,c)$ and a target $(s',c')$ in these sets.
Consider the term of $L$ for $\pi$.
It requires zero to one on $C_\pi$ and no other color changes.
For this term sum over intermediate words $\omega$ with $s\subseteq \omega\subseteq s'$.
Write $\#_1(z)$ for the Hamming weight of a binary word $z$. The scalar from $\Sigma^{-1}$ is $(-1)^{\#_1(\omega)-\#_1(s)}$ by the two by two inverse on each bit.
Apart from this sign the summand is
\[
 \chi_\pi(\omega) U(\omega,c')^{-1}U(\omega,c).
\]
By Lemma~\ref{lem:path_actions} it is independent of letters outside $\pi$.
Thus a changed bit outside $\pi$ gives cancellation by summing its two possible intermediate values.
All surviving changes are in $\pi$.
The target weight exceeds the source weight by $2\nu$, so all $2\nu$ bits there must change from zero to one.
By isolation the source and target must be matched to each other and there is just one possible path.

There are now exactly $2^\nu$ allowed intermediate words, one per $h$, all with sign $(-1)^\nu$.
Conjugate away the erasure types as in Lemma~\ref{lem:path_actions} and remove the sign and the common factor $S_{e_{y_\pi}}$ on the output.
On a fixed slice $y_\pi=a$ the result is
\[
 \sum_h S_{e_{a\oplus h}} \widetilde T_h ,
\]
where the $\widetilde T_h$ translate only the other registers and commute.
On the slice of data value $x$, apply the translation $\prod_h\widetilde T_h^{x_{a\oplus h}}$ to those registers.
This controlled permutation is its own inverse and conjugates $S_{e_{a\oplus h}}$ to $S_{e_{a\oplus h}}\widetilde T_h$.
Applying it on both sides removes all residual translations.
Since $h\mapsto a\oplus h$ is a bijection, every slice gives precisely the required sum.
All permutations used in this argument are defined separately on disjoint source and target fibers by the matching.
\end{proof}

\subsection{Sharing products of Walsh multipliers}

\begin{lemma}\label{lem:multilinear_polynomial_for_sign_products}
Work in characteristic zero.
For $\kappa\geq1$ use commuting variables $z_{sj}$ in $2\kappa$ rows and $\kappa$ columns.
There is a multilinear polynomial $P$ with at most $2^{4\kappa}$ monomials, using at most one variable in each row and an odd number in each column in every monomial.
For $q_j\in\{-1,1\}$ we have
\[
 P((q_j(1-e_{sj}))_{s,j})=
 (\prod_{j=1}^\kappa q_j)
 (1+\sum_\alpha \tau_\alpha\prod_{(s,j)\in S_\alpha}e_{sj}),
 \qquad |S_\alpha|>\kappa/2 .
\]
There are at most $2^{6\kappa}$ terms in the sum and no two entries of $S_\alpha$ lie in the same row.
The substitution also holds for matrices when entries belonging to distinct rows commute.
\end{lemma}
\begin{proof}
For the first remaining column let $\mu_u$ be the multilinear polynomial on the first $u$ remaining rows giving majority on signs, with value zero at a tie.
Such a polynomial is obtained by interpolation at the two signs in each variable.
Take $\mu_0:=0$.
Negating all the signs negates the majority, so every monomial of $\mu_u$ has odd degree.
Sum over $u$ from one to the number of remaining rows the product of $\mu_u-\mu_{u-1}$ and the same construction on the later rows and remaining columns.
Use one for an empty set of columns and zero if rows run out first.
This gives the claimed row and column conditions.
For a complete term, the last rows of the successive prefixes form an increasing sequence drawn from $2\kappa$ rows.
There are at most $2^{2\kappa}$ choices, and the product of the numbers of monomials in the chosen differences is at most $2^{2\kappa}$.

For $t$ remaining rows and $a$ remaining columns this construction gives the product of the correct signs if at most $h$ rows contain incorrect signs and $t\geq a+2h$.
Induct on $a$, the assertion being immediate for $a=0$.
If the majority changes at row $u$, the balance after $u$ votes must be zero or one in absolute value.
Thus the first $u$ rows contain at least $\lfloor u/2\rfloor$ incorrect votes.
At least $a-1+2(h-h')$ rows remain when the prefix contains $h'$ bad rows.
Every nonzero difference therefore multiplies the product of the remaining correct signs by induction.
The differences telescope to the final majority, which is the correct sign since $t>2h$.

In the substituted polynomial all the $q_j$ factor out by oddness.
Setting at most $\lfloor \kappa/2\rfloor$ variables $e_{sj}$ to two and the rest to zero gives one after this factor is removed.
By multilinearity the coefficient on each nonempty set of that size or smaller vanishes, by taking successive differences on its subsets.
Expansion costs a factor at most $2^{2\kappa}$ in the term count.
The resulting identity uses no products within a row and hence applies to the stated matrices.
\end{proof}

\begin{lemma}\label{lem:ternary_digit_for_walsh_phases}
Work in characteristic zero.
Fix a positive integer $\ell$ and put $d:=3^\ell$, $r:=2^\ell$ and $\delta:=r/d$.
On a digit with $d$ values and a row of $d$ cells holding $\beta$ bits each, let $\lambda,\mu$ be binary linear functions of a data frequency, both of length $\beta$.
For the phase indexed by $j$, put $q_j:=(D_2^{\otimes\beta})_{\lambda,\mu}=(-1)^{\lambda\cdot\mu}$.
There is a matrix $\mathcal B=q_j(I-\mathcal R)$ with the following properties.
\begin{enumerate}
\item The diagonal digit blocks of $\mathcal B$ vanish. Each nonzero off-diagonal block is a scalar times $\mathcal H_{uv}:=q_j\mathcal S_u^{-1}\mathcal S_v$ for two cell operators $\mathcal S_u,\mathcal S_v$.
\item There are fixed scalar matrices $P,Q$ of sizes $d$ by $r$ and $r$ by $d$ with
\[
 \mathcal R=\operatorname{diag}(\mathcal S_u^{-1})(P\otimes I)(Q\otimes I)\operatorname{diag}(\mathcal S_v).
\]
\item Each $\mathcal S_u^{\pm1}$ or occurring $\mathcal H_{uv}$ is a permutation in the original data coordinates after a Walsh change on one direction of the cells, using $\beta$ bits.
The direction depends only on the indicated indices. For a fixed occurring pair,
$\mathcal S_u \mathcal H_{uv} \mathcal S_v^{-1}=q_jI$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take a permutation matrix $\rho$ of a three-cycle and $B:=(I-\rho)^{\otimes\ell}$.
It has rank $r$, diagonal one and no two opposite nonzero off-diagonal entries, by inspecting a coordinate where the indices differ.
Factor $B=PQ$ through its rank.
Choose a skew-symmetric integer matrix $\mathcal K$ with $\mathcal K_{uv}=1$ when $u\ne v$ and $B_{uv}\ne0$, and reduce its entries modulo two for operations on the cells.
For a cell string $w=(w_1,\ldots,w_d)$ define
\[
 \mathcal S_u e_w:=(-1)^{\lambda\cdot(\mathcal K w)_u} e_{w\oplus e_u \mu}.
\]
Here $e_u \mu$ has $\mu$ only in cell $u$ and $\oplus$ denotes vector addition over $\mathbf F_2$.
The sign is unchanged by the shift since $\mathcal K_{uu}=0$, so $\mathcal S_u^{-1}=\mathcal S_u$.
Define $\mathcal R$ by the displayed factorization.
Its $(u,v)$ block is $B_{uv}\mathcal S_u^{-1}\mathcal S_v$, giving the first assertion.

For an occurring pair $u\ne v$ we have
\[
 \mathcal H_{uv}e_w=(-1)^{\lambda\cdot((\mathcal K w)_u\oplus (\mathcal K w)_v)} e_{w\oplus (e_u\oplus e_v)\mu}.
\]
Indeed the shift in $\mathcal S_v$ gives an extra factor $(-1)^{\lambda\cdot\mu}$ in $\mathcal S_u^{-1}$, canceling $q_j$.
The remaining sign is invariant along the indicated direction since $\mathcal K_{uv}+\mathcal K_{vu}=0$.
For either operation extend its direction to a binary basis of the $d$ cells, identically in every bit position.
A Walsh change on the first cell in that basis makes the shift a sign $(-1)^{\xi\cdot \mu}$ at its new coordinate $\xi$.
Together with the invariant sign this is a character of the data frequency.
It therefore acts as a data translation in the original coordinates, controlled by the cells.
The last identity follows by cancellation.
\end{proof}

\begin{lemma}\label{lem:matching_paths_with_marker_pairs}
Use $2\kappa$ slots, each containing $2\kappa$ rows, and give every row two marker bits.
A path chooses one row in each slot and changes the marker pairs on its chosen rows from $00$ to $11$, fixing all others.
There is a family of at most $2^{4\kappa}$ paths with a matching of these moves covering an absolute positive fraction of the marker addresses.
Each matched source and target admits only its matched move, in the forward and backward directions respectively.
\end{lemma}
\begin{proof}
Put $\theta:=4^{-2\kappa}$ and choose $\lfloor c/\theta\rfloor$ independent uniform paths, for a sufficiently small absolute $c>0$.
For a uniform source a specified path acts with probability $\theta$.
Conditional on this event the other marker pairs remain uniform at source and target.
A second path sharing $u$ rows has probability at most $2\theta 4^u$ of acting at that source or backwards at that target.
Since $\E[4^u]=(1+3/(2\kappa))^{2\kappa}\leq e^3$, the union bound gives conditional conflict probability at most $2ce^3\leq1/2$.
Moves without conflicts are disjoint at both ends, even if the sampling allowed repetitions.
For $\theta\leq c/2$ their expected fraction is at least $c/4$, so fix such a realization and delete duplicate paths.
For $\theta>c/2$ use a single path.
\end{proof}

\begin{lemma}\label{lem:grouped_walsh_operations_with_marker_rises}
Work in characteristic zero.
Give each of the $4\kappa^2$ rows of Lemma~\ref{lem:matching_paths_with_marker_pairs} the cells and digit of Lemma~\ref{lem:ternary_digit_for_walsh_phases} with fixed $\ell$.
Put $u:=4\kappa^2 \beta$.
Consider a sum of at most $2^{O(\kappa)}$ terms.
Each term uses at most one $\mathcal S_{u'}^{\pm1}$ or $\mathcal H_{u'v'}$ in each row, with arbitrary binary linear lists for that occurrence.
Attach a rise $e_1e_0^{\mathsf T}$ of a specified marker bit in each used row, choosing the same bit there throughout the sum.
A term may also have a single matrix on digits and separate control coordinates having row and column sparsity $2^{O(\kappa)}$, and further marker rises on bits distinct from those already used in that term.

This sum can be applied with a bounded number of Walsh transforms on $u$ bits and maps of row and column sparsity $2^{O(\kappa)}$, using $2^{O(\kappa)}$ additional occupied bits.
The Walsh transforms act only on cells.
Before cancellations every resulting word contains the specified digit and control factor just once, with a possibly different term chosen for other factors.
All factors preserve the data frequencies.
\end{lemma}
\begin{proof}
First consider two indexed families $A_i,B_i$ with $A_i B_j=B_j A_i$ for every $i,j$.
On independent occupied bits take $\theta_i:=(\prod_{j<i}\varepsilon_j)S_{e_i}$, with $\varepsilon_j$ the sign and $S_{e_i}$ the flip.
These permutations with signs square to the identity and anticommute for distinct indices, because exactly one flip crosses the sign of its own bit.
Put $X\circ Y:=(XY+YX)/2$. Then
\[
 \sum_i A_i B_i=X\circ Y,\qquad
 X:=\sum_i\theta_i A_i,\qquad Y:=\sum_i\theta_i B_i.
\]
The two orders cancel every unequal pair, irrespective of the initial marker values.

Group the cell factors of a term by their directions in Lemma~\ref{lem:ternary_digit_for_walsh_phases}, allowing identity factors for missing directions.
Keep the digit and control matrix with its additional rises as one more group.
Factors in distinct groups commute even for different terms.
For two cell groups, operations on different rows commute at fixed data frequency.
A collision at a row gives zero in both orders by the common marker rise.
The other group acts on separate coordinates except for marker rises, which commute with one another.
Apply the displayed identity recursively to split the list of groups in two, retaining the same term index in each half.
When a half carries a factor $\theta_i$ from the preceding split, assign it to just one of its groups.
The other groups do not act on that new register, so the next split has the required commutations.
Use fresh bits at each split.
There are only a bounded number of groups and the resulting expression has a bounded number of sums and products.

For a group of one direction, make the Walsh change of Lemma~\ref{lem:ternary_digit_for_walsh_phases} on that direction in all $4\kappa^2$ rows at once.
Its width is $u$.
In this basis each term is a partial permutation with a scalar and signs.
The whole sum has the claimed sparsity.
Undo the change using a second Walsh transform and scaling.
The sum for the other group already has the claimed sparsity.
These operations preserve the data frequencies, and the product construction uses the digit and control group once on every branch.
\end{proof}

\begin{lemma}\label{lem:packing_products_of_walsh_signs}
Work in characteristic zero.
Suppose $\kappa,\beta\geq1$ and there are at most $2^\kappa$ control matrices $A_i$, each having row and column sparsity $2^{O(\kappa)}$.
For each $i$ let
\[
 q_{ij}:=(-1)^{\lambda_{ij}\cdot \mu_{ij}},\qquad z_i:=\prod_{j=1}^\kappa q_{ij},
\]
where each of the two lists has length $\beta$ and is a binary linear function of the data frequency.
Take the paths of Lemma~\ref{lem:matching_paths_with_marker_pairs}.
For a path $a$ and a set $S$ of pairs $(s,j)$ in distinct slots with $|S|>\kappa/2$, use the operator $\mathcal R_{i,a,s,j}$ of Lemma~\ref{lem:ternary_digit_for_walsh_phases} on the row of $a$ in slot $s$, with the lists for $q_{ij}$.
Write $G_a$ for the path's marker move.
For each $i,a$ use a list of at most $2^{6\kappa}$ such sets.
For sufficiently large fixed $\ell$, the sum
\[
 \sum_{i,a,S} c_{i,a,S} G_a A_i z_i \prod_{(s,j)\in S} \mathcal R_{i,a,s,j}
\]
with arbitrary scalars $c_{i,a,S}$ has the implementation and cost of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, with one occurrence of an $A_i$ on each branch.
\end{lemma}
\begin{proof}
Let $m_0:=4\kappa^2$ and keep the complete set of $d^{m_0}$ digit strings as the common intermediate space.
For each triple $(i,a,S)$ the rank factorizations of its $\mathcal R$ factors use a tuple of $|S|$ indices of size $r$ and $m_0-|S|$ indices of size $d$.
Assign these tuples injectively to disjoint sets of digit strings for the different triples.
This is possible since their total cardinality is at most
\[
 2^{11\kappa}\delta^{\kappa/2}d^{m_0}\leq d^{m_0}
\]
by choosing $2^{11}\sqrt{\delta}\leq1$.
The assignment records the triple, including the identity of its path, without an extra copy of the original digits.

First compress into those labels.
For each triple and each assignment of incoming digit values $v_s$ on the selected rows in $S$, apply the cell operations $\mathcal S_{v_s}$ with the first marker rises there.
A separate digit matrix restricts these digits to the prescribed values, applies the corresponding columns of $Q$ from Lemma~\ref{lem:ternary_digit_for_walsh_phases}, and places the resulting tuple in the assigned labels.
It carries $c_{i,a,S} A_i$ and the first rises on the remaining rows of the path.
It acts identically on the cells.
This matrix has row and column sparsity $2^{O(\kappa)}$, since at most $2\kappa$ digits change before the injection.
The number of assignments per triple is at most $d^{2\kappa}$.
Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} therefore applies to the entire compression as one sum.

On the assigned labels apply $z_i$.
Use the first $\kappa$ slots of the recorded path, one for each $j$, and a fixed occurring pair $u,v'$ from Lemma~\ref{lem:ternary_digit_for_walsh_phases}.
Perform $\mathcal S_{v'}^{-1}$, $\mathcal H_{uv'}$, $\mathcal S_u$ in that order with the appropriate lists in each of these rows.
Each of the three stages has just one direction.
Make its change on all rows at once, perform the permutation controlled by the label, and undo the change.
On unused labels take identities.
The resulting action on each assigned label is exactly $z_i I$ on the cells.

Finally expand the labels by the matrices $P$ and the $\mathcal S_u^{-1}$ of Lemma~\ref{lem:ternary_digit_for_walsh_phases}, summing over prescribed outgoing digits in the same way as in compression.
This time use the second marker rises, with no control action.
The two sets of rises together give $G_a$.
Disjointness of the assigned labels prevents any mixing of the triples at the middle step.
This proves the formula and all assertions about the factors.
\end{proof}

\begin{lemma}\label{lem:shared_computation_of_walsh_multipliers}
Work in characteristic zero.
For $\kappa,\beta\geq1$ and the control matrices and signs of Lemma~\ref{lem:packing_products_of_walsh_signs}, the operator with action at each data frequency given by
\[
 L:=\sum_i A_i z_i
\]
can be applied on independent copies using $O(u+2^{O(\kappa)})$ occupied bits, with $u:=4\kappa^2 \beta$.
There are a bounded number of calls to Walsh transforms of width $u$ and to maps with at most $2^{O(\kappa)}$ nonzeros in each row and column.
The total volume of the calls is at most an absolute constant times the volume of the inputs, and the other work costs $O(1)$ gates per entry.
These bounds use an absolute exponent in the input sparsity bound.
A product with fewer than $\kappa$ signs is allowed by padding with ones.

Replacing calls by lower triangular implementations on a further copy index with the same map on each diagonal block gives such an implementation of $L$.
Each Walsh implementation is repeated identically on all its complementary coordinates.
If only the Walsh calls use this relaxation, the resulting operator preserves data frequencies and has, at each frequency, the form $\sum_i A_i\otimes B_i$, with $B_i$ acting only on copy coordinates.
With the sparse maps still exact, restriction to specified input and output control sets gives the restriction of this same operator, including its strictly lower blocks, with the volume bound scaled by the larger of the two retained fractions for square control matrices.
If sparse calls also use the triangular relaxation, the conclusion about the operator is limited to triangularity and the prescribed diagonal blocks.
\end{lemma}
\begin{proof}
Give the markers, digits and cells of Lemmas~\ref{lem:matching_paths_with_marker_pairs} and~\ref{lem:ternary_digit_for_walsh_phases} arbitrary occupied values.
For a path $a$ and control term $i$ substitute the matrix $\mathcal B$ of Lemma~\ref{lem:ternary_digit_for_walsh_phases} for variable $z_{sj}$ in Lemma~\ref{lem:multilinear_polynomial_for_sign_products}, on the row of $a$ in slot $s$ with the sign $q_{ij}$.
Distinct slots commute at fixed frequency.
Multiply the resulting polynomial by $G_a A_i$ and sum over $a,i$.

Expand each monomial into digit matrix units on its used rows.
For each nonzero block the cell operation is $\mathcal H_{u'v'}$ up to a scalar, with the direction determined by the two prescribed digits.
Attach the first marker rise to this operation.
Use the other rises of $G_a$, all digit matrix units, the scalar and $A_i$ as the separate control and digit factor.
The number of terms is at most $2^{4\kappa}2^\kappa2^{4\kappa}d^{4\kappa}=2^{O(\kappa)}$.
Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} computes their sum.
By Lemma~\ref{lem:multilinear_polynomial_for_sign_products}, subtracting the correction of Lemma~\ref{lem:packing_products_of_walsh_signs} leaves
\[
 \sum_a G_a L
\]
with identity action on the cells and digits.

Restrict to the matched sources and targets of Lemma~\ref{lem:matching_paths_with_marker_pairs}.
The matching and the absence of other moves there give an independent copy of $L$ for each selected source.
Use a single binary encoding of the complete digit tuple with $\lceil4\kappa^2\log d\rceil$ bits, filling unused positions with zeros when needed.
This costs less than a factor two in volume.
Together with the constant fraction in the matching it allows a bounded number of batches to serve all input copies, with zeros in the last unfilled positions.
The cells take $du$ bits, the markers and digits take $O(\kappa^2)$ bits, and Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} needs at most $2^{O(\kappa)}$ further bits.
All assignments and selections are independent of the data and controls.
This gives the claimed volume and work.

Diagonal blocks of triangular implementations compose by the usual sum and product rules.
For independent triangular indices use the lexicographic order on their product.
When the sparse operations are exact, all remaining changes of basis act on cells and copy coordinates alone, and the data operations between them are translations.
Every branch in the expansion contains just one control action $A_i$.
This proves the asserted form even in blocks strictly below the diagonal.
For the restriction claim keep the sparse maps exact and expand the bounded number of branches, retaining each sparse sum as a single call.
Since the other factors act identically on every control coordinate, the input and output restrictions pass through them to the unique control action in each branch.
In a branch perform all operations before its control action on the specified inputs only, and those after it on the specified outputs only.
At the control action itself use the rectangular restriction of the sparse matrix, padding the smaller side with zeros.
This gives the volume bound and keeps the same copy implementations.
\end{proof}

\begin{lemma}\label{lem:sum_of_walsh_conjugates}
Work in characteristic zero.
On disjoint sets of $p_i\leq 2\kappa \beta$ bits take local diagonal matrices $\Lambda_i$, one on each set, where the number of sets is at most $2^\kappa$.
The sum
\[
 \sum_i (D_2^{\otimes p_i})^{-1}\Lambda_i D_2^{\otimes p_i}
\]
has the call and volume bounds of Lemma~\ref{lem:shared_computation_of_walsh_multipliers}, also with triangular implementations.
\end{lemma}
\begin{proof}
Add a single occupied bit to each odd set, extending its diagonal by the identity there.
This does not affect the required operator and uses at most $2^\kappa$ occupied bits.
For an even size $2a$ and $j=(u,w)\in\mathbf F_2^a\times\mathbf F_2^a$, put $q_j:=(-1)^{u\cdot w}$ and $S:=\operatorname{diag}(q_j)$. Let $P$ exchange the halves.
Let $F$ be the Walsh multiplier with symbol $(q_j)_j$. We have
\[
 F[x,y]=2^{-a}q_{x\oplus y},\qquad F=2^{-a} S P D_2^{\otimes 2a}S .
\]
The first expression follows by summing the characters on one half first, and the second by expanding $q_{x\oplus y}$.
Thus
\[
 (D_2^{\otimes 2a})^{-1}\Lambda D_2^{\otimes 2a}=S F(P\Lambda P) F S ,
\]
since $P$ commutes with $S$ and $F$ and $S$ commutes with $\Lambda$.
Conjugate the whole sum by the product of the local $S$ matrices.
Write $F^{(i)}$ for this kernel on the $i$th set after padding, and put $Y:=\sum_i F^{(i)}$ and $\Lambda':=\sum_i P_i\Lambda_i P_i$.
Operators on different sets commute and $(F^{(i)})^2=I$, so the conjugated sum equals
\[
 \Lambda'-\tfrac12\operatorname{comm}_Y^2(\Lambda') .
\]
The diagonal is one fixed map and each $Y$ is an instance of Lemma~\ref{lem:shared_computation_of_walsh_multipliers}, splitting the paired lists into at most $\kappa$ pieces of length at most $\beta$.
This proves the bounds.
\end{proof}

\begin{lemma}\label{lem:exponential_correction_for_triangular_batches}
Work in characteristic zero.
Suppose the control matrices of Lemma~\ref{lem:shared_computation_of_walsh_multipliers} are indexed by a row and a local term, with distinct rows using disjoint control coordinates.
In each row every term includes the same rise of a private bit, or every term includes the same fall, and the other factors in that row leave the bit alone.
If the sparse maps are exact and the Walsh maps use a common triangular index of size $\ell_{\rm ord}$, let $\widetilde L$ be the resulting map and repeat $L$ on all copy coordinates.
Then
\[
 \operatorname{comm}_L(\widetilde L)=0,\qquad (L-\widetilde L)^{\ell_{\rm ord}}=0,\qquad
 e^L=e^{\widetilde L}\sum_{j=0}^{\ell_{\rm ord}-1}(L-\widetilde L)^j/j! .
\]
The polynomial may also be put on the left and takes $O(\ell_{\rm ord})$ unrestricted applications of $L,\widetilde L$ and $O(\ell_{\rm ord})$ other operations per entry.
\end{lemma}
\begin{proof}
At fixed data frequency the coefficients of $L$ are scalars and those of $\widetilde L$ act only on copy coordinates by Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
Products of two terms in the same row vanish in either order because of the repeated rise or fall.
Different rows use commuting controls.
This proves the commutation, and both exponentials are finite because a nonzero product uses each row at most once.
The difference is strictly triangular on $\ell_{\rm ord}$ blocks.
The finite exponential product rule gives the formula in both orders.
Computing successive powers on a vector and accumulating the scaled vectors proves the cost.
\end{proof}

\subsection{Sparse maps and sums of flips}

\begin{lemma}\label{lem:triangular_sparse_maps_from_cube_flips}
Let $\sigma\geq1$, $n:=2^{\lceil\log(\sigma^2)\rceil}$, and suppose a triangular batch for the sum of the $n$ single-bit flips costs $B$ per entry on $\ell_{\mathrm{tri}}$ copies.
Every matrix of side $N$ with at most $\sigma$ nonzeros in each row and column has a triangular batch costing $O(1+B)$ per entry.
The number of copies is at most $\ell_{\mathrm{tri}}(4N)^{O(\sigma)}2^{O(\sigma^2)}$.
For a fixed dimension and sparsity bound the copy space and its verification basis can be chosen independently of the matrix entries when a single cube batch is used.
\end{lemma}
\begin{proof}
Complete the support to a $\sigma$-regular bipartite multigraph by matching the outstanding degree units on the two sides.
A regular bipartite multigraph of positive degree has a perfect matching by counting edges from each subset of the left side and applying Hall's theorem.
Removing the matchings one at a time expresses the map as
$\sum_{\iota=1}^\sigma P_\iota D_\iota$, where $P_\iota$ are permutations and $D_\iota$ are diagonal, allowing zero weights for added edges.

Use $\sigma$ sites, each with an independent data coordinate of size $N$, a $\sigma$-bit word $\beta$ and a symbol $u$ in $V\cup\{\diamond\}$.
Here $V$ is a binary vector space of size $2^{\lceil\log(\sigma+1)\rceil}$, and the $\sigma$ labels $\iota$ are distinct nonzero elements.
On one site let $\mathcal Y$ be the sum of moves
\[
 (\beta,u)\longmapsto (\beta\oplus e_\iota,u\oplus \iota),\qquad \iota=1,\ldots,\sigma
\]
on $V$, extended by zero at $\diamond$.
Let $D$ apply $D_\iota$ at symbol $\iota$ and be zero elsewhere.
Let $\Omega$ apply $P_\iota$ at $\iota$, exchange $0$ with $\diamond$, and otherwise be the identity.
Put $\mathcal H:=\Omega^{-1}\mathcal Y \Omega$.
In the block from symbol $0$ to $\diamond$ of $\operatorname{comm}_{\mathcal H}(\operatorname{comm}_D(\mathcal Y))$, only $\mathcal H D\mathcal Y$ contributes.
Indeed $D$ kills the initial symbol and has zero output at $\diamond$, and $\mathcal H$ kills the initial symbol.
The second flip in $\mathcal H D\mathcal Y$ has to repeat the first label, so it restores $\beta$ and sends the symbol to $\diamond$, with data action $P_\iota D_\iota$.

Replace $\mathcal H,D,\mathcal Y$ by their respective sums over all sites.
Since operators on different sites commute, the double commutator is the sum of the single-site double commutators.
Restrict the input to exactly one zero and no $\diamond$ and retain the output with exactly one $\diamond$ and no zero.
Only the indicated site can change.
These addresses form a fraction
\[
 \frac{\sigma}{|V|+1}(1-2/(|V|+1))^{\sigma-1}
\]
of all addresses, bounded below by an absolute positive constant.
Thus all coordinates other than the chosen site's data coordinate represent copies.

The summed $D$ is diagonal and the summed $\mathcal H$ is conjugate to the summed $\mathcal Y$ by the product of the site permutations.
Fix the positions of $\diamond$ and the invariants $u\oplus\bigoplus_{\iota:\beta_\iota=1}\iota$ on the remaining sites.
In these coordinates the summed $\mathcal Y$ is cube adjacency on at most $\sigma^2$ bits, with the other bits fixed.
Use $n$ further occupied bits for padding when needed.
For a subset $S$ of the $n$ bits and $D_S$ the diagonal number of ones in $S$, the double commutator of $D_S$ with the sum of all flips keeps only the flips in $S$, since the squared difference of the two diagonal entries is its indicator.
Thus the same triangular batch suffices for all slices, with a bounded number of uses.
The claimed cost and size follow by Lemma~\ref{lem:composition_of_triangular_batches}.
\end{proof}

\subsection{A code with sparse conflicts}

\begin{lemma}\label{lem:sparse_binary_parity_checks}
For every sufficiently large even $\nu$ there is a binary parity-check matrix $B$ with $\nu$ columns and $r=\nu/2$ rows, column and row weights bounded by an absolute constant, and
\[
 \#_1(B z)\geq 2 \#_1(z)\qquad (\#_1(z)\leq \varepsilon_0 \nu)
\]
for an absolute $\varepsilon_0>0$.

Put $\tau:=\varepsilon_0/10$.
There is a symmetric relation $\sim$ of bounded degree on the $r$ checks, including equality, joining any two subsets each of size at least $\tau \nu$.
On the row indices $1,\ldots,\nu$ of a grid, declare $i,j$ in conflict when a check in the support of column $B_i$ is related to a check in the support of $B_j$.
This gives bounded degree including a loop at every index.
\end{lemma}
\begin{proof}
Independently take eight random permutations of the $\nu$ positions and in each permutation group consecutive pairs into the $r$ labeled checks.
Reduce the resulting incidences modulo two to give $B$.
For a fixed set of $a$ positions, the probability that its neighbors in all eight permutations lie in a specified set of $5a$ checks is at most $(10a/\nu)^{8a}$ by sampling without replacement.
Summing over the sets on both sides gives a bound
\[
 \binom \nu a\binom{\nu/2}{5a}(10a/\nu)^{8a}
 \leq (C(a/\nu)^2)^a .
\]
Choose $\varepsilon_0<1/10$ so the sum over $1\leq a\leq\varepsilon_0 \nu$ is less than one.
Thus we can ensure more than $5a$ neighbors in this range.
At least $2a$ of them have exactly one incidence since the total is $8a$.
Those incidences survive reduction, and all row and column weights are bounded.

For the relation take a sufficiently large constant number $L$ of independent random permutations of the checks, using the edges in both directions, together with loops.
For two specified sets of size at least $\tau \nu$, the probability that none of the forward edges joins them is at most
$\exp(-L(\tau \nu)^2/r)$.
Summing over at most $4^r$ pairs proves existence.
Bounded row and column weights now give the last assertion.
\end{proof}

\begin{lemma}\label{lem:coherent_choices_for_low_weight_syndromes}
For $B$ as in Lemma~\ref{lem:sparse_binary_parity_checks}, there is a map $e:\mathbf F_2^r\to\mathbf F_2^\nu$ with $e(0)=0$ and
\[
 e(\alpha\oplus B_i)=e(\alpha)\oplus e_i
 \quad\text{whenever}\quad \#_1(\alpha),\#_1(\alpha\oplus B_i)\leq 2\tau \nu.
\]
\end{lemma}
\begin{proof}
Join two words of weight at most $2\tau \nu$ by an edge labeled $i$ when they differ by $B_i$.
In each component choose a root, using zero in its own component.
Sum the unit vectors $e_i$ on a path from the root.
At every prefix the sum $z$ satisfies $\#_1(Bz)\leq4\tau \nu$.
It cannot reach weight $\lfloor\varepsilon_0 \nu\rfloor$ since the first such prefix would violate the expansion bound.
In particular on a closed walk the sum vanishes by expansion, so the path sum defines $e$ and has the required differences.
Set $e$ arbitrarily on the other words.
\end{proof}

\begin{lemma}\label{lem:bit_flips_by_writing_and_erasing}
Let $\mathcal H$ be a binary subspace of $\ker B$, and give the data a bit indexed by each $h\in\mathcal H$ with flip $S_{e_h}$.
There are permutation involutions $W_i,D_i$ on the data and a register of size $2^{O(\nu)}$, preserving each data flip, with the following properties.
The $W_i$ commute with each other, as do the $D_i$, and $W_i$ commutes with $D_j$ at every nonconflicting pair.
For a specified initial value of the register, writing the indices in the support of $h$ and then erasing those indices gives $S_{e_0} S_{e_h}$ and restores that value.
Here writing uses $W_i$ and erasing uses $D_i$.
\end{lemma}
\begin{proof}
Take the register to be triples $(y,\alpha,\beta)$ of a $\nu$-bit word and two $r$-bit words with no relation edge between the supports of $\alpha,\beta$.
Take the specified initial value to be $(0,0,0)$.
The write adds $e_i$ to $y$ and $B_i$ to $\alpha$ if the result is allowed, acting as the identity otherwise.
This test is equivalent to requiring no edge between the supports of $B_i$ and $\beta$ since the original triple is allowed.
Define a second family of moves in the same way with $\alpha,\beta$ interchanged.
Each family consists of commuting involutions, since its tests use only the fixed opposite word.
To define the erasures, conjugate this second family by the data flip
\[
 S_{e_{\xi(y\oplus e(\alpha)\oplus e(\beta))}},
\]
where $\xi$ maps binary words of length $\nu$ to $\mathcal H$ and fixes every word in $\mathcal H$, and $e$ is from Lemma~\ref{lem:coherent_choices_for_low_weight_syndromes}.

For a nonconflicting pair $i,j$ neither operation changes the test of the other.
If one test fails the operations commute.
Otherwise the four corners of the two moves are allowed.
At the starting corner one syndrome word has weight below $\tau \nu$ by Lemma~\ref{lem:sparse_binary_parity_checks}.
That same word has weight at most $2\tau \nu$ throughout the square by bounded column weight.
When it is $\alpha$, the index of the conjugating flip stays fixed on each write edge by Lemma~\ref{lem:coherent_choices_for_low_weight_syndromes}, so the data change along erasure is the same before and after writing.
When it is $\beta$, that index is fixed on each edge of the second family and both erasures leave the data unchanged.
This proves commutation.
Starting at zero, all writes are allowed, and give $(h,0,0)$ since $Bh=0$.
All erasures are then allowed and return to zero, with intermediate conjugations canceling and endpoint flips $S_{e_h},S_{e_0}$.
\end{proof}

\subsection{Families of paths}

\begin{lemma}\label{lem:colored_slot_path_matching}
Let a graph on $\nu$ rows have maximum degree bounded by an absolute constant and include a loop at each row.
Give each row $\nu$ slots with two bits each.
For every fixed integer $\eta\geq2$ and sufficiently large $\nu$ depending on $\eta$ there are
$\Lambda\leq 2^{C \nu/\eta}$ families, each allowing $\eta$ slots per row.
As in Lemma~\ref{lem:path_isolate}, call the additional binary coordinates colors. Give each family its own colors, one per pair of allowed slots in distinct adjacent rows and one per allowed slot for its loop.
Their number per family is at most $C\eta^2\nu$.
A path selects a family and one allowed slot per row.
For a path $\pi$, write $C_\pi$ for the colors indexed by its chosen slots and the edges and loops on them.
Their number $p:=|C_\pi|$ is the number of graph edges, counting loops once.

There is a list $\mathcal P$ of at most $4^\nu2^p$ paths with a matching of the following moves covering at least an absolute positive fraction of the slot and color addresses.
Change all selected slots from $00$ to $11$ and all colors in $C_\pi$ from zero to one, keeping the other coordinates.
Every matched source and target admits just the chosen move in the forward and backward directions respectively.
Constants in the size and density estimates are independent of $\eta$.
\end{lemma}
\begin{proof}
For $\Lambda:=\lceil\exp(C_0\nu/\eta)\rceil$, choose independently uniform $\eta$-subsets of the slots in each row and family.
Sample paths independently conditional on these choices, using a uniform family and independent uniform allowed slots.
For two such paths let $u$ be their number of common slots and $v$ their number of common colors.
Each shared color needs a shared slot, so $v\leq C_1u$ by bounded degree.
Put $a:=4\cdot 2^{C_1}$.
Averaging also over the allowed slots gives
\[
 \E[4^u 2^v]\leq
 (1+(a-1)/\nu)^\nu+\Lambda^{-1}(1+(a-1)/\eta)^\nu=O(1)
\]
by distinguishing different and equal families and taking $C_0\geq a$.
Here $\log \Lambda=O(\nu/\eta)$ when $\nu\geq\eta$.

A fixed path admits a move at a uniform address with probability $\theta:=4^{-\nu}2^{-p}$.
Conditional on this event, all unspecified bits are independent and uniform, including at the resulting target.
Thus a fixed second path causes a conflict at one of the two ends with probability at most $2\theta 4^u2^v$.
Take $M:=\lfloor c/\theta\rfloor$ samples, where $c>0$ is a sufficiently small absolute constant.
For any specified sample, the expected fraction of its sources involved in any conflict is at most $2(M-1)\theta^2\E[4^u2^v]\leq\theta/2$, as a fraction of the full space.
The isolated moves of these samples are disjoint on both sides, even if repetitions were allowed in sampling.
Their expected coverage is therefore at least $M\theta/2$.
Fix a realization attaining that bound and delete duplicate paths.
\end{proof}

\begin{lemma}\label{lem:color_translations_on_matched_paths}
Work in characteristic zero.
In Lemma~\ref{lem:colored_slot_path_matching} let $\omega$ denote the word of slot letters and $c$ the color word.
Fix a binary address set $\mathcal H\subseteq\{0,1\}^\nu$.
For each path $\pi$ let $\chi_\pi(\omega)$ require that every selected slot has letter $01$ or $10$, with the word of indicators of $10$, in row order, belonging to $\mathcal H$.
Let $\mathcal L$ fix $\omega$ and act by
\[
 \mathcal L(\omega)e_c:=\sum_{\pi\in\mathcal P}\chi_\pi(\omega)e_{c\oplus{\bf1}_{C_\pi}},
\]
where ${\bf1}_{C_\pi}$ is the indicator vector of $C_\pi$ in the color coordinates.
Then $\mathcal L$ can be applied with a bounded number of Walsh calls of width $O(\eta \nu^2)$ and of sparse calls with row and column bounds $2^{O(\nu/\eta)}$, of bounded total relative volume.
The remaining cost is $O(1)$ per entry, and $2^{O(\nu)}$ additional occupied bits suffice.
All constants are independent of $\eta$ for sufficiently large $\nu$ depending on $\eta$.
\end{lemma}
\begin{proof}
For fixed $\omega$, each family contributes a sum of translations on its own colors.
The Walsh characters diagonalize every one of these translations.
Use Lemma~\ref{lem:sum_of_walsh_conjugates} with
\[
 \kappa:=\lceil C_2 \nu/\eta\rceil,\qquad
 \beta:=\lceil C_3\eta^2 \nu/(2\kappa)\rceil ,
\]
choosing the absolute constants to cover the number of families and their bit counts.
The resulting width $4\kappa^2 \beta$ is $O(\eta \nu^2)$.
The volume and other estimates follow from Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
The diagonal entries are fixed scalars for each $\omega$ and the same call bounds apply to the direct sum over the words.
\end{proof}

\subsection{Encoding a finite group by counters}

\begin{lemma}\label{lem:encoding_finite_groups_by_counters}
Let $\mathcal U$ be a finite group with specified involutions $g_1,\ldots,g_k$ and let $0<\epsilon<1$.
Put $b:=\lceil|\mathcal U|\ln(2k/\epsilon)\rceil$.
For every even $\lambda$ use $k$ consecutive blocks of $b$ counters each, taking values in $\mathbb Z/\lambda\mathbb Z$.
There are a map $\pi_{\mathrm{ctr}}$ from their joint addresses to $\mathcal U$ and permutations $P_i$ of the addresses with the following properties under the uniform measure.
\begin{enumerate}
\item $P_i$ adds one to at most one counter of block $i$. The decision to increment a counter depends only on strictly earlier counters.
\item For either sign,
$\Pr[\pi_{\mathrm{ctr}}(P_i^{\pm1}x)\ne g_i^{\pm1}\pi_{\mathrm{ctr}}(x)]\leq\epsilon$.
\item If $g_i$ and $g_j$ commute, then $P_i$ and $P_j$ commute on every address. This holds for either choice of directions.
\end{enumerate}
The decisions and $\pi_{\mathrm{ctr}}$ use just the counter parities and can be chosen independently of $\lambda$.
\end{lemma}
\begin{proof}
In block $i$ choose $a_{i,1},\ldots,a_{i,b}$ independently and uniformly from the conjugacy class of $g_i$.
Write
\[
 \pi_{\mathrm{ctr}}(x):=\prod_{i=1}^k\prod_{j=1}^b a_{i,j}^{x_{i,j}},
\]
multiplying from left to right in the indicated order.
Let $p_{i,j}(x)$ be the product strictly before position $(i,j)$.
For $P_i$ choose the first $j$ in block $i$ with
\begin{equation}\label{eq:conjugation_to_a_group_generator}
 p_{i,j}(x)a_{i,j}p_{i,j}(x)^{-1}=g_i .
\end{equation}
Increment the indicated counter, fixing the address if no such position occurs.
All tests through the first successful test use only preceding counters.
Thus the same position is chosen on the result, and decrementing at that position implements the inverse.
The product changes by left multiplication by $g_i$ at a success, including at a wrap since $\lambda$ is even.
For fixed $x$, conditional on all the preceding choices, the success probability at each new trial is the reciprocal of the conjugacy class size.
The failure probability in a block is at most $\exp(-b/|\mathcal U|)$.
Averaging over $x$ and then summing over blocks gives a choice with the sum of failure fractions at most $\epsilon$.
All tests depend only on parities, so this choice works for every even $\lambda$.

For $i<j$ the choice for $P_i$ is unaffected by $P_j$.
On success in block $i$ each prefix for block $j$ is multiplied on the left by $g_i$.
If $g_i$ commutes with $g_j$, this preserves the test in Eq.~\eqref{eq:conjugation_to_a_group_generator}.
On failure $P_i$ fixes the address.
Thus the requested commutations hold everywhere, also for the inverse moves.
\end{proof}

\begin{lemma}\label{lem:encoding_bit_flips_with_counters}
In Lemma~\ref{lem:bit_flips_by_writing_and_erasing} take $n:=|\mathcal H|$ and let $\mathcal U$ be the permutation group generated by its writes and erasures.
Write $o$ for the specified initial register state and $0$ for zero data.
For $g\in\mathcal U$ define $\phi(g)$ to be the data component of $g^{-1}(0,o)$.
Let
\[
 R_h:=(\prod_{i:h_i=1} D_i)^{-1}\prod_{i:h_i=1} W_i .
\]
For all $h\in\mathcal H$ and $g\in\mathcal U$ we have
\[
 \phi(R_hg)=\phi(g)\oplus e_0\oplus e_h
\]
as binary vectors, with $e_h$ the unit vector for data bit $h$.
On the counters of Lemma~\ref{lem:encoding_finite_groups_by_counters} let $P(h)$ be the word for $R_h$ using the corresponding $P_i$ instead of the generators.
Then
\[
 \Pr[\phi(\pi_{\mathrm{ctr}}(P(h)x))\ne\phi(\pi_{\mathrm{ctr}}(x))\oplus e_0\oplus e_h]\leq2\nu\epsilon.
\]
\end{lemma}
\begin{proof}
On the fiber at $o$ the action of $R_h$ is translation by $e_0\oplus e_h$ by Lemma~\ref{lem:bit_flips_by_writing_and_erasing}, and its inverse has the same action there.
Hence
\[
 (R_hg)^{-1}(0,o)=g^{-1}(e_0\oplus e_h,o).
\]
Every generator commutes with every fixed translation of the data.
Thus the data component on the right is $\phi(g)\oplus e_0\oplus e_h$, independently of the register component of $g^{-1}(0,o)$.
For the last assertion, each prefix of the counter word is a permutation, so its output on a uniform input is uniform.
Use Lemma~\ref{lem:encoding_finite_groups_by_counters} and a union bound over at most $2\nu$ steps.
\end{proof}

\subsection{Cyclic counters with sparse corrections}

\begin{lemma}\label{lem:unipotent_replacement_of_a_cyclic_shift}
Let $r\geq2$ be a power of two, $\lambda:=r^2$, and $C$ the forward cyclic shift on $1,\ldots,\lambda$.
Over every field of characteristic zero there is a matrix $\mathcal V$ with characteristic polynomial $(x-1)^\lambda$ such that, for $e\in\{1,-1\}$,
$\mathcal V^e-C^e$ is supported on at most $r$ rows and $r$ columns and costs $O(r^{\log 3})$ binary linear gates.
\end{lemma}
\begin{proof}
Write $E_{i,j}$ for a matrix unit and set
\[
 \mathcal V:=\sum_{j=1}^{\lambda-1} E_{j+1,j}+
 \sum_{b=1}^r\sum_{a=1}^r (-1)^{br-a}\binom \lambda{br-a+1} E_{a,br}.
\]
Each simple directed cycle uses a return edge from $br$ to $a$.
Between successive return edges the path must pass through $r$, counting the starting vertex if $a=r$.
Thus a simple cycle uses exactly one return edge, and two cycles cannot be disjoint.
The resulting lengths $br-a+1$ run over $1,\ldots,\lambda$ once each.
A cycle of length $k$ contributes minus its weight times $z^k$ to the determinant of $I-z\mathcal V$.
Consequently
\[
 \det(I-z\mathcal V)=1-\sum_{k=1}^\lambda(-1)^{k-1}\binom \lambda k z^k=(1-z)^\lambda.
\]

For $I_0:=\{1,\ldots,r\}$ and $J_0:=\{r,2r,\ldots,\lambda\}$, the difference $\mathcal V-C$ has rows in $I_0$ and columns in $J_0$.
It suffices to multiply by the transpose of the return matrix, since reversing a linear circuit and accumulating the contributions at each vertex costs at most a constant times its number of edges plus the input and output sizes.
The signs split into row and column signs.
At each $x=br$, for $0\leq j<r$, we have
\[
 \binom \lambda{x-j}=\binom \lambda x
     \prod_{i=0}^{j-1}\frac{x-i}{\lambda-x+i+1}.
\]
All denominators are nonzero.
Thus we need the values of a linear combination of the indicated prefix products at the $r$ points $x$.

Write $p_i:=X-i$, $q_i:=\lambda-X+i+1$.
On an interval $[u,v)$ of indices form the polynomial
\[
 F_{u,v}:=\sum_{j=u}^{v-1} c_j
  \prod_{u\leq i<j}p_i\prod_{j\leq i<v}q_i
\]
for the input coefficients $c_j$.
For a split at $w$ we have
\[
 F_{u,v}=F_{u,w}\prod_{w\leq i<v}q_i+
            \prod_{u\leq i<w}p_i F_{w,v}.
\]
Balanced splitting costs $O(r^{\log 3})$ gates.
Indeed multiplication of a variable polynomial by a fixed polynomial of length at most $k$ costs $O(k^{\log 3})$ by splitting into halves and multiplying the two low halves, the two high halves and the sums of the halves.
The costs over the levels form a geometric series.
Evaluate $F_{0,r}$ at the specified points by a second balanced tree, reducing at each node modulo the product of $X-x$ over its points.
To divide by a fixed monic polynomial, reverse the coefficients and multiply by the fixed truncated reciprocal of the reversed divisor to obtain the reversed quotient.
Subtract the product of quotient and divisor to obtain the remainder.
This gives the same geometric cost bound, including the initial reduction at the root.
Dividing each value by $\prod_{i=0}^{r-1}q_i(x)$ and applying the indicated scalings finishes the computation.

Finally put $V:=C^{-1}\mathcal V=I+D$.
The rows of $D$ lie in $C^{-1}I_0$ and its columns in $J_0$, with intersection $\{\lambda\}$.
To solve $Vy=x$, first set $y_j=x_j$ for $j\in J_0\setminus\{\lambda\}$.
Row $\lambda$ now determines $y_\lambda$ since $V_{\lambda,\lambda}=(-1)^{\lambda-1}$.
Compute $y-x=-Dy$ from these $r$ entries.
This gives the same support sizes and cost for $V^{-1}-I$, hence for $\mathcal V^{-1}-C^{-1}=(V^{-1}-I)C^{-1}$.
\end{proof}

\begin{lemma}\label{lem:cost_of_replacing_cyclic_shifts}
In characteristic zero use $C,\mathcal V,\lambda$ of Lemma~\ref{lem:unipotent_replacement_of_a_cyclic_shift}.
A word on $M$ entries consists of partial monomial matrices, having at most one nonzero per row and column, and layers of disjoint copies of $C$ or $C^{-1}$, leaving other coordinates fixed.
The division into copies may change from layer to layer.
For a word $P$ with $b$ shift layers write $\widehat P$ for the word with every shift replaced by the corresponding power of $\mathcal V$.
The difference $\widehat P-P$ has at most $bM/\sqrt \lambda$ nonzero rows and costs $O(bM \lambda^{-1/5})$ gates.
For a linear combination of such words with $B$ shift layers in total, its value after replacement costs at most the cost of the original combination plus $O(BM \lambda^{-1/5})$.
\end{lemma}
\begin{proof}
For each prefix keep its original action $P_0$ and the difference $D_0:=\widehat P_0-P_0$.
The former is a partial monomial matrix, so each of its outputs is available by selection and scaling.
A partial monomial layer merely selects and scales rows of the difference.
Until a row is next added, it can be represented by a wire and a scalar, absorbing the scalar into the next linear gate.
Only nonzero rows of the final difference can need a separate output scaling.
At a shift layer with original and corrected matrices $S$ and $S+E$, respectively, the new difference is
\[
 SD_0+E(P_0+D_0).
\]
The matrix $E$ has at most $M/\sqrt \lambda$ nonzero rows and as many nonzero columns.
Compute $P_0+D_0$ only on the columns required by $E$.
Use Lemma~\ref{lem:unipotent_replacement_of_a_cyclic_shift} on each copy and add the result to $SD_0$ only in the affected rows.
The increase in the number of nonzero rows is at most $M/\sqrt \lambda$.
The cost is
\[
 O(M/\sqrt \lambda+(M/\lambda)\lambda^{(\log 3)/2})=O(M \lambda^{-1/5})
\]
since $(\log 3)/2<4/5$.
Iterate from the empty prefix.
For a combination, add each scaled difference to the original answer only on its nonzero rows.
This last cost is at most $BM/\sqrt \lambda$.
\end{proof}

\subsection{Correcting the matched moves}

\begin{lemma}\label{lem:removing_counter_permutations_by_triangular_batches}
Work in characteristic zero.
Take the counter permutations of Lemma~\ref{lem:encoding_finite_groups_by_counters} with $\lambda$ a power of four at least four.
Several disjoint copies of the counter space may be used.
Let $P(h)$ be words in the resulting permutations and their inverses, with $B$ letters in total over all the words, and let $X_h$ be permutation matrices on separate coordinates.
On a total of $M$ entries the map
\[
 \sum_h X_h\otimes P(h)
\]
can be changed to a triangular batch for $\sum_h X_h$ at an additional cost of $O(BM \lambda^{-1/5})$ gates.
\end{lemma}
\begin{proof}
Number the counters in block order, concatenating the separate copies.
Each letter increments or decrements one counter on disjoint fibers and fixes the remaining entries.
Indeed, if a position is selected, its selection does not depend on its own value or any later value.
Use Lemma~\ref{lem:cost_of_replacing_cyclic_shifts} to change the shifts on these fibers to $\mathcal V$ or $\mathcal V^{-1}$ of Lemma~\ref{lem:unipotent_replacement_of_a_cyclic_shift}.
Use a basis of each counter in which $\mathcal V$ is lower triangular with diagonal one, and give the last counter first priority in the lexicographic order.

For a single letter the new operator is the identity plus a sum of terms, one per possible selected position $j$.
The term is the tensor product of the diagonal test for selecting $j$ on the earlier counters, $\mathcal V^{\pm1}-I$ at $j$, and the identity on the later counters.
The test can have an arbitrary matrix in the verification basis.
The term is still strictly lower triangular because at $j$ it is strictly lower triangular and all higher priority counters are fixed.
Thus the corrected letters, and hence all corrected words, have diagonal one in this common basis.
The correction bound follows from Lemma~\ref{lem:cost_of_replacing_cyclic_shifts}, since each letter is one layer of disjoint shifts.
\end{proof}

\begin{lemma}\label{lem:routing_bit_flips_through_matched_paths}
Work in characteristic zero.
Let $\mathcal H$ be a subspace of dimension $\nu/2$ of the kernel in Lemma~\ref{lem:sparse_binary_parity_checks}. Put $n:=|\mathcal H|$.
On $n$ bits with flips $S_{e_h}$, $h\in\mathcal H$, the sum $\sum_h S_{e_h}$ admits a triangular batch using the middle map of Lemma~\ref{lem:color_translations_on_matched_paths}, a bounded number of Walsh transforms of width $2\nu^2$ and $O(1)$ other gates per entry.
The total relative volume of the calls is bounded by an absolute constant.
Before the calls the number of copies is at most $\operatorname{tow}_a((1+\nu)^a)$ for an absolute integer $a$.
\end{lemma}
\begin{proof}
Use the matching of Lemma~\ref{lem:colored_slot_path_matching} for the conflict graph of Lemma~\ref{lem:sparse_binary_parity_checks}.
Give each path $\pi'$ its own counters from Lemma~\ref{lem:encoding_finite_groups_by_counters} for the $2\nu$ generators of Lemma~\ref{lem:bit_flips_by_writing_and_erasing}.
Write $\widehat W_{\pi',i},\widehat D_{\pi',i}$ for the counter permutations corresponding to a write and erasure in row $i$.
These act only on counters.
Use
\[
 \epsilon:=1/(4\nu n),\qquad B_0:=2n\nu|\mathcal P|,
\]
and take $\lambda$ to be the least power of four at least $\max\{4,B_0^5\}$.

For a slot $v$ in row $i$, at fixed colors $c$, take the following product $U_v(c)$ over paths $\pi'$ using $v$.
Use $\widehat W_{\pi',i}$ when all colors in $C_{\pi'}$ incident to the slot are zero, $\widehat D_{\pi',i}$ when all are one, and the identity otherwise.
The incident colors correspond to the edges containing $i$, including its loop.
At fixed $c$ all $U_v(c)$ commute.
Indeed, in one path, two slots in conflicting rows share an incident color and cannot have opposite types.
For nonconflicting rows use the exact commutations of Lemmas~\ref{lem:bit_flips_by_writing_and_erasing} and~\ref{lem:encoding_finite_groups_by_counters}.
Different paths have disjoint counters.

For slot word $\omega$ put $U(\omega,c):=\prod_{v:\omega_v=10}U_v(c)$ and use $U$ for the resulting controlled permutation.
With $\Sigma$ the subset sum on the $2\nu^2$ slot bits and $\mathcal L$ the middle map of Lemma~\ref{lem:color_translations_on_matched_paths}, apply
\[
 \Sigma U^{-1}\mathcal L U \Sigma^{-1}
\]
from the matched sources to the matched targets, keeping every counter and data setting.
For a middle term indexed by $\pi$, the colors change from $c$ to $c':=c\oplus{\bf1}_{C_\pi}$.
Between source slot word $s$ and target slot word $s'$ sum over $s\subseteq \omega\subseteq s'$.
Apart from the sign $(-1)^{\#_1(\omega)-\#_1(s)}$ from the inverse subset sum, the term is
\[
 \chi_\pi(\omega) U(\omega,c')^{-1}U(\omega,c).
\]
No color incident to a slot outside $\pi$ changes.
The factors for all such slots are therefore identical in the two products and cancel by the commutations within each product.
The remaining expression is independent of the letters outside $\pi$.
Any changed bit outside $\pi$ gives cancellation by summing its two intermediate possibilities.

Grade an address by its total slot and color weight.
A surviving term increases the grade by at most $2\nu+p$, with $p=|C_\pi|$.
Equality requires $00$ to $11$ at all selected slots and a rise at every color in $C_\pi$.
By isolation, equality occurs only within a matched pair and uses just its designated path.
Ordering these pairs by decreasing source grade puts all smaller increases strictly below the diagonal, because every target grade equals its paired source grade plus $2\nu+p$.

Fix a diagonal block with designated path $\pi$ and slots $v_i$.
There is exactly one intermediate choice per $h\in\mathcal H$, with sign $(-1)^\nu$.
Its counter permutation is
\[
 P_\pi(h):=(\prod_{i:h_i=1}U_{v_i}(c'))^{-1}
                         \prod_{i:h_i=1}U_{v_i}(c).
\]
On $\pi$'s own counters it is exactly the word in Lemma~\ref{lem:encoding_bit_flips_with_counters}, since every color in $C_\pi$ changes from zero to one.
On other counters we keep the entire word without requiring its factors across the two products to commute.

At both ends of the matched pair add $\phi(\pi_{\mathrm{ctr}}(x_\pi))$ to the data, using the current counters $x_\pi$ of $\pi$.
At the output also add $e_0$ and remove the common sign.
All these operations are permutations and scalings, specified separately at disjoint sources and targets.
By Lemma~\ref{lem:encoding_bit_flips_with_counters}, for each $h$ the resulting data translation agrees with $S_{e_h}$ except on a fraction at most $2\nu\epsilon$ of counter inputs.
On these exceptional inputs subtract the actual contribution and add the prescribed one, keeping the same counter permutation.
This costs $O(n\nu\epsilon)=O(1)$ per entry by direct wire selection and addition.
We now have exactly
\[
 \sum_{h\in\mathcal H} S_{e_h}\otimes P_\pi(h)
\]
on this diagonal block.
There are at most $B_0$ counter letters over these words, so Lemma~\ref{lem:removing_counter_permutations_by_triangular_batches} gives triangular diagonal blocks with the desired sum at additional cost $O(B_0 \lambda^{-1/5})=O(1)$ per entry.
Both corrections are additions computed from the original inputs of each matched pair.
All blocks strictly below the diagonal are unrestricted.
In particular the counter basis is used only after the data translations have been corrected.

For the cost of $\Sigma$ use the one-bit identity
\[
 D_2\operatorname{diag}(3,1)D_2\operatorname{diag}(1,2)D_2=
 \begin{pmatrix}8&0\\10&-6\end{pmatrix}.
\]
Row and column scalings give the one-bit subset sum.
Tensoring gives $\Sigma$, and inversion gives $\Sigma^{-1}$ at the same cost.
The matching covers a constant fraction by Lemma~\ref{lem:colored_slot_path_matching}.
The group acts on at most $2^{n+O(\nu)}$ points, so its order is at most $(2^{n+O(\nu)})!$.
There are $2^{O(\nu)}$ paths at most, $2\nu b$ counters per path with $b$ from Lemma~\ref{lem:encoding_finite_groups_by_counters}, and $\log \lambda=O(\nu)$.
The slot and color bits number at most $2\nu^2+O(\Lambda\eta^2\nu)$.
These bounds give the stated fixed tower height for the number of copies.
\end{proof}

\section{Triangular batches for Walsh transforms and products of involutions}\label{sec:triangular_products}

\subsection{The triangular Walsh estimate}

\begin{theorem}\label{thm:triangular_walsh_batch_bound}
Work in characteristic zero.
Let $k\geq1$ and let $1\leq \ell\leq\sqrt k$ be integral.
Put $b:=\lceil k/\ell^2\rceil$ and $\eta:=\ell\log(2b)$.
For absolute constants $C,d$ there is a triangular batch for $D_2^{\otimes k}$ costing
\[
 O(k/\ell+\eta \Psi(\lceil C\eta^2\rceil))
\]
per entry on at most $\operatorname{tow}_d((1+k)^C)$ copies, where $\operatorname{tow}_0(x):=x$ and $\operatorname{tow}_{j+1}(x):=2^{\operatorname{tow}_j(x)}$.
\end{theorem}
\begin{proof}
Let $\Sigma:=(U^{\otimes k})^{\mathsf T}$ be the subset sum of Lemma~\ref{lem:triangular_batches_for_subset_thresholds}.
A one-bit multiplication and tensoring give
\[
 D_2^{\otimes k}=\Sigma\operatorname{diag}((-2)^{|P|})U^{\otimes k}.
\]
Complementing the input and output sets interchanges $\Sigma$ and $U^{\otimes k}$.
It suffices to apply $\Sigma$ twice.

Use $\ell$ copies with offsets $\delta=0,\ldots,\ell-1$.
In copy $\delta$ partition the weights $w=0,\ldots,k$ into the intervals of constant $\lfloor(w+\delta)/\ell\rfloor$.
First retain only subset inclusions with both weights in the same interval.
For each interval ending at $\rho-1<k$ its output on input $e_Q$ from that interval is $\Pi_{<\rho}f_Q$, where $\Pi_{<\rho}$ keeps weights below $\rho$.
The vectors $f_P$ with $|P|\geq \rho$ form a basis of the subspace supported on those weights, by triangularity.
Thus $\Theta_\rho$ of Lemma~\ref{lem:triangular_batches_for_subset_thresholds} fixes $f_Q-\Pi_{<\rho}f_Q$ and kills $f_Q$, giving
\[
 (I-\Theta_\rho)\Pi_{<\rho}f_Q=f_Q.
\]
Apply this correction separately to the output of each interval except the last, then add the answers of all intervals in each copy.
Every $\rho=1,\ldots,k$ occurs exactly once since $\delta\equiv-\rho\bmod \ell$.
Consequently one simultaneous use of Lemma~\ref{lem:triangular_batches_for_subset_thresholds} on the zero-padded interval outputs, including the final additions, costs $O(k2^k)$ per repetition, or $O(k/\ell)$ per entry.
The offset index is placed after the threshold batch labels, since on their diagonal each offset gives the whole subset sum independently.

To compute the inclusions within the intervals let $\widehat{\partial}_i^+$ insert $i$ if absent and return zero for a repetition or crossing a cut.
The $\widehat{\partial}_i^+$ commute, since any insertion order stays in the interval if its endpoints do.
Divide the $k$ bits into $\ell^2$ groups of size at most $b$.
For each group $B$ put
\[
 \Omega_B:=\operatorname{diag}((-1)^{|P\cap B|})\prod_{i\in B}(I+\widehat{\partial}_i^+).
\]
These are commuting involutions since the sign conjugates each factor of its own group to its inverse and commutes with all other factors.
Their product followed by the combined sign gives the required within-interval map.

Use Lemma~\ref{lem:shortening_products_of_commuting_involutions} with $u=\ell^2$, simultaneously on the offsets.
In each addition there are at most $2^{O(\ell)}$ terms.
In one term at most $C\ell$ group involutions occur for an absolute $C$.
A product of these can only add fewer than $\ell$ elements from at most $C\ell b$ bits.
The control factors are partial permutations, so both row and column sparsities of the addition restricted to the affected controls are bounded by
\[
 1+2^{O(\ell)}\sum_{i<\ell}\binom{\lceil C\ell b\rceil}{i}
 \leq 2^{O(\ell\log(2b))}.
\]
For the inequality use the binomial theorem with variable $1/b$, multiplying by $b^\ell$ to bound the truncated sum.
Apply Theorem~\ref{thm:triangular_sparse_matrix_cost} on the affected controls only, taking the identity elsewhere.
Its parameter $\ell_\sigma=\lceil\log(2\sigma)\rceil$ for sparsity $\sigma$ is $O(\eta)$.
Since $\sum\alpha\leq\sum\sqrt{\alpha}=O(1)$, the total charge per entry is $O(\eta \Psi(\lceil C\eta^2\rceil))$ after enlarging $C$.
Permutations and scalings are absorbed by wire choices.

All sparse maps here have dimension $2^{O(k)}$ at most, including the offsets and the $O(\ell^2)$ controls.
There are only $(1+k)^{O(1)}$ such calls.
Use separate copy factors for these calls as in Lemma~\ref{lem:composition_of_triangular_batches}, before the threshold labels, offsets and occupied controls.
On the diagonal all additional controls are restored.
The product of polynomially many bounds $\operatorname{tow}_{d_0}((1+k)^{C_0})$ for fixed $d_0,C_0$ and the factors for the controls, offsets and thresholds is at most $\operatorname{tow}_d((1+k)^C)$ for fixed $d,C$.
This proves the claim.
\end{proof}

\subsection{Sparse equations on triangular batches}

\begin{lemma}\label{lem:triangular_solution_of_sparse_linear_systems}
Let $I-C$ be an invertible $a$ by $a$ matrix with $\nu$ nonzero entries.
On a triangular batch of $a$ copies, $(I-C)^{-1}$ costs $O(\nu)$ gates per copy.
\end{lemma}
\begin{proof}
Let $R$ be the companion matrix of $(z-1)^a$, with ones immediately below the diagonal and last column $(u_i)_{i=1}^a$.
The system
\[
 (I-R\otimes C)y=x
\]
in a triangular basis of $R$ is block lower triangular with diagonal $I-C$.
Such a basis exists because the characteristic polynomial splits with only the root one.
The inverse therefore has diagonal blocks $(I-C)^{-1}$.

In the original coordinates the equations read
\[
 y_i=x_i+Cy_{i-1}+u_iCy_a,\qquad y_0=0.
\]
Omit the last term to compute $v_i=x_i+Cv_{i-1}$ with $v_0=0$.
Substitution gives
\[
 v_a=(I-\sum_{i=1}^a u_iC^{a-i+1})y_a=(I-C)^a y_a,
\]
where the second equality follows by reversing the companion polynomial
$z^a-\sum_{i=1}^a u_i z^{i-1}=(z-1)^a$.
Apply the fixed matrix $(I-C)^{-a}$ to $v_a$ and run the recurrence with the last terms included.
The cost is $O(a(\nu+a)+a^2)=O(a\nu)$ since $\nu\geq a$.
\end{proof}

\subsection{Solving the boundary equations}

\begin{lemma}\label{lem:sparse_equations_for_erasure_recovery}
Work over an infinite field.
For every $m\geq1$ there is a matrix $\mathcal D$ of side $m$ for which any $m$ of the $2m$ coordinates of $(u,\mathcal D u)$ determine all the coordinates.
The relation $v=\mathcal D u$ is equivalent to a system of $4m$ homogeneous linear equations on $(u,v)$ and $3m$ auxiliary variables with $O(m)$ nonzero coefficients.
\end{lemma}
\begin{proof}
Take $5m$ variable vertices, of which $3m$ are auxiliary, and $4m$ equation vertices.
Each variable independently chooses $32$ equations uniformly with replacement, and each equation independently chooses $32$ auxiliary variables in the same manner.
Join every chosen pair.
There is an outcome in which any set of at most $2m$ variables has at least as many equation neighbors, and any set of at most $2m$ equations has at least as many auxiliary neighbors.
Indeed, for $1\leq l\leq2m$ and respective side sizes $(a,b)=(5m,4m)$ or $(4m,3m)$ the failure probability for a set of size $l$ is at most
\[
 \binom al\binom bl(l/b)^{32l}
 \leq ((a/b)e^2(l/b)^{30})^l.
\]
This uses only the choices starting at that side and counts all sets of $l$ possible destinations.
The two sums over $l$ total less than one since $a/b\leq4/3$ and $l/b\leq2/3$.

After deleting any $m$ nonauxiliary variables, Hall's condition holds.
For a remaining set of $l>2m$ variables violating it, there would be $4m-l+1\leq2m$ equations with neighbors confined to the other $4m-l$ remaining variables, contradicting the auxiliary condition.
Thus every corresponding square coefficient pattern has a perfect matching.
With a separate indeterminate on each edge, the matching contributes a distinct monomial to its determinant.
The product of the finitely many determinants is a nonzero polynomial and can be made nonzero over the infinite ground field.
For this specialization any prescribed $m$ nonauxiliary entries determine all remaining values uniquely, including the auxiliary ones.
Prescribing the first $m$ entries gives the asserted linear map $\mathcal D$.
\end{proof}

\begin{lemma}\label{lem:triangular_batches_for_subset_thresholds}
Work in characteristic zero.
On the subsets of $\{1,\ldots,m\}$ put $\Sigma:=(U^{\otimes m})^{\mathsf T}$, so $\Sigma_{P,Q}={\bf1}_{Q\subseteq P}$. Let $f_P:=\Sigma e_P$.
For $1\leq i\leq m$ define $\Theta_i f_P:={\bf1}_{|P|\geq i}f_P$.
The direct sum $\bigoplus_{i=1}^m \Theta_i$ admits a triangular batch computation costing $O(1)$ per entry and using at most $O(m^3 2^m)$ copies.
\end{lemma}
\begin{proof}
Put $\Lambda_i f_P:={\bf1}_{i\in P}f_P$.
In the coordinate basis this acts on bit $i$ by
$(\begin{smallmatrix}0&0\\-1&1\end{smallmatrix})$, by conjugating the one-bit test by the one-bit subset sum.
Set $\Lambda:=\bigoplus_{i=1}^m \Lambda_i$.
On $m$ time copies split the inputs as
\[
 a_{i,t}=b_{i,t}+c_{i,t}\qquad(1\leq i,t\leq m).
\]
For each $1-m\leq \delta\leq m-1$ form the two lists
\[
 (\mathcal B_\delta)_i:=b_{i,\delta+i},\qquad (\mathcal C_\delta)_i:=c_{i,\delta+m+1-i}.
\]
Entries with time at most zero are zero.
Use free additional variables for times greater than $m$, imposing no splitting equations there.
For $\mathcal D$ of Lemma~\ref{lem:sparse_equations_for_erasure_recovery}, acting on the list index, impose
\[
 \Lambda \mathcal D \mathcal B_\delta=\mathcal D \mathcal B_\delta,\qquad \Lambda \mathcal D \mathcal C_\delta=0 .
\]
Every entry of either type with time in $\{1,\ldots,m\}$ occurs in exactly one list of its type.

To verify these equations use the common eigenbasis $(f_P)_P$ without computing a change of basis.
Fix $P$ with $w:=|P|$.
In the first list $m-w$ specified entries of $\mathcal D \mathcal B_\delta$ are zero, so the first $w$ entries of $\mathcal B_\delta$ may be prescribed arbitrarily and determine the others.
In the second list $w$ specified entries of $\mathcal D \mathcal C_\delta$ are zero, so the last $m-w$ entries of $\mathcal C_\delta$ have the analogous property.
In both lists the determining entries have earlier times than all the determined entries.
In particular any determined entry at a nonpositive time is automatically zero.

Proceed in increasing positive time.
When $i\leq w$ the value $c_{i,t}$ has already been determined, so $b_{i,t}=a_{i,t}-c_{i,t}$.
When $i>w$ the value $b_{i,t}$ has already been determined, and the splitting equation specifies $c_{i,t}$.
Any determining entries beyond time $m$ may be chosen freely and the lists completed.
Thus a solution always exists and the $b_{i,t}$ at the actual times are unique.
They have the required diagonal action, with the other terms coming only from earlier times.

Realize each of the list maps $\mathcal D$ by the sparse equations in Lemma~\ref{lem:sparse_equations_for_erasure_recovery} separately at each subset coordinate.
Include the equations for $\Lambda$ in the coordinate basis and the splitting equations.
The total number of scalar unknowns and of nonzero coefficients is $O(m^2 2^m)$.
To get a square system keep the desired $b$ columns and a basis of the span of all other columns chosen among those columns.
For zero input the desired entries vanish in every solution, so the retained columns are independent.
The system is still consistent for each input, and retaining a maximal independent set of rows gives an invertible matrix with the same answers.
Use Lemma~\ref{lem:triangular_solution_of_sparse_linear_systems}, placing its copy order before the time order.
The cost per system copy is $O(m^2 2^m)$, shared over $m$ times and $m2^m$ entries at each time.
The number of copies, including the time index, is at most $O(m^3 2^m)$.
\end{proof}

\subsection{Short paths for a product of involutions}

\begin{lemma}\label{lem:marked_paths_for_commuting_involutions}
For $u\geq1$ commuting involutions $\Omega_1,\ldots,\Omega_u$, there is an ordered acyclic graph with $O(u)$ control bits and $(1+u)^{O(1)}$ positions.
Each position is a copy of the set of control addresses.
Summing over paths from the initial to the final position gives $\prod_i \Omega_i$ with the controls restored.
At each position $x$ mark a fraction $\mu_x$ of its addresses, marking both ends completely.
The marks can be chosen with
\[
 \sum_x \mu_x^{1/3}=O(1).
\]
Between any two positions the sum over paths from a marked address to a marked address with no intervening mark is a sum of $2^{O(\sqrt u)}$ weighted partial permutations of the controls, each times a product of $O(\sqrt u)$ of the $\Omega_i$.
A partial permutation is a bijection between two subsets, acting by zero elsewhere.
\end{lemma}
\begin{proof}
Pad by identities to $n=64^r<64u$ instructions.
For any involution $\Omega$ set
\[
 \mathcal B(\Omega):=\begin{pmatrix}-I&0\\-\Omega&I\end{pmatrix},\qquad
 \mathcal S:=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\]
Direct multiplication gives $\mathcal B(\Omega)^2=I$ and $(\mathcal S \mathcal B(\Omega))^3=\operatorname{diag}(\Omega,\Omega)$.
At a node of depth $j<r$ split its list of $n/64^j$ instructions into halves.
In each half group the instructions into blocks of $32$, writing $W$ for the product of a block.
Use a separate new bit for each block.
Apply the list of $\mathcal B(W)$, then flip the new bits, repeating these two steps three times on the same bits.
This gives the desired half product because the blocks commute and the different new bits are disjoint.
The six lists of length $n/64^{j+1}$ are the children of the node.
Use fresh bits for further groupings at different nodes.
The total number of bits is $O(n)$ by summing $6^j n/64^j$.
At each depth the instructions commute and their sets of constituent instructions within the list are disjoint.

At depth $r$ expand the single instruction into paths.
At $\mathcal B(W)$ one can stay with sign $-1$ on zero and $1$ on one, or raise zero to one with sign $-1$ and traverse the $32$ constituent instructions of $W$.
The stay edge skips this whole subgraph.
At a basic instruction apply $\Omega_i$ or a padding identity.
This gives the required graph with chronological order, using separate entry and exit positions for each node and identity edges where needed.
The graph beyond depth $r$ is the expansion of the single nested instruction, with $32$ children per nonbasic instruction.
Its depth is at most $2r$ and it has at most $32^j$ nodes at depth $j$.
The flips between recursive lists are deterministic edges.

Call a control bit of level $l$ one introduced to form a list at depth $l$.
In a node at depth $j\leq r$, the inherited level $l$ bits, $1\leq l\leq j$, are those belonging to its list of nested instructions.
Their number is
\[
 (n/64^j)32^{j-l}=n/(64^l2^{j-l}).
\]
They can only rise during the node since the deterministic flips there affect newly introduced bits.
In the expansion at depth $j>r$ take the inherited bits of the single remaining instruction.
There are $32^{2r-j-l}$ at level $l\leq 2r-j$ and none at higher levels, again bounded by $n/(64^l2^{j-l})$.
The bit of an expanded $\mathcal B$ rises on its entry edge to the constituent list and is excluded from the children's sets.

At both ends of each node at depth $j$ mark an address if for some nonempty inherited set $T$ at one level the number of ones differs from $|T|/2$ by more than $32(j+1)\sqrt{|T|}$.
Also mark both global ends completely.
For uniform bits a set of size $t$ has tail at deviation $a$ at most $2\exp(-2a^2/t)$, by applying the exponential moment bound $\cosh(v/2)^t\leq\exp(tv^2/8)$ to both signs and optimizing $v$.
There are at most $j$ tests per end and at most $2\cdot32^j$ such ends at depth $j$.
This proves the sum bound and the asserted polynomial number of positions.

Consider a path segment with no internal mark.
For a fixed level $l$ first inspect the nodes at depth $l$.
A node traversed strictly inside the segment has unmarked ends, so monotonicity bounds its level $l$ rises by
\[
 64(j+1)\sqrt{n/(64^l2^{j-l})}
\]
at depth $j=l$.
The same bound holds for every deeper node traversed strictly inside the segment.
At most two node intervals at any depth meet an end of the segment, including equality.
For these exceptional intervals descend to their children, counting at most $64$ new intervals per depth.
Skipped intervals contribute nothing.
An exceptional expanded instruction can also contribute one rise on its own entry edge if its bit has level $l$.
At most two such instructions occur for that level, since their depth is $2r-l$.
Consequently the number of rises at level $l$ is
\[
 O(1+6^l(l+1)\sqrt n/8^l+
 \sum_{j>l}(j+1)\sqrt n/(8^l2^{(j-l)/2})).
\]
Summing over levels gives $O(\sqrt n)$ because $\sum_{l\geq1}(l+1)(6/8)^l$ converges.

Each visited expanded instruction or basic instruction is a root at depth $r$, a child of a rise on the segment, or a child of one of the at most $2r$ ancestors already open at the initial position.
There are at most $6^r$ roots and at most $32$ children per rise or open ancestor.
Hence $O(\sqrt n)$ binary choices suffice to describe a path between specified positions, including all its basic instructions.
For a fixed string of choices the flips, stays and restricted rises compose to an injective partial map.
Restricting the endpoints and forbidding interior marks can only remove addresses.
The signs give its weights, and the ordered product of its basic instructions is fixed.
This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:shortening_products_of_commuting_involutions}
Work in characteristic zero.
For $u\geq1$ commuting involutions $\Omega_1,\ldots,\Omega_u$, their product on every setting of $O(u)$ occupied control bits can be implemented exactly by $(1+u)^{O(1)}$ control additions and signed permutations of controls.
Each addition $I+T$ is from one set of controls to a disjoint set.
Here $T$ is a sum of at most $2^{C\sqrt u}$ weighted partial permutations of controls, each tensored with a product of at most $C\sqrt u$ original involutions.
For the fractions $\alpha$ of controls touched by the respective additions we have
\[
 \sum\sqrt{\alpha}=O(1).
\]
Each addition can instead use an involution of the same support followed or preceded by a sign change on the source.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:marked_paths_for_commuting_involutions} and denote its number of addresses per position by $D$.
Give each marked address at every position a separate array entry, carrying the data space.
The total number of entries is $D\sum_x \mu_x=O(D)$.
For each pair $x<y$ the transfer from $x$ to $y$ sums the paths between their marks with no intervening mark.
Starting with the supplied input and zeros elsewhere, adding each transfer from the completed source to the destination gives the answer at the final position, by the unique sequence of marked visits on every path.

Assign a transfer to the end having larger marked fraction, breaking ties arbitrarily.
At position $x$ first add the assigned incoming transfers together, then apply the assigned outgoing transfers together.
Every transfer thus acts after completion of its source and before use of its destination.
Each of the two additions touches at most
\[
 D(\mu_x+\sum_{y:\mu_y\leq \mu_x}\mu_y)
 \leq D(\mu_x+\mu_x^{2/3}\sum_y \mu_y^{1/3})
 =O(D\mu_x^{2/3})
\]
entries.
This gives the desired sum after normalization by $D$.
Grouping over positions multiplies the number of terms by at most $(1+u)^{O(1)}$, absorbed in $2^{O(\sqrt u)}$.

Let $L$ be the resulting sequence as a linear map and $L_0$ the sequence with the input disconnected by deleting all transfers from it.
On arbitrary initial arrays first apply $L_0^{-1}$, then $L$.
Their difference $L-L_0$ depends only on the input, which $L_0^{-1}$ fixes.
Thus the output receives the desired product on the input in addition to its old value.
Restore all intermediate arrays by reversing these operations away from the output, deleting all transfers to the output in this reversal.
No later computation used that output.
Each inverse addition just changes its sign since $T^2=0$.
The same procedure therefore realizes an addition of the desired product from one full array of size $D$ to another with all other arrays restored.

Take a constant power of two number of such arrays, enough to house these two and all intermediate entries.
For each pair in a partition into pairs use the other arrays as workspace and apply the identity $(\mathcal S \mathcal B(\Omega))^3=\operatorname{diag}(\Omega,\Omega)$ from Lemma~\ref{lem:marked_paths_for_commuting_involutions} to the desired product $\Omega$.
This uses only a constant number of passes, since $\Omega$ is an involution.
All occupied controls now carry the requested product.
Finally, negating the source conjugates $I+T$ to $I-T$, proving the last assertion.
\end{proof}

\subsection{Counting the controls and the touched fractions}

\begin{lemma}\label{lem:explicit_cost_of_involution_shortening}
In Lemmas~\ref{lem:marked_paths_for_commuting_involutions} and~\ref{lem:shortening_products_of_commuting_involutions} on $u\geq1$ instructions, $2^{10}u$ control bits and $2^{22}u^2$ additions suffice.
One may use
\[
 \sum\sqrt{\alpha}\leq2^{12},\qquad
 \text{terms per addition}\leq2^{2^{30}\sqrt u},\qquad
 \text{factors per term}\leq2^{30}\sqrt u .
\]
\end{lemma}
\begin{proof}
For the padded length $n'=64^r<64u$, the number of positions is at most $2\sum_{j=0}^{2r}32^j\leq2^{12}u^2$. Grouping bits cost at most $(2n'/64)\sum_{j\geq0}(6/64)^j<3u$. The two global ends contribute two to $\sum \mu_x^{1/3}$. The other contribution is at most
$\sum_{j\geq1}2\cdot32^j(2j\exp(-2048(j+1)^2))^{1/3}<1$.
The total rise count from the interior and the two boundary chains is bounded by
\[
 2r+64\sqrt{n'}\sum_{l\geq1}(l+1)(6/8)^l+
 64^2\sqrt{n'}\sum_{l,w\geq1}(l+w+1)8^{-l}2^{-w/2}.
\]
The two sums are $15$ and less than $3$ by geometric summation.
Thus there are at most $2^{14}\sqrt{n'}$ rises and at most $6^r+32(2^{14}\sqrt{n'}+2r)\leq2^{23}\sqrt u$ visited instructions.
Describing the positions and the binary choices gives the term and length bounds.

Four arrays suffice since $\sum \mu_x\leq3$. Each of two grouped transfers at $x$ touches fraction at most $(\mu_x+3\mu_x^{2/3})/4\leq \mu_x^{2/3}$. Thus one sweep has sum of square roots at most six.
There are at most four sweeps per restored addition, three restored additions per pair and two pairs.
The bounds include these factors and the array index.
\end{proof}

\begin{lemma}\label{lem:power_of_eight_shortening}
In Lemma~\ref{lem:explicit_cost_of_involution_shortening} with $u=r^2$ and $r$ a power of eight, the bound on $\sum\sqrt\alpha$ can be replaced by $16$.
Each addition converted to an involution as in Lemma~\ref{lem:shortening_products_of_commuting_involutions} uses products of at most $2^{11}r$ original factors and has at most $2^{2^{11}r}$ terms.
Including the two private bit transitions per factor in Lemma~\ref{lem:active_rows_under_a_common_schedule}, there are at most $2^{2^{12}r}$ terms per row.
\end{lemma}
\begin{proof}
Write $r=8^i$ and take the length $r^2$ without padding.
In Lemma~\ref{lem:marked_paths_for_commuting_involutions} at every end of a node of depth $j\geq1$ test both its own inherited sets and the inherited sets of its parent.
For every nonempty tested set $T'$ mark at deviation $(7/2)\sqrt{j|T'|}$.
The nonglobal contribution to the sum of cube roots of marked fractions is at most
\[
 \sum_{j\geq1}2\cdot32^j(4j\exp(-24.5j))^{1/3}<.03,
\]
by summing the geometric majorant with ratio $32\cdot 2^{1/3}\exp(-24.5/3)$.
We still have four arrays and the same number of positions.

For level $l$ the complete depth-$l$ intervals strictly inside an unmarked segment contribute at most $7r(6/8)^l\sqrt l$ rises.
At each depth $j\geq l$ there are at most two boundary intervals.
In each such parent take all its traversed children strictly inside the segment, from the entry of the first to the exit of the last.
The parent test at these two ends bounds the rises on the whole intervening portion since the inherited level-$l$ bits of the parent can only rise there.
Thus one counts the parent set once, irrespective of the number of children.
If no such child occurs this contribution is zero.
Descend in the children that meet the segment ends.
As in Lemma~\ref{lem:marked_paths_for_commuting_involutions} include at most two entry rises per level for exceptional expanded instructions.
The total rise count is bounded by
\[
 2i+7r(\sum_{l\geq1}(6/8)^l\sqrt l+
 2\sum_{l\geq1, j\geq l}8^{-l}2^{-(j-l)/2}\sqrt{j+1})
 <2i+57r.
\]
Indeed $\sqrt z\leq1+z/4$ bounds the first sum by six and the second, including its factor two, by $2.09$ by geometric summation.
At most $6^i+32(57r+4i)\leq 2^{11}r-100r$ instructions are visited.
Each binary choice needs one bit, and less than $100r$ further bits specify the two endpoints among at most $2^{12}r^4$ positions, a termination bit and the signed identity.
The private transitions use at most another $2^{11}r$ bits.

For the fraction bound use the at most four sweeps in the proof of Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
At each nonglobal position each of its two groups touches a fraction at most $\mu_x^{2/3}$ by Lemma~\ref{lem:explicit_cost_of_involution_shortening}, so each sweep contributes less than $.06$ there.
For a global end the other nonglobal arrays together have size at most $.03$ in units of a full array.
The group assigned the direct transfer between the ends thus contributes at most $\sqrt{2.03/4}$ and the other end at most $\sqrt{1.03/4}$.
Here the assignment of that transfer is fixed throughout the grouped sweep.
Of the four sweeps only one has both ends connected.
Two omit one end and the fourth omits both, by disconnecting the input in $L_0$ and dropping transfers to the output in the restoring sweeps.
For three restored additions on each of two pairs the sum is therefore at most
\[
 6(4\cdot.06+\sqrt{2.03/4}+3\sqrt{1.03/4})<16 .
\]
\end{proof}

\subsection{A triangular batch for products on small factors}

\begin{lemma}\label{lem:matrix_decomposition_with_a_shared_register}
Fix $\varrho\geq1$ and a matrix $B$ of side $2\leq n\leq 2^\varrho$.
Use a common register $\mathcal R$ of $\varrho$ bits and $O(\varrho)$ private occupied bits.
Call the coordinates other than $\mathcal R$ external, including the input index of $B$ and the private bits.
There is a decomposition
\[
 I_{\mathcal R}\otimes I_{\text{private}}\otimes B
   =\sum_{\lambda=1}^{\Delta\varrho} \mathcal Q_\lambda \mathcal P_\lambda
\]
with the following properties, for an absolute integer $\Delta$.
The intermediate space of $\mathcal P_\lambda$ and $\mathcal Q_\lambda$ is a full copy of $\mathcal R$ times an external index set of size at most $\Delta2^{-\lambda}$ times the original external size.
For each of $\mathcal Q_\lambda,\mathcal P_\lambda$, fixing the external index on either side leaves at most $2^{\Delta\sqrt{\varrho \lambda}}$ possible external indices on the other side of a nonzero entry, even taking the union over all values of $\mathcal R$.
\end{lemma}
\begin{proof}
Write $x$ for the input index of $B$, viewed modulo $n$, and $y$ for the integer in the low $l:=\lceil\log n\rceil$ bits of $\mathcal R$.
Partition the $y$ labels into at most two sets of size at most $n$.
On each set first permute the labels into $0,\ldots,n-1$.
Exchange $x$ and $y$, apply $B$ on $y$, exchange back, and undo the permutation.
Use the original set projection at both ends and add the branches.
All operations on $\mathcal R$ alone can use fixed extensions to unused labels.
The exchange on valid labels is the sequence
\[
 x\gets x+y,\qquad y\gets x-y,\qquad x\gets x-y
 \pmod n .
\]
The middle step fixes all external coordinates and is a permutation for fixed $x$ on valid labels.

For each update $x\gets x+\sigma y$ with $\sigma=\pm1$ use $l$ private occupied bits $f_j$ indexed by $0\leq j<l$.
First replace each bit $y_j$ by $y_j\oplus f_j$.
Apply the commuting involutions
\[
 (x,f_j)\longmapsto(x+\sigma(-1)^{f_j}2^j y_j,\ 1-f_j)
\]
leaving $y$ and all other flags unchanged.
Complement the flags, undo the replacement of the bits of $y$, and add $\sigma\sum_j2^j f_j$ to $x$.
This implements the desired update because $(-1)^v(w\oplus v)+v=w$ for bits $v,w$.
In the intermediate operations all $l$ bits of $y$ are allowed, even for an integer at least $n$.
Each individual involution, in either direction, gives at most two choices of the external output for fixed external input, as only one bit of $\mathcal R$ matters.

Use the path graph of Lemma~\ref{lem:marked_paths_for_commuting_involutions} for each of these four products of at most $\varrho$ involutions, with separate private controls.
Retain its recursive nodes and the tests of inherited sets but omit the automatic marks at the global ends.
For a node end at depth $j$ and an inherited set $T$ there, put
\[
 d_T:=\frac{(\#\{\text{ones in }T\}-|T|/2)^2}{32^2(j+1)^2 |T|}.
\]
Use only nonempty sets.
The height of a path through the exchanges and the intervening operation on $\mathcal R$ is one plus the largest $\lfloor d_T\rfloor$ at a visited end, using zero if there is no test.
Cut the path at its first position attaining that integer maximum.
Include the initial position with value zero, and use the maximum of the tests at a position.
Since there are $O(\varrho)$ private bits the height is at most $\Delta\varrho$.

For a fixed height $\lambda$ include the branch and cut position in the intermediate index.
Retain all external addresses attaining value $\lambda-1$ there and all labels of $\mathcal R$.
For $\lambda=1$ only the initial position is needed.
For $\lambda>1$ the fraction of external addresses at a depth $j$ position satisfying the test is at most
\[
 2j\exp(-2\cdot32^2(j+1)^2(\lambda-1))
\]
by the tail bound in Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
Summing over at most $O(32^j)$ positions per depth gives $O(2^{-\lambda})$.
The tests involve only private controls, so this is a bound on the external size alone.
For $\mathcal P_\lambda$ sum the prefixes ending at this cut with every earlier value strictly smaller.
For $\mathcal Q_\lambda$ sum the suffixes with every later value at most $\lambda-1$.
Restrictions at endpoints are tests on visited addresses.
The two sums thus concatenate into exactly the required paths, with every path counted once.

On either side of the cut the counting argument of Lemma~\ref{lem:marked_paths_for_commuting_involutions} applies with the deviation bounds multiplied by $\sqrt \lambda$.
Indeed each fully traversed node with tests has deviation less than $32(j+1)\sqrt{\lambda|T|}$ at its two ends, and the exceptional nodes meeting the segment ends are counted as there.
Thus at most $O(\sqrt{\varrho \lambda})$ original digit involutions are visited, with $O(\sqrt{\varrho \lambda})$ binary decisions in the path description.
Fixing the choices gives partial permutations of the private controls in each direction.
There are only polynomially many positions and each digit involution contributes at most two external choices in either direction.
The other steps, including the arbitrary matrix on $\mathcal R$, give at most one external choice for a fixed external index in either direction.
Taking the union proves the bound, including the branch and cut position.
\end{proof}

\begin{lemma}\label{lem:sparse_reduction_of_small_matrix_products}
Let $\varrho\geq1$ and suppose the data have disjoint factors with matrices $M_i$ of sides at most $2^\varrho$.
Allow an additional control index.
Consider the sum of at most $2^{C_0 \varrho}$ terms, each a weighted partial permutation of the controls times a product of at most $C_0 \varrho$ of the $M_i$ with distinct indices.
For fixed $C_0$ this sum, extended by the identity on $\varrho$ common occupied bits and $O(\varrho)$ private occupied bits per factor, reduces to a bounded number of linear maps of row and column sparsities at most $2^{O(\varrho^{3/2})}$ and $O(1)$ other gates per entry.
The total dimensions of these maps are bounded by a constant times the extended dimension.
\end{lemma}
\begin{proof}
Absorb singleton factors into scalars.
For one term number its data factors in order and write $\mathcal T_i:=M_i\mathcal T_{i+1}$ for the suffixes with the last empty suffix equal to the identity.
Apply Lemma~\ref{lem:matrix_decomposition_with_a_shared_register} with the same $\mathcal R$ throughout and private bits reserved separately for each data factor.
The suffix $\mathcal T_{i+1}$ acts trivially on $\mathcal R$, on factor $i$ and its private bits.
Consequently
\[
 \mathcal T_i=\sum_{\lambda_i}\mathcal Q_{i,\lambda_i}\mathcal T_{i+1}\mathcal P_{i,\lambda_i}.
\]
In this identity the suffix in the middle is extended by the identity on the intermediate external index of factor $i$.
Iterate from the first factor until either $\mathcal J:=\sum_i \lambda_i$ on the prefix exceeds $K\varrho$ for a large constant $K$, or the term ends.
Use the first case whenever the threshold has been exceeded, including at the last factor.
In either case $\mathcal J\leq (K+\Delta)\varrho$ with $\Delta$ from Lemma~\ref{lem:matrix_decomposition_with_a_shared_register}.

In the first case allocate the intermediate spaces for all the stopped prefixes in direct sum, retaining the control index.
The fractions of volume from different factors multiply since their external indices are separate and $\mathcal R$ is retained just once.
The sum of the relative volumes over all such prefixes of all terms is at most
\[
 2^{C_0 \varrho}2^{-K\varrho/2}
 \sum_{j=1}^{\lfloor C_0\varrho\rfloor}
 (\Delta\sum_{\lambda\geq1}2^{-\lambda/2})^j.
\]
Here we used $\prod_i \Delta2^{-\lambda_i}=\Delta^j2^{-\mathcal J}$ and reserved $2^{-\mathcal J/2}$ for the geometric series.
Choose $K$ so the bound is at most $2^{-3\varrho}$.
On this direct sum apply the remaining suffixes separately by dense multiplication along one factor at a time.
This costs $O(\varrho2^\varrho)$ per intermediate entry and hence $O(1)$ per original entry.
Before this operation form the stack of the products of the $\mathcal P_{i,\lambda_i}$ on stopped prefixes as one map.
After it, use a single map to apply and sum the corresponding products of the $\mathcal Q_{i,\lambda_i}$ with their weighted partial permutations.
For the second case the full products of the two sides with the weighted partial permutations are summed as one map, without allocating their intermediate spaces.

To bound the sparsities, the number of prefixes in either case including the term index is $2^{O(\varrho)}$ because each is a composition of an integer at most $(K+\Delta)\varrho$ into positive parts, possibly empty.
On a fixed prefix, with one endpoint fixed, the number of external choices at the opposite endpoint of any of the three maps is at most
\[
 2^{O(\sum_i\sqrt{\varrho \lambda_i})}=2^{O(\varrho^{3/2})}.
\]
Indeed the bound in Lemma~\ref{lem:matrix_decomposition_with_a_shared_register} already takes the union over all possible values of $\mathcal R$ at each step, and each factor occurs at most twice.
The last estimate uses $\sum_i\sqrt{\varrho \lambda_i}\leq\sqrt{\varrho(C_0\varrho)\mathcal J}$.
Only the other endpoint of $\mathcal R$ itself costs a further factor $2^\varrho$.
The argument applies in both directions and includes the weighted partial permutations.
A rectangular map here can be padded to a square by zeros, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:triangular_batches_for_small_involution_factors}
Work in characteristic zero.
Let $M_i$ be involutions of sides $n_i\geq2$ on disjoint factors, set $m:=\lceil\sum_i\log n_i\rceil$, and suppose $\log n_i\leq m^{1/3}$.
Then $\bigotimes_i M_i$ admits a triangular batch computation costing $O(\sqrt m \Psi(\lceil Cm\rceil))$ per entry on at most $\operatorname{tow}_d((1+m)^C)$ copies for absolute $C,d$.
\end{lemma}
\begin{proof}
Put $\varrho:=\lceil2m^{1/3}\rceil$.
Group consecutive factors until the logarithm of the group size reaches $\varrho/2$, allowing a final smaller group.
Every group has size at most $2^\varrho$ and there are $O(\varrho^2)$ groups.
Their products are involutions on separate factors.

Apply Lemma~\ref{lem:shortening_products_of_commuting_involutions} to the group products.
Each control addition, restricted to its touched fraction $\alpha$ of the controls, has an added term of the form in Lemma~\ref{lem:sparse_reduction_of_small_matrix_products}.
Indeed the bounds on the number of products and their lengths are $2^{O(\varrho)}$ and $O(\varrho)$, and repeated group factors cancel in pairs.
The common register and private registers in that lemma total $O(\varrho^3)=O(m)$ extra bits and are restored on the diagonal of the computation.
For each sparse map use Theorem~\ref{thm:triangular_sparse_matrix_cost}.
The logarithmic sparsity from Lemma~\ref{lem:sparse_reduction_of_small_matrix_products} is $O(\varrho^{3/2})=O(\sqrt m)$.
Thus the cost is $O(\sqrt m \Psi(\lceil Cm\rceil))$ per entry of the restricted space for an absolute $C$.
Summing the costs uses $\sum\alpha\leq\sum\sqrt\alpha=O(1)$.
All scalar matrices on individual wires and permutations may be absorbed into wire choices.

There are polynomially many calls and their dimensions, including all the controls and extra registers, are at most $2^{O(m)}$.
As in Theorem~\ref{thm:triangular_walsh_batch_bound}, combine the copy factors by Lemma~\ref{lem:composition_of_triangular_batches} with the occupied controls last.
On their diagonal each additional register is acted on by the identity.
The resulting number of copies has the asserted bound.
\end{proof}

\subsection{Weighted costs for sparse maps and small factors}

\begin{lemma}\label{lem:weighted_sparse_matrices_over_cyclotomic_fields}
Let $\varpi=2^e$ with $e\geq1$, and let $F$ be the field generated over the rationals by a primitive $\varpi$th root.
Charge a gate with rational coefficients unit cost and any other gate cost $\varpi$.
For an $N$ by $N$ matrix over $F$ with row and column sparsity at most $\sigma\geq1$, put $\ell_\sigma:=\lceil\log(2\sigma)\rceil$.
A triangular batch has cost $O(\ell_\sigma\Psi(\lceil C\ell_\sigma^2\rceil)+\varpi)$ per entry on at most $\operatorname{tow}_d((1+\log N)^c)$ copies for fixed $C,d,c$.
\end{lemma}
\begin{proof}
We may decrease $\sigma$ to $N$ if necessary.
Reduce the matrix to cube adjacency by Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}.
All coefficients outside the bounded number of applications of the summed diagonal are rational.
Apply Theorem~\ref{thm:triangular_sparse_matrix_cost} over the rationals to the cube of dimension $n=2^{\lceil\log(\sigma^2)\rceil}$ with sparsity $n$.
Its logarithmic sparsity is at most $2\ell_\sigma$.
The cube side $2^n$ increases the height of the copy bound by at most a constant since $\sigma\leq N$.
The rational circuit acts also over $F$, and the summed diagonals cost $O(\varpi)$ per entry.
\end{proof}

\begin{lemma}\label{lem:weighted_triangular_batches_for_cyclic_products}
For a product of cyclic groups of orders dividing $\varpi=2^e$ with $e\geq1$, let $m$ be the logarithm of the group order.
If $\varpi\leq m^{1/4}$, the Fourier transform on this group has a triangular batch of cost $O(\sqrt m \Psi(\lceil Cm\rceil))$ per entry in the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}, with at most $\operatorname{tow}_d((1+m)^c)$ copies for absolute constants $C,c,d$.
\end{lemma}
\begin{proof}
Pair equal orders as in Lemma~\ref{lem:row_widths_for_cyclic_products}, with a private bit for each pair.
The resulting involutions act on at most $2e+1$ bits each.
The unpaired axes cost $O(\varpi^2)$ per entry by direct addition even with the extra weight.
The pre- and postprocessing of the paired axes are each one weighted permutation, costing $O(\varpi)$ per entry.

Apply Lemma~\ref{lem:triangular_batches_for_small_involution_factors} to the paired factors if their width is sufficiently large.
Indeed at most $e(e+1)/2$ original bits are unpaired, so the width including private bits is $\Theta(m)$, and $2e+1=o(m^{1/3})$.
In that proof use Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} for the sparse calls.
Its additive $O(\varpi)$ is paid on a bounded sum of relative volumes, by Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
All direct work on the stopped prefixes of Lemma~\ref{lem:sparse_reduction_of_small_matrix_products} costs $O(\varpi)$ per original entry after weighting.
The other control signs and rational coefficients cost no extra factor.
The width bound and monotonicity of $\Psi$ thus give the claimed cost after increasing $C$.
The private bits are occupied and restored on the diagonal, and the copy count is as in Lemma~\ref{lem:triangular_batches_for_small_involution_factors}.
Bounded widths are handled directly.
\end{proof}

\section{Exact sparse maps on a common data register}\label{sec:exact_sparse}

\subsection{Sparse maps with commuting translations}

\begin{theorem}\label{thm:exact_sparse_translations}
Work in characteristic zero.
On $N_{\rm ctrl}$ control labels and a separate common data register, consider a matrix on the controls whose entries are sums of scalars times translations of the data.
The translations commute and the scalars are independent of the data.
Count summands with multiplicity, with at most $\sigma\geq1$ per row and column.
Put
\[
 P_{\rm ex}:=70,\qquad Z_{\rm ex}:=90,\qquad C_s:=2^{5420}.
\]
In the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}, an exact implementation costs at most
\[
 2^{Z_{\rm ex}}(1+\log \sigma)^{P_{\rm ex}}+2^{20}\varpi
\]
per entry on at most $C_s(\sigma^{21/10}+\sigma\log(2N_{\rm ctrl}))$ additional occupied bits.
The unweighted case allows $\varpi=1$.
\end{theorem}
\begin{proof}
Write $N=N_{\rm ctrl}$. Complete the bipartite support multigraph to degree $\sigma$ by zero terms and decompose it into $\sigma$ perfect matchings as in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}. Each matching is a diagonal scaling followed by a permutation of controls and the translation prescribed at the input label.
Apply the site construction of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} with $\sigma$ independent control labels of size $N$, keeping just one copy of the data register.
In the permutation $P_i$ for a matching include its controlled translation.
Operations belonging to distinct sites still commute, since they use separate controls, the translations commute and no scalar depends on the data.
Thus the double commutator still has only the single-site terms.
In the block changing the selected symbol from zero to $\diamond$, the term $\mathcal H D\mathcal Y$ with the notation of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} applies precisely the prescribed weighted translation and control permutation, summed over the matchings.

Put $n=2^{\lceil\log(\sigma^2)\rceil}$ and $S=2^{\lceil\log(\sigma+1)\rceil}+1$. The fraction retained is
$\sigma(1-2/S)^{\sigma-1}/S\geq1/64$, since $\sigma+2\leq S\leq2\sigma+3$ and $(1-2/(\sigma+2))^{\sigma-1}\geq\exp(-2)$. Including the $n$ padding bits, the full site array uses $N^{\sigma-1}2^{\sigma^2+n}S^\sigma$ copies.
Round this number up to a power of two and assign inputs to retained addresses in at most $128$ batches, with zero padding.
The logarithm of the rounded number is at most $8\sigma^2+\sigma\log(2N)$. All assignments are independent of the data.

Each of the four commutator products uses two flip sums and one weighted diagonal.
On each invariant slice the flip sum uses at most four full adjacency calls on $n$ bits and ten rational gates per entry by the double commutator with the selected weight diagonal in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}. All slices use the same occupied bits.
Apply Lemma~\ref{lem:exact_cube_adjacency} on the padded register.
Since $1+\log n\leq2(1+\log \sigma)$, the $128$ batches of at most $32$ calls each, including the remaining rational gates, cost at most $2^{90}(1+\log \sigma)^{70}$ per entry.
The weighted diagonals contribute at most $2^{20}\varpi$.
The reserve is at most
\[
 8\sigma^2+\sigma\log(2N_{\rm ctrl})+
 \lceil2^{5404}(2\sigma^2)^{21/20}\rceil,
\]
as required.
\end{proof}

\subsection{Sharing the registers of signed flips}

\begin{lemma}\label{lem:cube_near_linear}
For $n=2^d$ the adjacency in Lemma~\ref{lem:exact_cube_adjacency} admits the same cost bound $(1+d)^{70}$ with at most $2^{2^{58}}n^{1.0005}$ additional occupied bits.
\end{lemma}
\begin{proof}
For the reserve we give a different first step of Lemma~\ref{lem:exact_cube_adjacency} on $n=2^d$ bits when $d\geq2^{56}$.
Below this cutoff its original reserve is at most $2^{2^{58}}$.

Use Lemma~\ref{lem:cube_step} with $a:=\lceil d/4\rceil$ slots per row.
Divide the rows into $b:=\lfloor(d/1000)^{1/3}\rfloor$ nearly equal blocks.
Take all unions of one, two or three blocks, so there are $p=(b^3+5b)/6\leq d/5000$ sets.
The moment estimate in Lemma~\ref{lem:cube_tail} applies with $h=7$.
Indeed, if $j$ whole blocks agree, the number of common colors is $(j^3+5j)/6\leq jp/b\leq j\lfloor d/b\rfloor$.
Under the tilt by $2$ to the power of the number of common slots the resulting moment is at most
$(1+(4/(a+1))^{\lfloor d/b\rfloor})^b\leq2$, and the normalizing factor is at most $\exp(4)$.

For the child dimension $2^{d'}$ put $x:=\log d\geq56$.
Since $b\geq .09d^{1/3}$, the number of colors gives
\[
 \sqrt d\leq\lfloor d/b\rfloor\log a\leq d',\qquad
 \frac{1+d'}{1+d}
 \leq \frac{2+\log p+3\lceil d/b\rceil\log a}{d}
 \leq 40x2^{-x/3}\leq 2^{-7-(x-56)/4}.
\]
For the last inequality evaluate at $56$ and use $1/(x\ln2)<1/12$.
Since $p\leq d$ and $17+2x\leq70(7+(x-56)/4)$, this gives $2^{17}pd(1+d')^{70}\leq(1+d)^{70}$.
The lower bound on $d'$ ensures $(1+d')^{70}\geq d^2$.
Apply Lemma~\ref{lem:exact_cube_adjacency} unchanged at the child.
Its reserve $\lceil 2^{5404+1.05d'}\rceil$ is below $2^d$, and the local reserve in Lemma~\ref{lem:cube_step} is at most
$d^2+2^{d'}+d2^{d+p}\leq 2^{1.0005d}$ since $p+\log d+2<.0005d$.
Hence two times $n^{1.0005}$ suffices above the cutoff.
\end{proof}

\begin{lemma}\label{lem:local_block}
Let $M_i$ act on separate factors of a tensor product, extended by identities, and let $P_i,Q_i$ be disjoint coordinate projections on factor $i$.
Given an implementation of $\sum_i M_i$, one can implement $\sum_i P_iM_iQ_i$ with at most eight uses of it and at most $32$ rational gates per entry.
One may conjugate each resulting block by a separate permutation of its factor.
\end{lemma}
\begin{proof}
Write $M,P,Q$ for the respective sums.
Commutation across distinct factors gives
\[
 C:=\operatorname{comm}_P(\operatorname{comm}_M(Q))=\sum_i(P_iM_iQ_i+Q_iM_iP_i).
\]
Commuting $C$ on the left with $P$ negates the second term and fixes the first.
Thus $((I+P)C-CP)/2$ gives the desired sum.
The sums $P,Q$ are diagonal, so the formula uses only the stated gates in addition to the calls to $M$.
Conjugate by the tensor product of the permutations.
\end{proof}

\begin{lemma}\label{lem:shift_recursion}
On a binary register of any dimension, let a linear map be a sum of at most $\sigma\geq1$ terms
\[
 e_z\longmapsto c(z)e_{z\oplus w}
\]
with a fixed vector $w$ for each term.
In the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}, allowing $\varpi=1$ in the unweighted case, the map admits an exact implementation with
\[
 2^{3000}(1+\log \sigma)^{300}\varpi
 \quad\text{gates per entry and}\quad
 2^{2^{59}}\sigma^{1.01}\quad\text{additional occupied bits}.
\]
\end{lemma}
\begin{proof}
Take $\sigma\geq2$, the case $\sigma=1$ being immediate.
Put $L:=1+\log \sigma$ and $k:=\lceil \sigma^{1/128}\rceil$.
At depth $j$ implement a sum of at most $k^j$ maps on separate factors, each with at most $\min(\sigma,k^{128-j})$ terms.
Initially there is just one factor.
On each factor the cosets of the span of its shifts are invariant.
Fix the coset independently in each factor and order it by binary coordinates, so its dimension is at most $k^{128-j}$.
The coefficients may depend on the fixed cosets.

Combine all terms of shift zero into one diagonal on the whole product.
For the remaining shifts on a factor, choose $\lceil\log(2\sigma)\rceil$ binary linear forms so that each shift is detected by at least one form.
Independent uniform forms miss any given nonzero shift with probability at most $1/(2\sigma)$.
Assign each shift to its first detecting form, then split according to the value of that form on the input.
Thus at most $4L$ rounds suffice, simultaneously on all factors.
In each round the local map goes from one half of its factor to the other.
For an empty group use zero.

At depth $128$ each factor has at most one shift.
Take its direction as the first basis vector for nonzero shift, keeping the other coordinates fixed.
Restrict to the two orientations in turn.
On a given slice the required sum consists of weighted directed flips on separate bits.
For the orientation from zero to one, take a diagonal $D$ whose entry is the sum of the prescribed weights times the corresponding bits.
For the sum $\mathcal Q$ of bit flips, $\operatorname{comm}_D(\mathcal Q)$ has the required weights on the rising edges and their negatives on the falling edges.
Keep the rising part by Lemma~\ref{lem:local_block} with the bit projections.
Reverse the bits for the other orientation.

For $j<128$ divide the terms of each local map into $k$ groups of at most $k^{127-j}$ terms.
In the construction of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} with $k$ sites replace the diagonal at symbol $\iota$ by the entire operator of group $\iota$ on that site's copy of the local factor.
Let the site permutation simply exchange zero and $\diamond$.
The proof of the selected block identity is unchanged.
Only $\mathcal H D\mathcal Y$ can contribute, the two bit flips have to agree, and the operator applied on the selected copy is the sum of the $k$ groups.
In particular $D$ need not be diagonal.

For each parent factor allocate the full site array of Theorem~\ref{thm:exact_sparse_translations}, rounding the number of copies up to a power of two.
On that factor let $M_i$ be the double commutator, zero on the padding.
Its block between the selected input and output addresses gives the local map on at least $1/128$ of the rounded copies.
To implement the sum of the $M_i$, take just one double commutator of the three sums over all parents and sites.
Different sites commute.
The sums of flips and their conjugates use cube adjacency as in Theorem~\ref{thm:exact_sparse_translations}.
Fixing the symbols and site bits, the sum of the middle operators now acts on at most $k^{j+1}$ separate copies with at most $\min(\sigma,k^{127-j})$ shifts each, precisely the next call.
In these computations first fix which parent factors are in their padding, omitting those factors.
The cosets can be chosen afresh on each new slice.

For each factor divide all rounded copies into at most $128$ batches fitting the selected block.
In a batch map the input half of each of its copies to the selected input half and the output half to the corresponding selected output half.
As the halves are disjoint, these assignments extend to a single permutation on that enlarged factor.
Use Lemma~\ref{lem:local_block} for the indicated halves and conjugate back.
Sum over batch numbers, with empty projections as needed.
Every local map now acts on every copy, tensored with the identity on all other factors.
This charges $128$ batches in total at a level, independently of the number of factors.

Put $K_0:=k^{129}\leq2^{129}\sigma^{129/128}$.
At a nonterminal level the rounded arrays use at most
\[
 k^j(8k^2+k(1+k^{128-j}))\leq10K_0
\]
additional bits by Theorem~\ref{thm:exact_sparse_translations}.
There are at most $k^{j+2}\leq K_0$ flip bits at once, or at most $k^{128}$ at the last level.
Pad to a common power of two at most $2K_0$, restricting the flip sum by the diagonal commutator of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}.
By Lemma~\ref{lem:cube_near_linear} the total bit bound follows from
\[
 1280K_0+2K_0+2^{2^{58}}(2K_0)^{1.0005}\leq2^{2^{59}}\sigma^{1.01}.
\]
These are occupied bits, and independent slices reuse the same reserve.

Since $1+\log(2K_0)\leq 256L$, each restricted flip sum costs at most $2^{570}L^{70}$ per entry.
Write $C_j$ for the cost per entry at depth $j$.
We may take $C_{128}\leq2^{600}L^{70}\varpi$ and
\[
 C_j\leq2^{17}L(C_{j+1}+2^{600}L^{70}\varpi).
\]
Indeed each of at most $4L\cdot128$ batches uses at most eight double commutators, each with four middle calls and eight flip sums, with at most $2^{10}$ further weighted additions and scalings per batch.
The cost at the root is at most $(2^{18}L)^{128}2^{600}L^{70}\varpi$, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:shared_shifts}
Use the controls and common data of Theorem~\ref{thm:exact_sparse_translations}, and a separate shared register $z\in\mathbb F_2^l$.
Each term of an ordinary control edge may additionally send $z$ to $z\oplus w$ and multiply by a scalar depending on $z$.
The shift $w$, the data translation and the ordinary edge may depend on the term but are independent of $z$.
Count at most $\sigma$ terms at each ordinary input and output control, including parallel terms.
Then an exact implementation uses at most
\[
 2^{4000}(1+\log \sigma)^{600}\varpi
 \quad\text{gates per entry and}\quad
 2^{2^{60}}(\sigma^{1.01}+\sigma\log(2N_{\rm ctrl}))
 \quad\text{additional bits}.
\]
The shared register is counted once among the given registers.
In particular this applies to any product of the signed flips from Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} prescribed by the term.
\end{lemma}
\begin{proof}
Put $r:=128$, $k:=\lceil \sigma^{1/r}\rceil$ and take a binary vector space $V$ of the least power-of-two size $m$ exceeding $k$.
Decompose the ordinary control edges into $\sigma$ matchings with zero padding as in Theorem~\ref{thm:exact_sparse_translations}.
Label them by distinct tuples $p\in(V\setminus\{0\})^r$.
Use $\sigma$ sites, each with a separate ordinary control, a symbol in $V^r\cup\{\diamond\}$ and one bit for each pair $(j,a)$ with $1\leq j\leq r$ and $0\ne a\in V$.
There is only one copy of the common data and $z$.

At site $i$ let $\mathcal Y_{ij}$ send a symbol whose $j$th coordinate is zero to the sum of symbols replacing that coordinate by $a\ne0$, flipping bit $(j,a)$ in the corresponding summand.
It is zero otherwise, in particular on the $\diamond$.
Let $\Omega_i$ exchange the all-zero symbol and the $\diamond$.
At a matching label it applies the ordinary permutation and its prescribed data translation, leaving the symbol fixed.
Use the identity elsewhere.
Put $\mathcal H_{ij}:=\Omega_i^{-1}\mathcal Y_{ij}^{\mathsf T}\Omega_i$.
Let $D_i$ apply just the weighted shift of $z$ specified by the matching label and the local ordinary input, and vanish on all other symbols.
Write $\mathcal Y_j,\mathcal H_j,D$ for the respective sums over $i$.

Starting at $D$ replace the current operator $B$ successively by $\operatorname{comm}_B(\mathcal Y_j)$ for $j=1,\ldots,r$, then by $\operatorname{comm}_{\mathcal H_j}(B)$ for $j=1,\ldots,r$.
The result is the sum of the corresponding expressions on individual sites.
Indeed $\mathcal Y_{ij},\mathcal H_{ij}$ commute with all three kinds of operators on other sites, since the data translations commute and their controls do not depend on $z$.
No commutation between distinct $D_i$ is used.

Take the block from exactly one all-zero symbol and no $\diamond$ to exactly one $\diamond$ and no all-zero symbol.
Only the selected site can contribute.
Before its middle operator acts, every coordinate must be nonzero.
A lowering before the middle is impossible in a contributing word, since it would first require the unique raising of that coordinate and leave it zero.
If the lowering produces a $\diamond$, all later raisings and lowerings on that symbol vanish as well.
Thus all raisings precede the middle and all lowerings follow it, with coefficient one.
The ordinary input and label at the middle are precisely those prescribed.
The lowerings undo the bit flips, and their conjugations telescope to give the matching permutation with its data translation and the final $\diamond$.

For fixed $j$ use the sum of undirected moves adding $a$ in coordinate $j$ while flipping bit $(j,a)$ on every site whose symbol is not $\diamond$.
Fixing the positions of $\diamond$ and the invariant consisting of this coordinate plus the sum of the labels of its set bits identifies it with a cube on at most $\sigma m$ bits.
Apply Lemma~\ref{lem:local_block} on the separate sites to keep just the zero to nonzero moves or their transposes.
For the latter conjugate by the product of the $\Omega_i$, which commute and act by permutations.
For $D$, fix all site symbols and ordinary controls.
This leaves a sum of at most $\sigma$ weighted shifts of $z$, covered by Lemma~\ref{lem:shift_recursion}.

Write $S:=m^r+1$. Since $\sigma+2\leq S\leq2^{256}\sigma+1$, the selected fraction
$\sigma(1-2/S)^{\sigma-1}/S$ exceeds $2^{-261}$.
As in Theorem~\ref{thm:exact_sparse_translations}, rounding the copy count to a power of two requires at most $2^{262}$ batches.
The site bits including rounding cost at most
\[
 1+\sigma(rm+\log S+\log N_{\rm ctrl})
 \leq 2^{12}\sigma^{1.01}+\sigma\log(2N_{\rm ctrl}).
\]
The cube padded to a power of two on at most $2\sigma m\leq8\sigma^{129/128}$ bits has the reserve of Lemma~\ref{lem:cube_near_linear}, so adding the reserve for $D$ fits the stated bound.
Each directed sum takes at most $2^{570}(1+\log \sigma)^{70}$ gates per entry by the same cube estimate as in Lemma~\ref{lem:shift_recursion}.
There are $2^{256}$ words per batch with $256$ directed sums and one middle operator each.
Including the additions, the cost is at most
\[
 2^{262+256+2}\cdot 2^{3000}(1+\log \sigma)^{300}\varpi,
\]
as required.
\end{proof}

\subsection{An exact computation of cube adjacency}

\begin{lemma}\label{lem:exact_cube_adjacency}
For $\nu\geq0$, ordinary adjacency on $n:=2^\nu$ bits has an exact implementation of cost at most $(1+\nu)^{70}$ rational linear gates per entry on at most $\lceil 2^{5404} n^{21/20}\rceil$ additional occupied bits.
\end{lemma}
\begin{proof}
Use direct summation through $\nu=255$, since $2^\nu\leq(1+\nu)^{70}$ in this range by concavity of $70\log(1+\nu)-\nu$.
Use the intervals $L<\nu\leq U$ of Lemma~\ref{lem:cube_planes} in order.
At each interval bound the cost simultaneously for all $\nu\leq U$ by $2^E$, where $E$ is the last column of its table.
Take $E=255$ at the initial endpoint.
The previous bound $B$ is at least $2^{255}\geq U^2$.
The colors in Lemma~\ref{lem:cube_planes} have $\nu':=\lceil\log D\rceil\leq L$, so the reduction in Lemma~\ref{lem:cube_step} costs at most $2^K B$.
The table gives $E\leq70\log(1+L)$, proving the cost claim for this interval.
Above the table apply induction on $\nu$ with Lemma~\ref{lem:cube_tail} and the same reduction.

At every step $\nu'\leq \nu-1$ and $p+\log \nu\leq 5400+\nu/20$.
The local reserve is at most
\[
 \nu^2+2^{\nu'}+\nu2^{\nu+p}\leq 2^{5401}2^{21\nu/20}
\]
bits by Lemma~\ref{lem:cube_step}.
Adding $\lceil2^{5404}2^{21\nu'/20}\rceil$ for the child fits the asserted reserve.
\end{proof}

\begin{lemma}\label{lem:cube_step}
Take $\nu\geq256$ rows with $a\leq \nu$ slots per row and one bit per slot.
Let $p\geq1$ sets of rows cover every subset of at most three rows.
For each set introduce a color bit for each way of choosing one slot in each of its rows.
A path chooses one slot per row and uses the $p$ colors given by its restrictions.
Let $D$ count all colors, put $\nu':=\lceil\log D\rceil$, and let $u,v$ count common slots and common colors for two independent uniform paths.
Suppose that
\[
 \E[2^{u+v}]\leq2^h,\qquad 0\leq h\leq \nu-2
\]
for an integer $h$.
Given adjacency on $2^{\nu'}$ bits at cost at most $B\geq \nu^2$ per entry, adjacency on $2^\nu$ bits costs at most $2^{h+10}p\nu B$ per entry with $\nu^2+2^{\nu'}+\nu2^{\nu+p}$ occupied bits beyond the child reserve.
\end{lemma}
\begin{proof}
For each path the move raises the bit on every selected slot and every one of its $p$ colors, leaving all other bits unchanged.
A full move has density $\theta:=2^{-\nu-p}$.
Sample $2^{-h-2}/\theta$ independent paths.
Given the move of one sample at a uniform address, each other sample conflicts at the source or target with probability at most $2\theta\E[2^{u+v}]$ by Lemma~\ref{lem:path_isolate}.
Thus with conditional probability at least one half the move is isolated at both ends.
The source slot weight has variance $\nu(a-1)/4\leq \nu^2/4$, so with probability at least three quarters it differs from its mean by at most $\nu$.
Therefore the expected fraction covered by isolated moves in this window is at least $2^{-h-4}$.
Fix such a sample and take the most frequent source weight among at most $2\nu+1\leq4\nu$ choices.
At most $2^{h+6}\nu$ batches suffice.

Apply the construction of Lemmas~\ref{lem:path_middle}--\ref{lem:path_route} with $U$ activated by a slot bit equal to one and with
\[
 \chi_\pi(\omega):=(-1)^{\sum_{v\in \pi} \omega_v}.
\]
The diagonal of Lemma~\ref{lem:path_middle} is still a fixed rational map.
In the subset-sum calculation of Lemma~\ref{lem:path_route} a changed bit outside $\pi$ cancels, since its two intermediate values give opposite signs and the same remaining operator.
All retained targets have slot weight exactly $\nu$ greater than all retained sources.
Hence the surviving term changes every bit of $\pi$ from zero to one, and by isolation the source and target are matched.
All $2^\nu$ intermediate words on $\pi$ now occur, and $\chi_\pi$ cancels their inverse subset-sum signs individually.
In Lemma~\ref{lem:path_actions}, for any two common rows of distinct paths and a third row distinguishing them, the set covering these rows supplies a common incident color for the two slots of the second path that does not change in the move of the first.
The same argument covers a repeated common row.
Thus the residual register translations commute and the controlled permutation of Lemma~\ref{lem:path_route} removes them.

Pad the color register to $2^{\nu'}$ bits.
If $\mathcal Q$ is adjacency on this padded register and $J$ counts the ones on the original $D$ bits, the directed sum on those bits is
\[
 Y=(\operatorname{comm}_J^2(\mathcal Q)+\operatorname{comm}_J(\mathcal Q))/2.
\]
Indeed the coefficient on an edge of weight difference $z$ is $(z^2+z)/2$.
Apply $\mathcal Q$ to the input, its product with $J$ and its product with $J^2$, then combine with diagonal scalings.
This costs at most $3B+5$ per entry.
For the diagonal $F$ of Lemma~\ref{lem:path_middle} compute
\[
 \sum_{j=0}^p(-1)^j\binom pjY^{p-j}FY^j
\]
by retaining $z_j=Y^j z_0$ and starting the accumulator at $Fz_0$. At step $j=1,\ldots,p$ apply $Y$ to the accumulator and add $(-1)^j\binom pj Fz_j$. Thus only $2p$ directed sums are used.
The factor $1/(2^pp!)$ is rational.
Including the subset sums, diagonal scalings and accumulations gives at most $2\nu a+2p(3B+5)+2p+2\leq16pB$ per batch.
The slots, padded colors and path addresses take the claimed numbers of bits.
\end{proof}

\subsection{Covers by affine planes}

\begin{lemma}\label{lem:cube_planes}
For $255<\nu\leq13864446$, take the first line of the following table with $\nu\leq U$.
Write $L$ for the preceding $U$, initially $255$.
There is a choice in Lemma~\ref{lem:cube_step} with the indicated $a,h$, with $p:=r(r^2+r+1)$ and with
\[
 \nu'\leq L,\qquad p+\log \nu\leq5400+\nu/20,\qquad
 2^{h+10}p\nu\leq 2^K.
\]
The last column starts at $255$ before the first line and increases by $K$ at each line.
It satisfies $E\leq70\log(1+L)$.
\[
\begin{array}{rrrrrr}
 U&r&a&h&K&E\\ \hline
392&7&14&41&69&324\\
484&11&246&4&34&358\\
847&11&49&26&57&415\\
1521&13&99&24&56&471\\
2890&17&333&14&48&519\\
5202&17&471&17&52&571\\
8381&17&983&14&50&621\\
12716&17&1510&14&50&671\\
19363&17&1480&20&57&728\\
28033&17&2160&20&58&786\\
38726&17&3140&19&57&843\\
56316&19&5430&16&55&898\\
79781&19&6830&18&58&956\\
111549&19&7680&22&62&1018\\
147649&19&12700&18&58&1076\\
219535&23&28900&12&54&1130\\
322161&23&33200&15&57&1187\\
454411&23&50500&14&57&1244\\
754377&29&121000&10&55&1299\\
1258910&31&261000&8&54&1353\\
2371108&37&572000&7&54&1407\\
5151388&47&2370000&5&54&1461\\
13864446&61&5150000&5&57&1518
\end{array}
\]
\end{lemma}
\begin{proof}
Each $r$ is an odd prime.
Let $R:=r^2+r+1$.
Assign rows to points of $\mathbb F_r^3$, allowing repetitions.
Use the sets of rows on the affine planes.
Every triple is covered.
There are $R$ directions of nonzero normals up to scaling, so $p=rR$ planes, with $R$ through each point.

Choose a nonsquare $\nu$ and use successive layers
\[
 (x,y,x^2-\nu y^2+c),\qquad x,y\in\mathbb F_r,
\]
cycling $c$ through $\mathbb F_r$ and stopping within the last layer if necessary.
A plane parallel to the third axis has $r$ points per layer.
For each other plane, completing squares reduces membership to $X^2-\nu Y^2=b$, with $b$ running once through the field per cycle.
There is one solution at zero and $r+1$ at every nonzero value by the norm map on $\mathbb F_{r^2}^*$, which raises to the $(r+1)$st power in a cyclic group of order $r^2-1$.
A complete cycle therefore contributes $r^2$ points per plane, and at most one whole layer of the remaining cycle has only one point on that plane.
Thus each plane contains between
\[
 m:=r(\lfloor(L+1)/r^2\rfloor-1)
 \quad\text{and}\quad
 b_*:=(r+1)\lceil U/r^2\rceil
\]
rows.
In particular $D\leq p a^{b_*}$.

Weighting the distribution of common slots by $2^u$ and normalizing gives independent indicators with success probability $\rho:=2/(a+1)$.
Write $I_P$ for the indicator of agreement everywhere on plane $P$.
Under this distribution,
\[
 \E[2^v]\leq\prod_P \E[2^{R I_P}]^{1/R}
 \leq(1+2^R\rho^m)^r.
\]
The first step is obtained by integrating one row at a time using H\"older's inequality with exponent $R$ on the $R$ factors involving that row.
Each integration replaces such a factor by its conditional $R$-norm.
The second step uses the minimum number of rows on each plane.

For clarity the numerical tests on each line are
\[
\begin{aligned}
 &a\leq L,\quad p a^{b_*}\leq 2^L,\quad 2^{R+1}r\rho^m\leq1,
 \quad (1+1/a)^U\leq2^{h-1},\\
 &20(p+\lceil\log U\rceil-5400)\leq L+1,\quad
 2^{h+10}pU\leq2^K,\quad 2^E\leq(1+L)^{70}.
\end{aligned}
\]
These follow by substitution using integer powers.
The last two tests on the first line give the original moment bound since $(1+1/a)^\nu$ is the normalizing factor and $(1+2^R\rho^m)^r\leq\exp(1/2)<2$.
\end{proof}

\begin{lemma}\label{lem:cube_tail}
For $\nu\geq2^{23}$ one can use Lemma~\ref{lem:cube_step} with $\nu'<\nu$, $p+\log \nu\leq5400+\nu/20$ and
\[
 2^{h+10}p\nu(1+\nu')^{70}\leq(1+\nu)^{70},
 \qquad (1+\nu')^{70}\geq \nu^2.
\]
\end{lemma}
\begin{proof}
Use $a:=\lceil \nu/4\rceil$, $b:=\lfloor(.288\nu)^{1/3}\rfloor$ nearly equal blocks of rows and all unions of one, two or three blocks as in Lemma~\ref{lem:path_isolate}.
Then $.65\nu^{1/3}\leq b\leq \nu^{1/3}$ and $p=(b^3+5b)/6\leq.049\nu$.
This gives the space estimate.
If $j$ blocks agree completely, then $v=(j^3+5j)/6\leq jp/b\leq j\lfloor \nu/b\rfloor$.
With the tilted distribution of Lemma~\ref{lem:cube_planes}, the moment of $2^v$ is at most
\[
 (1+(4/(a+1))^{\lfloor \nu/b\rfloor})^b\leq2.
\]
As the normalizing factor is at most $\exp(4)$, we may take $h=7$.

A single block gives $\nu'\geq\lfloor \nu/b\rfloor\log a\geq\sqrt \nu$.
On the other hand $D\leq p a^{3\lceil \nu/b\rceil}$, so for $x:=\log \nu\geq23$ we have
\[
 \frac{1+\nu'}{1+\nu}\leq
 \frac{3(x-1)}{.65\cdot 2^{x/3}}+4x2^{-x}
 \leq .51\cdot2^{-(x-23)/5}.
\]
For the last step evaluate at $23$ and observe that both summands decrease after multiplication by $2^{x/5}$.
The claimed contraction follows since $2^{17+46}(.51)^{70}<1$ and the decrease has exponent $70/5>2$.
\end{proof}

\section{The cost of one row reduction}\label{sec:cost_of_one_row_reduction}

\subsection{One step and its normalization}

\begin{theorem}\label{thm:single_row_reduction_bound}
Let $\varpi:=2^e$ with $e\geq1$. Work in characteristic zero with a product of cyclic groups of orders dividing $\varpi$, of total width $x$, with compatible roots as in Lemma~\ref{lem:row_widths_for_cyclic_products}. Use the triangular batches of Lemma~\ref{lem:composition_of_triangular_batches} and the weights of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}. For an integer $\nu\geq2$ put
\[
 \kappa:=\lceil\log(2\nu)/9.5\rceil,\qquad
 \rho:=\max\{1,\lfloor \kappa/2^{33}\rfloor\},\qquad
 U(\kappa):=2^{Z_{\rm ex}+600}(1+100\kappa)^{P_{\rm ex}+16},
\]
where $Z_{\rm ex},P_{\rm ex}$ and $C_s$ are as in Theorem~\ref{thm:exact_sparse_translations}. Assume $\varpi^2\leq \kappa$ and $x/\nu\geq U(\kappa)^2$. Use the parameters
\[
\begin{array}{c|ccccc}
 & \kappa\text{ at least}& \Lambda & s & \ell & R\\ \hline
 \text{binary }(\varpi=2)&100& 2 & \lfloor \kappa/2\rfloor &50& 2^{186}\\
 \text{mixed}&2^{20}& 7 & \lfloor \kappa/7\rfloor &184& 2^{456}.
\end{array}
\]
At each $0\leq t<e$ there are at most two child types of widths $u_t$ and $2^\ell u_t$, with
\[
 x/(\nu \varpi^{21})\leq u_t\leq 2^{72}x/(\nu \Lambda^t).
\]
If the child triangular costs per entry divided by the square root of their widths are at most $z$, the parent admits a triangular computation of cost per entry at most $R(1+z)\sqrt x$. One copy space per child type at each depth suffices, with ordered lengths multiplied to give $\ell_{\rm ord}$. Apart from child spaces the occupied bits are bounded by
\[
 2^{440}x/\nu+2^{10}(C_s+1)\nu^{14.2}.
\]
If exact child computations are also available with normalized costs at most $z_{\rm ex}$, the additional cost per entry for exact recovery is at most
\[
 2^{600}\kappa^4\ell_{\rm ord}\sqrt{x/\nu} (1+z+z_{\rm ex}).
\]
In the binary case with $\nu\geq2^{950}$ one may instead use direct sparse evaluation, replacing $U(\kappa)$ throughout by
\[
 U_{\rm dir}(\kappa,\nu):=2^{600}(1+100\kappa)^{16}\nu^{6.3}
\]
and the space bound by $2^{440}x/\nu+\nu^8$. In particular the required size condition in this case is $x/\nu\geq U_{\rm dir}(\kappa,\nu)^2$.
\end{theorem}
\begin{proof}
Write $U_*$ for the applicable value of $U(\kappa)$ or $U_{\rm dir}(\kappa,\nu)$. Use the profile of Lemma~\ref{lem:row_widths_for_cyclic_products} with rounding multiple $\Lambda^e$ instead of $\varpi^{20}$. The original size condition holds since $\varpi^2\leq \kappa$ and $x/\nu\geq U_*^2$. Thus $\beta_0\leq3x/(\nu \rho^2)$ and the padded last order gives $\beta_t\geq(e-t)x/(e\nu \rho^2\Lambda^t)$. With $u_t:=4\kappa^2 \beta_t$ and $1\leq \kappa/\rho\leq 2^{34}$ this gives the asserted bounds.

Apply Lemma~\ref{lem:explicit_cost_of_involution_shortening} to the $\rho^2$ involutions per row, using the single involution directly if $\rho=1$. As in Lemma~\ref{lem:active_rows_under_a_common_schedule}, partition the controls by the set of rows touched at a step.
On each part, each insertion or deletion sum expands into at most $2^{10\kappa}$ terms with at most $\kappa$ phases per term.
Indeed for $\rho>1$ the term count is at most $\nu2^{2^{31}\rho+2}$ by expanding two transitions per factor, and $2^{31}\rho\leq \kappa/4$. For $\rho=1$ the count is at most $2\nu$. Each term has a single weighted partial permutation on controls.

Lemmas~\ref{lem:row_phase_list_corrections}--\ref{lem:row_reduction_work_and_space} bound the price per entry of one such sum by
\[
 A':=U_*+2^{2\ell+20}\sum_{t<e} n_t\sqrt{u_t} z
 \leq 2^{2\ell+66}\sqrt{x/\nu} (1+z),
\]
where $n_t$ is the multiplicity from Lemma~\ref{lem:row_phase_list_corrections}. The same formula with $z_{\rm ex}$ gives $A'_{\rm ex}$. These allowances also apply to restrictions, scaled by the larger retained fraction of input and output subset controls, by Lemma~\ref{lem:row_reduction_work_and_space}.

Use the pass of Lemma~\ref{lem:involution_products_by_subset_transfers} on each part with $d>0$ active rows.
For each of its three exponentials the sum of binomial tail probabilities is at most $1+3\sqrt d/2$. The call and scaled accumulation each cost at most $A'$ times the corresponding fraction.
For deletion the calls use the preceding input fractions, and inserting the initial accumulation costs at most one further unit of $A'$. With two assignments the total is at most $60A'\sqrt d$. The exact correction by successive powers costs at most $2^{10}\ell_{\rm ord}(A'+A'_{\rm ex})$ per entry.
Averaging gives $\E[\sqrt d]\leq\sqrt{\nu\alpha}$ at a step touching fraction $\alpha$. Sum using $\sum\sqrt\alpha\leq2^{12}$ and at most $2^{22}\rho^4$ steps.
The remaining signed permutations, the two profile permutations and unpaired axes cost at most $2^{26}\kappa^4 \varpi^2$ per entry, covered by $U_*$. This proves both costs, and Lemma~\ref{lem:row_reduction_work_and_space} gives the space.
\end{proof}

\subsection{Sharing cyclic phases}

\begin{lemma}\label{lem:digit_construction_for_cyclic_phases}
Work in characteristic zero.
Let $L$ be a product of cyclic groups and use the pairing
\[
 \psi(\lambda,\mu):=\prod_i q_i^{\lambda_i \mu_i},
\]
with a fixed primitive root $q_i$ of the order of each factor.
For two homomorphisms from the data frequency group into $L$, write $\lambda,\mu$ for their values and $\upsilon:=\psi(\lambda,\mu)$.
The digit construction of Lemma~\ref{lem:ternary_digit_for_walsh_phases} holds with cells in $L$, a Fourier change on $L$ in place of the Walsh change, and $\upsilon$ in place of the binary sign.
\end{lemma}
\begin{proof}
Keep the same integer skew-symmetric matrix $\mathcal K$ and use
\[
 \mathcal S_u e_w:=\psi(\lambda,(\mathcal K w)_u)e_{w+e_u \mu}.
\]
Its inverse negates the shift and inverts the scalar, since $\mathcal K_{uu}=0$.
The same rank factorization and cancellation on the diagonal apply.
For an occurring pair $u,v$ the off-diagonal operation is
\[
 \upsilon \mathcal S_u^{-1}\mathcal S_v e_w=
 \psi(\lambda,(\mathcal K w)_v-(\mathcal K w)_u)e_{w+(e_v-e_u)\mu}.
\]
Indeed the shift in $\mathcal S_v$ contributes $\psi(\lambda,-\mathcal K_{uv}\mu)=\upsilon^{-1}$ in $\mathcal S_u^{-1}$.
The exponent argument is invariant under shifts along $e_v-e_u$ by skew symmetry.
Each indicated direction, $e_u$ or $e_v-e_u$, replaces one standard basis vector by an integral change of determinant $\pm1$.
It therefore gives a permutation of cell addresses also for $L$.
The Fourier change on the corresponding coordinate replaces the shift by a character in $\mu$.
The product with the remaining character in $\lambda$ is a character of the data frequency, giving a translation on the data.
Finally $\mathcal S_u(\upsilon \mathcal S_u^{-1}\mathcal S_v)\mathcal S_v^{-1}=\upsilon I$ as before.
\end{proof}

\begin{lemma}\label{lem:recursive_lists_for_cyclic_phases}
Work in characteristic zero.
Let $\varpi:=2^e$ with $e\geq1$, $\Lambda:=2^{20}$, $\kappa\geq\max\{16,\varpi^2\}$ and
\[
 L_t:=\prod_{i=1}^{e-t}(\mathbb Z/2^i\mathbb Z)^{n_{i+t}/\Lambda^t},
 \qquad \beta_t:=\log|L_t|,\qquad 0\leq t\leq e,
\]
where the $n_i$ are nonnegative multiples of $\Lambda^e$.
Use compatible roots of unity at successive orders.
Start with at most $2^\kappa$ lists of at most $\kappa$ phases of Lemma~\ref{lem:digit_construction_for_cyclic_phases} on $L_0$.
At depth $t$ pad each list with ones to $\kappa$ phases.
For its phases $\upsilon_j$ choose $c_j\geq0$ with $\sum_j c_j\leq\lfloor \kappa/\Lambda\rfloor$.
There is a rule for writing
\[
 \prod_j \upsilon_j^{-2c_j}
\]
as a product of at most two lists of at most $\kappa$ phases each on $L_{t+1}$.
For $0\leq t<e$ this rule can be iterated so that at each depth there are at most $2^{100\kappa}$ distinct lists, over all the choices and all the starting lists.
Also $\beta_t\leq \beta_0/\Lambda^t$.
\end{lemma}
\begin{proof}
For an occurrence of $\upsilon_j^{-2}$ discard the factors of order two.
In the remaining factors reduce both arguments modulo half their orders and negate the first.
By compatibility of the roots the product is unchanged.
Split the coordinates of each new order into $\Lambda$ consecutive equal parts, forming $\Lambda$ phases on $L_{t+1}$.
Divisibility holds for all the indicated depths, and the formula for $\beta_t$ gives its bound directly.
There are at most $\Lambda\sum_j c_j\leq \kappa$ resulting phases.
Omit padded identities throughout the construction.

To control the number of possible lists, retain an ordered forest of at most $4\kappa$ vertices with each current list.
Initially use a root for each original phase, recording the index of its starting list.
Current phases correspond to the leaves at depth $t$, ordered by depth-first traversal.
For each new phase attach one child to its parent, labeled by the part among the $\Lambda$ possibilities.
Retain repeated children in order and delete vertices that have no remaining descendant at the new depth, counting a vertex as its own descendant.
This gives at most $5\kappa$ vertices.
Split their depth-first order into two consecutive pieces as equally as possible.
For each piece retain the new leaves it contains and their ancestors.
Earlier vertices required by a piece lie on the ancestor chain of its first vertex, because each subtree is consecutive.
Thus each of the two resulting forests has at most
\[
 \lceil5\kappa/2\rceil+e\leq4\kappa
\]
vertices.
This proves the invariant, including when one list is empty.

The original list index and the subset of original root positions use at most $2\kappa$ bits.
The shape of the ordered forest is described by an opening and closing bit per vertex.
The labels on the edges use at most $20\cdot4\kappa$ bits.
These data specify the phases by following each retained chain, since reduction, negation and splitting are fixed.
Even allowing for variable lengths this gives at most $2^{100\kappa}$ codes.
\end{proof}

\begin{lemma}\label{lem:cyclic_phase_sum_at_one_node}
Work in characteristic zero.
Use the notation and lists of Lemma~\ref{lem:recursive_lists_for_cyclic_phases}.
At depth $t<e$ consider a sum over at most $2^{100\kappa}$ such lists of the product of the phases of a list times a control matrix.
Assume row and column sparsity at most $2^{c\kappa}$ in each matrix, with $c\geq110$ fixed.
There is a reduction to at most $656$ sums of the same form at depth $t+1$.
Each new sum acts on at most the current volume of entries.
The other calls have bounded total relative volume and consist of a bounded number of Fourier changes on $(L_t)^{4\kappa^2}$ and maps of row and column sparsity $2^{O(\kappa)}$.
Other work costs $O(1)$ per entry.
Apart from registers for the child calls and the implementations of these maps, the reduction uses $O(\kappa^2 \beta_t+2^{O(\kappa)})$ occupied bits.
Every branch acts by translations on the data between the changes of basis, with one occurrence of an original control matrix.
\end{lemma}
\begin{proof}
Put $w:=\kappa+2\lfloor \kappa/\Lambda\rfloor$.
Use the first $w$ slots of the $2\kappa$ by $2\kappa$ array of Lemma~\ref{lem:matching_paths_with_marker_pairs}, with the other slots left unused.
For clarity we count the repetitions.
Here $\theta=4^{-w}$ and the expected value of $4^u$ for the number $u$ of common rows is
\[
 (1+3/(2\kappa))^w\leq e^{1.51}<5.
\]
With $\lfloor1/(20\theta)\rfloor$ paths the conditional conflict probability in that proof is at most $1/2$.
The matching covers at least $(1/20-\theta)/2\geq1/41$ of the addresses.
Use the complete binary encoding of the tuple of digits as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}, losing at most a factor two.
Consequently at most $82$ batches suffice, each using an array of the original volume.

Use the polynomial of Lemma~\ref{lem:multilinear_polynomial_for_sign_products} on $w$ rows.
Its proof gives tolerance of $\lfloor \kappa/\Lambda\rfloor$ incorrect rows with the same bounds on term counts.
For each list $i$ substitute $\mathcal B=\upsilon_{ij}(I-\mathcal R)$ on the indicated rows of a path, now by Lemma~\ref{lem:digit_construction_for_cyclic_phases}.
For a monomial $\iota$, write the number of uses of column $j$ as $1+2c_j$.
Since the total degree is at most $w$, we have $\sum_j c_j\leq\lfloor \kappa/\Lambda\rfloor$.
Multiply this monomial by
\[
 \prod_j\upsilon_{ij}^{-2c_j}.
\]
Its phase factor is now precisely $\prod_j \upsilon_{ij}$.
After factoring this out, the polynomial in $I-\mathcal R$ is exactly the one in Lemma~\ref{lem:multilinear_polynomial_for_sign_products} with all correct signs equal to one.
The correction therefore has more than $\kappa/\Lambda$ erasures in each term.

The packing in Lemma~\ref{lem:packing_products_of_walsh_signs} applies to these terms with
\[
 2^{110\kappa}\delta^{\kappa/\Lambda}\leq1,
\]
choosing the absolute integer $\ell$ large enough that $2^{110}\delta^{1/\Lambda}\leq1$.
The exponent counts at most $2^{100\kappa}$ lists, $2^{4\kappa}$ paths and $2^{6\kappa}$ expanded terms per path.
On the packed labels the specified phase products are applied exactly by the last identity of Lemma~\ref{lem:digit_construction_for_cyclic_phases}, since $w\geq \kappa$.
No further correction is needed there.
The arguments grouping directions in Lemmas~\ref{lem:grouped_walsh_operations_with_marker_rises} and~\ref{lem:packing_products_of_walsh_signs} are unchanged, using the Fourier changes on all $4\kappa^2$ rows.

It remains to supply the monomial corrections before packing.
Index by $\alpha=(i,\iota)$, with at most $2^{104\kappa}$ choices.
Let $B_\alpha$ include the original control factor, scalar and sum over paths of this uncorrected monomial with the prescribed marker rises.
Let $P_\alpha,Q_\alpha$ be the two phase products of Lemma~\ref{lem:recursive_lists_for_cyclic_phases} for its correction, including the identity for an empty list.
They commute with every $B_\beta$ because they act by scalars at fixed data frequency.
We need $\sum_\alpha B_\alpha P_\alpha Q_\alpha$.
On two separate sets of occupied bits use the signed flips $\theta_\alpha,\theta'_\alpha$ of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
Put
\[
 \begin{aligned}
 X&:=\sum_\alpha\theta_\alpha B_\alpha,
 &Y_1&:=\sum_\alpha\theta_\alpha\theta'_\alpha P_\alpha,\\
 Y&:=Y_1\circ \Phi_2,
 &\Phi_2&:=\sum_\alpha\theta'_\alpha Q_\alpha .
 \end{aligned}
\]
Two applications of the signed-flip identity give the required sum as $X\circ Y$.
The map $X$ uses the same bounded number of changes and sparse maps as the uncorrected polynomial in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
For $Y_1,\Phi_2$ group equal lists and sum their signed permutations as a single control matrix.
Its row and column sparsity is at most $2^{104\kappa}$, independent of the preceding control matrices.
There are at most $2^{100\kappa}$ lists by Lemma~\ref{lem:recursive_lists_for_cyclic_phases}.
The two products use at most eight child calls per batch, hence at most $656$ altogether.
The additional bits and volume have the stated bounds by the same accounting as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
In particular each original control factor occurs in the uncorrected part only through $X$, and in the packed correction only at compression.
\end{proof}

\begin{lemma}\label{lem:shared_cyclic_phase_products}
Work in characteristic zero.
Take the starting lists of Lemma~\ref{lem:recursive_lists_for_cyclic_phases}, and let $L$ be the sum of their phase products times control matrices of row and column sparsity $2^{O(\kappa)}$.
Write $u_t:=4\kappa^2 \beta_t$ and $u:=u_0$.
There is a reduction using $O(u+2^{O(\kappa)})$ occupied bits, apart from the bits needed to implement the calls.
At depth $t<e$ the calls are Fourier changes on $(L_t)^{4\kappa^2}$ and maps with row and column sparsity $2^{O(\kappa)}$.
Their summed volume relative to the original volume is $O(656^t)$.
In particular the sum of relative volumes times the square roots of the Fourier widths is $O(\sqrt u)$.
The total relative volume of all sparse calls and the other work per entry are $\kappa^{O(1)}$.
For purely binary lists the sharing statement of Lemma~\ref{lem:shared_computation_of_walsh_multipliers} suffices without the divisibility hypothesis.

If the sparse maps are exact and the Fourier changes at depth $t$ have a common lower triangular implementation with $h_t$ diagonal blocks, one index per depth suffices.
The result has the form and restriction property of Lemma~\ref{lem:shared_computation_of_walsh_multipliers} with $\prod_{t<e}h_t$ diagonal blocks.
In particular Lemma~\ref{lem:exponential_correction_for_triangular_batches} applies under its hypotheses.
\end{lemma}
\begin{proof}
For binary lists use Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
Otherwise apply Lemma~\ref{lem:cyclic_phase_sum_at_one_node} at successive depths, taking the sparsity exponent there large enough to cover the original bound.
After $e$ steps the phases are identities, so each remaining sum is one sparse map of the stated sparsity.
Its volume, included in the last depth for the estimate, costs only a further absolute factor $656$.
The calls use disjoint occupied coordinates along a branch and reuse them after a return.
The sum of their required numbers of bits along a branch is
\[
 O(\sum_{t<e}(u/\Lambda^t+2^{O(\kappa)}))=O(u+2^{O(\kappa)}).
\]
Since $e=\log \varpi\leq\log \kappa$, the tree has polynomial size in $\kappa$.
Counting the calls at each depth gives the asserted volume bounds.
In particular
\[
 \sum_{t<e}656^t\sqrt{u_t}
 \leq\sqrt u\sum_{t\geq0}(656/1024)^t=O(\sqrt u).
\]

Use the same triangular copy index at each occurrence of a given depth, on coordinates separate from the occupied bits of the reduction.
For distinct depths take the lexicographic order on the product.
Sums and products give the asserted diagonal blocks.
The Fourier implementations act on cells and their triangular copies only and are repeated identically on the complementary coordinates.
The intervening operations preserve data frequencies and each branch uses a single original control factor by Lemma~\ref{lem:cyclic_phase_sum_at_one_node}.
Restriction at that factor has the same volume scaling as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
Indeed in $XY$ and $YX$ of Lemma~\ref{lem:cyclic_phase_sum_at_one_node}, only $X$ acts on the original controls.
Run the entire $Y$ on the retained input controls for $XY$ and on the retained output controls for $YX$.
This works even off the triangular diagonal since every operation inside $Y$ is repeated identically on those controls.
Restrict $X$ and the separate packed correction as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}, so the restriction does not incur a new factor at each depth.
For example, if $m$ is a width parameter with $\varpi\leq\log\log m$ and $h_t\leq\log\log m$ at every depth, then
\[
 \log(\prod_{t<e}h_t)\leq(\log\log\log m)^2=o(\log\log m).
\]
Thus the triangular length is at most $\log m$ for large $m$ in this case.
\end{proof}

\subsection{Products of commuting involutions}

\begin{lemma}\label{lem:involution_products_by_subset_transfers}
Over a field of characteristic zero let $\Omega_1,\ldots,\Omega_d$, $d\geq1$, be commuting involutions.
Use $d$ occupied bits indexed by subsets, and let $\partial_i^+$ insert $i$ when absent and be zero otherwise.
Let $\partial_i^-$ delete $i$ when present and be zero otherwise.
Put
\[
 \mathcal A^+:=\sum_i \partial_i^+\otimes \Omega_i,\qquad \mathcal A^-:=\sum_i \partial_i^-\otimes \Omega_i .
\]
Suppose $\mathcal D=\mathcal A^+,\mathcal A^-$ admits a triangular implementation $\widetilde {\mathcal D}$ with a common ordered index of length $\ell_{\rm ord}$, of cost at most $A\geq1$ per entry.
Suppose $\widetilde {\mathcal A^+}$ raises subset weight by one and $\widetilde {\mathcal A^-}$ lowers it by one.
Assume restriction to input and output sets of subsets costs at most $A$ times the larger retained fraction per original entry, for the same operators $\widetilde {\mathcal D}$.

Then the product $\prod_i \Omega_i$ admits a triangular implementation on the same index of cost $O(\sqrt d A)$ per entry.
If $\operatorname{comm}_{\mathcal D}(\widetilde{\mathcal D})=0$ for each $\mathcal D$ and the exact $\mathcal A^+,\mathcal A^-$ cost at most $A_{\text{ex}}$ per entry, an exact implementation costs at most
\[
 O(\sqrt d A+\ell_{\rm ord}(A+A_{\text{ex}}))
\]
per entry.
All operators are extended by the identity on unused copies.
\end{lemma}
\begin{proof}
Let $\mathcal E$ multiply a subset $S$ by $(-1)^{|S|}$ and let $\mathcal C$ complement it.
For one bit and an involution $\Omega$ we have
\[
 \begin{pmatrix}I&0\\ \Omega&I\end{pmatrix}
 \begin{pmatrix}I&0\\ 0&-I\end{pmatrix}
 \begin{pmatrix}I&\Omega\\ 0&I\end{pmatrix}
 =
 \begin{pmatrix}0&\Omega\\ \Omega&0\end{pmatrix}
 \begin{pmatrix}I&0\\ \Omega&I\end{pmatrix}.
\]
Multiplying over bits gives $e^{\mathcal A^+} \mathcal E e^{\mathcal A^-}=\mathcal C(\prod_i \Omega_i)e^{\mathcal A^+}$, since terms for distinct bits commute and the individual insertions and deletions square to zero.
Let $\mathcal M$ project onto the subsets of weight within $\sqrt d$ of $d/2$.
It commutes with $\mathcal C$ and keeps at least three quarters of the subsets by the variance $d/4$.
Insertions cannot leave this interval and return.
Consequently $\mathcal M e^{\mathcal A^+} \mathcal M e^{-\mathcal A^+}\mathcal M=\mathcal M$ and
\[
 \mathcal C \mathcal M e^{\mathcal A^+} \mathcal E e^{\mathcal A^-} \mathcal M e^{-\mathcal A^+}\mathcal M=(\prod_i \Omega_i)\mathcal M.
\]
The finite exponentials exist in characteristic zero.

First replace the three exponentials by those of $\widetilde {\mathcal A^+},\widetilde {\mathcal A^-},-\widetilde {\mathcal A^+}$.
Every diagonal block of the displayed computation still gives the desired product on $\mathcal M$.
Assign the occupied subset addresses to the retained addresses in at most two batches, filling unused places with zeros, and restore the assignment on the outputs.
These operations are identical on the ordered index.

Let $\beta$ be the largest weight retained by $\mathcal M$, and $Q_j$ the projection onto weights at most $j$.
For $e^{\widetilde {\mathcal A^-}}\mathcal M$ the $j$th power applied to the projected input lies in $Q_{\beta-j}$.
Compute the powers successively, adding their scaled contributions only on these sets.
For $\mathcal M e^{\sigma\widetilde {\mathcal A^+}}$, $\sigma=\pm1$, put $w_{\beta+1}:=0$ and compute
\[
 w_j:=Q_{\beta-j}(x/j!+\sigma\widetilde {\mathcal A^+} w_{j+1}),
 \qquad j=\beta,\beta-1,\ldots,0.
\]
The answer is $\mathcal M w_0$ since a discarded component would have weight above $\beta$ after the remaining insertions.
For $X$ of distribution $\operatorname{Bin}(d,1/2)$ each computation has cost per entry at most an absolute constant times
\[
 A\sum_{j\geq0}\Pr[X\leq \beta-j]
 =A\E[(\beta-X+1)_+]
 \leq A(1+\sqrt d+\sqrt{d/4}).
\]
This includes additions and scalings, since $A\geq1$.

For exact recovery, $\mathcal D-\widetilde {\mathcal D}$ is strictly triangular, so its $\ell_{\rm ord}$th power vanishes.
By commutation,
\[
 e^{\sigma \mathcal D}=e^{\sigma\widetilde {\mathcal D}}
 \sum_{j=0}^{\ell_{\rm ord}-1}\frac{\sigma^j(\mathcal D-\widetilde {\mathcal D})^j}{j!}.
\]
The polynomial commutes with the first factor.
Apply it before each projected insertion exponential and after the deletion exponential.
The factors $\mathcal M e^{\sigma\widetilde {\mathcal A^+}}$ and $e^{\widetilde {\mathcal A^-}}\mathcal M$ therefore retain their cost bounds.
The three unrestricted polynomial evaluations by successive powers cost $O(\ell_{\rm ord}(A+A_{\text{ex}}))$ per entry in total.
\end{proof}

\subsection{Reduction to shorter Fourier transforms}

\begin{lemma}\label{lem:row_widths_for_cyclic_products}
Let $\varpi:=2^e$, $e\geq1$, and let
\[
 G:=\prod_{i=1}^e(\mathbb Z/2^i\mathbb Z)^{m_i},
 \qquad N:=|G|,\qquad m:=\log N.
\]
Work over a field of characteristic zero containing a primitive $\varpi$th root, using compatible roots for the smaller orders.
Take $\nu\geq2$, $\rho:=\lceil\log(2\nu)\rceil$ and $\kappa:=C\rho$ for a sufficiently large absolute integer $C$.
Suppose
\[
 \varpi^2\leq \kappa,\qquad m\geq \nu \kappa^2 \varpi^{20}(1+e)^2.
\]
The Fourier transform on $G$ reduces to a product of $\nu$ rows of $\rho^2$ commuting involutions on disjoint registers.
The reduction uses $\nu \rho^2$ occupied bits and $O(1+\varpi^2)$ other operations per entry.
At fixed data frequency each involution is
\[
 \begin{pmatrix}0&\upsilon^{-1}\\ \upsilon&0\end{pmatrix}
\]
on its private bit, where $\upsilon$ is one phase on a common list group $L_0$ as in Lemma~\ref{lem:recursive_lists_for_cyclic_phases}.
For the corresponding $u_t:=4\kappa^2 \beta_t$, $\Lambda:=2^{20}$, we have
\[
 u_0=\Theta(m/\nu),\qquad
 \frac{m}{\nu \varpi^{21}}\leq u_t\leq\frac{u_0}{\Lambda^t}
 \quad(0\leq t<e).
\]
\end{lemma}
\begin{proof}
Pair coordinates of each order, leaving at most one unpaired for that order.
On the unpaired coordinates direct evaluation in succession costs $O(\sum_i2^i)=O(\varpi)$ per entry.
Distribute the pairs of each order as evenly as possible among $\nu \rho^2$ blocks.
For the common lists take
\[
 n_i:=\varpi^{20}\lceil\frac{\lfloor m_i/2\rfloor}{\nu \rho^2 \varpi^{20}}\rceil
   +{\bf 1}_{i=e}\varpi^{20}\lceil\frac{m}{e\nu \rho^2 \varpi^{20}}\rceil .
\]
Pad the projections of the paired frequencies into these lists by zero homomorphisms.
No extra data coordinates are required.
Then
\[
 \frac{m}{\nu \rho^2}\leq \beta_0=\sum_i i n_i
 \leq\frac{3m}{2\nu \rho^2}+O(\varpi^{20}(e+1)^2).
\]
Since $\Lambda^e=\varpi^{20}$, the divisibility holds.
At depth $t<e$ the last summand in the profile alone gives $\beta_t\geq (e-t)m/(e\nu \rho^2\Lambda^t)$.
Together with $e\leq \varpi$ and Lemma~\ref{lem:recursive_lists_for_cyclic_phases}, this gives all the width claims.

For a block with two halves indexed by a group $L$, write $\upsilon:=\psi(\lambda,\mu)$, where $\lambda,\mu$ are the respective frequencies and $\psi$ is the pairing of Lemma~\ref{lem:digit_construction_for_cyclic_phases}.
The multiplier $\mathcal F$ with symbol $\upsilon$ has physical matrix
\[
 \mathcal F[(u,w),(x,y)]
 =|L|^{-1}\psi(x-u,w-y)
 =|L|^{-1}\psi(u,-w)\psi(x,-y)\psi(x,w)\psi(u,y).
\]
Indeed the Fourier sum over $\lambda$ first forces $\mu=u-x$, giving the first expression.
Thus output exchange, diagonal scalings and this multiplier give the two Fourier transforms.
Reflection on the second half conjugates $\mathcal F^{-1}$ to $\mathcal F$.
Use the displayed involution, followed by a bit flip, to obtain $\mathcal F$ on bit zero and $\mathcal F^{-1}$ on bit one.
Reflect before and after this pair of operations on the bit-one slice.
The resulting action is $\mathcal F$ on both copies.
All preprocessing across the blocks combines into a single weighted permutation, and the same holds for postprocessing.
\end{proof}

\begin{lemma}\label{lem:active_rows_under_a_common_schedule}
Consider $\nu$ rows of $\rho^2$ block involutions as in Lemma~\ref{lem:row_widths_for_cyclic_products}.
Use identical control schedules from Lemma~\ref{lem:shortening_products_of_commuting_involutions} on the rows, with independent row controls.
For an addition touching a fraction $\alpha$ of each row's controls, the control space partitions into invariant parts for the corresponding involutions.
On a part with $d$ active rows the product reduces to the product of those $d$ commuting involutions.
For a uniform choice of controls,
\[
 \E[d]=\nu\alpha,\qquad \E[\sqrt d]\leq\sqrt{\nu\alpha}.
\]
If the involution on the touched controls of one row has $L$ terms with at most $b$ block factors per term, each sum $\mathcal A^+,\mathcal A^-$ of Lemma~\ref{lem:involution_products_by_subset_transfers} has at most $d L 2^b$ terms at fixed data frequency.
Each term is a weighted partial permutation of the controls times a product of at most $b$ phases.
\end{lemma}
\begin{proof}
Negate the source of each control addition to make an involution, keeping the sign change separately as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
On untouched controls the involution is the identity, and both endpoints of every transfer lie in the touched controls.
Partition by the set of rows in those touched states.
On each part the active restrictions commute because they operate on disjoint rows.
The expectation follows by summing their inclusion probabilities, and Cauchy--Schwarz bounds the square root.

At fixed frequency each block involution in Lemma~\ref{lem:row_widths_for_cyclic_products} has two private bit transitions, with coefficients a phase and its inverse.
Expanding a product therefore gives at most $2^b$ weighted partial permutations, since an inverse phase just negates one list.
Each active row has one insertion or deletion on its subset bit, fixing the other subset bits.
Multiplying by this partial permutation and summing over the $d$ rows gives the stated count.
\end{proof}

\subsection{Phase lists and their correction}

\begin{lemma}\label{lem:row_phase_list_corrections}
Put $w:=\kappa+2s$. In the mixed case the phase products in Lemma~\ref{lem:recursive_lists_for_cyclic_phases} can be corrected using one child list per monomial on three successive levels and two on every fourth level.
At any depth there are at most $2^{13.6\kappa}$ possible lists.
With the correction pairings performed over all matching batches together, the call multiplicity is at most
\[
 n_t:=2^t3^{\lfloor t/4\rfloor},\qquad
 \sum_{t\geq0} n_t7^{-t/2}<400.
\]
In the binary case use $n_0=1$, at most $2^{10\kappa}$ lists, and no child corrections.
\end{lemma}
\begin{proof}
For multiplicities $1+2c_j$ in a monomial, $\sum_j c_j\leq s$. Each of the $c_j$ occurrences of an inverse square becomes seven phases by halving the orders and subdividing as in Lemma~\ref{lem:recursive_lists_for_cyclic_phases}. Keep the initial list index and a pruned ordered forest, recording just the selected parents of these seven-tuples.
At the first step each occurrence is a root labelled by its initial position, in nondecreasing order.
At later steps each occurrence becomes a child labelled by its subdivision number from one to seven.
Retain repeated occurrences, discarding padded identity factors throughout.
Delete vertices without descendants on the newest layer, counting a vertex as its own descendant.
The newest parents specify the current list by reading their implicit seven children in order.
The list has length at most $7s\leq \kappa$.

A step adds at most $s$ vertices.
Every fourth step split the depth-first order in half and keep in each half its newest parents with their ancestors.
Earlier vertices needed by the second half are ancestors of its first vertex.
Hence a forest of size $b$ gives two forests of size at most $\lceil b/2\rceil+e$. Induction bounds the size immediately after each split by $4s+2e+2$, and the size at any processed level by $7s+2e+2$, since the fourth addition is split immediately.

If there are $I$ internal vertices and $L$ leaves then $I\leq6s+2e+2$ by the count one step earlier on nonsplitting steps and the total size bound on splitting steps, and $L\leq s$. The $\kappa$ root multiplicities and the $I$ internal outdegrees minus one sum to $L$. To specify the shape we also have to locate the internal vertices.
The common leaf depth determines these locations.
Read the outdegrees in depth-first order, giving every vertex above that depth the next positive outdegree and ending each branch at the known depth.
Use a weak composition into $\kappa+I$ bins followed by the base-seven string of edge labels.
Write $H_2$ for binary entropy.
Since $e\leq\log \kappa$, allowing $10\log(2\kappa)$ bits for lengths and empty lists, the extra bits per $\kappa$ are at most
\[
 (1+\delta_\kappa)\log 7+(2+\delta_\kappa)H_2(1/14)+10\log(2\kappa)/\kappa<3.6,
 \qquad \delta_\kappa:=(2\log \kappa+2)/\kappa.
\]
Indeed $\kappa+I+L\leq(2+\delta_\kappa)\kappa$ and the number of compositions is at most $\binom{\kappa+I+L}L$. This proves the claim about lists.

In Lemma~\ref{lem:cyclic_phase_sum_at_one_node} index the uncorrected term by the list and monomial $\alpha$. Include in $B_\alpha$ all path sums, projections and assignments over the matching batches of Lemma~\ref{lem:packing_row_corrections}. The scalar correction $P_\alpha$ or $P_\alpha Q_\alpha$ at fixed data frequency is independent of those choices and commutes with every $B_\beta$. Perform the signed-flip pairings of Lemma~\ref{lem:cyclic_phase_sum_at_one_node} outside the matching batches.
With one list the identity is $X\circ Y$ for $X=\sum_\alpha\theta_\alpha B_\alpha$ and $Y=\sum_\alpha\theta_\alpha P_\alpha$. This uses two child calls.
With two lists write $A\circ B:=(AB+BA)/2$ and use two independent sets of signed flips.
Compute
\[
 (\sum_\alpha\theta_\alpha P_\alpha)\circ
 ((\sum_\alpha\theta_\alpha\theta'_\alpha B_\alpha)
 \circ(\sum_\alpha\theta'_\alpha Q_\alpha)).
\]
The inner pairing gives $\sum_\alpha\theta_\alpha B_\alpha Q_\alpha$ and the outer one gives the desired sum.
This uses two calls for the first list and four for the second, with four direct applications.
Group equal child codes, summing their signed permutations.
Thus the multiplicity has the stated bound and the sum is at most $4/(1-48/49)=196$. Binary inverse squares are identities.
\end{proof}

\begin{lemma}\label{lem:packing_row_corrections}
Use the digit construction of Lemmas~\ref{lem:ternary_digit_for_walsh_phases} and~\ref{lem:digit_construction_for_cyclic_phases} with $w:=\kappa+2s$, $d':=3^\ell$, rank $r':=2^\ell$, and the parameters of Theorem~\ref{thm:single_row_reduction_bound}. At most $50$ matching batches suffice.
The packed correction can use exactly $s+1$ compressed digits per term, and the digit labels can be reused across paths.
The middle of the packing requires at most ten Fourier changes of width $u_t$ and at most $2w+20$ sparse operations.
\end{lemma}
\begin{proof}
Use $w$ slots with $2\kappa$ rows each.
Give each row a single marker bit.
A path raises that bit in every selected row.
With $\theta:=2^{-w}$, the overlap moment of Lemma~\ref{lem:matching_paths_with_marker_pairs} is now $(1+1/(2\kappa))^w<3$. Taking $\lfloor1/(12\theta)\rfloor$ paths bounds the conditional conflict probability at the two endpoints combined by $1/2$. The matched fraction is at least $(1/12-\theta)/2>1/25$. Encoding all digits by a single binary string loses less than a factor two.

In the direct polynomial attach marker rises on all path rows, including a rise on unused rows of the path via its control factor.
Restrict inputs to matched sources and outputs to corresponding targets.
In the packed correction compress by full path rises, restrict the middle to matched targets, then expand by full path falls and retain matched sources.
Each source has only its matched path, and the corresponding target has only that same predecessor.
Restore both outputs in common order.
In particular the middle marker identifies the path, and disjoint injections are needed only within a path.

The number of distinct monomials in the polynomial of Lemma~\ref{lem:multilinear_polynomial_for_sign_products} on $w$ rows is at most
\[
 \sum_{a=0}^s\binom w{\kappa+2a}\binom{\kappa+a-1}a
 =[X^{2s}](1+X)^{2s}(1-X)^{-\kappa}.
\]
Indeed the selected rows occur in increasing column order, and the column multiplicities are $1+2c_j$. Evaluating the series at $1/5$ in the mixed case bounds this count by $6^{2s}(5/4)^\kappa\leq2^{1.061\kappa}$. At $1/3$ the binary bound is $4^{2s}(3/2)^\kappa\leq6^\kappa$.

After factoring out the phase product as in Lemma~\ref{lem:cyclic_phase_sum_at_one_node}, expand each monomial's product of $I-\mathcal R$ in row order, stopping immediately on the $(s+1)$st erasure.
The terms with one through $s$ erasures cancel by Lemma~\ref{lem:multilinear_polynomial_for_sign_products}. Indeed no stopped term has any component of those degrees.
Each remaining error has exactly $s+1$ erasures and a suffix of unexpanded $I-\mathcal R$ factors.
Record the list, monomial, erased subset, and the tuple with rank indices at those $s+1$ positions.
The number of subsets is at most $\binom w{s+1}$. In the mixed case its logarithm is at most $(9/7)H_2(1/9)\kappa+4<0.66\kappa$. In the binary case it is at most $2H_2(1/4)\kappa+2$. These follow by increasing the upper argument to $9\kappa/7$ or $2\kappa$ in the entropy bound and using the derivative of $H_2$ for the one-unit rounding.
The logarithm of the required fraction of digit labels divided by $\kappa$ is therefore bounded respectively by
\[
 \begin{aligned}
 &13.6+1.061+0.66-(184/7)\log(3/2)<0,\\
 &10+\log 6+2H_2(1/4)+2/\kappa-25\log(3/2)<0.
 \end{aligned}
\]
Thus the injection exists.

In the middle, apply the phase product as in Lemma~\ref{lem:packing_products_of_walsh_signs} by three stages using six changes.
For the unexpanded suffix apply the simultaneous digit-controlled $\mathcal S_v$, then the tensor of $I-PQ$ on those digits, then the simultaneous digit-controlled $\mathcal S_u^{-1}$, using the rank factors of Lemma~\ref{lem:ternary_digit_for_walsh_phases}. This gives precisely the product of $I-\mathcal R$. Permute cells conditionally on the current digits before and after each controlled stage, so one coordinate per row needs changing.
This takes four further changes.
The middle tensor acts on one digit at a time within the labelled tuples, leaving the compressed digits alone.
Its labels retain the list, monomial, path and erased subset throughout.
This proves the bounds.
\end{proof}

\subsection{Grouping directions and counting sparse operations}

\begin{lemma}\label{lem:fourier_volume_and_sparsity_per_node}
At one node of Lemma~\ref{lem:row_phase_list_corrections}, the sum of the relative Fourier volumes, weighted by the square root of the width divided by $\sqrt{u_t}$, is at most $2^{2\ell+20}$. The number of sparse operations and the remaining weighted work per entry are each at most $2^{2\ell+30}\kappa^2$. Each sparse operation has at most $2^{59\kappa}$ terms per row and column, counting parallel translations separately.
\end{lemma}
\begin{proof}
For the direct polynomial separate the control factor first by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, indexing by list, path and monomial.
This factor carries all marker rises of unused rows on the path.
A used row has a sum of digit transitions from $v$ to $u$ with the corresponding operation $\mathcal H_{uv}$ and a marker rise.
For $(I-\rho)^{\otimes\ell}$ each off-diagonal pattern translates a ternary word by a fixed nonzero vector in $\{0,1\}^\ell$, choosing the cyclic orientation appropriately.
Each translation decomposes into cycles of length three.
Number the three edges of each cycle.
Group edges by pattern and edge number, using at most $B:=3\cdot2^\ell$ groups.
Within a group the edges form a matching with disjoint input and output digit sets.

At one group choose the same cell direction $e_v-e_u$ at both endpoints of the edge $v\to u$. Complete the basis as in Lemma~\ref{lem:digit_construction_for_cyclic_phases}, with arbitrary choices at unused digits.
The conditional permutations for changing and restoring coordinates therefore agree on each edge.
In the changed basis, each term applies a partial digit permutation and a translation on the data, fixing the transformed cells.
A row not used by a term acts by the identity.
One Fourier change on all rows and its inverse suffice.

At each bisection of the group set distribute the active rows between the two halves, summing over all subsets going left.
In either half keep the product of the row sums over that half for the rows assigned to it.
Across the two halves all factors commute even for different terms.
A collision at a row gives zero in both orders by the same marker rise, and distinct rows commute at fixed data frequency.
Apply the signed-flip identity of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} with the current index extended by the subset.
Assign all inherited signed flips to just one child and use fresh flips at each split.
At a fixed leaf the history is specified by the first level at which each row left the branch, or its survival to the leaf.
This determines all the subsets on that branch and all the signed flips needed there.
Thus the index count for a leaf or split is at most
\[
 2^{13.6\kappa+2.6\kappa+w}(2+\lceil\log B\rceil)^w < 2^{40\kappa}.
\]
Here we took the larger list and monomial bounds across the two regimes.

For compression and expansion enumerate the digit endpoint at the $s+1$ erased positions, as in Lemma~\ref{lem:packing_products_of_walsh_signs}. Separate the digit and control matrix first, including the marker moves on the remaining rows of the path.
On the cell side the directions now have fixed indices.
The operation $\mathcal S_v$ or its inverse can be grouped over any set of indices for which the skew matrix of Lemma~\ref{lem:digit_construction_for_cyclic_phases} vanishes between all members, taking unprescribed entries zero.
In fact all corresponding shifts are within the selected coordinates, and the signs or characters depend only on coordinates outside the set.
Take all binary words of weight $\lfloor\ell/2\rfloor$ as a subset of ternary words.
Two distinct words of that weight differ in both orientations, hence neither directed edge occurs.
Every translate in the ternary group has the same property.
The set has size at least $2^\ell/(\ell+1)$. Choosing independent uniform translates and bounding the expected number of missed words gives a cover by at most
\[
 B':=\lceil(\ell+1)(3/2)^\ell(1+\ell\ln 3)\rceil
\]
translates.
Resolve overlaps by assigning each index to its first set.
Pad the selected coordinate count to $2^\ell$ by using fresh occupied coordinates for the padding so that signs never depend on them.
A change of width $2^\ell u_t$ and its inverse suffice for each group.

The index count in compression or expansion is at most
\[
 2^{L\kappa+w}(d')^{s+1},\qquad
 L:=\begin{cases}
 13.6+1.061+0.66&\text{mixed},\\
 10+\log 6+2H_2(1/4)+2/\kappa&\text{binary}.
 \end{cases}
\]
It is below $2^{59\kappa}$ in both cases.
Each term on the cell side is a partial permutation with weights.
On the digit side the sum of control degrees over all lists is at most $2^{15\kappa}$, since these controls are originally partial permutations and later group at most $2^{(13.6+1.061)\kappa}$ signed permutations.
Use the rank factors
\[
 P=\begin{pmatrix}1&0\\0&1\\-1&-1\end{pmatrix},
 \qquad Q=\begin{pmatrix}1&-1&0\\0&1&-1\end{pmatrix}
\]
before tensoring.
For each list, path, monomial and erased set, the sum over digit endpoints has degree at most $2^{\ell(s+1)}$ in either direction.
Indeed the full endpoint determines its digit choice and the rank endpoint has at most that many choices, by the row and column bounds on the tensor factors.
The label placement is injective for a fixed term.
Signed flips do not increase these counts since each allowed choice fixes the flip.
Hence the control degree is at most
\[
 2^{15\kappa+w+2.6\kappa+2\kappa+\ell(s+1)}<2^{59\kappa}.
\]
The direct control factor satisfies the same bound without the digit cost.
The packed middle takes at most $d'$ terms at a single digit and the final identity phases have total degree at most $2^{15\kappa}$.

Balanced bisection on $b$ groups costs at most $4b^2$ leaf calls, by two uses of each child at each split.
Including the initial control separation and both Fourier changes, four direct applications and one each of compression and expansion per batch cost at most
\[
 50(64B^2+32(B')^2 2^{\ell/2}+10)\leq2^{2\ell+20}
\]
in weighted Fourier volume, since $B'\leq2^{123}$ or $2^{41}$ respectively.
The same counting of leaves and internal nodes, with at most ten scalar or sum operations per split, the sparse middle operations and weight $\varpi\leq\sqrt \kappa$, gives the stated bound for the other work.
\end{proof}

\begin{lemma}\label{lem:row_reduction_work_and_space}
For a single insertion or deletion sum in Theorem~\ref{thm:single_row_reduction_bound}, all work other than child changes costs at most $U(\kappa)$ per entry, or $U_{\rm dir}(\kappa,\nu)$ in the direct variant.
The nonchild space bound there holds.
These implementations preserve the restriction and commutation properties of Lemmas~\ref{lem:shared_cyclic_phase_products} and~\ref{lem:exponential_correction_for_triangular_batches}.
\end{lemma}
\begin{proof}
The markers, digits, subset bits, private bits and row controls apart from signed flips need at most $2^{20}\nu \kappa^2$ bits, using Lemma~\ref{lem:explicit_cost_of_involution_shortening}. A split uses at most one signed-flip bit per index.
By Lemma~\ref{lem:fourier_volume_and_sparsity_per_node} and its proof at most $2^{59\kappa}$ such bits suffice per split, including the correction pairings.
There are at most $2^{2\ell+30}\kappa^2$ splits per node and at most $8\kappa^3$ nodes including the final sparse leaves, since $e\leq\log \kappa$. Thus the logarithm of the control dimension $N_c$ is at most
\[
 2^{20}\nu \kappa^2+8\kappa^3 2^{2\ell+30}\kappa^2 2^{59\kappa}
 \leq 2^{63\kappa}\leq \nu^7,
\]
using $\log \nu\geq9.5\kappa-10.5$. The cells and their padding require at most
\[
 (3^\ell+2^\ell)\sum_{t<e} u_t\leq 2^{440}x/\nu
\]
bits, by reuse after each return.

At a sparse call the cell values are fixed in the current basis.
On each such slice the map consists of control edges carrying scalars and translations of the data.
Count parallel edges separately as in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node}. Theorem~\ref{thm:exact_sparse_translations} applies directly on the shared data register.
Different fixed cell values can be processed separately on the same reserve.

By $\log \nu\geq9.5\kappa-10.5$ and $\kappa\geq100$, $2^{59\kappa}\leq \nu^{6.3}$. Consequently we may use degree $\lfloor \nu^{6.3}\rfloor$ and side $N_c$ in the reserve formula.
The common reserve uses at most
\[
 C_s(\nu^{13.23}+\nu^{6.3}\log(2N_c))\leq 3C_s \nu^{14.2}
\]
bits.
The cost per sparse operation per entry is at most $2^{Z_{\rm ex}}(1+100\kappa)^{P_{\rm ex}}+2^{20}\varpi$. Multiplying this cost plus one by $8\kappa^3 2^{2\ell+30}\kappa^2$ gives at most $U(\kappa)$. For direct evaluation, each operation costs at most $2\nu^{6.3}$ gates per entry in the binary case and requires no further copies.
The same multiplication gives at most $U_{\rm dir}(\kappa,\nu)$, with at most $\nu^7$ control bits apart from cells.

For each depth and width use the same child verification index on all occurrences, and order the product of these indices lexicographically.
Every branch at fixed data frequency contains a single original control factor.
All other operations act identically on the original controls, including the conditional digit changes and the correction children.
In particular the factors outside the designated control group may be run on the retained input or output controls on the corresponding side, as in Lemma~\ref{lem:shared_cyclic_phase_products}. The control factor itself is implemented exactly with the prescribed restriction.
This proves the scaled volume assertion also off the diagonal.
Child changes act on cells and their own copies only.
Thus each branch preserves data frequencies, and after fixing a frequency the coefficient of the control factor acts only on auxiliary coordinates.
The repeated private rise or fall annihilates products in the same row, and distinct rows use disjoint original controls.
The commutation in Lemma~\ref{lem:exponential_correction_for_triangular_batches} follows.
\end{proof}

\section{Terminal costs for Walsh transforms and cyclic products}\label{sec:terminal_costs}

\subsection{The two terminal estimates}

\begin{theorem}\label{thm:terminal_bounds_for_walsh_and_cyclic_transforms}
For $u\geq \operatorname{tow}_2(248)$ the following bounds on cost per entry divided by $\sqrt u$ hold for triangular batches of width $u$ on at most $\operatorname{tow}_2((1+u)^{1024})$ copies.
\begin{enumerate}
\item[(a)] For Walsh and any integer $65\leq j\leq650$ the bound is
$2^{j+11}+2^{63-j}\Psi(u)$.
If $\Psi(u)\leq 2^{600}$, one also has the bound $2^{32.779}$.
\item[(b)] For a product of cyclic groups of orders dividing $\varpi=2^e\leq u^{1/4}$ in the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} the bound is $2^{62.54}$, provided $\Psi(v)\leq 2^{600}$ for every $v\geq1$.
\end{enumerate}
\end{theorem}
\begin{proof}
\textbf{Proof of Part (a).}
Use Lemma~\ref{lem:terminal_step}(a) with $A_*=0$, $B_*=\Psi(u)$ and $c=12$.
Since $1.79<2^{11}$ and $2.01(2j+69)2^{21.86}<2^{60}$, this implies the stated estimate. The required rational Walsh circuits are available by definition, with one copy.
Here $\Psi(u)\geq1$, since each output of the two-point transform requires a separate gate.

For the second bound, fix $R\geq u$ with $\Psi(R)\leq2^{600}$.
Put $U_i:=\operatorname{tow}_2(90+10i)$, $B_0:=2^{600}$ and use the following choices.
\[
\begin{array}{c|rrrrrrr}
 i&1&2&3&4&5&6&7\\ \hline
 j_i&315.74&174.15&103.06&67.29&49.27&40.17&35.58\\
 \log B_i&317.58&175.997&104.905&69.141&51.119&42.025&37.432
\end{array}
\]
\[
\begin{array}{c|rrrrrrr}
 i&8&9&10&11&12&13&14\\ \hline
 j_i&33.26&32.08&31.49&31.19&31.04&30.96&30.92\\
 \log B_i&35.111&33.938&33.345&33.045&32.894&32.817&32.779
\end{array}
\]
In each column direct substitution gives
\[
 1.79\cdot2^{j_i}+2.01(2j_i+69)2^{21.86-j_i}B_{i-1}\leq B_i.
\]
For $0\leq i\leq14$ and $U_i\leq x\leq R$ we claim a rational triangular Walsh batch of cost at most $B_i\sqrt x$ per entry on at most $\operatorname{tow}_2((1+x)^{12+i})$ copies.
The case $i=0$ holds by the definition of $\Psi(R)$.
For $i\geq1$ all needed widths $v\leq x$ have cost at most $U_{i-1}+B_{i-1}\sqrt v$ on at most $\operatorname{tow}_2((1+v)^{11+i})$ copies by induction, using ordinary binary stages at cost $v$ per entry for $v<U_{i-1}$.
Since $U_i=U_{i-1}^{1024}$ we have $U_{i-1}\leq x^{.001}$.
Apply Lemma~\ref{lem:terminal_step}(a) at $x$ with $A_*=U_{i-1}$, $B_*=B_{i-1}$, $c=11+i$ and $j=j_i$.
The displayed inequality and the increase by one in the copy exponent prove the claim.
Take $R=u$ and extend rational gates to the given field.

\textbf{Proof of Part (b).}
Apply the claim of Part (a) with $R=u^2$ after fourteen steps.
Ordinary stages below $U_{14}$ again give the required additive allowance.
Since $u\geq U_{15}$, Lemma~\ref{lem:terminal_step}(b) applies with $A_*=U_{14}$, $B_*=2^{32.779}$ and $c=26$.
This gives $2^{29.76+32.779}<2^{62.54}$ and copy exponent $2\cdot26+1=53$.
\end{proof}

\subsection{One reduction using triangular Walsh batches}

\begin{lemma}\label{lem:terminal_step}
Let $u\geq \operatorname{tow}_2(90)$, $0\leq A_*\leq u^{.001}$, $B_*\geq1$ and $c\geq12$.
Suppose that at each integer width $v\geq1$ up to the limit specified below a rational triangular Walsh batch has cost at most $A_*+B_*\sqrt v$ per entry on at most $\operatorname{tow}_2((1+v)^c)$ copies.
Then the following bounds hold for triangular batches at width $u$, with costs per entry divided by $\sqrt u$.
\begin{enumerate}
\item[(a)] With limit $u$, the rational Walsh bound is
$1.79\cdot2^j+2.01(2j+69)2^{21.86-j}B_*$ on at most $\operatorname{tow}_2((1+u)^{c+1})$ copies, for any real $29\leq j\leq650$.
\item[(b)] With limit $u^2$, the bound for Fourier transforms on products of cyclic groups of orders dividing $\varpi=2^e\leq u^{1/4}$ in the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} is $2^{29.76}B_*$ on at most $\operatorname{tow}_2((1+u)^{2c+1})$ copies, without any hypothesis on $\Psi$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:triangular_sparse_maps_with_signed_translations} for sparse calls. In both cases for $s\leq2^{50}\sqrt u$ we have
\[
 (1+A_*)2^{2^{80}}s^{.99}\leq\sqrt u
\]
since $.004\log u\geq 2^{80}+51$.

\textbf{Proof of Part (a).}
Put $m:=\lfloor u/56\rfloor$ and divide the first $56m$ bits into groups of size $56$.
On group $i$ let $\Omega_i$ be its Walsh transform times $2^{-28}$.
These maps are commuting rational involutions, each costing $57$ gates per entry by ordinary stages and one scaling.
Give each group a separate bit and put
\[
 Z:=\prod_{i=1}^m(I+\partial_i^+\Omega_i).
\]
Use the two-list identity of Lemma~\ref{lem:terminal_whole} with one block per group.
Indeed if $D$ is the product of the signs on zero and $S$ is the simultaneous flip, then $A=ZD$ and
\[
 (SA)^2SD=(I\otimes\prod_i\Omega_i)Z .
\]
Thus two applications of $Z$ suffice, with signed permutations and one final scaling, since $Z$ has identity diagonal in increasing bit weight.
Apply the remaining fewer than $56$ stages separately.

Put $Q:=\lfloor 2^{-j}\sqrt u\rfloor$ and $\ell_{\rm cut}:=Q+1$.
Compute $Z$ on $\ell_{\rm cut}$ copies using the $\ell_{\rm cut}$ offsets of Theorem~\ref{thm:triangular_walsh_batch_bound} on the $m$ private bits.
Explicitly, in a copy put cuts just before weights $i\in\{1,\ldots,m\}$ of its residue class modulo $\ell_{\rm cut}$.
In each interval keep only the output of that interval on the input supported there.
For an interval ending before weight $i$, subtract from this truncated output its projection $\Theta_i$ onto the columns of $Z$ of weight at least $i$ in the column basis of $Z$.
Indeed the complete output has zero projection there, whereas the omitted tail is supported on weights at least $i$ and hence belongs to this subspace by invertibility and triangularity.
The last interval needs no correction.
The uncorrected outputs have disjoint support and each $i$ occurs once across the copies.
Lemma~\ref{lem:private_bit_weight_thresholds} applies with prime field $\mathbb Q$, $m\geq2^{32}$ and $W=57$.
In particular its monomial shifts in Lemma~\ref{lem:unique_recovery_over_laurent_series} are wires on coefficient labels, and only rational gates occur.
Including one subtraction for each projection, the cost per entry averaged across offsets is at most
$(20.51+57/2+1)m/\ell_{\rm cut}=50.01m/\ell_{\rm cut}$.

For the truncation let $\widehat{\partial}_i^+$ agree with $\partial_i^+$ except that it vanishes on moves crossing a cut.
The operators $\widehat{\partial}_i^+\Omega_i$ commute, since all moves increase weight by one and both orders test the same cuts.
Consequently $\prod_i(I+\widehat{\partial}_i^+\Omega_i)$ gives the truncated map.
Use Lemma~\ref{lem:walsh_lengths} with parameter $Q$ and divide the $m$ indices into its $\rho^2$ groups of size at most $b':=\lceil m/\rho^2\rceil$.
On each group multiply its product by the sign of its weight parity.
This sign conjugates each $I+\widehat{\partial}_i^+\Omega_i$ in that group to its inverse and commutes with the other groups.
The resulting involutions therefore commute, and a single sign layer restores the desired product.

Use the marked graph of that lemma, keeping all marked internal addresses as states.
Its transfers from mark to next mark have altogether at most $2^Q$ terms, counting endpoints as in that proof.
The tests restrict each term to a partial permutation on the controls.
The relative state dimension is at most $10^{-6}$ since the sum of cube roots of its internal marked fractions is below $.01$.
The transfers between states are strictly forward.
After cancelling repeated involutions, a term uses at most $Q$ groups, and at most $Q$ insertions survive since an interval contains at most $\ell_{\rm cut}$ weights.
Each insertion allows at most $2^{56}$ choices in either direction.
Thus both degrees of the transfer matrix, also in direct sum over offsets, are at most
\[
 1+2^Q 2^{56Q}\sum_{i=0}^Q\binom{Qb'}i
 \leq 1+2^{57Q}(b'\exp(1))^Q .
\]
Here the binomial sum bound follows by evaluation at $1/b'$.
Since $Q\geq .999\cdot2^{-j}\sqrt u$ and $Q/\rho\leq261$, we have
\[
 b'\leq 1+(261/.999)^2 2^{2j}/56<2^{2j+10.26}.
\]
With $57+10.26+\log(\exp(1))+3/Q<69$ this gives $\ell_\sigma\leq s:=\lfloor(2j+69)Q\rfloor$.
The needed widths are at most $2^{34}s^2\leq 2^{56-2j}u\leq u$.

Use Lemma~\ref{lem:terminal_companion} with the identity on states.
Take the sparse diagonal and then the companion diagonal, giving the full path sum for the truncated map.
Next take the threshold diagonal, giving $Z$ on every offset and restoring the graph controls.
Use these ordered factors in common for both applications, with all other operations identical on their copies.
Triangularity is preserved under composition, and on their diagonal the private weight order gives the required Walsh product.
Including at most $150$ gates per entry for the remaining stages, signs, endpoint scalings and companion overhead, the total per entry is at most
\[
 \begin{aligned}
 100.02m/\ell_{\rm cut}+2.01P_2(s)+150
 &\leq (1.79\cdot2^j+2.01(2j+69)2^{21.86-j}B_*)\sqrt u ,
 \end{aligned}
\]
since $100.02/56<1.787$ and $j\geq29$.

\textbf{Proof of Part (b).}
The required widths are at most $\lceil2^{34}s^2\rceil\leq u^2$ for $s\leq2^{50}\sqrt u$.
The weighted cost for each sparse map is at most $P_2(s)+2^{50}\varpi$ by Lemma~\ref{lem:triangular_sparse_maps_with_signed_translations}.
Pair axes of equal order, leaving at most $e(e+1)/2$ bits unpaired as in Lemma~\ref{lem:weighted_triangular_batches_for_cyclic_products}.
On a pair with matrix $F$ on each axis use the involution $(F\otimes F^{-1})P$ where $P$ exchanges the two coordinates.
Swapping the inputs and reflecting and scaling the second output recovers $F\otimes F$ since $F^2$ is the order times reflection.
Thus no private bits are needed in the paired width $u'$, so $u/2\leq u'\leq u$.
Direct evaluation on the unpaired axes costs at most $4\varpi^2$, and the two endpoint maps are weighted permutations.
Take $\varrho:=6\cdot128^k$ largest with $k\geq1000$ integral and $\varrho\leq u^{1/3}/16$.
Thus $\varrho>u^{1/3}/2048$.
Group the pairs consecutively up to width $\varrho$.
All groups except possibly the last have width above $\varrho-2e$, so their number $g$ satisfies $u/(2\varrho)\leq g\leq1.001u/\varrho$.

Use Lemmas~\ref{lem:forward_involution_graph_on_the_diagonal} and~\ref{lem:triangular_decomposition_with_common_digits} below with radix two.
We explain why these graph constructions apply over our field.
By Lemma~\ref{lem:terminal_whole} the two-list computation on private bits gives the product of the commuting involutions on its triangular diagonal.
All their restrictions are on addresses, their other grouping identities are those of Lemma~\ref{lem:marked_paths_for_commuting_involutions}, and their counting estimates are independent of the coefficients.
The exchange uses binary addresses even in characteristic zero.

Apply Lemma~\ref{lem:forward_involution_graph_on_the_diagonal} to the $g$ group products.
For its padded length $r^2$ we have
\[
 32\varrho\leq r<2^{17}\varrho,\qquad r\sqrt \varrho\leq1.003\sqrt u
\]
by $\sqrt g\leq r\leq1.002\sqrt g$.
Cancel pairs of equal involutions within each transfer term and order the remaining groups in one fixed order.
There are at most $2^{64r}$ terms of length at most $3.2r$.
Use one common register of $\varrho$ bits and $4\varrho$ private bits per group.
Expand a term by Lemma~\ref{lem:sparse_reduction_of_small_matrix_products}, using the two maps of Lemma~\ref{lem:triangular_decomposition_with_common_digits} around the suffix at each height.
Stop on first exceeding total height $31.4r$, even for a crossing at the last group.
Since one height is at most $\varrho$, the total is at most $31.5r$.
Intermediate fractions multiply on the disjoint external labels, with the common register retained once.
By the height moment in Lemma~\ref{lem:triangular_decomposition_with_common_digits} the stopped volume relative to the transfer dimension is at most
\[
 2^{64r-2.75\cdot31.4r}\sum_{1\leq j\leq3.2r}2^{6.8j}
 \leq 2^{-.4r}\leq2^{-3\varrho}.
\]

Keep completed terms as single transfers.
For each stopped prefix add its intermediate space as a state between the endpoints of the term, restricted to the domain of its partial control permutation.
Use its two maps as transfers and the exact remaining suffix as state action.
The source determines the destination, so the new states can be ordered strictly between their respective endpoints.
The original state action is the identity.
Consequently the state recursion in Lemma~\ref{lem:terminal_companion} is nilpotent.
The internal dimension is at most $.031+1.031\cdot2^{-3\varrho}<.032$ times the input dimension.
Direct evaluation of all suffixes costs at most $1.031\cdot3.2r2^\varrho2^{-3\varrho}\varpi\leq\varpi$ per input entry.

There are at most $2^{128r}$ prefixes including the terms, since compositions of doubled height through $63r$ need at most $63r+1$ bits.
In a stopped prefix each group occurs once on each side.
In a completed term its two maps enclose only operations on the common register and other groups.
Thus the aggregate estimate of Lemma~\ref{lem:triangular_decomposition_with_common_digits} applies in both directions.
Counting also the other endpoint of the common register, the three transfer types and rounding gives
\[
 \ell_\sigma\leq5+128r+\varrho+22.74r\sqrt{3.2\cdot31.5\varrho}\leq 2^{7.85}\sqrt u .
\]

Apply Lemma~\ref{lem:terminal_companion} and take the sparse and companion diagonals in that order.
In the resulting path sum give the private indices of later groups priority over earlier groups, all before the outer graph controls.
To check a transfer, work backwards through its groups.
At any fixed prefix and chosen height, a stopped suffix is exact.
Otherwise by induction the suffix is triangular on the later indices with its exact action on their diagonal.
The enclosing two maps leave those indices unchanged.
On that diagonal the exact suffix acts only on other groups, so it commutes past the two maps.
Summing over heights therefore gives the whole exchange before taking the current private diagonal.
This proves the induction, including when the stopping decision depends on the height.
Sums and products preserve this triangularity.
The outer graph on the resulting diagonal gives the desired product on its own diagonal.

With $s:=\lceil 2^{7.85}\sqrt u\rceil$, the total cost per entry including the unpaired axes and endpoint maps is at most
\[
 1.032(P_2(s)+2^{50}\varpi)+16\varpi^2
 \leq2^{29.76}B_*\sqrt u .
\]
Here the first term of $P_2(s)$ and $2^{50}\varpi$ are each at most $\sqrt u$, and $1.032\cdot2^{7.85+21.86}<2^{29.756}$.

For the copies in both parts use the estimate of Lemma~\ref{lem:triangular_sparse_maps_with_signed_translations}.
There are at most two distinct sparse matrices, with the same ordered batch reused at every companion step for a given matrix. In these calls the logarithmic sparsity parameters are at most $2^{50}\sqrt u$ and the sides including controls are at most $2^{2^{55}u}$.
Indeed in Part (b) the exchange bits use at most $4g\varrho+\varrho$ bits and the shortening controls at most $2^{10}r^2$, where $g\varrho\leq r^2\varrho\leq2u$.
Both initial sparse calls have no extra translation coordinates.
Thus $10+s+\log(2N)\leq2^{144}u$ in each call at side $N$.
Since $(2^{144}u)^{10}<(1+u)^{11}/2$, the sum of the copy logarithms apart from the supplied Walsh batches, including the threshold bits, the at most $4+4\log N$ companion bits per call and remaining occupied bits, is at most $2^{(1+u)^{11}}$ by Lemma~\ref{lem:composition_of_triangular_batches}.
There are at most $2^{40}(1+u)^4 2^{2^{100}u+23}\leq2^{u^2}$ supplied Walsh batches.
For $k=1,2$ respectively their widths are at most $u^k$.
The logarithm of the product of all copy lengths is therefore at most
\[
 2^{(1+u)^{11}}+2^{u^2}2^{(1+u)^{kc}}\leq2^{(1+u)^{kc+1}}.
\]
\end{proof}

\subsection{Grouping and counting the paths of cyclic products}

\begin{lemma}\label{lem:terminal_band}
For even $n\geq2^{100}$ and $0<t\leq.2$, the fraction of binary strings of length $n$ with weight within $t\sqrt n$ of half is at least
\[
 2(t-1/\sqrt n)\cdot.7978(1-2(t+.0001)^2).
\]
If a product on these bits and separate data coordinates is lower triangular in an order refining increasing weight, with a common diagonal block, one may retain any subset of the strings at the two ends with the same conclusion.
\end{lemma}
\begin{proof}
For $n=2b$ write $p_n:=2^{-n}\binom n b$.
The consecutive ratios show that $\sqrt{2b}p_{2b}$ increases and $\sqrt{2b+1}p_{2b}$ decreases.
At $b=10000$ both are between $.7978$ and $.80$, by direct substitution.
At distance $k$ from the middle the ratio to the middle probability is
\[
 \prod_{i=1}^k\frac{b-i+1}{b+i}\geq 1-\frac{2k(k+1)}n .
\]
There are at least $2(t\sqrt n-1)$ weights in the band, proving the bound.
Injecting and projecting on the same strings takes a principal block submatrix, which retains both the order and the diagonal.
\end{proof}

\begin{lemma}\label{lem:terminal_whole}
Over any field, a list of commuting involutions acting on data may be grouped into blocks, replacing each block by one instruction on a fresh bit as in Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
Two lists on these bits, with signs and permutations, suffice on a triangular batch whose diagonal is the desired product.
This rule may be iterated on whole lists with separate bits for distinct groupings, restricting the bits at the ends of each grouping as in Lemma~\ref{lem:terminal_band}.

In the resulting path graph, let the height be the maximum of a fixed minimum and the test values at visited positions rounded strictly upwards to a fixed grid, with the minimum on that grid.
The tests depend only on private addresses and positions.
One may factor the graph as a sum of two-part traversals with this height and a specified cut position.
For fixed heights and cuts the rise decisions on each traversed part can be recorded in order, in either direction.
When a full traversal is separated at the cut by operations preserving the private labels, one record of its decisions suffices for the two parts together.
\end{lemma}
\begin{proof}
Let $W_i$ be the block products, $A$ the product of their $\mathcal B(W_i)$ on the respective bits, $S$ the simultaneous flip and $D$ the product of the signs on zero.
We have
\[
 (SA)^2SD=(SA)^3AD=(I\otimes\prod_i W_i)AD ,
\]
where the first step uses $A^2=I$ and the second uses the cube identity of Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
The diagonal of $AD$ is the identity and every other term raises weight.
For nested groupings give the deeper bits priority.
Each complete substitution is triangular with the required diagonal before evaluating the enclosing lists.
Taking that diagonal gives the same two-list identity on the older bits.
This proves the assertion by induction, since restricting the endpoint labels preserves triangularity.

At minimum height cut at the initial position.
For a larger height cut at the first test reaching the preceding grid point.
Require all earlier tests below that point and all tests below the height.
These are restrictions on the respective sides of the cut, and each path is counted once.
Sum over the address at the cut, keeping the full common data register if present.
No triangularity of the two parts separately is needed.

At fixed starting address the deterministic bits, flips and positions of the next instructions are known once each stay or rise is specified.
For reverse traversal use the inverse partial permutation of the chosen edge, with the decision at the corresponding branch in reverse order.
Thus a prescribed endpoint position terminates the record unambiguously, and unused decision positions can be padded by zeros.
At a cut the record can continue using the unchanged private labels, independently of any changes on the common register.
In counting external choices, a basic instruction is charged all its possible moves over arbitrary common values.
\end{proof}

\begin{lemma}\label{lem:terminal_lengths}
The following estimates apply to the grouping graphs of Lemmas~\ref{lem:marked_paths_for_commuting_involutions} and~\ref{lem:terminal_whole}.
\begin{enumerate}
\item[(a)] Start with blocks of equal size and use either two lists on a triangular batch or three lists for an exact product.
Within each list subdivide into equal parts and group consecutive instructions within each part in equal blocks, assuming divisibility.
Continue for finitely many levels and then expand the remaining nested instructions.
For a segment with fixed positions at its ends, if at most $M$ nonbasic instructions are visited and at most $q$ rises made, with integers $1\leq q\leq M$, at most $(\exp(1)M/q)^q$ records suffice.
For each record the control map is a weighted partial permutation times a fixed product of basic factors.
\item[(b)] On an even set of $n\geq2^{100}$ uniform independent bits, either one-sided tail at deviation $t\sqrt n$ has probability at most $.21\exp(-2t^2)/t$ for $1\leq t\leq11$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Proof of Part (a).}
At each grouping the instructions in a list commute, since the blocks use disjoint older instructions and the new bits are separate.
At the expansion of $\mathcal B(W)$ a stay skips the whole block, and a rise opens its constituent list.
Thus at a fixed level the number of instructions opened by rises is at most the block size times the number of such rises.
For a segment beginning inside the expansion add the already open ancestors and count the roots of the expansion separately.
The graph uses a fixed chronological order.
Recording stays and rises as in Lemma~\ref{lem:terminal_whole} determines the path between fixed positions, including any fixed portion of an ancestor.
The number of padded records is at most
\[
 \sum_{i=0}^q\binom Mi\leq(M/q)^q(1+q/M)^M\leq(\exp(1)M/q)^q .
\]
Each chosen control edge is a partial permutation, and tests only restrict its domain.
The basic factors along a fixed path are specified by that path.

\textbf{Proof of Part (b).}
Put $k:=\lceil t\sqrt n\rceil$.
The product in Lemma~\ref{lem:terminal_band} is at most $\exp(-2k^2/(n+2k))$, by bounding each denominator by $n/2+k$ and summing $2i-1$.
Successive probabilities beyond this weight decrease with ratio at most $(n/2-k)/(n/2+k+1)$.
The upper tail is therefore at most
\[
 \frac{.80}{\sqrt n}\exp(-2k^2/(n+2k))
 \frac{n/2+k+1}{2k+1}\leq\frac{.21}{t}\exp(-2t^2),
\]
since $2t^2-2k^2/(n+2k)\leq4t^2k/n<.001$.
Symmetry gives the other tail.
\end{proof}

\begin{lemma}\label{lem:terminal_short_top}
In the grouping of Lemma~\ref{lem:terminal_lengths}(a) use two top lists on $v=r^2$ bits.
Suppose the first list stays above weight $v/2-cr$ and the second below $v/2+cr$, allowing equality.
Test for upward deviation at the intervening flip before complementing the bits.
At depth $j\geq2$ test the inherited sets and those of the parent on entry for downward deviation and on exit for upward deviation, using separate end positions.
Use threshold $t_j$ times the square root of the tested size at depth $j$, including $t_1$ at the flip.
Suppose the $t_j$ are positive and nondecreasing.
Let $H_l$ count level-$l$ rises on a segment with no internal mark.
Suppose the inherited set at level $l$ in each node at depth $j\geq l$ has size at most $V_l G^{l-j}$ with $V_1=v$, $G>1$.
For $T:=t_2+\sum_{j\geq2}G^{(1-j)/2}(t_j+t_{j+1})$ and $n_l$ lists at depth $l$, we have
\[
 \begin{aligned}
 H_1&\leq2+r\max\{2(c+t_1),c+T,2(T-t_2)\},\\
 H_l&\leq2+\sqrt{V_l}(2n_l t_l+4\sum_{j\geq l}G^{(l-j)/2}t_{j+1})
 \qquad(l\geq2).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Inherited bits of a given level can only rise within a node that inherits them, since the internal flips act on newer bits.
On a list strictly inside the segment the two endpoint tests therefore bound the rises by $2t_l\sqrt{V_l}$ at its own level $l\geq2$.
At each depth there are at most two intervals containing segment ends.
In a depth-$j$ interval with just one end, bound its complete children together by comparing the internal end of the parent with the test on the parent set at the nearer end of the complete children, measured from the segment end.
This costs at most $(t_j+t_{j+1})\sqrt{V_l G^{l-j}}$ for $j\geq2$.
If both ends are in the interval use the two parent tests bracketing the complete children, at cost at most $2t_{j+1}\sqrt{V_l G^{l-j}}$.
Descend on the remaining boundary portions.
An expanded instruction can also contribute a rise of its own bit on entry before the constituent children, at most once per boundary at any given level.
Using $t_j\leq t_{j+1}$ gives the asserted higher-level estimate.

If the top flip lies strictly inside, its test and complementation bound each list by $(c+t_1)r$ rises on the top bits.
Otherwise only one list contributes.
In the first list use the lower weight cutoff and the exit test on the parent at the last complete depth-two child strictly inside the segment.
This costs at most $(c+t_2)r$.
Beyond that child one boundary contributes at most $(T-t_2)r$ apart from entry rises, by the preceding comparison.
Read the argument in reverse for the second list.
If there is no complete depth-two child strictly inside, follow both boundaries from depth two, descending together while they coincide.
The comparison using the two tests on the complete children then costs at most twice the single boundary allowance.
This proves the first estimate as well.
\end{proof}

\subsection{Combining the transfers on a triangular batch}

\begin{lemma}\label{lem:terminal_companion}
Let the input and output each have dimension $n\geq1$ and let a state have dimension $a\leq n$.
Suppose
\[
 C=\begin{pmatrix} F&U\\V&D\end{pmatrix}
\]
maps input and state to output and state, and $P$ is a linear map on the state with $DP$ nilpotent.
If $C$ has a triangular batch on $\ell_{\mathrm{tri}}$ copies of total cost $L$, then
\[
 F+UP(I-DP)^{-1}V
\]
has a triangular batch on $\ell_{\mathrm{tri}}(2n)^4$ copies at cost per entry at most
\[
 L/(\ell_{\mathrm{tri}}n)+(\operatorname{cost}(P)+a)/n+M.
\]
Here $\operatorname{cost}(P)$ is the cost for a single exact application, and $M$ is the maximum gate weight, taken as one for rational gates.
\end{lemma}
\begin{proof}
Set $d:=(2n)^4$ and take the companion matrix $J$ of $(z-1)^d$ with subdiagonal ones and final column $(c_i)_{i=1}^d$, as in Lemma~\ref{lem:triangular_solution_of_sparse_linear_systems}.
First suppose $C$ is exact.
For inputs $x_1,\ldots,x_d$ seek outputs $z_i$ and states $y_i$ satisfying
\[
 \binom{z_i}{y_i}=C\binom{x_i}{P(y_{i-1}+c_i y_d)},\qquad y_0=0 .
\]
There is a unique solution since $I-J\otimes DP$ has a finite geometric inverse.
In an ordered basis triangularizing $J$ below the diagonal, all its diagonal entries are one.
The input to output map is thus lower triangular with diagonal blocks $F+UP(I-DP)^{-1}V$.

To execute the equations, substitute the state recurrence into the last equation.
Reversing the companion polynomial at $DP$ and using $(DP)^a=0$ for a nonempty state gives
\[
 (I-DP)^d y_d=\sum_{k=0}^{a-1}(DP)^k Vx_{d-k}.
\]
Thus $y_d$ is obtained by one fixed dense map of the last $a$ inputs, with cost at most $2Ma^2n\leq Mdn$.
For an empty state omit this step.
With this value in hand run through $i=1,\ldots,d$ once.
Each step uses at most $a$ rational gates for the sum and one application each of $P$ and $C$.

For a triangular implementation of $C$ perform these steps on the same $\ell_{\mathrm{tri}}$ copies throughout, with the dense map, the state sums and $P$ applied identically on each copy.
In the ordered basis for those $\ell_{\mathrm{tri}}$ copies every step is lower triangular and its diagonal computation is the exact step just proved.
Place this copy index first, then the companion index in its triangularizing basis.
The resulting diagonal blocks are the required maps, and dividing the stated costs by $\ell_{\mathrm{tri}}dn$ proves the estimate.
\end{proof}

\subsection{Binary phases}

\begin{lemma}\label{lem:rank_one_binary_phases}
For binary phases in Lemma~\ref{lem:ternary_digit_for_walsh_phases}, one can use $d=2^\ell$ values with rank one for every $\ell\geq1$.
At a row of the direct polynomial of Lemma~\ref{lem:fourier_volume_and_sparsity_per_node} one needs at most $d$ groups of directions.
For compression or expansion with prescribed endpoints one needs at most $d$ groups as well.
All changes have one binary cell per row.
\end{lemma}
\begin{proof}
Use the all-ones matrix in place of $(I-\rho)^{\otimes\ell}$, factored as a column times a row of ones.
Take the skew matrix with entries one above and minus one below the diagonal.
Modulo two both orientations give one, so the cancellation in Lemma~\ref{lem:ternary_digit_for_walsh_phases} works on every off-diagonal pair.
Index the digits by $\mathbb F_2^\ell$ and group directed pairs by their nonzero difference.
Each group is a permutation made of disjoint transpositions.
Both orientations of a transposition use the same cell direction $e_v+e_u$, so the conditional changes in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node} use one cell.
For a prescribed endpoint $v$ use the direction $e_v$ and group by $v$.
\end{proof}

\subsection{Counters for permutations with signs and translations}

\begin{lemma}\label{lem:swap_counters}
Use $A\geq2$ controls, $D\geq0$ binary data bits, $r\geq1$ formal weights and a power of two $H\geq2$.
Consider the finite group of formal monomial maps specified on $(z,w)$ by
\[
 (z,w)\mapsto(\sigma z,w\oplus \eta_z),\qquad
 (-1)^{b_z+\ell_z w}{\bf t}^{e_z},
\]
where $\sigma$ permutes the controls, $b_z$ is a bit, $\ell_z$ a binary linear form, and $e_z\in(\mathbb Z/H\mathbb Z)^r$.
Formal factors multiply by adding their exponents modulo $H$, with no evaluation at field elements.
For $k$ involutions generating a subgroup $\mathcal U$ and $0<\epsilon<1$ put
\[
 B:=\lceil A^2\ln(2kA/\epsilon)\rceil,\qquad C:=A(B+2D+1+rH).
\]
The conclusions of Lemma~\ref{lem:encoding_finite_groups_by_counters} about multiplication and commutation hold with at most $kC$ counters of any common length $\lambda$ divisible by $H$.
Each permutation $P_i$ and its inverse agree off fractions at most $\epsilon$ with $Q_i$ and its inverse, respectively, where each $Q_i^{\pm1}$ uses at most $C$ layers of disjoint unit shifts selected by strictly preceding counters.
\end{lemma}
\begin{proof}
Use a block per generator, encoding a formal map $f$.
Its initial counters encode $\sigma$ as an ordered product of transpositions to powers given by their parities.
The remaining counters encode the entries of $\eta,\ell,b$ by parity and of $e$ by residues modulo $H$, in that order.
All products on counters listed in increasing order have the earlier factors on the left.
If $p$ is the product of all preceding blocks, the intended update at block $i$ is left multiplication by $g:=p^{-1}g_i p$.
Write $\tau,\xi,c,m,h$ for its permutation, shifts, sign constants, linear forms and exponents.
The composite $gf$ has parameters
\[
 \tau\sigma,\quad
 \eta_z\oplus\xi_{\sigma z},\quad
 b_z+c_{\sigma z}+m_{\sigma z}\eta_z,\quad
 \ell_z+m_{\sigma z},\quad
 e_z+h_{\sigma z}.
\]
In particular the four additive updates use only preceding parameters.
Execute them in reverse counter order, before changing $\sigma$, by at most $A(2D+1+rH)$ conditional unit shifts, taking ordinary representatives for increments modulo $H$.

To update $\sigma$, decompose the involution $\tau$ into disjoint transpositions in order of smaller endpoint.
Give each of at most $A$ transpositions a subblock of $B$ initial counters.
Fix independently uniform transpositions $a_j$ for these counters.
For a prescribed transposition $\rho$ choose the first position $j$ in its subblock satisfying
\[
 u_j a_j u_j^{-1}=\rho,\qquad u_j:=\prod_{v<j} a_v^{x_v},
\]
using the prefix of the permutation part of this block.
Increment all chosen counters.
Each increment multiplies every later prefix on the left by its prescribed transposition.
It leaves all selected positions and failures unchanged, since it preserves its own first match and commutes with the later prescribed transpositions.
Thus each subblock increment is one layer of shifts as claimed.
On complete success $\sigma$ becomes $\tau\sigma$.

Take $Q_i$ to be all the indicated operations, skipping missing transpositions, and $P_i$ to be $Q_i$ on complete success and the identity otherwise.
These are permutations since $Q_i$ is a product of permutations preserving success.
For a fixed address each trial with an assigned transposition, conditional on the preceding choices, has probability $1/\binom A2$ of success.
Hence the expected sum of failure fractions over all blocks is at most $kA\exp(-B/A^2)\leq\epsilon/2$.
Fix a realization attaining this bound.
All tests depend only on residues modulo $H$, so this choice works for all indicated lengths.

Let $\pi_0$ be the product of all blocks.
On success $P_i$ multiplies $\pi_0$ and every later block prefix on the left by $g_i$.
For $i<i'$ with commuting generators the update at $i'$ depends on earlier blocks only through the conjugate of $g_{i'}$, which is unchanged on either success or failure at $i$.
Conversely the later move leaves all earlier blocks fixed.
This gives exact commutation.
Choose one representative $a$ in each right coset $\mathcal U a$ and put $\pi(x):=\gamma$ when $\pi_0(x)=\gamma a$.
Then $\pi$ takes values in $\mathcal U$ and obeys the same left multiplication on success.
\end{proof}

\begin{lemma}\label{lem:swap_route}
Let $T_h$ be $n$ formal monomial maps of the preceding type on $N$ controls and $D$ data bits, each exponent vector being zero or a single unit vector.
Suppose the $k=2\nu$ write and erasure involutions act on these coordinates and a register of size $D_0$, permuting register fibers and inducing $T_h$ on the initial fiber $o$ by the word $R_h$ of Lemma~\ref{lem:encoding_bit_flips_with_counters}.
Use $A:=ND_0$ controls and take $H$ the least power of two at least $16n$.
On each of $F$ separate sets of counters use Lemma~\ref{lem:swap_counters} with
\[
 B_0:=2n\nu F,\qquad \epsilon:=1/(8B_0),
 \qquad \lambda:=\text{the least power of four at least }(HCB_0)^5 .
\]
Suppose a matched block sums $n$ counter words, each of length at most $2\nu$ per set, and on one designated set these words implement the letters of $R_h$.
The same counter order works for every choice of the designated set.
With prescribed nonzero values of the $r$ weights, this block gives a triangular batch of $\sum_h T_h$ evaluated at these weights by endpoint monomial maps and additional corrections costing at most $2^{35}M$ per entry, where $M$ is the maximum gate weight.
\end{lemma}
\begin{proof}
For $g\in\mathcal U$ let $\phi(g)$ be the formal data and control map induced by $g^{-1}$ from the fiber $o$ to its image fiber, identifying both with the common space.
Since $R_h$ preserves that fiber,
\[
 \phi(R_hg)=\phi(g)T_h^{-1}.
\]
On the designated counters use $\phi(\pi(x))$ at the input and its inverse at the output with the respective current addresses $x$.
To evaluate the endpoint maps first multiply every $\phi(g)$ by the same formal scalar $\mathbf t^{v}$.
Use exponents represented in $\{0,\ldots,H-1\}$ for the resulting maps and use the actual inverse of the evaluated map on output.

A word in which all letters succeed thus realizes $T_h$ on each input column unless an exponent wraps.
Indeed for a given column the endpoint images before inversion coincide in address, with the output endpoint taken at the image column under $T_h$.
The input exponent is the sum of the output exponent and the exponent of $T_h$ modulo $H$.
For uniform $v$ a wrap has probability at most $1/H$ since there is at most one unit to add.
The sign law is exact.
All original prefixes are permutations, so summing exceptional column fractions over the words gives at most $B_0\epsilon+n/H<1/4$ in expectation.
Fix a choice attaining this bound, separately for each matched block.
On the exceptional columns subtract the actual contribution and add the evaluated $T_h$ with the counter word using $Q_i^{\pm1}$ throughout.
This costs at most two weighted additions per entry on average by direct wire selection.
On all other columns the same replacement already holds.

There are at most $CB_0$ layers of shifts in the new words combined.
Apply Lemmas~\ref{lem:cost_of_replacing_cyclic_shifts} and~\ref{lem:removing_counter_permutations_by_triangular_batches}, allowing monomial data maps since these act on separate coordinates.
The tests use only earlier counters, so the same order with last counter of highest priority gives diagonal one after the replacements.
In Lemmas~\ref{lem:unipotent_replacement_of_a_cyclic_shift}--\ref{lem:removing_counter_permutations_by_triangular_batches} dyadic fixed products of length $z$ cost at most $32z^{\log 3}$ by $3T(z/2)+8z$.
The two polynomial trees have at most four such products of length $4z$ per interval of size $z$, with geometric level ratio $2/3$.
Transposition accumulates along at most two edges per gate.
Thus $2^{30}u^{\log 3}$ covers either shift difference for length $u^2$ before weighting.
With $u=\sqrt \lambda$ the cost per entry of a layer is at most $2^{32}M\lambda^{-1/5}$ since $(\log 3)/2<4/5$.
The total is at most $2^{32}M$ by the choice of $\lambda$.
This leaves room for the two endpoint maps and exceptional columns.
\end{proof}

\subsection{A binary code and the choice of initial colors}

\begin{lemma}\label{lem:binary_code_and_conflict_graph}
Let $\nu\geq2^{24}$ be a multiple of $3000$ and put $r:=\nu/3$.
There is a binary linear map $B$ from $\nu$ to $r$ bits and a conflict graph on the $\nu$ rows, including loops, with at most $6300\nu$ edges.
For every subspace $\mathcal H\subseteq\ker B$ the writes and erasures of Lemma~\ref{lem:bit_flips_by_writing_and_erasing} are available on a register of size at most $2^{2\nu}$, with $2\nu$ generators.
More generally for any formal monomial maps $T_h$ of Lemma~\ref{lem:swap_route} indexed by $\mathcal H$ with $T_0=I$, the resulting root words can induce $T_h$ instead of $S_{e_0} S_{e_h}$.
\end{lemma}
\begin{proof}
Use $s:=r/8=\nu/24$ checks, each taking values in $\mathbb F_2^8$.
Match five sockets per row to $120$ per check uniformly.
Independently label every socket pair by a uniform nonzero vector of $\mathbb F_2^8$.
In $B$ each check sums the incident row bits times their labels.
Write $|\alpha|$ for the number of nonzero checks of a syndrome.
Require
\[
 Bw\ne0\quad(0<\#_1(w)\leq.018\nu),\qquad |Bw|>.1978s\quad(\#_1(w)=.018\nu).
\]
Put
\[
 f(x):=\frac{(1+x)^{120}+255(1-x/255)^{120}}{256},\qquad
 g(x):=(1+x)^{120}-f(x).
\]
The coefficient of $x^j$ in $f$ counts choices of $j$ active sockets of one check weighted by the probability of sum zero.
Indeed this test averages the $256$ additive characters on the sum, and each nontrivial character has mean $-1/255$ on one label.
For an input of weight $i$ the active sockets form a uniform $5i$-subset.
Thus the expected number of such inputs with syndrome weight at most $h$ is bounded by
\[
 \frac{\binom \nu i}{\binom{5\nu}{5i}} x^{-5i}y^{-h}(f(x)+yg(x))^s
 \qquad(x>0,\ 0<y\leq1)
\]
by retaining degree $5i$ in $x$ and degrees at most $h$ in $y$.
For $h=0$ one can set $y=0$ and omit $y^{-h}$.

Put $u:=i/\nu$ and $P(z):=z^i(1-z)^{\nu-i}$.
By the beta integral and the maximum of $P$,
\[
 \frac{\binom \nu i}{\binom{5\nu}{5i}}
 =\frac{5\nu+1}{\nu+1}\frac{\int_0^1 P(z)^5 \mathrm{d}z}{\int_0^1 P(z) \mathrm{d}z}
 \leq5u^{4i}(1-u)^{4(\nu-i)} .
\]
Take $x:=(u/(1-u))^{4/5}$, leaving at most $5(1-u)^{4\nu}$ before the factor $y^{-h}$.
At $u=.018$ we have $x<.040788$, $f(x)<1.451$ and $g(x)<120$.
As $f-1$ has nonnegative terms of degrees at least two, throughout $0<u\leq.018$ we have
$f(x)-1\leq.451(u/.018)^{8/5}$.
For $h=0$ the expectation is therefore at most $5\exp(-2.95i)$ since $-4+.451/.432<-2.95$.
Summing gives less than $.3$.
For $u=.018$ and $h=.1978s$ take $y=.003$.
The expected count is below $5\exp(-.0008s)$ since
\[
 96\ln(.982)+\ln(1.451+.003\cdot120)-.1978\ln(.003)<-.0008 .
\]
Fix a matching and labels satisfying both requirements.

Relate checks by equality and the undirected edges of ten independent uniform permutations.
Fix disjoint sets of $a:=\lfloor.1976s\rfloor$ checks each, and put $\delta:=a/s\in(.197598,.1976]$.
For a uniform permutation, place the two sets on each side independently and uniformly before matching corresponding positions.
Indeed independent uniform orderings on the two sides give a uniform permutation.
Generate each placement with independent labels of probabilities $.23,.23,.54$, conditioning on the first two counts being $a$.
Before conditioning, a pair crosses in either direction with probability $2(.23)^2$, independently over positions.
For the conditioning cost put
\[
 H(x):=-2x\ln x-(1-2x)\ln(1-2x),\quad
 D(x):=2x\ln(x/.23)+(1-2x)\ln((1-2x)/.54).
\]
Under probabilities $\delta,\delta,1-2\delta$ the counts have the prescribed values with probability at least $(s+1)^{-2}$ since the two successive binomial counts are at their integral means.
The ratio of probabilities of any such placement under the original and these latter probabilities is $\exp(-sD(\delta))$.
The number of ordered pairs of sets is at most $\exp(sH(\delta))$ since each placement has probability $\exp(-sH(\delta))$ under the latter probabilities.
Thus the chance that some pair is missed is at most
\[
 (s+1)^{40}\exp(s(H(\delta)+20D(\delta)+10\ln(1-2(.23)^2)))
 <(s+1)^{40}e^{-.002s}<1 .
\]
Indeed $H(\delta)\leq H(.1976)<.945$, $D(\delta)\leq D(.197598)<.00854$ by monotonicity, and $s\geq2^{24}/24$.
Intersecting sets are already joined by equality.
Rows conflict when two incident checks are related.
Counting loops separately, there are at most
$\nu+\binom{120}2s+10\cdot120^2s<6300\nu$ conflicts.

Join syndromes of weight at most $.1976s+5$ by edges labelled $i$ when their difference is $Be_i$.
Let $\mathcal C$ be the component of zero.
On any walk starting at zero, the sum $w$ of the row vectors $e_i$ at each prefix satisfies $|Bw|\leq.1976s+5\leq.1978s$.
As its weight changes by one it cannot reach $.018\nu$.
On a return to zero the sum therefore vanishes by the first requirement.
Concatenating walks thus gives a well-defined lift $\eta$ on $\mathcal C$ with $\eta(0)=0$ and
$\eta(\alpha\oplus Be_i)=\eta(\alpha)\oplus e_i$ on each edge there.

Use the allowed triples $(y,\alpha,\beta)$ and tests of Lemma~\ref{lem:bit_flips_by_writing_and_erasing}, relating every bit in a check to every bit in each related check.
For the common conjugation of erasures use $S_{e_{\xi(y\oplus\eta(\alpha)\oplus\eta(\beta))}}$ if $\alpha,\beta\in\mathcal C$, and the identity otherwise.
For a nonconflicting pair with both tests passing, the four corners of the square are allowed.
If any corner has both words in $\mathcal C$, start there.
One of the words has weight less than $.1976s$ by the relation property, so it stays in $\mathcal C$ throughout the square.
If it is $\alpha$, the conjugation is constant along each write edge, being the identity there when $\beta\notin\mathcal C$.
If it is $\beta$, the conjugation is constant along each erasure edge.
In either case the two moves commute as in Lemma~\ref{lem:bit_flips_by_writing_and_erasing}.
If no such corner exists all conjugations are trivial.
The tests, the action from zero and the commutations within each family are unchanged.
The triples have $\nu+2r\leq 2\nu$ bits, as claimed.

For the general assertion, wherever the conjugating flip has index $h$, put $T_h$ instead, and define the erasures by $\mathcal T^{-1}D_i^0\mathcal T$ with $D_i^0$ the underlying second move and $\mathcal T$ this conditional map.
All square arguments used only equality along an edge.
Indeed $\mathcal T$ is either constant along both write edges, giving identical data operations on the two erasures, or constant along both underlying erasure edges, giving trivial data operations there.
Conjugation preserves involutivity and all commutations within that family.
The write and erasure words return the register to zero with map $T_0^{-1}T_h=T_h$.
Each generator permutes entire register fibers, as required.
\end{proof}

\begin{lemma}\label{lem:terminal_priority}
A path chooses one symbol in each of $n\geq100$ disjoint rows, moving all chosen symbols from zero to one and leaving the others fixed.
Use an alphabet of size $D$ containing zero and one, and $D^n$ random paths, independent and identically distributed conditionally on a common random choice.
For the overlap $i$ of two sampled paths suppose
\[
 \E[D^i]\leq C,\qquad \Pr[i=n]\leq D^{-2n}.
\]
There is a realization and an ordered matching of sources and targets covering a fraction greater than $1/3$ if $C=1.04$, or greater than $.290$ if $C=1.396$.
Between matched words every move goes from a source to its partner or a later target, and each matched pair has just one path.
\end{lemma}
\begin{proof}
Give the words on each side independent uniform priorities in $(0,1)$.
Keep an edge when its target is the first neighbor of its source and its source the first neighbor of its target.
Discard all parallel edges, including any kept ones with the same pair of endpoints.
Order the remaining pairs by target priority.
They form a matching and the first-neighbor rule gives the stated order.

Write $\theta:=D^{-n}$.
Fix a sampled path and a uniformly random source admitting it.
Another path sharing $i$ symbols acts at this source with probability $\theta D^i$ over the source, and the same probability applies backwards at the target.
If the endpoint degrees including multiplicities are $1+a,1+b$, the chance of passing the priority tests is at least
\[
 \frac1{(1+a)(1+b)}=\int_0^1\int_0^1 x^a y^b\,dx\,dy.
\]
Condition on the common random choice, the first path and its source.
For a single other sample let $I,J$ indicate incidence at the two endpoints.
The remaining samples are independent under the conditioning and $x^I y^J\geq 1-I(1-x)-J(1-y)$.
By convexity of the power $1/\theta-1$, averaging the conditional expectation gives
\[
 \E[x^a y^b]\geq(1-C\theta(2-x-y))^{1/\theta-1}
 \geq .999\exp(-C(2-x-y)).
\]
The last estimate uses $\ln(1-z)\geq-z-z^2$ for $0\leq z\leq1/2$.
Parallel incidence requires identical paths, so the probability lost on deletion is at most $\theta$ by the union bound.
Since the samples together offer one edge per source on average, the expected matched fraction is at least
\[
 .999(\frac{1-\exp(-C)}{C})^2-\theta ,
\]
which gives both assertions.
\end{proof}

\begin{lemma}\label{lem:pattern_route}
Use $\nu,\mathcal H$ and the graph of Lemma~\ref{lem:binary_code_and_conflict_graph} or Lemma~\ref{lem:binary_covering_map_with_few_conflicts}.
Take formal maps $T_h$ as in that lemma and a nonempty subset $\mathcal I\subseteq\mathcal H$.
Use $J$ slots per row, each of one bit, with $1\leq J\leq2^{14}\nu$.
Let $\mathcal P$ be an indexed family of at most $2^{\nu+54}$ paths choosing one slot per row, each with a color set $C_\pi$ as in Lemma~\ref{lem:colored_slot_path_matching}, of size $p$.
Allow each indexed path to carry a partial permutation of a common extra label set.
Suppose the resulting moves on the slot words and labels together have a matching covering at least $1/3$ of this space on each side.
Every move raises the chosen bits from zero to one, fixing all other bits, and the matched pairs have the order and uniqueness properties of Lemma~\ref{lem:terminal_priority}.

For the middle map of Lemma~\ref{lem:color_translations_on_matched_paths} use the multiplier
$(-1)^{\#_1(\omega_\pi)}{\bf1}_{\omega_\pi\in\mathcal I}$ for the translation on $C_\pi$ tensored with the indicated partial permutation, where $\omega_\pi$ is the selected slot word.
Then a triangular batch for the evaluated $\sum_{h\in\mathcal I}T_h$ uses three assignments, each with one middle map, the two subset changes on the slot bits of Lemma~\ref{lem:routing_bit_flips_through_matched_paths} and the correction of Lemma~\ref{lem:swap_route} with $n=|\mathcal I|$ and $F=2^p|\mathcal P|$.
\end{lemma}
\begin{proof}
Give each pair $(\pi',\sigma)$, where $\pi'\in\mathcal P$ and $\sigma\in\{0,1\}^{C_{\pi'}}$, a separate set of counters.
At a slot of $\pi'$ take its write letter when the current colors agree with $\sigma$ on all incident colors of $C_{\pi'}$, its erasure letter when they disagree on all of them, and the identity otherwise.
Every slot has an incident color by the loops.
At fixed colors these factors commute across slots.
Indeed, on the same counters a conflicting pair shares an incident color and cannot use opposite types.
All remaining commutations follow from Lemmas~\ref{lem:binary_code_and_conflict_graph} and~\ref{lem:swap_counters}.

Use $\Sigma U^{-1}\mathcal L U\Sigma^{-1}$ as in Lemma~\ref{lem:routing_bit_flips_through_matched_paths}, including the slot permutation in $U$ exactly when its slot bit is one.
The extra labels are untouched by the subset changes and counter permutations.
In a term indexed by $\pi$ only the colors in $C_\pi$ change among the color bits.
Outside the chosen slots the permutations thus cancel, and a changed bit there gives zero upon summing over its two possible intermediate values.
Grade by slot weight alone.
The maximum increase $\nu$ requires precisely the full slot move.
Use decreasing source grade, breaking ties by the order in Lemma~\ref{lem:terminal_priority}.
Any full move to another matched target goes strictly later within its grade, and only one path gives a given diagonal pair.
Thus the map is lower triangular on the pairs, keeping every color word.
At that increase a slot word $\omega_\pi=h\in\mathcal I$ occurs once, and the multiplier cancels the inverse subset sign.

At a paired target restore the extra labels along with the source slot word by the inverse matching.
Copies of the same path with different indices use separate counters, so a matched occurrence specifies its own counters even when its slot choices recur.
On a matched diagonal with path $\pi$ and input colors $c$ the output colors are $c\oplus{\bf1}_{C_\pi}$ for every $h$.
Restore the input colors by this same translation at the target, using the path of its assigned pair.
Both endpoints now specify the same pair $(\pi,c|_{C_\pi})$.
Its counters receive exactly the writes followed by inverse erasures of $h$.
Use this pair for the two endpoint monomial maps of Lemma~\ref{lem:swap_route}, separately for each $c$.
Keep the words on every other counter set.
There are at most $2|\mathcal I|\nu\cdot 2^p|\mathcal P|$ letters over all $h$ for each fixed matched pair and color word.
Thus the correction in that lemma applies with the stated count and one common order of all counters, independently of which pair was used.
It changes only the diagonal blocks.
Three assignments of the matched pairs suffice, each with the two subset changes on $J\nu$ bits.
\end{proof}

\begin{lemma}\label{lem:terminal_reversal}
For the direct polynomial and packed correction of Lemma~\ref{lem:packing_row_corrections}, allow the marker move $0\to1$ on an arbitrary alphabet. Assume that the same label packing is available separately for every path and that each slot has identical row spaces.
An ordered matching as in Lemma~\ref{lem:terminal_priority} suffices for triangular batches of the desired difference, with one copy per matched source and no extra Fourier changes or sparse sums.
\end{lemma}
\begin{proof}
Write $(x_i,y_i)$ for the matched pairs, in their given order, and $\pi_i$ for their paths.
Take the matched index before the other marker workspace coordinates but after all inner triangular batch indices.
Thus we can argue with exact operations for the inner calls.
Restrict the direct polynomial to matched inputs and outputs.
Each full rise from $x_i$ reaching a retained target reaches some $y_j$ with $j\geq i$.
Only $\pi_i$ contributes to the diagonal.
Restoring the matched input order therefore gives the required direct polynomial on the diagonal.

The compression with full rises has the same triangular property.
The middle operation acts at $y_j$ according to the matched path $\pi_j$ and its labels.
Any other contributions there are strictly below the diagonal.
Let $\bar j$ be the reverse index in the matching.
Before expansion send $y_j$ to $y_{\bar j}$ and permute the rows in each slot to carry $\pi_j$ to $\pi_{\bar j}$.
This permutation acts on cells and on the corresponding packed digit tuples, leaving the list, monomial and selected slot indices unchanged.
Indeed the same slot labels work for both paths, and transferring injectively assigned tuples defines a bijection between the two used label sets, extendible to all labels.

A full fall from $y_{\bar j}$ reaching $x_{\bar k}$ must have $\bar k\leq\bar j$, hence $k\geq j$.
Retain that output at index $k$ and undo the row permutation for $k$.
On a diagonal block $i=j=k$, expansion uses exactly the transported path, so undoing the permutation gives the original expansion with the same cells and digits as in compression.
These reindexings are wire permutations.
Both computations now use the same triangular order and can be subtracted there.
For a partially filled assignment restrict inputs and outputs to the same index subset in this order.
\end{proof}

\subsection{Local slot choices and the sparse recurrence}

\begin{lemma}\label{lem:terminal_families}
Let $\eta\geq2400$ be integral and $Z$ have law $1+\operatorname{Bin}(\eta-1,1/2)$.
Then $\E[\log(2Z/\eta)]<.723/\eta$.
\end{lemma}
\begin{proof}
Put $X:=2Z/\eta-1$.
Writing $\eta X$ as one plus $\eta-1$ independent random signs gives
\[
 \E[X]=\E[X^2]=1/\eta,\qquad
 \E[X^3]=(3\eta-2)/\eta^3 .
\]
Since $\ln(1+x)\leq x-x^2/2+x^3/3$ for $x>-1$, the expectation is at most
$(1/2+1/\eta)/(\eta\ln 2)<.723/\eta$.
\end{proof}

\begin{lemma}\label{lem:terminal_matching}
For even $\nu\geq2^{64}$ put $\eta:=2400$ and $\kappa:=32\lceil.726\nu/(32\eta)\rceil$.
In case II of Lemma~\ref{lem:ordered_matching_by_strict_priority} with $h=\nu$, use $2^{\kappa-20}$ fresh families in each round, with $\eta$ allowed slots per position in each family.
The expected density of the ordered matching still exceeds $.978$.
\end{lemma}
\begin{proof}
Sample as in Lemma~\ref{lem:path_incidence_in_independent_families}, independently at each position and without replacement within the position.
Conditional on the families, sample each path independently by a uniform family and uniform choices among its allowed slots.
It suffices to prove the same $2^{-50}$ estimate for the two incidence matrices $P',P$ of that lemma and their transposes.
Indeed the path marginals are uniform, and these are the comparisons used for both the mean update and the collision loss in the proof of Lemma~\ref{lem:ordered_matching_by_strict_priority}.
All round counts, copy and register sizes and the ideal density are unchanged.

For a uniform binary word $x$ put $W_x:=\prod_i(2Z_i/\eta)$ for one family, with $Z_i$ the number of its allowed zeros at position $i$.
The family contribution to $(P'b)_x$ for fixed $0\leq b\leq1$ is bounded by $W_x$ and has mean $(Pb)_x$ for each $x$.
Put $v_0:=\nu/\eta>2^{52}$ and $H:=2^{.724v_0}$.
Truncate to zero when $W_x>H$.
The second moment after truncation is at most $H(Pb)_x$.
Averaging the standard deviation over $x$ thus costs at most
$\sqrt{H/2^{\kappa-20}}$ for the family average, since the row sums of $P$ average to one.
The discarded contribution and its mean cost at most twice the probability of $W_x>H$ under density $W_x$ on the joint choice of word and family.

Under this density the $Z_i$ are independent with law $1+\operatorname{Bin}(\eta-1,1/2)$.
By Lemma~\ref{lem:terminal_families}, $V_i:=\log(2Z_i/\eta)$ has mean below $.723/\eta$.
Put $z:=2Z_i/\eta-1$.
For $|z|\leq.2$ we have $|\ln(1+z)|\leq |z|/.8$.
Otherwise use $|V_i|\leq12$ and probability at most $2\exp(-\eta/55)$ by the binomial tail bound.
Since $\E[z^2]=1/\eta$, this gives $\E[V_i^2]<4/\eta$.
Take $u:=.0002$ and use $\exp(t)\leq1+t+.55t^2$ for $|t|\leq.1$.
We have
\[
 \Pr[\sum_i V_i>.724v_0]\leq
 \exp((-.001u+2.2u^2)v_0)<2^{-80}.
\]
Thus the average absolute discrepancy is below $2^{-(.002v_0-20)/2}+2^{-79}<2^{-50}$.
Counting ones proves the transpose estimate.
\end{proof}

\begin{lemma}\label{lem:terminal_balanced}
For even $w\geq2^{51}$ and $D\in\{18,30\}$ take $R:=5Dw/4$ rows per slot in $w$ slots and one marker of $D$ values per row.
Include the copy and register labels of case III of Lemma~\ref{lem:ordered_matching_by_strict_priority} in the marker space.
There are $2^{68}D^w$ sampled paths with their label maps admitting an ordered matching as in Lemma~\ref{lem:terminal_priority} on more than $.5149$ of this space, with the following additional properties.
\begin{enumerate}
\item At either matched endpoint, in each slot the frequency of every marker value is at most $1.005/D$.
\item For any word with all these frequencies at most $1.006/D$ and any prescribed pair of distinct values per slot, at most $2.03^w$ sampled paths select a value in its prescribed pair at every slot, counting occurrences even if their extra label maps are undefined.
\end{enumerate}
\end{lemma}
\begin{proof}
Use case III of Lemma~\ref{lem:ordered_matching_by_strict_priority} with $h=w$ and $J=R$ rows as in Lemma~\ref{lem:lower_bounds_for_paired_marker_class_sizes}, replacing the alphabet size by $D$.
To check the extension to $D=18$, the ratio $hD/J=4/5$ and the cutoff $T=6$ in the proof of Lemma~\ref{lem:lower_bounds_for_paired_marker_class_sizes} are unchanged.
Its exceptional contribution and reciprocal deficiency together are at most
\[
 4J\exp(-.01^2(J-1)/(2D))+\exp(-J/D)<.0001D/J.
\]
Also $.258(1+4T^2)D/J<.001$, so the same integral gives ideal density above $.519$.
The fourth moments in Lemma~\ref{lem:ordered_matching_by_strict_priority} are bounded by
$\exp(6h(D-1)/J+8hD^2/J^2)<405$.
The remaining losses there use only these bounds and the unchanged round and label parameters, since each path has incidence probability $D^{-h}$ and each round uses $2^{44}D^h$ samples.
The expected fraction exceeds $.515$.
The label maps, consisting of the one-point partial permutations and the shifts without wrap, provide the strict order on the retained pairs.
These are combinatorial statements independent of the field.
Delete pairs failing the first test at either endpoint.
The fraction lost is at most $2Dw\exp(-2R(.005/D)^2)<10^{-6}$ by the binomial tail bound.

For a fixed word in the second test and fixed pairs, the count $X$ has mean at most $2^{68}2.012^w<2.02^w$.
Independence of the sampled paths gives $\E[2^X]\leq\exp(2.02^w)$.
The probability of any failure is at most
\[
 D^{Rw+2w}\exp(2.02^w)2^{-2.03^w}<10^{-6}
\]
by summing over the tests.
Discard all pairs upon such a failure.
The remaining expected fraction is greater than $.5149$, giving the claim.
\end{proof}

\begin{lemma}\label{lem:terminal_labels}
For the binary signs of Lemma~\ref{lem:rank_one_binary_phases} with $16$ digit values, use sixteen cells and a marker of eighteen values per row.
Use a move $0\to1$ on each chosen marker in a direct polynomial as in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node} or in compression as in Lemma~\ref{lem:packing_products_of_walsh_signs}.
For expansion reverse the marker moves.
For each such sum over lists, paths and terms, with a fixed set of $w$ slots, enlarge the index by at most $16^w$ choices.
Then four sparse calls, each of degree at most the enlarged index count, and four Walsh changes on all the cells suffice.
Each sparse summand permutes a subset of controls and translates the data with possible affine signs on separate signed-flip bits.
\end{lemma}
\begin{proof}
Use the two kinds of factors in Lemma~\ref{lem:paired_shifts}, with the following binary specialization.
For the direct part take a label $c\ne0$ in $\mathbb F_2^4$ and pair digits $v,u=v+c$.
The two orientations have the same shift and character, with direction $d=e_u+e_v$.
Write $\mathcal K$ for the binary matrix with all off-diagonal entries one and diagonal zero.
Give label $c$ a single intermediate marker value besides $0,1$.
Both factors on that row use the partial permutation sending $0$ to $c$ and $c$ to $1$, writing $c$ for its intermediate value.
The shift side takes digit $v$ to $u$, applies its scalar and shifts by $d\mu$.
The character side uses $(-1)^{\lambda\cdot d^{\mathsf T}\mathcal K w}$ at cell address $w$ on both digits.
For unused slots use one more intermediate value with identity digit and cell operations.
At different labels both products vanish.
At the same label the digit permutation preserves the pair and the character is invariant under the shift because $d^{\mathsf T}\mathcal K d=0$.
This proves commutation across arbitrary lists at each fixed frequency.

In compression use one label per full prescribed incoming digit $v$ on each erased row, with $d=e_v$.
Use the same two-step marker move for this label.
The character now has no dependence on the current digits because $v$ is prescribed in the index.
The shift side carries the digit restriction, the rank-one compression and label placement, and the scalar.
This is a partial permutation for a fixed index including all prescribed digits, since all untouched digits are retained.
At an unmarked slot reuse one fixed intermediate label from these sixteen, with $\lambda=\mu=0$ for that occurrence and no digit test or change.
This uses the same two-step move and commutes also with the factors for a marked slot, since at the same label its cell action is trivial.
Hence the two sides still commute across indices, even when the erased positions differ.
The reverse construction uses the reversed moves and the prescribed outgoing digits.

In the direct polynomial summed over paths include the extra label map of that occurrence on the shift side only.
It is a partial permutation and the character side never acts on these labels.
In all cases distinct rows commute on the cell and marker factors, and inactive rows use identities.
The character side in compression and expansion is independent of every digit, so even the common digit placement on the shift side is allowed.
Apply the signed pairing of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} to the enlarged indices.
Each of its two orders uses two sparse sums, with one change on all cells and its inverse for the shift side.
In the changed basis each shift becomes a character in $\mu$.
These characters and those in $\lambda$ are translations in the original data coordinates.
Each index determines a partial permutation at either endpoint and all signed flips, as asserted.
\end{proof}

\begin{lemma}\label{lem:terminal_tags}
Let $w\geq2^{51}$, $R_0:=\lceil w/4096\rceil$, $e:=\lceil.001w\rceil$.
In each of $w$ slots use $R_0$ markers of eighteen values.
There are $2^e18^w$ paths with tags of $4e$ bits for ordinary marker moves $0\to1$ without additional copy or register tests, with the following properties.
\begin{enumerate}
\item On more than $.9999$ of the sources choose one acting path whose target admits no other incoming path of its tag.
Each marker value has frequency at most $1.005/18$ in each slot at both ends of such a move.
\item For every word with each such frequency at most $1.006/18$ and every prescribed pair of distinct values per slot, at most $2.03^w$ paths select a value in the prescribed pair throughout.
\end{enumerate}
\end{lemma}
\begin{proof}
Sample independent uniform paths with independent uniform tags.
Except on a fraction at most $36w\exp(-2R_0(.00025/18)^2)<10^{-6}$ of all words, each frequency lies within $.00025/18$ of $1/18$ by the binomial tail bound.
At any such word the expected number of acting paths is at least $2^e(1-.00025)^w>2^{e/2}$.
The probability of no acting path is below $10^{-6}$ by independence.
Changing one marker per slot respects the required endpoint frequencies.

For any ordered pair of samples with overlap $i$, the probability over a uniform source and the tags that the first sample acts and that the second reaches its target backwards with the same tag is $18^{-2w+i}2^{-4e}$.
Indeed the common positions need no further test, and all other tested positions must equal one for the backward move.
Since $\E[18^i]=(1+17/R_0)^w$, the expected fraction lost through any such conflict is at most
\[
 2^{-2e}(1+17/R_0)^w\leq 2^{-2e}\exp(17\cdot4096)<10^{-6}.
\]
For the second assertion the count at a fixed test has mean at most $2^e2.012^w<2.02^w$.
As in Lemma~\ref{lem:terminal_balanced}, the probability of any violation is at most $18^{R_0w+2w}\exp(2.02^w)2^{-2.03^w}<10^{-6}$.
Discarding all sources upon such a violation still leaves the desired fraction in expectation.
\end{proof}

\begin{lemma}\label{lem:terminal_assignments}
Use even $w$ and $R_0,e$ as in Lemma~\ref{lem:terminal_tags} and $R:=22.5w$.
Give each slot $R$ rows, each with its marker, digit and cells as in Lemma~\ref{lem:terminal_labels}.
Suppose the direct polynomial and its packed correction as in Lemma~\ref{lem:terminal_reversal} are available on any path, with a packing independent of the path that also accommodates its $4e$-bit tag.
With $256$ sets of marker addresses one can realize their difference in a triangular batch with the following counts.
\begin{enumerate}
\item At most $1.95\cdot256$ assignments use the direct polynomial on $R$ rows per slot with the paths of Lemma~\ref{lem:terminal_balanced} for $D=18$.
\item At most $1.004\cdot256$ assignments use the correction on the first $R_0$ rows per slot with the paths of Lemma~\ref{lem:terminal_tags}.
\end{enumerate}
Both use the same full volume per assignment, with the other rows idle in the second case.
\end{lemma}
\begin{proof}
Embed complete copies of the marker words in the least binary space of size at least $2^{12}18^{Rw}$.
Include the full extra copy and shift registers from Lemma~\ref{lem:terminal_balanced}, which have power-of-two sides.
Use $256$ such spaces, preserving all digits and cells.
Extend the tagged correction by the identity on the extra labels.
As in Lemma~\ref{lem:mixed_packets}, assign all their addresses injectively to the chosen sources of Lemma~\ref{lem:terminal_tags} in at most
$\lceil256/(.9999(1-2^{-12}))\rceil\leq1.004\cdot256$ spaces.
Extend by identities on all rows beyond the first $R_0$.
Thus each address specifies one path for both computations.

For the correction use full rises on all the tagged paths in compression and full falls in expansion.
In the middle keep only the target and tag pairs of the assigned paths.
Indeed the pair determines the path uniquely and hence also its source, which is recovered by reversing the move.
Thus only the chosen path contributes from each assigned source, and expansion must return along it since its tag is retained in the packed tuple.
After the prescribed phase operation and expansion, restoring addresses gives exactly the correction on the specified rows separately for every address.

Independently partition the same $256$ spaces among at most
$\lceil256/(.5149(1-2^{-12}))\rceil\leq1.95\cdot256$ assignments to the ordered matching of Lemma~\ref{lem:terminal_balanced} for $D=18$.
As in Lemma~\ref{lem:local_paths}, for each address permute the digit and cell rows within each slot, sending its specified row to the row of its matched path.
These permutations are independent of lists and monomials.
Place the input on the matched source and read the direct polynomial at the matched target, undoing the row permutation there.
Between retained pairs a full move goes to its own or a later target, with only the matched path on the diagonal.
Thus the direct part is lower triangular after concatenating the assignment orders and gives the required polynomial on the specified rows on each diagonal block.

Place all inner triangular indices first.
On their diagonal the correction is exact on the addresses, so it can be subtracted in this same order, giving the required difference.
All extra injections, projections and changes of rows are partial permutations.
\end{proof}

\begin{lemma}\label{lem:triangular_sparse_maps_with_signed_translations}
In Theorem~\ref{thm:triangular_sparse_matrix_cost} use $N$ control values and $D\geq0$ further binary data bits.
Each control edge may translate the data and attach a sign given by an affine binary form in the incoming data, in addition to its fixed scalar.
For an integer $\sigma\geq1$ count at most $\sigma$ control edges in each row and column, including parallel edges, and put $\ell_\sigma:=\lceil\log(2\sigma)\rceil$.
For $A_*\geq0$, $B_*\geq1$, suppose rational triangular Walsh batches of cost per entry at most $A_*+B_*\sqrt v$ are given for $1\leq v\leq\lceil2^{34}\ell_\sigma^2\rceil$.
The sparse map has a triangular batch of cost per entry at most
\[
 P_2(\ell_\sigma):=(1+A_*)2^{2^{80}}\ell_\sigma^{.99}+2^{21.86}\ell_\sigma B_*.
\]
The number of copies is bounded by $\operatorname{tow}_2((10+\ell_\sigma+\log(2N)+\log(1+D))^{10})$ times the product of the copy lengths of at most $2^{\ell_\sigma^2+23}$ supplied batches.
In the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} the cost is at most $P_2(\ell_\sigma)+2^{50}\varpi$.
\end{lemma}
\begin{proof}
Use $\varpi=1$ when all gates have unit cost.
Below $\ell_0:=2^{64}$ one may evaluate directly in that case.
For the weighted case at these small sizes use the site construction of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} on the whole matrix, whose ordinary sparsity is at most $\sigma$.
Evaluate the flip sums directly with rational gates, without padding the slices.
For clarity, the selected fraction in that lemma is at least $1/64$ since the alphabet size $m$ satisfies $\sigma+2\leq m\leq 2\sigma+1$ and $(1-2/m)^{\sigma-1}\geq\exp(-2)$.
Thus at most $64$ assignments with four weighted diagonals each suffice, and the rational cost is at most $2^{16}\sigma^2$ per entry.
The logarithm of the volume of the sites is at most
$\sigma(\log(2N)+D+3\ell_\sigma+2\sigma)$.
These bounds are covered by the stated allowances.

For $\ell_\sigma\geq \ell_0$ split the regularized control multigraph into $\sigma$ matchings as in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}.
At each edge, including those padded with zeros, write its coefficient as a sum of two nonzero coefficients, possible in characteristic zero.
Giving each of these a formal variable and retaining the sign and the data translation yields $n:=2\sigma$ formal monomial maps of Lemma~\ref{lem:swap_route} using $r:=nN$ weights.
Put $l:=\lceil\log(n+1)\rceil$ and take $\nu$ the least multiple of $5000$ at least $l/.648$, so $\nu\leq1.546\ell_\sigma$.
Since $.648\nu\geq l$, take an $l$-dimensional subspace $\mathcal H$ of the kernel in Lemma~\ref{lem:binary_covering_map_with_few_conflicts}.
Its binary construction of the write and erasure permutations works over any coefficient field with the indicated monomial maps.
Assign the maps to a set $\mathcal I$ of $n$ distinct nonzero words in $\mathcal H$, taking the other maps to be identities.
Thus the sum in Lemma~\ref{lem:pattern_route} is precisely the desired matrix after evaluation.

Put $\eta:=2400$ and $\kappa:=32\lceil.726\nu/(32\eta)\rceil$.
Apply Lemma~\ref{lem:terminal_matching} and use the ordered matching of Lemma~\ref{lem:ordered_matching_by_strict_priority}.
This gives $2^{\nu+54}$ path occurrences on $4096\nu$ slots per row, with matched fraction above $.978$ on slot words and extra labels.
This uses $2^{\kappa-20}$ families in each of $2^{20}$ rounds.
Give different families, including those of different rounds, disjoint colors.
Within one family take one color per conflict and choice of an allowed slot at each endpoint, with one choice for a loop.
Lemma~\ref{lem:binary_covering_map_with_few_conflicts} gives at most $1371\nu\eta^2$ colors per family.
Set
\[
 m_1:=\kappa/4,\quad \beta_{\rm pair}:=\lceil686\eta^2\nu/m_1\rceil,\quad \beta:=1.13/\eta .
\]
The colors of a family fit $2m_1\beta_{\rm pair}$ bits. Pad the family count to $2^\kappa$ by zero diagonals.

At a fixed slot word each family contributes a sum of translations on its colors with matrix coefficients on the extra labels.
In the Walsh basis of its colors this is a diagonal with such coefficients.
Lemma~\ref{lem:sum_of_walsh_conjugates} still applies to the sum.
Indeed every kernel acts trivially on the extra labels and commutes with the diagonals of other families.
The double commutator is linear in the combined diagonal $\Lambda'$ and uses no commutation between different matrix coefficients.
For each round the register shift is fixed and the copy label has $2^{46}$ values.
Thus each row of the combined diagonal has at most $2^{20+46}$ nonzero entries, with rational coefficients obtained by summing the prescribed signs.
Use the same slots and labels on all calls to $Y$, which itself ignores them.

Split each paired list of $Y$ into $m_1$ columns of length $\beta_{\rm pair}$ with zero padding.
Use the markers and digits of Lemma~\ref{lem:terminal_labels} with
\[
 a:=23\kappa/32,\qquad w:=m_1+2a=54\kappa/32,\qquad R:=22.5w .
\]
Here $w$ is even and $\kappa\geq.726\nu/\eta$ gives $w\geq2^{51}$.
Use $R_0,e$ of Lemma~\ref{lem:terminal_tags} and the assignments of Lemma~\ref{lem:terminal_assignments}.

Use the odd prefix polynomial of Lemma~\ref{lem:mixed_odd_prefix} with budget $a$ over the $m_1$ columns.
No phase corrections are needed since the signs square to one.
Use the full expansion of the error in the proof of Lemma~\ref{lem:weighted_erasure}.
The identity and counts there apply to any positive numbers of columns and any budget, using the formal variables $1-\mathcal R$.
At $\rho=1/16$ and $x=.216$ sharpen $B(x)$ from Lemma~\ref{lem:weighted_erasure} to
\[
 B':=B(x)+\sum_{i=1}^{30}x^i
 (\sum_{j=i+1}^{2i+1}\binom{2i+1}{j}\rho^{j-i}-2\cdot4^i\rho)<2.12 .
\]
Indeed a block of index $i$ has at most $\binom{2i+1}{j}$ subsets of size $j>i$, so for these indices use their actual weights in place of the uniform estimate for larger sizes.
Leaving the final block unchanged gives
\[
 2^{\kappa+4e}\sum_\alpha\rho^{e_\alpha}
 \leq 2^{\kappa+4e}(\rho/x)^a m_1 (B')^{m_1-1}\frac{2\rho}{1-4x}<1 ,
\]
since $1-(23/32)\log(x/\rho)+(1/4)\log(2.12)<-.014$ and $4e<.007\kappa$.
Rank one thus permits disjoint sets of digit strings for the list, error term and tag, retaining all uncompressed digits in order.
Use the same packing for all paths.
The middle needs only the prescribed product of phases, taking six changes on the first $m_1$ slots of width $R_0m_1\beta_{\rm pair}$ as in Lemma~\ref{lem:packing_products_of_walsh_signs}, since no erasures remain to be expanded.

Apply Lemma~\ref{lem:terminal_labels} separately to the direct polynomial and each end.
Keep all terms in the two orders of each pairing.
At the intermediate address between its factors one may project onto the second test of Lemma~\ref{lem:terminal_balanced} or Lemma~\ref{lem:terminal_tags}, respectively.
Indeed each factor changes at most one marker per slot, so the test always passes from the matched input or backwards from the matched output, since $1/R\leq 1/R_0<.001/18$.
This statement applies to each product before any cancellation.
For compression use the assigned source and for expansion the restored source as output, testing only the first $R_0$ rows of each slot.
All sparse calls thus have the second test at both endpoints, since changes on the cells preserve the markers.
In particular, at either end of either factor each fixed sequence of intermediate labels permits at most $2.03^w$ paths, by the two possible marker values per slot in Lemma~\ref{lem:terminal_labels}.

The extra marker label map travels on the shift side, so it contributes no factor to the degree for an individual occurrence.
For the direct polynomial there are at most $\binom{m_1+a}{a}$ index choices for the blocks.
In each slot either the variable is unused or one of fifteen nonzero labels is used, giving at most $16^w$ choices for the monomial and labels together.
For the error there are at most $m_1\binom{m_1+a}{a}$ block choices including the stopping column.
At each slot specify either no erasure or its prescribed digit, giving at most $17^w$ choices.
Each extended index is a partial permutation.
For $q:=8/31$ the binomial expansion of $(q+(1-q))^{m_1+a}$ gives
\[
 \log\binom{m_1+a}{a}
 \leq (31\kappa/32)(-q\log q-(1-q)\log(1-q))<.8\kappa .
\]
Thus the logarithm of either degree is at most
\[
 \kappa+\log m_1+.8\kappa+w\log(17\cdot2.03)<10.43\kappa.
\]
The logarithmic sparsity parameter is at most $10.45\kappa$ and $\kappa\leq\beta \ell_\sigma$ since $\kappa\leq.727\nu/\eta$ and $.727\cdot1.546<1.13$.
The last numerical bounds use $\nu\geq2^{64}$.

Per direct assignment this uses four changes of width $15Rw\beta_{\rm pair}$ and four sparse calls.
Indeed every direct shift direction $e_v+e_u$ has even weight.
Use a common binary basis for the cells of each row whose first fifteen vectors span this subspace.
The shift side is diagonalized by changing only these fifteen coordinates per bit and leaves the last coordinate fixed.
The basis permutations and their inverses are on the controls alone.
In the order starting with the shift side, its first change acts immediately after placement on the assigned marker sources.
Thus it need only act on those sources.
In the order ending with the shift side, its last change may similarly be restricted to the paired targets.
Indeed the marker projections commute with the changes, which act only on the cells and the inner copy indices.
The placement and the final readout include all cell values for each assigned marker word.
Across the assignments of Lemma~\ref{lem:terminal_assignments} each of these two outside changes therefore has the volume of just one full change per original space.
Charge both intermediate changes in full on every assignment.
Per correction assignment there are eight changes of width $16R_0w\beta_{\rm pair}$, six changes of width $R_0m_1\beta_{\rm pair}$ and eight sparse calls.
Here $2^{20}$ covers all additional operations including changes of addresses, phase control maps and sums, since the middle maps, endpoint injections and projections are weighted partial permutations apart from the listed calls.
Put $V:=Rw\beta_{\rm pair}$.
The inner Walsh changes have width at most $16V$ and the slot changes have width $2^{12}\nu^2$, both within $2^{34}\ell_\sigma^2$ since the basic widths satisfy
\[
 \max\{2^{12}\nu^2,V\}
 \leq22.5(54/32)^2\cdot4\cdot.727\cdot687\cdot1.546^2\eta \ell_\sigma^2<2^{29.46}\ell_\sigma^2.
\]
In Lemma~\ref{lem:sum_of_walsh_conjugates} four calls to $Y$ suffice by forming $Yx,Y^2x,Y\Lambda'x$ and $Y(2\Lambda'Yx-Y\Lambda'x)$.
Use $256$ sets of the slot copies including the extra labels.
Partition their words among at most $\lceil256/.978\rceil\leq1.024\cdot256$ assignments to the matched slot pairs in one set, padding the last with zeros.
Keep the induced order within each assignment and concatenate these orders.
All these assignments reuse the same inner batches since $Y$ and the subset changes are identical on them.
In particular the slot and marker repetitions together add only a factor $256^2$ to the local copy count.
The relative volumes, weighting Walsh calls by the square root of their width divided by $\sqrt V$, are bounded by
\[
 1.024(4((2+2\cdot1.95)\sqrt{15}+1.004\frac{32+6\sqrt{8/54}}{300})+.25)<2^{6.56},
\]
\[
 1.024\cdot4(1.95\cdot4+1.004\cdot8)<65
\]
for Walsh and sparse calls respectively.
Here $R_0/R<1/300^2$.
The six subset changes per slot assignment use $2^{12}\nu^2$ bits each, so their total relative weight is below $.25$ since
$V\geq22.5(54/32)^2\cdot4\cdot.726\cdot686\eta\nu^2>2^{24}\nu^2$.
The remaining work, including at most eight applications of $\Lambda'$ per assignment and the cost of Lemma~\ref{lem:swap_route}, is at most
$3(4^2\cdot2^{20}+2^{35}+2^{20}+8\cdot2^{66})<2^{71}$ rational operations, with at most $3\cdot2^{35}$ further gates of weight at most $\varpi$.
Only the endpoint maps and corrections in that lemma need coefficients outside the rationals.

To verify the induction hypothesis for each sparse call use the marker, digit and cell coordinates, including the extra marker labels, as its controls.
The binary data consist of the family colors and the signed-flip bits of the current construction.
Indeed Lemma~\ref{lem:ternary_digit_for_walsh_phases} gives a translation on the colors depending only on the controls and the term.
Each signed flip adds a fixed word and contributes an affine sign on the incoming bits.
Products of such flips have the same form.
The middle maps act by controlled data translations, permutations and scalings.
All degree bounds above count these control edges with multiplicity, since for each extended index the control move is a partial permutation.
The original data, controls, slot words, outer extra labels and counters are absent from these sparse calls, since $Y$ acts only on the colors and its own auxiliary coordinates.
The same $Y$ serves every slot word because only the diagonal $\Lambda'$ depends on that word.

Induct on $\ell_\sigma$, using the same supplied batches at smaller widths as their width limits only decrease.
The charge for unit costs is at most
\[
 2^{72}+2^7A_*+2^{6.56+14.73}\ell_\sigma B_*
 +65 P_2(\lfloor10.45\beta \ell_\sigma\rfloor).
\]
Here the relative number of calls for the additive Walsh term is at most $1.024(4(1.95\cdot4+1.004\cdot14)+6)<2^7$.
This fits $P_2(\ell_\sigma)$ since
\[
 65(10.45\beta)^{.99}<.37,\qquad
 2^{6.56+14.73-21.86}+65\cdot10.45\beta<.999 .
\]
In the weighted case all recursive calls are rational and the initial additive allowance covers the weighted endpoint and correction gates.
At every use put the batch index ahead of the indices on which the surrounding construction acts.
Use the same implementation on all complementary coordinates, so the diagonal blocks give exactly the required Walsh call by Lemma~\ref{lem:composition_of_triangular_batches}.
Thus the estimates above apply without requiring exactness off the diagonal.

For the copy count put $U:=10+\ell_\sigma+\log(2N)+\log(1+D)$.
At each node of parameter $\ell_\sigma'$ write $N',D'$ for its control count and data width.
For a child of a node of parameter at most $\ell_\sigma$, the marker, digit and cell bits occupy at most $2^{48}\ell_\sigma^2$ bits by the width bound, with sixteen cells per row. The extra copy and register labels in the two matchings together take fewer than $2^{25}$ bits and are included in this bound.
The family colors occupy at most $2^\kappa\cdot1371\nu\eta^2$ bits using the parent's parameters, and the signed flips at most $2^{89\kappa}$ bits per split with fewer than $2^{60}$ splits by the history counts.
Thus at every node
\[
 V:=10+\ell_\sigma'+\log(2N')+\log(1+D')\leq2^{51}U^2 .
\]
Use local parameters in Lemmas~\ref{lem:swap_counters} and~\ref{lem:swap_route}.
We have $F\leq 2^{6302\nu}$, $A\leq N'2^{2\nu}$, $H\leq32n$, $r=nN'$ and $B_0=2n\nu F$.
Consequently $C\leq2^{100V}$, $\log \lambda\leq 2^{20}V$ and all $2\nu FC$ counters use at most $2^{100000V}$ bits.
Including the slots and all other occupied bits gives at most $2^{2^{70}U^2}$ bits per node, also covering the direct base case.
There are at most $2^{\ell_\sigma^2}$ nodes by branching at most $2^{14}$ and depth at most $1+\lceil\log \ell_\sigma\rceil$ above the cutoff.
For $\ell_\sigma\geq \ell_0$ we have $2^{70}U^2+\ell_\sigma^2<U^{10}$, giving the first copy factor.
For $\ell_\sigma<\ell_0$ use the direct site count above, at most $2^{U^{10}}$ bits.
Each node uses fewer than $2^{15}$ supplied batches, proving the remaining assertion.
\end{proof}

\section{Walsh transforms with four digit sizes}\label{sec:walsh_transforms_with_four_digit_sizes}

\subsection{The bound for all widths}

\begin{theorem}\label{thm:walsh_bounds_for_all_widths}
With $\Xi$ and $\Psi$ as in Theorem~\ref{thm:triangular_sparse_matrix_cost}, over every field of characteristic zero,
\[
 \Xi(k)\leq2^{134}\sqrt k\qquad(k\geq1).
\]
For $551\leq\log k<2^{34}$ one has $\Xi(k)\leq2^{133.31}\sqrt k$. For $\log k\geq 2^{100}$ the bound improves to $\Xi(k)\leq2^{127}\sqrt k$, for $k\geq\operatorname{tow}_4(111)$ to $\Xi(k)\leq2^{123}\sqrt k$, and for $k\geq \operatorname{tow}_4(264)$ to $\Xi(k)\leq2^{90}\sqrt k$.
\end{theorem}
\begin{proof}
First prove the uniform bound by strong induction.
Lemma~\ref{lem:walsh_bounds_below_the_tree_threshold} gives all applicable estimates below $\operatorname{tow}_4(111)$.
At every larger $k$ the terminal widths $u$ of Lemma~\ref{lem:walsh_reduction_tree_for_large_widths} satisfy $\operatorname{tow}_2(100)\leq u<k$.
In particular $\Psi(u)\leq 2^{134}$ by induction.

Apply Lemma~\ref{lem:terminal_step}(a) first at all widths $v$ between $U_1:=\operatorname{tow}_2(90)$ and $u$ with $A_*=0$, $B_*=2^{134}$, $c=12$ and $j=90$.
The exact rational circuits at the required widths exist by induction.
The resulting batches have normalized cost below $2^{93}$ and copy exponent $13$.
Ordinary stages at $v<U_1$ cost at most $U_1$ per entry.
Apply the same lemma at $u$ with $A_*=U_1\leq u^{.001}$, $B_*=2^{93}$, $c=13$ and $j=62$.
The two substitutions use
\[
 \begin{aligned}
 1.79\cdot2^{90}+2.01\cdot249\cdot2^{21.86-90+134}&<2^{93},\\
 1.79\cdot2^{62}+2.01\cdot193\cdot2^{21.86-62+93}&<2^{64}.
 \end{aligned}
\]
Thus we may use $Z_*:=2^{64}$ with copy exponent $14$.
If $\Xi(k)/\sqrt k>2^{134}$ then it equals $\Psi(k)$, and Lemma~\ref{lem:walsh_reduction_tree_for_large_widths} gives
\[
 \Psi(k)\leq1.45\cdot2^{54}(1+2^{64})+\Psi(k)/4<\Psi(k).
\]
This proves the induction, so the last summand may now be replaced by one.
This gives the estimates at these widths since $1.45\cdot2^{54}(1+2^{64})+1<2^{123}$.
For $k\geq \operatorname{tow}_4(264)$ we have $u\geq\operatorname{tow}_2(248)$, so Theorem~\ref{thm:terminal_bounds_for_walsh_and_cyclic_transforms}(a) gives
\[
 \Xi(k)/\sqrt k\leq 1.45\cdot 2^{54}(1+2^{32.779})+1<2^{90}.
\]
\end{proof}

\subsection{Reducing a binary transform}

\begin{lemma}\label{lem:circuits_for_cauchy_submatrices}
For integers $d\geq1$ and $1\leq q\leq d$ put
\[
 M_{ij}:=\frac1{i+j}\qquad(1\leq i\leq d+2q,\quad 1\leq j\leq d+q).
\]
Over the rationals a submatrix of $M$, its transpose or the inverse of any square submatrix admits a linear circuit using at most $2^{20}d(1+\log d)^2$ gates.
\end{lemma}
\begin{proof}
For a set of columns $J$ put $P(z):=\prod_{j\in J}(z+j)$.
The image of $(x_j)_{j\in J}$ in rows $I$ consists of the evaluations
\[
 y_i=\frac{F(i)}{P(i)},\qquad F(z):=\sum_{j\in J}x_j P(z)/(z+j).
\]
If $|I|=|J|$, put $Q(z):=\prod_{i\in I}(z-i)$.
The values $F(i)=P(i)y_i$ determine the polynomial $F$ of degree below $|I|$ by interpolation.
In particular
\[
 x_j=\frac{F(-j)}{P'(-j)}
 =-\frac{Q(-j)}{P'(-j)}\sum_{i\in I}\frac1{i+j}\frac{P(i)y_i}{Q'(i)} .
\]
Thus it suffices to multiply by $M$ or its transpose after zero extension and diagonal scaling.
Reverse the input order so the entries are constant on diagonals.
One fixed convolution of length at most $8d$ then suffices.
The proof of Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero} gives $M_{\mathbb Q}(n)/n\leq4T(3\log T+90)$ for $T:=\lceil\log n\rceil$ and all $n\geq2$, before imposing the cutoff on $\log T$.
The convolution is linear in the varying operand, so use Lemma~\ref{lem:upper_grid} to take linear parts.
The claimed gate count follows since $T\leq4+\log d$ and the scalings cost at most $6d$ gates.
\end{proof}

\begin{lemma}\label{lem:exponential_of_a_signal_shift}
Let $q=2m+1$ be odd and let $J$ send signal $j$ to signal $j+1$, killing the last signal, with signals numbered from $0$ to $2m$.
For a linear operator $X$ on a common array over a field of characteristic zero, the map $\exp(J\otimes X)$ on $q$ such arrays uses $m(m+1)$ applications of $X$ and at most $2m(m+1)$ rational gates per entry of one array, apart from those applications.
If $\delta\leq1/4$ is positive and $d\geq1$ is integral, then for all $A,B\geq0$ there is an odd $q\leq 2\delta\sqrt d+2$ with $q\leq d$ and
\[
 \frac{m(m+1)}q A+\frac dq B
 \leq\frac{\sqrt d}2(\delta A+B/\delta).
\]
\end{lemma}
\begin{proof}
Write the inputs as $b_0,\ldots,b_{2m}$.
The required output at $i$ is
\[
 \sum_{j=0}^i X^{i-j}b_j/(i-j)! .
\]
For $j\leq m$ form the successive powers on $b_j$ up to exponent $m-j$, retaining all wires.
They give all outputs through $m$ using $m(m+1)/2$ applications.
For each $i>m$ start with the array
\[
 \sum_{j=0}^m X^{m-j}b_j/(i-j)!
\]
and for $k=m+1,\ldots,i$ multiply the current array by $X$ and add $b_k/(i-k)!$.
This gives the displayed output and uses another $m(m+1)/2$ applications in total.
The rational combinations need at most $\sum_{i=0}^{2m}i=m(2m+1)$ gates per entry, absorbing scalings into coefficients.

Put $y:=2\delta\sqrt d$.
For $y\leq1$ take $q=1$.
Otherwise let $a$ and $a+2$ be consecutive odd integers bracketing $y$.
Both are at most $d$ since $y>1$ implies $d>4$ and $y\leq\sqrt d/2$.
Choose randomly between them so that $\E[1/q]=1/y$.
We have
\[
 \E[q]=2a+2-a(a+2)/y
 =y+(y-a)(a+2-y)/y\leq y+1/y,
\]
where the first step uses $(q-a)(q-a-2)=0$.
Since $m(m+1)/q=(q-1/q)/4$, the expected charge is at most $yA/4+dB/y$.
One of the two choices attains this bound or better.
\end{proof}

\begin{lemma}\label{lem:commuting_subset_transfers_on_signal_copies}
Work in characteristic zero with $d\geq1$ and a decomposition into spaces $H_S$ indexed by subsets of $\{1,\ldots,d\}$, allowing unequal dimensions.
Let $T_i$ commute, mapping $H_S$ into $H_{S\cup\{i\}}$ when $i\notin S$ and killing it otherwise.
Write $A$ for a cost per entry of $\sum_i T_i$ and suppose each individual transition of $T_i$ costs at most $B$ times the sum of its input and output dimensions.
For any odd integer $1\leq q=2m+1\leq d$, on $q$ copies the product $Z:=\prod_i(I+T_i)$ has cost per entry at most
\[
 \frac{m(m+1)}q(A+2)+\frac dq(B+2^{24}(1+\log d)^2).
\]
The same assertion holds on the diagonal of common triangular indices of the calls, with no new ordered index.
Here the costs are for unit gates or for the weights of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}.
\end{lemma}
\begin{proof}
We use the Cauchy matrix of Lemma~\ref{lem:subset_shears_for_commuting_transfers} on the diagonal, taking $q$ signals over the ground field.
Give any earlier orders priority and repeat the following operations identically on them.
It suffices to prove the assertion with exact calls.

Write $n_S:=d-|S|$ and take $M$ as in Lemma~\ref{lem:circuits_for_cauchy_submatrices}, with $R$ its last $q$ rows.
Given the $q$ inputs $v$, determine the $d+q$ components of $u$ at each $S$ by
\[
 u_i(S)=0\quad(i\in S),\qquad
 (Mu)_k(S)=0\quad(1\leq k\leq n_S),\qquad
 (Ru)(S)=v(S).
\]
The $n_S+q$ free columns form an invertible submatrix on the prescribed rows.
Set $b_k(S):=(Mu)_k(S)$ for $n_S<k\leq n_S+q$.
We describe how to recover $w:=Zu$ componentwise, without applying $Z$ to all $d+q$ components.

First, $w_i(S)=T_i w_i(S\setminus\{i\})$ for $i\in S$.
Indeed $u_i$ is supported on subsets missing $i$, the other factors preserve this support, and the factor $I+T_i$ may be applied last.
Also $Rw=Zv$, and
\[
 (Mw)_k(S)=\sum_{U\subseteq S}(\prod_{i\in S\setminus U}T_i)(Mu)_k(U).
\]
If $k\leq n_S$, all the terms vanish.
If $n_S<k\leq n_S+q$, only $k-q\leq n_U\leq k-1$ can contribute, with $(Mu)_k(U)=b_k(U)$.
Every intermediate subset along such a contribution has its corresponding count in this same interval.

At each subset $S$ store $b_k(S)$ in signal $k-n_S-1$ between zero and $q-1$.
Put $T:=\sum_i T_i$ and use the shift $J$ of Lemma~\ref{lem:exponential_of_a_signal_shift}.
An insertion decreases $n_S$ by one, hence $J\otimes T$ preserves the row number $k$, killing contributions that leave the range.
The required rows are therefore given by
\[
 \exp(J\otimes T)b=\sum_{j=0}^{q-1}(J^j\otimes T^j)b/j! .
\]
Indeed the factors commute, a repeated insertion gives zero, and all $j!$ orders of a contributing set of indices remain in range.
Each application of $T$ is on a full array, even when the subset dimensions differ.
By Lemma~\ref{lem:exponential_of_a_signal_shift} the cost per entry is at most $m(m+1)(A+2)/q$.
This supplies the first $n_S+q$ rows of $Mw$ at every $S$.

Now compute $w(S)$ by increasing $|S|$, obtaining the incoming components by the individual transitions and solving on the remaining $n_S+q$ columns with the known first rows.
By uniqueness this gives $w$ and the output is $Rw$.
For each $i$ the sum of the endpoint dimensions over the transitions is the entire dimension, costing $dB/q$ per entry on the $q$ copies.
The two local solutions, subtraction of incoming terms and extraction of $b$ and $Rw$ take at most five applications from Lemma~\ref{lem:circuits_for_cauchy_submatrices} and $4d$ additions per coordinate before division by $q$.
All these coefficients are rational, giving the stated bound.
\end{proof}

\begin{lemma}\label{lem:signal_schedule_for_involution_products}
With the commuting involutions, subset bits and sums of Lemma~\ref{lem:involution_products_by_subset_transfers}, suppose the insertion sum costs at most $A$ and a single involution at most $I_0$ per entry on common ordered indices.
It suffices to have the required actions on their joint diagonal.
Let $1\leq d\leq\nu$, $\nu\geq2^{64}$ and $0<\delta\leq1/4$.
With $\lceil\log\nu\rceil$ further occupied bits, a triangular implementation of the product on the same indices costs per entry at most
\[
 1.505\sqrt d(\delta(A+2)+
 \delta^{-1}(I_0/2+2^{25}(1+\log\nu)^2)).
\]
If the supplied calls are exact then the implementation is exact.
\end{lemma}
\begin{proof}
Choose the odd $q$ of Lemma~\ref{lem:exponential_of_a_signal_shift} with costs $A+2$ and $I_0/2+2^{24}(1+\log d)^2$.
On the diagonal, insertion of $i$ together with $\Omega_i$ is a transfer of Lemma~\ref{lem:commuting_subset_transfers_on_signal_copies}, with $B=I_0/2$.
Indeed at each transition one application of the involution costs $I_0$ times the common dimension of its two endpoints, while the bound there uses their sum.
The exponential of the sum is the product in that lemma.
Its inverse uses the same circuit conjugated by the signs $(-1)^{|S|}$.
Deletion follows by complementing all subsets.
By the one-bit identity of Lemma~\ref{lem:involution_products_by_subset_transfers} we have
\[
 \mathcal C\exp(\mathcal A^+)\mathcal E\exp(\mathcal A^-)
 =(\prod_i\Omega_i)\exp(\mathcal A^+).
\]
Thus precomposition with $\exp(-\mathcal A^+)$ gives the product in three exponentials.
Divide the $2^{\lceil\log\nu\rceil}$ extra copies into groups of $q$, padding by zeros in the last group.
The relative volume is at most $1+q/\nu\leq1+2^{-31}$.
Before padding, Lemmas~\ref{lem:commuting_subset_transfers_on_signal_copies} and~\ref{lem:exponential_of_a_signal_shift} bound the charge for one exponential by
\[
 \frac{\sqrt d}2(\delta(A+2)+\frac{I_0/2+2^{24}(1+\log d)^2}{\delta}).
\]
Even charging four rational gates per entry for signs gives the stated coefficient.
All extra bits are restored on the diagonal.
\end{proof}

\begin{lemma}\label{lem:direct_transfer}
Consider one addition of Lemma~\ref{lem:active_rows_under_a_common_schedule}, restricted to a part with $1\leq d\leq\nu$ active rows, $\nu\geq2^{64}$.
In active row $i$ let $T_i$ be its transfer from the source controls to the disjoint target controls, zero on the target.
Suppose $\sum_i T_i$ costs $A$ per entry and each $T_i$ costs at most $I_0$ per entry of the full active space of that row, including both source and target.
These bounds may be on common ordered copies with correctness on the joint diagonal.
Then with $\lceil\log\nu\rceil$ further occupied bits and $0<\delta\leq1/4$, the simultaneous additions cost per entry at most
\[
 .501\sqrt d(\delta(A+2)+
 \frac{I_0+2^{25}(1+\log\nu)^2}{\delta})
\]
on the same order, with no further error on its diagonal.
The occupied bits are restored there. With exact calls the result is exact.
The same estimates hold for the weights of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}.
\end{lemma}
\begin{proof}
Use the row controls themselves for the subset decomposition of Lemma~\ref{lem:commuting_subset_transfers_on_signal_copies}.
For $U\subseteq\{1,\ldots,d\}$ take $H_U$ with target controls on the rows in $U$ and source controls on the remaining active rows.
Take the touched set to be the union of the two sides of the addition, leaving any other states inactive.
Use just the source to target terms in the lists of Lemma~\ref{lem:active_rows_under_a_common_schedule}, omitting the exterior signs and the diagonal.
Thus the number and lengths of the lists do not increase.
Each such term acts on its own original row and needs no additional subset bit.
The row transfers commute and $T_i$ sends $H_U$ into $H_{U\cup\{i\}}$ when $i\notin U$, killing it otherwise.
For this transition the two endpoint dimensions sum to the full active dimension of row $i$ times the common dimension of the other factors.
Holding the other controls fixed therefore gives the hypothesis of that lemma with $B=I_0$, even when the two dimensions differ.
Its product $\prod_i(I+T_i)$ is precisely the simultaneous addition.
By Lemma~\ref{lem:exponential_of_a_signal_shift} one group of $q$ copies thus has charge at most
\[
 \tfrac12\sqrt d(\delta(A+2)+
 \frac{I_0+2^{24}(1+\log d)^2}{\delta})
\]
per entry.
Divide the occupied copies into groups of this size, padding the last by zeros.
The relative volume is at most $1+q/\nu\leq 1+2^{-31}$, proving the bound.
\end{proof}

\begin{lemma}\label{lem:walsh_lengths}
For every real $Q\geq 2^{18}$ there is a positive integer $u$, with $\rho:=\sqrt u$ and $246\leq Q/\rho\leq261$ for which the construction of Lemma~\ref{lem:power_of_eight_shortening} on $u$ commuting involutions has the following bounds.
Each term uses at most $Q$ original factors.
Each addition converted into an involution has at most $2^Q$ terms before the private transitions and at most $2^{2Q}$ after expanding them.
The bounds $2^{10}u$ on control bits, $2^{22}u^2$ on additions and $14$ on $\sum\sqrt\alpha$ hold.
\end{lemma}
\begin{proof}
Choose $i$ so that
\[
 8\leq (Q/246)^2/(30\cdot512^{i-1})<4096,
\]
let $L$ be the floor of the middle expression and put $u:=30L\cdot512^{i-1}$.
Then $i\geq2$, $\rho>1000$ and $246\leq Q/\rho\leq246\sqrt{9/8}<261$.
Use the grouping identity of Lemma~\ref{lem:marked_paths_for_commuting_involutions} without padding.
First split into halves and group each half into blocks of $15$.
At the next $i-1$ levels split into four parts and group each part into blocks of $128$.
Repeat the three lists of the identity on each part, so the number of lists at depth $j$ is $6\cdot12^{j-1}$ for $1\leq j\leq i$.
At depth $i$ expand the $L$ instructions of each list successively, with individual nodes at depth $i+1$.
Expand each nested instruction into its constituent list, stopping at depth $2i+1$.

At depth $j\geq3$ there are at most $4\cdot64^j$ nodes.
Indeed at depth $i+1+k$, $0\leq k\leq i-1$, there are at most
$6\cdot12^{i-1}L128^k$.
The ratio to $64^{i+1+k}$ is maximized at $k=i-1$ and then decreases with $i$, giving a ratio at most $2.25$ at $i=2$.
The last expansion has just $15$ children per node.
Thus there are fewer than $2^{12}u^2$ positions, and fewer than $u$ grouping bits since their number is
$(u/15)\sum_{j=0}^{i-1}(12/512)^j$.
The array construction of Lemma~\ref{lem:explicit_cost_of_involution_shortening} gives the stated control and addition bounds.

At each end of a depth-$j$ node use the tests of Lemma~\ref{lem:power_of_eight_shortening} at deviation $3.4\sqrt{j|T'|}$ on a tested set $T'$.
The sum of cube roots of nonglobal marked fractions is at most
\[
 \sum_{j\geq1}2n_j(4j\exp(-23.12j))^{1/3}<.01,
 \qquad n_1=6,\quad n_2=72,\quad n_j=4\cdot64^j\ (j\geq3),
\]
by summing the tail with ratio $64(4/3)^{1/3}\exp(-23.12/3)$.
Thus the four sweeps and six restored additions of Lemma~\ref{lem:power_of_eight_shortening} give
\[
 \sum\sqrt\alpha\leq6(4\cdot.02+\sqrt{2.01/4}+3\sqrt{1.01/4})<14.
\]

For level $l$ the inherited set size at depth $j\geq l$ is at most
$u/(30\cdot512^{l-1}4^{j-l})$.
This follows from the list sizes up to depth $i$, and then from splitting into $L\geq8$ individual instructions and the subsequent expansions.
On any segment without an internal mark, count the complete intervals at level $l$ and use the parent test on the two boundary intervals at each deeper subdivision, exactly as in Lemma~\ref{lem:power_of_eight_shortening}.
This bounds level-$l$ rises by
\[
 2+\frac{6.8\rho}{\sqrt{30}}(6(12/\sqrt{512})^{l-1}\sqrt l
 +2(1/\sqrt{512})^{l-1}\sum_{j\geq0}2^{-j}\sqrt{l+j+1}).
\]
For $l=1$ this is at most $16.2\rho$.
Summed over $l\geq2$ it is at most $15.5\rho$.
Indeed use $\sqrt z\leq1+z/4$ in the series and $\sqrt1=1$ in the first term at level one.
For $c:=12/\sqrt{512}$ and $d:=1/\sqrt{512}$ the sum of the parenthesized bounds for $l\geq2$ is at most
\[
 6(\frac{1.25c}{1-c}+\frac{.25c}{(1-c)^2})
 +2(\frac{3.5d}{1-d}+\frac{.5d}{(1-d)^2})<12.45,
\]
and $2i\leq.01\rho$.

Each basic instruction belongs to a level-one rise or to the one such expansion open at the start.
Thus there are at most $15(16.2\rho+1)<246\rho$ basic instructions.
For the binary choices count only nonbasic instructions, at most
$6\cdot12^{i-1}L+128(15.5\rho+2i+1)<2100\rho$, by counting roots, children of higher rises and open ancestors.
Here $6\cdot12^{i-1}L/\rho\leq6\sqrt{4096/30}$.
It suffices to specify the positions of the rises, since all other choices are stays.
For $a:=\lceil2100\rho\rceil$ and $b:=\lfloor32\rho\rfloor$ their number is at most
\[
 \sum_{j=0}^b\binom aj\leq(\exp(1)a/b)^b<2^{240\rho},
\]
by evaluating the binomial at $b/a$.
The two endpoints, termination and signed identity need at most $2(12+4\log \rho)+2<\rho$ further bits.
This proves the claims, since private transitions use at most one more bit per basic instruction.
\end{proof}

\begin{lemma}\label{lem:walsh_single_child_row}
For an integer $\kappa\geq6$ let $\nu:=2^{120\kappa}$.
The binary conclusion of Theorem~\ref{thm:single_row_reduction_bound} holds for a Walsh transform of width $x$ with just one child width $u$, where
\[
  x/\nu\leq u\leq 2^{38}x/\nu,\qquad R:=2^{61}.
\]
The exact surcharge in that theorem is unchanged.
The hypothesis is $x/\nu\geq U^2$ with either of the following choices of $U$ and corresponding upper bounds on the additional occupied bits,
\[
 \begin{array}{c|cc}
 &U&\text{bits}\\ \hline
 \text{exact sparse}&2^{145}(1+227\kappa)^{72}& 2^{70}x/\nu+2^{5424+477\kappa}\\
 \text{direct}&2^{52+227\kappa}(1+227\kappa)^2&2^{70}x/\nu+2^{60+227\kappa}\kappa^2 .
 \end{array}
\]
\end{lemma}
\begin{proof}
Take $\rho=1$ if $\kappa<2^{11}$ and otherwise the largest power of eight at most $\kappa/2^{11}$.
For $\kappa\geq2^{18}$ use instead Lemma~\ref{lem:walsh_lengths} with $Q:=\kappa$, so $\kappa/\rho\leq261$.
In all cases $\kappa/\rho\leq2^{14}$.
Pair the bits as in Lemma~\ref{lem:row_widths_for_cyclic_products}, distributing the pairs evenly among $\nu \rho^2$ blocks of capacity $\beta:=\lceil x/(2\nu \rho^2)\rceil$ pairs.
Pad frequency lists with zeros.
Use a single involution per row when $\rho=1$.
Otherwise Lemma~\ref{lem:power_of_eight_shortening} or Lemma~\ref{lem:walsh_lengths} applies.
In the binary case the two private transitions of each block have the same phase, so one may keep the entire bit flip.
There are at most $2^{121\kappa}$ lists of at most $\kappa$ phases each.
Indeed the binary choices, endpoints and signed identity in that lemma use at most $\kappa$ bits when $\rho>1$ by the respective term counts.
Take $w:=33\kappa$ slots of $w$ rows, with one marker bit per row, and $u:=w^2 \beta$.
Since $\beta\leq .5001x/(\nu \rho^2)$, the width bounds follow.

Use Lemma~\ref{lem:walsh_insertion_deletion_cost} for the insertion and deletion sums.
Writing $z$ for the normalized triangular child cost, a sum costs at most $A:=U+2^{36}\sqrt u z$ per entry.
The exact version uses the same expression with $z_{\rm ex}$.
Indeed each of at most $2^{50}\kappa^2$ sparse operations and additions costs at most $2^{90}(1+227\kappa)^{70}+2^{21}$ per entry by Theorem~\ref{thm:exact_sparse_translations}, or $2^{227\kappa+1}$ directly.
The controls use at most $2^{60+227\kappa}\kappa^2$ bits including the signed flips and $2^{20}\nu \kappa^2$ original bits.
The cells use $2^{12}u$ bits.
For $t\leq2^{227\kappa}$, the common exact reserve fits the first line since
\[
 2^{5420}(2^{476.7\kappa}+2^{227\kappa}(1+2^{60+227\kappa}\kappa^2))
 +2^{60+227\kappa}\kappa^2 \leq 2^{5424+477\kappa}
\]
for $\kappa\geq6$.

We give a pass estimate valid also for the mixed construction.
In Lemma~\ref{lem:involution_products_by_subset_transfers} on $d$ active rows retain weights within $.72\sqrt d$ of $d/2$, so that the retained fraction exceeds $1/2$ by Chebyshev's inequality.
For $X$ binomial with parameters $d,1/2$ and largest retained weight $\beta_{\rm top}$, we have
\[
 \E[(\beta_{\rm top}-X+1)_+]
 \leq 1+\tfrac12(.72+\sqrt{.72^2+.25})\sqrt d
 <1+.80\sqrt d,
\]
where we used $2t_+=t+|t|$ and Cauchy--Schwarz.
As in Theorem~\ref{thm:single_row_reduction_bound} the six exponentials including both assignments cost at most $(5\sqrt d+16)A$.
Indeed each costs at most $(2+.80\sqrt d)(A+4)$ including the initial accumulation and the shift of one in the deletion fractions, and $A\geq2^{100}$.
Averaging and summing by Lemma~\ref{lem:power_of_eight_shortening} or~\ref{lem:walsh_lengths} bounds the passes by $(80\sqrt \nu+2^{26}\rho^4)A$.
This gives the claimed $R$ since $2^{26}\rho^4\leq\sqrt \nu$ and
\[
 81\cdot 2^{36}\cdot 33\cdot 2^{14}\sqrt{.5001}<2^{61}.
\]
The signs and endpoint maps fit the remaining allowance as they use at most $2^{28}\kappa^4$ operations.
The $2^{22}\rho^4$ steps with surcharge $2^{10}\ell_{\rm ord}(A+A_{\rm ex})$ give the stated exact allowance.
If exact children are used throughout, no triangular correction is required.
\end{proof}

\begin{lemma}\label{lem:walsh_insertion_deletion_cost}
Under the parameters of Lemma~\ref{lem:walsh_single_child_row}, one insertion or deletion sum uses at most $2^{36}$ changes of width $u$ in relative volume and at most $2^{50}\kappa^2$ sparse calls and other elementary operations per entry.
All row and column degrees and the number of signed flips at any one split are at most $2^{227\kappa}$.
\end{lemma}
\begin{proof}
Use $s:=16\kappa$ and $d:=2^{12}$ in Lemmas~\ref{lem:packing_row_corrections} and~\ref{lem:rank_one_binary_phases}.
With $\theta:=2^{-w}$ take $\lfloor1/(11\theta)\rfloor$ paths in the marking argument of Lemma~\ref{lem:packing_row_corrections}.
For any $w\geq31$ the overlap moment is at most $\exp(1)$, so the matched fraction is at least $(1/11-\theta)(1-2\exp(1)/11)>1/22$.
There is no padding loss on the digits.
The monomial generating function evaluated at $15/16$ gives at most
$(31/15)^{32\kappa}2^{4\kappa}<2^{37.6\kappa}$ monomials per list.
Including an erased set of size $16\kappa+1$ gives at most $2^{191.6\kappa}$ triples of list, monomial and erased set.
This fits $d^{16\kappa+1}$, so the rank-one labels can be assigned disjointly for each path.
The three parts are again the direct sum and the two ends of the packed correction, with its middle as in Lemma~\ref{lem:packing_row_corrections}.

Split the $16\kappa+1$ erased rows, in order, into four successive groups of size $4\kappa$ or $4\kappa+1$.
For each term $\alpha$ record the triple, path and full digit endpoints on all erased rows.
For group $j$ let $i_j(\alpha)$ record only the list, path, slots of that group, the corresponding phase columns in nondecreasing order and the endpoints of the group.
Write $A_\alpha$ for the digit and control matrix including the marker moves on the other rows of the path.
Write $B_{j,i_j}$ for the prescribed cell operations of group $j$ with marker moves on those erased rows.
These local indices determine $B_{j,i_j}$ since each cell operation needs only its row, phase and endpoint.
Every $B$ commutes with every $A$.
Different groups commute even across terms, since a collision on a row gives two identical rises or two identical falls, hence zero in either order.
Using four independent signed-flip families of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, start with
\[
 \sum_\alpha A_\alpha\prod_{j=1}^4\theta^{(j)}_{i_j(\alpha)}
\]
and successively take the symmetrized product with
$\sum_i\theta^{(j)}_i B_{j,i}$ for $j=1,\ldots,4$.
At each step the equal index is retained and just its flip is removed.
The group sums use prescribed endpoints, so splitting their directions retains the same indices.
Their number is bounded by
\[
 2^{154\kappa}\binom{33\kappa}{4\kappa+1}\binom{5\kappa+1}{\kappa}2^{12(4\kappa+1)}
 \leq 2^{223.2\kappa+16}\leq2^{227\kappa}.
\]
Indeed the two binomials at $4\kappa$ and $5\kappa$ in place of $4\kappa+1$ and $5\kappa+1$ have logarithms at most $17.584\kappa$ and $3.610\kappa$ by binary entropy, and the two increments together cost at most four bits.
On the full digit side of the $A$ sum each path and triple determine the endpoint choices and the resulting rank tuple.
On the rank side, for each path the tuple determines the triple, leaving at most $d^{16\kappa+1}$ full endpoint choices.
Both counts fit the asserted degree even with $2^{33\kappa}$ paths, since $225\kappa+12\leq227\kappa$.

For the direct sum separate the control, then bisect the slots twice into four groups, indexing by list, monomial and path.
Use the pairings of Lemma~\ref{lem:fourier_volume_and_sparsity_per_node} with each used row carrying its own rise.
Bisect the $2^{12}$ directions inside each group.
The history bound is now
\[
 2^{(121+37.6+33)\kappa}14^{\lceil33\kappa/4\rceil}<2^{227\kappa}.
\]
Here each direction is a partial digit permutation by Lemma~\ref{lem:rank_one_binary_phases}.
Each group takes at most $4^{12}$ leaves with two changes apiece.
The number of occurrences of the group sums is $2\cdot4^2$ for the direct part and $2+4+8+16$ for each end of the correction.
Thus the relative volume is at most $22(92\cdot2^{25}+10)<2^{36}$.
There are fewer than twice as many tree nodes as leaves, at most ten additions or scalings at each, and the packed middle costs at most $2w+20$ sparse calls.
These fit the claimed operation bound, including the repeated control sums.

In each resulting word the original control matrix occurs once.
The other factors preserve the data frequencies and do not act on the original controls.
The proof of Lemma~\ref{lem:row_reduction_work_and_space} therefore applies also to restricted calls and commutation, with identical repeated child changes.
\end{proof}

\subsection{Counting assignments and passes}

\begin{lemma}\label{lem:pass_cost_before_exact_recovery}
In the applications of Lemma~\ref{lem:involution_products_by_subset_transfers} in Lemmas~\ref{lem:walsh_single_child_row} and~\ref{lem:four_row}, let $A'$ be the common bound for one sum, including the restriction estimates, with $A'\geq2^{100}\varpi$.
If $2^{42}\rho^4\leq\sqrt \nu$, the total charge for the passes before exact recovery is at most $49\sqrt \nu A'$ per entry.
For the construction of Lemma~\ref{lem:walsh_lengths} the coefficient $49$ may be replaced by $41.9$.
For a single pass on $d\geq10^6$ active rows one may use $3.04\sqrt d A'$.
\end{lemma}
\begin{proof}
For $d\geq 10^6$ active rows retain weights within $.38\sqrt d$ of $d/2$.
A mode of $X\sim{\rm Bin}(d,1/2)$ has probability at least $.749/\sqrt d$.
Indeed $\binom{2b}b/4^b\geq3\sqrt2/(8\sqrt b)$ by induction from $b=2$, using $(2b+1)^2\geq4b(b+1)$.
For $d=2b+1$ multiply this probability by $(2b+1)/(2b+2)$.
At distance $j$ outward from either central mode the ratio to its probability is at least
$1-2j(j+1)/d$, by multiplying successive ratios each at least $1-4i/d$ at step $i$.
Taking $J:=\lfloor .38\sqrt d\rfloor-1$, the retained mass is at least
\[
 \frac{1.498}{\sqrt d}\sum_{j=1}^{J}(1-2j(j+1)/d)
 =\frac{1.498J}{\sqrt d}(1-2(J+1)(J+2)/(3d))>1/2.
\]
Here $J\geq.378\sqrt d$ and $J+2\leq.381\sqrt d$.

In the pass calculation of Lemma~\ref{lem:walsh_single_child_row} the coefficient $.80$ can thus be replaced by $.5041$, since
$(.38+\sqrt{.38^2+.25})/2<.5041$.
The six exponentials cost at most $(3.025\sqrt d+13)A'$ for $d\geq10^6$, proving the single pass bound.
Including smaller $d$ by the original estimate gives $(3.04\sqrt d+2^{12})A'$ for all $d$.
The exact correction is unchanged since it uses unrestricted powers.
Sum by Lemma~\ref{lem:power_of_eight_shortening} or Lemma~\ref{lem:walsh_lengths} over at most $2^{22}\rho^4$ steps.
The resulting coefficient is at most $3.04\cdot16+2^{-8}<49$, or $3.04\cdot13.78+2^{-8}<41.9$ in the latter case, since the displayed sweep bound in Lemma~\ref{lem:walsh_lengths} satisfies
\[
 6(4\cdot.02+\sqrt{2.01/4}+3\sqrt{1.01/4})<13.78 .
\]
\end{proof}

\begin{lemma}\label{lem:marker_assignments_and_ternary_digit_encoding}
For the one-bit markers in Lemma~\ref{lem:walsh_insertion_deletion_cost}, $16$ assignments suffice.
For the ternary digits of Lemma~\ref{lem:ternary_digit_for_walsh_phases} a tuple of digits with $D_1$ possible values has a binary encoding in $\lceil\log(128D_1)\rceil$ bits with complete copies occupying more than $.99$ of the addresses.
\end{lemma}
\begin{proof}
Write $\theta:=2^{-w}$ and sample $c/\theta$ independent paths for $c=1/8$.
Conditional on one path acting, fix that path and the source.
If the chance that a fresh path conflicts at either end is $z$, the conditional survival probability is $(1-z)^{c/\theta-1}$.
By Lemma~\ref{lem:matching_paths_with_marker_pairs}, $\E[z]\leq 2B\theta$ with $B=\exp(1)$.
Consequently the expected isolated fraction is at least
\[
 c(1-2B\theta)^{c/\theta-1}\geq c\exp(-2.001Bc)
\]
by convexity and $\ln(1-x)\geq-x/(1-x)$, using $w\geq23$.
This exceeds $1/16$, so sixteen assignments cover all addresses after permuting the inputs and outputs.
In the binary case the digits have a binary encoding with no loss.

If there are $D_1$ full digit strings, use $\lceil\log(128D_1)\rceil$ bits and as many disjoint complete copies of the strings as fit.
They occupy more than $.99$ of these addresses.
Use each copy separately and ignore unused addresses internally as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
The unused fraction is less than $1/128$.
The extra seven bits fit the original control bound $2^{20}\nu \kappa^2$.
\end{proof}

\subsection{Two sizes of digits for large widths}

\begin{lemma}\label{lem:walsh_join}
In a direction tree of Lemma~\ref{lem:walsh_insertion_deletion_cost}, a prescribed control factor on separate coordinates may travel with one fixed direction instead of requiring a separate split.
For a sum of directed partial permutations of degree one per term, the sparse degree and flip counts are bounded by the number of histories including each original term index, provided the prescribed factor is also a weighted partial permutation per term.
For $w\geq100$ slots with at least $38w/21$ candidate rows per slot, seven assignments of the markers suffice, each using at most $2^w$ paths.
\end{lemma}
\begin{proof}
At each split in Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} pass the factor, including its coefficient and any inherited signed flips, to the child containing the fixed direction.
At unused slots the cell move can be the identity.
Across the split the prescribed coordinates are separate, so the two orders still give the indicated pairing.
In the changed cell basis the prescribed factor can be applied with the digit move in the same sparse term.
For a prescribed endpoint the digit matrix may also travel with the factor, since the cell operation for that index is independent of the current digits and the changes are on fixed directions.
In this case all cell factors act independently of the digits.
Complementary rises or falls commute with the other markers.
The histories prescribe all signed flips and the additional factors, giving the degree bound.
The original row factor occurs once in every word, with the same restriction property as in Lemma~\ref{lem:row_reduction_work_and_space}.

For the assignment bound sample $N:=\lfloor .4/\theta\rfloor$ independent uniform paths with $\theta:=2^{-w}$.
Keep only moves with a source of degree one and at each target keep one surviving move if possible.
Every move between retained addresses is then matched.
For an original edge let $1+X,1+Y$ be the degrees of its two endpoints.
The number retained is at least the sum of $\mathbf1_{X=0}/(1+Y)$ over the original edges.
Fix a sampled path and a uniform source admitting it.
For a second sample let $I,J$ indicate incidence at the two ends.
Averaging over the first path and source gives means at most $C\theta$ with $C:=1.74$.
Indeed agreement of the two paths in a slot doubles the probability of incidence there. As in Lemma~\ref{lem:matching_paths_with_marker_pairs} the ratio to $\theta$ is at most
$(1+21/(38w))^w\leq\exp(21/38)<1.74$.
For $0\leq z\leq1$ use $(1-I)z^J\geq1-I-(1-z)J$.
By independence conditional on the first path and source, followed by convexity, we have
\[
 \E[\mathbf1_{X=0}z^Y]\geq (1-C\theta(2-z))^{N-1}
 \geq .9999\exp(-.4 C(2-z))
\]
by $\ln(1-u)\geq-u/(1-u)$.
Integration and multiplication by $N\theta$ give a matched fraction in expectation at least
$.999(\exp(-.4 C)-\exp(-.8 C))/C>1/7$.
Partition the addresses into seven batches as in Lemma~\ref{lem:marker_assignments_and_ternary_digit_encoding}.
\end{proof}

\begin{lemma}\label{lem:walsh_selections}
Consider the one-sided selection of Lemma~\ref{lem:walsh_join} on $f$ slots, with $r$ rows per slot and uniform markers of $D$ values.
Each path changes one marker in every slot from zero to one.
The following rows give lower bounds on the matched fraction using the indicated numbers of paths.
\[
\begin{array}{c|rrrc}
 &D&r&\text{paths}&\text{fraction}\\ \hline
 f\geq23&2&f&2^{f-2}&1/11\\
 f\geq5&2&2f&2^{f-1}&1/7\\
 f\geq23&2&16f&\lfloor.64\cdot2^f\rfloor&1/5\\
 f\geq100&18&31f&\lfloor.4\cdot18^f\rfloor&.144
\end{array}
\]
\end{lemma}
\begin{proof}
For $\theta:=D^{-f}$ and $N$ sampled paths each of the two incidence means is bounded by $C\theta$ with $C:=\exp((D-1)f/r)$, using $(1+(D-1)/r)^f\leq C$.
Use the integral in Lemma~\ref{lem:walsh_join}.
With $b\geq (N-1)C\theta/(1-2C\theta)$ the expected matched fraction is at least
\[
 N\theta\int_0^1(1-C\theta(2-z))^{N-1}\mathrm{d}z
 \geq N\theta(\exp(-b)-\exp(-2b))/b .
\]
In the first, third and fourth rows take $b=.680,.682,.694$ respectively.
In the second row use $C:=\exp(1/2)$ and $N=1/(2\theta)\geq16$.
The integral times $N\theta$ is
\[
 \frac{(1-C/(2N))^N-(1-C/N)^N}{C}
 \geq\frac{(1-C/32)^{16}-\exp(-C)}{C}>1/7
\]
by monotonicity of $(1-a/N)^N$ for fixed $0<a<N$.
Substitution gives the stated bounds.
\end{proof}

\begin{lemma}\label{lem:walsh_projected}
For $Q\geq2^{41}$ the binary schedule on $u'=(\rho')^2$ blocks per row can be chosen with
\[
 25\leq Q/\rho'\leq26.
\]
With the phase lists of Lemma~\ref{lem:row_widths_for_cyclic_products}, each addition converted into an involution has at most $2^Q$ terms of at most $Q$ phases each.
The control and addition bounds are $2^{10}u'$ and $2^{22}(u')^2$, and the $12.5$ pass bound of Lemma~\ref{lem:parallel_pass} applies under the same size hypothesis.
Alternatively with $Q:=5\kappa/3$ one can retain the bound $2^Q$ on terms and use at most $\kappa$ phases per term, with $20\leq\kappa/\rho'\leq20.10$.
\end{lemma}
\begin{proof}
Use the projected schedule of Lemma~\ref{lem:phase_lengths}, with its auxiliary groups of $64$ blocks, $K:=2^{19}$ and $B:=64K$.
Choose $i$ by
\[
 4096\leq (Q/14.5)^2/(64B^{i-1})<4096B,
\]
take the floor $L$ of the middle quantity and put $u:=64LB^{i-1}$, $\rho:=\sqrt u$.
Then $i\geq3$ and $14.5\leq Q/\rho\leq14.5\sqrt{4097/4096}$.
Use its complementary $1/16$ of the top labels within the central band and its extra projection following the first list.
The signs in the binary application equal their own inverses.

Through depth $i$ take the three lists of each part consecutively, with the flips on that part, and test only local inherited sets and those of the parent, without taking unions over parts.
For chronological subdivision thereafter use the rule of Lemma~\ref{lem:mixed_lengths} with $64$ in place of $32$.
Divide a list longer than $4096$ into $64$ nearly equal consecutive pieces, repeating until the pieces have between $64$ and $4096$ instructions, then take the individual instructions.
Use this also for the $K$ children of a higher instruction.
Each subdivision reduces the inherited set sizes by at least a factor $63$, since $\lceil n/64\rceil\leq n/63$ for $n>4096$.
For the last expansion take all basic children directly, inheriting no bits.
Thus at depth $j\geq2$ the node bound is
\[
 n_j:=576\cdot192^{\min\{i,j\}-2}4096^{\max\{0,j-i\}} .
\]

Use the same thresholds $t_0=.04$, $t_1=2.7$, $t_2=4$, $t_j=3.5\sqrt j$ from $3$ to $i$ and $t_j=4\sqrt j$ thereafter.
For the first two levels the smallest nonempty tested set has even size $n\geq LB^{i-2}\geq2^{37}$.
The central mass and one-sided bounds used there still apply, since
\[
 \frac{.80(n+1)}{4n(a-1/\sqrt n)}
   \exp(-2n(a-1/\sqrt n)^2/(n+1))
 <.21\exp(-2a^2)/a
\]
for $a=2.7,4$ in this range.
For the deeper tests through $i$ keep the estimates of that lemma.
For $b=1,1/3$ the tail of the bound for $\sum\mu_x^b$ above $i$ is at most
\[
 \frac{2\cdot576\cdot192\cdot4096(256\exp(-128))^b}
 {1-4096(5/4)^b\exp(-32b)},
\]
using the largest first term, at $i=3$.
Adding the level-two term and the geometric majorant from level three with ratio $192(4/3)^b\exp(-24.5b)$ gives less than $10^{-10}$ and $.051$ respectively, excluding the two internal top positions.
Each of those positions has marked fraction below $.000002$ as before.

For level $l\geq2$ count complete lists individually, each contributing at most $2t_l$ times the square root of its own number of level-$l$ bits.
Thus omit the divisor eight on $6C^{l-1}t_l$ from grouping into passes.
Use the boundary calculation of Lemma~\ref{lem:phase_lengths} with $d:=.126>1/\sqrt{63}$ in place of $1/8$ in the geometric sums.
With $C:=192/\sqrt B$, $D:=1/\sqrt B$ and $t_3=3.5\sqrt3$, we have
\[
\begin{aligned}
 T&\leq t_2+d(t_2+t_3)+d^2(t_3+8)
       +d^3(8+4\sqrt5)/(1-d\sqrt{5/4}),\\
 H_1&\leq2+\frac{\rho}{8}\max\{5.56,.12+T\}<.707\rho,\\
 \sum_{l=2}^i H_l
 &\leq 2i+\frac{\rho}{8}
 (6Ct_2+\frac{6C^2t_3}{1-1.32C}
 +\frac{4Dt_3}{(1-1.32D)(1-1.32d)})<.106\rho ,
\end{aligned}
\]
since $t_j\leq4\sqrt j$ for $j\geq4$, $8/t_3<1.32$ and $(2i+1)/\rho<10^{-6}$.
The number of roots divided by $\rho$ is $(3/8)C^{i-1}\sqrt L<153$.
Hence there are at most $(153+.1061K)\rho<55800\rho$ binary choices and at most $.813\rho$ rises.
By the binomial calculation of Lemma~\ref{lem:mixed_lengths}, their description takes at most
$.814\rho\log(55801\exp(1)/.814)<14.3\rho$ bits including rounding.
The endpoints, termination and signed identity use fewer than $.01\rho$ more bits.

Finally use sets of $20$ blocks on the same set bits, so $u'=20u/64$.
There are at most $20(H_1+1)<Q$ phases per term, and multiplying the bounds for $Q/\rho$ by $\sqrt{64/20}$ gives the asserted interval.
There are fewer than $2u'/20$ grouping bits and at most $4\cdot3^iu'<2^{12}(u')^2$ positions as in Lemma~\ref{lem:explicit_cost_of_involution_shortening}.
This proves the control and addition bounds including the array bits.
The count in Lemma~\ref{lem:parallel_pass} applies with the same marked fractions and the same two exceptional positions.

For the alternative use sets of $12$ blocks instead of $20$ in the last step.
The tests, rises and binary choices on the set bits are unchanged.
Now $u'=12u/64$, $12(H_1+1)<12Q/20=\kappa$, and
\[
 20\leq\kappa/\rho'=(Q/\rho)\sqrt{64\cdot12}/20
 \leq14.5\sqrt{4097/4096}\sqrt{64\cdot12}/20<20.10.
\]
There are fewer than $2u'/12$ grouping bits and the same bound $4\cdot3^iu'$ on positions, since the last expansion uses twelve children per set.
The pass bound is unchanged.
\end{proof}

\begin{lemma}\label{lem:cube_window}
For $0\leq d\leq2^{130}$ the cube of Lemma~\ref{lem:exact_cube_adjacency} on $2^d$ bits costs at most $2^{2900}$ per entry with the same reserve.
\end{lemma}
\begin{proof}
Through $d=2^{23}$ use the table of Lemma~\ref{lem:cube_planes} as in Lemma~\ref{lem:exact_cube_adjacency}, at cost at most $2^{1518}$.
For $x:=\log d>23$ take the step of Lemma~\ref{lem:cube_tail}.
Its multiplier is at most $2^{17+2x}$ and the child parameter satisfies
\[
 \log d'\leq F(x):=\log(3(x-1)2^{2x/3}/.65+4x).
\]
Indeed $d'/d\leq(1+d')/(1+d)$.
The function $F$ is increasing, and successive upper bounds starting at $130$ are
\[
 \begin{array}{rrrrrr}
 130&95.89&72.71&56.85&45.91&38.31\\
 32.97&29.19&26.49&24.54&23.13&22.10 .
 \end{array}
\]
Each entry after the first is at least $F$ of the preceding one, by substitution.
The sum of $17+2x$ at the first eleven entries is below $1340$.
Every child cost allowance is at least $2^{1518}\geq d^2$ as required in Lemma~\ref{lem:cube_step}.
The reserve calculation of Lemma~\ref{lem:exact_cube_adjacency} is unchanged.
\end{proof}

\begin{lemma}\label{lem:walsh_individual}
Consider an individual active row of Lemma~\ref{lem:active_rows_under_a_common_schedule}, with the padded paired data of that row. Write $v$ for the width to be transformed.
Suppose a Fourier change in either direction at this width costs at most $z\sqrt v$ per entry on common ordered copies, with the required action on the diagonal.
The following implementations of the row involution have total child cost at most $z\sqrt v$ per entry.
\begin{itemize}
\item For an addition between disjoint controls, one may take $v$ to be the full padded width or just the width of the first half of every pair together.
Charge in addition the transfer at fixed transformed frequency on the full active control space and at most four rational gates per entry.
For the smaller width each term of the transfer may also translate the untransformed data.
\item For the product of all block involutions on a binary row with $b$ blocks distributed and padded as in Lemma~\ref{lem:walsh_single_child_row}, use the full width and charge in addition at most $2b+8$ rational gates per entry.
\end{itemize}
The implementation is exact for exact children. In either case the error is strictly forward on the ordered copies and acts only on this row and auxiliary registers.
\end{lemma}
\begin{proof}
In the first case write the involution as a diagonal sign plus a transfer from $S$ to $D$ as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
Retain the input wires for the diagonal sign.
Transform the chosen data only at controls in $S$, apply the transfer at each frequency with zero inputs elsewhere, and transform back only at controls in $D$.
Add the signed original inputs.
Each control has the entire data register and all ordered copies, so the fraction charged for the two changes together is
\[
 \frac{|S|+|D|}{|\text{active controls}|}\leq1 .
\]
No grouping or rounding of the copies is needed.
For the smaller width, fix the first frequencies $\lambda$ on every block.
Expand each term into its private bit transitions as in Lemma~\ref{lem:active_rows_under_a_common_schedule}.
The factor on a block is then $1$ or $\psi(\lambda,\mu)^{\pm1}$ in the notation of Lemma~\ref{lem:row_widths_for_cyclic_products}.
For fixed $\lambda$ this is a character of the remaining frequency $\mu$, so its physical action on the second half is a translation.
These translations commute, are prescribed by the term and the fixed frequencies, and require no further changes.
This follows by changing variables in the Fourier sum, with the two signs giving opposite translations.
In either implementation the transfer ignores padding frequencies and translates padding by zero, restoring the padding on the diagonal.

In the second case the private bits are flipped by a permutation.
If the two halves have $d$ actual bits each, the remaining multiplier has matrix entries
\[
 2^{-d}(-1)^{u\cdot w+x\cdot y+x\cdot w+u\cdot y}
\]
by Lemma~\ref{lem:row_widths_for_cyclic_products}, with input $(x,y)$ and output $(u,w)$.
Thus one Walsh change suffices with two diagonal maps and an exchange.
Perform the change on all $v$ bits and undo it on padding alone by ordinary stages.
Even distribution and rounding up leave at most one unused pair per block, hence at most $2b$ such stages.
The normalization is rational.

In both cases use the same earlier order throughout and swap only this row's data into the auxiliary register and back.
Products and sums preserve triangularity and have the asserted diagonal.
In particular, when used at a prescribed subset transition, the error takes that same transition and commutes with the true insertions on other rows as required in Lemma~\ref{lem:exact_signal_recovery_on_active_rows}.
\end{proof}

\begin{lemma}\label{lem:walsh_log_row}
Use the exact sparse variant of Lemma~\ref{lem:walsh_single_child_row} with $\kappa\geq2^{18}$ divisible by eight and $x/\nu\geq U^2$, where
\[
 \nu:=2^{j/8},\quad j\in8\mathbb Z,\quad 2^{18}\leq j\leq\kappa,\qquad U:=2^{145}(1+89\kappa)^{72},\qquad
 R:=\begin{cases}2^{10.50}&\kappa<2^{41},\\2^{9.37}&\kappa\geq2^{41}.\end{cases}
\]
For $\kappa\leq2^{122}$ we may replace $U$ by $\min\{U,2^{3230}\}$.
A triangular reduction of normalized cost at most $R(1+z)$ uses at most three child widths in $[x/\nu,2^{38}x/\nu]$, with $z$ the largest normalized child cost.
After the child orders it uses at most $2^{256w^2+30}(1+\rho)^2\sqrt\nu$ levels, where $w:=15\kappa/2$ and $\rho$ is specified below.
Apart from the children the additional bit allowance is $2^{70}x/\nu+2^{5424+187\kappa}$.
\end{lemma}
\begin{proof}
The row count may be smaller than $2^{\kappa/8}$.
Use $\nu$ rows of $\rho^2$ blocks, distributing the pairs of bits evenly with capacity $\beta=\lceil x/(2\nu\rho^2)\rceil$.
The marker, digit and sparse estimates use only $\log\nu\leq\kappa/8$, and $\nu\geq2^{64}$ suffices for the simultaneous additions.
Use Lemma~\ref{lem:mixed_lengths} at $Q:=\kappa$ for $\kappa<2^{41}$.
For larger $\kappa$ use the alternative in Lemma~\ref{lem:walsh_projected} at $Q=5\kappa/3$, writing $\rho$ for its $\rho'$.
Use $w:=15\kappa/2$ slots of $R_1:=31w$ rows each, with $u:=16R_1w\beta$.
The width bounds follow from $20\leq \kappa/\rho\leq94$ and $\beta\leq.5001x/(\nu \rho^2)$.
Take $s:=13\kappa/4$ tolerated erasures, marker size $18$ and digit size $16$ in Lemmas~\ref{lem:packing_row_corrections} and~\ref{lem:rank_one_binary_phases}.
Expand each monomial fully in erasures and collect equal products before packing.
For each list and path a product is specified by the slots carrying $\mathcal R$ and their nondecreasing column numbers, since oddness supplies the same overall phase for every monomial.
Count the subset and column sequence together.
For $j$ chosen slots there are $\binom{\kappa+j-1}{j}$ weakly increasing sequences.
Thus the number of such choices per list, also bounding the direct monomials, is at most
\[
 \sum_{j=0}^w\binom wj\binom{\kappa+j-1}j
 =[X^{\kappa-1}](1+X)^{\kappa-1}(2+X)^w
 \leq 5^{\kappa-1}(9/4)^w,
\]
by the binomial theorem and evaluation at $X=1/4$.
There are at most $\nu 2^Q$ lists before private transitions are expanded.
Thus the label logarithm per path is at most
$(1/8+5/3+\log5+7.5\log(9/4))\kappa<12.89\kappa$.
Only errors with at least $s+1$ erasures survive by Lemma~\ref{lem:multilinear_polynomial_for_sign_products}.
Use the first $s+1$ erased slots in each product for compression.
The labels fit their rank-one budget.
For the other erasures apply $PQ$ in place of $I-PQ$ between the same controlled changes in the middle of Lemma~\ref{lem:packing_row_corrections}, one digit at a time.
For the correction take $e:=\lceil.002w\rceil$ and $2^e18^w$ independent uniform paths with independent $4e$-bit tags, using only the first $r:=\lceil w/16\rceil$ rows per slot.
At a random source the zero counts in the slots are independent copies of $Z\sim\operatorname{Bin}(r,1/18)$.
For $Z>0$ we have $1/Z\leq1/(Z+1)+3/((Z+1)(Z+2))$.
Thus, taking the integrand zero at $Z=0$, the binomial formula gives
\[
 \E[\mathbf1_{Z>0}r/(18Z)]\leq1+54/(r+2).
\]
Indeed after division by $Z+1$ or $(Z+1)(Z+2)$, summing the binomial probabilities uses the corresponding sums with $r+1$ or $r+2$ trials.
The chance that some count is zero is at most $w(17/18)^r<10^{-6}$.
Otherwise the conditional failure probability is at most the reciprocal of the expected number of acting paths by independence and $\exp(-t)\leq1/t$.
Averaging on these words costs at most $2^{-e}(1+54/(r+2))^w<10^{-6}$.
As in Lemma~\ref{lem:terminal_tags} the expected fraction lost through another path with the same tag reaching the target is at most $2^{-2e}\exp(17\cdot16)<10^{-6}$.
Fix choices covering at least $.999$ of sources, retaining the tag in the middle since $12.89\kappa+4e<4(s+1)$.

For the direct computation put $h:=\max\{w,2^{21}\}$ and $J:=22.5h$.
Use the first $J\leq24w$ marker rows per slot and add $h-w$ slots of $J$ markers alone.
In these additional slots perform a pure rise using the unused label of Lemma~\ref{lem:terminal_labels}.
Use the ordered matching of case III of Lemma~\ref{lem:ordered_matching_by_strict_priority} with alphabet size $D:=18$ as in Lemma~\ref{lem:terminal_balanced}, without imposing either frequency test.
Indeed $h$ is even, $hD/J=4/5$ and already at $h=2^{21}$ we have
\[
 4J\exp(-.01^2(J-1)/(2D))+\exp(-J/D)<.0001D/J,
 \qquad .258(1+4\cdot6^2)D/J<.001 .
\]
Both tests remain valid for larger $h$ by monotonicity after multiplication by $J$ in the first.
Thus the integral in Lemma~\ref{lem:lower_bounds_for_paired_marker_class_sizes} gives density above $.519$.
The fourth moments are at most $\exp(6h(D-1)/J+8hD^2/J^2)<405$.
With the same incidence probability $D^{-h}$ and $2^{44}D^h$ paths per round the losses of Lemma~\ref{lem:ordered_matching_by_strict_priority} are unchanged, giving a matching of density above $.515$.

Use the assignments of Lemma~\ref{lem:terminal_assignments} with these two path families.
Take $256$ address spaces, each of the least binary size accommodating $2^{12}$ copies of the full marker words, so complete copies occupy a fraction at least $1-2^{-12}$.
Include the $2^{56}$ copies and the $2^{2^{24}+20}$ register positions of the ordered matching.
Extend the correction by identities on all unused markers and on these extra labels.
At most $\lceil256/(.999(1-2^{-12}))\rceil=257$ correction assignments suffice.
The projection onto the assigned targets and tags followed by the reverse moves gives the exact correction on every address.
Independently use at most $\lceil256/(.515(1-2^{-12}))\rceil\leq1.95\cdot256$ direct assignments.
Permute the digit and cell rows of each real slot to send the row specified by the correction to the matched direct row, undoing the permutation at the target.
On the child diagonal, the direct computation is triangular in the concatenated matching orders with the prescribed polynomial on the diagonal.
The assignments, permutations and order are fixed for all transfer sums of Lemma~\ref{lem:direct_transfer}, independently of the active rows, lists and control restrictions.
Thus one common marker index suffices after the child indices and before the levels of Lemma~\ref{lem:graded_pass}.
Individual involutions preserve these addresses on the child diagonal.
Counting all addresses gives at most $hR_1\log18+2^{24}+56+20+21<256w^2$ bits for this index.

Apply Lemma~\ref{lem:terminal_labels} separately to the direct term and to each end, placing the extra label maps on the shift side alone.
Counting all $2^{68}18^h$ sampled occurrences for the direct part and $2^e18^w$ for the correction gives enlarged index logarithms bounded by
\[
 12.89\kappa+\max\{68+h\log18,e+w\log18\}+4w<89\kappa .
\]
The direct choices include every direction label and the prescribed full digits at an end require at most $4(s+1)$ bits.
All factors are partial permutations for fixed indices, giving the same degree and flip bounds.
The original control travels on the shift side and occurs once per word as in Lemma~\ref{lem:walsh_insertion_deletion_cost}, preserving restrictions and commutations.
Take width $16rw\beta$ on the two ends and in the middle of the correction.
Use the full width $u$ on the direct part.
For individual involutions take width $v:=2\rho^2\beta$ for the paired data of a single row.
All three widths are in the desired interval, since $x/\nu\leq v\leq1.0002x/\nu$ and $\kappa/\rho\geq20$.
Relative to $u$, weighting changes by the square root of the width ratio gives Fourier volume per insertion sum at most
\[
 1.95\cdot4+(257/256)(8+10)\sqrt{r/R_1}<8.62 .
\]
For one row use the disjoint controls of Lemma~\ref{lem:active_rows_under_a_common_schedule} and apply Lemma~\ref{lem:walsh_individual} at width $v$.
On the diagonal the unused data are restored since the phases ignore their frequencies.
The matrix has at most $2^Q$ terms on one row by Lemmas~\ref{lem:mixed_lengths} and~\ref{lem:walsh_projected}, with $Q=\kappa$ or $5\kappa/3$.
Give each child type its own verification space, ordered before the current operations as in Lemma~\ref{lem:composition_of_triangular_batches}.

As in Lemma~\ref{lem:walsh_single_child_row}, at most $2^{50}\kappa^2$ calls and other operations suffice per insertion sum or individual involution.
The controls including the $\lceil\log\nu\rceil$ extra bits use at most $2^{60+89\kappa}\kappa^2$ bits, giving the stated reserve by Theorem~\ref{thm:exact_sparse_translations}, since $2.1\cdot89<187$ and $60+178\kappa+2\log \kappa<187\kappa$.
Use the cells also for the individual register.
For the smaller choice of $U$ the sparse calls have $\lceil2\log\sigma\rceil\leq178\kappa+1\leq2^{130}$.
Thus Lemma~\ref{lem:cube_window} in the proof of Theorem~\ref{thm:exact_sparse_translations} gives at most $2^{2920}$ per call, with $2^{50}\kappa^2\cdot2^{2920}<2^{3230}$.
For the original choice use $2^{50}\kappa^2(2^{90}(1+89\kappa)^{70}+2^{21})\leq U$.
In either case $U\geq2^{100}\kappa^2$, so the rounding estimate on $\beta$ still holds.
The nonchild cost of either call fits $U$, and $2^{25}(1+\log\nu)^2\leq .001 U$.
Writing $W:=\sqrt{x/\nu}\geq U$ and $F_*:=8.62\cdot7.5(\kappa/\rho)\sqrt{248.05}$, we obtain
\[
 A+2\leq(3+F_*)W(1+z),\qquad
 I_0/2+2^{25}(1+\log\nu)^2\leq .505W(1+z).
\]
Indeed the changes on one row together cost at most $\sqrt{1.0002}Wz$.
Apply Lemma~\ref{lem:graded_pass}.
For $\kappa<2^{41}$ use its two additions on the main pairs, so $P:=4.60$ bounds the sum of square roots of touched fractions.
Otherwise use its shortened schedule and $P:=4.534$.
Use the source to target part alone in the original control factors and in the individual computations.
This implements the transfers with no additional subset bits, within the same degree and space estimates.
Take $\delta:=2^{-8.27},2^{-7.15}$ respectively in Lemma~\ref{lem:direct_transfer}.
Averaging by Lemma~\ref{lem:active_rows_under_a_common_schedule} gives the asserted multiplier, including the endpoints and the retained fraction, since for $\kappa/\rho\leq94,20.10$ respectively
\[
 .503P(\delta(3+F_*)+1.01/\delta)+1<.9999R .
\]
\end{proof}

\begin{lemma}\label{lem:walsh_reduction_tree_for_large_widths}
Let $k\geq \operatorname{tow}_4(111)$ and $\varpi:=2$.
Suppose triangular batches on the terminal Walsh widths $\mathcal L_2(k)^{.0005}\leq u\leq2^{39}\mathcal L_2(k)^{.0005}$ constructed below have at most $\operatorname{tow}_2((1+u)^{1024})$ copies and cost at most $Z_*\sqrt u$ per entry.
Then
\[
 \Xi(k)/\sqrt k\leq1.45\cdot2^{54}(1+Z_*)+\Psi(k)/4.
\]
If $\Psi(k)\leq2^{411}$ the last summand may be replaced by one.
\end{lemma}
\begin{proof}
Split the bits into two nearly equal parts of widths between $k/3$ and $2k/3$.
Use Lemma~\ref{lem:walsh_two_rows} on each part, with the recovery bound on the first reduction and the smaller triangular bound on the second.
At each reduction bound the cost by a branch of largest normalized child cost.
The resulting width $x$ satisfies $\mathcal L_1(k)^2\leq x\leq \mathcal L_1(k)^{1600}$ by the bounds there, since $8540+1220\log(1+141(\mathcal L_1(k)/51+1))\leq1600\log \mathcal L_1(k)$.
Use Lemma~\ref{lem:walsh_log_row} twice, rounding the proposed $\nu$ down to a power $2^{\kappa/8}$ with $8\mid \kappa$ and $j=\kappa$ in that lemma.
First propose $x/(\log x)^{400}$.
The next width lies between $\mathcal L_2(k)^2$ and $2^{39}(1600\mathcal L_2(k))^{400}\leq \mathcal L_2(k)^{1600}$.
At this new width $x$ propose $x/\mathcal L_2(k)^{.0005}$.
Here $\mathcal L_2(k)^{.0005}\geq(1600\mathcal L_3(k))^{400}$ since $\mathcal L_3(k)\geq2^{111}$.
Thus both times $\log \nu\geq(\log x)/2$, $\kappa\geq2^{41}$ by $\log x\geq 2\mathcal L_3(k)\geq2^{112}$, and
\[
 2^{700}(1+800\log x)^{156}\leq(\log x)^{400}\leq x/\nu,
\]
so the size condition holds.
The terminal width is in the stated interval and $\mathcal L_2(k)^{.0005}\geq \operatorname{tow}_2(100)$.
The extra space per node is below $k^{.999}$ since $(\mathcal L_1(k)^{1600})^{1496}<k^{.01}$.

Use one copy space per child type at each node, at most $N_*:=4^9$ spaces including the leaves.
For the product $h_0$ of terminal ordered lengths we have
\[
 \log h_0\leq N_*2^{(1+2^{39}\mathcal L_2(k)^{.0005})^{1024}}\leq \mathcal L_1(k)/1000,
\]
since $(1+2^{39}\mathcal L_2(k)^{.0005})^{1024}\leq \mathcal L_2(k)/3$ and $N_*\leq \mathcal L_1(k)^{1/3}$.
Lemma~\ref{lem:walsh_order} below gives $\ell_{\rm ord}\leq k^{.248}$.
All the additional bits fit in $k/4$ since $N_*\leq k^{.0001}$.
The other part supplies the copies.
Only the outer step needs exact recovery.
Its exact child of width $v<k$ costs at most $\Psi(k)\sqrt v$ per entry by definition.
At this step $\nu\geq k^{.507}/2^{204}$, so $2^{600}\kappa^4 \ell_{\rm ord}/\sqrt \nu\leq k^{-.004}$.
The exact-child term of the surcharge of Theorem~\ref{thm:single_row_reduction_bound} therefore contributes at most $\Psi(k)/4$ after normalization, splitting and padding.
When $\Psi(k)\leq2^{411}$ that same term is at most $2k^{-.004}2^{411}<1$.
The remaining surcharge is at most $.01$ times the outer bound, since $2^{600}\kappa^4\ell_{\rm ord}/\sqrt \nu\leq k^{-.004}$.
Summing the lower powers costs a factor at most $(1-2^{-9})^{-1}$.
For part widths $k_1,k_2$ the split costs at most $(\sqrt{k_1}+\sqrt{k_2})/\sqrt k\leq\sqrt2$.
Padding the last batch costs a factor at most $1+2^{-k/12}$, since at most $k/4$ bits are required and the other part has width at least $k/3$.
Since $16.75+15.13+2\cdot9.37<54$, the claimed coefficient follows from
\[
 1.01(1+2^{-k/12})\sqrt2/(1-2^{-9})<1.45 .
\]
\end{proof}

\begin{lemma}\label{lem:walsh_order}
Let $Y:=\log k\geq2^{100}$.
Use Lemma~\ref{lem:walsh_two_rows} at $m=k$, followed on each branch by at most two applications of Lemma~\ref{lem:walsh_log_row}.
At each such application take $\kappa\leq12800\log Y$. Use separate copies for each child type at a node.
If the product $h_0$ of terminal ordered lengths satisfies $\log h_0\leq Y/1000$, the common order for the first recovery may be taken with $\ell_{\rm ord}\leq k^{.248}$.
\end{lemma}
\begin{proof}
Use the terminal indices first, followed by the orders of Lemma~\ref{lem:walsh_log_row} with descendants preceding ancestors.
For the last index take the sum of the second-step levels in Lemma~\ref{lem:walsh_two_rows}.
On equality of the earlier indices each second-step call can only increase its own level, leaving all sibling copies untouched.
Equality of the sum therefore restores every label with the prescribed action.
This is the triangular property used in Lemma~\ref{lem:walsh_recovery}.

There are fewer than $N_*:=4^9$ nodes.
At step two $\nu\leq k^{.4931}$ and $\rho\leq Y$.
At either later step the input width is at most $Y^{1600}$ by the final interval of Lemma~\ref{lem:walsh_two_rows} and $2^{38}/\nu<1$ in Lemma~\ref{lem:walsh_log_row}.
Thus $\nu\leq Y^{1600}$ and $\rho\leq\kappa\leq12800\log Y\leq Y$ there.
In particular every new marker order has $w\leq96000\log Y$.
Using the level bounds in both lemmas gives
\[
 \log\ell_{\rm ord}\leq Y/1000+N_*(32+802\log Y+256(96000\log Y)^2)
 +\log(1+N_*2^{32}Y^2 k^{.24655})<.248Y,
\]
by substitution at $Y=2^{100}$ and the decrease of $(\log Y)^2/Y$ and $(\log Y)/Y$.
The levels use the occupied bits already counted in the reductions.
\end{proof}

\subsection{The first two reductions}

\begin{lemma}\label{lem:walsh_two_rows}
Write $Y:=\log m\geq2^{100}$, and start at a width between $m/2^{10}$ and $m$.
Two reductions with respective normalized costs at most $2^{16.75}(1+z)$ and $2^{15.13}(1+z)$ suffice to reach a width with logarithm between $2\log Y$ and
\[
 8540+1220\log(1+141(Y/51+1)).
\]
At each step use at most four child widths, with $z$ bounding their normalized costs.
The same final interval holds on every branch.
The additional bits per reduction are at most $m^{.999}$ apart from the children.
The first reduction permits exact recovery with the surcharge of Theorem~\ref{thm:single_row_reduction_bound}, using the value of $\kappa$ below.
The second is triangular and uses at most $2^{30}(1+\rho)^2\sqrt\nu$ levels after the child orders.
\end{lemma}
\begin{proof}
Use the construction of Lemma~\ref{lem:walsh_single_child_row} with $\kappa\geq2^{85}$ divisible by four,
$\nu:=2^{51\kappa}$, $w:=41\kappa$, $s:=20\kappa$, and digit size $2^5$.
Use Lemma~\ref{lem:walsh_projected} with $Q:=\kappa$, writing $\rho$ for its $\rho'$.
There are at most $2^{52\kappa}$ lists since private transitions need not be expanded in the binary case.
Use $2w$ candidate rows per slot and take $\beta$ as in Lemma~\ref{lem:walsh_single_child_row}.
For a group of $g$ slots put $r_g:=\lceil38g/21\rceil$ and $u_g:=r_g g\beta$.
Put $u:=u_{11\kappa}$.
All choices below have $\sqrt{x/\nu}\geq2^{145}(1+141\kappa)^{72}$ at the current width $x$, so $\beta\leq.5001x/(\nu \rho^2)$ and $x/\nu\leq u\leq 2^{40}x/\nu$.

Collect equal products as in Lemma~\ref{lem:walsh_log_row}.
The number $L_*$ of labels before the path tags satisfies
\[
 \log L_*\leq 52\kappa+41\kappa+\log\binom{42\kappa}\kappa\leq99.82\kappa
\]
by binary entropy.
This includes the direct count as a separate bound.
Use the first $s+1$ erasures as the specified slots.
Divide the slots into six consecutive intervals of nearly equal lengths.
Use the Cartesian product of six families of tagged paths, one per interval.
On an interval of $n\leq7\kappa$ slots use the first $R_0:=\lceil 2^{-20}s\rceil$ rows in each slot.
Take $2^{n+e}$ independent uniform paths with independent $4e$-bit tags, where $e:=\lceil .0001\kappa\rceil$.
The estimates of Lemma~\ref{lem:mixed_partial_markers} give a choice of one acting path on all but a $.0001$ fraction of sources, unique into its target among paths of its tag.
Indeed the exceptional fractions for imbalance, no acting path on a balanced word, and a tag conflict have sum in expectation at most
\[
 2n\exp(-R_0(.000001)^2/2)+\exp(-2^e(1-.000001)^n)
 +2^{-2e}\exp(n/R_0)<.0001 .
\]
Here the last term uses the overlap moment $(1+1/R_0)^n$.
Thus the product covers more than $.999$ of the sources.
Pack the six tags together with the label, using $2^{24e}L_*<2^{5(s+1)}$.
Use the projections and extra copies of Lemma~\ref{lem:mixed_packets}.

We give the degree count at either end of the packing.
Use the interval digit maps of Lemma~\ref{lem:interval_digits}, separating the counts $a_j$ of specified slots in the six intervals.
The rank is one, so the label with all six tags fits in the product of the radices $2^{5a_j}$.
In the central sum enumerate only the label and the six tags.
For each interval use as key the list, its tag, its specified slots and their columns, and its local radix digit.
Attach to the central term one fresh signed flip per interval selecting this key.
In particular the central degree is at most $2^{24e}L_*$.
In the local digit sum for each key sum over every path of that interval with the prescribed tag.
Include the complementary rises in this local sum, together with the digit replacement and the signed flip selecting the cell operations on the specified slots as in Lemma~\ref{lem:interval_digits}.
The local maps for distinct intervals act on disjoint digits and markers.
They commute with the central factors apart from the paired flips.
Thus the six pairings give precisely the sum over global paths since these choices are independent once the tags are fixed.
The cell pairings of Lemma~\ref{lem:mixed_packets} still apply, since the only possible marker collisions are rises on both sides.
For expansion reverse the moves.

For $a$ specified slots on an interval the full digit endpoint admits at most $2^{5a}$ choices of the local radix digit.
At the other endpoint this digit is known and there are at most $2^{5a}$ full tuples.
Each sampled path index determines its tag.
For the cell index record this path index, the list, the specified slots and columns, and the full tuple.
The local radix digit is used only on the digit side, so it needs no place in the cell index.
Consequently both the local degree and the number of cell indices are bounded by
\[
 2^{52\kappa+n+e}\binom{\kappa+n}{\kappa}
 \sum_{a=0}^n\binom na 2^{5a}
 \leq 2^{52\kappa+n+e+8H_2(1/8)\kappa}33^n<2^{99\kappa}.
\]
The number of local digit keys is bounded by the same expression since $2^{4e}\leq2^{n+e}$ also bounds the number of tags.
All changes at the ends and in the middle have width at most $R_0w\beta<u$, so pad them to $u$ by transforming extra occupied bits and undoing this change on them with the inverse.
There are $2+4+8+16+32+64=126$ cell sums per end.

For the direct polynomial divide each half into consecutive groups of lengths $11\kappa$ and $19\kappa/2$.
At a group of length $g$ use the first $r_g\leq1.81g$ rows in each slot.
Use seven assignments by Lemma~\ref{lem:walsh_join}.
For each marker address send the prescribed rows to the matched rows, undoing the permutations and restoring the address after the group operation.
Let $i$ index the list and monomial.
In each group retain as key $k(i)$ just the list, the used slots of the group and their nondecreasing column numbers.
The group factor $B_{k(i)}$ depends only on this key, since the row prescribed by the marker address is fixed.
Pair the two halves by the full index $i$, placing the original controls on one side and a signed flip on each side.
Within each half separate the two groups successively in the displayed order.
Write $A_i$ for the remaining operations at $i$, including the original controls and all inherited flips.
Every $A_i$ commutes with every $B_k$ by disjointness of slots at fixed data frequency and preservation of the marker addresses.
Thus with fresh flips we have
\[
 \sum_i A_i B_{k(i)}
 =(\sum_i\theta_{k(i)} A_i)\circ
  (\sum_k\theta_k B_k)
\]
by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, using each distinct key once in the second sum and charging two orders.
Inside a local tree record in each slot whether it is unused, used and separated at one of five levels, or used and retained to the leaf.
These seven choices determine the subset and all branch indices at that slot.
Including a path bit per slot and the columns for the recorded subset gives a history logarithm at most
\[
 52\kappa+\log\binom{\kappa+g}\kappa+g(1+\log 7)
 \leq(52+12H_2(1/12)+11(1+\log 7))\kappa<99\kappa .
\]
Each history has degree one per direction, with a pure rise for unused slots.
Thus all degrees and flip counts per split are at most $2^{100\kappa}$.

Each half occurs twice and has two occurrences of its first group and four of its second.
There are at most $(w+1)^6$ choices of interval counts, and at most $3\cdot2^6$ sparse factors per choice in the digit part as in Lemma~\ref{lem:interval_digits}.
Including all cell trees and the middle, at most $2^{120}\kappa^{10}$ sparse calls and elementary operations suffice.

Charge each direct group at width $u_g$ and pad the correction only to $u_0:=\lceil\kappa^2/256\rceil\beta$.
Indeed $R_0w\beta\leq u_0\leq .064^2\kappa^2\beta$.
All three widths are between $x/\nu$ and $u$, since $u_0\geq25^2 x/(512\nu)$.
Give child types separate verification spaces, using the same order on all calls and giving children priority.
Weight each change by the square root of its width divided by $\kappa\sqrt\beta$.
Using $4(2\cdot11+4\cdot19/2)\kappa=240\kappa$, this gives weighted volume at most
\[
 V':=1.004(7\cdot2\cdot4^5\cdot240\sqrt{1.81}+.064(252\cdot2\cdot4^5+10)).
\]

Write $W:=\sqrt{x/\nu}$.
An individual active involution acts only on the paired data and original controls of its own row.
Apply Lemma~\ref{lem:walsh_individual} to the addition on its disjoint controls.
Use just the first halves, of total width $v:=\rho^2\beta$, so $W^2/2\leq v\leq.5001 W^2$ and $v\leq u_0$ by $\kappa/\rho\geq25$.
The row matrix ignores the unused frequencies, so the extra bits are restored on the diagonal.
That matrix has at most $2^\kappa$ terms.
Use Theorem~\ref{thm:exact_sparse_translations} with translations of the second halves.
The original controls of one row take at most $2^{20}\kappa^2$ bits by the schedule.
Thus $2^{5420}(2^{2.1\kappa}+2^\kappa(1+2^{20}\kappa^2))<m^{.1}$ bits suffice since $51\kappa\leq Y$.
The cost including signs is at most $2^{91}(1+\kappa)^{70}<W/4$.
The register and $\lceil\log\nu\rceil$ signal bits fit the same space bound since $u\leq2^{40}W^2$.
Thus the sum and individual charges satisfy
\[
 A+2\leq(3+V'\cdot26\sqrt{.5001})W(1+z),\qquad
 I_0/2+2^{25}(1+\log\nu)^2\leq .356 W(1+z),
\]
using $\sqrt v\leq.708W$, the nonchild estimates and $2^{25}(1+51\kappa)^2\leq.001W$.
Retain only the transfers from source to target as in Lemma~\ref{lem:direct_transfer}, both for the sum and for each individual row.
The list and cost bounds apply since this just omits diagonal terms and restricts the original controls.
Apply Lemma~\ref{lem:walsh_recovery} below.
Indeed in the direct term we put the original control on one side in the first pairing and retain it on one side at each further split.
In the correction use it just once on the shift side as in Lemma~\ref{lem:walsh_insertion_deletion_cost}.
All the other factors preserve data frequencies even with triangular children, since the changes use only cell registers and their own copies, and the data enter by translations.
Thus the lemma applies with $F:=V'\cdot26\sqrt{.5001}$.
The pair schedule of Lemma~\ref{lem:parallel_pass} gives $P:=9.84$ at the first step.
At the second use Lemma~\ref{lem:graded_pass} with $P:=4.534$.
Averaging over active rows by Lemma~\ref{lem:active_rows_under_a_common_schedule}, including the exterior signs and permutations, gives the multipliers since
\[
 \begin{aligned}
 .503\cdot9.84(2^{-12.95}(3+F)+2^{12.95}\cdot1.424)+1&<2^{16.75},\\
 .503\cdot4.534(2^{-13.45}(3+F)+2^{13.45}\cdot.712)+1&<.9999\cdot2^{15.13}.
 \end{aligned}
\]

At the first step round $m^{.507}$ down to a power $2^{51\kappa}$ with $4\mid \kappa$.
Here $2^{-10}m^{.493}\leq x/\nu\leq 2^{284}m^{.493}$, so $m^{.4929}\leq x/(2\nu)\leq u\leq m^{.4931}$.
At the second step take the largest such $\kappa$ with
\[
 51\kappa+8200+1220\log(1+141\kappa)\leq\log x .
\]
This permits $\kappa\geq\lfloor Y/1000\rfloor$, and maximality and the bound on $u$ give the upper endpoint.
The lower endpoint follows from $v\geq x/(2\nu)$ and $8199+1220\log(1+141\kappa)\geq2\log Y$ at the second step.
Write $\delta=.507,.4931$ and $\lambda=.10,0$ in the two steps, respectively.

We separate the original control in each sparse call that contains it.
Write $\Gamma_i$ for its partial permutation with weights, restricted to that transfer, for the initial list $i$.
Collect the rest of that call at this index as $B_i$.
Every $B_i$ commutes with every $\Gamma_j$, since the remaining factors concern only the auxiliary bits and translations of the data.
With fresh signed flips use
\[
 \sum_i \Gamma_i B_i=(\sum_i\theta_i \Gamma_i)\circ
                  (\sum_i\theta_i B_i)
\]
by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
The first sum has degree at most $2^{52\kappa}$ and the second still has degree at most $2^{100\kappa}$, as all degree bounds counted lists before testing the original control.
Run the auxiliary sums only on the retained side of each occurrence of the original control, as in Lemma~\ref{lem:row_reduction_work_and_space}.
There are no child changes in this separation, so the volume estimate is unchanged.

With cell values fixed, all shifts on flip registers are prescribed by the sparse terms and independent of the bits being shifted.
Use Lemma~\ref{lem:shared_shifts}, dividing each ordinary matching decomposition into $\lceil m^\lambda\rceil$ classes and adding their results.
In the first sum the ordinary controls take at most $2^{20}\nu \kappa^2$ bits.
In all other sums they take at most $2^{20}\kappa^2$ bits, since only markers and digits remain on $2(41\kappa)^2$ rows.
All controls together take at most $2^{130+100\kappa}\kappa^{10}$ bits.
The degrees per class are at most $2m^\tau$ with $\tau=52\delta/51-\lambda$ for the first sum and $\tau=100\delta/51-\lambda$ for the others.
Here $100\delta/51<.998$, $1.01\tau<.998$ and in the first sum $\tau+\delta<.998$.
This proves the space bound including cells and reserve, since $2^{60}+200+20\log Y<.001Y$.

The nonchild cost per sum before the pass, including the separation, classes and additions, is at most
\[
 2^{4100}(1+141\kappa)^{610}\lceil m^\lambda\rceil\leq\sqrt{x/\nu}
\]
by $x/\nu\geq m^{.4929}$ in the first step and by construction in the second.
The subset decomposition uses only the original controls.
\end{proof}

\begin{lemma}\label{lem:walsh_recovery}
Use the rows and individual implementations of Lemma~\ref{lem:walsh_two_rows}.
Suppose each word in the unrestricted sum of the transfers in Lemma~\ref{lem:direct_transfer} contains exactly one original control factor going from source to target, all other factors acting only on auxiliary coordinates at fixed data frequency.
For $d\geq1$ active rows let $W:=\sqrt{x/\nu}$ and suppose the costs per entry satisfy
\[
 A+2\leq(3+F)W(1+z),\qquad
 I_0/2+2^{25}(1+\log\nu)^2\leq.356W(1+z),
\]
with $0\leq F\leq2^{30}$ and the same first estimate for an exact sum using exact children and $z_{\rm ex}$.
For any $0<\delta\leq1/4$ the exact product costs at most
\[
 .503\sqrt d(\delta(3+F)+1.424/\delta)W(1+z)
\]
per entry apart from a correction fitting the surcharge of Theorem~\ref{thm:single_row_reduction_bound} over all passes.
For the triangular schedule the simultaneous addition costs at most
$.503\sqrt d(\delta(3+F)+.712/\delta)W(1+z)$ on the same ordered indices.
\end{lemma}
\begin{proof}
Let $X$ be the unrestricted sum computed with triangular children, with the child orders given priority, and let $S$ be its exact version.
On their joint diagonal $X=S$, hence $X-S$ is strictly forward.
At fixed data frequency each word moves one source to its target, increasing subset size by one, and acts on just that original row's controls.
It commutes with the true transfers on all other rows because those are independent of the auxiliary labels.
Composition with the transfer on the same row gives zero in both orders.
Thus $X$ raises subset weight by one and commutes with $S$.

For $Y_i$ use just the transfer in Lemma~\ref{lem:walsh_individual}, restricted to source inputs and target outputs.
For fixed other controls the two endpoints together include the full active space of the row.
Thus $I_0$ applies with the sum of the endpoint dimensions.
Even off the diagonal both swaps and all intervening operations touch only that row and the auxiliary registers.
The difference from the true transfer is strictly forward and commutes with the true transfers on other rows.
Apply Lemma~\ref{lem:exact_signal_recovery_on_active_rows} with the common ordered length $\ell_{\rm ord}$.
The correction over all passes is at most
\[
 2^{22}\rho^4\cdot2^{20}\ell_{\rm ord}(A+A_{\rm ex}+2)
 \leq2^{600}\kappa^4\ell_{\rm ord}W(1+z+z_{\rm ex})
\]
since $\rho\leq\kappa$.
For the triangular call use Lemma~\ref{lem:direct_transfer} on the joint diagonal.
\end{proof}

\subsection{The final widths}

\begin{lemma}\label{lem:walsh_finite_step}
Write $y:=\log x$ and $z(x)$ for the cost per entry of the given exact Walsh computation divided by $\sqrt x$, counting all occupied copies.
For integers $12\leq s\leq7000$ with $\ell=7$ or $10\leq s\leq7000$ with $\ell=8$ put
\[
 w:=2s+1,\quad f:=\lceil w/4\rceil,\quad a:=(\ell-2)(s+1)+1,\quad
 \nu:=2^a,\quad u:=2f^2\lceil x/(2\nu)\rceil .
\]
Suppose $y-a\geq89$.
There is a single-pass reduction to $u$ and $v:=2\lceil x/(2\nu)\rceil$ with relative volume at most $V_\ell$ of child changes and at most $32V_\ell$ other operations per entry, including at most $2^{25}$ sparse calls of degrees at most $2^{T_\ell(s)}$, where
\[
 V_\ell:=420\cdot 2^{2\ell+1}+1000,\qquad
 T_\ell(s):=\max\{\ell(s+1),a+f-1+f\log(2^\ell+1),a+w+f\log(\ell+2)\}.
\]
These counts are for one insertion or deletion sum at width $u$. Use width $v$ for a single row.
We have $T_\ell(s)\leq c_\ell a+12$ with $c_7:=1.802$, $c_8:=1.751$.
The controls use at most $2^{48+T_\ell(s)}s^2$ bits and the cells use at most $4\cdot2^\ell u$ bits.
With direct sparse evaluation, writing $Z:=\max\{z(u),z(v)\}$, we have
\[
 u\leq\min\{.082w^2,1.0002f^2\}x/\nu,\qquad
 z(x)\leq B(s)Z+
 2^{a/2+T_\ell(s)+10.5-y/2},
\]
where
\[
 B(s):=1.505(2^{-15.1}\cdot1.0002V_\ell f+.5005\cdot2^{15.1}).
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:walsh_single_child_row} with $\rho=1$, one phase per list, and digits of size $2^\ell$ from Lemma~\ref{lem:rank_one_binary_phases}.
There are $\nu$ lists, at most $2^{2s}$ odd monomials per list on the $w$ slots and at most $2^w$ erased sets.
In each slot give the $2f$ rows the usual markers, digits and cells, and designate its first row.
Use precisely these designated rows both for the direct polynomial and for the packed correction.
Collect equal products after full expansion as in Lemma~\ref{lem:walsh_log_row}.
With only one column each list and erased set give a single label.
Thus $a+w=\ell(s+1)$ bits suffice, fitting the $s+1$ compressed digits.
Use the disjoint injection of Lemma~\ref{lem:packing_products_of_walsh_signs} on the designated rows alone.
Apply any remaining erasures in the middle as in Lemma~\ref{lem:walsh_log_row}.

Divide the slots into four fixed consecutive groups of nearly equal sizes.
For either end of the correction enumerate the full digits at the first $s+1$ erased slots.
For each resulting term $\alpha$ put the digit map, including restriction to the prescribed digits or expansion to them, and any control or scalar in a single matrix $A_\alpha$.
In each group take a local key consisting of the list and, for each of its slots, the prescribed digit or an unused symbol.
The corresponding cell factor on the designated rows depends only on this key.
It commutes with all $A_\alpha$ since it acts independently of the current digits.
The four groups commute across terms by disjointness of slots at fixed data frequency.
Separate the first three successively as in Lemma~\ref{lem:walsh_insertion_deletion_cost}, using a fresh signed flip for each distinct local key at that split.
The sum carrying $A_\alpha$ has degree at most $2^{\ell(s+1)}$ even with all three flips.
Indeed a full endpoint admits at most that many labels and determines the full digits for each, while a rank endpoint determines the label and admits at most that many choices of the full digits.

For the direct polynomial use the pairing in Lemma~\ref{lem:walsh_two_rows}.
Pair the two halves by the full list and monomial index, placing the original controls on one side.
Within each half separate its first group by that index, keeping the inherited factors with its second group.
Here the factors on disjoint slots again commute, and we need only the list and monomial up to these splits.

Implement each group on $g$ slots locally, including the last group carrying the remaining factors.
Since $5\leq g\leq f\leq.29w$, use the first $2g$ rows per slot, $2^{g-1}$ local paths and the matching of Lemma~\ref{lem:walsh_selections} on more than one seventh of the marker words.
In seven batches inject all local marker addresses into matched sources.
At each such address permute the cell rows, and also the digit rows in the direct computation, to send the designated rows to the rows of its matched path.
Use the sum over local paths with a rise on each chosen row, including a pure rise in an unused slot.
Read the matched targets, undo the row permutations and restore the original addresses.
Between assigned sources and targets only the designated matching contributes.
These steps recover the prescribed factors on the first rows and leave all other rows unchanged.
They are independent of lists and keys.
In particular there is no marker assignment outside these local computations.

Use the direction trees of Lemmas~\ref{lem:rank_one_binary_phases} and~\ref{lem:fourier_volume_and_sparsity_per_node}, with $2^\ell$ directions including the pure rise for the direct sum.
At an end of the correction each key prescribes all directions, giving at most $2^{a+f-1}(2^\ell+1)^f$ histories including the local path.
For the last group at either end carry $A_\alpha$ and all inherited flips on a single branch, as in Lemma~\ref{lem:walsh_join}.
At each bisection on that branch use the local key and path as the new index.
Indeed, if $C_i$ are the factors retained on this branch and $D_{k(i)}$ are the factors split off, then
\[
 \sum_i C_iD_{k(i)}
 =(\sum_i\theta_{k(i)}C_i)\circ
 (\sum_k\theta_k D_k)
\]
with each distinct key once on the right, by the commutation in Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
The digit maps on this branch use the designated digits, separate from the selected cells.
At its last leaf each digit endpoint admits at most $2^{\ell(s+1)+f-1}$ choices including the path.
This is below $2^{T_\ell(s)}$ since $s+1\leq2f$.
For the direct term carry the control and inherited flips through the last group of each half in the same way, using the full monomial index and path at the first direction split.
Record the monomial outside the group in $w-g$ bits and its path in at most $g$ bits.
Inside the group a slot is unused, or is used and departs at one of $\ell$ levels or survives to the leaf.
These $\ell+2$ choices determine all branch indices at that slot.
This proves the degree and flip bounds, since at a leaf each index prescribes a partial permutation in the changed basis.
Use $f\leq s/2+1$ and $\log(2^\ell+1)<\ell+.012$ for the uniform estimate.
The assignments preserve data frequencies and act independently of the original control, so the restriction estimates hold as in Lemma~\ref{lem:row_reduction_work_and_space}.

Each direction tree uses at most $4^\ell$ leaves with two changes apiece, padding to width $u$.
Indeed the group uses at most $2f^2$ rows, and the middle uses at most $w\leq2f^2$.
The number of trees is bounded by
\[
 7(2(2+4+8+8)+2\cdot2(2+2))=420,
\]
including both ends and both orders of the direct pairing.
The middle adds at most ten changes.
There is one sparse call per direction leaf, and the middle and the sums carrying the controls or inherited flips need fewer than $2w+20+2^{16}$ additional sparse calls.
Thus $420\cdot4^\ell+2w+20+2^{16}<2^{25}$ suffice.
There are fewer than twice as many nodes as leaves within the trees and at most ten other operations at each.
Including the sums and assignments this gives the $32V_\ell$ bound.
The control allowance follows by counting one family of flips per split and at most $2^{20}\nu w^2$ other bits.
Since $w\geq21$ is odd, $f/w\leq(1+3/w)/4\leq2/7$.
The rounded width estimate follows from $1.0002(2/7)^2<.082$.

Take $d=\nu$ and $\delta=2^{-15.1}$ in Lemma~\ref{lem:signal_schedule_for_involution_products}.
For a single row use the binary product of Lemma~\ref{lem:walsh_individual} with one block.
Thus $I_0\leq \sqrt v Z+10$.
Reuse the cells for that row and include the $a$ extra signal bits in the control allowance.
Suppose each sparse call costs at most $D$ per entry with $D\geq2^{100}$.
Then $A\leq V_\ell\sqrt u Z+2^{25}D+32V_\ell$ and $2^{25}(1+a)^2+10\leq 2^{57}$.
The charge per entry including the endpoints is at most
\[
 \sqrt\nu(B(s)\sqrt{x/\nu}Z+2^{10.5}D).
\]
Indeed use the $I_0/2$ charge, $v\leq1.0002x/\nu$, $u=f^2v$ and
\[
 1.505\cdot2^{9.9}+2<2^{10.5}.
\]
Here $2D$ covers all terms apart from transforms and sparse calls, since $1.505(2^{-15.1}(32V_\ell+2)+2^{15.1+57})+10<D$.
Directly combining at most $2^{T_\ell(s)}$ entries per output uses $D=2^{T_\ell(s)}$, which implies the stated bounds.
\end{proof}

\begin{lemma}\label{lem:walsh_small_last}
With $y,z$ as in Lemma~\ref{lem:walsh_finite_step}, for $y\leq551$ there is an exact computation on at most $x/2^{20}$ additional occupied bits with $z(x)\leq2^{133.9}$.
\end{lemma}
\begin{proof}
Use the following successive bounds $z(x)\leq2^H$ through $y\leq Y$.
Write $Y_0,H_0$ for the preceding row.
\[
 \begin{array}{c|rrrr}
 Y&H&S&A&B_1\\ \hline
 174&87&-&-&-\\
 264&102.55&15&98.05&102.47\\
 389&118.65&21&116.57&118.23\\
 551&133.9&33&129.20&133.81
 \end{array}
\]
Use ordinary stages when $y\leq2H$.
Otherwise for $Y_0<y\leq Y$ use Lemma~\ref{lem:walsh_finite_step} with $(\ell,s_0)=(8,11)$ through $Y=389$ and $(\ell,s_0)=(7,12)$ in the last row.
Use the least $s\geq s_0$ satisfying
\[
 y\leq Y_0+(\ell-2)(s+1)+1-\beta_s,\qquad
 \beta_s:=\lceil\log(.082(2s+1)^2)\rceil .
\]
Each row satisfies this inequality at $y=Y$, $s=S$, so $s\leq S$ and $\log u\leq Y_0$.
Put $y_*:=\max\{Y_0,2H\}$ for $s=s_0$ and $y_*:=\max\{2H,Y_0+(\ell-2)s+1-\beta_{s-1}\}$ otherwise.
Then $y>y_*$.
For every integer $s_0\leq s\leq S$ the checks by substitution are
\[
 \begin{aligned}
 y_*-a&\geq100,\qquad 48+T_\ell(s)+2\log s\leq y_*-24,\\
 a/2+T_\ell(s)+10.5-y_*/2&\leq A,\\
 H_0+\log B(S)&\leq B_1,\qquad 2^A+2^{B_1}<2^H .
 \end{aligned}
\]
These tests can use integer powers after clearing denominators and rounding powers in the final sum upward to relative precision $10^{-4}$.
The second and third lines bound the two costs of the reduction.
Since $4\cdot2^8u\leq x/2^{53}$, the three steps fit the bit allowance.
\end{proof}

\begin{lemma}\label{lem:cube_parity_polynomial}
On binary colors let $S_{e_i}$ flip bit $i$ and let $\varepsilon_i$ act by the sign of that bit.
Let $\mathcal Q:=\sum_i S_{e_i}$ have rational gate cost at most $B$ per entry, including all copies.
For sets $C_\pi$ of a common size $p$ and rational coefficients $\chi_\pi$, the sum
\[
 \sum_\pi\chi_\pi (\prod_{i\in C_\pi}S_{e_i})(\prod_{i\in C_\pi}\varepsilon_i)
\]
uses at most $2pB+4(p+1)^2$ rational gates per entry in characteristic zero.
The coefficients may depend on other fixed coordinates on which $\mathcal Q$ acts by the identity.
\end{lemma}
\begin{proof}
Let $P$ be the rational polynomial of degree at most $p$ taking value $(-1)^j$ at $2(p-2j)$ for $0\leq j\leq p$.
Write $F:=\sum_\pi\chi_\pi \prod_{i\in C_\pi}\varepsilon_i$ and $\operatorname{comm}_{\mathcal Q}(M):=\mathcal Q M-M\mathcal Q$.
We have
\[
 P(\operatorname{comm}_{\mathcal Q})(F)
 =\sum_\pi\chi_\pi P(2\sum_{i\in C_\pi} S_{e_i})\prod_{i\in C_\pi}\varepsilon_i
 =\sum_\pi\chi_\pi (\prod_{i\in C_\pi}S_{e_i})(\prod_{i\in C_\pi}\varepsilon_i).
\]
For the first step use $\operatorname{comm}_{\mathcal Q}(\prod_{i\in C}\varepsilon_i)=2(\sum_{i\in C}S_{e_i})\prod_{i\in C}\varepsilon_i$ and iterate, since the flips commute and $\prod_{i\in C}\varepsilon_i$ anticommutes with precisely the flips in $C$.
For the second step diagonalize the commuting involutions simultaneously.
If $j$ of the $p$ signs are negative their product is $(-1)^j$, as prescribed.
In particular any padding flips in $\mathcal Q$ give the same identity.

Expand $P(u-v)=\sum_{i,j=0}^p a_{ij}u^iv^j$.
On an input $z$ first compute all $\mathcal Q^jz$ successively.
Form $v_i:=F\sum_j a_{ij}\mathcal Q^jz$ by coordinatewise linear combinations.
Starting at $v_p$, apply $\mathcal Q$ and add $v_i$ for $i=p-1,\ldots,0$ in turn.
This gives $\sum_i\mathcal Q^iv_i$ by Horner's rule, with $2p$ calls and at most $4(p+1)^2$ further gates per entry including the diagonal maps.
This expansion is valid since left and right multiplication by $\mathcal Q$ commute. The powers act independently on the copies.
\end{proof}

\begin{lemma}\label{lem:walsh_medium_cubes}
Work over $\mathbb Q$. In the following table put $t:=r^2+1$, $p:=rt$ and $U:=bt$, reading down the left half first.
For $0\leq d\leq U$ one may use a padded cube of dimension $2^{d_0}$, $d\leq d_0\leq U$, whose adjacency costs at most $2^E$ gates per entry with at most
$2^{\max\{d,L\}+p+t+50}$ additional bits including padding.
\[
\begin{array}{rrrrrrr|rrrrrrr}
 U&r&b&c&L&A&E&U&r&b&c&L&A&E\\ \hline
70&3&7&4.75&42&28&56.7&2470&8&38&295&425&5&107.6\\
80&3&8&5&47&25&61.53&2600&7&52&256&494&5&108.03\\
130&3&13&9&70&12&70.59&3750&7&75&36&650&16&113.23\\
153&4&9&13&70&15&72.83&3904&11&32&305&494&6&111.51\\
208&5&8&17&80&18&79.46&6120&13&36&512&650&6&116.22\\
286&5&11&32&130&9&87.52&7216&9&88&66&950&14&121.03\\
416&5&16&22&130&13&88.05&10980&11&90&220&1220&7&125.26\\
425&4&25&20.75&153&9&88.22&15810&13&93&192&1450&10&131.05\\
494&5&19&38&153&8&89.59&29580&17&102&356&2050&10&138.9\\
650&7&13&33&153&18&93.11&58400&27&80&3400&2600&5&136.14\\
950&7&19&60&208&10&98.9&77372&41&46&4179&2470&6&138.98\\
1014&5&39&120&286&5&103.6&88400&47&40&10039&2600&5&140.13\\
1220&11&10&88&208&16&102.79&123300&37&90&3404&3904&6&142.15\\
1450&7&29&51&286&11&107.09&227370&83&33&8528&3904&9&148.56\\
1534&5&59&120&416&5&104.13&510800&113&40&10862&6120&13&156.03\\
2050&9&25&256&416&6&108.53&&&&&&&\\
\end{array}
\]
\end{lemma}
\begin{proof}
Use the address routing of Lemma~\ref{lem:cube_step}, grouping several address bits at each slot.
Use $t$ rows identified with the points $(z,N(z))$ in $\mathbb F_{r^2}\times\mathbb F_r$, together with a point at infinity, where $N(z):=z^{r+1}$.
Take the vertical affine planes including the extra point, and all other affine planes meeting the graph in $r+1$ points.
These are $p$ sets of size $r+1$, covering every triple, with $R:=r(r+1)$ sets through each point.
Indeed there are $r(r+1)$ vertical planes and $r^2$ other directions.
For each other direction the intersection reduces by translation to $N(z)=a$ for some $a\in\mathbb F_r$, using the trace pairing to write each linear form as $u^rz+uz^r$.
The multiplicative group is cyclic, so the $r-1$ nonzero levels have $r+1$ points and the zero level is a singleton.
Each point on the graph lies on $r+1$ vertical planes and $r^2-1$ retained others, since a singleton occurs for just one direction there.
Any three finite points lie on a plane, and any two lie on a vertical plane.

Put $b_0:=\lceil\max\{d,L\}/t\rceil$, $d_0:=b_0t$ and $a:=c2^{b_0}$.
The slot count $a$ is integral, since the two nonintegral multipliers are $4.75$ and $20.75$, and in both rows $b_0\geq5$. Use $a$ slots per row, each with $b_0$ bits.
A path chooses one slot in each row.
For every set use one color per choice of its slots, incident to precisely those slots.
There are at most $pa^{r+1}\leq2^L$ colors.
Sample paths using only the slots for the matching.
A move raises all bits in its selected slots, with density $\theta:=2^{-d_0}$.
Another path agrees independently with probability $1/a$ in each row, saving $b_0$ tests on agreement at either endpoint.
Thus the ratios of the two incidence means to $\theta$ in Lemma~\ref{lem:walsh_join} are bounded by
\[
 C:=(1+1/c)^t<8,\qquad 4C<.997 A .
\]
With $\lambda:=(\ln2)/C$ sample $n:=\lfloor\lambda/\theta\rfloor$ independent paths.
By the one-sided selection there the expected matched fraction is at least
\[
 n\theta\int_0^1(1-C\theta(2-z))^{n-1}\mathrm{d}z
 \geq .999\frac{\exp(-C\lambda)-\exp(-2C\lambda)}C
 =\frac{.999}{4C}.
\]
Indeed $d_0\geq42$ and $\ln(1-u)\geq-u/(1-u)$, so $n\theta\geq.9999\lambda$ and the integrand is at least $.9999\exp(-C\lambda(2-z))$.
Fix a realization attaining this bound.
Give each slot weight $-1$ when all zero, one when all one and zero otherwise.
Take the most frequent residue of total slot weight modulo $2t+1$ among matched sources, keeping their matched targets.

Denote the colors used by a sampled path $\pi$ by $C_\pi$.
Use the subset sums of Lemma~\ref{lem:path_route} on the slots.
For the middle map use Lemma~\ref{lem:cube_parity_polynomial} with the sign $\chi_\pi$ of Lemma~\ref{lem:cube_step} on the chosen bits.
Thus all color words are allowed, and a term translates its $p$ colors with a sign depending on the incoming colors.

Add sixteen bits to the data, for $m:=2^{d_0}+16$ bits in total.
For each sampled path $\pi'$ and each pattern $\sigma$ of its $p$ colors, introduce a $d_0$-bit register $y$ and choose a binary $m$ by $2^{d_0}$ matrix $L_{\pi',\sigma}$.
These matrices specify permutations of addresses only.
Use the construction of Lemma~\ref{lem:path_actions}, with $V$ for this register adding $L_{\pi',\sigma}e_y$ to the data.
At a slot of $\pi'$ write its word by binary addition on the corresponding coordinates of $y$ if all incident colors of $\pi'$ agree with $\sigma$.
If they all disagree use the conjugate write by $V$, and otherwise the identity.
At each slot take the product over these registers.
For fixed colors the factors commute since any two slots of a path have a common incident color and distinct registers control independent translations on the data.

Only colors incident to the slots of $\pi$ change in its term, so outside factors cancel as in Lemma~\ref{lem:path_actions}.
Summing over the two intermediate values of a changed bit outside $\pi$ therefore gives zero.
Each surviving change is an inclusion of bit sets on the selected slots.
The increase in weight is between zero and $2t$ and congruent to $2t$ modulo $2t+1$, forcing the full move.
Consequently only matched pairs contribute and each has a unique path.
Restore the colors at the target and remove the color sign there using this path.
The other sign $\chi_\pi$ cancels the inverse subset sign, giving one term per intermediate word $h$ on the $d_0$ selected bits.

Fix such a pair and its initial colors.
For $\pi'\ne\pi$, any two common slots, allowing repetition, have a common color of $\pi'$ unchanged by $\pi$, using the set covering their rows and a differing row.
On each register for $\pi'$ only one type of write can therefore occur on the common slots across both color settings.
Conjugating away the conjugated type leaves a translation on this register.
For $\pi$ itself each pattern uses the same subset of slots before and after the color change, with the two types interchanged.
Its register returns to its initial value, adding
\[
 L_{\pi,\sigma}(e_y+e_{y\oplus h_\sigma})
\]
to the data in either order, where $h_\sigma$ is $h$ restricted to the activated slots and zero elsewhere.
In particular $h_\sigma=h$ for the actual incoming pattern.

Fix the returned registers and remove the terms $L_{\pi,\sigma}e_y$ at output.
Choose the matrices independently uniformly.
Conditional on the matrices for all but the incoming pattern, the vectors
\[
 v_h:=\sum_\sigma L_{\pi,\sigma}e_{y_{\pi,\sigma}\oplus h_\sigma}
\]
are independent uniform $m$-bit vectors since that pattern uses a different column for every $h$.
The probability of dependence is less than $2^{-16}$ by summing over nonzero binary combinations.
Thus one choice retains at least $1-2^{-16}$ of the settings on average over the matched pairs, colors and returned registers.
At each retained setting change binary coordinates to make the $v_h$ the first $2^{d_0}$ unit vectors.
The remaining register translations commute, so the controlled permutation of Lemma~\ref{lem:path_route} removes them.
This leaves the required adjacency independently at each such setting.

The retained fraction is at least $.999(1-2^{-16})/(4C(2t+1))$, so $A(2t+1)$ assignments suffice.
Use the earlier row at $U=L$ for the padded color adjacency at cost $B:=2^{E'}$ per entry, where $E'$ is its last column, or take $B:=3\cdot2^{L-2}$ for $L=42,47$.
For this last estimate pair the $2^L$ flip directions.
For a pair $i,j$ the sum $x_{z+e_i}+x_{z+e_j}$ is the same at $z$ and $z+e_i+e_j$.
Compute it once for the two addresses.
This costs $2^{L-2}$ gates per entry over all pairs, followed by at most $2^{L-1}$ additions per entry to sum the pair contributions.
All other coordinates, including the sixteen extra bits, represent occupied copies.
Including the two subset sums the cost test in each row is
\[
 A(2t+1)(2Ua+2pB+4(p+1)^2)\leq2^E
\]
by substitution at $a=c2^b$.
The local slots, padded colors, extra bits and path registers take at most
$d_0a+2^L+16+d_0 2^{d_0+p}$ additional bits.
Each descendant uses full width at most $L$ and no larger $p$.
Since $d_0\leq\max\{d,L\}+t$ and there are at most $31$ rows, summing these allowances proves the reserve.
\end{proof}

\begin{lemma}\label{lem:walsh_classes}
Put $Y:=\log m$. For $551\leq Y\leq32768$ the exact transform at any width $x\leq m$ has normalized cost at most $2^{133.24}$ on at most $m/2^{16}$ additional occupied bits.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:walsh_finite_step} for at most four steps $j=0,1,2,3$ with exact children.
At the start of a step write $y:=\log x$.
If $y\leq190$, finish at normalized cost at most $2^{78.1}$.
Indeed use ordinary stages through $y=156$.
For $156<y\leq190$ take $\ell=8$, $s=10$ in Lemma~\ref{lem:walsh_finite_step} with ordinary stages at both children.
Then $a=67$, $89<y-a\leq123$, $T_8(10)<121$ and $u,v\leq2^{132}$ since $.082\cdot21^2<64$.
Use the padded adjacency calculation below without splitting the matchings, with $\sigma:=2^{126}$, $d=252$ and row $U=286$ of Lemma~\ref{lem:walsh_medium_cubes}.
It gives a cost per sparse call at most $2^{87.52+5.2}\leq D:=2^{100}$.
Indeed $U+p+t+50=492$, so the site and cube reserve below is less than $2^{494}$ bits.
For ordinary children put $h:=y-a$. Then $u\leq1.0002 f^2 2^h$ and
$I_0/2+2^{25}(1+a)^2\leq.5005\cdot 2^h$ by Lemma~\ref{lem:walsh_individual}.
With $\delta=2^{-16}$ in Lemma~\ref{lem:signal_schedule_for_involution_products}, the normalized cost including endpoints is at most
\[
 1.505(2^{-16}(1.0002 V_8\cdot36\cdot2^{61.5}
 +(2^{25}D+32V_8+2)2^{-44.5})+.5005\cdot2^{16+61.5})+1<2^{78.1}.
\]
The control and cell bounds in that lemma sum to less than $2^{190}$, giving less than $m/2^{19}$ bits in total.
Otherwise proceed as follows.
Choose $P,U$ by the following table, using either choice at an endpoint.
\[
\begin{array}{c|rrrrrrr}
 Y\text{ through}&660&2100&4360&8250&12700&19200&32768\\ \hline
 P&230&240&520&900&1550&2450&5300\\
 U&1014&1534&3750&7216&10980&15810&29580
\end{array}
\]
At $j=3$ reduce $U$ to $7216$ if larger.
Write $D_*:=\min\{Y-P,U\}$ and use $(\ell,r_0)=(7,46)$ throughout the first two intervals.
On the remaining intervals take $(7,58),(7,58),(8,58),(8,51)$ in succession.
Use the largest $a=(\ell-2)(s+1)+1$ not exceeding
\[
 F(y,Y):=\min\{\frac{Y-200}{c_\ell},
 \frac{D_*/2-17+y/2-r_0}{c_\ell+.5},
 \frac{Y-200+y/2-r_0}{2c_\ell+.5},y-2r_0\}.
\]
Each term is at least $73$ at the lower endpoints, so $s\geq13$ for $\ell=7$, $s\geq11$ for $\ell=8$, $s\leq3700$ and $y-a\geq92$.
Put $\lambda:=(y-a)/2-r_0$ and $T:=T_\ell(s)\leq c_\ell a+12$.
Partition the matchings in each sparse call into $\lfloor2^\lambda\rfloor$ classes of nearly equal sizes and add their results.
Since $\lfloor2^\lambda\rfloor\geq2^{\lambda-1}$, the degree in each class is at most
$\lceil2^{T-\lambda+1}\rceil\leq\sigma':=\lfloor 2^{2+\tau}\rfloor$ with $\tau:=\max\{0,T-\lambda\}$.
By construction
\[
 T\leq Y-188,\qquad 2\tau\leq D_*-10,\qquad T+\tau\leq Y-176 .
\]
Apply Theorem~\ref{thm:exact_sparse_translations} with Lemma~\ref{lem:walsh_medium_cubes} at $d:=\lceil2\log \sigma'\rceil\leq D_*$.
The following accounting gives a cost of at most $2^{E+5.2}$ per entry.
Use $\sigma'$ matching labels as in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} and $S:=2^{\lceil\log(\sigma'+1)\rceil}+1$.
Use only $J:=(S-1)/2\leq\sigma'$ sites, keeping all labels at each site.
The fraction retained is
\[
 \frac{J}{S}(1-2/S)^{J-1}\geq
 \frac{1-1/S}{2}\exp(-(S-3)/(S-2))\geq\frac{1}{2\exp(1)},
\]
using $\ln(1-z)\geq-z/(1-z)$ twice.
Embed complete copies of the site space in the least binary space accommodating sixteen copies.
The copies occupy at least $16/17$ of it, so six batches suffice.
Use the notation of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}, and extend the sum of the site operators $\mathcal Y$ as follows.
At a site with symbol $\diamond$ also allow every flip of its word $\beta$, leaving the symbol fixed.
Add all flips on $2^{d_0}-J\sigma'$ further occupied bits, where $d_0$ is the padded cube parameter.
Denote the resulting sum by $Y'$ and its conjugate by the product of the site permutations by $H'$.
Each call to either sum takes one full adjacency, since the positions of $\diamond$ and the invariants at the other sites give slices with precisely these $2^{d_0}$ free bits.

Write $D$ for the summed diagonal in that lemma.
Use $H'(DY'-Y'D)-(DY'-Y'D)H'$.
Terms between different sites cancel, and the additional independent flips commute with the site operations.
At a single site the added flips in $Y'$ commute with its diagonal, which is zero at $\diamond$.
The added flips in $H'$ are supported at symbol zero and give no contribution from zero to $\diamond$, since $DY'-Y'D$ has no output at $\diamond$ from zero.
Thus the required block is unchanged.
Evaluate $DY'-Y'D$ both on the input and on its image under $H'$, then apply $H'$ to the first result and subtract the second.
This costs six adjacency calls per batch, so $6(6\cdot2^E+2^{10})<2^{E+5.2}$ suffices.
The five additional rounding bits fit the site bound since $\sigma'\geq2$, $S\leq2\sigma'+1$ and the invariant cube uses at most $J\sigma'$ bits.
The site and cube bits are at most
\[
 8(\sigma')^2+\sigma'\log(2N_{\rm ctrl})+2^{\max\{d,L\}+p+t+50}.
\]
Here $L,p,t$ come from that cube row and $L\leq Y-P$, $p+t+50\leq P-20$ by substitution.
Since $\log N_{\rm ctrl}\leq2^{48+T}s^2$ and $4\cdot2^8u\leq x/2^{53}$, all bits apart from children fit $m/2^{19}$.

Use the larger child cost after normalization and reuse the reserve.
Use the counts in the proof of Lemma~\ref{lem:walsh_finite_step} with
$D:=2^\lambda(2^{E+5.2}+1)$ for the classes.
In Lemma~\ref{lem:signal_schedule_for_involution_products} charge $I_0/2$ and take $\delta=2^{-r}$ with $r:=17.6,17.6,18.5,23.5$ successively on the last five intervals.
On the first and second intervals take $r:=15$ and $r:=16$ respectively throughout.
The multiplier of the larger normalized child cost is at most
\[
 B_{r,\ell}(s):=1.505(2^{-r}1.0002V_\ell\lceil(2s+1)/4\rceil+.5005\cdot2^r).
\]
For $r\leq18.5$ the additive exponent is at most $E+31-r-r_0$.
Indeed $1.505(2^{-r}(32V_8+2)+2^{r+57})+10<D$ and
\[
 (1.505\cdot2^{25-r}+1)D\cdot2^{-(y-a)/2}<2^{E+31-r-r_0}.
\]
The next logarithmic width is at most $y-F(y,Y)+b$ if $b\geq\ell-2+\log(1.0002f^2)$.
On the last five intervals take $b=28$ for three steps, since $f\leq1851$, and then $b=22$.
Each resulting function is jointly convex and nondecreasing in $y$.
Starting at $y=Y$, the bound after each iteration is convex in $Y$ on each interval by composition.
Substitution at the two endpoints of each of the last five intervals gives
\[
 \begin{array}{c|rrrr}
 j&0&1&2&3\\ \hline
 y_{j+1}&20883&10445&2146&124\\
 s_j&2400&2120&1440&350\\
 \log P_{j+1}&18.07&36.07&54.82&-
 \end{array}
\]
Here $y_j,s_j$ refer to step $j$ with $y_0=Y$, and $P_{j+1}$ is the product through that step of $B_{r,\ell}(s_j)$.
For the second row use $a\leq F(y_j,Y)$ with the first row, $Y\leq32768$ and $D_*\leq27468$ since $Y\leq19200$ or $P=5300$.
In particular before the last step $y\leq2146$ gives $6s+7\leq2146-102$, hence $s\leq350$ and $f\leq176$, justifying $b=22$ there.
The last width calculation gives $y-F(y,Y)+22\leq124$ at step three, so $h=y-a\leq108$ there.

On the first interval $F(y,Y)\leq(215-17+330-46)/2.302<210$, so $s_j\leq42$.
On the second use $F(y,Y)\leq(767-17+1050-46)/2.302<763$, giving $s_j\leq158$.
Take $b=15,18$ respectively since $f\leq22,80$.
The endpoint calculation gives $y_4\leq143.4,135$ respectively.
The multipliers are bounded by $B_{15,7}(42)<2^{15.24}$ and $B_{16,7}(158)<2^{16.19}$ respectively.

On the last five intervals $E\leq139$ for the first three steps and $E\leq121.03$ for the last.
On the first two intervals $E\leq106$ throughout.
Thus $E+31-r-r_0$ is at most $94.5,94.5,93.5$ successively for the first three steps on the last five intervals.
On the first two intervals the additive exponent is at most $76$ at every step.
For the last step on these five intervals use the count $420\cdot4^8+2w+20+2^{16}<2^{24.73}$ from Lemma~\ref{lem:walsh_finite_step}.
The same allowance for the smaller terms holds since $1.505(2^{-23.5}(32V_8+2)+2^{23.5+57})+10<D$.
This gives
\[
 \log(1.505\cdot2^{24.73-23.5}+1)+\log(2^{121.03+5.2}+1)-51<77.41 .
\]
On the last five use ordinary children at that step and charge their widths separately as in the early finish.
Since $f\leq176$, this step including the children has normalized cost at most
\[
 1.505(2^{-23.5}\cdot1.0002 V_8\cdot176^2+.5005\cdot2^{23.5})2^{54}
 +2^{77.41}<2^{78.29}.
\]
On the first two intervals use the ordinary stages after the fourth reduction.
Including early finishes, the last five intervals give a normalized cost at most
\[
 (1+2^{18.07})2^{94.5}+2^{36.07+93.5}+2^{54.82+78.29}<2^{133.24}.
\]
On the first two intervals every additive term is at most $2^{76}$ and the ordinary costs after four steps are at most $2^{71.7}$ and $2^{67.5}$ respectively.
Including the early finishes gives at most
\[
 (1+2^{17}+2^{34}+2^{51})2^{76}
 +\max\{2^{60.96+71.7},2^{64.76+67.5},2^{51+78.1}\}<2^{133.24}.
\]
Adding the four reserves proves the bit allowance.
\end{proof}

\begin{lemma}\label{lem:walsh_finish}
Put $Y:=\log m\geq32768$ and $y:=\log x$ for $x\leq m$.
The following rows give a bound $2^H$ for the normalized exact Walsh cost at $x$ on at most $m/2^{16}$ additional occupied bits.
\[
\begin{array}{rr|rrrr}
 Y\text{ at least}&y\text{ at most}&U&E&h&H\\ \hline
 32768&4400&15810&131.05&93&83.2\\
 2^{17}&7390&58400&136.14&93&78.74\\
 2^{25}&7390&88400&140.13&72&76.8\\
 2^{34}&6500&77372&138.98&72&76.2\\
 2^{34}&10300&123300&142.15&72&77.8\\
 2^{34}&19000&227370&148.56&72&81\\
 2^{100}&42000&510800&156.03&72&84.8
\end{array}
\]
\end{lemma}
\begin{proof}
Use ordinary stages if $y\leq2H$.
Otherwise take $\ell=8$ in the first row and $\ell=5$ in the second and $\ell=12$ in the remaining rows.
Take $a=(\ell-2)(s+1)+1$ largest of its form at most $y-h$.
Then $s\geq11$ for the first two rows and $s\geq6$ for the rest, with $a\geq64$ and $h\leq y-a<h+\ell-2$ in every row.
Put $\lambda:=1$ for $\ell=8$, $\lambda:=16$ for $\ell=5$ and $\lambda:=2^{16}$ for $\ell=12$. Write $\nu:=2^a$, $w:=2s+1$, $u:=\lambda w^2\lceil x/(2\nu)\rceil$ and $v:=2\lceil x/(2\nu)\rceil$.
Use ordinary Walsh stages for all child transforms, retaining the smaller width $v$ for individual rows.
The widths satisfy $u\leq.5001\lambda w^2x/\nu$ and $v\leq1.0002x/\nu$.
For $\ell=8$ use the counts of Lemma~\ref{lem:walsh_finite_step}, whose larger child width is at most $u$.

For $\ell=5$ collect products as in that proof but allow the full width $u$ and put $V_5:=5(6\cdot4^5+10)$.
Use $16w$ rows per slot and five assignments with at most $2^w$ paths each, by Lemma~\ref{lem:walsh_selections}, on all $w$ slots at once.
For each assignment take the matched rows as the designated ones and use the path rises, middle projection and reverse moves of Lemma~\ref{lem:packing_row_corrections}.
Now $a+w=5(s+1)$.
Use one direction tree on the direct term and one at each end, with the control carried in the same tree by Lemma~\ref{lem:walsh_join}.
On each end, after prescribing every endpoint, the rank-one digit maps are partial permutations at fixed label and path.
The logarithm of the number of indices is at most $a+w+w+5(s+1)<4a$, counting labels, paths and prescribed endpoints.
For a direct leaf it is at most $a+w+w\log 7<4a$ since an unused slot is fixed and a used slot has six departure or survival choices.
The middle operations use one sparse tensor for all remaining erasures, of degree at most $2^{5w}<2^{4a}$, with the same ten changes.
Thus $V_5$ bounds the volume.
There is one sparse call per direction leaf and at most $21$ in the middle on each assignment including the single sparse tensor.
With the endpoint permutations implemented by wire choices, fewer than $2^{13.93}$ sparse calls suffice since $5(3\cdot4^5+21)<2^{13.93}$.
The other operations cost at most $2^{21}$ gates per entry by the node count of Lemma~\ref{lem:walsh_finite_step}, allowing ten at each node and $2^{16}$ for sums and control factors.
The controls take at most $2^{48+4a}s^2$ bits by the same count.

For $\ell=12$ take $2^{16}w$ rows per slot, each with a marker of $D:=8192$ values, a digit of $4096$ values and $4096$ cells.
Use $N:=\lfloor.6D^w\rfloor$ paths on the $w$ slots.
In the proof of Lemma~\ref{lem:walsh_selections} we have $C\leq\exp(1/8)$ and $\theta=D^{-w}$.
Since $w\geq13$, we can take $b=.682$ there, giving matched fraction at least
$.599(\exp(-b)-\exp(-2b))/b>1/5$.
Use five assignments, restricting the direct sum at both ends and the correction at the ends and in the middle as in Lemma~\ref{lem:packing_row_corrections}.
All slots participate, using pure marker moves where necessary.

As in Lemma~\ref{lem:walsh_finite_step} there is one column, and $a+w=12(s+1)$.
For each path use disjoint injections for the list and the erased set in the first $s+1$ erased digits, keeping every other digit.
The matched marker in the middle identifies the path.
Use Lemma~\ref{lem:terminal_labels} separately on the direct sum, compression and expansion, replacing $\mathbb F_2^4$ by $\mathbb F_2^{12}$ in its proof.
Indeed each nonzero difference still pairs the digits and gives a direction with zero self-pairing, and the $4096$ intermediate symbols including the unused choice fit beside $0,1$.
At a packed end the intermediate label instead records any one prescribed digit, with an arbitrary fixed label and zero cell action on the other rows.
The direct index count is at most $2^a D^w4096^w$, since the unused symbol and the nonzero differences specify the monomial and all digit permutations.
At each packed end at most $2^{a+w}D^w4096^{s+1}$ indices suffice, including all prescribed digits.
Both counts are at most $2^{6a}$ by $a=10(s+1)+1$.

In the middle use the six changes for the phase and the four controlled changes for the remaining erasures as in Lemma~\ref{lem:walsh_log_row}.
All choices are determined by the stored label, marker and retained digits.
Between the controlled changes the tensor of the remaining all-ones matrices takes at most one addition per entry, summing each fiber once and copying its sum to every position by wire choices.
This needs no sparse calls.
Thus $5\cdot3\cdot4=60<2^{5.91}$ sparse calls suffice and the volume in units of width $u$ is at most $V_{12}:=5(12\cdot4096+10)$.
The cells use $4096u$ bits.
The controls use at most $2^{48+6a}s^2$ bits, counting a flip per index at each pairing, $25$ bits per row and the row controls.
The other gates, for signs, scalings and additions of the paired orders and assignments, number fewer than $2^{30}$ per entry even allowing $2^{16}$ per operation outside the changes and sparse calls.

Use $T:=T_8(s)\leq1.751a+12$ in the first row, $T:=4a$ in the second and $T:=6a$ in the rest.
Thus $\lceil 2T\rceil\leq U$ by substitution in each row.
Use Lemma~\ref{lem:walsh_medium_cubes} with the displayed $U$ in Theorem~\ref{thm:exact_sparse_translations} as in Lemma~\ref{lem:walsh_classes}.
Since $U+p+t+50<Y-100$, the site and cube bits, controls and cells fit the allowance.
Each sparse call costs at most $2^{E+5.2}$ per entry by the padded adjacency argument of Lemma~\ref{lem:walsh_classes}.
Put $B:=25,13.93,5.91$ for $\ell=8,5,12$, respectively.
Apply Lemma~\ref{lem:signal_schedule_for_involution_products} with $d=\nu$, the endpoint charge $I_0/2$ and the parameter $\delta$ below.
For one active row use one change of width $v$ with at most ten extra gates by Lemma~\ref{lem:walsh_individual}.
Thus
\[
 A+2\leq V_\ell u+2^{B+E+5.2}+2^{34},\qquad
 I_0/2+2^{25}(1+a)^2\leq v/2+2^{57}.
\]
The signal bits fit in the same reserve.
Write $h':=y-a$, so $2^{57}\leq.0001\cdot 2^{h'}$. Put
\[
 A_1:=.5001\lambda w^2 V_\ell 2^{h'}+2^{B+E+5.2}+2^{34},
 \qquad A_2:=.5005\cdot2^{h'} .
\]
Take $\delta:=\sqrt{A_2/A_1}\leq1/4$.
After division by $\sqrt x$ the charge including endpoints is at most
\[
 1.505\cdot2^{-h'/2}(\delta A_1+A_2/\delta)+1
 =3.01\sqrt{.5005 A_1}+1 .
\]
Substituting $w\leq1435,4865,1461,1283,2043,3783,8383$ respectively and $h'<h+\ell-2$ gives less than $2^H$ in each row.
\end{proof}

\subsection{Three reductions with a shorter recursion}

\begin{lemma}\label{lem:walsh_short_sparse}
In the unweighted case of Lemma~\ref{lem:shared_shifts} there is an exact implementation with
\[
 2^{480}(1+\log \sigma)^{78}
 \quad\text{gates per entry and}\quad
 2^{5450} \sigma^{1.18125}+\sigma\log(2N_{\rm ctrl})
 \quad\text{additional occupied bits}.
\]
\end{lemma}
\begin{proof}
Use depth eight in both Lemmas~\ref{lem:shift_recursion} and~\ref{lem:shared_shifts} and the original adjacency of Lemma~\ref{lem:exact_cube_adjacency}.
More precisely put $L:=1+\log \sigma$, $k:=\lceil \sigma^{1/8}\rceil$ and $K_0:=k^9\leq2^9\sigma^{9/8}$.
At depth $j$ the first lemma now has at most $k^j$ separate factors with at most $\min(\sigma,k^{8-j})$ terms apiece.
The same division into $k$ groups per factor therefore ends at depth eight, and each enlarged level uses at most $10K_0$ additional bits.
The cube takes at most $2K_0$ bits including padding, so the additional bits total at most
\[
 82K_0+\lceil 2^{5404}(2K_0)^{1.05}\rceil
 \leq2^{5420}\sigma^{1.18125}.
\]
As $1+\log(2K_0)\leq11L$, each restricted flip sum costs at most $2^{250}L^{70}$ per entry by the same diagonal restriction.
Thus we can replace $2^{600}$ by $2^{280}$ in the recurrence for $C_j$ there, retaining the same batch counts.
The result is at most $(2^{18}L)^8 2^{280}L^{70}$ per entry.

In Lemma~\ref{lem:shared_shifts} take $r=8$.
Now $\sigma+2\leq S\leq2^{16}\sigma+1$, so the fraction $\sigma(1-2/S)^{\sigma-1}/S$ exceeds $2^{-21}$.
At most $2^{22}$ batches of $2^{16}$ words suffice.
Each word has sixteen directed sums and one middle call to the construction just bounded.
As $2\sigma m\leq8\sigma^{9/8}$ in that lemma, the same cube estimates give each directed sum at most $2^{260}L^{70}$ gates per entry and at most $2^{5420}\sigma^{1.18125}$ bits.
Adding these costs, including the accumulations and $1+\sigma(8m+\log S+\log N_{\rm ctrl})$ site bits, proves the bounds.
\end{proof}

\begin{lemma}\label{lem:walsh_three_steps}
Let $32768\leq Y:=\log m<2^{100}$.
Starting at a width between $m/2^{10}$ and $m$, three reductions with exact children and normalized cost at most $z\mapsto2^H(1+z)$ each suffice to reach a width with logarithm at most
\[
 1140+c+172\log(1+b(Y/c+1)).
\]
Each step has two child widths, with $z$ bounding both normalized costs, and uses at most $m/2^{40}$ additional bits apart from children.
Use the following parameters, with $2^l$ the digit size.
\[
\begin{array}{c|rrrrrr}
 Y&c&b&w/\kappa&s/\kappa&l&H\\ \hline
 [32768,2^{17})&102&214&57&28&6&16.33\\
 {}[2^{17},2^{25})&102&245&57&28&6&18.1\\
 {}[2^{25},2^{34})&145&365&105&52&5&18.55\\
 {}[2^{34},2^{51})&145&365&105&52&5&18.35\\
 {}[2^{51},2^{100})&145&365&105&52&5&17.42
\end{array}
\]
\end{lemma}
\begin{proof}
Use the construction of Lemma~\ref{lem:walsh_single_child_row} with $\kappa\geq50$, $\nu:=2^{c\kappa}$, the indicated $s$, $w=\kappa+2s$ and $w$ rows per slot.
In the last row take the first option of Lemma~\ref{lem:walsh_projected} at $Q=\kappa$, writing $\rho$ for $\rho'$.
In the other rows for $\kappa\geq2^{18}$ take Lemma~\ref{lem:mixed_lengths} with $Q=\kappa$.
Otherwise set $\rho:=\sqrt \kappa$ and take $\kappa$ blocks in each row.
Use one pass on the $\nu$ row products since the product of the $\kappa$ commuting involutions is itself an involution.
At fixed frequency it flips all its private bits with the product of the $\kappa$ signs, so there is just one list per row and all rows are active.
Thus always $\kappa/\rho\leq512$, and at most $2^{(c+1)\kappa}$ lists suffice, keeping the private flips together.
Use $\beta$ of Lemma~\ref{lem:walsh_single_child_row}.
For $Y<2^{17}$ take $f:=\lceil w/4\rceil$, $r:=w$, and otherwise take $f:=w/3$, $r:=2f$.
Use the first $r$ rows per slot and put $u:=fr\beta$.

Collect equal products as in Lemma~\ref{lem:walsh_log_row}.
Put $h(a):=(a+1)H_2(1/(a+1))$ and $q:=w/\kappa$.
The label logarithm is bounded by
\[
 (c+1+q+h(q))\kappa<ls ,
\]
by the list count, the subset of slots and the nondecreasing sequence of columns.
Thus the labels fit the $s+1$ compressed digits.
Use the designated rows and seven local assignments of Lemma~\ref{lem:walsh_finite_step}.
For $Y<2^{17}$ use the same four groups, retaining the first $2g'$ rows in a group of $g'$ slots and padding to $r=w$.
Otherwise divide into three equal groups.
Each has $f=19\kappa$ or $35\kappa$ slots so Lemma~\ref{lem:walsh_join} gives the seven assignments on $r=2f$ rows per slot, using at most $2^f$ paths.
In this case separate only the first two groups successively by the pairing of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, for the direct polynomial as well as at each end.
At each direct split retain the full list and monomial in both sums, with the inherited flips and control in the sum carrying the remaining groups.
The separated group acts only on its own slots at fixed frequency.
The same row permutations as in Lemma~\ref{lem:walsh_finite_step} therefore apply independently inside each group.
The digit map has degree at most $2^{l(s+1)}$ in both directions by the same label and full endpoint count as in Lemma~\ref{lem:walsh_finite_step}.
At a group in compression or expansion include the nondecreasing column numbers for all its specified slots in the key.
Writing $g:=f/\kappa$, the logarithm of the local count including paths is at most
\[
 (c+1+g(1+\log(2^l+1))+h(g))\kappa<b\kappa ,
\]
using $g\leq14.27$, $g=19$ or $g=35$ and binary entropy.
In the direct polynomial record the whole nondecreasing column sequence in at most $h(q)\kappa$ bits.
Record the subset outside the group, the local path and at most eight choices per slot within it as in that lemma.
The resulting logarithm is at most $(c+1+q+h(q)+3g)\kappa<b\kappa$.
For the remaining group carry the digit or control factor and inherited flips along one direction branch as in Lemma~\ref{lem:walsh_finite_step}.
At a correction endpoint this adds at most $f$ path bits to the digit degree exponent $l(s+1)$, with $l(s+1)+f<b\kappa$ in every row.
All other branches use only the local keys with their paths at the ends, and the full monomial histories for the direct polynomial.
This proves the degree and flip bounds.

Thus the relative volume satisfies the bound
\[
 V:=A_0\cdot2\cdot4^l+160,\qquad A_0:=420\text{ or }210,
\]
padding changes to width $u$.
The first count is unchanged and the second uses $7\cdot3(2+4+4)=210$ trees by the two orders at each successive split.
This uses at most $2^{50}\kappa^2$ sparse calls and other operations by the node counts of Lemma~\ref{lem:walsh_insertion_deletion_cost}.
Use the separation of the original control in Lemma~\ref{lem:walsh_two_rows} and Lemma~\ref{lem:walsh_short_sparse} without splitting the matchings into classes.
The nonchild cost per sum is at most $2^{550}(1+b\kappa)^{86}$.
Take $\kappa=\lfloor Y/(3c)\rfloor$ in the first two steps and in the third take the largest $\kappa$ with
\[
 c\kappa+1100+172\log(1+b\kappa)\leq y:=\log x .
\]
At each step this inequality gives $\beta\leq.5001x/(\nu \rho^2)$ and $x/\nu\leq u\leq2^{40}x/\nu$.
It holds in the first two steps since $1100+172\log(1+bY/(3c))<Y/3-12$.
Each child has width at least $x/(2\nu)$ as shown below, so after the first two steps $Y/3-12\leq y\leq Y/3+2c+80$.
This permits $50\leq\kappa\leq Y/(3c)$ in the third, since $2c+80<1100$, and gives the claimed final width by maximality.
Indeed the output logarithm is at most $y-c\kappa+40$.

In the first two rows use Lemma~\ref{lem:signal_schedule_for_involution_products} with $\delta:=2^{-15.72},2^{-17.48}$ respectively.
In the third row use that lemma with $\delta:=2^{-16.92}$ when $\kappa<2^{18}$.
For all other cases use Lemma~\ref{lem:direct_transfer}, with $\delta:=2^{-15.19},2^{-15.44},2^{-14.51}$ in the last three rows respectively.
Keep just the source to target terms of each addition there.
These terms satisfy the same list and degree bounds, by restriction on the original control alone.
Write $W:=\sqrt{x/\nu}$ and $R:=q\sqrt{.5001fr/w^2}\kappa/\rho$, so $\sqrt u\leq RW$.
For a single active involution apply Lemma~\ref{lem:walsh_individual}, using the binary product for $\kappa<2^{18}$ and the disjoint controls otherwise.
In the first three ranges of $Y$ take the full width $v:=2\rho^2\beta$ and put $I:=.505$.
In the last two take only the first halves, so $v:=\rho^2\beta$, and put $I:=.356$.
Here $\kappa\geq2^{24}$ as checked below, so the disjoint controls apply.
Since $fr\geq2\rho^2$, in all cases $x/(2\nu)\leq v\leq u$ and $v\leq1.0002x/\nu$, with $v\leq.5001x/\nu$ for the smaller width.
The binary product needs at most $2\kappa+8$ extra gates.
For an addition use Theorem~\ref{thm:exact_sparse_translations} on at most $2^\kappa$ terms with translations, as in Lemma~\ref{lem:walsh_two_rows}.
The row controls take at most $2^{20}\kappa^2$ bits and $2^{5450+3\kappa}<2^{.2Y}$ bits suffice for the extra reserve since $\kappa\geq2^{18}$ in this case.
Thus the individual nonchild cost is at most $2^{91}(1+\kappa)^{70}<W/4$.
Including the extra signals and reusing the cells, the charges satisfy
\[
 A+2\leq(3+VR)W(1+z),\qquad
 I_0/2+2^{25}(1+c\kappa)^2\leq IW(1+z)
\]
by the choice of $\kappa$, since $2^{25}(1+c\kappa)^2<.001W$ and $\sqrt v\leq2IW$.
In increasing ranges of $\kappa$ the sums of square roots of touched fractions are at most $P=1,9.84$, by the single pass and Lemma~\ref{lem:parallel_pass}, whose calculation for the projected schedule applies by Lemma~\ref{lem:walsh_projected}.
After averaging by Lemma~\ref{lem:active_rows_under_a_common_schedule} the multiplier including endpoints is bounded by
\[
 P\begin{cases}
 1.505(\delta(3+VR)+I/\delta)&\text{for Lemma~\ref{lem:signal_schedule_for_involution_products}},\\
 .503(\delta(3+VR)+2I/\delta)&\text{for Lemma~\ref{lem:direct_transfer}}
 \end{cases}
 +1<2^H .
\]
For the first row use $\kappa/\rho\leq21$, $f/w\leq .251$.
In the second row $\kappa<2^{18}$ and $\kappa/\rho\leq512$.
In the fourth row $\kappa\geq2^{24}$ for all three choices by substitution, so $\kappa/\rho\leq94$.
In the last row all three choices satisfy $\kappa\geq2^{41}$, so $25\leq\kappa/\rho\leq26$.
Indeed the third choice allows $\kappa=2^{41}$ since $145\cdot 2^{41}+1100+172\log(1+365\cdot 2^{41})<2^{51}/3-4$.
In the third row use $(P,\kappa/\rho)$ bounded componentwise by $(1,512)$ below $\kappa=2^{18}$ and by $(9.84,94)$ otherwise.

For space $5450+1.18125bY/(3c)<.997Y$.
The term $\sigma\log(2N_{\rm ctrl})$ of Lemma~\ref{lem:walsh_short_sparse} is at most
$2^{(c+1)\kappa}(1+2^{22}\nu \kappa^2)$ for the original controls and $2^{b\kappa}(1+2^{22}\kappa^2)$ otherwise.
Both are below $2^{.85Y}$ and the controls take at most $2^{65+b\kappa}\kappa^2$ bits.
The cells need at most $2^{48}x/\nu$ bits, proving the stated space bound.
\end{proof}

\begin{lemma}\label{lem:walsh_bounds_below_the_tree_threshold}
For $1\leq k<\operatorname{tow}_4(111)$ the applicable bounds of Theorem~\ref{thm:walsh_bounds_for_all_widths} hold.
\end{lemma}
\begin{proof}
Argue by strong induction on $k$, using ordinary stages up to $Y:=\log k\leq250$.
For $Y>250$ use parts of widths $\lceil k/2^{10}\rceil$ and $k-\lceil k/2^{10}\rceil$.
Use each part to supply the occupied bits for the other.
For $Y<2^{100}$ use exact children throughout.
At widths $x$ of the parts put $y:=\log x$.
For $Y<551$ use Lemma~\ref{lem:walsh_small_last} and for $551\leq Y\leq32768$ use Lemma~\ref{lem:walsh_classes}.
The normalized costs in each part are at most $2^{133.9}$ and $2^{133.24}$ respectively.

For $32768<Y<2^{100}$ use Lemma~\ref{lem:walsh_three_steps}.
By substitution at the five upper endpoints the final logarithmic widths are at most $4400,7390,7390,10300,19000$, respectively.
Finish with rows one, two, three, five and six of Lemma~\ref{lem:walsh_finish}, respectively.
The exponents after multiplication of the three factors by the final bound satisfy
\[
 \begin{aligned}
 \max\{3\cdot16.33+83.2,\ 3\cdot18.1+78.74,\ 3\cdot18.55+76.8\}&<133.24,\\
 \max\{3\cdot18.35+77.8,\ 3\cdot17.42+81\}&<133.27.
 \end{aligned}
\]

For $Y\geq2^{100}$ use Lemma~\ref{lem:walsh_two_rows} with recovery only at the first step.
At each reduction take a child with largest normalized cost to bound the cost of the branch.
After these two reductions we have $y\leq Y/2000$ and $y\leq2048\operatorname{tow}_2(111)$ since $Y<\operatorname{tow}_3(111)$.
If $y>42000$, use Lemma~\ref{lem:walsh_log_row} with $j=\kappa$ the largest multiple of eight satisfying
$\kappa/8+290+144\log(1+89\kappa)\leq y$.
This permits $\kappa\geq2^{18}$ and gives
\[
 y_{\rm next}\leq329+144\log(1+712(y+1))
 \leq329+144(22+2^{111})<2^{119}.
\]
If $\kappa<2^{41}$ then $y_{\rm next}<7390$ since by maximality one may use $89(\kappa+8)\leq89\cdot2^{41}$ in place of $712(y+1)$.
If the new $y$ still exceeds $42000$, take $j$ to be the largest multiple of eight with $j/8+6460\leq y$ and now set $\kappa:=\max\{j,2^{41}\}$.
The preceding $\kappa$ was at least $2^{41}$, so the new one also satisfies $\kappa\leq12800\log Y$ by the width bound after the first two reductions.
Indeed the preceding parameter is at most $12800\log Y$, and $j$ is at most eight times the new logarithmic width, which has not increased.
Now $2^{18}\leq\kappa\leq2^{122}$, so the smaller allowance in Lemma~\ref{lem:walsh_log_row} applies and the next logarithmic width is at most $6460+39<6500$.
Finish exactly by Lemma~\ref{lem:walsh_finish}.
Use the seventh row with zero or one additional step, except that a single step with $\kappa<2^{41}$ uses the second row.
With two additional steps use the fourth row, and both steps have $\kappa\geq2^{41}$.
The product of all multipliers including the finish has logarithm at most
\[
 16.75+15.13+\max\{10.50+78.74,\ 9.37+84.8,\ 2\cdot9.37+76.2\}<126.83 .
\]

The terminal orders are trivial, so $\ell_{\rm ord}\leq k^{.248}$ by Lemma~\ref{lem:walsh_order}.
At the first step $\nu\geq k^{.507}/2^{204}$ and $2^{600}\kappa^4\ell_{\rm ord}/\sqrt\nu\leq k^{-.004}$.
For the exact sum all child widths are strictly smaller than $k$, so the induction hypothesis gives $z_{\rm ex}\leq2^{134}$.
Thus the surcharge after normalization is at most $k^{-.004}(1+z+2^{134})$, at most $.01$ times the first bound.
Each nonterminal node uses less than $k^{.999}$ bits apart from children, since in the smaller-digit steps $5424+187\kappa\leq5424+1496Y/2000$ and $x\leq k^{1/2000}$.
Reserve these bits separately and reuse a single $k/2^{16}$-bit reserve for the exact finishes, which restore all copies.
The total is below $4^9 k^{.999}+k/2^{16}<k/2^{14}$.
For the three reductions in Lemma~\ref{lem:walsh_three_steps} the corresponding space is at most $7k/2^{40}+k/2^{16}<k/2^{14}$, reusing the reserve for the exact finishes.

In all cases each reduction multiplier is at least $2^{9}$.
Hence the added units cost a factor at most $(1-2^{-9})^{-1}$.
For every split the reserve is below $k/2^{14}$.
This also holds in the range of Lemma~\ref{lem:walsh_small_last} by its bound of $x/2^{20}$, and in the range of Lemma~\ref{lem:walsh_classes} by its bound of $k/2^{16}$.
The smaller part supplies at least $k/2^{10}$ bits, so the splitting and padding factor is at most
\[
 (1+\sqrt{2^{-10}+1/k})(1+2^{-k/2^{14}})<2^{.05}.
\]
For $551\leq Y<2^{34}$ the bound is $2^{133.24+.05}/(1-2^{-9})<2^{133.31}$.
The uniform and large-width bounds follow from
\[
 \frac{2^{133.9+.05}}{1-2^{-9}}<2^{134},\qquad
 \frac{1.01\cdot2^{126.83+.05}}{1-2^{-9}}<2^{127}.
\]
\end{proof}

\section{Products of cyclic groups of small exponent}\label{sec:four_mixed}

\subsection{The weighted coefficient}

\begin{theorem}\label{thm:weighted_transforms_for_small_exponent_cyclic_products}
Take $m\geq \operatorname{tow}_6(256)$ and $\varpi:=2^e\leq\mathcal L_3(m)/256$, with $e\geq1$.
For a product of cyclic groups of orders dividing $\varpi$ and total width $m$, the Fourier transform and its inverse each have cost per entry at most $2^{130.75}\sqrt m$ in the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}.
\end{theorem}
\begin{proof}
Take $H_W:=2^{600}$ by Theorem~\ref{thm:walsh_bounds_for_all_widths}.
In Lemma~\ref{lem:four_tree} the terminal widths satisfy $u\geq \operatorname{tow}_3(256)$ and $\varpi\leq u^{1/4}$.
Theorem~\ref{thm:terminal_bounds_for_walsh_and_cyclic_transforms}(b) therefore gives $Z_*:=2^{62.54}$.
Including one unit in the normalized cost for inverse scaling, since $\varpi\leq\sqrt m$, gives
\[
 2^{68.17}(1+2^{62.54})+1+1\leq2^{130.75},
\]
where $68.17+62.54=130.71$.
The reflection is a permutation of the outputs.
\end{proof}

\subsection{Short transforms by binary stages}

\begin{lemma}\label{lem:cyclic_transforms_by_binary_stages}
For a product of cyclic groups of orders dividing $\varpi=2^e$ with $e\geq1$, let $v\geq1$ denote the logarithm of its order.
If $\Psi(v)\leq B$, either direction of its Fourier transform has cost per entry at most
\[
 10(1+\log \varpi)(\varpi+B\sqrt v)
\]
in the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}.
\end{lemma}
\begin{proof}
On an axis of length $2b$ write an input index as $2j+\epsilon$ and an output index as $k+bf$, with $0\leq j,k<b$ and $\epsilon,f\in\{0,1\}$.
For a primitive root $\omega$ of order $2b$ we have
\[
 \omega^{(2j+\epsilon)(k+bf)}
 =(\omega^2)^{jk}\omega^{\epsilon k}(-1)^{\epsilon f}.
\]
Thus two length-$b$ transforms are followed by a diagonal scaling and a one-bit Walsh transform.
Recursively synchronize these stages across all axes, using identity operations on shorter axes where needed.
Each of at most $e$ stages uses one weighted permutation and a Walsh transform on at most $v$ bits.
The former costs at most $\varpi$ per entry.
The latter costs at most $B\sqrt v$ by the definition of $\Psi$ over the rationals in Theorem~\ref{thm:triangular_sparse_matrix_cost}.
The same factorization applies to the inverse roots, with one additional rational normalization, which proves the estimate.
\end{proof}

\subsection{Markers and the separation of the erased rows}

\begin{lemma}\label{lem:mixed_partial_markers}
Use $s\geq2^{32768}$ an integer, $\kappa:=19s$, $w:=21s$ and the one-bit markers of Lemma~\ref{lem:packing_row_corrections}.
Use only the first $R_0:=\lceil2^{-1024}s\rceil$ rows of each slot for compression and expansion, and take all marker fractions on these rows.
Put $e:=\lceil.0001s\rceil$.
A family of $2^{w+e}$ paths with $4e$-bit tags admits a choice of one path on each of at least $.999$ of the marker sources.
Each chosen path acts there and is the unique path of its tag reaching its target.
The chosen sources have fractions of ones between $.4999$ and $.5001$ in every slot.
For every marker string with fractions between $.4998$ and $.5002$, and every set $S$ of $s+1$ slots, at most $2^{1.014s}$ paths have the selected bits outside $S$ all zero, and the same bound holds with all one.
For every interval of $n$ consecutive slots there are at most $2^{n+.14s}$ distinct restrictions of the paths to that interval.
\end{lemma}
\begin{proof}
Partition the slots into $512$ consecutive parts of nearly equal lengths.
For a part of length $l$ sample a list of $2^{l+e}$ independent uniform local paths, using independent lists in different parts.
A global path picks one entry independently and uniformly from each list.
Sample $2^{w+e}$ such paths independently given the lists, with fresh independent uniform tags.
An interval meets parts of total length at most $n+2\lceil w/512\rceil$.
The asserted restriction count follows from $2\lceil w/512\rceil+512e\leq.14s$.

For a pair of paths let $U$ count their agreements.
Their two choices in a part coincide as list indices with probability $2^{-l-e}$ and otherwise give independent uniform paths there.
Hence
\[
 \E[2^U]\leq\prod_{\rm parts}((1+1/R_0)^l+2^{-e})
 \leq\exp(w/R_0+512\cdot 2^{-e})<2^e.
\]
Conditional on a path acting at a uniform source, the lists and that path retain their original joint distribution since the chance of acting is $\theta:=2^{-w}$ for every path.
For any two fixed paths, given that the first acts, the second can act backwards at that target with probability $2^{-(w-U)}$ over the source, since exactly $w-U$ further bits must be one.
Their tags coincide independently with probability $2^{-4e}$.
Thus, as in Lemma~\ref{lem:matching_paths_with_marker_pairs}, the expected fraction of sources admitting an acting path whose target has a conflict in its own tag is at most
\[
 2^{2(w+e)}\theta^2 2^{-4e}\E[2^U]<.0001 .
\]

For a uniform source let $(1+z_j)/2$ denote the fraction of zeros in slot $j$.
Using Lemma~\ref{lem:marked_paths_for_commuting_involutions} on each slot, except on a fraction at most
$2w\exp(-R_0(.000001)^2/2)<.0001$
we have $|z_j|\leq .000001$ for every $j$.
Fix a source passing this test.
On each part of length $l$ the number of local list entries selecting only zeros has mean
\[
 2^e\prod_{j\text{ in part}}(1+z_j)
 \geq 2^e(1-.000001)^w>2^{e/2}>2^{100}.
\]
By the binomial variance bound, except with probability at most $512\cdot10^8 2^{-100}$ all these counts are at least $.9999$ times their means.
A global sample then acts with conditional probability at least
$\theta(.9999)^{512}(1-.000001)^w>2^{-e/2}\theta$.
The chance of no success among the global samples is below $.0001$.

For any balanced test string in the wider interval and any subset of $b$ slots in a part, the count $X$ of entries selecting only zeros there has mean at most $H:=2^{l+e}(.5002)^b\geq2^e$.
Since $\E[2^X]\leq\exp(H)$, the probability of $X>2H$ is at most $\exp(-(2\ln2-1)2^e)$.
The same holds for ones.
Summing over at most $1024\cdot 2^{2\kappa w+w}$ tests costs less than $.0001$.
On good lists a global path passes the prescribed test on $20s-1$ slots with probability at most $2^{512}(.5002)^{20s-1}$.
Thus each global count has conditional mean at most $2^{1.013s}$.
The probability of any count exceeding $2^{1.014s}$ is at most
\[
 2^{2\kappa w+w+1}\exp(2^{1.013s})2^{-2^{1.014s}}<.0001.
\]
Discarding failures costs less than $.001$ in expected fraction by the preceding bounds.
Thus some family gives the claims, choosing one successful path per retained source.
The pair of target and tag determines this path and its source.
\end{proof}

\subsection{Phase lists and the two ends of the packing}

\begin{lemma}\label{lem:mixed_packets}
Use the phase lists of Lemma~\ref{lem:row_phase_list_corrections} with $s\geq2^{32768}$ divisible by $1024$, $\kappa:=19s$, $w:=21s$, $\varpi^2\leq \kappa$ and $\Lambda:=38$ subdivisions.
Suppose the direct polynomial uses odd column multiplicities with total excess at most $2s$.
After correction suppose each error label specifies $s+1$ erased slots in nondecreasing column order, with the remaining factors handled in the middle.
Use the paths and $e$ of Lemma~\ref{lem:mixed_partial_markers}, a digit of size $d':=3^\ell$ and rank $r':=2^\ell$.
Suppose the list and error labels are common to the paths, with at most $2^{-4e-32}(d'/r')^{s+1}$ pairs in total, counting the specified slots in the label.
Each label fixes its slots and columns, and every original control factor is a weighted partial permutation as in Lemma~\ref{lem:row_phase_list_corrections}.

The phase corrections use multiplicities $n_t=6^t$, with at most $s+4\log\varpi+2$ vertices in each retained forest and at most $\kappa$ phases per list.
At either end of the packing, divide the slots into $1\leq J\leq32$ consecutive intervals, possibly empty, chosen separately for each triple of list, error label and prescribed erased set.
For $L$ lists and an interval of length $n$ with $a$ marked slots, put
\[
 I(n,a):=L\min\{2^{w+e},2^{n+.14s}\}
 \binom na\binom{\kappa+a-1}a(d')^a.
\]
Each interval uses at most this many cell indices for the given positions of its ends and value of $a$.
The digit and control operation uses at most $2^{30}(w+1)^{2J}$ sparse operations and no cell changes.
Their degrees and the sizes of the additional signed flip families are bounded by the larger of $\max I(n,a)$ over the intervals used and $2^{1.014s}L_*$, where $L_*$ is the number of triples.
The restrictions and commutations of Lemma~\ref{lem:row_reduction_work_and_space} are preserved.
\end{lemma}
\begin{proof}
For the splitting and multiplicity assertions the bound on the number of labels is unnecessary.
Subdivide each inverse square into $38$ phases as in Lemma~\ref{lem:row_phase_list_corrections}.
At every step split the pruned forest into two, balancing both size and leaf count.

Indeed, let $b$ count vertices and $c\leq s$ count newest parents, the leaves in the pruned forest.
For $b>0$, in the cyclic depth-first order there is an interval of length $\lfloor b/2\rfloor$ containing $\lfloor c/2\rfloor$ leaves.
The mean leaf count lies between $(c-1)/2$ and $c/2$, and sliding by one changes it by at most one.
Assign the other leaves to the complementary interval, taking both lists empty if $b=0$.
Each interval is a union of at most two ordinary intervals, so retaining the ancestors of its leaves costs at most $2\log\varpi$ extra vertices.
The new size is at most $\lceil b/2\rceil+2\log\varpi$.
Thus $s+4\log\varpi+2$ is invariant, since each step adds at most $s$ vertices before splitting.
The number of leaves retained is at most $s/2$.
The number of nonleaves retained is at most $s/2+4\log\varpi+3$.
Indeed $b-c\leq s+4\log\varpi+2$ counts old vertices before splitting, at most $(b-c)/2+1$ of them belong to the chosen interval, and at most $2\log\varpi$ more are needed as ancestors.
Moreover the new list has at most $38(s/2)=\kappa$ phases, the $38$ children of each retained leaf.

The forest is initially empty.
In each retained list preserve the original order, including repeated subdivision labels.
For the correction of a monomial $\alpha$ having child codes $i(\alpha),j(\alpha)$, attach $\theta_{i(\alpha)}\theta'_{j(\alpha)}$ to its direct term.
Pair with $\sum_i\theta_i P_i$ and $\sum_j\theta'_j Q_j$ as in Lemma~\ref{lem:row_phase_list_corrections}.
The pairing for each child selects its own code independently.
Thus each child code has a single signed permutation, even when many monomials have that code.
Two calls to the outer child and four to the inner child give the stated multiplicities.

Write $L_*$ for the number of triples consisting of the list, the error label and its specified slots.
By hypothesis $2^{4e+32}L_*(r')^{s+1}\leq(d')^{s+1}$.
Use disjoint labels for the triples together with the tag of the path.
Use the same encoding for every path by putting the rank indices first in slot order and then the remaining digits in row order.
In the middle retain just the pairs of marker and tag selected by the chosen paths.
Each such pair identifies its path and source, so the full rises into this pair and the full falls from it use only that path.
The label keeps this tag through the middle, independently of the rank and remaining digits.
In particular, if another path acts on the same source, it cannot pass this test. Otherwise it would be the unique path into a retained pair, hence the chosen path of the source obtained by reversing that move.

For compression group the erasures according to their intervals.
Index by a triple, its path and the chosen full digits on the erased rows.
For each group $j$ let $i_j$ specify the list, the interval, the path restricted to it, the selected slots, their column numbers and full digits.
These data determine the entire cell operation for the group.
Write $B_{j,i_j}$ for its cell factors with their marker rises, and $A$ for the digit and control factor with the complementary rises on the path.
All $B$ from different groups commute across indices, since at fixed data frequency the cells are disjoint or a common rise gives zero in both orders.
They commute with all $A$ since these do not act on cells and the other factors only share marker rises.
Attach $\prod_{j=1}^J\theta^{(j)}_{i_j}$ to each $A$, with $J$ fresh signed-flip families.
Starting with the sum of these modified terms, successively take the product $X\circ Y:=(XY+YX)/2$ with
\[
 Y_j:=\sum_{i_j}\theta^{(j)}_{i_j}B_{j,i_j}.
\]
Each pairing selects its own index and removes just its own flip.
The flips on $A$ have no degree cost because the full endpoint, path and triple determine every flip.
For a fixed interval with $a$ erasures there are at most $L\min\{2^{w+e},2^{n+.14s}\}$ choices for the list and the restricted path by Lemma~\ref{lem:mixed_partial_markers}, $\binom na$ choices of slots and $\binom{\kappa+a-1}a$ choices of nondecreasing columns.
The full digits give $(d')^a$ further choices, proving the index bound.
Use one term for each distinct index in $Y_j$, irrespective of the number of occurrences on the other side.
Its cell directions are grouped as in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node}.
For expansion use falls instead of rises and the inverse cell operators.
For counting from the full digits reverse the order of the maps and transpose at fixed data frequency, using rows of $P$ in place of columns of $Q$. This reversal concerns only the count and the diagonal identity.
Implement both directions with the same lower triangular order.

Use Lemma~\ref{lem:interval_digits} below to implement the sum carrying $A$, including its signed flips.
Only this sum is separated according to interval lengths and counts, so each $Y_j$ still uses one term per distinct cell index across all these choices.
Apply the wider balance test of Lemma~\ref{lem:mixed_partial_markers} immediately before and after the complementary rises in $A$.
Both tests preserve the answer on the chosen sources.
Indeed in every expanded order of the pairings, a nonzero product changes at most $J+1$ bits per slot.
Since $(J+1)/R_0<.0001$, the two tests hold even before cancellation of unequal indices.
For expansion reason from the retained outputs by transposition.
This argument concerns the exact maps before inserting the triangular changes.
Use the same retained external addresses for the direct term.
Take a set $S$ of $\lfloor .999\cdot 2^{2\kappa w}\rfloor$ chosen sources.
With $D_1$ full digit strings use $\lceil\log(2^{14}D_1)\rceil$ bits as in Lemma~\ref{lem:marker_assignments_and_ternary_digit_encoding}, fitting complete copies on more than $.9999$ of these addresses.
Thus the retained fraction including digits exceeds $.9989\cdot.9999>.998$.
Use an extra $12$ occupied bits ignored by the construction.
Permute the $4096$ copies of all external addresses into batches of retained addresses, using zeros in unfilled positions and restoring the assignment on output.
At most $\lceil4096/.998\rceil$ batches on a single copy suffice, giving a factor below $1.004$ in volume.

Only the diagonal identity used cancellation of the cell operations.
Even off the diagonal each word preserves data frequencies and contains just one original control factor.
The balance tests are independent of the original controls.
All other factors act only on the auxiliary coordinates at fixed data frequency.
The input and output restrictions at the original factor therefore scale as in Lemma~\ref{lem:row_reduction_work_and_space}.
For commutation with the exact sum, two terms of the same row have zero product by the common subset rise or fall, and distinct rows have disjoint original controls.
These arguments do not require the off-diagonal cell changes to commute with each other.
\end{proof}

\begin{lemma}\label{lem:interval_digits}
In Lemma~\ref{lem:mixed_packets} consider the sum carrying $A$ in compression, including the complementary marker rises and the $J$ signed flips that select the cell factors.
Restrict its two marker endpoints to the wider balance interval.
It admits the stated sparse implementation on the same digit space.
The same holds in the reverse direction with the expansion rank factors.
\end{lemma}
\begin{proof}
Use the label of the triple together with the tag as an integer in a range of size $2^{4e}L_*$.
Keep this integer, the rank indices in slot order and the untouched digits in row order as the common output format.
Separate the sum according to the $J$ interval lengths $n_j$ and the counts $a_j$ of marked slots.
There are at most $(w+1)^{2J}$ choices.
Fix one choice, so all boundaries and tuple lengths are known.

For $j=1,\ldots,J$ put $b_j:=\lfloor(d'/r')^{a_j}\rfloor$.
We have
\[
 \prod_j b_j\geq 2^{-J}(d'/r')^{s+1}\geq2^{4e}L_* .
\]
Write the integer label in these radices, allowing a single value for a radix of one.
In interval $j$ replace the digits by the corresponding label digit, the $a_j$ rank indices and the untouched digits in that interval.
This fits since
\[
 b_j(r')^{a_j}(d')^{2\kappa n_j-a_j}\leq(d')^{2\kappa n_j}.
\]
Assemble the common output format by an injection on valid tuples after the interval operations, setting unused addresses to zero.
This uses only the fixed lengths and counts, independently of the path, since concatenation preserves both orders.

For each interval use a key consisting of the list, the restricted path, the marked slots, their columns and the local label digit.
For a fixed key, the local map applies the columns of $Q$ of Lemma~\ref{lem:fourier_volume_and_sparsity_per_node} on the marked digits and makes the preceding replacement.
It also applies the signed flip $\theta^{(j)}_{i_j}$ of Lemma~\ref{lem:mixed_packets} using the full incoming digits at those slots.
The full digits therefore need not be in the key.
For the reverse construction use $P^{\mathsf T}$ in place of $Q$ and transpose the maps in reverse order.
For fixed list, restricted path, slots and columns, count over all $b_j$ possible label digits.
The full digit endpoint allows at most $b_j(r')^{a_j}\leq(d')^{a_j}$ choices of label and rank indices.
The other endpoint determines the label digit, and allows at most $(d')^{a_j}$ full digit tuples.
Each choice prescribes the flip.
Thus the same count as for the cell indices gives degree at most $I(n_j,a_j)$ in either direction.

Use a fresh family of signed flips indexed by the keys in each interval, on bits disjoint from the cell selection flips and all other families.
Multiply each local term by the fresh flip of its key, once per distinct key.
In a central sum over triples and paths keep the scalar, original control and complementary rises, with the product of all fresh flips specified by that triple and path.
The central sum has degree at most $2^{1.014s}L_*$ in both directions.
Indeed, for a fixed triple the path must select zeros outside the marked set on input or ones there on output.
Apply Lemma~\ref{lem:mixed_partial_markers} at the corresponding balanced endpoint, counting the path even if its original control is undefined.
Each choice prescribes all flips and at most one control edge in either direction.

Pair the central sum successively with the $J$ local sums by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
Apart from the fresh flips being paired, the central factors commute with each local map, and different local maps use disjoint digits and distinct flip families.
Thus each pairing retains precisely the prescribed key, leaving the original cell selection flips in place.
This implements the required sum before pairing with the cells.
Each expanded word contains the original control once and all other maps are independent of that control.
The number of sparse factors per choice of lengths and counts satisfies $c_0=1$, $c_j=2c_{j-1}+2$, so $c_J<3\cdot2^J$.
Even with permutations, projections and summation the claimed count suffices.
All digit maps may be run separately on each complete copy of the tuple space in its binary encoding.
\end{proof}

\begin{lemma}\label{lem:local_paths}
For the direct part in Lemma~\ref{lem:mixed_packets} one may use $F=1$ or $4$ consecutive groups of $w/F$ slots each.
Bisect the groups, retaining the list and monomial index at these splits.
Within a single group of $a$ slots the index acquires at most $2^a$ choices of path before the directions are split.
At most seven local assignments per group suffice, using only $2\kappa/F$ candidate rows per slot, with the same restriction and commutation properties.
\end{lemma}
\begin{proof}
Use $S$ of Lemma~\ref{lem:mixed_packets}.
On each $z\in S$ the direct monomial acts on the rows selected by its chosen path.
Use only complete copies of the digit space at the two ends.
For a fixed list and monomial take each group's product on precisely these rows, leaving the marker $z$ unchanged and giving zero outside $S$.
At fixed data frequency the products for different groups commute even across indices, since the groups use disjoint slots and all preserve $z$.
Thus Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} applies at the indicated splits without recording $z$ or its path.
The same holds for the separate control factor on the original registers.

On a group use the matching in Lemma~\ref{lem:walsh_join} on the first $2\kappa/F$ rows per slot, since $2\kappa/F=(38/21)(w/F)$.
Extend by identities on the other markers.
Partition $S$ into at most seven pieces, injecting each piece into these sources by a permutation of the full marker space.
Work separately on each piece and sum the outputs.
For each $z$ in that piece permute the digit and cell rows in each slot of the group so the prescribed global row goes to the matched local row.
These permutations are independent of the list and monomial.

On this representation use the sum over local paths with one marker rise on every chosen row, including unused slots.
Give unused slots one extra direction for a pure rise, with no cell change.
Restrict to the assigned sources and their matched targets.
The matching isolates exactly one path there.
Undo the row permutations at its target and restore $z$, setting unused outputs to zero.
This realizes the required group on the original rows for all monomials simultaneously.
The internal direction splits have the common rises at any collision as in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node}.
The conjugations and projections preserve data frequencies and act independently of original controls.
Consequently the branch argument at the end of Lemma~\ref{lem:mixed_packets} still holds below the diagonal.
\end{proof}

\subsection{Simultaneous changes on ternary digits}

\begin{lemma}\label{lem:four_biclique}
In Lemma~\ref{lem:digit_construction_for_cyclic_phases} suppose $L$ has exponent dividing a power of two.
Let $\ell=2m+1$ with $m\geq1$ and retain the $3^\ell$ digits and rank $2^\ell$ of the erasure.
One can use just
\[
 r_\ell:=3(3^m-1)+2\cdot3^m
\]
cells per row.
More precisely there are integral vectors $p_v$ of length $r_\ell$, indexed by digits, and a skew matrix $B$ modulo the exponent, such that the shifts in $\mathcal S_v$ and $D_{uv}$ have directions $p_v$ and $p_v-p_u$ respectively, and the corresponding characters use the same directions against $B$.
Split the coordinates into layers, one per pair and one for the last singleton.
For $1\leq j\leq m$ and $j=m+1$ respectively put
\[
 (r_{\ell,j},D_{\ell,j}):=
 \begin{cases}
 (6\cdot3^{j-1},26)& j\leq m,\\
 (2\cdot3^m,20)&j=m+1 .
 \end{cases}
\]
Thus $B$ is a direct sum of blocks $B_j$ on $r_{\ell,j}$ cells.
In layer $j$ the directions of direct edges, including the zero direction of a pure rise, have rational vectors $m_d$ with a symmetric bilinear form $G$ on $D_{\ell,j}-2$ coordinates such that
\[
 G(m_d,m_d)=1,\qquad G(m_d,m_{d'})\ne0\ \Longrightarrow\ d_j^{\mathsf T}B_jd'_j=0 .
\]
The vector may depend on the edge, and both $m_d$ and $G(m_d,\cdot)$ have at most four nonzero coordinates.
\end{lemma}
\begin{proof}
Orient the ternary digits so the direct edges are $v\to u$ with $u-v$ a nonzero binary string modulo three.
Read the coordinates as $m$ consecutive pairs followed by one singleton.
The color of a block is the sum of its coordinates modulo three.
Write $\epsilon$ for the function taking values $0,1,-1$ on $0,1,2$ respectively.
For a local difference $w$ use the alternating function
\[
 b(w):=\frac{2\epsilon(w_1)+2\epsilon(w_2)+\epsilon(w_1+w_2)}3
\]
on a pair and $b(w):=\epsilon(w)$ on the singleton.
Division by three is taken modulo the power of two.
On a pair the values at $(1,0),(0,1),(1,1)$ are all one, and the function vanishes on every difference of color zero.

Define $\mathcal K_{uv}$ by adding the local values $b(u_j-v_j)$ over blocks $j$ for which the two strings of preceding colors agree, using $u_j,v_j$ for the respective blocks.
Only the first block of different colors can contribute.
In particular the value is zero on identical color strings, and on a direct edge it is one because the first changed block has nonzero color difference.

To realize this form put
\[
 h(0):=(1,0)^{\mathsf T},\qquad h(1):=(0,1)^{\mathsf T},\qquad
 h(2):=(-1,-1)^{\mathsf T},\qquad
 J:=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Then $h(c)^{\mathsf T}Jh(c')=\epsilon(c-c')$.
For pair $j$ take six coordinates for each of the $3^{j-1}$ possible earlier color strings.
In $p_v$ put the vectors $h$ of the first digit, second digit and color at the actual earlier string and zeros at the other strings.
On those six coordinates use the diagonal blocks $2J/3,2J/3,J/3$ in $B$.
For the singleton take two coordinates for each of the $3^m$ earlier strings, inserting its $h$ in the same way and using $J$.
This uses $6\sum_{j=0}^{m-1}3^j+2\cdot3^m=r_\ell$ coordinates and gives $\mathcal K_{uv}=p_u^{\mathsf T}Bp_v$.

Now use
\[
 \mathcal S_v e_z:=\psi(\lambda,p_v^{\mathsf T}Bz)e_{z+p_v \mu}.
\]
For an edge $v\to u$ put $d:=p_v-p_u$.
The extra factor in $\mathcal S_u^{-1}\mathcal S_v$ is $\psi(\lambda,-p_u^{\mathsf T}Bp_v \mu)=\upsilon^{-1}$.
Consequently
\[
 D_{uv}e_z=\upsilon\mathcal S_u^{-1}\mathcal S_v e_z
 =\psi(\lambda,d^{\mathsf T}Bz)e_{z+d\mu}.
\]
As $B$ is alternating, the characters are invariant along the displayed shifts.
Both $p_v$ and $d$ have a coordinate equal to $\pm1$, for $d$ by the first changed block and the three possible differences of distinct $h$ vectors up to sign.
Thus each direction extends to an integral basis of determinant $\pm1$.
For any fixed difference the edges form a matching between the source and target copies of the digits.
With these copies distinguished by the marker before and after a rise, one can use the same basis containing the edge direction at both endpoints.
There is no conflict since a marked endpoint determines its incident edge.
The same observation applies to a matching with the original directions $e_v-e_u$.
The one-coordinate changes and the middle identity $\mathcal S_u D_{uv}\mathcal S_v^{-1}=\upsilon I$ hold as in Lemma~\ref{lem:digit_construction_for_cyclic_phases}.
The erasure still uses the same scalar rank factorization conjugated by the $\mathcal S_v$, so all digit counts are unchanged.

Fix a layer $j$ and write $\alpha,\beta$ for the preceding color strings of $v,u$.
Identify earlier color strings with distinct integers.
For $\alpha\ne\beta$ record the two local colors at these strings.
When they are equal use one unit vector per color.
For two distinct colors take a separate four-dimensional space for each unordered pair of colors, with the two colors in increasing order.
Let $x,y$ be the prefixes at the first and second color, respectively.
Take
\[
 m(x,y):=\frac{(1,x,y,xy)}{x-y},\qquad
 G(v,w):=v_1w_1+v_2w_2-v_0w_3-v_3w_0
\]
with coordinates numbered from zero.
Then
\[
 G(m(x,y),m(x',y'))=\frac{(x-y')(x'-y)}{(x-y)(x'-y')}.
\]
This is one on the diagonal.
A nonzero pairing forces equal colors at every common prefix, so the local alternating pairing vanishes there by the formula for $b$.
Different spaces are mutually orthogonal, with the ordinary dot product on the unit vectors.
This uses $3+3\cdot4=15$ coordinates.
For a zero direction one may use any fixed unit vector from the first three.

For equal prefixes and a changed local pair take nine classes indexed by $(a,b)\in\mathbb F_3^2$.
Group the three local changes
\[
 (a,b)\to(a+1,b+1),\qquad
 (a,b-1)\to(a+1,b-1),\qquad
 (a-1,b)\to(a-1,b+1).
\]
Each allowable change occurs once.
Different prefixes use disjoint coordinates.
At the same prefix the nonzero differences in the first $h$ block coincide, and likewise in the second.
In the color block they are $h(a+b)-h(a+b-1)$ or its negative.
Thus all three pairings vanish by alternation.
At the singleton use three classes according to its source, giving identical directions at a common prefix.
For these classes with equal prefixes use additional mutually orthogonal unit vectors, one per class, orthogonal also to the first fifteen coordinates.
Thus there are $24$ or $18$ coordinates, with both sparsity assertions immediate from the displayed form.
\end{proof}

\begin{lemma}\label{lem:paired_shifts}
Use the layers of Lemma~\ref{lem:four_biclique}.
In each slot provide rows separately in each layer $j$, each row carrying $r_{\ell,j}$ cells and a marker with $D_{\ell,j}$ states.
Each first-layer row also carries a full ternary digit of length $\ell$.
Select one row per layer of an active slot.
A direct digit transition on their concatenated cells with all selected markers moving from $0$ to $1$ is a sum over at most $6^\ell$ labels of products of two factors.
A pure marker rise is also allowed within this count.
The first factors shift cells and move digits, and the second factors apply characters without moving digits.
Every first factor commutes with every second factor at fixed data frequency, including across lists, row selections and labels.

For a sum of products with at most one such transition per slot in each product, one signed pairing suffices after indexing by one label per active slot.
It uses at most four Fourier changes on the cells of the entire array.
With $n$ slots, $l:=(\ell+1)/2$ layers and $N$ extended indices, each of the four factor sums in the two orders uses at most ten sparse calls of degree at most $N4^{n\lceil l/3\rceil}$ and at most two further families of signed flips of size at most $N$ each.
This includes prescribed weighted partial permutations on separate registers counted in the indices.
\end{lemma}
\begin{proof}
Use the edge $v\to u$ itself as label or a separate label for a pure rise.
There are $3^\ell(2^\ell-1)+1\leq6^\ell$ choices.
Write $d:=p_v-p_u$ or $d:=0$ for a pure rise.
On a selected row use the marker space with distinguished basis vectors $e_0,e_1$ and intermediate space of dimension $D_{\ell,j}-2$.
Use in both factors the same linear map
\[
 M_d e_0:=m_d,\qquad M_d v:=G(m_d,v)e_1\quad(v\text{ intermediate}),\qquad M_d e_1:=0
\]
from Lemma~\ref{lem:four_biclique}.
Leave all unselected rows unchanged.

For column values $\lambda,\mu$ and selected cells $z_j$, the first factor shifts every $z_j$ by $d_j\mu$.
For an edge it also maps digit $v$ to $u$, killing all other digits, and includes the edge scalar.
A pure rise leaves the digit unchanged.
The second factor has no digit test and multiplies by
\[
 \prod_j\psi(\lambda,d_j^{\mathsf T}B_j z_j).
\]
Consider a first and a second factor with possibly different choices.
On a common row both orders of marker multiplication give $G(m_d,m_{d'})e_1 e_0^{\mathsf T}$ by symmetry.
If this is nonzero the character is invariant under the other shift by Lemma~\ref{lem:four_biclique}, even for unrelated $\lambda,\mu'$.
All other row operations are on disjoint registers.
With identical choices the product moves every selected marker from $0$ to $1$ and implements precisely the desired labeled term by the direct sum formula for $B$.

Put inherited factors and any remaining scalar on the first side.
Apply Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} once to the extended indices.
The character side already gives data translations in ordinary coordinates.
Changing all cells on the shift side turns the shifts into characters of $\mu$, hence again data translations.
Inside the resulting sparse sum partition the layers into three sets of at most $\lceil l/3\rceil$ layers each.
At each index put the marker maps of the respective sets in three factors and include all other operations, including the flip just used, in the last factor.
Different factors at arbitrary indices commute since the sets of marker rows are disjoint and all other actions are on separate coordinates.
For a sum $\sum_i A_iB_iC_i$ of this form separate $A_i$ by pairing $\sum_i\theta_i A_i$ with $\sum_i\theta_i B_iC_i$ in Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
In the second sum separate $B_i$ in the same way with fresh flips, keeping $\theta_i$ with $C_i$.
This costs at most $2+2(2+2)=10$ sparse calls, all inside the same basis.
In each call every index involves at most $n\lceil l/3\rceil$ marker maps, each of row and column degree at most four.
Expand them as weighted partial permutations by grouping the at most four entries of $m_d$ and of its functional in corresponding pairs, padding by zeros.
All other operations are weighted partial permutations for fixed indices.
This proves the claimed degree and flip bounds.
Each of the two orders uses one change and its inverse.
Every word preserves data frequencies and contains the inherited action exactly once.
\end{proof}

\subsection{Odd prefixes and the encoding of erasures}

\begin{lemma}\label{lem:mixed_odd_prefix}
For $\kappa:=19s$, $w:=21s$ and $s\geq2^{22}$ an integer, the polynomial in Lemma~\ref{lem:packing_row_corrections} can be chosen with at most $2^{7.73s}$ indexed monomials.
After the phase corrections of Lemma~\ref{lem:row_phase_list_corrections}, the error for a fixed list and path admits at most $2^{6.77s}$ labels before the digit indices.
Each label specifies $s+1$ erased slots and their columns.
The middle of the packing still takes at most ten Fourier changes of width $u_t$ and $2w+20$ sparse operations.
\end{lemma}
\begin{proof}
Let $\mu_u$ be the multilinear majority on $u$ signs for odd $u$.
On a block of $2i+1$ rows of one column put
\[
 \Delta_0:=\mu_1,\qquad
 \Delta_i:=\mu_{2i+1}-\mu_{2i-1}\quad(i\geq1),
\]
where the second majority uses the initial $2i-1$ rows.
Sum over $i_1+\cdots+i_\kappa\leq s$ with $i_j\geq0$, placing blocks of lengths $2i_j+1$ consecutively in column order and multiplying their differences.
Unused final rows contribute one.
Each difference has only odd monomials and at most $4^i$ of them.
For $0<x<1/4$ the count is at most $x^{-s}(1-4x)^{-\kappa}$, which is less than $2^{7.73s}$ at $x=1/80$.
For each such monomial the sum of the excess multiplicities divided by two is at most $\sum_j i_j\leq s$.
Thus its inverse squares can be corrected as before.

After extracting the corrected phase product the entries are $1-\mathcal R$.
In a block of index $i>0$ the expansion of $\Delta_i$ in these erasures has no terms of degree below $i$.
Indeed if fewer than $i$ entries equal $-1$ and the rest equal one, both majorities give one.
Setting the corresponding erasures equal to two and the others to zero proves the assertion by multilinearity and successive differences.
For a fixed column the sum through index $h$ telescopes to $\mu_{2h+1}$.
After substitution this agrees with one through degree $h$, by the same argument.
Induct on the number of columns with budget $h$ in place of $s$.
For first index $i\leq h$ the remaining polynomial agrees with one through degree $h-i$ by induction on the later rows, with the empty product equal to one.
Multiplying by the first difference makes the discarded error have degree at least $h+1$.
Telescoping the first column now proves agreement through degree $h$, in particular for $h=s$.

For each fixed tuple of block indices, expand in column order.
If $e_j$ erasures occur in the selected monomial of block $j$, we have $e_j\geq i_j$.
Stop at the first column $b$ for which
\[
 \sum_{j\leq b}e_j+\sum_{j>b}i_j\geq s+1.
\]
The left side starts at most $s$ before any expansion and is nondecreasing.
The terms never stopped are precisely those of degree at most $s$ and sum to one.
After restoring the common phase product subtract the stopped terms.

Mark all erasures before $b$, exactly $i_j$ in each later block, and as many of the first erasures in block $b$ as are still needed to mark $s+1$.
At $b$ the required number is between $i_b+1$ and $e_b$ by the first crossing rule.
In a later block with $i=i_j\leq3$ group the monomials of $\Delta_i$ by their first $i$ erasures.
For $i>0$ these lie in the first $2i$ positions.
Indeed terms of degree greater than $i$ have this property, and the degree-$i$ terms come only from the shorter majority on $2i-1$ positions.
The case $i=0$ leaves the whole singleton $1-\mathcal R$.
Thus there are at most $\binom{2i}i$ choices.
For $i>3$ record the full monomial and mark the first $i$ erasures.

Record $b$ and all block choices, charging weight $e_j$ before $b$ and $i_j$ from $b$ onward, hence total weight at most $s$.
Before $b$ the choice count for weight $e\geq1$ is at most
\[
 \binom{2e-1}e+\sum_{i=0}^{e-1}\binom{2i+1}e .
\]
The first summand uses the shorter majority at $i=e$.
The counts are at most $2,6,21$ for $e=1,2,3$ and at most $2\cdot4^e$ thereafter by summing the binomial coefficients over all upper arguments through $2e-1$.
These bounds also cover the later blocks.
Weight zero has one choice off $b$, and block $b$ has at most $2\cdot4^{i_b}$ choices including its full monomial.
For $x:=1/42$ the number of labels is therefore at most
\[
 \kappa x^{-s}\frac{2}{1-4x}
 (1+2x+6x^2+21x^3+\frac{2(4x)^4}{1-4x})^{\kappa-1}<2^{6.77s}.
\]

For a fixed label, outside the marked slots the remaining factors are single erasures or polynomials on disjoint blocks of at most four unmarked rows.
For each grouped block take the polynomial left after factoring out its marked erasures.
In the middle, between the same two simultaneous controlled cell operations of Lemma~\ref{lem:packing_row_corrections}, substitute $PQ$ for each erasure on the unmarked rows.
This works by conjugation, since the identity on an unused row is preserved.
Apply one scalar digit matrix per block of at most four rows and the single erasures separately.
Each has degree at most $3^{4\ell}$.
This still uses at most four changes in addition to the six for the phase product.
All expansions use distinct rows in each product, so the multilinear identities apply to these operators.
\end{proof}

\subsection{Three choices of the digit length}

\begin{lemma}\label{lem:mixed_lengths}
For $Q\geq 2^{18}$ there is a positive integer $u$ with $93.5\leq Q/\rho\leq94$ for $\rho:=\sqrt u$.
On $u$ commuting involutions the construction of Lemma~\ref{lem:shortening_products_of_commuting_involutions} uses at most $2^{10}u$ control bits and $2^{22}u^2$ additions.
Each addition converted to an involution has at most $2^Q$ terms of length at most $Q$, hence at most $2^{2Q}$ terms after private transitions.
Away from the two global ends, the marked fractions satisfy
\[
 \sum_x \mu_x^{1/3}<.068,\qquad \sum_x \mu_x<4\cdot10^{-6}.
\]
\end{lemma}
\begin{proof}
Put $K:=2^{14}$ and $B:=32K$.
If $Q\geq2^{24}$ choose $i$ so that
\[
 256\leq (Q/93.5)^2/(15B^{i-1})<256 B.
\]
Take $L$ to be the floor of the middle expression and $u:=15LB^{i-1}$.
Thus $i\geq2$, $\rho>10^5$ and $Q/\rho\leq93.5\sqrt{257/256}<94$.
If $2^{18}\leq Q<2^{24}$ instead take
\[
 i:=1,\qquad L:=\lfloor (Q/93.5)^2/15\rfloor,\qquad u:=15L.
\]
Then $L>500000$, $\rho>2800$ and $93.5\leq Q/\rho\leq93.5\sqrt{1+1/L}<94$.

Use the three lists of Lemma~\ref{lem:marked_paths_for_commuting_involutions} on the whole input grouped into blocks of $15$ instructions.
At each of the next $i-1$ levels split a list into $32$ parts and in each part group into blocks of $K$ for the three lists.
There are $3\cdot96^{j-1}$ lists at depth $1\leq j\leq i$, each of length $u/(15B^{j-1})$.
For the chronological expansion of the last lists, insert intermediate nodes as follows.
A list of $n>1024$ instructions is divided into $32$ consecutive pieces of nearly equal lengths.
Repeat until $32\leq n\leq1024$, then take individual instructions.
This subdivision only records intervals and applies also to the $K$ children of any expanded instruction.
At the last expansion take all $15$ basic children directly.

The number of grouping bits is below $(u/15)\sum_{j\geq0}(96/B)^j<u$.
The tree has $3^iu$ basic leaves and every internal node has at least two children, so the entry and exit positions number at most $4\cdot3^iu<2^{12}u^2$.
This gives the control and addition bounds as in Lemma~\ref{lem:explicit_cost_of_involution_shortening}, also allowing $17$ array bits.
For depth $j$ put
\[
 n_1:=3,\qquad n_j:=288\cdot1024^{j-2}\quad(j\geq2),\qquad
 t_1:=2.8,\quad t_2:=4.1,\quad t_j:=3.35\sqrt j\quad(j\geq3).
\]
There are at most $n_j$ nodes at depth $j$.
Mark both ends of each such node using its inherited sets and those of its parent as in Lemma~\ref{lem:power_of_eight_shortening}, at deviation $t_j\sqrt{|T'|}$ on each nonempty tested set $T'$.
The two claims on fractions follow for $b=1/3,1$ from
\[
 \sum_x \mu_x^b\leq
 \sum_{j\geq1}2n_j(4j\exp(-2t_j^2))^b,
\]
using the geometric majorant from $j=3$ with ratio $1024(4/3)^b\exp(-2b\cdot3.35^2)$.

For a segment without an internal mark, let $H_l$ count the rises at level $l$.
At depth $j\geq l$ the inherited level-$l$ set has size at most
$u/(15B^{l-1}31^{j-l})$.
Indeed each grouping splits these sets into $32$ parts, and each inserted subdivision reduces them by a factor at least $31$, since $\lceil n/32\rceil\leq n/31$ for $n>1024$.
The last basic children inherit no bits.

First count level one.
In a top list entirely internal to the segment the two tests bound rises by $2t_1 \rho/\sqrt{15}$.
For a list meeting a segment end descend along the boundary as in Lemma~\ref{lem:power_of_eight_shortening}.
In a depth-$j$ interval containing just one end, the complete children between that end and the opposite boundary contribute at most
\[
 (t_j+t_{j+1})\frac{\rho}{\sqrt{15}}(.18)^{j-1}.
\]
Indeed use the test at the opposite end of the parent, strictly internal to the segment, and the parent test at the nearer end of the first complete child counted from the segment end.
The inherited bits only rise and $1/\sqrt{31}<.18$.
If the interval contains both ends, the two parent tests on the complete children cost at most twice this bound.
There are at most two boundary intervals at any depth and at most two exceptional entry rises at any given level.
If both ends are in one top list no other top list contributes, and one boundary chain costs more in this estimate than one complete list.
Consequently the maximum is bounded by one complete list and two chains, giving
\[
 H_1\leq 2+\frac \rho{\sqrt{15}}
 (2t_1+2\sum_{j\geq1}(.18)^{j-1}(t_j+t_{j+1}))<6.2\rho.
\]
The tail from $j=3$ has ratio at most $.18\sqrt{4/3}$, and the estimate includes $2/\rho\leq2/2800$ after division by $\rho$.

When $i=1$ all nonbasic instructions are on this single level.
There are at most $3L$ of them, with $3L/\rho=\rho/5<36000$.
As in Lemma~\ref{lem:terminal_lengths}, record the positions of the rises, since the other choices are stays.
The number of records is at most
\[
 \sum_{k=0}^{\lfloor6.2\rho\rfloor}\binom{3L}k
 \leq(36000\exp(1)/6.2)^{6.2\rho}<2^{87\rho},
\]
by evaluating at $6.2/36000$.
There are at most $15(H_1+1)<93.5\rho$ basic instructions, including a possible open expansion.
The two endpoint positions, termination and signed identity take at most $2(12+4\log\rho)+2<.5\rho$ more bits.
This proves both bounds also after counting one private transition bit per basic instruction.
Henceforth $i\geq2$.

For $l\geq2$ count all complete lists at depth $l$ and allow both boundary chains in addition, using $2t_{j+1}$ for each depth-$j$ parent.
With $c_0:=96/\sqrt B$ and $d_0:=1/\sqrt B$ this gives
\[
 \begin{aligned}
 \sum_{l=2}^i H_l
 &\leq 2i+\frac \rho{\sqrt{15}}
 \sum_{l\geq2}(6c_0^{l-1}t_l+
 4d_0^{l-1}\sum_{h\geq0}(.18)^h t_{l+h+1})\\
 &\leq 2i+\frac \rho{\sqrt{15}}
 (6c_0t_2+\frac{6c_0^2t_3}{1-c_0\sqrt{4/3}}
 +\frac{4d_0t_3}{(1-d_0\sqrt{4/3})(1-.18\sqrt{4/3})})<1.06\rho,
 \end{aligned}
\]
since $2i+1<.001\rho$.

There are at most $15(H_1+1)<Q$ basic instructions, allowing for one open expansion.
As in Lemma~\ref{lem:walsh_lengths} the binary choices occur at the roots, the children of higher rises or those of open ancestors.
The number of roots divided by $\rho$ is
$3c_0^{i-1}\sqrt{L/15}\leq3c_0\sqrt{256B/15}<1200$.
Thus at most $(1200+1.061K)\rho<18600\rho$ choices occur.
The positions of at most $7.26\rho$ rises specify all of them, since other choices are stays.
Taking $a:=\lceil18600\rho\rceil$ and $b:=\lfloor7.26\rho\rfloor$, the number of patterns is at most
$(\exp(1)a/b)^b<2^{93\rho}$ by the binomial bound.
The two endpoints, termination and signed identity use at most $2(12+4\log \rho)+2<.5\rho$ further bits.
This yields the term bounds including the private transitions.
\end{proof}

\begin{lemma}\label{lem:phase_lengths}
In the mixed application of Lemma~\ref{lem:row_widths_for_cyclic_products} let $Q\geq2^{13000}$.
One can use $u=\rho^2$ blocks per row with $\rho$ real and $u$ integral, with either of the following bounds on $Q/\rho$ and the phase count per term.
\[
 \begin{array}{c|cc}
 &Q/\rho&\text{Phase bound }L_0\\ \hline
 1&4.73\leq Q/\rho\leq4.74&20Q\\
 2&8.47\leq Q/\rho\leq8.48&6.26Q
 \end{array}
\]
There is a shortening schedule with at most $2^{10}u$ control bits and $2^{22}u^2$ additions per row, as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
Each addition converted into an involution uses at most $2^Q$ weighted partial permutations, each times a product of at most $L_0$ phases from the block lists or their inverses.
This count includes the signs of the phases and needs no further private bits.
The two internal positions of the first level have marked fractions below $.000002$ each.
For the remaining internal positions we have $\sum \mu_x<10^{-10}$ and $\sum \mu_x^{1/3}<.051$.
\end{lemma}
\begin{proof}
We first analyze an auxiliary schedule with $64$ blocks in each set.
Put $K:=2^{15}$ and $B:=64K$.
Choose $i$ so that
\[
 4096\leq (Q/9.94)^2/(64B^{i-1})<4096 B.
\]
Take the floor $L$ of the middle expression and $u:=64LB^{i-1}$.
Thus $i>1000$ and $9.94\leq Q/\rho\leq9.94\sqrt{4097/4096}<9.942$.

Take the phase multipliers of Lemma~\ref{lem:row_widths_for_cyclic_products} before adjoining any private bits.
Group the blocks in sets of $64$ and let $W$ denote the product of the multipliers of a set.
These are commuting invertible operators acting on disjoint data.
With one bit per set use the notation of Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
Although $W$ need not be an involution, both $\mathcal B(W)$ and $\mathcal B(W^{-1})$ are involutions and
\[
 \mathcal B(W)\mathcal S \mathcal B(W^{-1})\mathcal S \mathcal B(W)
 =\begin{pmatrix}0&W^{-1}\\W&0\end{pmatrix}.
\]
Use three lists, the middle one with inverses, with just the two intervening flips on all set bits.
The complete product is an involution, as required for the restored additions of Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
After this product flip each set bit.
The two diagonal actions are then $W,W^{-1}$.
Reflect the second halves of all blocks of the set before and after on the bit-one slice as in Lemma~\ref{lem:row_widths_for_cyclic_products}.
These reflections enter only the outer permutations.
In particular on a path the list position alone determines the sign of every phase.

Put $n:=u/64$ and $t_0:=.04$.
Write $J$ for projection onto the band of set weights within $t_0\sqrt n$ of $n/2$.
At the global ends take a projection $P$ onto exactly $1/16$ of all set strings, chosen within this band and closed under complementation.
There are enough by the central mass and ratio bounds of Lemma~\ref{lem:parallel_pass}.
Indeed for the even integer $n>2^{100}$ their fraction is at least
\[
 2(.04-1/\sqrt n)\cdot.7978(1-2\cdot.0401^2)>1/16.
\]
Encode these strings by $n-4$ bits.
Both the complete product $\Omega$ and the final flip preserve this set because they complement the set bits.
Thus the restricted product is still an involution and the same endpoint reflections give the required action.

Insert $J$ just after the first complete list, before the first flip.
To justify this let $B_1$ denote the product on that first list, so $B_1^2=I$.
It only raises set weight or leaves it unchanged, whence $P B_1(I-J)B_1P=0$.
Consequently the product after the insertion and endpoint restrictions is
\[
 P\Omega B_1 J B_1P=\Omega P B_1 J B_1P=\Omega P .
\]
The first list therefore starts and ends within the band, the second starts there, and the third ends there.
Discard every address outside the band in the first list, every address below the band in the second, and every address above it in the third.
These discards lose no further contributing path, since set weight never decreases within a list.
Each discard just restricts a partial permutation.
The internal positions still use all labels before these tests, so their marked fractions in units of one global array are at most sixteen times their original fractions.

For each of the next $i-1$ levels divide a list into $64$ parts and in each part apply the usual three-list rule with blocks of $K$.
Within each parent perform all $64$ first lists in succession, then all second lists, then all third lists.
Call each run of $64$ lists a pass.
Flip together between passes and at the end.
Different parts commute since their instructions and new bits are disjoint.
There are $n_j:=3\cdot192^{j-1}$ lists at depth $1\leq j\leq i$, of length $u/(64B^{j-1})$.
Expand the last lists into individual nested instructions and then expand each instruction as in Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
For depths $j=i+1+h$, $0\leq h\leq i$, the node count is at most $3\cdot192^{i-1}LK^h\leq n_j:=2^{40}2^{14j}$.
The total control and position bounds of Lemma~\ref{lem:mixed_lengths} still hold.
Indeed the grouping bits number at most $(u/64)\sum_{j\geq0}(192/B)^j<u$ and there are at most $4\cdot3^iu<2^{12}u^2$ positions, counting both ends of nodes.
This leaves room for $17$ array bits and the same number of restoration sweeps.

Put
\[
 t_1:=2.7,\qquad t_2:=4,\qquad
 t_j:=3.5\sqrt j\ (3\leq j\leq i),\qquad
 t_j:=4\sqrt j\ (j>i).
\]
Between consecutive top lists mark just before the flip when the number of ones on the set bits exceeds half by more than $t_1\rho/8$.
Thus if unmarked the number just after the flip is at least half minus $t_1\rho/8$.
At depths $j\geq2$ test both ends of a node on its inherited sets and those of its parent at deviation $t_j\sqrt{|T'|}$ for each nonempty tested set $T'$.
For $2\leq j\leq i$ replace the test on the level-$j$ bits of the node by a test on their union over its pass, with the same $t_j$ and the union size.
Tests on the parent's sets still use the parent's own bits.
Keep separate positions at the ends of consecutive nodes.

For the tests at depths one and two, every set has even size $n>2^{100}$ by the choice of $i$.
At deviation $a\sqrt n$ with $a=t_1$ or $t_2$ a one-sided tail has probability at most
\[
 .21\exp(-2a^2)/a.
\]
Indeed the central mass is at most $.80/\sqrt n$ by Lemma~\ref{lem:parallel_pass}, whose binomial estimate is independent of this schedule.
At distance $j$ the ratio to this mass is at most $\exp(-2j^2/(n+1))$ by multiplying the consecutive ratios
$(1-v)/(1+v)\leq\exp(-2v)$ with $v=(2b-1)/(n+1)$ for $1\leq b\leq j$.
Hence the tail is bounded by
\[
 .80\int_{a-1/\sqrt n}^{\infty}\exp(-2nx^2/(n+1))\,dx
 \leq \frac{.80(n+1)}{4n(a-1/\sqrt n)}\exp(-2n(a-1/\sqrt n)^2/(n+1)),
\]
where the last step inserts the factor $x/(a-1/\sqrt n)$.
This proves the claim and gives less than $.000002$ for each of the first two marked fractions even after multiplying by sixteen.
Using Lemma~\ref{lem:power_of_eight_shortening} for the deeper tests, the sum at all remaining positions is at most
\[
 2n_2(128\cdot.21\exp(-2t_2^2)/t_2)^b+
 \sum_{j\geq3}2n_j(64j\exp(-2t_j^2))^b
 <\begin{cases}10^{-10}&b=1,\\.051&b=1/3.\end{cases}
\]
From $3$ through $i$ use ratio $192(4/3)^b\exp(-24.5b)$ and use ratio $2^{14}(4/3)^b\exp(-32b)$ from $i+1$ onward.

For a segment without an internal mark use the rise counts $H_l$ of Lemma~\ref{lem:mixed_lengths}.
An inherited level-$l$ set at depth $j\geq l$ has size at most $u/(64 B^{l-1}64^{j-l})$, since the last splits also have at least $64$ equal parts.
Use the boundary count of that lemma with $1/8$ in place of $.18$.
For the top level put
\[
 T:=t_2+\sum_{j\geq2}8^{1-j}(t_j+t_{j+1}).
\]
Measure the rises on the set bits in units of $\sqrt n=\rho/8$, apart from at most two exceptional entry rises.
A segment contained in the first list costs at most $2t_0$ in these units.
When it traverses the second flip strictly internally the second and third lists together cost at most $2(t_0+t_1)$.
Indeed the second list is bounded below by the band, the third above by it, and the intermediate test gives the other two bounds.
This leaves at most $2t_0$ additional cost for the first list.

Otherwise the segment uses at most one of the second and third lists.
For a portion in the second list, the set weight is bounded below by $n/2-t_0\sqrt n$.
At the end of the last complete depth-two child strictly inside this portion, the parent test gives upper deviation at most $t_2$.
The remaining partial child costs at most $T-t_2$ by following its boundary chain as in Lemma~\ref{lem:mixed_lengths}.
If no complete child lies inside, follow both boundary chains for a bound $2(T-t_2)$.
Indeed if a single child contains both ends, descend until they separate, bracketing any complete children there with the two parent tests.
Read the same argument backwards in the third list using its upper bound.
Since $T-t_2<t_2$, in either list the portion costs at most $t_0+T$.
A flip at an endpoint itself introduces no rise.
At level $l\geq2$ the $n_l/64$ passes each test a set of $64u/(64B^{l-1})$ bits which only rise in that pass.
Between the first and last strictly internal tested endpoints of a pass charge at most $2t_l$ times the square root of this size, even if the path meets only part of the pass.
The remaining portions lie in at most two boundary nodes at that level.
In each follow the boundary chains, charging the local parent test at both ends of the complete children, at most $2t_{j+1}$ times the square root of the local inherited size at depth $j$.
If both ends lie in one node the same two chains suffice.
Consequently with $C:=192/\sqrt B$, $D:=1/\sqrt B$ we have
\[
\begin{aligned}
 H_1 &\leq 2+\frac \rho8(\max\{4t_0+2t_1,3t_0+T\})<.703\rho,\\
 \sum_{l=2}^i H_l
 &\leq 2i+\frac \rho8\sum_{l\geq2}(\frac{6C^{l-1}t_l}8+
 4D^{l-1}\sum_{h\geq0}8^{-h}t_{l+h+1})<.065\rho .
\end{aligned}
\]
For the numerical bounds first use $3.5\sqrt j$ from $j=3$ onward.
The two expressions multiplying $\rho/8$ are at most
\[
 \begin{aligned}
 &\max\{5.56,.12+t_2+(t_2+t_3)/8+
 (t_3+t_4)/(64(1-\sqrt{4/3}/8))\}<5.617,\\
 &\frac{6Ct_2}8+\frac{6C^2t_3}{8(1-C\sqrt{4/3})}
 +\frac{4Dt_3}{(1-D\sqrt{4/3})(1-\sqrt{4/3}/8)}<.513 .
 \end{aligned}
\]
The increase for $j>i$ is below $.0001$ in each by $\sum_{j\geq i}100j^2/7^{j-2}<.0001$ and $C<.133$, $D<1/8$.
Also $2i/\rho<10^{-6}$.

There are at most $64(H_1+1)<5Q$ phases, including a possible block open at the first position.
The root count $3\cdot192^{i-1}L$ divided by $\rho$ is $(3/8)C^{i-1}\sqrt L<.001$.
Hence the roots and at most $K$ children for each higher rise or open ancestor give at most $2132\rho$ binary choices, of which at most $.768\rho$ are rises.
As in Lemma~\ref{lem:mixed_lengths} their description takes fewer than $9.92\rho$ bits since $.769\log(2133\exp(1)/.769)<9.92$.
The two positions, termination and signed identity take fewer than $.01\rho$ further bits.
The disjoint array copies may use the same partial permutations extended by their array indices.
These estimates refer to the auxiliary schedule.

For rows 1 and 2 use sets of $M:=282,88$ blocks respectively, keeping the same number of sets.
The new block count is $u':=Mu/64$ and $\rho':=\sqrt{u'}$.
Only the product $W$ at a set changes.
All bits, tests, nested instructions and packed arrays are indexed as before, and the control and addition bounds still hold since $u'\geq u$.
The asserted estimates follow from
\[
 9.94\sqrt{64/M}\leq Q/\rho'\leq9.942\sqrt{64/M},\qquad
 M(H_1+1)<M(.703\rho+1).
\]
\end{proof}

\begin{lemma}\label{lem:weighted_erasure}
Use the direct polynomial of Lemma~\ref{lem:mixed_odd_prefix} with budget $h$, $\kappa'$ columns and $w\geq \kappa'+2h$ slots, where $s\geq2^{32768}$ and $w\leq26s$.
Use one of the following rows, with all column, slot and budget counts integral, putting $\rho:=(2/3)^k$.
\[
 \begin{array}{c|rrrrrr}
 &h&\kappa'&\ell&k&x&E\\ \hline
 \text{initial}&s/2&6s&33&32&.0595&5.289\\
 \text{regular}&s&24s&33&32&.0346&6.168\\
 \text{growing}&s&18s&15&15&.043&5.875
 \end{array}
\]
For a fixed list the corrected error, after removing the phase product, is a sum of scalar multiples of products of erasures on distinct slots.
Writing $e_\alpha$ for the number of erasures of term $\alpha$, we may take
\[
 h+1\leq e_\alpha\leq w,\qquad
 \sum_\alpha \rho^{e_\alpha}\leq 2^{Eh}\rho^h .
\]
There are at most $2^{33s}$ terms before rank indices.
\end{lemma}
\begin{proof}
Use the differences $\Delta_i$ of Lemma~\ref{lem:mixed_odd_prefix}, now evaluated on one minus the erasure operator in each row.
Write $h_0:=h$ for the starting budget.
The proof of Lemma~\ref{lem:mixed_odd_prefix} works for any number of columns at least one, with unused slots following the blocks. At $x=1/100$ its direct count is at most $100^s(25/24)^{24s}<2^{8.1s}$ since $\kappa'\leq24s$ and $h\leq s$.
For a remaining budget $h$ let $R_h$ denote one minus the polynomial on the remaining columns, zero when none remain.
With at least one column, telescoping the differences on that column gives
\[
 R_h=1-\mu_{2h+1}+\sum_{i=0}^h\Delta_i R_{h-i}^{(i)},
\]
where the superscript starts the next column after $2i+1$ slots.
Thus each summand stops at one column with $1-\mu_{2h+1}$, preceded by differences with indices summing to $h_0-h$.
The final factor starts at erasure degree $h+1$ and has at most $2\cdot4^h$ terms.
A difference of positive index $i$ starts at degree $i$, and at that degree only the shorter majority on $2i-1$ slots can contribute.
Thus it has at most $\binom{2i-1}i$ terms of degree $i$ and at most $2\cdot4^i$ of higher degree.
The singleton has one term at each of degrees zero and one.
These facts follow by the same evaluations at zero and two as in Lemma~\ref{lem:mixed_odd_prefix}.
In particular the degree-$i$ part of the longer majority is zero since any $i$ sign changes leave its value at one. For either polynomial the total number of subsets of a block of length $2i+1$ is $2\cdot4^i$.
The number of index choices is at most $\kappa'\binom{\kappa'+s}s$ and each term uses a subset of the $w$ slots, giving the unweighted bound since $26+25\log25-24\log24<32.1$.

Charge a block of index $i$ with $j$ erasures the weight $x^i\rho^{j-i}$, including the final block with index $h$.
The sum for a nonfinal block over all indices is at most
\[
 B(x):=\tfrac12+\tfrac12(1-4x)^{-1/2}+\rho+\frac{8x\rho}{1-4x}
\]
by the binomial series. The final block contributes at most $2\rho/(1-4x)$.
At the indicated $x$ we have
\[
 \rho^{-h_0}\sum_\alpha\rho^{e_\alpha}
 \leq \kappa' x^{-h_0} B(x)^{\kappa'-1}\frac{2\rho}{1-4x}
 \leq 2^{Eh_0},
\]
since $-\log x+(\kappa'/h_0)\log B(x)<E-.001$ in each row and $\log \kappa'<.001h_0$.
\end{proof}

\subsection{Separating the two correction lists}

\begin{lemma}\label{lem:two_cut_codes}
Use $s\geq2^{131072}$ divisible by $3\cdot2^{100}$, $\kappa:=24s$, $w:=26s$, $Q:=6s$ and $\ell:=33$.
Use the phase corrections in Lemma~\ref{lem:mixed_packets} with $48$ subdivisions, starting with at most $2^{(6.651+.30)s}$ lists of length at most $Q$ before padding.
Write $\varpi=2^e$ and assume $e\leq\log\kappa$.
Partition the slots into $383$ consecutive groups, each a union of either $\lfloor U/383\rfloor$ or $\lceil U/383\rceil$ intervals of $w/U$ slots, where $U:=3\cdot2^{100}$.
Send the initial correction in one list with at most $s/2$ roots.
At each subsequent step split the correction into two lists, retaining in each the new vertices and their ancestors in the original order.
One can maintain the following bounds.
\begin{enumerate}
\item Each forest has at most $s/2$ leaves and at most $(2^{-j}+10^{-7})s$ vertices at distance at least $j$ from its leaves for $0\leq j\leq8$.
\item The two sides divide the slots into fewer than $2^{48}$ consecutive pieces in total, each contained in a single group.
Either side has at most $.03395s$ slots per group.
\item On either side the initial list, the necessary old leaves with their ancestors and all new multiplicities there have at most $2^{(6.651+.30+6.320)s}$ descriptions including the positions of the pieces and the block data at their boundaries.
\end{enumerate}
The split can be selected by tests of interval counts and boundary data.
\end{lemma}
\begin{proof}
The initial forest consists only of roots, so the first bound holds.
At a later step use the depth-first order of the old forest.
After each old leaf insert its $48$ columns in order, representing a column by its block of slots followed by one new vertex per excess pair of occurrences in its direct monomial.
Append padded identity columns and the unused tail, inserting no new vertices for these.
The word contains fewer than $29s$ symbols, including at most $s$ new vertices.

Cut the word into consecutive pieces of $2^{-40}s$ symbols, except possibly a shorter last piece.
In each piece count new vertices, old vertices at distance at least $j$ from the old leaves for $0\leq j\leq8$, and slots in each of the $383$ groups.
For these $393$ counts take coefficients in $[0,1]$, one per piece, giving exactly half of each total when used as weights.
All halves are feasible, so choose an extreme point by a fixed rule depending only on the counts.
At most $393$ coefficients are strictly between zero and one.
Otherwise the corresponding count vectors would have a linear dependence, allowing a small perturbation in both directions while retaining every total.

Give the pieces of weight one to the first side and those of weight zero to the other.
In the concatenation of the remaining pieces take the shortest prefix bringing the first side to the floor of half the new count, assigning the rest to the other side.
This is feasible by the equality for new vertices, and needs at most one further cut within a piece.
The discrepancy from half in every other count is at most $393\cdot2^{-40}s<10^{-8}s$.
Refine also at group boundaries.
There are fewer than $2^{48}$ pieces, and $13/383+13/U+10^{-8}<.03395$.

On either side keep temporarily each old leaf needed for its slots or its new vertices, together with all ancestors of that leaf.
Any such old vertex outside the assigned pieces lies on a path crossing the start of a piece.
At each start there are at most $e+1$ such vertices, so the extra total is below $2^{48}(e+1)<10^{-8}s$.
After pruning to the new vertices and their ancestors, the leaf count is at most $s/2$ since $s$ is even.
For $1\leq j\leq8$ any retained vertex at distance at least $j$ was an old vertex at distance at least $j-1$.
Their count is at most
\[
 ((2^{1-j}+10^{-7})/2+2\cdot10^{-8})s
 <(2^{-j}+10^{-7})s .
\]
For $j=0$ add the new leaves to the bound for the old vertices, at most $(.5+7\cdot10^{-8})s$ before pruning.
This proves the invariant and leaves at most $48s/2=\kappa$ columns in either new list.

To count the temporary old trees and new multiplicities on a side put
\[
 f:=.033,\qquad a:=f/((1-f)^{-48}-1),\qquad x:=1-(a/f)^{1/48}.
\]
Charge a factor $a$ for each retained old vertex and $x$ for each new vertex of the side.
At an old leaf the sum of weights for its $48$ multiplicities is at most $a(1-x)^{-48}=f$.
At each earlier level the bound on the sum of tree weights is again $a((1-f)^{-48}-1)=f$ by sorting children by their subdivision labels.
The roots are sorted by original column, hence total weight at most $(1-f)^{-Q}$.
The count apart from the initial list is at most
\[
 a^{-.500001s}x^{-s/2}(1-f)^{-Q}<2^{6.319s}.
\]
For each piece record the positions of its ends among old vertices, columns, slots and new vertices, with the totals used in the split.
For a boundary inside a column record its block length, multiplicity and the corresponding offsets.
These records identify the runs of retained old leaves in the original order and where to insert their column data.
They also test the prefix rule by recording the last new vertex of a nonempty prefix.
Even $2^{12}$ counts through $100s$ per piece cost fewer than $.001s$ bits, as claimed.
\end{proof}

\begin{lemma}\label{lem:slot_lists}
Let $s\geq2^{32768}$ be divisible by $3\cdot2^{100}$.
Take $(\kappa,w):=(24s,26s)$ or $(13s/2,7s)$ for $\ell=33$, and $(18s,20s)$ for $\ell=15$.
Use Lemma~\ref{lem:paired_shifts} with $R_j$ rows in layer $j$ per slot, where
\[
 P_\ell:=\prod_jD_{\ell,j},\qquad
 L_\ell:=\sum_j\sqrt{r_{\ell,j}(D_{\ell,j}-1)},\qquad
 R_j:=\lceil1.43\kappa L_\ell\sqrt{(D_{\ell,j}-1)/r_{\ell,j}}\rceil.
\]
The number of rows per slot is at most $2^{28}\cdot2\kappa$.
For the number of cells per slot divided by $2\kappa$, put $\Omega_\ell:=\sum_j r_{\ell,j}R_j/(2\kappa)$.
Then $\log P_\ell<80,38$ and $1\leq\Omega_\ell<2^{33.91},2^{19.60}$ respectively.

Put $U:=3\cdot2^{100},1$ for $\ell=33,15$ respectively and $R:=2^{16}$.
In each of $R$ rounds use $U$ consecutive intervals of $\nu:=w/U$ slots.
Each interval has a list of $N:=P_\ell^\nu 2^{e'}$ paths with $e':=\lceil2^{-224}s\rceil$ and tags of $Ue'+73$ bits.
Each path moves marker $0$ to $1$ on one chosen row in every layer of each slot.
A tuple uses one path per interval from a common round.
Its eligibility and partial permutation on $64+R+16$ extra marker bits depend only on the tags and round.
There is a choice giving a matching on more than $.503$ of the extended marker space in fewer than $2^{R+18}$ ordered classes.
Every eligible move between matched endpoints goes to the paired target or a strictly later class, with a unique occurrence on each matched pair.
\end{lemma}
\begin{proof}
Substitution in Lemma~\ref{lem:four_biclique} gives the bounds on $P_\ell$ and $L_\ell<150196,1054$ respectively, even rounding each square root up to the next multiple of $.001$.
Since there are at most seventeen layers with $D_{\ell,j}\leq26$, this gives the row bound.
Also
\[
 .715L_\ell^2\leq\Omega_\ell\leq.715L_\ell^2+r_\ell/(2\kappa),
 \qquad \sum_j (D_{\ell,j}-1)/R_j\leq 1/(1.43\kappa).
\]
Use one site per slot and layer, writing $n_i:=R_j$ and $d_i:=D_{\ell,j}$ there.
As $\sum_j\sqrt{r_{\ell,j}/(D_{\ell,j}-1)}<.045L_\ell$ by substitution, we have
$\sum_i d_i/n_i\leq1.045w/(1.43\kappa)<.812$ and $n_i\geq s$.
The proof of Lemma~\ref{lem:mass_of_paired_marker_classes} with $a:=.2525\cdot.812$ therefore gives a sum of smaller class fractions exceeding
\[
 1-2\sqrt{a/3.14}(1-a/3+a^2/10)-2/3072>.521 .
\]

Set $L:=2^{64}$, $\delta:=2^{-9}$ and $\theta:=P_\ell^{-w}$.
In each round sample all lists independently with independent uniform row choices and independent uniform tags, using fresh randomness in different rounds.
Require the first $Ue'-55$ bits of the bitwise sum modulo two of the tags to vanish.
The last $128$ bits specify one source and one target among $L$ copies.
Each tuple acts on that one copy pair if eligible.
The expected number of eligible occurrences is $\delta L/\theta$.
Any two distinct tuples have independent tag sums since they differ in some interval.

Let $M$ count the marker words without extra bits and let $P_{xy}$ be the probability a uniform path sends $x$ to $y$, divided by $\theta$.
Write $X_x,Y_y$ for its row and column sums.
As in the proof of Lemma~\ref{lem:ordered_matching_by_strict_priority}, the means of their fourth powers are at most
$\exp(\sum_i(6(d_i-1)/n_i+8d_i^2/n_i^2))<405$.
Discard class pairs with either sum above $32$, losing at most $810/32^4$, and use $P,X,Y$ for the retained matrix and sums.

We bound the dependence within one round.
At a uniform source, the expected number of ordered pairs of distinct eligible tuples incident there and sharing at least one interval index, ignoring the copies, is at most
\[
 (\delta L)^2\exp(.812)\sum_{h=1}^{U-1}\binom Uh 2^{-he'}<2^{-200}.
\]
Indeed for $h$ common indices there are at most $\binom Uh N^{2U-h}$ ordered pairs.
Relative to $\theta^2$, common intervals cost $P_\ell^{h\nu}$ and all other sites cost at most $\prod_i(1+(d_i-1)/n_i)$ by testing agreement of two independent rows.
The tag probabilities multiply, and $e'\geq2^{32544}$.
The same bound holds at a uniform target and still holds after any deletions.

Retire all incident vertices and select the isolated edges between available copies in each round as in Lemma~\ref{lem:random_path_rounds_on_marker_copies}.
Condition on the past and write $a_x,b_y$ for the available fractions.
The incident count at $x$ divided by $L$ has mean $\delta a_x\sum_yP_{xy}b_y$.
The variance averaged over $x$ is at most $\delta/L+2^{-200}$.
Indeed each summand is zero or $1/L$, disjoint tuples are independent, and the last display bounds all remaining cross terms on average.
The same applies at targets.
For the degree $d$ at one available vertex over $x$, with conditional mean $m\leq\delta X_x$, we have
$\E[d(d-1)]\leq m^2+\epsilon_x$
where the mean of $\epsilon_x$ over words is at most $2^{-200}$ by the same pair count.
Since $m\leq\Pr[d>0]+\E[d(d-1)]$, this gives
\[
 \E[d(d-1)]\leq
 \frac{\delta X_x\Pr[d>0]+\epsilon_x}{1-32\delta}.
\]
Sum over rounds, using retirement at most once and the mean of $X$ at most one.
Use the analogous estimate at targets.
As in Lemma~\ref{lem:random_path_rounds_on_marker_copies}, the two degree estimates pay both for replacing counts by retirements and for nonisolated edges.
Nonexpansion of its deterministic update and its reciprocal bound therefore give an expected matched fraction at least
\[
 .521-\frac{810}{32^4}-2R\sqrt{\delta/L+2^{-200}}
 -\frac{4(\delta+R2^{-200})}{1-32\delta}-\frac1{R\delta}>.504 .
\]

Fix lists attaining this bound.
Add a register $0\leq r<2^{R+16}$.
In round $i$ shift it by $g_i:=2^R-2^{R-i}$ without wrap.
Repeat the matching for initial $r<2^{R+16}-2^R$, losing at most $2^{-16}$.
Order the pairs of round $i$ by $2r+g_i$ over all rounds together.
An unselected occurrence of round $k$ between endpoints matched in rounds $i,j$ must have $k>\min(i,j)$ by retirement, so $2g_k>g_i+g_j$.
Its target class $2r+2g_k-g_j$ is strictly later.
This proves the required matching and uniqueness.
\end{proof}

\begin{lemma}\label{lem:cycle_products}
Work in characteristic zero. Let $k=128$ or $384$ and $s\geq2^{131072}$ be an integer.
For at most $2^{13.274s}$ indices $i$ and $0\leq g<k-1$ take operators $B_{g,i}$ commuting pairwise, including for different $i$.
Suppose each $A_i$ commutes with every $B_{g,j}$.
On a fraction greater than $.9999$ of the addresses of a separate occupied register we can apply
\[
 \sum_i A_i\prod_{0\leq g<k-1} B_{g,i}
\]
on an ordered batch of $J_c:=2^{12}$ copies.
This uses $k$ applications of each of
\[
 X:=\sum_i\sum_{g=0}^{k-2} T_{i,g} B_{g,i},\qquad D:=\sum_i T_{i,k-1} A_i
\]
on $J_c+1$ copies, with additions and wire choices.
The register is restored on the diagonal.
It has $14s$ bits per $i$ and seven further bits.
For each $i$ the $T_{i,g}$ together use at most $2^{46}(1+s)$ binary shifts with coefficients depending on this register as in Lemma~\ref{lem:shared_shifts}.
The diagonal is the coefficient of $z$ in $(X+zD)^k$ on the retained addresses.
\end{lemma}
\begin{proof}
Order the indices.
Divide the $2^{14s}$ addresses at $i$ into consecutive blocks of $k$, ignoring any incomplete last block.
The fraction lost over all $i$ is at most $2^{13.274s}k 2^{-14s}<.0001$.
Use the position $h_i\in\mathbb Z/k\mathbb Z$ within a block, keeping the block fixed.

On six further bits use the cyclic shift on $64$ addresses, negating the last move.
For $k=128$ let $q$ be this shift acting identically on the last bit.
For $k=384$ take its tensor product $q$ with the companion matrix of $x^2+x+1$ on the last bit.
We have $q^k=I$ and $I-q^r$ is invertible for $1\leq r<k$.
Indeed over a splitting field the first factor has primitive $128$-th roots as eigenvalues.
For $k=384$ the second has primitive cube roots, so their products have order $384$.
All powers of $q$ use rational coefficients.
Put
\[
 T_{i,g}(e_h\otimes v):={\bf1}_{h_i=g}\ e_{h+e_i}\otimes q^{\sum_{j<i}h_j}v .
\]
Set these operators to zero outside the product of the complete blocks.
The value $g$, the exponent modulo $k$ and the last seven input and output bits determine the coefficient.
To count binary shifts, the original $14s$-bit integer changes by $1$ or $1-k$.
Given its low nine bits the remaining bits change by at most one, so the possible binary differences there are zero or strings of terminal ones.
Thus at most $384^2\cdot128^2\cdot512(14s+1)$ shifts suffice, within the stated bound.

Work modulo $z^2$ and put
\[
 Y_i:=\sum_{g=0}^{k-2}T_{i,g}B_{g,i}+z T_{i,k-1}A_i .
\]
For $i<j$ we have $Y_jY_i=qY_iY_j$.
Indeed shifting $h_i$ increases the exponent for $j$ by one modulo $k$, while shifting $h_j$ leaves the exponent for $i$ unchanged.
Products of two terms carrying $A$ vanish modulo $z^2$.
In particular the $A_i$ need not commute with one another.

For $VU=qUV$ with $U,V$ commuting with $q$ we have $(U+V)^k=U^k+V^k$.
To see this, in the expansion with $U$ first the coefficient $c_{n,b}$ of $U^{n-b} V^b$ satisfies
$c_{n+1,b}=q^b c_{n,b}+c_{n,b-1}$, with endpoint coefficients one.
For $1\leq b<k$ and $b\leq n\leq k$ this gives by induction
\[
 c_{n,b}=\prod_{r=1}^b(I-q^{n+1-r})(I-q^r)^{-1}.
\]
Thus $c_{k,b}=0$ for every interior $b$.
Successive applications to the preceding partial sum and the next $Y_i$ give
\[
 (X+zD)^k=\sum_i Y_i^k
 =z\sum_i A_i\prod_{g<k-1}B_{g,i}.
\]
Indeed each cycle visits every position once, restores $h_i$, and contributes the identity power of $q$.
The cyclic starting position is immaterial by commutation.
In particular $X^k=0$ and the linear coefficient is the required map.
Now use physical copies $0,\ldots,J_c$, placing inputs at $0,\ldots,J_c-1$ with a final zero.
At each of $k$ steps apply $X$ within each copy and add the result of $D$ from the preceding copy, with no wraparound.
Read logical output $h$ at physical position $h+1$.
The constant term vanishes, the linear coefficient acts on the diagonal, and terms using more than one $D$ strictly increase the logical index.
If $X$ is itself triangular on earlier indices, this argument applies with those indices on their diagonals, which suffices in lexicographic order.
\end{proof}

\begin{lemma}\label{lem:ordered_assignments}
Suppose the extended marker words of Lemma~\ref{lem:slot_lists} are used with additional labels that are restored and usable on a fraction at least $.9999^2$ of their values.
Let $M$ be the size of this joint space.
A construction using one matched path per pair, with the claimed operation on each pair, can use all $M$ addresses in two assignments on a triangular batch of $J:=2^{65568}$ copies.
Here the construction may have arbitrary operations on other edges between retained endpoints, but no entries there except along eligible moves with the additional labels restored.
\end{lemma}
\begin{proof}
There are more than $.503\cdot.9999^2 JM$ available pairs on the $J$ copies, using the same matching on each.
Within each ordered class divide them into groups of $\lceil M/2\rceil$, dropping the last incomplete group.
There are at least $J$ complete groups since $M>2^{100}$ and
\[
 .503\cdot.9999^2 JM/\lceil M/2\rceil-2^{65554}>J.
\]
Choose $J$ groups in order, one per verification index.
For each of two nearly equal parts of the $M$ addresses, send that part of each copy to the corresponding group of sources and restore it from the paired targets.
Use zero padding and project onto the assigned targets.
The groups need not coincide with the physical copies.
There is no other eligible edge inside a group and all other surviving entries strictly increase the verification index.
This proves the claim by addition.
These assignments use only wire choices, and also work with arbitrary auxiliary values swapped into the rows of a matched path and restored at its other end.
\end{proof}

\begin{lemma}\label{lem:central_pair}
Take two instances of Lemma~\ref{lem:cycle_products} with the same $k$ and disjoint cycle registers.
For $j=1,2$ write $S_j$ for the corresponding linear coefficient, and $X_j,D_j$ for the within-copy and between-copy operators of that lemma.
Write $A\circ B:=(AB+BA)/2$ and let $C$ commute with $X_1$.
Then $(C\circ S_1)\circ S_2$ admits a triangular batch using $4k$ calls in total to $X_1,X_2$, with the same number of between-copy steps, using only $D_1,D_2,C$ and rational linear combinations in those steps.
The ratio of physical to logical copies is $1+2^{-12}$.
\end{lemma}
\begin{proof}
For the first instance replace $D_1$ by $C\circ D_1$, computed by adding the two orders and scaling.
For all $a,b\geq0$ we have
\[
 C\circ(X_1^aD_1X_1^b)=X_1^a(C\circ D_1)X_1^b
\]
since $C$ commutes with $X_1$.
Consequently the linear coefficient becomes $C\circ S_1$.
The constant term is still $X_1^k=0$, so the copy shift and output selection in Lemma~\ref{lem:cycle_products} give a triangular batch regardless of the higher coefficients.
Compose it with the unmodified second instance in both orders and take their average.
Each composition uses the same ordered index and has the product of its diagonal blocks on the diagonal.
Each order takes $k$ steps per instance, giving the claimed count and copy ratio.
\end{proof}

\begin{lemma}\label{lem:group_cut}
For the data of Lemma~\ref{lem:two_cut_codes} use the direct polynomial of Lemma~\ref{lem:mixed_odd_prefix} with the correction flips as in Lemma~\ref{lem:mixed_packets}.
Allow also the initial row of Lemma~\ref{lem:weighted_erasure}, with $6s$ columns, $w$ slots, and a single correction list.
Suppose the full old lists number at most $2^{(6.651+.30+6.164)s}$.
At the initial and subsequent steps respectively let
\[
 (k,\widehat\kappa,\widehat w,F):=(128,13s/2,7s,96/7),\quad
 (384,24s,26s,1).
\]
For one direct application, on any common set of retained external marker addresses, at most
\[
 2\cdot4\cdot k
\]
applications of Lemma~\ref{lem:paired_shifts} suffice on the ordered copies of Lemma~\ref{lem:ordered_assignments} with the additional index of Lemma~\ref{lem:cycle_products}.
Each application has volume multiplier $1+2^{-12}$.
Each uses changes of width $\Omega_\ell u_t/F$ with $\Omega_\ell$ evaluated at $\widehat\kappa$ and $u_t:=2\kappa w \beta_t$ as in Lemma~\ref{lem:row_widths_for_cyclic_products}.
Every sparse degree, signed flip family size and cycle register length is bounded by $2^{13.275s}$.
There are at most $2^{200}$ sparse calls and elementary operations per entry outside the Fourier changes, counting each sparse call once.
Each word may contain several or no original control actions, all in the same insertion or deletion direction.
\end{lemma}
\begin{proof}
At the initial step all blocks together have length at most $6s+2(s/2)=7s$.
Consequently the direct polynomial is unchanged by omitting the last $19s$ unused slots.
Use the rows, markers and cells of Lemma~\ref{lem:slot_lists} at $(\widehat\kappa,\widehat w)$, with an extra digit on every first-layer row and the same cell encoding as in the packing.
Keep the markers, digits and cells of the packing unchanged outside the application.
Use also the two cycle registers below, each on a fraction greater than $.9999$ of its addresses.
Apply Lemma~\ref{lem:ordered_assignments} with the cycle registers as additional labels, using two assignments.
The assignments surround the entire direct application.
Indeed with exact cell changes and the cycle index on its diagonal, the two cycles below restore their registers and each term moves precisely the markers of its eligible tuple.
On the diagonal of the ordered copies this leaves exactly the matched path.
No sparse sum contains an assignment.
For each retained packing address and each slot swap the prescribed digit with that on the matched first-layer row.
Swap the prescribed cells of each layer with those of its matched row.
Undo these swaps at the output.
The row selections are determined by the unchanged packing markers and the matched marker endpoints.
Thus the extra digits and cells can start with arbitrary contents and are restored.
The matched paths are independent of the list and monomial.
Use one rise on each matched row in every layer at every slot, including a pure rise on unused slots.
The restriction to matched endpoints is imposed outside the whole sum.
Consequently two products on different sets of slots commute at fixed data frequency even if the sets overlap.
Indeed a common selected row forces two full rises on the same marker, giving zero in either order. Otherwise the actions use disjoint rows, including the digit on each selected first-layer row.

Use the two sides and pieces of Lemma~\ref{lem:two_cut_codes} after the initial step.
At the initial step group the $U$ intervals into $127$ consecutive groups of nearly equal length, and divide the slots in each group as evenly as possible between the two sides by one cut.
The number on either side is at most $(3.5/127+3.5/U)s+1<.03395s$ per group.
There use one correction list, keeping the selected size $1+2a_i$ for every column, even a padded one, in the common record.
These extra choices number at most $\binom{13s/2}{s/2}<2^{2.6s}$ by counting weak compositions of at most $s/2$ into $6s$ parts.
At later steps give each side its own correction flip.
Use separate families for the two names throughout.

In addition to the old list take the following common data.
\begin{enumerate}
\item Keep the round and all path tags, testing eligibility on their sum.
Place the associated partial permutation of the extra marker bits on the central factor only.
It commutes with all operators of either side since they ignore those bits.
For each path interval meeting both sides also keep its full path index.
Here the $k-1$ groups align with interval boundaries.
\item Keep the number of unpadded columns and the records of Lemma~\ref{lem:two_cut_codes}, including the totals for each original piece and the resulting cuts.
For each piece record also the range of its whole columns, their total block length and total number of new vertices, the number of unused tail slots, and the types of its first and last symbols.
\item For every column interrupted by a cut, keep its column number, block index, the numbers of selected slots in its pieces, the selection of its last two positions when present, and the distribution of its new vertices between the sides.
Use these same block records at the initial step.
\end{enumerate}
Apart from the tags, fixed path indices and initial multiplicities these records use fewer than $.001s$ bits.
Indeed even $2^{14}$ counts through $100s$ per piece suffice, including separate counts for each portion of an interrupted block.
Use a single record per realization, with no choices for empty portions.
The round and tags use $16+U(Ue'+73)<.0001s$ bits, and all split intervals together use at most $2^{48}(97\nu+e')<.0001s$ bits for their indices.

After the initial step check the splitting rule on the common data.
The totals for the original pieces determine the chosen extreme point.
Check the assigned pieces and, in the concatenation of fractional pieces, the prefix count and the last symbol of any nonempty prefix.
Requiring that symbol to be a new vertex enforces the shortest prefix.
The old list determines the old vertices and their distances, the ordered runs of $48$ columns per old leaf, and the start of the padding.
Thus one can check the positions of all old symbols among the recorded ranges of columns, without their individual block lengths.
The records specify every cut, even between the slots and new vertices of a single column.
Validate the interrupted blocks and the total budget centrally, using the reported lengths of all whole blocks together with the interrupted lengths.

In each piece it remains to realize the reported totals and endpoint types.
These are local tests, since whole columns have no old symbols inside and the record fixes the offsets and selected counts for each part of an interrupted column.
They certify all the counts used in the splitting rule.
The old leaves needed on a side are exactly those whose columns supply its slots or new vertices.
The column ranges identify them, and their order in the restricted forest identifies each one with its original run, even for repeated labels.
In particular the restricted forest and common data suffice on that side.
Choose the remaining new multiplicities independently on the two sides, subject to these local tests.
Each side's correction is determined by its multiplicities and restricted forest, except that the initial correction is entirely central.

Within a side, after fixing its multiplicities, the block choices are independent across pieces.
For a whole unpadded block use the prescribed odd selected size and sum over allowable lengths and selected subsets subject to the totals.
For interrupted blocks the recorded sizes and last positions determine the coefficient since each majority is symmetric on its own variables.
Include this coefficient only once.
For padded identities respect the initial selected sizes when prescribed and otherwise sum freely over local choices without adding new vertices.
Every unsplit path interval uses one path index of the prescribed tag, shared over all its portions within the group.
Thus independence is needed only across groups.
These rules enumerate precisely the original expansion.

The central sum on the full old list and common data carries the original weighted control, the initial correction flip when applicable and two fresh flips keyed by the two restricted old lists with their common data, including the initial list.
On either side use each distinct key once, with its fresh flip, summing over the remaining multiplicities and including its correction flip when applicable.
The remaining factor is a product of the group sums just described.
Pair the central sum successively with the two sides by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
The rise argument gives the required commutation across all cut positions.
We count the two pairings below.
The logarithm of the number of central or side indices, including the new multiplicities on the side, is at most
\[
 (6.651+.30+6.320+.002)s<13.274s
\]
by Lemma~\ref{lem:two_cut_codes} and the record bounds.
This includes the initial list before any control restrictions.

On a side write $i$ for the side index including its multiplicities, $A_i$ for the prescribed flips, and $B_{g,i}$ for its sum on group $g$, numbering the groups from zero.
The rise argument proves the commutations of Lemma~\ref{lem:cycle_products} even across side indices.
Apply that lemma with separate registers for the two sides.
The operations $D$ are sparse sums with at most $2^{46}(1+s)$ shifts per index.
These shifts are on the shared register of Lemma~\ref{lem:shared_shifts}, together with the prescribed flips.
Each cycle register uses fewer than $2^{13.275s}$ bits by the side count.

The central sum $C$ commutes with the first $X$ since their common fresh flips are carried only by $D$.
Lemma~\ref{lem:central_pair} thus gives the two pairings using $4k$ calls to the two sides' sums $X$ per assignment.
Use the same ordered cycle index for both sides, giving it priority over the marker assignments but after the child indices.
On each physical instance the degree bounds are unchanged, and the ratio of physical to logical instances is $1+2^{-12}$.

For the key of one group on this side keep the initial list, the old forest restricted to the relevant old leaves and their ancestors, and the common records apart from initial multiplicities, including tags and fixed path indices.
Include the new multiplicities of its whole columns, counting them jointly with the selected slots and columns which determine them.
Only old leaves supplying slots here are relevant.
There are at most $.03395s/48+2^{50}<.00071s$ such leaves, since each uninterrupted leaf has $48$ nonempty blocks and at most two runs of blocks are cut per piece.
The nearest eight generations of ancestors cost at most eight times this count.
All older ancestors together number at most $(2^{-8}+10^{-7})s$ by Lemma~\ref{lem:two_cut_codes}.
With $f=.001$, $a=f/((1-f)^{-48}-1)$, the forest count apart from the initial list is therefore bounded by
\[
 a^{-.01s} f^{-.00071s}(1-f)^{-Q}<2^{.08s}
\]
by the rooted tree sum in that lemma, now weighting leaves by $f$.
At the initial step there is no old forest.
Keep only the multiplicities of whole columns here and the boundary records, in addition to the initial list and path data.
For $n\leq.03395s$ slots of the side in this group, choose the selected subset of $a$ slots.
The interrupted columns and their selected counts in each piece are fixed.
Among the whole columns of one piece the selected slots split into consecutive groups of positive odd sizes, one per column.
The number of compositions of $b$ into positive odd parts is at most $1.62^b$.
Indeed the counts at zero and one are one, and for $b\geq2$ the count is bounded by the sum of the preceding two by removing a first part one or decreasing a larger first part by two.
Thus there are at most $1.62^a$ column assignments.
Different block lengths giving the same assignments contribute the same operator and are collected into its scalar.
Unsplit path intervals give at most $2^{80n+Ue'}$ possibilities.

For a key $b$ including its group number write $B_b$ for the resulting group sum.
Collect the cycle factors with this key into $U_b:=\sum_{(g,i):B_{g,i}\text{ has key }b} T_{i,g}$.
Use the algebraic decomposition of Lemma~\ref{lem:paired_shifts} at once to
$\sum_b U_b B_b$, using every key once and changing all $\widehat w\sum_j r_{\ell,j}R_j$ cells. The width follows since $\widehat\kappa\widehat w/(\kappa w)=1/F$.
Each selected slot needs at most $6^{33}$ labels. A pure rise has just one.
The $U_b$ commute with all characters and go on the shift side.
We account for their sums of shifts separately.

To justify the degree bound, move the $U_b$ through the change of basis since they do not touch cells.
Inside this basis the shift side has the form $\sum_{b,p} U_b W_{b,p}$, with $p$ recording the remaining choices and labels and $W_{b,p}$ including the flip from the pairing.
With a fresh family evaluate this sparse sum as
\[
 (\sum_b\theta_b U_b)\circ
 (\sum_{b,p}\theta_b W_{b,p}).
\]
This follows by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, since the cycle acts on separate bits.
Both orders are taken inside the basis change, so this extra pairing uses no Fourier changes.
The first sum has at most $2^{46}(1+s)$ shifts per side index, even counting parallel terms.
For the second and for the character side, including the group number and the polynomial records, the logarithm of the degree divided by $s$ is at most

\[
 6.651+.30+.08+.003+.03395\cdot182.07<13.275 .
\]
Indeed summing over $a$ charges at most $(1+1.62\cdot6^{33})^n$ by the binomial theorem, and
the marker expansion of Lemma~\ref{lem:paired_shifts} costs at most $4^{6n}$ after separating the cycle shifts, and
$80+12+\log(1+1.62\cdot6^{33})<182.07$.
The two new families are indexed before the expansion, and the partial permutation on the extra marker bits acts separately from these rows.
The records include $Ue'<.0001s$ additional bits.
The same bound covers the new flips.
Including at most $2^{14}$ scalar operations and sparse calls at each split or final pairing and the row permutations, the cycle counts above fit $2^{200}$.
Each occurrence of the central sum carries one original control factor and all other operations act identically on the original controls.
The cycle iteration can use this sum several times or omit it, but all occurrences are in the designated direction.
\end{proof}

\subsection{Local choices at the two ends}

\begin{lemma}\label{lem:erasure_chunks}
In the setting of Lemma~\ref{lem:two_cut_codes}, cut the $w$ slots into $J:=16384$ fixed intervals of nearly equal length.
Use the expansion in Lemma~\ref{lem:weighted_erasure} with the initial or regular row, using $h=s/2,s$ respectively, $w=26s$ and $\rho=(2/3)^{32}$.
The list of formal terms and subsets in that argument is independent of the digit length.
One may specify its terms by common records with at most $(1+s)^{1100000}$ possibilities, followed by independent local labels in the intervals.
For a fixed record let $n_j,a_j,N_j$ be the length, number of erasures and number of local labels at interval $j$.
Then $e:=\sum_j a_j\geq h+1$ and
\[
 \prod_j N_j\leq 2^{Eh}\rho^{h-e},\qquad
 N_j\leq 2^{17a_j+.0002n_j},\qquad N_j\leq 2^{3n_j}.
\]
The local label and record determine the erased positions and their column numbers in that interval.
\end{lemma}
\begin{proof}
Use all subsets permitted in the counting proof of Lemma~\ref{lem:weighted_erasure}, including zero coefficients when necessary.
Thus in an ordinary block of index $i>0$ a subset has size at least $i$ and for size exactly $i$ it is contained in the first $2i-1$ positions.
In the final block of index $i$ it has size at least $i+1$.
The series bounds there remain valid since they already allowed all these subsets.

For each boundary record the slot and column positions, the cumulative numbers of erasures and sums of block indices, and specify every interrupted block by its index, number of erasures and their counts in its successive pieces.
Record the same for the final block, including its position, and record the start of the unused tail.
Also keep the number of whole columns, sum of their indices and sum of their erasure counts in each interval.
These data have the stated bound, since fewer than $60$ numbers through $100s$ per interval suffice.
Use just consistent records with nonempty possibilities.
Then choices in separate intervals are independent.
Indeed the budget and final index depend only on the recorded sums.
Inside interrupted blocks only subsets of given sizes are needed.
The exclusions of the last two positions for a term of minimum degree are local to those positions.
All terms for the record have the same number $e$ of erasures, so the bound on their count follows by charging $\rho^e$ in Lemma~\ref{lem:weighted_erasure}.

Charge $x:=2^{-17}$ for each erasure.
For a nonfinal whole block the sum of weights over indices and subsets is at most
\[
 1+x+\sum_{i\geq1} 2\cdot4^i x^i
 =1+x+8x/(1-4x)<2^{.0002}.
\]
For pieces of interrupted blocks or the final block use $1+x$ per slot.
This gives the second bound.
For the last one record block boundaries and the erased subset in $2n_j$ bits, since an uninterrupted block has its index determined by its length and all other block sizes are in the common record.
\end{proof}

\begin{lemma}\label{lem:endpoint_chunks}
Use Lemma~\ref{lem:erasure_chunks}, $R_0:=\lceil2^{-49152}s\rceil$ and the full list bound of Lemma~\ref{lem:group_cut}.
Use only $R_0$ rows of each slot for the paths in compression and expansion.
There is a set of marker sources of fraction at least $.999$ with a designated path at each, for which the packed correction of Lemma~\ref{lem:mixed_packets} has the following bounds.
At the two ends together there are at most $2^{J+6}(3^\ell)^2$ changes of width $R_0 w \beta_t$.
Including the middle, the sparse degrees and sizes of signed flip families are at most $2^{13.275s}$.
The operation count per entry apart from changes, counting each sparse call once, is below $2^{40000}(1+s)^{40000}$.
At the initial step take at most $2^{(6.651+.30)s}$ lists.
The restriction and commutation conclusions of Lemma~\ref{lem:mixed_packets} still hold.
\end{lemma}
\begin{proof}
In each interval take $2^{n_j+e'}$ independent uniform paths on its rows and independent uniform $4e'$-bit tags with $e':=\lceil2^{-32}s\rceil$.
Select one path per admitting source that has no other path with its tag into its target.
The probability, over the paths and a uniform source, of having no such choice is below $2^{-30}$.
Indeed outside a fraction $2w\exp(-R_0 2^{-100}/2)<2^{-40}$, the density of zero bits in every slot is at least $(1-2^{-50})/2$ by Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
The probability of missing this source is then below $\exp(-2^{e'/2})$.
As in Lemma~\ref{lem:mixed_partial_markers}, the probability that some acting path has a conflict at its target is at most
\[
 2^{-2e'}(1+1/R_0)^{n_j}<2^{-40}.
\]
Fix lists covering at least $.999$ of all sources simultaneously by summing these losses.
Take their product and use the concatenation of the tags.
The designated target and its tag determine the path and source, so the projection in the middle isolates the chosen path.

Use $m_j:=\lfloor a_j\ell\log(3/2)\rfloor$ bits at interval $j$ in addition to the ordered rank indices and untouched digits, as in Lemma~\ref{lem:interval_digits}.
Use disjoint outer ranges for the at most $w$ values of $e$.
For each $e$ retain $m:=\lfloor e\ell\log(3/2)\rfloor-\lceil\log w\rceil$ bits with the rank indices and untouched digits.
Each range then occupies at most a fraction $1/w$ of the digit space by the rank ratio.
Concatenate the local bit strings, truncating at length $m$ or padding with zeros there, thus losing at most $\lceil\log w\rceil$ positions. Set all truncated positions to zero in the local encoding.
Reserve every thousandth bit among the first $m-J$ bits for the common record.
These positions suffice by Lemma~\ref{lem:erasure_chunks}, and are identifiable since the disjoint ranges give $e$ first.
Decode the record to recover all local lengths.
For the local label take $\lceil\log N_j\rceil$ bits, using the available local positions as far as possible.
Since $.999\ell\log(3/2)>17$, the total overflow is at most $.0002w+4J+\lceil\log w\rceil<.006s$ bits.
Keep all overflow bits, the tags and the current list index in the remaining positions in order.
Indeed the required number of bits before overflow is redistributed is at most
\[
 \log L+Eh+(e-h)\log(1/\rho)+J+1+4Je'
 <.999(m-J)-2 .
\]
Here $L$ counts the lists.
Indeed $\log(1/\rho)<.999\ell\log(3/2)$, $4Je'<.0001s$, and the bounds on $\log L+Eh$ divided by $h$ are
\[
 2(6.651+.30)+5.289,\qquad 6.651+.30+6.164+6.168,
\]
both below $.999\ell\log(3/2)-.001$.
Put the rank indices and untouched digits first in their respective orders.
The injection into this outer encoding can depend on the interval counts.

For the sum on digits and controls alone separate the vectors of counts $(a_j)_j$ as in Lemma~\ref{lem:interval_digits}.
There are at most $(w+1)^J$ choices since $a_j\leq n_j$.
For each choice the injection just described is fixed and independent of the record and path.
The common key consists of the record, overflow bits, list index and all tags.
For each such key the local choices of labels agreeing with the overflow bits and of paths agreeing with the tags are independent across intervals.

Take a central sum on the common key with the original control action and $J$ fresh flips, one from each of $J$ families indexed by that key.
For each interval pair with the corresponding flip times the local sum, summed over keys.
The local sum uses precisely the local label and path choices just specified.
For each choice perform the complementary rises, the digit compression of Lemma~\ref{lem:interval_digits} with the prescribed local label bits, and its flip selecting the cell operations on that interval.
The latter flip uses a disjoint family, with index consisting of the common key, local choices and full incoming digits of the marked slots.
All these pairings are valid by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, since the local digit operations have disjoint intervals.
Finally, after summing over the count vectors with their output injections, pair successively with the $J$ cell sums.
Each cell index occurs once in its sum over all records, and determines every selected row, column and endpoint in its interval.
Use the directions $p_v$ of Lemma~\ref{lem:four_biclique} on the $3^\ell$ digits in Lemma~\ref{lem:mixed_packets}.
Control and cell operations commute apart from the paired flips, since the remaining common factors are marker rises.
For expansion reverse the maps on the digits, using $P$ in place of $Q$ and the prescribed output digits for the flips.
The same argument uses falls and the inverse cell operators.

All digits, markers and extra bits are used on complete copies as in Lemma~\ref{lem:mixed_packets}.
The common key has logarithm at most $(6.651+.30+6.164+.007)s$.
For the cell indices add at most $(4+\ell\log 3)n_j+e'$ by Lemma~\ref{lem:erasure_chunks} and the path count.
For any fixed local label and path the full endpoint allows at most $(2^\ell)^{a_j}$ rank tuples, and the compressed endpoint allows at most $(3^\ell)^{a_j}$ full tuples, each prescribing its flip. Thus the same estimate covers both degrees.
Thus the logarithms are at most $13.275s$ since $n_j\leq26s/J+1$.
The successive pairings use fewer than $2^{J+1}$ cell sums per end, each with at most $4(3^\ell)^2$ leaves and two changes per leaf.
For the digit sums use fewer than $2^{2J+4}(w+1)^J$ local or central calls including repetitions at both ends.
The middle applies the term scalar and just the prescribed phase product with six changes as in Lemma~\ref{lem:packing_products_of_walsh_signs}, since all erasures have been compressed.
Even with $100$ operations per split the stated operation count follows.
Apply the original control at compression only, using no such action at expansion.
Each word for the entire packed correction has just this one action and all remaining operations are independent of that control, giving the assertions on branches as in Lemma~\ref{lem:mixed_packets}.
\end{proof}

\subsection{The volume at one node}

\begin{lemma}\label{lem:two_list_pass}
Let $X,Y,D$ be linear maps on the same space over a field of characteristic zero, with $XY=YX$.
Write $A\circ B:=(AB+BA)/2$.
On $J$ ordered copies, $J\geq1$, there is a triangular computation with diagonal $X\circ(D\circ Y)$ using two applications each of $X,Y$ and four of $D$ on $J+1$ copies.
Apart from these applications it uses only wire choices and at most ten scalar operations per entry on those copies.
\end{lemma}
\begin{proof}
For a commuting indeterminate $z$ put
\[
 P(z):=(I+zD)X(I+zD)Y(I+zD)-Y(I-zD)X .
\]
We have $P(0)=XY-YX=0$ and
\[
 [z]P(z)=DXY+XDY+XYD+YDX=4X\circ(D\circ Y),
\]
where the last step uses $DXY=DYX$.
Use the forward shift $e_i\mapsto e_{i+1}$ for $0\leq i<J$, with $e_J\mapsto0$, as $z$ on the copy index.
Place inputs at $0,\ldots,J-1$ with a zero at $J$.
Return physical outputs $1,\ldots,J$ in that order, scaled by $1/4$.
The linear term gives the desired diagonal and each higher term strictly increases the logical index wherever it survives.
The two displayed products give the stated counts.
\end{proof}

\begin{lemma}\label{lem:paired_levels}
For linear maps $X,D,E,Y$ on one space in characteristic zero, assume $XY=YX$.
Write $A\circ B:=(AB+BA)/2$.
On $J$ ordered copies the map
\[
 X\circ(D\circ Y+E)
\]
is the diagonal of a triangular computation using two calls each to $X,Y,E$ and four to $D$ on $J+1$ copies, with at most $32$ additional scalar operations per entry.
Every term in this computation contains exactly one $X$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:two_list_pass}, let $z$ shift the copies forward, killing the last one.
Use the polynomial
\[
 (I+zD)X((I+zD)Y(I+zD)+2zE)-(Y(I-zD)-2zE)X .
\]
Its constant coefficient is $XY-YX=0$.
The linear coefficient is
\[
 DXY+XDY+XYD+YDX+2XE+2EX=4X\circ(D\circ Y+E)
\]
by $XY=YX$.
Supply the inputs on copies $0$ through $J-1$ with zero on the last copy.
Read copies $1$ through $J$, scaling by $1/4$.
The higher coefficients act strictly forward.
Evaluating in the displayed order, with the sums inside the parentheses taken before the next application, gives the claimed counts.
\end{proof}

\begin{lemma}\label{lem:four_phase}
Use the group and weight conventions of Theorem~\ref{thm:single_row_reduction_bound}.
For cases 1 and 2 respectively take
\[
 \begin{array}{c|rrrrrrrrrr}
 &A_0&\theta&d&a&\Lambda&\ell&F&j_0&V&B\\ \hline
 1&6.651&.30&24&1&48&33&1&49152&32.55&13.275\\
 2&.01&2.87&18&3&54&15&1&1024&13.395&1700
 \end{array}
\]
Put $U_*:=3\cdot2^{100}$ and $s:=U_*\lceil\log(2\nu)/(U_* A_0)\rceil\geq2^{131072}$ and suppose $\varpi\leq s$.
Take $\rho$ from Lemma~\ref{lem:phase_lengths} with $Q:=\theta s$, using its corresponding row in each case.
Write $C_0:=4.74,8.48$ respectively for the bounds on $Q/\rho$.
Use $r_\ell$ of Lemma~\ref{lem:four_biclique} for the number of cells per packing row and $\Omega_\ell$ of Lemma~\ref{lem:slot_lists} with $\kappa=\kappa_t$ for the extra cells at depth $t$.
Only at depth zero of case 1 use $\kappa=13s/2$ for this last lemma and override $F$ by $96/7$.
At depth $t$ put
\[
 s_t:=a^ts,\qquad \kappa_t:=d s_t,\qquad w_t:=(d+2)s_t,\qquad
 R_0:=\lceil2^{-j_0}s_t\rceil,\qquad u_t:=2\kappa_t w_t \beta_t,
\]
using row width $\beta_t$ as in Lemma~\ref{lem:row_widths_for_cyclic_products} with subdivision into $\Lambda$ parts.
There is a triangular phase construction on the $2^{65568}$ ordered copies of Lemma~\ref{lem:ordered_assignments}, with a further ordered factor $2^{12}$ for Lemma~\ref{lem:cycle_products}.
One may take only the transfers from source to target in Lemma~\ref{lem:direct_transfer}.
In that case even the unrestricted implementation commutes with the exact sum and raises subset weight by amounts between zero and $384$.
In both cases allow $e$ ordered factors of size $J:=2^{12}$ and put $p:=1+1/J$.
Use volume multiplicities $n_0=1$ and, for $1\leq t\leq e$,
\[
 n_t=\begin{cases}2(4p)^{t-1}&\text{in case 1},\\2^{t\bmod 2}(2p)^{\lfloor t/2\rfloor}&\text{in case 2}.\end{cases}
\]
At a node of depth $t<e$ the child widths belong to
\[
 \{u_t,R_0w_t \beta_t,\Omega_\ell u_t/F\}.
\]
The Fourier volume weighted by the square root of the width relative to $u_t$ is at most $2^V$, and at most $.0452\cdot2^V$ at depth zero in case 1.
Sparse degrees, sizes of signed flip families and bit lengths of cycle registers are at most $2^{B s_t}$.
The remaining weighted work per entry and number of sparse calls are each at most $2^{45000}(1+s_t)^{100000}$, also at a terminal node.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:phase_lengths} gives at most $\nu2^Q\leq 2^{(A_0+\theta)s}$ initial lists of length at most $20Q$ and $6.26Q$ respectively.
The signs are already included.
In both the packing and direct operations of Lemma~\ref{lem:mixed_packets} use Lemma~\ref{lem:four_biclique}, with $p_v$ and $p_v-p_u$ in place of the coordinate directions $e_v$ and $e_v-e_u$.
The endpoint and middle operations still use one coordinate per prescribed direction by the integral basis changes in that lemma.
The digit sizes and erasure ranks are unchanged.
Use the direct polynomial and erasures of Lemma~\ref{lem:weighted_erasure} with scale $s_t$.
Pad each list to the column count in its row of that lemma.
For each excess pair of occurrences of a column take its inverse square, omitting padded identities.
As in Lemma~\ref{lem:recursive_lists_for_cyclic_phases}, reduce the two arguments to half the order, negate the first and subdivide into $\Lambda$ equal parts.
This uses only the divisibility of the coordinate counts by $\Lambda^e$ and the compatible roots.
Here we use the constructions in the proofs of Lemmas~\ref{lem:row_widths_for_cyclic_products} and~\ref{lem:mixed_packets} with the width and list estimates given in this section.
The pairing of equal-order coordinates, the block phases, the signed-flip pairings and the digit operations are identities for every power of two.
For the depth bounds $e\leq\log s$ suffices, and the scalar weights and the rounding of the profile are charged explicitly here and in Lemma~\ref{lem:four_row}.
At depth $e$ the phases are trivial.

When sending one list to the next depth, attach a fresh signed flip indexed by its code to the direct monomial.
Pair the resulting direct sum with the sum over distinct codes of that flip times the child product by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
The child sum uses one term per code, even with repetitions on the direct side.
The two orders give two direct applications and two child calls.

For two lists use the separate flip families of Lemma~\ref{lem:group_cut}.
On the diagonal of the child, cycle and marker indices, at a fixed data frequency, write
\[
 D:=\sum_\alpha \theta_{i(\alpha)}\theta'_{j(\alpha)}B_\alpha,\qquad
 X:=\sum_i\theta_i P_i,\qquad \Phi_2:=\sum_j\theta'_j Q_j .
\]
Here $B_\alpha$ is the direct monomial with its coefficient and inherited operations but without the two new flips.
The indices $i(\alpha),j(\alpha)$ are its correction codes.
Take the corresponding child products $P_i,Q_j$ once each over the distinct codes on their respective sides.
They are scalars at this frequency and the new flip families act on disjoint bits unused by $B_\alpha$.
Thus $X\Phi_2=\Phi_2X$, and two applications of Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} give
\[
 X\circ(D\circ \Phi_2)=\sum_\alpha B_\alpha P_{i(\alpha)}Q_{j(\alpha)} .
\]
Apply Lemma~\ref{lem:two_list_pass} to this direct term, adding the packed correction separately on the logical copies.
There are four direct applications and four child calls, each on $J+1$ physical copies per $J$ logical copies.
These extra copies start by zero extension and require no occupied input bits.
The first depth sends only one list, so the volume reaching depth one is twice the initial volume.
Each subsequent two-list step multiplies it by $4p$, giving the displayed multiplicities.

In case 1 start with the initial row, on $6s$ columns, with budget $s/2$. Indeed $20Q=6s$.
Send one list, since the at most $s/2$ new roots give at most $48(s/2)=24s$ phases.
Thereafter use the regular row and send two lists by Lemma~\ref{lem:two_cut_codes}, whose parameter $Q$ there is the original column bound $6s$.
The two corrections multiply to the required product since every new vertex belongs to just one side.
Preserve the original order on each retained set.
The first forest has only roots and the subsequent forests satisfy the bounds in Lemma~\ref{lem:two_cut_codes}.

To count these forests put $b:=.0238$ and $c:=b/((1-b)^{-48}-1)$.
Assign weight $b$ to each leaf and $c$ to each nonleaf.
For a tree with leaves at distance $j$ from its root, let $f_j$ sum the weights, ignoring size limits.
The children form an ordered sequence for each subdivision label, with repetitions allowed.
Thus
\[
 f_0=b,\qquad f_{j+1}\leq c((1-f_j)^{-48}-1)\leq b .
\]
There is one sequence of roots per original column, including the possibility of an empty sequence.
Since $e\leq\log(20s)$, the number of forests at a fixed depth is at most
\[
 c^{-.500001s}b^{-s/2}(1-b)^{-6s}<2^{6.164s}.
\]
This verifies the list hypotheses of Lemmas~\ref{lem:group_cut} and~\ref{lem:endpoint_chunks}.
Apply those lemmas to the direct sum and to the packed correction respectively.

In case 2 always use the growing row and send one list.
Indeed $6.26Q\leq18s$ initially, and at depth $t$ there are at most $s_t$ inverse squares, giving at most $54s_t=18s_{t+1}$ phases.
Use as code the current list index and the weak composition specifying the multiplicities, in column order.
Writing $L_t$ locally for the number of lists, we have
\[
 L_0\leq 2^{2.88s},\qquad
 L_{t+1}\leq L_t\binom{19s_t}{s_t}
 \leq L_t(19^{19}/18^{18})^{s_t}<L_t2^{5.653s_t}.
\]
Consequently $\log L_t\leq2.88s_t$ at every depth since $2.88+5.653<3\cdot2.88$.
Use Lemma~\ref{lem:loose_phase} below.
Group adjacent depths $t,t+1$ starting at even $t$, leaving a final unpaired depth if necessary.
At fixed frequency and on the earlier diagonal, let $X$ be the sum realizing the direct polynomial at depth $t$, including the signed flips for its child.
Write that child as $D\circ Y+E$, with $D$ the analogous sum at depth $t+1$, $Y$ its child at $t+2$, and $E$ the signed packed correction at $t+1$.
Here $Y$ acts only on its incoming flip family with scalar phase products, so it commutes with $X$, which uses no bits of that family.
Apply Lemma~\ref{lem:paired_levels}, adding the correction at $t$ separately.
There are two direct applications at $t$, four at $t+1$, two corrections at $t+1$ and two calls to depth $t+2$, with volume factor $p$ from the extra copy.
Consequently the two levels together pass volume $2p$ to the next pair, and the second level charges two nodes with the same padding, each with two direct calls and one correction.
At an unpaired depth use the ordinary one-list pairing.
In both cases the bottom call is a sum of prescribed signed permutations, within the degree bound.

Include the additional layer markers and ternary digits with the digits in the binary encoding, so that each complete copy contains their whole Cartesian product.
Use the packing on each fixed extra address and the direct term on the whole copy.
As in Lemma~\ref{lem:mixed_packets} the external assignment costs a factor at most $1.004$.
The middle uses six changes of width $u_t$.
Changes at the ends have weight $\sqrt{R_0/(2\kappa_t)}$.
In case 1 even $2^{16384+6}(3^\ell)^2$ such changes have total weight less than one.
In case 2 this holds for the two cell sums with at most $4(3^\ell)^2$ leaves of two changes each.

Write $J_0:=4,2$ for the respective upper bounds on direct applications at a node.
By Lemma~\ref{lem:paired_shifts} each final pairing uses at most four changes of width $\Omega_\ell u_t/F$.
The weighted volume is therefore at most
\[
 1.004p_0(4J_0 H\sqrt{\Omega_\ell/F}+7)<2^V,\qquad
 H:=\begin{cases}2\cdot4\cdot384(1+2^{-12})&\text{in case 1},\\3/2&\text{in case 2},\end{cases}
\]
where $p_0:=p$ at two-list steps and at both levels of each adjacent pair, and $p_0:=1$ otherwise, and $4H$ counts full changes per direct application after summing over both assignments.
In case 2 this uses the restriction to the assigned sources and targets in Lemma~\ref{lem:loose_phase}.
At depth zero in case 1 we send one list, so $J_0=2$ suffices.
Here Lemma~\ref{lem:group_cut} also divides $H$ by three and uses $F=96/7$.
With this choice the same expression, including the additive seven, is below $.0452\cdot 2^V$.
The bounds on sparse calls and elementary work follow from the same lemmas, including the two orders at each pairing, the external assignments and the weight $\varpi\leq s$.
Use identical ordered implementations at a given depth and width.
Give all child indices priority over the cycle index and then the marker assignment index.
On the child diagonal all changes are exact, so the cycles are triangular with the required diagonal.
With those two sets of indices on their diagonals the marker assignments are triangular with the required diagonal as well.
Share the cycle and marker indices at all depths as in Lemma~\ref{lem:composition_of_triangular_batches}.
Order the $J$-valued indices after them, in decreasing order of depth, using one index for all two-list steps at a given depth or all adjacent pairs with the same starting depth.
All other operations are identical on these copies.
Indeed, on the diagonal of all earlier indices each child acts exactly and independently of the current index.
Lemma~\ref{lem:two_list_pass} or~\ref{lem:paired_levels} therefore gives triangularity and the required diagonal, successively from the deepest step to the first.
The shifts, extensions and projections on one index leave every other index unchanged.
For the operation count, a call on $J+1$ copies just repeats its component operations, so the volume ratios multiply along a branch.
In particular $4p<6$, and no degree or flip count increases.

Every expanded word preserves the data frequency.
For the transfers of Lemma~\ref{lem:direct_transfer}, omit the diagonal terms in the original lists and keep only the source to target restrictions with their transfer signs.
These are weighted partial permutations with unchanged phase lists and need no additional subset bits.
Each word contains at most $384$ original control factors, each moving its row from source to target.
Indeed the original controls occur only at the initial node, since its correction children carry only the chosen codes and flips.
In a packing word there is one such factor, and a direct word in case 1 meets the first side cycle once, with at most $k\leq384$ applications of $C\circ D$ from Lemma~\ref{lem:group_cut}.
In case 2 each direct word has one original action since each term of Lemma~\ref{lem:paired_levels} uses $X$ once.
All other factors are independent of the original controls, including any auxiliary assignments differing in off-diagonal blocks.
Thus a nonzero word raises subset weight by the number of its original control factors.
At fixed frequency each original factor commutes with the unrestricted exact sum, since equal rows give zero products in either order and distinct rows have disjoint original controls.
Consequently even the unrestricted triangular sum commutes with the exact sum.
\end{proof}

\begin{lemma}\label{lem:loose_phase}
In case 2 of Lemma~\ref{lem:four_phase} put $S:=s_t$, $\kappa:=18S$ and $w:=20S$.
The packing takes one cell sum per end with prescribed directions and each direct application uses at most two applications of Lemma~\ref{lem:paired_shifts} on the ordered copies of Lemma~\ref{lem:ordered_assignments}.
Across the two applications the total Fourier volume is at most six changes of the full width $\Omega_\ell u_t$.
The sparse degrees and flip family sizes are at most $2^{1700S}$.
These operations use fewer than $2^{200}$ sparse calls and elementary operations per entry apart from Fourier changes.
\end{lemma}
\begin{proof}
Use $R_0$ of the $2\kappa$ binary marker rows per slot for the paths.
As in Lemma~\ref{lem:endpoint_chunks}, take $2^{w+e}$ independent uniform paths with independent $4e$-bit tags, where $e:=\lceil .0001S\rceil$.
The same bounds with one interval give a choice covering at least $.999$ of the sources by paths unique at their tagged targets.
Indeed the exceptional fraction is at most $2w\exp(-R_0 2^{-100}/2)$, the miss probability elsewhere is at most $\exp(-2^{e/2})$, and the conflict bound is $2^{-2e}(1+1/R_0)^w$.
Each is below $2^{-30}$.

For each tag, list and term of Lemma~\ref{lem:weighted_erasure}, compress all its erasures using $2^{15}$ rank indices instead of $3^{15}$ digits at each, retaining all other digits.
With $\rho$ of the growing row the combined fraction of the digit space required is at most
\[
 2^{4e+(2.88+5.875)S}\rho^S<1,
\]
since $4e/S<.001$ and $2.88+5.875+.001<15\log(3/2)$.
Use disjoint injections with the same ordering for all paths.
The marker and tag still identify the path irrespective of the sizes of the assigned sets.
Between compression and expansion apply the prescribed phase product with six changes as in Lemma~\ref{lem:packing_products_of_walsh_signs}.
There are no unexpanded factors.
Retain only the designated tagged targets in the middle, using the transport of Lemma~\ref{lem:mixed_packets}.
There is no need for balance tests on intermediate addresses, since the degree bound below counts all paths.

At either end prescribe the full digits on all erased rows and separate the digit and control factor by one signed pairing as in Lemma~\ref{lem:packing_products_of_walsh_signs}.
In the cell sum split the $3^{15}$ possible endpoints according to the directions $p_v$ of Lemma~\ref{lem:four_biclique} as in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node}.
Each endpoint was already prescribed, so no additional index is needed.
Allowing all $2^{w+e}$ paths and both the full digits and the rank indices gives a degree and flip count at most
\[
 2^{(2.88+33)S+w+e}(3^{15}2^{15})^w<2^{1700S}.
\]
This counts in either direction since for fixed choices all marker and digit moves are partial permutations.

For the direct polynomial use Lemma~\ref{lem:slot_lists} with one interval and the two assignments of Lemma~\ref{lem:ordered_assignments} on the extra markers, with trivial additional labels.
Swap the prescribed digits and layers of cells with those on their matched rows and restore them as in Lemma~\ref{lem:group_cut}.
For each list, monomial and path use Lemma~\ref{lem:paired_shifts} on all slots at once, with a pure rise on unused slots.
Keep the original control, scalar and single correction flip on the shift side, together with the partial permutation of the extra marker bits determined by the path tag and round.
Since $P_{15}<2^{38}$, $6^{15}<2^{39}$ and the marker expansion in Lemma~\ref{lem:paired_shifts} costs at most $4^{3w}$, the degree and flip count are at most
\[
 2^{(2.88+8.1)S+(38+39+6)w+e'+16}<2^{1700S},
\]
including the round, path and one label per slot.
For the Fourier volume, the two orders in Lemma~\ref{lem:paired_shifts} have a total of four changes per assignment.
In the order starting with the shift side the first change acts on the input immediately after the assignment and cell swaps.
It need only run on the assigned marker sources.
In the other order the last change acts just before the inverse swaps and output projection.
It need only run on the paired marker targets.
In both cases the restriction commutes with the change, since the latter acts on cells and on the child copy space alone.
The marker restriction is independent of the cell values and of the original controls.
This saves the same volume for triangular child changes, including off the child diagonal.
By Lemma~\ref{lem:ordered_assignments} the two assigned input parts partition the full address space, and each uses equally many paired outputs.
Thus the two outside changes together have the volume of two full changes in total.
Charging both intermediate changes in full in every assignment gives $2+2\cdot2=6$ as claimed.

The operation count follows from two pairings and two endpoint trees with at most $4(3^{15})^2$ leaves each, using fewer than $2^{10}$ elementary operations and sparse calls per node.
The original controls act only at the indicated factor as in Lemma~\ref{lem:mixed_packets}.
\end{proof}

\begin{lemma}\label{lem:parallel_pass}
For one pass of Lemma~\ref{lem:involution_products_by_subset_transfers} on $d$ active rows with $A'\geq2^{100}\varpi$ bounding one sum including its restrictions, the cost before exact recovery is at most
$(1.263\sqrt d+2^{16})A'$ per entry, hence at most $1.264\sqrt d A'$ if $d\geq2^{64}$.
For exact recovery under the hypotheses there, allow $2^{20}\ell_{\rm ord}(A'+A'_{\rm ex})$ per pass in addition.
Under the hypotheses of Lemma~\ref{lem:pass_cost_before_exact_recovery}, the total cost for all passes before exact recovery is at most $12.5\sqrt\nu A'$ per entry for any of the schedules of Lemmas~\ref{lem:walsh_lengths}, \ref{lem:mixed_lengths} and~\ref{lem:phase_lengths}, keeping their list and space bounds.
\end{lemma}
\begin{proof}
For $d\geq10^8$ let $X$ have distribution $\operatorname{Bin}(d,1/2)$ and $p_d:=\max_j\Pr[X=j]$.
We have $.7978\leq\sqrt d p_d\leq.799$.
Indeed for $b\geq10000$ the quantities $\sqrt{2b}p_{2b}$ and $\sqrt{2b+1}p_{2b}$ are respectively increasing and decreasing by the consecutive ratios.
At $b=10000$ they lie between $.79787$ and $.79790$, by substitution of $p_{2b}=\binom{2b}b/4^b$.
For odd indices use $p_{2b+1}=p_{2b}(2b+1)/(2b+2)$.

Retain the weights within $.00246\sqrt d+1$ of $d/2$, with endpoints $l,\beta$.
Put $\delta:=\beta-d/2$.
The ratio to the central mass at $j$ steps from a nearest mode is at least
$1-2j(j+1)/d$ by multiplying the consecutive ratios, each at least $1-4i/d$ at step $i$.
Here $j\leq.00256\sqrt d$ so this ratio exceeds $.99998$.
The retained fraction $p$ therefore satisfies
\[
 1/256<2\cdot.00246\cdot.7978\cdot.99998\leq p
 \leq .799(2\cdot.00246+.0003)<.0042 .
\]
Use $256$ assignments as in Lemma~\ref{lem:involution_products_by_subset_transfers}.

For the $j$th deletion power on the projected input retain only weights in
$I_j:=[l-j,\beta-j]$ since every deletion lowers weight by one.
For the left insertion exponential use the same interval at depth $j$ of the descending recurrence.
Indeed every component at this depth must reach the retained output after exactly $j$ insertions.
For either recurrence use the union of consecutive intervals for a call, imposing the separate input and output projections by wire choices.
We have
\[
 \begin{aligned}
 \sum_{j\geq0}\Pr[X\in I_j]
 &=\E[(\beta-X+1)_+]-\E[(l-X)_+]\\
 &=\E[(\beta-X)_+]-\E[(X-\beta)_+]+\Pr[X\leq\beta]
 \leq \delta+1,
 \end{aligned}
\]
where the first step counts the possible $j$ at each weight, the second uses symmetry and the last uses $\E[X]=d/2$.
Passing to $I_j\cup I_{j+1}$ adds at most one in total, since the extra weights $l-j-1$ are distinct.

The rightmost exponential is projected at both ends.
In its descending recurrence use $[l,\beta-j]$, since the input is supported on weights at least $l$ and insertions never lower the weight.
This also holds after applying the unrestricted correction polynomial at the input.
The retained fractions here sum to
\[
 \sum_{j\geq0}\Pr[l\leq X\leq \beta-j]=(\delta+1)p
\]
by symmetry.
Consequently the total including accumulations is at most
\[
 256(2(\delta+2)+.0042(\delta+1)+3)(A'+4)
 \leq(1.263\sqrt d+2^{16})A' .
\]
For smaller $d$ use the original $(5\sqrt d+16)A'$ bound of Lemma~\ref{lem:walsh_single_child_row}.
By Lemma~\ref{lem:involution_products_by_subset_transfers} at most $3\cdot256$ unrestricted correction polynomials are needed, each using at most $\ell_{\rm ord}$ difference calls with scaled additions, within the stated allowance.

Next use $2^{16}$ pairs of full arrays in Lemmas~\ref{lem:walsh_lengths} and~\ref{lem:mixed_lengths}.
Both satisfy the same estimates below.
Indeed for the former the sum of cube roots of the internal marked fractions is below $.01$, hence their sum is below $10^{-6}$.
The grouping bits and the endpoint counts there leave room for the pair index, since the same partial permutations are extended over all simultaneous pairs.
Perform the three restored additions for all but one pair simultaneously, then for the last pair alone.
Indeed the intermediate storage per pair is at most $4\cdot10^{-6}$ times one full array in either construction.
Thus the unused pair supplies disjoint temporary subarrays and is restored before the second group.
For the last pair borrow from an already completed pair.
An addition in a simultaneous sweep is a direct sum of identical additions.
Use the same terms, extending their partial permutations over the pair index with the assigned disjoint addresses.
The terms, factors and number of steps are unchanged, and the additional pair bits fit $2^{10}\rho^2$ since the grouping uses fewer than $\rho^2$ bits.

For one pair measured in four full arrays, let $\mu_x$ be as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
Since $\sum_x \mu_x^{1/3}<.068$ away from the global ends, each group at such a position touches a fraction at most
$(\mu_x+.068\mu_x^{2/3})/4\leq.034\mu_x^{2/3}$.
Hence these positions contribute at most $2\sqrt{.034}\cdot.068<.0251$ per sweep to the sum of square roots of touched fractions.
Use the global endpoint count in Lemma~\ref{lem:power_of_eight_shortening} with at most $4\cdot10^{-6}$ full arrays of intermediate storage.
For $k$ simultaneous pairs measured in all $2^{17}$ arrays, multiply by $\sqrt{4k/2^{17}}$.
Thus the new sum is at most
\[
 3\sqrt2(1+2^{-8})(4\cdot.0251+\sqrt{2.000004/4}+3\sqrt{1.000004/4})<9.84.
\]
Averaging over the active rows as in Theorem~\ref{thm:single_row_reduction_bound} gives the result since $1.263\cdot9.84+2^{-4}<12.5$.
The correction allowance applies separately at each step on the active rows.

For the schedule of Lemma~\ref{lem:phase_lengths} use $2^{16}$ pairs since $2^{16}\cdot.0000041<2$.
In units of a single full array the square roots of the touched sizes at internal groups sum to less than $.029$ per sweep.
Indeed assign transfers at the global ends as before, then give the two first-level positions priority over all remaining positions, taking one of the two first-level positions first.
The one group assigned the transfer between these positions touches at most $.000004+10^{-10}$ arrays.
At most two other groups there each touch at most $.000002+10^{-10}$.
For the remaining internal positions use the same cube-root estimate as above, with $\mu_x^{1/3}<.0005$.
The total is bounded by
\[
 \sqrt{.000004+10^{-10}}+2\sqrt{.000002+10^{-10}}
 +2\cdot.051\sqrt{.051+.0005}<.029 .
\]
Thus on normalizing by the $2^{17}$ arrays the sum over the two groups of pairs is at most
\[
 \frac{3(1+2^{-8})}{\sqrt2}
 (4\cdot.029+\sqrt{2.0000041}+3\sqrt{1.0000041})<9.84 .
\]
The endpoint flips and reflections are performed outside all passes.
The same averaging and correction estimates apply, with $1.263\cdot9.84+2^{-4}<12.5$.
\end{proof}

\begin{lemma}\label{lem:graded_pass}
Use the schedule of Lemma~\ref{lem:phase_lengths} or~\ref{lem:walsh_projected} on $\nu\geq2^{64}$ rows as in Lemma~\ref{lem:active_rows_under_a_common_schedule}.
For triangular computation we can take a sum of square roots of touched fractions less than $4.534$.
Use the simultaneous additions of Lemma~\ref{lem:direct_transfer} on each pass.
On the diagonal of all earlier verification indices the resulting computation is triangular with the required diagonal on the occupied copies.
At a further cost factor of at most $1/.9999$ the new order has at most $2^{30}(1+\rho)^2\sqrt\nu$ levels.
Within each level all copy labels are restored.
For the schedules of Lemmas~\ref{lem:walsh_lengths} and~\ref{lem:mixed_lengths} the same conclusions hold with $4.60$ in place of $4.534$.
\end{lemma}
\begin{proof}
Work on the diagonal of the earlier indices, including those of all child computations.
For the projected schedules the two internal top positions and the bounds on all remaining marked fractions in Lemma~\ref{lem:parallel_pass} are the same by Lemma~\ref{lem:walsh_projected}.
Use the $2^{16}$ pairs of Lemma~\ref{lem:parallel_pass}, with the last pair supplying disjoint temporary subarrays for all other pairs.
Write $\Omega$ for the complete involution implemented by the graph, before any outer flips and reflections.
For one addition on each of these other pairs use only $L_0^{-1}$ followed by $L$ as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
If the source, target and temporary arrays have inputs $x,z,y$ respectively, the result has the form
\[
 (x,z,y)\longmapsto (x,z+\Omega x,y+Ax)
\]
for some $A$.
Indeed when $x=0$ the two sweeps cancel, and on $(x,0,0)$ the first sweep does nothing and the second gives the required transfer.
For the two additions use disjoint temporary arrays of relative size at most $f:=.0000041$ each, measured in units of one full array.
They fit since $2\cdot2^{16}f<2$.

Give the two sides of every such pair levels zero and one respectively.
On the main arrays use two additions, together with signs and swaps, by the identity
\[
 \mathcal S\mathcal B(\Omega)\mathcal S\mathcal B(\Omega)\mathcal S
 \begin{pmatrix}-I&0\\0&I\end{pmatrix}
 =\begin{pmatrix}\Omega&0\\I&\Omega\end{pmatrix},
\]
which follows from $(\mathcal S\mathcal B(\Omega))^3=\operatorname{diag}(\Omega,\Omega)$.
Give both sides of the last pair level two.
They have received only additions from the earlier levels.
Now implement $\Omega$ on both of them by the three fully restored additions, using one of the other pairs for temporary arrays and restoring it exactly.
The outer flips and reflections preserve every level.
Hence on the whole row, each diagonal level is correct and every error strictly increases the level.

To count the passes, write $C$ for the transfers from the input to internal positions, $B$ for those from internal positions to the output, $D$ for the direct transfer and $W$ for the internal sweep.
Assign $D$ to the input end.
The two sweeps of a main addition are
\[
 z\gets z-By,\quad y\gets W^{-1}y,\quad
 (y,z)\gets(y+Cx,z+Dx),\quad y\gets Wy,\quad z\gets z+By .
\]
In particular $A=WC$ and $\Omega=D+BWC$.
The last operation of the first addition and the first operation of the second addition have different recipients after accounting for the intervening swap.
They also read disjoint temporary arrays.
Perform them as one addition, moving the intervening signed permutation to the outside by conjugation.
Indeed both transfers use $B$ with signs, so extend each of its weighted partial permutations to the two disjoint copies with the appropriate signs.
The source and target sets of this combined addition are disjoint, giving a single transfer as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}.
This keeps the same bound on the number of terms and on their lengths.

Each main addition now contributes one pass touching at most $2+f$ arrays and one unshared end touching at most $1+f$.
The combined end touches at most $2+2f$.
With the four internal sweeps and the last pair treated separately as in Lemma~\ref{lem:parallel_pass}, put
\[
 E:=3\cdot2^{-8}(4\cdot.029+\sqrt{2+f}+3\sqrt{1+f}) .
\]
After normalization the sum of square roots of touched fractions is at most
\[
 (2\sqrt{2+f}+2\sqrt{1+f}+\sqrt{2+2f}+4\cdot.029+E)/\sqrt2<4.534 .
\]
The number of passes has not increased, so it is at most $J:=2^{22}\rho^4$.

For Lemmas~\ref{lem:walsh_lengths} and~\ref{lem:mixed_lengths} use exactly the same pairing and two additions.
The internal storage is below $4\cdot10^{-6}$ full arrays.
By Lemma~\ref{lem:parallel_pass} the contribution of one internal sweep, measured in four full arrays, is below $.0251$.
Thus in the units of one array replace $.029$ by $2\cdot.0251=.0502$ in both formulas above.
This gives a bound below $4.60$, with the same number of passes and the same level argument.
On the earlier diagonal use Lemma~\ref{lem:direct_transfer} on each touched part, with the signs of the actual additions.
These parts form a partition by Lemma~\ref{lem:active_rows_under_a_common_schedule}.
Each pass therefore gives the original simultaneous additions and restores the signals.
The final action on each row cannot decrease its level $l\in\{0,1,2\}$, and gives the required operation with every label restored on equality.
Order by the sum of these levels.
For independent uniform copy labels this sum has variance at most $\nu$ since each level has variance at most one.
Retain levels within $100\sqrt\nu$ of the mean.
By Chebyshev's inequality these contain at least a $.9999$ fraction of all labels and use fewer than $2^{30}(1+\rho)^2\sqrt\nu$ levels.
Extend by zeros before the program and project back at the end, which preserves the diagonal.
\end{proof}

\begin{lemma}\label{lem:independent_row_controls}
In the weighted model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} take $d$ separate registers of sides at most $N$ and one shared binary register $z$.
Consider the sum over the $d$ registers of maps with at most $h$ terms each, for positive integers $d,h$.
Each term applies a partial permutation to its register and a prescribed binary shift to $z$, with a scalar depending on both input labels.
On a given register, every term either fixes the local label where defined or goes from a common source set to a disjoint target set.
Put $D:=dh^2$.
There is an exact implementation with at most
\[
 2^{4000}(1+\log D)^{300}\varpi
 \quad\text{gates per entry and}\quad
 2^{2^{60}}(D^{1.01}+dh\log(2N))
 \quad\text{additional occupied bits}.
\]
\end{lemma}
\begin{proof}
For the terms fixing the local labels, fix all those labels and use Lemma~\ref{lem:shift_recursion} on at most $dh$ shifts.
For the remaining terms, separately on each register use the $h$ sites of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}, padding by zeros.
Complete each local partial permutation to a permutation and include its domain test in its coefficient.
At symbol $\iota$ let the middle operator apply the weighted shift of $z$ of term $\iota$, with coefficient evaluated at the local input.
Use just one copy of $z$ throughout.

Form one double commutator on the sums of $\mathcal H,D_\iota$ and $\mathcal Y$ over all sites and registers, with the middle terms selected by their symbols.
Here $D_\iota$ denotes the weighted action at symbol $\iota$.
This gives a sum of double commutators, one per site.
Indeed the outer and inner flip operators commute with all operations on different sites, since their permutations do not use $z$.
No commutation of two middle terms is necessary.
On each register the selected block of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} therefore gives its required map on the selected copies.
In particular the middle coefficient sees the input before the completed permutation acts.

Round the number of copies up to a power of two separately for each register.
In evaluating the sum first fix which registers are in the padding, omitting their terms and acting identically on these registers.
Use the selected fraction bound $1/64$ of Theorem~\ref{thm:exact_sparse_translations}.
In each of at most $128$ batches per register send the source labels of the assigned copies to the corresponding selected inputs and their target labels to the corresponding selected outputs.
These assignments extend jointly to a permutation on the enlarged register by disjointness.
Use the same batch number on all registers, with empty assignments allowed.
Lemma~\ref{lem:local_block} extracts the sum of these blocks, conjugating back by the product of the permutations.
Indeed its proof only needs the local projections to commute with the operators on all other registers, which holds also with the common $z$.
Adding the batches restores every copy and charges only $128$ batches in total.

On fixing the site symbols and local labels, the middle sum uses at most $dh$ shifts as before.
The two flip sums use a single cube of at most $D$ bits, by fixing the invariants of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} and conjugating by the product of the site permutations when needed.
Pad to a power of two at most $2D$ and restrict by the same diagonal commutator.
The site arrays and padding use at most $10D+dh\log(2N)$ additional bits by Theorem~\ref{thm:exact_sparse_translations}.
Lemmas~\ref{lem:shift_recursion} and~\ref{lem:cube_near_linear} add at most
$2^{2^{59}}D^{1.01}+2^{2^{58}}(2D)^{1.0005}$ bits.
There are at most $128\cdot8\cdot4$ products, each with two restricted flip sums and a middle call.
Each flip sum costs at most $2^{80}(1+\log D)^{70}$ per entry, since $1+\log(2D)\leq 2(1+\log D)$.
The asserted bounds follow including the initial diagonal terms and all projections and additions.
\end{proof}

\begin{lemma}\label{lem:monotone_pass}
In Lemma~\ref{lem:parallel_pass} suppose the sums agree with the prescribed sums on the diagonal of their ordered indices.
Allow every insertion word to raise weight by any integer from zero through $384$, and every deletion word to lower it by such an amount.
It suffices to have the restriction cost on common intervals of weights, with independent projections of inputs and outputs within that interval.
The triangular bounds still hold.
For exact recovery retain the commutation hypothesis of Lemma~\ref{lem:involution_products_by_subset_transfers} and the exact sum bound.
Then an additional $2^{24}\ell_{\rm ord}(A'+A'_{\rm ex})$ per pass suffices.
\end{lemma}
\begin{proof}
For a triangular answer use the original recurrences with all projections unchanged.
Every intermediate operation is triangular, so correctness requires only the computation with every index on its diagonal.

For exact recovery write $L:=\ell_{\rm ord}$ and $\widetilde{\mathcal D}=\mathcal D+N$ on the unrestricted subsets, with $N^L=0$.
By commutation and $\mathcal D^{d+1}=0$, the power $\widetilde{\mathcal D}^{j}$ is zero for $j\geq d+L$.
Every surviving term in its binomial expansion changes weight in the specified direction by an amount between $j-L+1$ and $j+383(L-1)$, since fewer than $L$ factors are $N$ and each remaining factor changes weight by exactly one.
Thus the finite exponential correction in Lemma~\ref{lem:involution_products_by_subset_transfers} remains valid.

As in Lemma~\ref{lem:involution_products_by_subset_transfers}, apply the correction before each insertion exponential and after the deletion exponential.
For deletion take powers up to $d+L-1$.
For insertion start the recurrence with $w_{d+L}=0$.
For deletion and left insertion replace $I_j$ of Lemma~\ref{lem:parallel_pass} by
\[
 [l-j-384L,\beta-j+L].
\]
For the rightmost insertion use $[l,\beta-j+L]$ by monotonicity, also after the exact correction.
These windows contain all weights reachable in the deletion powers and all relevant inputs to the remaining $j$ insertions, respectively.
Indeed removing the insertion projections in order from the output backwards leaves precisely the unrestricted $j$th power acting on each discarded component, which therefore contributes zero.
Passing to the union of consecutive windows as before, the total increase in the sum of fractions is at most $385L$ per exponential.
For each weight and each of the two shifted ends, the extra indices $j$ number at most the displacement of that end.
For $d<10^8$ use the two assignments of Lemma~\ref{lem:involution_products_by_subset_transfers}.
For each exponential use its original upper cutoff increased by $L$ and clipped at $d$.
For every weight this adds at most $L$ active indices by the same count.
Thus the enlargement costs at most $3\cdot256\cdot385L(A'+4)$ per entry.
Including the unrestricted corrections of Lemma~\ref{lem:parallel_pass} gives the claim.
\end{proof}

\begin{lemma}\label{lem:exact_signal_recovery_on_active_rows}
Use the source and target decomposition of Lemma~\ref{lem:direct_transfer} with $1\leq d\leq\nu$ active rows and $\nu\geq2^{64}$.
Write $T_i$ for the row transfers, $S:=\sum_i T_i$ and use a common order of length $h$ on additional labels.
Assume that the exact $T_i$ act identically on those labels and the following bounds hold per entry.
\begin{itemize}
\item An operator $X$ commuting with $S$ costs at most $A$. It raises subset weight by amounts in $\{0,\ldots,384\}$ and $X-S$ is strictly forward on the order.
\item The exact $S$ costs at most $A_{\rm ex}$.
\item Each $Y_i=T_i+D_i$ has the same subset transitions as $T_i$. The difference $D_i$ is strictly forward and commutes with $T_j$ for $j\ne i$. On each transition $Y_i$ costs at most $I_0$ times the sum of the two endpoint dimensions, including the ordered labels.
\end{itemize}
With $\lceil\log\nu\rceil$ further occupied bits, for any $0<\delta\leq1/4$ the simultaneous additions $\prod_i(I+T_i)$ costs at most
\[
 .501\sqrt d(\delta(A+2)+
 \frac{2I_0+2^{25}(1+\log\nu)^2}{\delta})
 +2^{20}h(A+A_{\rm ex}+2)
\]
per entry, exactly on all labels, with the weights of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}.
\end{lemma}
\begin{proof}
We adapt the two systems in the proof of Lemma~\ref{lem:subset_shears_for_commuting_transfers}.
Choose $q=2m+1$ by Lemma~\ref{lem:exponential_of_a_signal_shift} for the costs $A+2$ and
$B:=2.0004I_0+2^{24}(1+\log d)^2$.
Use the $q$ signals and $M,R$ of Lemma~\ref{lem:commuting_subset_transfers_on_signal_copies}.
Write $Z:=\exp S=\prod_i(I+T_i)$.
At subset $U$ put $n_U:=d-|U|$.
For the $q$ inputs $v$ consider $d+q$ components $w$ determined by
\[
 w_i(U)=Y_i w_i(U\setminus\{i\})\quad(i\in U),\qquad
 (Mw)_k(U)=0\quad(k\leq n_U),\qquad Rw=Zv.
\]
Here $Y_i$ denotes the corresponding transition.
The last values are unknown for now.
Given them, this system has a unique solution by increasing weight and the square minors of Lemma~\ref{lem:circuits_for_cauchy_submatrices}.

Apply $Z^{-1}$ componentwise, denoting the results by hats.
The zero conditions persist since the sets on which row $k$ vanishes are closed under taking subsets.
The returns become $R\widehat w=v$.
Writing $u_i$ for the part of $w_i$ on sets missing $i$, we have
\[
 \widehat w_i=Z^{-1}(I+Y_i)u_i=(I+D_i)\prod_{j\ne i}(I-T_j)u_i
\]
by $T_iY_i=0$ and the commutations.
Thus the incoming rule now uses $D_i$.
The scalar solves act identically on the order, so each path of dependence uses at most $h-1$ transitions.

First compute the values $b_k(U):=(M\widehat w)_k(U)$ for $n_U<k\leq n_U+q$.
Partition weights into consecutive blocks of $4096h$ integers with a common shift, clipped at the ends.
Include with each block the preceding $h-1$ weights where available.
All identities above hold on each enlarged interval with restricted transitions, since paths only increase weight.
On the original block the hatted solution agrees with the full solution by the path bound.
Compute the local returns by the restricted $Z$, solve the original system locally using $Y_i$, and form the next $q$ rows of $Mw$.
Then apply the restricted $Z^{-1}$ to those rows and retain the original block.
For a fixed $k$ only weights with $k-q\leq n_U\leq k-1$ matter, since earlier values vanish and later ones cannot contribute.
For the local inverse place these rows in $q$ coordinates by residue modulo $q$, intersecting each range with the enlarged interval.
These ranges are disjoint within each coordinate.
For each of two alternating classes of blocks, apply both local exponentials by their polynomials through degree $4097h-1$, masking the last weight of each interval before each exact sum.
This also handles adjacent intervals since $S$ raises weight by one.
The cost is at most $4\cdot4097h(A_{\rm ex}+2)$ per entry.

Now apply $Z$ to $b_k$ globally within the same ranges to recover the next $q$ rows of $Mw$.
Together with the zero rows these determine $w$ by a second solve with the incoming $Y_i$, after which we return $Rw$.
For this global application place row $k$ at $U$ in signal $k-n_U-1$ as in Lemma~\ref{lem:commuting_subset_transfers_on_signal_copies}.
With $J$ the shift of Lemma~\ref{lem:exponential_of_a_signal_shift}, the required action is $\exp(J\otimes S)$.
Since $S$ commutes with $X$ and $(S-X)^h=0$, we have
\[
 \exp(J\otimes S)=\exp(J\otimes X)
 \sum_{j=0}^{h-1}\frac{J^j\otimes(S-X)^j}{j!}.
\]
The identity holds by the binomial formula since $J^q=0$.
Only the exact $S$ needs to raise subset weight by one for the row interpretation of the left side.
Evaluate the correction on the right by descending powers with Horner's rule, using at most $h(A+A_{\rm ex}+2)$ per entry, since the shift is a wire selection.
For the other factor apply Lemma~\ref{lem:exponential_of_a_signal_shift} at cost at most $m(m+1)(A+2)/q$ per entry.

Each solve and extraction takes at most four maps of Lemma~\ref{lem:circuits_for_cauchy_submatrices} and $4d$ additions per address.
Every address occurs at most twice locally and once globally, giving a charge below $(d/q)2^{24}(1+\log d)^2$.
Choose the common shift uniformly modulo $4096h$.
Each transition has expected local multiplicity at most $1+1/4096$ by counting enlarged intervals containing its source.
Fix a shift with cost at most this average.
The two solves together therefore cost at most $(2+1/4096)dI_0/q$ for individual transitions.
Indeed for each $i$ its transitions pair every space missing $i$ with the corresponding space containing $i$, so the sums of endpoint dimensions add to the full dimension.

Partition the extra copies into groups of $q$, padding the last with zeros at relative cost at most $1+2^{-31}$.
Before padding the cost apart from the local exponentials and the correction is bounded by
\[
 \frac{m(m+1)}q(A+2)+\frac dq B
 \leq\frac{\sqrt d}2(\delta(A+2)+B/\delta)
\]
by Lemma~\ref{lem:exponential_of_a_signal_shift}, since $1+1/8192<1.0002$.
Use $(1+2^{-31})1.0002/2<.501$.
The local exponentials and correction fit the surcharge since $(1+2^{-31})(4\cdot4097+1)<2^{20}$.
\end{proof}

\begin{lemma}\label{lem:grouped_additions}
Suppose $a$ independent rows each carry an addition $I+T_i$ from a source set to a disjoint target set, on the union of the two sets.
Suppose one of the two sides, the same side on every row, has relative size at most $f$.
Use independent uniform row labels for volume estimates.
For any integer $g\geq2$ one can perform the product using the following operations.
\begin{enumerate}
\item[(a)] One simultaneous addition on $\lfloor a/g\rfloor$ disjoint groups of $g$ rows, with each group transfer a sum of restrictions of the original $g$ transfers from a common source set to a disjoint target set.
\item[(b)] At most $3g$ simultaneous additions on individual rows, each having an expected number of active rows at most $(a/g)gf$, and one simultaneous addition on fewer than $g$ remaining rows.
In each of the first $3g$ additions the active set depends only on the rows left unchanged by that addition.
\end{enumerate}
\end{lemma}
\begin{proof}
Set aside the remaining rows and process equal positions in the full groups simultaneously.
First suppose the smaller side is the source.
Within a group index each sector by the set $S$ of rows still on their source side.
Every transition removes one element.
Write $P$ for the following sequence in order $i=1,\ldots,g$.
Apply the addition in row $i$ only if some row with larger index is on its source side.
Let $B$ be the sum of the transfers in row $i$ from $S=\{i\}$ to the empty sector, over all $i$.

Starting in a nonempty $S$, the largest member cannot be removed by $P$.
Every smaller member can be removed, since the largest one is still present.
In particular precisely one term of $P$ reaches a singleton sector, by removing every member except the largest.
Thus $BP$ gives the entire contribution from nonempty sectors to the empty sector in $\prod_i(I+T_i)$, with each product occurring once.
Also $P$ acts as the identity on the empty sector.
Consequently $P^{-1}(I+B)P=I+BP$.
To finish, apply the original additions in order, each time requiring some other row to be on its source side.
This gives the full product between nonempty sectors, since no path between them can pass through the empty sector.
It also leaves the empty sector unchanged.

There are three sequences of $g$ ordinary additions, counting the inverse of $P$ in reverse order with opposite signs.
Every test involves only the other rows of its group, and passes with probability at most $(g-1)f$ by the union bound.
This proves the estimates.
If the smaller side is the target, apply the identity to the formally transposed transfers and transpose the factorization back.
The resulting factors use the original transfers with the same tests on other rows, and the group transfer has its two sides reversed.
This is a matrix identity and requires no transposition of an implementation.
\end{proof}

\begin{lemma}\label{lem:four_row}
Use the mixed setting of Theorem~\ref{thm:single_row_reduction_bound} with the parameters and size conditions below in place of those there.
For a sparse map of degree $\sigma_{\rm deg}$ with ordinary controls of side $N_c$ and shared shifts as in Lemma~\ref{lem:shared_shifts}, suppose its exact cost per entry and reserve in bits are bounded respectively by
\[
 2^{Z'}(1+\log \sigma_{\rm deg})^{P'}\varpi,\qquad
 C'(\sigma_{\rm deg}^\alpha+\sigma_{\rm deg}\log(2N_c)),
\]
where $Z',P'\geq0$, $C'\geq1$ and $1\leq\alpha\leq1.1$.
For the choices in Lemma~\ref{lem:four_phase} put
\[
 U':=2^{Z'+50000}(1+40000s^{2.8})^{P'+100020},
 \qquad \sigma:=40000s^{2.8}/\log \nu,
\]
\[
 (\beta,\eta,R):=
 \begin{cases}
 (1.996,1.996,2^{23.10}) &\text{in case 1},\\
 (\sigma,\sigma,2^{13.06}) &\text{in case 2}.
 \end{cases}
\]
For an integer $b\geq1$ require $x/\nu\geq(bU')^2$.
At depths $0\leq t<e$ we may use base widths
\[
 x/(\nu \varpi^{21})\leq u_t\leq L_0^*(C_0d/\theta)^2(a^2/\Lambda)^t x/\nu.
\]
Here $L_0^*:=1.004(d+2)/d$. Use $(20s)^{17}$ in place of $\kappa^4$ in the exact recovery surcharge of Theorem~\ref{thm:single_row_reduction_bound}.
The triangular bound $R(1+z)\sqrt x$ and this surcharge hold.
For a triangular computation alone one may instead take
$R=2^{21.70},2^{11.67}$ respectively, with one additional order of at most $2^{50}s^2\sqrt\nu$ levels on occupied labels, placed last.
In counting $\ell_{\rm ord}$, a level with multiple copies on which the diagonal action is exact counts once.
For $T:=\lceil \nu^\beta/b\rceil$ the space apart from the children is at most
\[
 2^{200}x/\nu+\nu^\eta+C'(T^\alpha+T\nu^{.001}).
\]
Include one additional factor $2^{65580+12e}$ in $\ell_{\rm ord}$ at this node, using $65580+12e$ of the control bits for it. Unused indices are passive copies. Use one child type for each distinct width multiplier at each depth as in Lemma~\ref{lem:four_phase}.
Also include the two children of widths $v$ and $256v$ for the padded first halves of one row and of a group of rows, where $x/(1024\nu)\leq v\leq.502x/\nu$.
\end{lemma}
\begin{proof}
In both summands defining $n_i$ in Lemma~\ref{lem:row_widths_for_cyclic_products}, round to multiples of $\Lambda^e$ in place of $\varpi^{20}$.
Take the integer number $\rho^2$ of blocks per row and the schedule of Lemma~\ref{lem:phase_lengths} with $Q=\theta s$.
Thus $\kappa_0/\rho\leq C_0d/\theta$ and $\rho\leq20s$.
The phases in a path are determined by the signed lists without private bits, and the external reflections are combined with the endpoint permutations.
Partition by the active rows of each pass as in Lemma~\ref{lem:active_rows_under_a_common_schedule}.
For the main pairs in Lemmas~\ref{lem:parallel_pass} and~\ref{lem:graded_pass}, use Lemma~\ref{lem:grouped_additions} with $g:=256$ whenever a pass connects just a full endpoint and the internal arrays.
Here one side occupies at most $f:=.0000041$ times the other, also for a combined pass on two disjoint copies.
Use the entire indicated sides even for zero entries.
For the ordinary additions in Part (b), partition further by fixing the controls of the rows not scheduled at that position.
The selected rows then have the full product of their touched sets.

In the extra summand at order $\varpi$ replace $x$ in the numerator by $x/1024$.
Then $\beta_0\leq .502x/(\nu \rho^2)$, since the two unrounded terms give at most $(1/2+1/1024)x/(\nu \rho^2)$ and $2\varpi^{20}(1+e)^2$ fits the remaining allowance by $\varpi\leq s$ and $x/\nu\geq(U')^2$.
We have
\[
 \frac{(e-t)x}{1024e\nu \rho^2\Lambda^t}\leq \beta_t\leq \beta_0/\Lambda^t,\qquad
 u_t=2\kappa_t w_t \beta_t .
\]
The lower width bound follows from $\kappa_t\geq \rho$ and $1024e\Lambda^{e-1}\leq \varpi^{21}$, and the upper bound follows from $\kappa_t=a^t \kappa_0$ and $2\cdot.502w_t/\kappa_t=L_0^*$.
The cells use at most $(r_\ell+\max_t\Omega_\ell+2^\ell)\sum_t u_t\leq2^{200}x/\nu$ bits since $\ell\leq33$, $u_t\leq2^{29}(a^2/\Lambda)^t x/\nu$ and $a^2/\Lambda\leq1/6$.
There are at most $8(20s)^3$ nodes including the last sparse calls, since their counts at depth $t$ are at most $6^t$ and $e\leq\log(20s)$.

Use Lemma~\ref{lem:row_reduction_work_and_space} for the markers, digits and original controls, with a fresh family of flips for each split.
The ordinary controls have at most $2^{110}\nu s^{11}$ bits, and at most $2^{110}s^{11}$ after omitting the original row controls.
Indeed $a^e\leq 3^e\leq \varpi^{1.8}\leq s^{1.8}$ gives $\kappa_t\leq24s^{2.8}$ and $w_t\leq26s^{2.8}$.
Allow markers and digits on $(1+2^{28})2\kappa_t w_t$ rows per node with the binary encoding of Lemma~\ref{lem:marker_assignments_and_ternary_digit_encoding}, and at most $2^{10}\rho^2+1$ original bits per row.
The extra marker and verification labels require fewer than $2^{18}+12e$ bits per node within this allowance. The cell values are fixed on each sparse slice.

For a sparse call containing the original row action, let $\Gamma_i$ be its weighted partial permutation for the initial list $i$, with any input and output restrictions imposed on that permutation.
There are at most $L_0:=\nu2^Q$ such indices.
All other operations in the call are independent of the original row controls.
Write $B_i$ for their sum at index $i$, retaining all branch indices, data translations and previously assigned signed flips and cycle shifts.
As in Lemma~\ref{lem:walsh_two_rows}, use a fresh family of signed flips to form
\[
 (\sum_i\theta_i \Gamma_i)\circ
 (\sum_i\theta_i B_i)=\sum_i \Gamma_i B_i
\]
by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}, since every $\Gamma_i$ commutes with every $B_j$.
The new pairing involves only sparse calls.
The first sum has degree at most $L_0$.
The second has degree at most $2^{Bs_t}\leq2^{B a^e s}$, since Lemma~\ref{lem:four_phase} counted indices including the initial list before testing whether its partial permutation is defined.
In particular its two endpoint estimates count every permitted list and path independently of the original row addresses.
Use only the transfers of Lemma~\ref{lem:direct_transfer} in both the triangular and the exact calculation.
For a group addition regard a group as a single register, assigning unused sectors to its source side with zero action.
Each original control factor $\Gamma_i$ is a weighted partial permutation from source to target on one register, with only the restrictions of Lemma~\ref{lem:grouped_additions} added.
The original list count remains at most $\nu2^Q$ since each row contributes its own terms just once per sum.
The commutation argument of Lemma~\ref{lem:four_phase} holds on these registers too.
At fixed frequency factors on the same register have zero product in either order, and different registers are disjoint.
Thus even off the earlier diagonal the sum still commutes with the exact transfer sum and raises the subset weight on registers by at most $384$.

Implement $\sum_i\theta_i \Gamma_i$ by Lemma~\ref{lem:independent_row_controls} with at most $\nu$ registers, $h=256\lceil 2^Q\rceil$ and $\log N\leq2^{18}\rho^2$.
Only the signs of the flips depend on the shared bits.
This implementation is exact on the entire product of the touched sets.
Any masks needed for the local exponentials of Lemma~\ref{lem:exact_signal_recovery_on_active_rows} are applied at the ends of a full sum.

Each remaining term prescribes a fixed binary shift on the shared register of flips and cycles.
The coefficient may depend on that register, including the tests in Lemma~\ref{lem:cycle_products}.
The ordinary control edges and the data translations are independent of the shared bits.
Thus Lemma~\ref{lem:shared_shifts} applies with ordinary controls alone.
Write $N_0$ for their side with the original rows, $N_1$ for their side without those rows and $N_{\rm all}$ for the full control side.
The separation uses at most ten calls and one new family per old sparse call. Counting also the cycle registers gives
\[
 \begin{aligned}
 \log(2N_0)&\leq 1+2^{110}\nu s^{11}\leq \nu^{1.001},\qquad
 \log(2N_1)\leq 1+2^{110}s^{11}\leq \nu^{.001},\\
 \log(2N_{\rm all})&\leq \log(2N_0)+8(20s)^3 2^{45010}(1+18s^{2.8})^{100000} 2^{B a^e s}
 \leq \nu^\eta/2 .
 \end{aligned}
\]
Also $2^{B a^e s}\leq \nu^\beta$.
Indeed $\log \nu\geq A_0s-U_* A_0-1$ and $s\geq2^{131072}$.
In the first case use $13.275<1.996\cdot6.651$.
In the second use $1700a^e s\leq30600s^{2.8}$.
For the local row implementation, $D\leq2^{18}\nu 2^{2Q}$ in Lemma~\ref{lem:independent_row_controls}.
Its reserve fits the unused $\nu^\eta/2$.
Indeed in case 1 we have $D\leq \nu^{1.3}$ since $\theta\leq.6$ and $A_0\geq 6$.
In case 2 we have $D\leq 2^{6s}$ and $\nu^\eta=2^{40000s^{2.8}}$.
In both cases $\log(2N)\leq 1+2^{18}(20s)^2$ and $s\geq 2^{131072}$.
For all remaining sums apart from the local row implementation use at most $b$ classes with at most $T$ matchings each.
Count parallel terms separately, add the results and reuse the reserve.
This gives the stated space bound with $T\leq2^{40000s^{2.8}}$ since $\log \nu\leq A_0s$.
The factor $U'$ covers all calls in one class, including the weight $\varpi\leq s$, the ten calls and accumulation.
In particular the local row call is needed just once per occurrence, with $\log D\leq40000s^{2.8}$, and its $2^{4000}(1+\log D)^{300}$ factor fits the extra powers in $U'$.

Put $c_0:=.0452$ in case 1 and $c_t:=1$ for all other depths and throughout case 2.
By the depth-zero volume bound and the multiplicities of Lemma~\ref{lem:four_phase} we have
\[
 \sum_{t<e} c_t n_t(a/\sqrt \Lambda)^t\leq
 \begin{cases}
 .0452+2/(\sqrt{48}-4p)<.73 &\text{in case 1},\\
 (1+6/\sqrt{54})/(1-18p/54)<2.73 &\text{in case 2}.
 \end{cases}
\]
With $K:=.73,2.73$ respectively and normalized child cost at most $z$, the width bound gives a cost per entry for one sum at most
\[
 A':=bU'+2^V K\sqrt{L_0^*}(C_0d/\theta)\sqrt{x/\nu}z .
\]
With exact children, use the same formula with $z_{\rm ex}$ and multiply by $2^{65580+12e}$ for an exact sum.
Indeed evaluate the triangular computation separately on the input of each joint verification label of Lemma~\ref{lem:four_phase}, with zeros at all other labels, retaining only that same output label.
This projects the whole sum onto its diagonal once, irrespective of the number of direct applications.
All child verification spaces are now passive copies.

For the first bounds use the schedule of Lemma~\ref{lem:parallel_pass}.
For the triangular computation apply Lemma~\ref{lem:direct_transfer} on the diagonal.
For exact recovery use Lemma~\ref{lem:exact_signal_recovery_on_active_rows} with $h=\ell_{\rm ord}$ on each active part.
Indeed the unrestricted transfer sum of Lemma~\ref{lem:four_phase} satisfies the commutation and weight hypotheses even off the diagonal.
With $A'_{\rm ex}$ the exact sum bound just obtained, the additional charge over all passes is at most
\[
 2^{32}\rho^4\cdot2^{20}\ell_{\rm ord}(A'+A'_{\rm ex}+2).
\]
There are at most $3g+2<2^{10}$ passes per old pass, counting disjoint control parts by their relative volumes. This fits the asserted surcharge by $2^{65580+12e}\leq s^{13}$, $\rho\leq20s$, $bU'\leq\sqrt{x/\nu}$ and the bound $F_*<2^{43}$ below.

For the smaller triangular alternative use the schedule and order of Lemma~\ref{lem:graded_pass}.
Since $\rho\leq20s$, the stated level bound follows.
Put $W:=\sqrt{x/\nu}$ and
\[
 F_*:=2^V K\sqrt{L_0^*}(C_0d/\theta),\qquad
 \delta:=2^{-20.61},2^{-10.57}
\]
respectively.
Here $z$ also bounds the normalized cost of the additional child.
The transfer sum has cost $A'\leq (1+F_*z)W$.
In the triangular calculations the sums need only be correct on the earlier diagonal, since all interspersed maps on the signals and subsets act identically on the earlier indices.

For an individual register of $l=1$ or $g$ rows take the first halves of all its blocks together, with padded width $lv$ where $v:=\rho^2\beta_0$.
Thus $W^2/1024\leq v\leq.502W^2$.
Use just one joint change and its inverse at width $lv$ as in Lemma~\ref{lem:walsh_individual}, on sources and targets respectively.
Indeed at fixed first frequencies every term translates the second halves of its own row, and the tests use only the controls.
This restores all padding on the diagonal.
Even off the diagonal the implementation acts only on this register's rows and the auxiliary registers, with the same source and target restrictions.
Thus the difference from the exact transfer is strictly forward on the common order and commutes with the true transfers of every other register.

At fixed first frequencies apply Theorem~\ref{thm:exact_sparse_translations} with at most $2^{Q+8}$ terms, using the full active space of this register.
The reserve is at most
$2^{5420}(2^{2.1(Q+8)}+2^{Q+8}(1+2^{18}\rho^2))$, within the local allowance since $Q\leq.6s$ in case 1 and $Q\leq2.87s$ in case 2.
The cost including signs is at most $2^{90}(9+Q)^{70}+2^{21}\varpi<U'/4$.
The new register and $\lceil\log\nu\rceil$ signal bits fit the space bound since the cell estimate uses less than $2^{199}W^2$.
Charging the two changes on disjoint sides gives the rate per entry of the active register
\[
 I_0/2+2^{25}(1+\log\nu)^2
 \leq.5\sqrt{.502l}Wz+U'/8+2\varpi+2^{25}(1+\log\nu)^2
 \leq .356\sqrt l W(1+z).
\]
Here $U'\leq W$ and $.001U'$ dominates the last two terms since $\log\nu\leq6.651s$.

For the first bounds take $\delta_0:=2^{-20.11},2^{-10.07}$ respectively and for the smaller triangular bounds $\delta:=2^{-20.61},2^{-10.57}$.
Multiply the chosen parameter by $l^{1/4}$, still giving at most $1/4$.
By Lemmas~\ref{lem:exact_signal_recovery_on_active_rows} and~\ref{lem:direct_transfer}, the cost apart from the surcharge is then bounded by the single-row rate times $l^{1/4}$ times the square root of the number of active registers.

Given $a_*$ active rows before grouping, Lemma~\ref{lem:grouped_additions} and Cauchy--Schwarz therefore replace $\sqrt{a_*}$ by at most
\[
 g^{1/4}\sqrt{a_*/g}+3g\sqrt{a_*f}+\sqrt g
 \leq .348\sqrt{a_*}+16 .
\]
Average as in Lemma~\ref{lem:active_rows_under_a_common_schedule}.
Each grouped pass before this replacement has touched fraction $\alpha\geq.49$, so $16\leq.002\sqrt{\nu\alpha}$.
It thus suffices to multiply its old contribution $\sqrt\alpha$ by $.35$.
With $E_0:=3\cdot2^{-8}(4\cdot.029+\sqrt{2+f}+3\sqrt{1+f})$ for the last pair, the sums in Lemmas~\ref{lem:parallel_pass} and~\ref{lem:graded_pass} become at most
\[
 \begin{aligned}
 &(3(4\cdot.029+\sqrt{2+f}+.35\cdot3\sqrt{1+f})+E_0)/\sqrt2<5.52,\\
 &(2\sqrt{2+f}+.35(2\sqrt{1+f}+\sqrt{2+2f})+4\cdot.029+E_0)/\sqrt2<2.97 .
 \end{aligned}
\]
Indeed in each restored addition the two transfers into the output and the restoration from the input use the smaller fraction.
In each of the two main additions of the triangular schedule only the transfers into the output use it, including their common pass.
All schedules implement the original passes on the required diagonal, so the final order is unchanged.
Using $F_*<2^{40.725},2^{20.657}$ respectively, the two multipliers including endpoint maps satisfy
\[
 \begin{aligned}
 5.52\cdot.501(\delta_0(3+F_*)+1.424/\delta_0)+1&<R,\\
 (2.97\cdot.501(\delta(3+F_*)+.712/\delta)+1)/.9999&<R
 \end{aligned}
\]
with the corresponding choices of $R$.
\end{proof}

\subsection{The four reductions for cyclic products}

\begin{lemma}\label{lem:deep_shifts}
In Lemma~\ref{lem:shared_shifts} one can use
\[
 2^{14000}(1+\log \sigma)^{650}\varpi
 \quad\text{gates per entry and}\quad
 2^{2^{60}}(\sigma^{1.0025}+\sigma\log(2N_{\rm ctrl}))
 \quad\text{additional occupied bits}.
\]
\end{lemma}
\begin{proof}
Use depth $512$ in Lemmas~\ref{lem:shift_recursion} and~\ref{lem:shared_shifts}.
Put $L:=1+\log \sigma$, $k:=\lceil \sigma^{1/512}\rceil$ and $K_0:=k^{513}\leq2^{513}\sigma^{513/512}$.
In the first lemma at depth $j$ use at most $k^j$ factors with at most $\min(\sigma,k^{512-j})$ terms each.
The same partition into $k$ groups of at most $k^{511-j}$ terms per factor for $j<512$ gives the terminal one-shift case.
Each enlarged level requires at most $10K_0$ bits, and there are at most $K_0$ flip bits at a time.
Using Lemma~\ref{lem:cube_near_linear} on at most $2K_0$ bits after padding gives a total reserve at most
\[
 5122K_0+2^{2^{58}}(2K_0)^{1.0005}
 \leq 2^{2^{59}}\sigma^{1.0025}
\]
since $1.0005\cdot513/512<1.0025$.
As $1+\log(2K_0)\leq 1024L$, the restricted flip sums cost at most $2^{720}L^{70}$ per entry.
The same batch and commutator counts give the recurrence of Lemma~\ref{lem:shift_recursion} with $2^{750}$ in place of $2^{600}$, so the cost is at most $(2^{18}L)^{512}2^{750}L^{70}\varpi$.

In Lemma~\ref{lem:shared_shifts} take $r=512$.
Now $\sigma+2\leq S\leq2^{1024}\sigma+1$ and $\sigma(1-2/S)^{\sigma-1}/S>2^{-1029}$.
Rounding therefore requires at most $2^{1030}$ batches of $2^{1024}$ words.
Each word has $1024$ directed sums and one middle operator as bounded above.
The directed sums use the same cube estimate since $2\sigma m\leq8\sigma^{513/512}$ there.
Each costs at most $2^{720}L^{70}$ per entry and requires at most $2^{2^{59}}\sigma^{1.0025}$ bits.
The site bits cost at most $1+\sigma(512m+\log S+\log N_{\rm ctrl})$.
Adding the reserves and summing the gate counts with accumulation gives the two bounds.
\end{proof}

\begin{lemma}\label{lem:four_tree}
Let $m\geq \operatorname{tow}_6(256)$ and $\varpi:=2^e\leq \mathcal L_3(m)/256$ with $e\geq1$.
Consider a product of cyclic groups of orders dividing $\varpi$ and total width $m$, with the weighted cost of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields}.
Suppose $1\leq H_W\leq2^{600}$ bounds $\Psi$ at all widths.
Suppose the terminal groups constructed below, of widths $u\geq \mathcal L_3(m)^4$ and $\varpi\leq u^{1/4}$, admit triangular batches of at most $\operatorname{tow}_2((1+u)^{1024})$ copies and cost per entry at most $Z_*\sqrt u$.
Then a single exact forward transform has cost per entry divided by $\sqrt m$ at most
\[
 2^{68.17}(1+Z_*)+1.
\]
\end{lemma}
\begin{proof}
Split the axes into two parts of widths $m_1,m_2$ by stopping when the first part reaches $2^{-36}m$.
Every axis has at most $\log\varpi\leq2^{-36}m$ bits.
Thus $2^{-36}m\leq m_1\leq2^{-35}m$ and $m_2=m-m_1\geq2^{-36}m$.
Apply the following construction separately at $x=m_1,m_2$.
Use Lemma~\ref{lem:four_row} with the sparse bounds of Lemma~\ref{lem:deep_shifts}, taking $Z':=14000$, $P':=650$, $C':=2^{2^{60}}$ and $\alpha:=1.0025$.
Use the exact version only at the first step and the smaller triangular bounds at the next three.
At a node of width $x$ round the proposed $\nu$ down to an integer.
Every child width $v$ satisfies
\[
 2^{-49164} x/(\nu \varpi^{21})\leq v\leq 2^{110}x/\nu.
\]
Indeed the multiplier on $u_t$ lies between $2^{-49164}$ and $2^{71}$ by Lemma~\ref{lem:four_phase} and $u_t\leq2^{29}x/\nu$.
Since $s\leq 110\log \nu$, it suffices to have $s\geq2^{131072}$, $\varpi\leq s$ and
\[
 x/\nu\geq b^2 2^{140000}(1+10^9\log \nu)^{580000}.
\]
Indeed $1+40000s^{2.8}\leq(1+10^9\log\nu)^{2.8}$ and $2\cdot2.8(650+100020)<580000$.

At the first step use case 1 with $\nu=\lfloor m^{.5008}\rfloor$ and $b=\lceil m^{.05}\rceil$.
Then
\[
 2^{-36}m^{.4992}\leq x/\nu\leq 2m^{.4992},\qquad b^2\leq4m^{.1},
\]
which give the size condition since
$140038+580000\log(1+10^9\log m)<.3992\log m$.
The resulting widths lie between $m^{.4990}$ and $m^{.4993}$ since $49200+21\log\varpi<.0001\mathcal L_1(m)$ and $111<.0001\mathcal L_1(m)$.

For three more steps take $\nu=x/(\log x)^{600000}$ with $b=1$.
Use case 1 once and case 2 twice.
After step $i$ of these three the widths lie between $\mathcal L_i(m)^4$ and $\mathcal L_i(m)^{1200000}$.
Indeed initially $\log x\geq.4990\mathcal L_1(m)$ and subsequently $\log x\geq2\mathcal L_i(m)$ before step $i$.
Thus $\log \nu\geq(\log x)/2$, $s\geq(\log x)/(2\cdot6.651)\geq.01\mathcal L_3(m)\geq \varpi$ and $\varpi\leq\log x$.
These bounds also give the discrete conditions at the first step.
We have
\[
 2^{140000}(1+10^9\log x)^{580000}\leq(\log x)^{600000}.
\]
For the lower and upper bounds respectively we have
\[
 2^{-49164}(\log x)^{600000}/\varpi^{21}\geq \mathcal L_i(m)^4,\qquad
 2^{111}(1200000\mathcal L_i(m))^{600000}\leq \mathcal L_i(m)^{1200000}.
\]
All comparisons use $\mathcal L_3(m)\geq \operatorname{tow}_3(256)$.

In the two uses of case 1 bound $\nu$ by $m^\delta$ and $b$ below by $m^\lambda$ with
$(\delta,\lambda)=(.5008,.05),(.4993,0)$ respectively.
Put $\tau:=1.996\delta-\lambda$.
Then $T\leq2m^\tau$, and in both cases
\[
 \max\{1.996\delta,1.0025\tau,\tau+.001\delta\}<.9997.
\]
For the last two steps $\nu\leq \mathcal L_1(m)^{1200000}$, so $s\leq110\log \nu\leq2^{28}\mathcal L_2(m)$.
Now $\nu^\eta$, $T^\alpha$ and $T\nu^{.001}$ are each at most
$2^{41000s^{2.8}}<m^{.01}$ by $\alpha=1.0025$, $\log \nu\leq.01s$ and $\mathcal L_1(m)=2^{\mathcal L_2(m)}$.
Since $2^{60}<.0001\mathcal L_1(m)$, including the reserve constant and the cell term gives space below $m^{.99995}$ per node.

There are at most $N_*:=(1+2^{47}e)^5$ spaces including the leaves, one per child type at each node.
Since $e\leq\log \mathcal L_3(m)$ we have $N_*\leq \mathcal L_1(m)^{1/3}$.
Use the product order on the terminal spaces, on the $2^{65580+12e}$ factors at internal nodes below the root and on the extra levels of Lemma~\ref{lem:graded_pass} at the last two steps, giving children priority over parents.
After all these indices use the sum of the extra levels at the second step, followed by the verification indices at the root.
Indeed the nodes at that step are siblings.
Each acts identically on every other sibling's copies and all operations outside their calls leave those copies alone.
Thus on the preceding diagonal the total level cannot decrease and equality restores every label with the required action.
This order suffices for the nilpotence bound in Lemma~\ref{lem:four_row}.

At step two $\nu\leq m^{.4993}$ and $s\leq110\mathcal L_1(m)$. The sum has at most $1+2^{64} N_*\mathcal L_1(m)^2m^{.24965}$ possible levels.
At either later step $\nu\leq \mathcal L_1(m)^{1200000}$.
Hence the ordered length satisfies
\[
\begin{aligned}
 \log \ell_{\rm ord}
 &\leq \log(1+2^{64} N_*\mathcal L_1(m)^2m^{.24965})\\
 &\quad+N_*(66000+12e+600100\mathcal L_2(m)
      +2^{(1+\mathcal L_3(m)^{1200000})^{1024}})
 <.2498\mathcal L_1(m).
\end{aligned}
\]
Indeed $(1+\mathcal L_3(m)^{1200000})^{1024}\leq\mathcal L_2(m)/3$, so the second summand is at most $2\mathcal L_1(m)^{2/3}$ and the first is at most $.2497\mathcal L_1(m)$.
The levels use the row controls already counted.
Including these copies and rounding up the bit count at each node, the logarithm of the full auxiliary side is at most
\[
 N_*(m^{.99995}+1)+.2498\mathcal L_1(m)<2^{-37}m .
\]
Indeed $N_*\leq\mathcal L_1(m)^{1/3}\leq m^{.00001}$ and $3m^{.99996}<2^{-37}m$.
In either transform the other part supplies at least $2^{2^{-36}m}$ fibers.
Use complete batches with zeros in the last incomplete batch, for a relative cost at most $1+2^{-2^{-37}m}$.

Only the first reduction needs exact recovery, where the binary stages of Lemma~\ref{lem:cyclic_transforms_by_binary_stages} cost at most $10(1+\log \varpi)(\varpi+H_W\sqrt v)$ per entry.
We have $\varpi\leq\sqrt v$ and $2^{600}(20s)^{17}\ell_{\rm ord}/\sqrt \nu\leq m^{-.0004}$ there.
After normalization and splitting the exact children contribute at most
$2m^{-.0004}(1+20(1+\log \varpi)2^{600})<1$.
The remaining surcharge is at most $.01$ times the outer bound.
The split costs $(\sqrt{m_1}+\sqrt{m_2})/\sqrt m\leq1+2^{-17}$.
Every row multiplier is above $2^{11}$.
With padding and the surcharge this gives a factor at most
\[
 1.01(1+2^{-17})(1+2^{-2^{-37}m})/(1-2^{-11})<1.012 .
\]
Iterating $z\mapsto R(1+z)$ from the terminals therefore costs at most
\[
 1.012\cdot2^{23.10+21.70+2\cdot11.67}(1+Z_*)<2^{68.17}(1+Z_*).
\]
\end{proof}

\section{Three shortening steps and circulants over the original field}\label{sec:compact_transfer}

\subsection{A recurrence for multiplication over the ground field}

\begin{theorem}\label{thm:polynomial_multiplication_recurrence_in_characteristic_zero}
In characteristic zero let $T:=\lceil\log n\rceil$, $v:=\log T\geq268$, $S:=\sqrt{1+T}$ and $U:=\operatorname{tow}_6(512)$.
Use $M_K$ of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero} and $\mu_K$ of Lemma~\ref{lem:upper_product_jets}.
Suppose the Walsh cost per entry over $\mathbb Q$ is at most $H_W\sqrt m$ for every positive width $m$, with $1\leq H_W\leq 2^{477}$.
Assume also the bound $H_L\sqrt m$ when $\log m\geq2^{100}$, with $1\leq H_L\leq H_W$, $2^{123}\sqrt m$ for $m\geq\operatorname{tow}_4(111)$, and $2^{90}\sqrt m$ for $m\geq \operatorname{tow}_4(264)$.
Suppose the weighted cost per entry in the model of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} is at most $H_M\sqrt m$ for Fourier transforms of width $m\geq \operatorname{tow}_6(256)$ on cyclic products with orders dividing $\varpi=2^e\leq\mathcal L_3(m)/256$, where $H_M\geq2^{130.75}$.
Take the parameters of Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals} with the extra roots of Lemma~\ref{lem:pair_word} at $t=T$, including those of Lemma~\ref{lem:balanced_last_lift} for $v<10^8$.
Put $U_0:=\operatorname{tow}_4(270)$ and take the following bounds on sides up to $2^{v^2}$.
\[
\begin{array}{c|ccc|c}
 &H&D+6&Q&\text{Lemma}\\ \hline
 v\leq2500&H_W&2^{56}&5000&\ref{lem:balanced_last_lift}(d)\\
 2500<v<10^8&2^{133.31}&2^{56}&5000&\ref{lem:balanced_last_lift}(d)\\
 10^8\leq v\leq2^{140}&H_W&2^{56}&6980&\ref{lem:balanced_last_lift}(c)\\
 2^{140}<v,\ T\leq\operatorname{tow}_4(112)&H_L&2^{56}&775000&\ref{lem:balanced_last_lift}(a)\\
 \operatorname{tow}_4(112)<T\leq U_0&2^{123}&2^{56}&10600000&\ref{lem:walsh_lift_mean}\\
 U_0<T<U&2^{90}&2^{52}&D&\ref{lem:pair_word}\\
 T\geq U&H_M&2^{47}&21510&\ref{lem:compact_word}
\end{array}
\]
For the multiplication calculation on sides between $1024$ and $64T$, use $D_1:=D$, $Q_1:=Q$ with the following changes.
For $v\leq711$ take $Q_1:=1200$, for $711<v\leq2500$ take $Q_1:=2100$, and for $2500<v<10^8$ take $Q_1:=3500$, by Lemma~\ref{lem:balanced_last_lift} for $v>2500$ and by Lemma~\ref{lem:binary_basis_word} with $D_1+6:=2^9(v+14)$ otherwise.
Put $R_1:=5000$ for $v\leq2500$ and $R_1:=2^9(D_1+6)$ otherwise.
For $2500<v<10^8$ the indicated constant uses Theorem~\ref{thm:walsh_bounds_for_all_widths} at $551\leq\log m<2^{34}$. For $T\leq U_0$ the Walsh hypotheses need only hold through $m\leq T+8$.
Then
\[
 \frac{M_K(n)}n\leq37(Q_1+6)HS+(R_1+9(v+14))\mu_{\mathbb Q}(6Lr).
\]
Let $M_K^{\rm lin}(j)$ be the maximum over fixed operands in $K^j$ of the minimum number of binary linear gates for the product on the other operand.
Write $\mu_K^{\rm lin}(s):=1+\max_{1\leq j\leq s}M_K^{\rm lin}(j)/j$.
If one operand is fixed, the product as a linear map needs at most
\[
 n(12.6(Q_1+6)HS+(R_1+9(v+14))\mu_{\mathbb Q}(6Lr))
\]
binary linear gates over $K$.
For $v\leq711$ the linear bound also holds with the second term inside the parentheses replaced by
$(3558+6(v+14))\mu_K^{\rm lin}(6Lr)$.
\end{theorem}
\begin{proof}
It suffices to construct the arithmetic circuit over $K=\mathbb Q$.
Its polynomial identities remain valid over every characteristic-zero field.
For a fixed operand over a larger field, first specialize it, then omit its precomputable branch and take linear parts in the other operand.
Write $f:=\varpi/2$, taking $\varpi=2$ for $T<U$.
Use $Q,D$ for the selected parameters, thus $Q_1,D_1$ in the multiplication calculation.
For volume at most $2^{T+8}$ a Fourier layer costs at most $2.02efHS$ per register.
Write $H_0:=H$ if $T\leq U_0$ and $H_0:=2^{90}$ otherwise.
For a Walsh layer one may always use $H_0$ in place of $H$.
Indeed for $T>U_0$ the widths $m<\operatorname{tow}_4(264)$ satisfy $H_W\sqrt m\leq 2^{90}\sqrt T$ by the gap between the cutoffs.
For $2500<v<10^8$ we have $\log m<2^{34}$ for $m\leq T+8$.
On the blocks with $m<2^{551}$ even $2^{56}$ layers of ordinary stages cost at most $2^{56}\cdot2\cdot2^{551}<2^{-100}S$ per ground coordinate.
For $2^{140}<v$ and $T\leq\operatorname{tow}_4(112)$, the total excess from using $H_W$ on blocks with $m<2^{2^{100}}$, even over $2^{56}$ slots, is at most $2^{56}\cdot2\cdot 2^{477}\sqrt{2^{2^{100}}}<2^{-100}S$ per ground coordinate.
For $\operatorname{tow}_4(112)<T\leq U_0$ the same estimate holds with $\operatorname{tow}_4(111)$ in place of $2^{2^{100}}$.
A monomial layer costs at most $16ef\mu_K(4e\varpi)$.
For a fixed multiplier in $R$ use the power basis of $E=K(\xi)$, of degree $e$, and stride $2e-1$ between powers of $z$ as in Lemma~\ref{lem:packing_cyclotomic_words_over_the_ground_field}.
One product of operand lengths at most $2ef$ suffices before reduction.
Reduce at most $2f$ coefficient polynomials by two products of length at most $2e$ and at most $2e$ subtractions each by Lemma~\ref{lem:upper_product_jets}.
Folding the powers of $z$ costs at most $ef$ more operations, which gives the monomial bound.
For a Fourier block of positive width $m\leq T+8$ use the Walsh bound for $T<U$.
For $T\geq U$ and $T^{1/3}\leq m\leq T+8$ we have $m\geq \operatorname{tow}_6(256)$ and
$\mathcal L_3(m)\geq .99\mathcal L_3(T)$ by taking logarithms from $\log m\geq(\log T)/3$.
Thus $\varpi\leq\mathcal L_3(T)/512\leq\mathcal L_3(m)/256$.
For smaller $m$ in this case binary stages cost at most $2m\varpi\leq\sqrt T$ in weighted gates per entry.
In the simulation of Lemma~\ref{lem:packing_cyclotomic_words_over_the_ground_field}, store each gate value up to a known nonzero rational factor.
For a rational gate absorb the incoming factors into its coefficients and divide out one nonzero coefficient, leaving at most one multiplication and one addition per ground coordinate.
A zero gate can be supplied by subtraction.
For a gate of weight $\varpi$ absorb these same factors into its two matrices of side $f$, using at most $4f=2\varpi$ operations per coordinate.
The prescribed output scalars, including the final rational factors, cost at most $2f=\varpi$ per coordinate.
Since $\varpi\leq .001 S$ and $\sqrt{T+8}\leq1.001S$, this proves the layer estimates.
For Walsh layers only rational output scalings are needed.
For fixed linear maps one can also take linear parts as in Lemma~\ref{lem:upper_grid}.

Use Lemma~\ref{lem:transfer_twist} for packing.
Apply Lemmas~\ref{lem:upper_product_binomial} and~\ref{lem:upper_product_deformation} at height $r$.
Their proofs require only the specified primes, roots and $r\geq d$ for the number $d$ of primes, all supplied by Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals}.
There are three families of tensor transforms at height $r$ and three at height $2r+d\leq2.002r$, where $d$ is the number of selected primes, $10d\leq\log N\leq T$ since each prime exceeds $1024$, and $r\geq64T$.
The volumes in each family sum to $N$ and the axes have lengths $1024\leq p_i-1\leq64T$.
Pack $f$ independent $E$-valued inputs into the coefficients of $z$ as in Lemma~\ref{lem:packing_cyclotomic_words_over_the_ground_field}, since the final matrices are over $E$.
At height $h\geq r$ use $\lceil h/f\rceil\leq1.001h/f$ batches, since $\varpi=2$ or $\varpi\leq\mathcal L_3(T)/512$ and $r\geq64T$.
There are at least $2048$ batches.
When $v\leq2500$ we have $f=1$ and round $h$ up instead as in Lemma~\ref{lem:binary_basis_word}, still using at most $1.001h$ batches since all nonsingleton axes are even.
The simultaneous words in the indicated lemmas thus use just their own registers.
The volume for one summand is at most $1.001hN/f\leq 4rN\leq 2^{T+8}$.
Since $erN\leq2.001n$ by Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals}, the sum of all register counts times $ef/n$ is at most
\[
 1.001(3+3\cdot2.002)2.001<18.1.
\]
For $T\geq U$ use the mean width estimate of Lemma~\ref{lem:compact_word}.
On a block of width $m$ in a slot allowing higher orders the cost per ground coordinate is at most
$2H_M\sqrt m+2.1H_0S$.
Indeed for $m\geq T^{1/3}$ this follows from the gate simulation and the output scalings.
For smaller blocks use the binary stages above, and for identity blocks use zero.
The same additive term covers Walsh slots.
Averaging over the registers, the Fourier layers therefore cost per register at most
\[
 ef(2QH_M\sqrt{T+8}+2.1DH_0S)\leq 2.03QefHS,
\]
since $D+6=2^{47}$ and $H_0\leq2^{-39}H_M$ give $2.1DH_0\leq 2.1\cdot2^{8}H_M<.026QH_M$.
For $T<U$ with $Q=D$ use the individual Walsh layer bound.
For $T\leq U_0$ outside the special multiplication case $v\leq2500$, apply Lemma~\ref{lem:walsh_lift_mean} or Lemma~\ref{lem:balanced_last_lift} according to the selected $Q$.
Each Walsh block costs at most $2H\sqrt m+2$ per ground coordinate apart from the excess just bounded, so the sum is at most $2QH\sqrt{T+8}+2D+2^{-100}S\leq 2.03QHS$.
The remaining two-coordinate maps in Lemma~\ref{lem:upper_product_binomial} take at most $100$ elementary layers in total on $N$ entries at height $r$.
Indeed each axis uses a swap if needed, at most two scaled shears and diagonal scalings, synchronized across axes, with each scaled shear costing three Walsh layers and diagonal maps by Lemma~\ref{lem:pair_lift}.
Merging adjacent monomial maps leaves at most six Walsh and seven monomial layers per family, with three families.
The same estimates with $f=1$ and $H_0$ apply to those layers.
By Lemma~\ref{lem:upper_product_jets} a jet product at height $h$ costs at most $8eh\mu_K(2eh)$ by one product of length at most $2eh$ and $h$ coefficient reductions.
A shift costs at most $3eh\mu_K(h)$ by one length-$h$ product and two lists of scalings on each base coordinate.
There are six fixed unit multiplications, three shifts and a pointwise product per monomial in Lemma~\ref{lem:upper_product_deformation}.
Since $h\leq3r$, these operations together use at most $(7\cdot24+3\cdot9)erN\mu_K(6Lr)$ gates.
The additional packing cost divided by $n$ is at most
$(9(v+14)+73)\mu_K(6Lr)+S$ by Lemmas~\ref{lem:transfer_twist} and~\ref{lem:root_and_degree_parameters_over_the_rationals}.
Indeed $3\cdot2.01\cdot1.42<9$, $36\cdot2.01<73$ and the products at length $r$ contribute at most
\[
 12\cdot2.01\cdot1.42(v+14)\mu_K(r)
 \leq 2^{18}(v+14)^3<2^{v/2}.
\]
Here $\lceil\log r\rceil\leq2v+14$ and the elementary estimate in the proof of Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero} gives $\mu_K(r)\leq 2^{12}(v+14)^2$.
The constant part together with the jet operations and the monomial maps of the two-coordinate changes contributes at most $640\mu_K(6Lr)$.
Indeed the three families of two-coordinate maps use at most $3\cdot7$ monomial layers at height $r$, with $f=1$.
For each fixed multiplication in the power basis of $E$ take one length-$e$ product.
The reversed quotient needs only the first $e$ coefficients of a product by the fixed inverse series, and the product of the quotient with the minimal polynomial is needed only modulo $X^e$.
Thus two further length-$e$ products and at most $e$ subtractions suffice by Lemma~\ref{lem:upper_product_jets}.
This costs at most $4e\mu_K(6Lr)$, giving $73+195\cdot2.01+21\cdot2.01\cdot4<640$.
For $v\leq2500$ replace the word estimate by Lemma~\ref{lem:binary_basis_word}.
There are at most $18$ Walsh layers for the three families of two-coordinate maps. Since $Q\geq1200$ and $erN/n<3$ for the two-coordinate maps, the remaining coefficients of $HS$ and $\mu_K(6Lr)$ are bounded respectively by
\[
 \begin{aligned}
 18.1\cdot2.03Q+18\cdot3\cdot2.02+1 &\leq37(Q+6),\\
 18.5\cdot16(D+1)+640 &\leq2^9(D+6),\\
 18.1\cdot238+640 &\leq5000.
 \end{aligned}
\]

For a fixed operand precompute its transforms and its transformed jet coefficients.
There remain two families at each height, since the pointwise products now have one known input.
The register count with the same normalization is at most $1.01\cdot2(1+2.016)2.01<12.25$.
Each rational gate takes one binary linear gate per ground coordinate.
For a gate of weight $\varpi$, each output coordinate is a linear combination of at most $2f=\varpi$ inputs on the corresponding slice, hence uses at most $\varpi$ gates.
Allow another $\varpi$ per coordinate for the output scalings of the layer.
Thus a Fourier layer costs at most $1.01efHS$ per register, with $H_0$ available for Walsh layers.
For $T\geq U$ the corresponding block bound is $H_M\sqrt m+1.1H_0S$ per ground coordinate, since a Walsh layer costs at most $1.01H_0S$ and binary stages or output scalings cost at most $S$ each.
Here $1.1DH_0\leq1.1\cdot 2^{8}H_M<.014QH_M$.
Averaging as above gives at most $1.02QefHS$ per register for all Fourier layers of a word together, since for $T\leq U_0$ outside this special case the corresponding sum is at most $QH\sqrt{T+8}+2D+2^{-100}S$ and for $Q=D$ the individual bound suffices.
Since the chosen bounds have $Q\geq1200$, we have
\[
 12.25\cdot1.02Q+18\cdot3\cdot1.01+1\leq12.6(Q+6).
\]
In the range $v\leq2500$ use the linear estimate of Lemma~\ref{lem:binary_basis_word}. For the remaining operations use the same arithmetic bounds and take linear parts by Lemma~\ref{lem:upper_grid}.
For $v\leq711$ the sharper estimate follows from Lemma~\ref{lem:fixed_jet_recursion}.
\end{proof}

\begin{lemma}\label{lem:fixed_jet_recursion}
For $268\leq v\leq711$ in the construction of Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} with one operand fixed, the charge outside its $12.6(Q_1+6)HS$ allowance is at most
$(3558+6(v+14))\mu_K^{\rm lin}(6Lr)$ per input coefficient.
\end{lemma}
\begin{proof}
Use the rational coordinate algebra in the construction and extend its scalars to $K$.
All maps before the pointwise jet products are linear separately on the two operands, and the maps after those products are linear.
Precompute the entire branch of the fixed operand.
In particular the second input of each remaining pointwise jet product is now fixed in the extended coordinate algebra.
There is no requirement that the rational defining polynomial remain irreducible over $K$.
The basis identities, fixed maps and inverse identities over $\mathbb Q$ extend by linearity, and the variable coefficients in this basis belong to $K$.

Put $\mu:=\mu_K^{\rm lin}(6Lr)$.
In Lemma~\ref{lem:upper_product_jets}, the long product after substitution now has a fixed operand, as do the reversed divisions, the reductions and the convolutions for shifts.
Each use at operand length $j\leq6Lr$ thus costs at most $j(\mu-1)$ linear gates before the separately counted additions and scalings.
This applies to the monomial maps and basis conversions of Lemma~\ref{lem:binary_basis_word} as well.
The truncated or reversed convolutions in Lemma~\ref{lem:transfer_twist} still use fixed factors in either direction, since their transposes are implemented by the same lengths with reversals.
Thus each of the bounds in the arithmetic count outside the Fourier layers applies with $\mu$ at these products.
For products of length only $r$ in the packing estimate keep the elementary rational arithmetic bound and take linear parts, as in Lemma~\ref{lem:upper_grid}.

Of the two forward coordinate changes and one inverse in Lemma~\ref{lem:transfer_twist}, one forward change is precomputed.
This removes $LrN\mu$ from the corresponding allowance $(3L+36e)rN\mu$, retaining all lower order allowances.
Since $erN/n\leq2.01$ and $L/e\leq1.42(v+14)$ by Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals}, the coefficient $9$ becomes $6$ by $2\cdot2.01\cdot1.42<6$.
The constant part of packing, the jets and two-coordinate maps still contribute at most $640\mu$ per input coefficient by the count in Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}.
Only two families at each height require the words, giving a further $12.25\cdot238\mu$ by Lemma~\ref{lem:binary_basis_word}.
Now $12.25\cdot238+640<3558$, as required.
\end{proof}

\subsection{The cost of the roots in a binary transform}

\begin{lemma}\label{lem:binary_basis_word}
In the multiplication calculation of Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} with $268\leq v\leq2500$, take $E$ of Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals}, $\varpi=2$, $D+6:=2^9(v+14)$ and $Q:=1200$ through $v=711$, $Q:=2100$ thereafter.
For axes of even lengths between $1024$ and $64T$ round the number of copies up as specified below. The simultaneous words there cost, per register divided by $e$, at most
\[
 2.03QH_WS+238\mu_{\mathbb Q}(6Lr).
\]
For the linear calculation $2.03$ can be replaced by $1.02$.
\end{lemma}
\begin{proof}
Write $L=2^d L_0$ with $L_0$ odd, $q:=2^{d-1}$ and $\alpha:=\xi^q$.
The order of $\alpha$ is $2L_0$, so by the degree calculation of Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals} the subfield $\mathbb Q(\alpha)$ has degree $e_0:=e/q$.
Write an element of $E$ as
\[
 \sum_{0\leq i<q}\xi^i P_i(\alpha),\qquad \deg P_i<e_0 .
\]
This is just a permutation of the power basis coefficients.
We can replace the basis $\xi^i$ over this subfield by $\zeta^j$, $0\leq j<q$, where $\zeta:=\xi^{L_0}$.
Indeed $\zeta^j=\xi^{i}\alpha^{\lfloor L_0j/q\rfloor}$ for $i\equiv L_0j\pmod q$, a permutation.
Each direction of this basis change needs only one fixed field multiplication per slice of length $e_0$, at most $7e_0\mu_{\mathbb Q}(6Lr)$ gates by one length-$e_0$ polynomial product, two products of length at most $2e_0$ for reduction and at most $2e_0$ subtractions as in Lemma~\ref{lem:upper_product_jets}.
In the new basis all powers of $\zeta$ act by signed permutations since $\zeta^q=-1$.

Group the axes by $\lceil\log a\rceil$ and form pairs within each group.
Pair the remaining axes arbitrarily, leaving at most one singleton.
Give each of these latter pairs one private copy bit and a singleton two bits.
Indeed there are at most $v+7$ groups, so fewer than $l:=\lceil v/2\rceil+8$ bits suffice.
Round the number of copies up to a multiple of $2^l$ by padding.
This costs a factor at most $1.001$ since there are at least $64T$ copies and $v\geq268$.

Use Lemma~\ref{lem:two_fiber_lift_to_a_nearby_length} with $b:=2^{\lceil\log a\rceil}$.
The required roots, including those for the periodic kernel, are available since $a\leq64T$ and the two-part is at most $a$.
For an axis of a pair use the other axis for fibers, including the private bit when present.
For a singleton use the four fibers of its two bits.
In all cases the number $h$ of fibers is even.
In two rounds process all $h/2$ pairs of fibers, distributing these pairs as evenly as possible.
Indeed $2b\lceil h/4\rceil\leq ah$ if $4\mid h$.
Otherwise the two axes have the same $b$ and $h>b/2$.
Since $b$ is divisible by four and $a$ is even we have $a-b/2\geq2$, so $h(a-b/2)\geq b$ as required.
Every call restores the unused entries that it borrows.
Process the two axes in succession, tensoring across the groups.
There are at most four rounds of twelve transforms and $36$ Walsh slots each.

Use the basis $\zeta^j\alpha^i$ throughout the whole word, including the monomial layers.
Change into it at the input and back at the output only.
Implement the binary stages with Walsh layers on the ground coordinates and intervening signed permutations, since products of twiddle factors are still powers of $\zeta$.
The same works for inverses by output reflection and an exterior scaling.
For a uniformly chosen register write $m_j$ for the width in Walsh slot $j$.
A lifted transform on an axis of length $a\geq1024$ takes at most $\log a+1\leq1.1\log a$ binary stages.
Each stage or shear slot uses at most one bit per participating entry.
Over the rounds each of the $h/2$ calls on the axis uses at most $2b$ entries in such a slot.
Thus the sum of expected widths on this axis is at most
\[
 (b/a)(12\cdot1.1+36/10)\log a<34\log a .
\]
The number $D'$ of Walsh slots used is at most $4(12(v+7)+36)\leq D$.
Adding logarithms for tensor products and averaging over disjoint blocks gives
\[
 \sum_j\E[\sqrt{m_j}]\leq
 \sqrt{34D'(T+8)}<Q\sqrt{T+8}
\]
by Cauchy--Schwarz, using $D'\leq4(12\cdot718+36)$ through $v=711$ and $D'\leq4(12\cdot2507+36)$ thereafter.
Each Walsh gate uses at most two arithmetic gates by carrying a known rational scaling of each value.
Accounting also for signs, rational diagonal maps and output scalings gives at most $2QH_W\sqrt{T+8}+4D\leq 2.03QH_WS$ per ground coordinate.
With one binary linear gate per Walsh gate the cost is at most $QH_W\sqrt{T+8}+4D\leq1.02QH_WS$.

Write $\mu:=\mu_{\mathbb Q}(6Lr)$.
For a fixed scalar multiplication in this basis, use polynomials of degrees below $e_0,q$ in $X,Y$ representing $\alpha,\zeta$.
Substitute $X=w$, $Y=w^{2e_0}$ so one product of operand lengths at most $2e$ separates the coefficient products for different powers of $Y$.
Fold the powers of $Y$ first by $Y^q=-1$, in at most $2e$ subtractions.
For each of the $q$ remaining coefficients use the reversed division of Lemma~\ref{lem:upper_product_jets} modulo the minimal polynomial of $\alpha$.
Both products need only length $e_0$, since after computing the quotient the second product is needed only modulo $X^{e_0}$.
Subtract the low coefficients in at most $e_0$ gates.
Thus the cost divided by $e$ is at most $4(\mu-1)+3\leq4\mu$.
All these bounds apply to the linear calculation by taking linear parts.
We count which layers require a general multiplication in $E$.
Each of the six circulant additions of Lemma~\ref{lem:two_fiber_lift_to_a_nearby_length} uses at most two general diagonal maps between its two transforms.
Indeed conjugate a unit shear on a pair of frequencies by scaling its source by the corresponding nonzero eigenvalue and scaling it back.
The inverse normalization, powers of two in the diagonal conjugations of the circulants, preparations on the spare entries and diagonal maps of the unit shears are rational.
These rational maps merge at slot boundaries, within the $4D$ allowance above.
Write $A:=V_a(q)=D_1 L' D_2$ with $L'$ circulant by the periodic chirp identity of Lemma~\ref{lem:two_fiber_lift_to_a_nearby_length}.
The three shears with blocks $A,-A^{-1},A$ in the upper, lower and upper positions give
$(\begin{smallmatrix}0&A\\-A^{-1}&0\end{smallmatrix})$.
Obtain their product by conjugating the three shears with blocks $L',-(L')^{-1},L'$ together by $\operatorname{diag}(D_1,D_2^{-1})$, extended by the identity on spare entries.
Indeed $(L')^{-1}$ is circulant as well, so each shear uses the same periodic extension and restores the spare entries.
Only a signed permutation, reflection and rational scaling remain since $A^2$ is $a$ times a reflection.
Synchronize these two exterior scalings and all interior slots across the pairs, padding by identities.
Products of twiddle factors give signed permutations, so even after tensoring only $12+2$ positions per round require arbitrary scalars of $E$.
Including both basis changes the coefficient of $\mu$ is at most $4\cdot4(12+2)+14=238$.
\end{proof}

\subsection{An elementary algorithm for the initial lengths}

\begin{lemma}\label{lem:initial_length_bounds_in_characteristic_zero}
For $n\geq2$ with $T:=\lceil\log n\rceil$, $v:=\log T\leq268$, each of the three tasks of Theorem~\ref{thm:main_informal} with $N=n$ costs at most $2^{152}n\sqrt{\log n}$.
More precisely $M_K(n)/n\leq 2^{144.84}\sqrt{1+T}$ and the complex transform costs at most $2^{149}n\sqrt{\log n}$.
\end{lemma}
\begin{proof}
Let $A(k)$ be the cost per entry of multiplication modulo $X^{2^k}+1$.
For $k\geq6$ write $a:=2^{\lfloor k/2\rfloor}$ and $b:=2^{\lceil k/2\rceil}$.
Split each input into $a$ blocks of length $b$ and take their negacyclic product of length $a$ over $K[X]/(X^{2b}+1)$.
Each block product has degree below $2b$, so this coefficient modulus causes no reduction.
Substituting $X^b$ for the block variable and folding modulo $X^{ab}+1$ gives the desired answer.

In the coefficient ring $w:=X^{2b/a}$ satisfies $w^a=-1$.
Twist block $i$ by $w^i$, use the ordinary cyclic transform at $w^2$, and undo the twist after inversion.
Every root of $X^{2b}+1$ has order $4b$, so the transform and inverse identities hold on every component over a splitting field.
All twiddles and twists are signed permutations on the $2b$ coefficients.
The three radix-two transforms use one operation per coefficient per stage, carrying signs on the wires.
Indeed a butterfly can produce either signed sum up to a sign by addition or subtraction.
Before the pointwise products materialize all input signs in at most $4ab$ operations.
The twists, inverse scaling and final folding together use at most $12ab$ further operations, including the signs at the inverse outputs.
The $a$ pointwise products recurse at length $2b$. Consequently
\[
 A(k)\leq2 A(\lceil k/2\rceil+1)+3k+16,
\]
since the three transforms cost at most $6ab\lfloor k/2\rfloor$.
For $k\geq4$ this gives $A(k)\leq(k-3)(3\log(k-3)+90)-25$.
Use direct signed convolution with $2^{k+1}-1$ operations per entry at $k=4,5$, then use
$\lceil k/2\rceil+1-3\leq(k-3)/2$ and $3k+16=3(k-3)+25$.

Put $T:=\lceil\log n\rceil$.
Padding to length $2^{T+1}<4n$ gives $M_K(n)/n\leq4T(3\log T+90)$, using direct multiplication if $T<3$.
For a cyclic axis of length $a\geq2$ with root $q$, the identity
\[
 ij=\binom i2+\binom{j+1}2-\binom{i-j}2
\]
reduces the transform to two diagonal maps and one Toeplitz matrix.
Use a fixed ordinary product of operand lengths at most $2a$ with kernel entries $q^{-\binom d2}$ for $1-a\leq d\leq a-1$ and read the middle coefficients.
Taking the linear part at each arithmetic gate as in Lemma~\ref{lem:upper_grid} gives at most $M_K(2a)+3a$ linear gates including inverse normalization.
For the axes of the group, $\sum_a\lceil\log(2a)\rceil\leq3\log N$, counting multiplicity and omitting singleton axes.
Write $T_a:=\lceil\log(2a)\rceil$.
Since $T_a\leq T+1$ and $\log(T+1)\leq269$, the cost per entry summed over the axes is at most
\[
 \sum_a (8T_a(3\cdot269+90)+3)
 \leq (24(3\cdot269+90)+9)\log N
 <2^{152}\sqrt{\log N}.
\]
The last inequality uses $\sqrt{\log N}\leq2^{134}$.
For the complex transform there is only one axis and $T_a\leq2\log N$ since $N\geq2$ and $N$ is integral.
Hence $16(3\cdot269+90)+3<2^{14}$ gives the sharper transform bound.
For a sharper multiplication estimate suppose $v\geq32$.
Put $d:=2^{T-6}$ and $h:=\lceil(2n-1)/d\rceil\leq128$.
Group the coefficients of each input by their indices modulo $d$, writing the polynomials in the basis $1,X,\ldots,X^{d-1}$ over $K[X^d]$.
Choose $h$ distinct positive integers $c$.
Evaluate the coefficient polynomials at $X^d=-c^d$.
The values of $-c^d$ are distinct by characteristic zero.
For each $c$ multiply the resulting residues modulo $X^d+c^d$ by substituting $X=cY$, using one multiplication modulo $Y^d+1$ and undoing the scaling.
Each coefficient polynomial of the answer has degree below $h$ in $X^d$.
Thus interpolation at these same points gives every coefficient exactly.
All maps other than the $h$ products are fixed linear maps on each residue class, including the scalings.
Using dense evaluation, two input maps and one output map cost at most $6h^2d$ arithmetic gates, with all constants taken in $K$.
Since $hd\leq2n+d\leq(2+1/32)n$, we have
\[
 M_K(n)/n\leq (2+1/32)(T(3v+90)+6\cdot128)<2^{10.84}T .
\]
Here $v\leq268$ and $T\geq2^{32}$.
For $v<32$ the earlier direct estimate gives $M_K(n)/(n\sqrt{1+T})\leq2^{26}$.
This proves the stated bound in both ranges.
\end{proof}

\subsection{An effective supply of primes}

\begin{lemma}\label{lem:short_prime_interval}
For $y\geq2^{32}$ put $\theta(y):=\sum_{p\leq y}\log p$ over primes. Then $\theta(y)>1.31y$ and the primes in $(y,4y/3]$ have total binary logarithm greater than $.1y$.
\end{lemma}
\begin{proof}
Write $\psi(y):=\sum_{p^j\leq y}\log p$ over prime powers with $j\geq1$ and $F(y):=\log(\lfloor y\rfloor!)$.
Put
\[
 A(y):=F(y)-F(y/2)-F(y/3)-F(y/5)+F(y/30).
\]
The weight of a power $p^j$ in this sum, for $m:=\lfloor y/p^j\rfloor$, is
\[
 m-\lfloor m/2\rfloor-\lfloor m/3\rfloor-\lfloor m/5\rfloor+\lfloor m/30\rfloor.
\]
It is periodic modulo $30$ and equals one on the residues
$1,2,3,4,5,7,8,9,11,13,14,17,19,23,29$ and zero elsewhere.
Consequently $\psi(y)-\psi(y/6)\leq A(y)\leq\psi(y)$.

By bounding the sum for $F(z)$ by integrals up to $\lfloor z\rfloor$ and $\lfloor z\rfloor+1$, we have
$|F(z)-z\log z+z\log e|\leq 3\log(2+z)$ for $z\geq1$, where $e$ here denotes Euler's number.
The main term of $A(y)$ is
\[
 y(1/2+(\log3)/3+(\log5)/5-(\log30)/30).
\]
Its coefficient lies between $1.329$ and $1.330$, and the error is at most $15\log(2+y)$.
Thus $1.32y\leq A(y)\leq1.34y$ for $y\geq2^{20}$.
Iterating the upper estimate down to an argument less than $2^{20}$ and using $\psi(z)\leq F(z)$ there gives
$\psi(y)\leq1.34(6/5)y+20\cdot2^{20}$.
For $y\geq2^{32}$ we obtain $\psi(y)<1.62y$ and
$\theta(y)\geq\psi(y)-\sqrt y\log y>1.31y$.
Now $1.31(4/3)-1.62>.1$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:bounds_for_primes_and_prime_pairs}
For $y\geq2^{10}$ the sum $\theta(y)$ of the binary logarithms of primes through $y$ lies between $y/2$ and $3y$.
For real $x>0$, even $k\geq2$ and $z\geq3$, the number of primes $z<q\leq x/k$ with $kq+1$ prime is at most
\[
 \frac{x}{2kG}+z^2(1+\tfrac14\ln z)^2,
 \qquad
 G:=\sum_{\substack{d\leq z\\ d\ {\rm odd\ squarefree}}}
 \prod_{\ell\mid d}\frac{\nu(\ell)}{\ell-\nu(\ell)} ,
\]
where $\ell$ ranges over primes and $\nu(\ell)$ is one if $\ell\mid k$ and two otherwise.
With $D(k):=\prod_{\ell\mid k,\ \ell>2}(\ell-1)/(\ell-2)$ and $C_\infty:=\prod_{\ell>2}(1+1/(\ell(\ell-2)))$, we have
\[
 G\geq C_\infty(\ln z-.80)^2/(8D(k)),\qquad
 \sum_{2\mid k,\ k\leq X}D(k)/k\leq C_\infty(1+\ln(X/2))/2
 \quad(X\geq2).
\]
\end{lemma}
\begin{proof}
Write $\theta(y):=\sum_{p\leq y}\log p$ over primes.
For $s:=\lfloor y/2\rfloor$, the central binomial coefficient has logarithm at least $2s-\log(2s+1)$.
The factorial valuation formula counts at most one copy of $\log p$ per prime power $p^j\leq2s$.
The terms with $j\geq2$ contribute at most $\sqrt y\log y$.
Thus $\theta(y)\geq y/2$ for $y\geq2^{10}$, since $1+\log(y+1)+\sqrt y\log y\leq y/2$ there.
Also $\theta(y)\leq3y$, by iterating
$\theta(l)-\theta(\lceil l/2\rceil)\leq l$ for integers $l\geq2$, using $\binom l{\lfloor l/2\rfloor}$.

Fix $k$ and sieve $q(kq+1)$ by all odd primes $\ell\leq z$.
Let $\mathcal D$ be the squarefree products $d\leq z$ of sieving primes, including $1$.
For an odd prime $\ell$ the number $\nu(\ell)$ of forbidden residues is one if $\ell\mid k$ and two otherwise.
Define multiplicative functions on the squarefree products and their least common multiples by
$g(\ell):=\nu(\ell)/\ell$ and $h(\ell):=\nu(\ell)/(\ell-\nu(\ell))$.
Put $G:=\sum_{d\in\mathcal D}h(d)$ and define weights by
\[
 \sum_{d\in\mathcal D: r\mid d}\lambda_d g(d)
 =\mu_{\rm Mob}(r)h(r)/G\qquad(r\in\mathcal D),
\]
where $\mu_{\rm Mob}$ denotes the M\"obius function.
Inversion gives $\lambda_1=1$ and
\[
 |\lambda_d|=\frac{h(d)}{g(d)G}
 \sum_{b\in\mathcal D: b\leq z/d,\ \gcd(b,d)=1}h(b)\leq1.
\]
Indeed $h(d)/g(d)=\prod_{\ell\mid d}(1+h(\ell))$, and multiplying $b$ by any divisor of $d$ gives distinct terms of $G$.

For each survivor the square of $\sum_{d\in\mathcal D: d\mid q(kq+1)}\lambda_d$ is one.
Every prime pair counted in the statement survives, with $q$ odd.
Sum the square over odd integers $1\leq q\leq x/k$.
For $l:=\operatorname{lcm}(d,e)$ there are $lg(l)\leq 2^{\omega(l)}$ residue classes modulo $2l$ after imposing oddness, since $l$ is odd, with $\omega(l)$ the number of distinct prime factors.
The identity
$g(l)=g(d)g(e)\sum_{r\mid\gcd(d,e)}1/h(r)$
gives main term $x/(2kG)$ by the defining equations. Indeed the count in each class is $x/(2kl)$ up to an error of at most one.
The counting error is at most $(\sum_{d\in\mathcal D}2^{\omega(d)})^2$.
Counting pairs of odd factors and integrating $1/(1+2t)$ after the first term gives
\[
 \sum_{d\in\mathcal D}2^{\omega(d)}
 \leq\sum_{a\leq z,\ 2\nmid a}(z/a+1)/2\leq z(1+\tfrac14\ln z).
\]

Write $G_0$ for the same sum with $h_0(\ell):=2/(\ell-2)$ at every odd prime.
Changing a factor from $h(\ell)$ to $h_0(\ell)$ increases the sum by a ratio at most $(1+h_0(\ell))/(1+h(\ell))$, since deleting $\ell$ from each term containing it gives distinct indices already in the sum.
Thus
\[
 G_0\leq G\prod_{\ell\mid k,\ \ell>2}\frac{\ell-1}{\ell-2}.
\]
Here and below the products indexed by $\ell$ are over primes.

For odd squarefree $d$ put $c(d):=\prod_{\ell\mid d}1/(\ell(\ell-2))$ and $C_\infty:=\sum_d c(d)=\prod_{\ell>2}(1+c(\ell))$, which converges.
Group triples $d,a,b$ with $a,b$ odd by the product of the distinct primes of $dab$.
The total local weight $c(d)/(ab)$ at a prime occurring in the product is
\[
 (1+c(\ell))(1-1/\ell)^{-2}-1=h_0(\ell).
\]
Hence, for any $z\geq1$,
\[
 G_0\geq\sum_d c(d)\sum_{ab\leq z/d,\ 2\nmid ab}\frac1{ab}
 \geq\frac18\sum_d c(d)\max\{0,\ln z-\ln d\}^2 .
\]
Indeed for $y\geq1$ the unrestricted sum through $ab\leq y$ is at least $\sum_{a\leq y}\ln(y/a)/a\geq(\ln y)^2/2$ by integration.
Removing powers of two in each variable loses at most a factor of four by the geometric series.
With weights $c(d)/C_\infty$ the mean of $\ln d$ is
\[
 \sum_{\ell>2}\frac{\ln\ell}{(\ell-1)^2}
 \leq\sum_{j\geq1}\frac{\ln(3j)}{4j^2}
 \leq(2\ln3+1)/4<.80
\]
by integration after the first term.
By convexity this gives $G_0\geq C_\infty(\ln z-.80)^2/8$ for $\ln z\geq.80$.

Writing $k=2j$ and expanding the product over odd prime divisors gives
\[
 \sum_{2\mid k,\ k\leq X}\frac1k\prod_{\ell\mid k,\ \ell>2}\frac{\ell-1}{\ell-2}
 \leq\frac{1+\ln(X/2)}{2}C_\infty ,
\]
since the reciprocal sum on multiples of $d$ up to $X/2$ is bounded by $(1+\ln(X/2))/d$ for $X\geq2$.
\end{proof}

\begin{lemma}\label{lem:root_and_degree_parameters_over_the_rationals}
For $T:=\lceil\log n\rceil$, $v:=\log T\geq268$, put
$x:=15T$ and $J:=2^{17}(1+v)^4$.
Over $\mathbb Q$ one can meet the hypotheses of Lemma~\ref{lem:upper_product_parameters} with $B=x$ and $4r$ in place of $r$, replacing its logarithmic estimate by the bound below.
Use only primes $p>1024$ in $N$. Take $E:=\mathbb Q(\xi)$ with $\xi$ of order $L$ coprime to $N$ and $e:=[E:\mathbb Q]$.
One may include prescribed further roots of unity whose combined order has logarithm at most $J$.
The parameters satisfy
\[
 2n\leq erN\leq2.001n,\quad 6x\leq r\leq9x^2,\quad L/e\leq1.42(v+14),\quad
 \lceil\log(6Lr)\rceil\leq20T^{.913}.
\]
\end{lemma}
\begin{proof}
Put $u:=\log x=v+\log15\geq271$.
Use the primes $p\leq x$ with no prime divisor of $p-1$ above $x^{.913}$.
Their total logarithm exceeds $.073x$.
Apply the proof of Lemma~\ref{lem:primes_with_smooth_predecessors} with $X:=x^{.087}$ and $z:=x^{.477}/\sqrt k$ in the sieve of Lemma~\ref{lem:bounds_for_primes_and_prime_pairs}.
Indeed a discarded odd prime is $kq+1$ with $k\leq X$ even and $q>x^{.913}$ prime, and $\ln z\geq .4335\ln x$.
Use the bound for $G$ with $.65$ relaxed to $.72$ in the proof of Lemma~\ref{lem:primes_with_smooth_predecessors} and its estimates for the two products in the error term.
Writing $L_1:=\ln x$ and $A:=.477L_1-.72$, the integral comparison there holds since
\[
 (A/(A-.0435L_1))^2<1.23,\qquad
 (A/(A-(\ln16)/2))^2<1.04,\qquad .64\cdot1.04<\ln2,\qquad X>16.
\]
Consequently the main term and the counting error for the discarded logarithmic weight divided by $x$ are at most
\[
 \frac{2u\ln X}{A(A-.0435L_1)}<1.235,\qquad
 \frac{6.4^2\cdot2.8u(1+.12L_1)^2(1+.087L_1)2^{-.046u}}
 {2(1.5(.4335L_1-.72)^2/8)^2}<.0178 ,
\]
respectively, by dividing by $L_1^2$ and $L_1^4$ and substituting $u=271$ in the decreasing expressions.
The logarithmic weight of all odd primes through $x$ exceeds $1.3289x$ since the proof of Lemma~\ref{lem:short_prime_interval} gives the lower bound
$1.329x-15\log(2+x)-\sqrt x\log x-1$.
This proves the claim.

Removing primes through $1024$ costs at most $3072$, leaving more than $.0729x$ since $.0001x>3072$.
The least common multiple of the remaining $p-1$ has logarithm at most
$1.62x^{.913}+\sqrt x\log x$ by Lemma~\ref{lem:short_prime_interval}, counting first powers and higher powers separately.
Let $L$ be the combined least common multiple including the further roots and the largest power of two up to $8x$.
Thus
\[
 \log L\leq1.62x^{.913}+\sqrt x\log x+J+\log(8x)<T/100.
\]
Discard also the primes dividing $L$.
The remaining product still exceeds $n$ since $.0729x-T/100>T$.
For a primitive root $\xi$ of order $L$ we have $e=\varphi(L)$.
Indeed, write $D$ for its monic minimal polynomial and $B_1:=(X^L-1)/D$.
Both have integral coefficients by monicity and Gauss's lemma.
If a root of $D$ raised to a prime exponent $p\nmid L$ were a root of $B_1$, then $D$ would divide $B_1(X^p)$.
Reducing modulo $p$ would give a common factor of $D$ and $B_1$ since $B_1(X^p)=B_1(X)^p$ there, contradicting squarefreeness of $X^L-1$.
Thus all primitive roots are conjugate, proving the degree.

In $L/e=\prod_{p\mid L}(1-1/p)^{-1}$ the primes above $T$ contribute at most $\exp((\log L)/(T-1))<1.02$.
For the rest expand the product over all primes at most $T$ as a sum of $1/j$ over integers supported on these primes.
Under the normalized weights the mean of $\log j$ is
\[
 \sum_{p\leq T}\frac{\log p}{p-1}
 \leq\frac{\log(T!)+\theta(T)}T+\sum_{i\geq2}\frac{\log i}{i(i-1)}
 \leq v+11 .
\]
Indeed $\sum_{p\leq T}\lfloor T/p\rfloor\log p\leq\log(T!)$ and the last series is bounded by $4\sum_{i\geq2}i^{-3/2}\leq8$.
Write $P$ for the product over primes through $T$ and put $W:=2(v+11)$.
Summing the positive parts of $W-\log j$ gives
\[
 \frac W2 P\leq \sum_{j\leq2^W}\frac{W-\log j}{j}
 \leq W+\int_1^{2^W}\frac{W-\log x}{x}\mathrm{d}x
 =W+\tfrac12W^2\ln2 ,
\]
where the first step uses the mean bound on the supported integers and then includes every integer.
The second uses monotonicity of the summand.
Thus $L/e\leq1.02(2+2(v+11)\ln2)\leq1.42(v+14)$.

Take the longest prefix of the remaining primes with $eN\leq n/(3x)$, possible with at least one prime since $3ex^2<n$.
The next prime is at most $x$, so $eN>n/(3x^2)$.
Thus $r:=\lceil2n/(eN)\rceil$ satisfies
\[
 64T\leq6x\leq r\leq6x^2+1\leq9x^2,\qquad
 2n\leq erN\leq2n+n/(3x)\leq2.001n.
\]
In particular $r$ exceeds the number of primes selected.
Finally $\lceil\log(6Lr)\rceil\leq1.63x^{.913}\leq20T^{.913}$, since for $v\geq268$ the terms $\sqrt x\log x+J+\log(8x)+\log(54x^2)+1$ sum to at most $.01x^{.913}$.
\end{proof}

\subsection{Packing by a change of variable}

\begin{lemma}\label{lem:transfer_twist}
With the parameters of Lemma~\ref{lem:root_and_degree_parameters_over_the_rationals}, one polynomial product of operand length $n$ over $\mathbb Q$ reduces to multiplication in $J_r[X]/(X^N-1)$, where $J_r:=E[z]/(z^r)$, and at most
$(3L+36e)rN\mu_{\mathbb Q}(6Lr)+12LrN\mu_{\mathbb Q}(r)$ additional arithmetic gates.
\end{lemma}
\begin{proof}
Let $D$ be the monic minimal polynomial of $\xi$, $d:=er$ and $B:=\mathbb Q[V]/(D(V)^r)$.
Let $\gamma\in J_r$ have constant term one and $\gamma^{NL}=1+z$.
This unit exists by solving successive coefficients with nonzero multiplier $NL$.
Choose $a$ with $aN\equiv1\pmod L$.
There is a substitution
\[
 T:B\longrightarrow J_r,\qquad V\longmapsto \xi\gamma^N=:\tau .
\]
Indeed $D(\tau)$ is a multiple of $z$ with nonzero linear coefficient $D'(\xi)\xi/L$ for $r\geq2$.
Any polynomial coprime to $D$ maps to a unit, so the kernel on polynomials is exactly $(D^r)$.
For $r=1$ this follows from the definition of $D$.
Thus $T$ is an isomorphism by dimension.
Extending $T$ with $Y\mapsto \xi^a\gamma X$ yields
\[
 B[Y]/(Y^N-V)\simeq J_r[X]/(X^N-1)
\]
since the $N$-th power is $\tau$ and the multiplying factor is a unit.
Represent the coefficient of index $i$ by multiplying it by $V^{\lfloor i/N\rfloor}Y^{i\bmod N}$.
In a product the carry in the exponent of $Y$ increments the exponent of $V$ by one.
As $2n-2<dN$, no reduction modulo $D^r$ occurs.
The inverse change of coordinates therefore recovers the ordinary product.

Write $\mu:=\mu_{\mathbb Q}(6Lr)$.
Write the input polynomial as
$\sum_{j<L}V^j A_j(V^L)$ with $\deg A_j<r$ since $d=er\leq Lr$.
Compute $(\gamma^N)^j A_j(1+z)$ modulo $z^r$ for every $j$.
The substitution uses $\tau^L=1+z$, and $\gamma$ has rational coefficients.
Multiply these answers by $\xi^j$ and sum by reducing the $r$ coefficient polynomials of length $L$ modulo $D$.
The shift and fixed product cost at most $4r\mu_{\mathbb Q}(r)$ per $j$ by Lemma~\ref{lem:upper_product_jets}.
For reduction, $D$ has length at most $L$ since $e=\varphi(L)\leq L/2$.
Truncate the reversed input to length $L-e$ and multiply by the truncated reciprocal of the reversed denominator to this precision.
Reverse the quotient coefficients and subtract the product of the quotient and $D$ only modulo $V^e$, since the remainder has degree less than $e$.
This second product needs only length $e$.
The two product lengths sum to $L$ and the $e$ subtractions fit the unit in $\mu$.
Thus the forward matrix costs at most $Lr\mu+4Lr\mu_{\mathbb Q}(r)$.

For the inverse, denote extraction of the coefficient of $V^{d-1}$ in $B$ by $\lambda$, and extraction of $\xi^{e-1}z^{r-1}$ in $J_r$ by $\rho$.
The pairing $\rho(uv)$ is nondegenerate, since one can shift the lowest nonzero $z$ coefficient to degree $r-1$ and multiply it by any field scalar.
Thus there is a fixed $W\in J_r$ with $\lambda(T^{-1}u)=\rho(Wu)$.
Given $u=T(F)$, first multiply by $W$ and form all $\rho(Wu\xi^j z^k)$ for $0\leq j<e$, $0\leq k<r$.
For each $k$ this last operation is a Hankel matrix on the coefficient of $z^{r-1-k}$, with entries given by extraction of $\xi^{e-1}$ from the powers $\xi^{i+j}$.
After reversal a fixed convolution of length $2e$ suffices.
The cost including the jet product is at most $10er\mu$.

Now apply the transpose of the forward matrix to obtain $\lambda(FV^i)$ for $0\leq i<d$.
The same forward bound applies.
Indeed every fixed product of input and output lengths at most $h$ used above, with initial or final truncation or padding, transposes at the same cost bound.
For multiplication by $(b_j)_{j<h}$ on $h$ coordinates truncated at $h$, reverse both coordinate lists to transpose its lower triangular Toeplitz matrix.
All the required products have this form with $h=L-e,e$ or $r$.
Permutations invert, scalings transpose unchanged, and padding and restriction interchange.
The reduction map is a restriction of the identity minus a composition of the two products and coordinate maps, so its transpose still needs at most $L$ subtractions per coefficient, also covered by the unit in $\mu$.
The resulting numbers are exactly the coefficients of $V^{-1-i}$ in the expansion of $F(V)/D(V)^r$ at infinity, since the coefficient of $V^{-1}$ in $V^i F(V)/D(V)^r$ is unchanged by reducing its numerator modulo $D^r$.
These $d$ coefficients suffice because every later term has degree at most $-d-1$ and still has negative degree after multiplication by the denominator.
One fixed product of length at most $2d$ by the denominator recovers the polynomial part $F$.
Finally each of the three changes of coordinates uses one additional fixed jet product per residue modulo $N$ for the unit $(\xi^a\gamma)^j$ or its inverse, at most $8er\mu$ operations by the same jet bound.
Adding two forward changes and one inverse gives the assertion since
\[
 3Lr+10er+2d+3\cdot8er=3Lr+36er.
\]
\end{proof}

\subsection{Short axes and the ground field}

\begin{lemma}\label{lem:transform_words_over_a_cyclotomic_algebra}
For a characteristic-zero field $E$ and a power of two $\varpi\geq2$ put
\[
 R:=E[z]/(z^{\varpi/2}+1).
\]
Use the words of Lemma~\ref{lem:upper_lift} with monomial layers over $R$ whose nonzero entries are units.
One may also use a layer of direct sums of tensor Fourier transforms of cyclic groups of orders $b$ dividing $\varpi$, using the roots $z^{\varpi/b}$.
The Fourier inverses and the geometric lifting identities hold over $R$ for these roots.
Any shear with coefficient in $R$ is the product of at most two diagonally scaled unit shears.
\end{lemma}
\begin{proof}
The polynomial defining $R$ has distinct roots over a splitting field and all have order $\varpi$.
Thus the inverse Fourier formulas and the unit conditions $u^i-1$ in the lifting construction hold component by component.
The remaining prescribed nonzero scalars from $E$ are units as well.
The entries of a circulant after diagonalization may be zero divisors in $R$.
For every such shear coefficient $a\in R$, choose a nonzero rational $c$ different from all the finitely many components of $a$ over the splitting field.
Both $c$ and $a-c$ are units, since they vanish at none of the roots.
Perform the shear as two consecutive shears with these coefficients, each a diagonal conjugate of the unit shear.
This costs only a bounded number of layers, even for a direct sum of such shears.
This justifies every step of Lemma~\ref{lem:upper_lift}, including its triangular Toeplitz factorization, over $R$.
The new layers are closed under direct sums, tensor products and inversion up to permutations and scalings.
Consequently the proof of Lemma~\ref{lem:upper_sync} applies with an additional slot for this layer.
\end{proof}

\begin{lemma}\label{lem:packing_cyclotomic_words_over_the_ground_field}
Let $K$ have characteristic zero and let $E=K(\xi)$ have degree $e$.
Use $R$ of Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra}.
For a word on $V$ registers with final matrix over $E$, one can pack $\varpi/2$ independent $E$-valued inputs into the coefficients of $z$ in each register of $R$.
For a Fourier layer the weights of Lemma~\ref{lem:weighted_sparse_matrices_over_cyclotomic_fields} bound the cost per ground coordinate in arithmetic operations up to a factor of four.
A monomial layer costs $O(Ve\varpi\mu_K(4e\varpi))$ arithmetic gates, or the corresponding number of linear gates when using fixed products.
If the final matrix is over $K$, one can pack $e\varpi/2$ independent $K$-valued inputs.
\end{lemma}
\begin{proof}
Use the power basis of $\xi$ in each coefficient.
The asserted outputs follow by linearity over the respective field of definition.

For the Fourier layer work over the subfield $\mathbb Q[z]/(z^{\varpi/2}+1)$ in $R$.
Indeed substituting $z+1$ in this polynomial gives Eisenstein's criterion at two for $\varpi\geq4$, and $\varpi=2$ is immediate.
Each rational linear gate uses at most three arithmetic operations per ground coordinate.
A gate with coefficients in this subfield can apply two fixed rational matrices of side $\varpi/2$ on each of the $e$ slices and add the resulting coordinates.
This uses at most $2\varpi$ operations per ground coordinate, within the asserted allowance.

For an arbitrary fixed multiplier of $R$, represent both operands as polynomials in $Y,z$ of separate degrees below $e,\varpi/2$, with $Y$ representing $\xi$.
Substitution $Y=w$, $z=w^{2e-1}$ separates the coefficient products without overlap as in Lemma~\ref{lem:upper_product_jets}.
Reduce each resulting coefficient polynomial modulo the minimal polynomial of $\xi$ by the fixed products of that lemma, then fold the powers of $z$ using $z^{\varpi/2}=-1$.
The total operand lengths are $O(e\varpi)$, each at most $4e\varpi$.
For fixed multipliers apply the linear part argument of Lemma~\ref{lem:upper_grid}.
This proves the last cost assertion.
\end{proof}

\subsection{Restoration on paired fibers}

\begin{lemma}\label{lem:pair_lift}
Let $q$ be a primitive $a$th root in a characteristic-zero field and let $b\geq2a$.
On $a+b$ registers one can apply $V_a(q)$ to each of two length-$a$ inputs, restoring the other registers, by $12$ layers of invertible length-$b$ circulants or identities and six unit shear layers, separated and flanked by monomial maps.
If the length-$b$ transform is available on its own registers with $D'$ Fourier layers as in Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra}, this costs at most $24D'+18$ Fourier layers.
When $\eta^a=(-1)^{a-1}$ in the field, a single input takes two such rounds.
\end{lemma}
\begin{proof}
Let $A$ be a Toeplitz matrix of side $a$.
Embed its diagonals in a circulant $L$ of length $b$.
Only the displacements $1-a,\ldots,a-1$ are prescribed, so the coefficient at displacement $a$ remains free.
In this variable the coefficient of degree $b$ in the determinant is the determinant of a cyclic shift.
It is nonzero, so the infinite field permits a choice making $L$ invertible.
Its inverse commutes with the cyclic shift, hence is itself circulant.

To add $Ax$ to $y$, complete only $x$ to length $b$ by arbitrary entries $u$.
Write $R$ for projection onto the first $a$ entries. We have
\[
 Ax=\tfrac12R L(x,u)+\tfrac12R L(x,-u).
\]
For each summand set the indicated signs, apply $L$, add half the first $a$ entries to $y$, then undo $L$ and restore the signs.
Each addition is a unit shear layer up to diagonal conjugation.
This restores both $x$ and $u$ and uses four circulant layers and two shear layers.
By the chirp identity in Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero}, $V_a(q)$ and $V_a(q)^{-1}$ are diagonally equivalent to Toeplitz matrices.
Conjugate the additions by the corresponding invertible scalings.
The three additions of Lemma~\ref{lem:upper_lift} now give $B:=\operatorname{diag}(V_a(q),V_a(q)^{-1})$ up to monomial maps.
Since $V_a(q)^2$ is a scaled reflection, this gives the paired computation.

When the length-$b$ word is available, diagonalize each circulant by that transform and its inverse.
All diagonal entries are units, since the circulant is invertible and the roots are primitive on every component as in Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra}.
Inversion uses a reflection and scaling with the same word.
Each shear costs three Walsh layers. Indeed, as in Lemma~\ref{lem:routing_bit_flips_through_matched_paths}, we have
\[
 D_2\operatorname{diag}(3,1)D_2\operatorname{diag}(1,2)D_2
 =\begin{pmatrix}8&0\\10&-6\end{pmatrix}.
\]
Diagonal scalings give the unit shear, and tensoring gives the shear blocks.
Adjacent monomial layers merge, giving $12\cdot2D'+6\cdot3$ layers in all.

Put $d_j:=\eta^j q^{\binom j2}$ and $D_0:=\operatorname{diag}(d_j)$.
These entries are periodic modulo $a$, and $d_{i+j}=d_i d_j q^{ij}$.
Translating the summation variable by $i+j$ gives
\[
 (D_0V_a(q)D_0V_a(q)D_0)_{ij}=d_i d_j\sum_{k=0}^{a-1}d_k q^{(i+j)k}
 =q^{-ij}\sum_{k=0}^{a-1}d_k .
\]
The sum is nonzero by invertibility.
In $B(D_0\oplus I)B$ the first block is therefore converted to $V_a(q)$ by diagonal maps and a reflection.
The second block $V_a(q)^{-2}$ is monomial, so the second array can be restored.
\end{proof}

\begin{lemma}\label{lem:pair_word}
Let $v:=\log t\geq268$. Consider cyclic axes of lengths at most $2^{v^2}$ over a field $E$ of characteristic zero containing the prescribed roots.
Allow further roots whose combined order has logarithm at most $J:=2^{17}(1+v)^4$ and include them in $E$.
For a common power of two $\varpi$, either direction of the tensor transform has a word with restoration over $R:=E[z]/(z^{\varpi/2}+1)$ on at most five times the original volume.
It has $D$ Fourier layers as in Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra}, with orders dividing $\varpi$ and compatible roots given by powers of $z$, separated and flanked by at most $D+1$ monomial layers.
For at least $1024$ simultaneous copies the word needs only the registers of those copies.
For $t<U:=\operatorname{tow}_6(512)$ one can take $\varpi=2$ and $D+6\leq 2^{52}$.
For axes of length at most $64t$ one can also require $D+6\leq 2^9(v+14)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:pair_lift} with $2a\leq b<4a$.
As in Lemma~\ref{lem:upper_sync}, group the nonsingleton axes in sets of four to seven and process the axes in a set successively.
On an axis with $h\geq3$ fibers use $\lceil h/2\rceil$ paired calls.
For even $h$ use disjoint pairs.
For odd $h$ pair one distinguished fiber first with a second and then with a third, pairing the remaining $h-3$ fibers disjointly.
On the distinguished fiber use the diagonal maps and reflection of Lemma~\ref{lem:pair_lift} to turn its two transforms into one.
On the two partners the inverse block is converted to the forward transform separately.
Put the two overlapping calls in different rounds and distribute all disjoint calls in the remaining slots.
All temporary entries may come from any unused registers in that round since each call restores them.

As $a+b\leq5a$, each round accommodates $\lfloor h/5\rfloor$ calls.
For groups of four through seven axes the lower bounds on $h$ are $8,16,32,64$ respectively.
Thus $5,4,3,3$ rounds per axis suffice, respectively.
Indeed for $k:=\lfloor h/5\rfloor$ we have $\lceil h/2\rceil\leq\lceil(5k+4)/2\rceil$ and $k\geq1,3,6,12$ in the four cases.
Each group takes at most $21$ rounds.
Synchronize the groups by tensoring the Fourier layers, using identities for padding.
With fewer than four axes use two rounds per axis and five times the original volume, giving each fiber a separate auxiliary array and temporary registers.
With at least $1024$ copies include the copy index as an identity factor, so three rounds per axis suffice on the given registers.
Thus the initial step costs at most $21(24D'+18)+6\leq504(D'+6)$ including the additive six.

For a regular step let $w:=\log a>96$.
Use the primes in $[\max\{1024,w\},128w]$.
Their total logarithm exceeds $w+1$ by the bounds in Lemma~\ref{lem:bounds_for_primes_and_prime_pairs}, since $64w-3\max\{1024,w\}>w+1$.
Take the longest prefix of product below $2a/2^{52}$, appending $5^5$ if the prefix length is odd.
Divide $2a$ by this product, leaving a quotient $2^{40}<R_0\leq2^{59}w$ by the next prime.
Top up with $2^i3^j$ for $j\in\{7,8,9,10\}$, taking the least such number at least $R_0$.
It is at most $4R_0/3$, since after removing a common factor $3^7$ the positions modulo powers of two are $1,9/8,3/2,27/16$ in that order.
Both powers are at least $1024$, since $2^{40}/3^{10}>1024$.
Thus $2a\leq b\leq8a/3$ and $b$ has an even number of coprime factors between $1024$ and $2^{60}w$.

After the Chinese remainder permutations pair the factors of $b$.
For an axis of such a pair the number of fibers is $h\geq1024$.
For $b/a\leq8/3$ the number of slots per round is at least $\lfloor 3h/11\rfloor$, so two rounds suffice since $\lceil h/2\rceil\leq2\lfloor 3h/11\rfloor$.
For a final power-of-two lift the ratio may approach four, in which case three rounds suffice with $\lfloor h/5\rfloor$ slots.
Thus a regular step on a pair costs at most $4(24D'+18)+6\leq96(D'+6)$ including the additive six.
For the final lift, if the power-of-two transform takes $D_0$ layers, the corresponding bound on a pair is $144(D_0+3)+6$.
For unequal depths bound each axis by half the larger of the two pair bounds, then pad shorter groups with identities before synchronization.

Stop regular steps at $a\leq2^{600}$.
After the first step the side is at most $2^{60}v^2$, since $w\leq v^2$.
After $i\geq2$ such steps it is at most $2^{64}\mathcal L_i(t)$, starting with $2^{60}(60+2\log v)\leq 2^{64}\log v$.
If the next iterated logarithm is $y$, then $w\leq64+y$, so $y>32$ on an active step and $2^{60}(64+y)\leq2^{64}y$.
For $t<U$ there are at most five steps since $2^{64}\mathcal L_5(t)\leq2^{64}\cdot2^{512}<2^{600}$.
Take the least power of two at least $2a$ for the final lift and use at most $D_0=602$ Walsh layers by radix two with roots in $E$.
Inversion uses reflections and diagonal scalings with no additional Fourier layers.
Adjacent monomial layers merge.
Consequently
\[
 D+6\leq 504\cdot96^4(144\cdot605+6)<2^{52}.
\]
For sides at most $64t$ we may alternatively lift directly to powers of two, giving $D+6\leq504(v+14)$.

The extra roots for the regular lifts need only the primes at most $512v^2$, powers of three through $3^{10}$, $5^5$ and powers of two through $2^{62}v^2$.
The final Walsh lifts, the direct alternative and all the roots $\eta$ can be supplied by increasing the power-of-two bound to $2^{v^2+4}$.
Indeed for even $a$ a primitive root of twice its two-part suffices.
The logarithm of the combined order is at most $\log(\lceil512v^2\rceil!)+10\log 3+5\log5+v^2+4<J$.
\end{proof}

\subsection{The last power of two}

\begin{lemma}\label{lem:close_length}
For $R_0\geq2^{42}$ there exist integers $i\geq15$ and $2^{26}\leq o<2^{28}$ with $\gcd(o,10)=1$ and
\[
 R_0\leq 2^io\leq(1+2^{-24})R_0 .
\]
For $a$ with $w:=\log a\geq 2^{32}$ there is a length $2a\leq b\leq 2(1+2^{-24})a$ with an even number of pairwise coprime factors between $2048$ and $2^{60}w$.
These factors are primes in $[w,8w]$, the two factors $2^i,o$ as above, and possibly $5^5$.
\end{lemma}
\begin{proof}
Put $i:=\lfloor\log R_0\rfloor-26$, so $2^{26}\leq R_0/2^i<2^{27}$.
Take $o$ to be the least integer at least $R_0/2^i$ coprime to ten.
The successive residues $1,3,7,9$ modulo ten have gaps at most four, so $o<R_0/2^i+4$.
This proves the first claim.

For the second take the longest prefix of the primes in $[w,8w]$ of product less than $2a/2^{54}$.
The next prime exists by the estimates for $\theta$ in Lemmas~\ref{lem:short_prime_interval} and~\ref{lem:bounds_for_primes_and_prime_pairs}, since $1.31\cdot8w-3w>w+1$.
If the prefix length is odd append $5^5$.
Divide $2a$ by this product, giving a quotient $2^{42}<2^{54}/5^5<R_0\leq2^{57}w$.
Complete the product using the first claim.
Both new factors are coprime to the previous ones since $o<2^{28}<w$ and $5\nmid o$.
\end{proof}

\subsection{Six additions with common auxiliary entries}

\begin{lemma}\label{lem:transfer_six}
Let $V_a(q)$ be as in Lemma~\ref{lem:pair_lift}, and suppose the field also contains a primitive eighth root and, for even $a$, a primitive root of order twice the two-part of $a$.
Let $2a\leq b\leq8a/3$ and allow a primitive $b$th root in the field or componentwise over the ring of Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra}.
For $h\geq1024$ fibers of length $a$, all $h$ transforms can be done in place in twelve successive phases.
Each phase uses four layers of length-$b$ transforms or their inverses, along with at most $512$ Walsh layers, and monomial maps.
Writing $n_i$ for the number of length-$b$ blocks in each of the four layers in phase $i$, we have
\[
 \sum_{i=1}^{12}n_i\leq 3h/2+18.
\]
\end{lemma}
\begin{proof}
Let $R$ be the reflection sending index $j$ to $-j$ modulo $a$, and let $\iota^2=-1$.
The field contains $\sqrt a$.
Indeed a primitive eighth root plus its inverse squares to two.
For each odd prime $p\mid a$ use a primitive $p$-th root $\omega$ obtained from $q$ and let $\chi$ be the quadratic character modulo $p$.
By writing the second index in the square as $xt$ we have
\[
 (\sum_{x\ne0}\chi(x)\omega^x)^2
 =\sum_{t\ne0}\chi(t)\sum_{x\ne0}\omega^{x(1+t)}=p\chi(-1),
\]
where the inner sum is $p-1$ at $t=-1$ and $-1$ otherwise.
Thus one has a square root of each prime divisor of $a$.
Put
\[
 L_0:=(I+R)/2+\iota(I-R)/2,
 \qquad S:=V_a(q) L_0/\sqrt a.
\]
Then $L_0^2=R$, $RV_a(q)=V_a(q)R$ and $V_a(q)^2=aR$, so $S^2=I$.

Put $P:=(I-S)/2$.
Consider the following matrices with columns $u_i$ and rows $v_i^{\mathsf T}$ respectively.
\[
 A:=\begin{pmatrix}
 1&0&0&0&0&-1\\
 0&1&0&0&-1/2&-1/2\\
 0&0&1&0&0&-1\\
 0&0&0&1&-1/2&-1/2
 \end{pmatrix},
 \qquad
 B:=\begin{pmatrix}
 0&2&2&-10\\
 1&0&2&-6\\
 4&-2&0&-2\\
 7&-2&-2&0\\
 4&-2&-2&2\\
 -2&-2&-2&10
 \end{pmatrix}.
\]
For four fibers $y$ and any fixed auxiliary vector $z$ of length $a$, perform in order $i=1,\ldots,6$ the updates
\[
 y\gets y+u_i\otimes(P(v_i^{\mathsf T}y)+z).
\]
Here $v_i^{\mathsf T}y$ denotes the linear combination of the current fibers.
Let $L$ be the strictly lower triangular part of $BA$.
By multiplication we have
\[
 v_i^{\mathsf T}u_i=0,\quad A{\bf1}=0,\quad
 A(I-L)^{-1}B=-2I,\quad A(I-L)^{-1}{\bf1}=0,
\]
where the inverse is $\sum_{j=0}^5L^j$.
On the kernel of $P$ the changes cancel by $A{\bf1}=0$.
On its image the six vectors added along the columns of $A$ form $(I-L)^{-1}(By_{\rm in}+{\bf1}\otimes z)$, using the projections of $y_{\rm in}$ and $z$ there.
The last two identities give negation, independently of $z$.
This applies $S$ on all four fibers, and multiplication by $\sqrt a L_0^{-1}$ gives $V_a(q)$.

Use a four-dimensional change of basis sending $u_i$ to the second coordinate vector and $v_i^{\mathsf T}$ to the first coordinate functional, possible by their orthogonality.
Add $Px+z$ from the first fiber $x$ to the second in this basis.
The identity term uses one scaled addition.
For the other term first apply $L_0$ to $x$ and use the input and output scalings of the Toeplitz representation of $-V_a(q)/(2\sqrt a)$.
Complete the scaled input to length $b$ with the same $b-a$ further entries in all six phases.
Apply the invertible circulant in Lemma~\ref{lem:pair_lift}, add the scaled first $a$ entries to the target, then undo the circulant and the source changes.
This gives exactly the required addition with $z$ the scaled projection of the circulant applied to the completion with zero first fiber.
The entries used for completion are restored and the same circulant and scalings are used throughout, so $z$ is constant over the six phases.
This takes four length-$b$ transforms per phase.
Each change of basis or its inverse uses at most twelve scaled shears by elimination, and $L_0$ or its inverse needs at most two on the disjoint reflection pairs.
Including the final conversion and three Walsh layers per shear by Lemma~\ref{lem:pair_lift}, the stated allowance suffices.

Write $h=4k+r$ with $r\in\{0,2,3,5\}$.
Divide the $k$ groups of four as equally as possible between the first and last six phases.
Handle the $r$ remaining fibers by at most three paired calls of Lemma~\ref{lem:pair_lift}, using overlapping pairs for three fibers as in Lemma~\ref{lem:pair_word}.
Put overlapping calls in opposite halves and at most two calls in each half.
The requisite $\eta$ is one for odd $a$ and exists by the root assumption for even $a$.
One paired call takes six phases, each consisting of a circulant, a shear and the inverse circulant with the same four transform slots.
All calls in a half therefore fit on the original registers since
\[
 \lceil k/2\rceil(3a+b)+2(a+b)\leq ha.
\]
Here each four-fiber group includes its own completion, borrowed from unused fibers in that half and restored before the next half.
The total phase count with multiplicity is at most $6k+18$ as claimed.
\end{proof}

\subsection{A schedule with independent groups of eight fibers}

\begin{lemma}\label{lem:word_independent}
Consider $d\geq1$ cyclic axes of logarithmic lengths $y_i>350$ and $h$ identity fibers.
Use Lemma~\ref{lem:transfer_six} with the required roots and lifts of lengths $b_i$.
For $d<2^{24}$ assume $\log h\geq 3d+30$.
Then at most four successive computations on the original volume suffice, up to monomial layers.
In each computation one tensors across a subset of the axes, using ten phases with eight fibers on every active axis.
There are $40$ slots for transforms of lengths $b_i$, plus at most $10\cdot512$ Walsh slots per computation.
Writing $Y:=\sum_i y_i$, the sums of expected logarithmic widths over these two kinds of slots in computation $j$ are bounded by
\[
 c_j A Y,\qquad c_j(10\cdot512)Y/350,
 \qquad \sum_j\sqrt{c_j}<1.094,
\]
where $A$ is any common upper bound for $6(b_i/2^{y_i})(\log b_i)/y_i$.
The expectations refer to a uniform register.
For $y_i>50000$ the sum of square roots can be taken below $1.009$.
If $y_i>2^{100}$ one can replace the denominator $350$ by $2^{100}$ and require $\sum_j\sqrt{c_j}<1.001$.
\end{lemma}
\begin{proof}
When $d\geq2^{24}$ reserve the $l:=\lceil(3d+30)/350\rceil$ shortest axes.
Their combined length is at least $2^{3d+30}$.
First transform all other axes using the reserved coordinates as identity fibers.
Then reverse the roles, since $350(d-l)\geq3d+30$.
The reserved axes have total logarithmic length at most $\delta Y$ with
\[
 \delta:=(3+30/2^{24})/350+2^{-24},
\]
since $l/d\leq\delta$ and their average is at most the overall average.
For fewer axes use the given identity fibers and omit the second part.

In each part with $d'$ active axes make disjoint sets of $8^{d'}$ identity fibers.
Use a further set of the same size to cover any remainder, overlapping an earlier set as needed.
Process the disjoint sets together and the further set separately.
On each overlapped fiber insert the tensor of the diagonal maps of Lemma~\ref{lem:pair_lift} between the two applications, and the required endpoint scalings and reflections.
Thus two applications give exactly one transform on that fiber.
The further set uses at most a $2^{-30}$ fraction of the registers.
We may therefore take $c_j$ from $1,2^{-30},\delta,2^{-30}\delta$, whose square roots sum to less than $1.094$.
For $y_i>50000$ or $y_i>2^{100}$ replace $350$ by the corresponding lower bound in the definitions of $l$ and $\delta$ to obtain the sharper estimates.

Within a set use the Cartesian product of $d'$ indices of size eight.
On one axis of length $a$ with lift $b$, split the eight fibers into two groups of four.
Perform the six updates of Lemma~\ref{lem:transfer_six} on the first group in phases one through six and on the second group in phases five through ten.
Defer the final conversion from $S$ to $V_a(q)$ on both groups until all updates finish.

For the first group use the same $b-a$ entries of the last two fibers of the second group as completion in all its updates.
These two fibers are unchanged by the first two updates of the second group, since $u_1,u_2$ are the first two coordinate vectors.
Conversely fix two independent linear forms annihilating $u_5,u_6$ and apply them to the first group.
Use the same $b-a$ entries of the two resulting fibers as completion for the second group.
These fibers are unchanged from the start of phase five onwards.
Both completions fit since $b-a<2a$.

To see that both updates in either common phase can be made simultaneously, write $i=5,6$ for the update in the first group and $j=i-4$ for that in the second group.
In the first group choose a basis of coordinate functionals with first row $v_i^{\mathsf T}$ and last two rows the fixed forms.
These three rows are independent and annihilate $u_i$, since $v_5^{\mathsf T}u_6=-2$ and $v_6^{\mathsf T}u_5=-4$.
Take the second row to have value one on $u_i$.
Use the same construction in the second group with first row $v_j^{\mathsf T}$ and last two rows the last two coordinate functionals, since $v_1^{\mathsf T}u_2=2$ and $v_2^{\mathsf T}u_1=1$.
Each group now uses just its first two coordinates and part of the last two of the other group, so the circulant operations run on disjoint registers.
Both completions are restored before undoing the basis changes.
In the phases without overlap put the unused group in coordinates displaying the required completion.
This proves that the auxiliary vector for each group stays fixed throughout its six updates, as required in Lemma~\ref{lem:transfer_six}.
Each four-dimensional basis change uses at most twelve shears and monomial maps.
Performing the changes in parallel, undoing them, and including the two-coordinate operations of that lemma fits $512$ Walsh slots per phase, with three slots per shear.

Each phase takes four transform slots, carrying one block or two in the common phases.
With each block using $b$ of the $8a$ registers, the total expected logarithmic width is $4\cdot12(b/(8a))\log b$.
Each Walsh slot adds at most one bit per active axis.
These bounds add on tensor products and average on direct sums, yielding the claims.
\end{proof}

\begin{lemma}\label{lem:word_terminal}
For paired axes of lengths between $1024$ and $2^{350}$, with the roots provided below, there is a simultaneous word using only the given registers and two sets of Walsh slots.
Their numbers of slots and bounds on the sum of expected widths divided by the sum of the logarithms of the active axis lengths are respectively
\[
 (34656,22.5),\qquad (1440,17).
\]
An identity partner of length at least $1024$ is allowed.
There are weights $\gamma_j>0$ on the slots, common to all such schedules, satisfying
\[
 \sum_j\gamma_j\leq42663,\qquad
 \sum_j\E[m_j]/\gamma_j\leq14.5Y,
\]
where $m_j$ denotes logarithmic width on a uniform register and $Y$ is the sum of the logarithmic lengths of the active axes.
\end{lemma}
\begin{proof}
For an axis of length $a$ put $y:=\log a$.
Take the least $b:=2^i3^j\geq2a$ with $0\leq j\leq4$, $i\geq0$.
Then $b\leq64a/27$ by considering the ratios modulo powers of two in the order $j=0,2,4,1,3,0$.
The largest ratio is $32/27$ and $3^4<2a$.
We require the roots of orders $3^j$, the power-of-two roots through the lifted lengths and the roots in Lemma~\ref{lem:transfer_six}.

A ternary transform uses four Walsh layers each acting on two of the three coordinates.
Indeed first take the sum and difference of the last two inputs.
Writing $\omega$ for a primitive third root, form the two outputs $x+s$ and $x-s/2$ from the first input $x$ and that sum $s$, and scale the difference by $(\omega-\omega^2)/2$.
Finally take the sum and difference of the last two values.
The middle operation on $(x,s)$ is diagonally equivalent to
$D_2\operatorname{diag}(1,z)D_2$ with $(1+z)/(1-z)$ a square root of $-1/2$.
Such a root is available from a primitive eighth root, and diagonal equivalence follows by comparing the products of the diagonal and off-diagonal entries.

Use the Chinese remainder permutation and radix two and three at length $b$, allowing all the corresponding roots.
The slot count is at most $i+4j\leq361$ and the sum of the mean widths at most $i+8j/3\leq y+5.58\leq1.558y$.
Use Lemma~\ref{lem:transfer_six} on the two axes in succession, tensoring across pairs.
The length-$b$ transforms therefore take at most $96\cdot361$ slots, and for $h\geq1024$ fibers the sum of their expected widths per axis is at most
\[
 4(1.5+18/1024)(64/27)1.558y<22.5y .
\]

For the other slots at most $60$ per phase suffice.
To send $u_i$ to a coordinate use at most three shears and monomial maps.
The transformed row vanishes at that coordinate, so two more shears and monomial maps suffice to reduce it to a different coordinate functional.
With the inverse, at most ten shears are needed.
The maps $L_0,L_0^{-1}$ on the source need at most four further shears by elimination on the reflection pairs.
The two additions require two more.
At three Walsh slots per shear, $48$ slots per phase suffice, also covering any paired calls.
In each such slot at most two fibers of each group participate, and the same two-fiber allowance applies to the paired calls.
The fraction is at most $2(h/8+1/2+2)/h<.255$ since the groups are divided as equally as possible.
For the final conversion use six additional Walsh slots on all four fibers in the last phase of each half.
Thus $24\cdot60$ slots suffice, and the sum of expected widths on each axis is at most $.255\cdot12\cdot48+12<170\leq17y$.

Pad each of the $96$ lifted transforms to $361$ slots at the end.
Assign weight $2.6$ to its first $24$ slots and one to the rest.
Assign weight three to all $1440$ other slots.
Their total weight is $96(24\cdot2.6+337)+3\cdot1440<42663$.
For $i+4j\leq24$ the weighted width sum with reciprocal weights per axis is at most $(22.5/2.6+17/3)y<14.5y$.
Otherwise among the first $24$ slots at most sixteen are ternary slots, so their combined mean width within a lift is at least $24-16/3$.
Thus the reciprocal-weight sum on this axis is at most
\[
 4(1.5+18/1024)(64/27)
 (y+5.58-(1-1/2.6)(24-16/3))+170/3
 \leq14.5y .
\]
Adding over the axes proves the claim.
\end{proof}

\begin{lemma}\label{lem:word_width}
For a schedule of Fourier slots with given reference width $Y$, suppose there is a fixed partition of the slots into classes.
For class $i$ let $N_i$ bound its slot count, with the sum of expected widths over its slots bounded by $B_iY$.
Then $\sum_j\E[\sqrt{m_j}]\leq Q\sqrt Y$ where $m_j$ is the logarithmic width in slot $j$ at a uniform register and
\[
 Q:=\sum_i\sqrt{N_iB_i}.
\]
Synchronized tensor products and direct sums using the same estimates retain them, with the reference widths respectively added and averaged by volume.
Substituting such a schedule into each slot of a class with parameters $(N,B)$, with local reference widths the logarithms of the active lengths, gives a coefficient of at most $\sqrt{NB}Q$ for those slots together.
\end{lemma}
\begin{proof}
Apply Cauchy--Schwarz over the slots and the uniform register within each class, then sum.
For tensor products the lengths multiply on every register, while for a direct sum the register probabilities weight the summands by volume.
For substitution, count the occurrences of class $i$ across the $N$ slots together.
There are at most $NN_i$ slots of this kind, and the sum of their expected widths is at most $BB_iY$ by averaging over the active blocks.
These estimates give the stated multiplier.
One can also take $Q:=\sqrt{NB}$ for a schedule with common positive weights $\gamma_j$ such that $\sum_j\gamma_j\leq N$ and $\sum_j\E[m_j]/\gamma_j\leq BY$.
This is weighted Cauchy--Schwarz.
The same substitution rule holds for this child schedule by repeating its weights in each parent slot and summing the weighted widths.
All counts allow identity slots of width zero for padding.
\end{proof}

\subsection{The mean width of the higher orders}

\begin{lemma}\label{lem:two_fiber_lift_to_a_nearby_length}
Suppose $q$ is a primitive $a$th root in the characteristic-zero field $E$ and $\eta^a=(-1)^{a-1}$ in $E$.
For $a\leq b\leq2a$ allow the length-$b$ Fourier transform over $E$ or componentwise over $R$ of Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra}.
On $2b$ registers one can apply $V_a(q)$ on each of two fibers of length $a$, restoring all other registers.
This uses twelve transform slots, each on two disjoint length-$b$ arrays, and at most $36$ Walsh slots, up to monomial maps.
\end{lemma}
\begin{proof}
We adapt the periodic extension in the proof of Lemma~\ref{lem:positive_pair} to characteristic zero.
The three additions in Lemma~\ref{lem:pair_lift} require $V_a(q)$ or its inverse.
For $d_j:=\eta^j q^{\binom j2}$ we have $d_{j+a}=d_j$ and
$d_{i-j}=d_i d_{-j}q^{-ij}$.
Thus, up to invertible diagonal maps, each addition uses the matrix with entries $d_{i-j}$ or $1/d_{i-j}$.

Extend the periodic kernel to a Toeplitz matrix of side $b$.
Complete both fibers by arbitrary entries.
For $0\leq j<b-a$ subtract the spare source entry $a+j$ from source entry $j$, and add destination entry $j$ to spare destination entry $a+j$.
These are disjoint shears.
Add the extended matrix on the source to the destination and undo the preparations.
The source sums on each residue class modulo $a$ are the required inputs and the destination increments coincide within each class.
This proves restoration and the asserted addition.

Write the extended matrix as $L_1+D L_2D^{-1}$ with $D_{ii}:=2^i$ and circulants $L_1,L_2$.
For each displacement $1\leq i<b$ the two circulant coefficients solve the system with rows $(1,2^i)$ and $(1,2^{i-b})$ at the differences $i,i-b$.
The rows are independent since $2^b\ne1$ in characteristic zero.
At zero split the diagonal coefficient to make both circulants invertible, possible over the infinite field since both determinants have degree $b$ with nonzero leading coefficient in the free parameter.
For each circulant transform both arrays together, perform the diagonal addition and undo both transforms.
All the diagonal entries are units even in the componentwise calculation since the circulant is invertible.
Thus a single unit shear layer up to diagonal conjugation suffices between the two transform slots.
There are four transform slots and four shear layers per addition, including the initial and final preparations.
Each shear layer needs three Walsh slots by Lemma~\ref{lem:pair_lift}.
\end{proof}

\begin{lemma}\label{lem:schedule_for_nearby_transform_lengths}
Use the axes of Lemma~\ref{lem:two_fiber_lift_to_a_nearby_length} of log lengths $y_i:=\log a_i>H$ for $H\geq2048$, with a chosen length $b_i$ for each.
Require $b_i\leq(1+2^{-24})a_i$. For $d$ such axes assume at least $2^{21d+30}$ identity fibers if $d<2^{24}$.
There is a schedule on the given registers in at most four computations.
Each uses two rounds of twelve transform slots and $36$ Walsh slots each, apart from monomial maps.
For $Y:=\sum_i y_i$, the sum of expected log widths of the transforms in round $r$ of computation $j$ is at most
\[
 12 c_j\lambda_r(1+2^{-24})(1+2^{-23}/H)Y,\qquad
 (\lambda_1,\lambda_2):=(1-2^{-20},2^{-20}).
\]
The $c_j$ can be chosen independently of the axes, with
\[
 \sum_j\sqrt{c_j}\leq c(H):=(1+2^{-15})(1+\sqrt{(21+30/2^{24})/H+2^{-24}}).
\]
In particular $c(50000)<1.021$ and $c(2^{100})<1.001$.
\end{lemma}
\begin{proof}
Use the two parts of Lemma~\ref{lem:word_independent} with twenty-one bits per axis.
For $d\geq2^{24}$ first reserve the $\lceil(21d+30)/H\rceil$ shortest axes, then reverse the roles.
Each set supplies at least $2^{21d+30}$ identity fibers for the other.
The reserved axes have total log length at most $\delta Y$, where
$\delta:=(21+30/2^{24})/H+2^{-24}$.
For smaller $d$ use only the first computation and its possible remainder with the given fibers.
In either part with $d'$ active axes use sets of $2^{21d'}$ fibers, covering any remainder with one additional overlapping set of relative volume at most $2^{-30}$.
On its overlap two applications give one after the diagonal and endpoint adjustments of Lemma~\ref{lem:pair_lift}.
Thus $c_j$ can be taken from $1,2^{-30},\delta,2^{-30}\delta$, giving the claimed bounds.

On each axis use its own index of size $2^{21}$ and pair the fibers.
Process $2^{20}-1$ pairs simultaneously, borrowing from the remaining pair, and then process that pair borrowing from the restored registers.
Indeed $(2^{21}-2)b_i\leq2^{21}a_i$, and each call restores its borrowed entries.
In each transform slot the respective fractions of registers used are $\lambda_r b_i/a_i$.
Since $\log b_i\leq y_i+2^{-23}$, summing the widths on tensor products and averaging on direct sums gives the claim.
\end{proof}

\begin{lemma}\label{lem:compact_word}
For the axes and field of Lemma~\ref{lem:pair_word}, suppose $t\geq U$ and put $L:=\mathcal L_3(t)$.
Allow original axes up to $2^{v^2}$.
For at least $2048$ simultaneous copies, or a product of pairs with both sides at least $2048$, one can take $\varpi\leq L/512$ and $D+6=2^{47}\leq 2^9(v+14)$ with the indicated extra root budget, using only the given registers.
Assume that the volume $V$ of one input satisfies $\log V\leq t+8$ and, in each slot $j$ allowing orders greater than two, let $m_j$ be the binary logarithm of the Fourier block length at a uniformly chosen register, zero on identities.
Then
\[
 \sum_j\E[\sqrt{m_j}]\leq Q\sqrt{t+8},\qquad Q:=21510 .
\]
We also have
\[
 \sum_j\E[\sqrt{m_j}]\leq Q\sqrt{\log V}+2^{60}(1+v).
\]
\end{lemma}
\begin{proof}
Take $\varpi$ to be the largest power of two at most $ L/512$, so $\varpi> L/1024$.
At a regular step on an axis $a>2^{1206}L$ use Lemma~\ref{lem:close_length} with $a/2$ in place of $a$, giving $a\leq b\leq(1+2^{-24})a$.
Use the Chinese remainder permutations.
There are at most three regular steps along any branch.
Indeed from $a\leq 2^{v^2}$ the first bound on the factors is $2^{1196}v^2$, and the next two are $2^{1206}\log v$ and $2^{1206}L$, using $L\geq \operatorname{tow}_3(512)$.

For $2^{50000}<a\leq 2^{1206}L$ use the first claim of Lemma~\ref{lem:close_length} at $R_0=a$.
Thus $b=2^i o\leq(1+2^{-24})a$ and $2^i\leq 2^{1208}L<2^{1220}\varpi$.
The length-$o$ transform after the Chinese remainder permutation has $2^i\geq1024$ fibers.
By Lemmas~\ref{lem:pair_lift} and~\ref{lem:pair_word} it takes at most three rounds with a lift to the least power of two at least $2o$, using at most $30$ Walsh slots for each transform at the lifted length.
For the other factor write $c:=2^i$.
Over $R$ of Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra} this transform takes at most one slot with order dividing $\varpi$, followed if needed by at most $1220$ Walsh slots, up to monomial maps.
Include the required power-of-two roots in $E$ and identify $R$ with a product of copies of $E$ by evaluation at the primitive $\varpi$th roots.
For $c\leq \varpi$ use $z^{\varpi/c}$.
Otherwise choose on each component a primitive $c$th root whose $(c/\varpi)$th power is the value of $z$ there by lifting the odd exponent.
For $c=c_1c_2$ the input and output indices $j_1+c_1j_2$ and $i_2+c_2i_1$ give exponent
\[
 j_1i_2+c_1j_2i_2+c_2j_1i_1\pmod c .
\]
This gives a length-$c_2$ layer, a diagonal of units and a length-$c_1$ layer.
Use one factor $\min\{c,\varpi\}$ and then factors of two.
Indeed when $c>\varpi$ the remaining power of two is less than $2^{1220}$.
Their induced roots are the prescribed powers of $z$ and the sum of their logarithms is $\log c$.
The component argument of Lemma~\ref{lem:transform_words_over_a_cyclotomic_algebra} justifies inversion and circulant diagonalization.

For $a\leq2^{50000}$ lift directly to a power of two with at most $50002$ Walsh slots per lifted transform.
The extra roots suffice with all integer orders through $32v^2$ and powers of two through $2^{v^2+4}$, including the roots for the single-fiber calculation.
Their combined order has logarithm at most $\log(\lceil32v^2\rceil!)+v^2+4<J$.

Pair axes of length between $2048$ and $2^{50000}$ for direct Walsh lifts, using the copy index or another axis as an identity partner if necessary.
Original axes below $2048$ can occur only with the copies available.
Handle those separately by the initial schedule of Lemma~\ref{lem:pair_word} with final lifts to powers of two, at fewer than $2^{15}$ Walsh slots in all.
The factors of a regular lift have size at least $2048$ by Lemma~\ref{lem:close_length}.
The odd factor $o$ is treated as a single axis, and its order is covered by the factorial bound.

Process the regular axes by Lemma~\ref{lem:schedule_for_nearby_transform_lengths}, and separately use that lemma with the final lifts on axes between $2^{50000}$ and $2^{1206}L$, excluding the lower endpoint.
The roots for the periodic kernel exist since the double of each even two-part divides $2^{\lfloor v^2\rfloor+2}$.
In each recursive call the axes are the factors of one regular lift.
There are at least $2^{30}$ of them, since a lift from $a>2^{1206}L$ has logarithm at least $w:=\log a>\operatorname{tow}_2(512)$ and its factors have logarithms at most $1196+\log w$.
Thus whenever fewer than $2^{24}$ axes are required in either application, the other factors supply enough identity fibers.
At the original level set aside for separate treatment any of these two classes having fewer than $2^{24}$ axes.

Use the classes of Lemma~\ref{lem:word_width}, with reference width the sum of the active logarithms.
Separating the two rounds in each computation gives the coefficient before the factor $\sqrt{c_j}$ at most
\[
 12\sqrt{(1+2^{-24})(1+2^{-23}/50000)}
 (\sqrt{1-2^{-20}}+2^{-10})<12.02 .
\]
Each final lifted transform uses at most one slot allowing orders above two, of width at most $\log b$.
Thus $Q_0:=12.3>1.021\cdot12.02$ suffices for the final lifts.
At every regular step the axes have logarithmic lengths greater than $2^{100}$.
Use the substitution rule and the disjoint-list estimate proved in Lemma~\ref{lem:walsh_lift_mean} to obtain
\[
 Q_k:=\sqrt{12.3^2+(1.001\cdot12.02 Q_{k-1})^2}\qquad(1\leq k\leq3).
\]
Indeed the axes needing a final lift and those needing a regular step are disjoint.
The four bounds for $c_j$ and the round sizes give common classes for all calls.
Reserve separate slots for the alternatives, giving the inactive ones width zero.
All additions have the same order of the four transform slots, with changes of basis before or after them, and tensor products of the words use the same slots.

For all Fourier slots including Walsh, take $A_0:=19000000$.
Indeed, the final lifts cost at most
\[
 4(24(3(24\cdot30+18)+1222)+72)
\]
slots using the three paired rounds on the $o$ factor.
The paired direct lifts cost at most $6(24\cdot50002+18)$ by Lemma~\ref{lem:pair_word}, and the two bounds sum to less than $19000000$.
Thus $A_k:=19000000+4(24 A_{k-1}+72)$ suffices for $k\geq1$.

For the original axes set aside, use ordinary pairs throughout with Lemma~\ref{lem:transfer_six}, replacing a missing partner by the copy index or an inactive axis of length at least $2048$.
Such a partner exists since without the copies the original list consisted of pairs.
For this separate calculation use the lengths of Lemma~\ref{lem:close_length} with target $2a$ at both regular and final lifts, so that $2a\leq b\leq2.0042a$.
The same bounds on individual factors, number of steps and roots apply.
At every regular lift the factors occur in even number and are again paired.
With three rounds per axis for direct power-of-two lifts as above, the count for this separate calculation is bounded by
\[
 B_0:=19000000,\qquad B_k:=19000000+96B_{k-1}+24\cdot512,\qquad B_3<2^{46},
\]
since for the base case
$96(3(24\cdot30+18)+1222)+24\cdot512+6(24\cdot50002+18)<19000000$
and the two axes have $24$ phases with four transform slots apiece for either alternative.
The input volume on the axes treated separately has logarithm at most $2^{25}v^2$.
Every Fourier block in this calculation has width at most this quantity plus $v+1$ for one possible identity partner on the copy index, or plus $v^2$ for an inactive axis.
Indeed one may restrict a copy index to groups of sizes from $2048$ to $4095$.
Consequently these slots contribute at most $2^{46}\sqrt{2^{26}v^2}\leq 2^{60}(1+v)<\sqrt{t+8}$.
For the other slots the bound above is $Q_3\sqrt{\log V}$, as the total logarithm of the active axes never exceeds the reference width.
Since $Q_3+1<21510$ and $A_3+B_3+2^{15}+6<2^{47}$, the claims follow.
All inverse transforms use reflection and scaling with the same slots.
\end{proof}

\subsection{The mean width of the Walsh layers}

\begin{lemma}\label{lem:walsh_lift_mean}
For the axes and field of Lemma~\ref{lem:pair_word} suppose $t\leq \operatorname{tow}_4(270)$.
For at least $1024$ simultaneous copies, or a product of pairs with both sides at least $1024$, one can take $\varpi=2$ and $D+6=2^{56}$ with the indicated root budget, using only the given registers.
Assume that the volume $V$ of one input satisfies $\log V\leq t+8$ and let $m_j$ be the binary logarithm of the Walsh block length in slot $j$ at a uniformly chosen register, zero on identities.
Put $Q:=10600000$. Then
\[
 \sum_j\E[\sqrt{m_j}]\leq Q\sqrt{t+8},\qquad
 \sum_j\E[\sqrt{m_j}]\leq Q\sqrt{\log V}+2^{69}(1+v).
\]
\end{lemma}
\begin{proof}
First handle original axes of size less than $1024$ separately with a direct power-of-two lift and the initial schedule of Lemma~\ref{lem:pair_word}.
Such axes occur only with the copies available.
This uses at most $21(24\cdot12+18)<2^{13}$ slots, each of width at most $\log V$, since each synchronized group contributes at most one Walsh bit and there are at most $\log V$ nonsingleton axes.
For $w:=\log a>350$ modify the regular step of that lemma as follows.
Use the primes in $[\max\{2048,w\},128w]$, whose logarithms sum to more than $w+1$ by Lemma~\ref{lem:bounds_for_primes_and_prime_pairs}, since $64w-3\max\{2048,w\}>w+1$.
Take the longest prefix of product below $2a/2^{52}$ and append $5^5$ if the prefix length is odd.
Dividing $2a$ by the resulting product leaves $2^{40}<R_0\leq2^{59}w$ by the next prime.

Complete the product to $b$ by multiplying by the least $2^i p\geq R_0$ with $p$ a prime in $[1024,2048)$.
The ratio of successive choices is at most $1361/1327<1.026$.
Indeed deleting multiples of the primes through $43$ from this interval leaves $137$ primes, from $1031$ to $2039$, since $47^2>2048$.
Comparing consecutive survivors by cross multiplication gives the maximum at $1327,1361$, and the boundary ratio is $2062/2039$.
Thus $2a\leq b\leq2.052a$.
As $2^i>2^{29}$, the resulting even number of factors are pairwise coprime and each lies between $1024$ and $2^{60}w$.
There are at most three regular steps because the resulting sides are bounded successively by $2^{60}v^2$, $2^{64}\mathcal L_2(t)$ and $2^{64}\mathcal L_3(t)$ as in Lemma~\ref{lem:pair_word}, and $2^{64}\cdot2^{270}=2^{334}<2^{350}$.
The roots of Lemma~\ref{lem:pair_word} suffice, including powers of three through $3^{10}$.

Use Lemma~\ref{lem:word_terminal} for axes with logarithmic lengths between $10$ and $350$.
For regular steps use Lemma~\ref{lem:word_independent} with $A:=12.4$, since $6\cdot2.052(1+1.04/350)<12.4$.
Apply these two schedules successively, using the other axes as identity factors.
An unmatched terminal axis has an available partner, since there are copies or the initial axes occur in pairs, and the factors of every regular lift also occur in pairs.
In a recursive call if any factor has logarithmic length greater than $350$ then the preceding length had $w>2^{290}$.
The number of factors is at least $w/(60+\log w)>2^{30}$.
Thus even when fewer than $2^{24}$ axes are active, the identity fibers required by Lemma~\ref{lem:word_independent} are available inside this lift.
When two or three regular steps are available, process the regular axes of logarithmic length at most $2^{100}$ separately from those above this threshold.
For the former class all resulting sides are at most $2^{160}$, so one regular step suffices.
At the original level set aside each regular class of fewer than $2^{24}$ axes for the separate treatment below.

With reference width the sum of logarithmic lengths, Lemmas~\ref{lem:word_terminal} and~\ref{lem:word_width} give the terminal count and coefficient
\[
 A_0:=36100,\qquad Q_0:=790>\sqrt{42663\cdot14.5}.
\]
Use the common classes of Lemma~\ref{lem:word_width} for the four computations of Lemma~\ref{lem:word_independent}.
For one remaining regular step the substitution rule gives
\[
 A_1:=36100+4(40 A_0+10\cdot512),\qquad
 Q_1:=790+1.094(\sqrt{40\cdot12.4}Q_0+\frac{10\cdot512}{\sqrt{350}}).
\]
For $k=2,3$ regular steps remaining, the terminal and shorter regular axes together cost at most $A_1$ slots with coefficient $Q_1$.
The longer axes admit the sharper estimates of Lemma~\ref{lem:word_independent}, giving in all
\[
 A_k:=A_1+4(40 A_{k-1}+10\cdot512),\qquad
 Q_k:=Q_1+1.001(\sqrt{40\cdot12.4}Q_{k-1}+\frac{10\cdot512}{2^{50}}).
\]
Here each of the four computations uses its own classes and the last summand accounts for additional Walsh slots.
For the exceptional original set of fewer than $2^{25}$ regular axes in total, use the paired schedule of Lemma~\ref{lem:pair_word}, with an identity partner for an unmatched axis as above.
Its initial step takes at most six rounds on each pair, so the same bound of $504\cdot96^4(144\cdot605+6)<2^{52}$ slots applies.
The width of every block is at most $2^{26}v^2$, allowing one extra axis or a copy index restricted to groups of $1024$ through $2047$ copies.
Thus the contribution is at most $2^{56}\sqrt{2^{26}v^2}\leq2^{69}(1+v)<\sqrt{t+8}$.
The nonexceptional classes use reference width at most $\log V$ in Lemma~\ref{lem:word_width}.
Since $A_3+2^{13}+6<2^{40}$ and $Q_3+2^{13}+1<10600000$, both estimates follow.
We combine estimates for disjoint axis lists using their separate widths.
In Lemma~\ref{lem:word_width} a class with slot count $N$ and width bound $BY$ may be given weight $\sqrt{B/N}$ on each slot.
Both the sum of weights and the sum of expected widths divided by these weights and by $Y$ are then at most $\sqrt{NB}$.
The two analogous bounds for any weighted schedule can be made equal by scaling all weights.
Consequently two successive schedules on disjoint lists of widths $Y_1,Y_2$ with coefficients $P_1,P_2$ give coefficient $\sqrt{P_1^2+P_2^2}$ for width $Y_1+Y_2$.
Indeed multiply the balanced weights for list $i$ by $P_i$.
The sum of weights is at most $P_1^2+P_2^2$ and the reciprocal sum of expected widths is at most $Y_1+Y_2$.
These weights are independent of the lists and work also for padded slots.
If only $Y_1\leq Y$ and $Y_2\leq\alpha Y$ are used with $\alpha>0$, the coefficient $P_1+\sqrt\alpha P_2$ suffices.
Indeed leave the first balanced weights unchanged and multiply the second ones by $\sqrt\alpha$.

For the original axes below $1024$, there are at most $6426$ slots and on each axis at most five rounds of $24$ transforms and $18$ shear slots.
The sum of expected widths is at most $450$ times their total logarithmic length since $\log a+2\leq3\log a$ for each active length $a\geq2$.
This gives coefficient $\sqrt{450\cdot6426}$ for this list.
\end{proof}

\begin{lemma}\label{lem:balanced_last_lift}
Under the hypotheses of Lemma~\ref{lem:walsh_lift_mean} its two estimates hold with the following choices.
\begin{enumerate}
\item[(a)] If $2^{140}<v$ and $t\leq\operatorname{tow}_4(112)$, take $Q:=775000$.
\item[(b)] If $2500<v<10^8$ and all sides lie between $1024$ and $64t$, take $Q:=3500$.
\item[(c)] If $10^8\leq v\leq2^{140}$, take $Q:=6980$.
\item[(d)] If $v<10^8$, take $Q:=5000$.
\end{enumerate}
In Parts (b) and (d) allow also primes through $2^{33}$ in the extra roots, still within the budget $J$.
\end{lemma}
\begin{proof}
Write $w:=\log a$ for the logarithmic length of an axis.
Use the following parameters, where $W$ is the cutoff for direct terminal transforms and $P:=2^R$.
\[
\begin{array}{c|rrrrrr}
 &W&R&d_0&C_1&C_2&C_3\\ \hline
 \text{(a)}&8192&120&65&1.212&255&290\\
 \text{(b)}&2048&33&54&1.36&164&220\\
 \text{(c)}&8192&\lceil 2\log v\rceil+6&26&1.33&428&460\\
 \text{(d)}&8192&\max\{33,\lceil2\log v\rceil+6\}&130&1.33&208&235
\end{array}
\]
For $10\leq w\leq W$ use Lemma~\ref{lem:word_terminal} directly.
In its proof one can use any upper bound $W\geq24$ here, since $i+4j\leq w+11$ for the chosen length $2^i3^j$.
Pad to $W+11$ slots per lifted transform and retain the weights on the first $24$ slots and weight one thereafter.
The estimate on the reciprocal weights is unchanged.
The resulting coefficient is at most
\[
 g(W):=\sqrt{14.5(96(W+11+38.4)+4320)} .
\]
Here and below we use common weights as in Lemmas~\ref{lem:word_width} and~\ref{lem:walsh_lift_mean}.

We first analyze the last regular lift, used for $W<w\leq2^{114}$ in Part (a) and for every $w>W$ in Parts (b), (c) and (d).
The logarithmic weight of the primes in $(.79P,P]$ exceeds
$(1.31-1.62\cdot.79)P>w+2R$ by the proof of Lemma~\ref{lem:short_prime_interval}.
Indeed in Part (b) we have $w\leq v+6<10^8+6$, and in Part (c) we have $w\leq v^2$, $64v^2\leq P\leq128v^2$ and $60\leq R\leq286$.
In Part (d) use $w\leq v^2$, $P\geq64v^2$ and $33\leq R\leq60$.
Take the longest even prefix of these primes with product below $a/2^{42}$.
It contains $d\geq d_0$ primes since $(d_0+1)R+42<W$ in each row.
By the next two primes the quotient of $a$ by the product lies between $2^{42}$ and $2^{42+2R}$.
Complete the product to $b$ using the two factors $2^i,o$ of the first claim of Lemma~\ref{lem:close_length}.
Thus
\[
 a\leq b\leq(1+2^{-24})a,\qquad i\leq43+2R,\qquad 2^{26}\leq o<2^{28}.
\]
The factors are pairwise coprime since $o$ is odd and $.79P>2^{28}$.
Use the Chinese remainder permutation.
All required orders are covered by the factorial and power-of-two bounds of Lemma~\ref{lem:pair_word}, including twice the two-part of every even length for the periodic kernels.
In Parts (b) and (d) add at most $33\cdot2^{33}$ to the logarithm of the order, still below $J$ in total by $v\geq268$.

For the $d$ primes use the independent sets of eight fibers per active axis in the proof of Lemma~\ref{lem:word_independent}.
Write $y_0:=R-.35$, a lower bound on their logarithmic lengths.
Reserve the $\lceil(3d+30)/y_0\rceil$ shortest axes and then reverse the roles.
The reserved fraction of total logarithmic length is at most
\[
 \delta:=(3+30/d_0)/y_0+1/d_0 .
\]
Both parts supply enough fibers for the other since $(1-\delta)y_0>3+30/d_0$.
The same treatment of the overlap gives at most four computations with sum of square roots of the volume and width factors at most
$(1+2^{-15})(1+\sqrt\delta)<C_1$.

On each prime axis $p'$ form four pairs in the eight fibers and use Lemma~\ref{lem:two_fiber_lift_to_a_nearby_length} at length $P$.
Process three pairs together and then the last pair, since $6P\leq8p'$ and the borrowed entries are restored each time.
Each round has twelve transforms with $R$ binary stages each, and $36$ shear slots.
The respective fractions of the registers used by the binary stages are $(3/4)P/p'$ and $(1/4)P/p'$.
Using a separate class for each round and one class for all shear slots, the coefficient on the primes is at most
\[
 C_1(
 \frac{12R}{\sqrt{.79(R-.35)}}(\sqrt{3/4}+1/2)+\frac{72}{\sqrt{R-.35}}
 )<C_2 .
\]
For Part (c) use $R=286$ in the first term and $R=60$ in the second by monotonicity. In Part (d) use $60$ and $33$ respectively.
Use $i$ binary stages on the power of two and the terminal estimate $g(28)$ on $o$ with the power of two as identity partner.
With reference width $\log b>W$, the coefficient for all factors is at most
\[
 C_2+\frac{43+2R+\sqrt{28}g(28)}{\sqrt W}<C_3.
\]
Indeed the binary stages contribute at most $43+2R$ to the sum of square roots of widths, and the odd factor has width at most $28$.
For common weights use width fractions $(43+2R)/W$ and $28/W$, respectively, as at the end of Lemma~\ref{lem:walsh_lift_mean}.

Apply Lemma~\ref{lem:schedule_for_nearby_transform_lengths} with $H=W$ to the last regular lifts.
The round coefficient before the factor $\sqrt{c_j}$ is below $12.02$ by the calculation of Lemma~\ref{lem:compact_word}, even with $2048$ in place of $50000$.
There are $72$ additional Walsh slots per computation on at most one bit per active axis in each slot.
Combining with the disjoint list of direct terminal axes gives coefficient
\[
 \sqrt{g(W)^2+c(W)^2(12.02 C_3+72/\sqrt W)^2}
 <
 \begin{cases}
 5050&\text{in Part (a)},\\
 3450&\text{in Part (b)},\\
 6750&\text{in Part (c)},\\
 4600&\text{in Part (d)}.
 \end{cases}
\]
The direct terminal calls take fewer than $10^6$ slots.
The transform at $b$ takes fewer than $35000$ since
$4(24R+72)+43+2R+96\cdot39+1440<35000$.
Thus $A_1:=5000000$ slots suffice in all since $10^6+4(24\cdot35000+72)<A_1$.

\textbf{Proof of Part (a).}
For $w>2^{114}$ instead use Lemma~\ref{lem:close_length} with $a/2$ in place of $a$.
This gives $a\leq b\leq(1+2^{-24})a$ with all factors of size at most $2^{60}w$.
Treat $o$ as a single terminal axis.
After at most two such steps the logarithmic lengths are at most $64+\mathcal L_3(t)\leq64+2^{112}$.
For each step use Lemma~\ref{lem:schedule_for_nearby_transform_lengths} with $H=2^{114}$ and $c(H)<1.001$.
With $Q_1:=5050$, $Q_2:=61000$ and $Q_3:=735000$, substitution and the disjoint list bound give the stated intermediate coefficients since
\[
 Q_k^2>Q_1^2+(1.001\cdot12.02 Q_{k-1}+1)^2\qquad(k=2,3),
\]
where the unit covers $1.001\cdot72/2^{57}$.
The slot counts satisfy $A_k:=A_1+4(24A_{k-1}+72)$.
In such a recursive call there are more than $2^{30}$ factors since $w/(60+\log w)>2^{30}$.
Thus a class of fewer than $2^{24}$ active axes can use the remaining factors as identity fibers.
All lists of factors have even size, so an unmatched terminal axis can always take a partner.

At the original level set aside each of the two regular classes with fewer than $2^{24}$ axes.
For these use the separate paired calculation of Lemma~\ref{lem:walsh_lift_mean} throughout, including its original lifts and cutoffs.
This costs at most $2^{52}$ slots with contribution at most $2^{69}(1+v)<\sqrt{t+8}$.
Use the same lemma for original axes below $1024$, with coefficient and slot count at most $2^{13}$ each.
Since $A_3+2^{52}+2^{13}+6<2^{56}$ and $Q_3+2^{13}+1<775000$, both estimates follow.

\textbf{Proof of Part (b).}
There is only the last regular class and the direct terminal class.
Use the same exceptional treatment as in Part (a) for fewer than $2^{24}$ original regular axes.
No original axis lies below $1024$, so $3450+1<3500$ proves both estimates with the same slot bound.

\textbf{Proof of Part (c).}
Again use only the last regular and direct terminal classes, with the same exception.
For original axes below $1024$ the disjoint list estimate in Lemma~\ref{lem:walsh_lift_mean} gives coefficient $\sqrt{450\cdot6426}$.
Thus $\sqrt{6750^2+450\cdot6426}+1<6980$ suffices within the same slot bound.

\textbf{Proof of Part (d).}
Apply Part (c) with the new estimates, using $\sqrt{4600^2+450\cdot6426}+1<5000$.
\end{proof}

\subsection{The Fourier bounds over the ground field}

\begin{lemma}\label{lem:compact_group}
Put $t:=\lceil\log N\rceil$. Use $v,S,U_0,U,H_W,H_L,H_M,H,C,Q$ as in the proof of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero} with $n=N$ and $T=t$, and let $v\geq268$. Write $D$ for the layer bound there for sides at most $2^{v^2}$.
Suppose that for every $j\leq2N$ multiplication costs at most $.99 Cj\sqrt{1+\lceil\log j\rceil}$ arithmetic operations and, with one operand fixed, at most $.34 Cj\sqrt{1+\lceil\log j\rceil}$ binary linear gates.
Use the values $H_W=2^{134}$ and $C\geq\max\{2^{25}H_L,2^{19.62}H_M,2^{152}\}$.
For $\lceil\log j\rceil<2^{10^8}$ assume also the fixed-operand bound with $.114$ in place of $.34$.
Then the complex and finite abelian transform bounds of that theorem hold at length $N$.
\end{lemma}
\begin{proof}
For the complex transform use the chirp identity of Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero}.
Embed the $2N-1$ diagonals of the Toeplitz factor in a cyclic convolution of length $b$ with $2N\leq b\leq2.052N$.
Choose $b$ by Lemma~\ref{lem:close_length} using $a=N$ and $w=\log N$ when $w\geq2^{1200}$.
Thus $b$ has an even number of pairwise coprime factors, all between $2048$ and $3t^2$.
Indeed all factors lie between $2048$ and $2^{60}w\leq3t^2$.
For $w<2^{1200}$ use instead the regular step in Lemma~\ref{lem:walsh_lift_mean}, giving $b\leq2.052N$ with each factor between $1024$ and $2^{60}w\leq 3t^2$.
In this range $t<U$, so factors of size at least $1024$ already suffice.

By the Chinese remainder permutations and their duals each transform in the convolution is a tensor transform on these factors.
Pair all the factors.
Each axis has at least $1024$ fibers and at least $2048$ when $t\geq U$, so the schedules in the table of Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} use just the $b$ registers, even for a single transform.
Use $Q$ for sides at most $3t^2$ as in the table of Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}.
Evaluate $z$ at a primitive $\varpi$th root in $\mathbb C$.
For $t\geq U$ the fixed-operand simulation in Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} bounds the Fourier cost per register of one word by $1.02QHS$, as every weighted gate needs just one complex gate.
The width estimate applies to the complete pairs just constructed.
For $t<U$ the corresponding Walsh estimates of that theorem give the same bound.
The fixed multiplier is a diagonal between the two transforms, and all chirp scalings and normalization cost at most three further gates per entry.
Thus the cost per entry is at most
\[
 2\cdot2.052(1.02QHS+D+2)+3
 \leq .113CS<2^{-3}C\sqrt{\log N}.
\]
Indeed $D+6\leq2^{56}$, $(Q+6)H\leq .02671C$ and $C\geq2^{152}$.

For a general group separate the axes of length at most $3t^2$ when $v<10^8$ and at most $2^{v^2}$ otherwise.
Stop a group when its volume reaches $N^{1/2}$, allowing a shorter last group.
There are at most two groups, each of volume $B\leq N^{3/4}$ since $3t^2\leq 2^{v^2}\leq N^{1/4}$.
The original roots lie in $K$, so the extension degree satisfies $\log e\leq J$ with $J$ as in Lemma~\ref{lem:pair_word}.
For $f:=\varpi/2$ this gives $\log(ef)\leq J+v\leq(t-1)/8$.
Pack $ef$ inputs per batch as in Lemma~\ref{lem:packing_cyclotomic_words_over_the_ground_field}.
Since $N/(Bef)\geq N^{1/8}\geq2048$, at most $1.01N/(Bef)$ batches suffice with no external workspace.
Use the linear layer costs of Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} with the same $Q$ as above.
The cost per entry of each group is at most
\[
 1.01(1.02QHS+16(D+6)\mu_K(4e\varpi))\leq .03CS.
\]
Here we used the same estimate on $(Q+6)H$.
Also $4e\varpi\leq2N$ and $1+\lceil\log(4e\varpi)\rceil\leq2^{19}(1+v)^4$, so the arithmetic hypothesis gives $(D+6)\mu_K(4e\varpi)\leq CS/16384$ by $v\geq268$ and $D+6\leq2^{56}$.

Apply Lemma~\ref{lem:group_long} to the remaining axes.
Since $S\leq1.001\sqrt{\log N}$, the total cost per entry is at most $(.06+1.93)CS<2C\sqrt{\log N}$.
The inverse uses the inverse roots with normalization absorbed in the endpoint scalings.
\end{proof}

\subsection{Lengths for fixed cyclic products}

\begin{lemma}\label{lem:fixed_prime_lengths}
Take $v:=\log t\geq10^8$.
For axes $a_i>2^{v^2}$ with $\sum_i\log a_i\leq t$, one can choose pairwise coprime squarefree lengths
\[
 2a_i\leq b_i\leq 2.04a_i .
\]
Their prime factors $p$ are at most $2^{15}t$, and the least common multiple of their $p-1$ has logarithm below $t^{.99992}$.
\end{lemma}
\begin{proof}
Use $x:=2^{15}t$ and discard primes for which $p-1$ has a prime factor above $x^{.9999}$.
The sieve in the proof of Lemma~\ref{lem:bounds_for_primes_and_prime_pairs} applies with $X=x^{.0001}$, $z=x^{.431}$.
Use the bounds there for $G$ and $\sum D(k)/k$. Here $Xz^2\leq x^{.935}$ and $1+\tfrac14\ln z<\log x$, so one suffices as coefficient in the error.
For $u:=\log x$ the lost logarithmic weight divided by $x$ is at most
\[
 \frac{2(1/u+.0001\ln2)}{(.431\ln2-.80/u)^2}
 +u^3 2^{-.065u}<.002 .
\]
The least common multiple for the remaining primes has logarithm at most $1.62x^{.9999}+\sqrt x\log x<t^{.99992}$ as in that proof.
The surviving primes in $(x/2,x]$ have logarithmic weight greater than $.49x$ by the same estimates for $\theta$.
Divide this range into $128$ intervals of equal logarithmic length.
One interval has surviving weight at least $.003x$.
Take a weighted median prime $p_*$ in that interval.
The weight within distance $h:=\lceil x/2^{20}\rceil$ of $p_*$ is less than $.0001x$.
Indeed those primes exceed $2h$, so their product divides $\binom{p_*+h}{2h}$ for the interval $(p_*-h,p_*+h]$, with the left endpoint allowed separately.
The logarithm is at most $2h\log(3(x+h)/(2h))+\log x<.0001x$ by the factorial bound.
Hence each side outside this neighborhood has weight above $.001x$.

For each axis set $W:=\log(2a_i)+.01$ and $k:=\lceil W/\log p_*\rceil\geq v-15$.
Start with $k$ places provisionally of logarithm $\log p_*$, so the excess over $W$ is less than $v+15$.
While it exceeds four, replace a provisional place by a fresh surviving prime in $(x/16,x/8]$.
The available weight initially exceeds $.06x$ by the estimates above, and each replacement decreases the excess by between two and four.
Thus more than $v/3$ places remain provisional, with the excess now between zero and four.

Fill each remaining place by a fresh surviving prime in the selected interval, outside the median neighborhood, from the lower side if the running sum is above $W$ and the upper side otherwise.
Each step changes the sum by between $2^{-20}$ and $1/128$ in the desired direction, since the derivative of $\log y$ exceeds $1/x$ on the interval.
As $(v/3)2^{-20}>4$, the final sum differs from $W$ by at most $1/128$.
Thus the product lies between $2a_i$ and $2.04a_i$.
Fresh primes always exist since even bounding all $k$ places by $x$ gives total weight at most
$\sum_i((\log(2a_i)+.01)(v+15)/(v+14)+v+15)<1.01t$,
using $\log a_i>v^2$.
\end{proof}

\begin{lemma}\label{lem:fixed_cyclic_cost}
Put $t:=\lceil\log N\rceil$. Use $v,S,H_W,H_L,H_M,C,U_0,U,H,Q,D$ as in Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero} with $n=N$, $T=t$, $v\geq10^8$, and assume its arithmetic bound $.99Cj\sqrt{1+\lceil\log j\rceil}$ through $j\leq2N$.
Let $K$ have characteristic zero.
Take a product $P\leq N$ of primes from the lengths in Lemma~\ref{lem:fixed_prime_lengths}.
Given at least $2^{t^{.99995}}$ copies of a fixed cyclic convolution of length $P$ over $K$, its cost in binary linear gates over $K$ per ground coordinate is at most
\[
 .161 C\sqrt{\log P}+.0004CS.
\]
\end{lemma}
\begin{proof}
The case $P=1$ is a fixed scaling.
Otherwise let $E$ be generated over $K$ by a primitive root whose order is the least common multiple of the chosen $p-1$ and all extra orders in the relevant row of Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}.
Write $e:=[E:K]$ and $r:=2048t$.
Then $\log e\leq t^{.99992}+2^{17}(1+v)^4\leq t^{.99993}$.
Pack $re$ copies into $J_r$ in the power basis of $E$ and the powers of the jet variable.
The fixed multiplier has coefficients in $K$ and acts separately on these coordinates.
Thus packing and unpacking are wire permutations with padding, increasing the volume by a factor at most $1.001$.

Apply Lemmas~\ref{lem:upper_product_binomial} and~\ref{lem:upper_product_deformation} with $d\leq t$ primes.
Only the roots and the height condition $r\geq d$ are needed in their proofs.
One input is fixed, so there are two transform families at height $r$ and two at $2r+d$.
Use $f:=\varpi/2$ and pack $f$ inputs of each transform as in Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero}, with $\varpi=2$ for $t<U$ and otherwise from Lemma~\ref{lem:compact_word}.
At either height $h$ the number $\lceil h/f\rceil$ is at least $2048$ and at most $1.001h/f$.
The logarithmic width of each input is at most $\log P$ and each axis length $p-1$ is at most $2^{15}t\leq2^{v^2}$.
Partition the copies into sets of sizes from $2048$ through $4095$.
Thus even counting the copy index, each block width is at most $t+12$.
The simulation estimates in Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} still apply, since $\sqrt{t+12}\leq1.001 S$ and, when $t\geq U$, the lower cutoff $t^{1/3}$ is unchanged.
We claim that the Fourier layers of a word cost per ground coordinate at most
\[
 QH\sqrt{\log P}+.00004CS .
\]
For $t\leq U_0$ use the second estimate of Lemma~\ref{lem:walsh_lift_mean} or Lemma~\ref{lem:balanced_last_lift} according to the table, with one linear gate per Walsh gate on each ground coordinate.
The additive term costs at most $2^{69}(1+v)H_W<10^{-5}CS$.
If $v>2^{140}$ include also the excess below the applicable Walsh cutoff bounded by $2^{-100}S$ there.
For $U_0<t<U$ every block has width at most $\log P+12$ including the copy index.
On blocks of width at least $\operatorname{tow}_4(264)$ the cost is at most $2^{90}(\sqrt{\log P}+4)$ per slot.
On smaller blocks it is at most $H_W\sqrt{\operatorname{tow}_4(264)}$.
Thus $Q=D$ suffices since the sum of the extra terms over $2^{56}$ slots is below $10^{-5}CS$ by $t>\operatorname{tow}_4(270)$.

For $t\geq U$ apply the second estimate of Lemma~\ref{lem:compact_word}.
The extra cost in the linear simulation from Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} is at most
\[
 2^{60}(1+v)H_M+2^{47}\cdot1.1\cdot2^{90}S<.00004 CS
\]
by $C\geq\max\{2^{152},2^{19.62}H_M\}$.
The normalized number of registers including both roundings is at most
\[
 1.001^2\cdot 2(3+1/2048)<6.02.
\]
Thus the leading coefficient is at most $6.02QH\leq6.02\cdot .02671 C<.161 C$.

Put $\mu:=\mu_K(6er)$.
The monomial maps, jet operations and two-coordinate maps together cost at most
$2^{65}\mu+20H_WS$ per ground coordinate.
Indeed the word maps cost at most $6.02\cdot16\cdot2^{56}\mu$.
The jet and two-coordinate counts from Theorem~\ref{thm:polynomial_multiplication_recurrence_in_characteristic_zero} apply with $e$ in place of the upper bound on the degree. The two-coordinate maps are only at height $r$, with at most $1.001$ times the original volume after padding. Hence there are at most $18$ extra Walsh layers counted by the linear estimate with total normalized Fourier cost bounded by $1.002\cdot18\cdot1.01H_WS<20H_WS$.
Since $1+\lceil\log(6er)\rceil\leq t^{.99994}$ and $2^{66}t^{-.00003}<10^{-6}$, the arithmetic hypothesis gives $2^{65}\mu+20H_WS<.0001CS$.
Since $6.02\cdot.00004+.0001<.0004$, this proves the claimed bound.
\end{proof}

\begin{lemma}\label{lem:group_long}
Use the field, parameters and multiplication bounds of Lemma~\ref{lem:compact_group}.
Write $A:=3t^2$ if $v<10^8$ and $A:=2^{v^2}$ otherwise.
Applying all Fourier factors of lengths greater than $A$ costs at most $1.93 CS$ per entry, leaving the other factors unchanged.
\end{lemma}
\begin{proof}
For $v\geq10^8$ use the lengths $b_i$ of Lemma~\ref{lem:fixed_prime_lengths}.
For $v<10^8$ choose distinct primes $2a_i<b_i\leq8a_i/3$ for the long axes of lengths $a_i$.
By Lemma~\ref{lem:short_prime_interval} each interval has logarithmic weight greater than $.2a_i$.
Previously chosen primes have total logarithm at most $\sum_i\log(8a_i/3)\leq1.01t<.2a_i$ since $a_i>3t^2$.

Put $q:=2v$ for $v<10^8$ and $q:=v^2$ otherwise, so each active logarithmic length exceeds $q$.
Write $B:=4t/q$.
If a long axis has logarithmic length at least $B$, process one such axis separately and denote its logarithmic length by $s_0$.
For this axis of length $a$ the chirp formula and one fixed product of length $2a$ cost at most $.68 C\sqrt{3+s_0}+3$ per entry.
Its registers supply the identity factors for processing the other axes.
If there is no such axis, put $s_0:=0$.
In this latter case, if the shorter axes provide identity factors of logarithmic volume at least $B$, use them.
Otherwise set aside long axes until their logarithms sum to at least $B$, hence at most $2B$.
This is possible since $\log N>t-1$ and $3B<t-1$.
Process the others first and the reserved axes second, each time with identity factors of logarithmic volume at least $B$.
There are at most two parts, with respective total active logarithms bounded by $t-s_0$ and $2B$.

Consider a nonempty part of $d'$ axes and write $Y$ for its total logarithmic length.
Use the two groups of four fibers of Lemma~\ref{lem:transfer_six} with the ten phases in the proof of Lemma~\ref{lem:word_independent}.
Work over $K':=K(\omega_8)$, where $\omega_8$ is a primitive eighth root.
We use only the six updates on complete groups of four.
The square roots needed for these updates are in $K'$ by the Gauss sum argument there.
The extra root for a leftover single fiber is unnecessary.
Moreover, we may take every circulant and its inverse over $K$.
Indeed the Toeplitz kernel $q_i^{-\binom{j}{2}}$ of Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero} uses the original primitive root $q_i\in K$ for the axis.
Choose the free coefficient in $K$ by Lemma~\ref{lem:pair_lift} and keep the factor $-1/(2\sqrt{a_i})$ in the output scaling outside the circulant.
This still adds the same auxiliary vector throughout the six updates since the completion and the output scaling are unchanged.
Use these circulants directly, without diagonalization.

Pack $[K':K]\leq4$ independent inputs into one $K'$-valued input.
Each computation uses $8^{d'}$ identity fibers over $K'$.
Pad the last set with zeros, increasing the volume by a factor below $1.001$ since $B-3d'-2\geq t/q-2$.
The computations are identical across sets.
For $v\geq10^8$ we have $t/q-2>t^{.99995}+1$, giving at least $2^{t^{.99995}}$ repetitions.
The final transforms are over $K$, so unpacking is a permutation and restriction.

Each phase uses two circulant slots, one for the circulant and one for its inverse.
Tensor across axes.
By coprimality every block in such a slot is one fixed cyclic convolution on the product $P$ of its active $b_i$.
It acts separately on each ground coordinate and $P\leq8^{d'}2^Y\leq N$.
For the length $P_j$ at a uniform register in slot $j$ take $P_j=1$ on identities.
There are twelve length-$b_i$ blocks on each axis across the ten phases, each on $b_i$ of $8a_i$ entries in both slots of its phase.
Consequently
\[
 \sum_{j=1}^{20}\E[\log P_j]=\sum_i 3(b_i/a_i)\log b_i
 \leq
 \begin{cases}
 8.03Y & v<10^8,\\
 6.13Y & v\geq10^8,
 \end{cases}
\]
since $\log b_i\leq(1+2/q)\log a_i$.
For the remaining layers, each change to the four-dimensional basis or back uses at most twelve shears.
This includes the basis displaying the completion in the passive group when only one group is updated.
The source maps $L_0,L_0^{-1}$ need at most four shears on reflection pairs, the additions two more and the final conversion two more.
Even allowing these shears separately for both groups, at three Walsh slots per shear we need at most $2\cdot3(24+4+2+2)=192$ Walsh slots per phase.
Thus the remaining layers use at most $10\cdot192$ Walsh slots of width at most $t$ and at most one more monomial layer than the total number of slots.
These cost below $.0075CS$ per ground coordinate since Walsh acts separately on each ground coordinate, $H_W/C\leq2^{-18}$ and the extension degree is at most four.

For $v<10^8$ use a fixed product at $P$ followed by folding.
It costs at most $.114 C\sqrt{2+\log P}+1$ per entry by $\lceil\log P\rceil\leq t$.
For $v\geq10^8$ apply Lemma~\ref{lem:fixed_cyclic_cost}, treating the sixteen slots with one block in a phase on each axis and the four slots with two blocks separately.
Their shares of the expected logarithmic width are $8/12$ and $4/12$.
Write
\[
 M':=\sqrt{16\cdot6.13\cdot8/12}+\sqrt{4\cdot6.13\cdot4/12}<10.946.
\]
By Cauchy--Schwarz over the slots and registers the respective bounds per entry including padding are
\[
 \begin{aligned}
 &1.001(.114 C\sqrt{20(40+8.03Y)}+20+.0075 CS),\\
 &1.001(.161 CM'\sqrt Y+(20\cdot.0004+.0075)CS).
 \end{aligned}
\]
These are at most $a C\sqrt Y+.016CS$, with $a:=1.46$ for $v<10^8$ and $a:=1.77$ otherwise.
For the second part, if used, $\sqrt Y\leq\sqrt{8t/q}$.
For the first part and the possible separate axis,
\[
 a\sqrt{t-s_0}+.68\sqrt{3+s_0}
 \leq\sqrt{(a^2+.68^2)(t+3)}.
\]
Since $t\geq 2^{268}$, the claim follows from
\[
 1.62+.032+1.46\sqrt{8/536}<1.93,\qquad
 1.897+.032+1.77\sqrt{8/10^{16}}<1.93.
\]
\end{proof}

\section{Products of involutions in positive characteristic}\label{sec:pos_pass}

\subsection{A reduction to sums with matrix coefficients}

\begin{theorem}\label{thm:involution_products_from_restricted_subset_transfers}
Let $K$ have characteristic $p>0$ and let $\Omega_1,\ldots,\Omega_d$ be commuting involutions on a common space over $K$, where $d\geq1$.
On $d$ occupied bits indexed by subsets of $\{1,\ldots,d\}$ let $\partial_i^+$ insert $i$ if absent and give zero otherwise, and put $\partial_i^-:=(\partial_i^+)^{\mathsf T}$.
There are matrices $C_1,\ldots,C_d$ over $K$ on a further $(1+d)^{O(1)}$ occupied bits, each with at most $(1+d)^{O(1)}$ nonzero entries per row and column, for which the following holds.
Consider the two sums
\[
 L_-:=\sum_i C_i\otimes \partial_i^-\otimes \Omega_i,
 \qquad L_+:=\sum_i C_i^{\mathsf T}\otimes \partial_i^+\otimes \Omega_i.
\]
Suppose each sum costs at most $A\geq1$ gates per entry, with restrictions to specified input and output subset families costing at most $A$ times the larger retained fraction per original entry.
Then $\prod_i \Omega_i$ costs $O(\sqrt d A)$ gates per entry on these occupied bits, restoring the bits.
The same conclusion holds for triangular batches with a common ordered index when the two sums and their restrictions are given as triangular batches on that index.
All constants are absolute.
\end{theorem}
\begin{proof}
Use the matrices of Lemma~\ref{lem:matrix_pencil_for_all_prime_powers}, padded by zeros to the next power of two.
Write
\[
 Z_\sigma^\pm:=\prod_{i=1}^d(I+\sigma \partial_i^\pm\otimes \Omega_i)
 \qquad(\sigma\in\{1,-1\}).
\]
Let $\mathcal M$ project onto subset weights within $\sqrt d$ of $d/2$, let $\mathcal E$ multiply each subset $S$ by $(-1)^{|S|}$, and let $\mathcal C$ complement the subset.
For each $\Omega=\Omega_i$ we have
\[
 \begin{pmatrix}I&0\\ \Omega&I\end{pmatrix}
 \begin{pmatrix}I&0\\ 0&-I\end{pmatrix}
 \begin{pmatrix}I&\Omega\\ 0&I\end{pmatrix}
 =
 \begin{pmatrix}0&\Omega\\ \Omega&0\end{pmatrix}
 \begin{pmatrix}I&0\\ \Omega&I\end{pmatrix}.
\]
The products over different bits commute, so $Z_1^+ \mathcal E Z_1^-=\mathcal C(\prod_i \Omega_i) Z_1^+$.
Since a sequence of insertions cannot leave the interval of $\mathcal M$ and return, $\mathcal M Z_1^+ \mathcal M Z_{-1}^+ \mathcal M=\mathcal M$.
Using $\mathcal C \mathcal M=\mathcal M \mathcal C$, we obtain
\[
 \mathcal C \mathcal M Z_1^+ \mathcal E Z_1^- \mathcal M Z_{-1}^+ \mathcal M=(\prod_i \Omega_i)\mathcal M .
\]
Lemma~\ref{lem:pos_traversal} supplies $\mathcal M Z_1^+$, $Z_1^- \mathcal M$ and $\mathcal M Z_{-1}^+$ at the required cost.
The variance of the subset weight is $d/4$, so $\mathcal M$ retains at least three quarters of the subsets.
Two assignments of the occupied addresses to this interval suffice, filling unused positions with zeros and undoing each assignment on the outputs.

For triangular batches, use the same assignments on every ordered block.
The restricted calls have the specified maps on each diagonal block and sums and products preserve triangularity with the corresponding diagonal blocks.
Thus the computation has the required diagonal action throughout.
\end{proof}

\subsection{Digit formulas for subset counts}

\begin{lemma}\label{lem:prediction_digits}
For $M,t\geq1$, on $M$ bits of integer sum $c$, the image of $\binom{c}{t}$ in any field admits a homogeneous formula of degree $t$ with $O(M^2t^4)$ leaves.
The leaves are linear forms in the bits and a variable $z$ set to one.
A formula uses binary sums, products and multiplication by scalars.
Homogeneity means equal degrees at a sum and addition of degrees at a product, including when the polynomial vanishes.
\end{lemma}
\begin{proof}
In characteristic zero or characteristic greater than $t$, use the product of the $t$ forms $c-jz$ for $0\leq j<t$, divided by $t!$.
Otherwise write $p$ for the characteristic.
For nonnegative integers $x,y$ with base $p$ digits $x_i,y_i$, we have
\[
 \binom{x}{y}=\prod_i\binom{x_i}{y_i}\quad\text{in the field},
\]
where the identity follows by comparing coefficients of $T^y$ in $(1+T)^x=\prod_i(1+T^{p^i})^{x_i}$.
We will compute digit $a$ of a count by a formula of degree $p^a$.

Pad the inputs with zeros to $2^d$ bits, where $d:=\lceil\log M\rceil$.
At each nontrivial split, divide the bits into equal halves, with counts having digits $A_i,B_i$.
Given a degree $p^i$ formula for $A_i$, represent $\binom{A_i}{j}$ for $0\leq j<p$ by
\[
 U_i(j):=\frac{1}{j!}\prod_{r=0}^{j-1}(A_i-rz^{p^i}).
\]
Define $V_i(j)$ similarly from $B_i$, omitting factors equal to the empty product.
The polynomials
\[
 G_i:=\sum_{j=1}^{p-1} U_i(j)V_i(p-j),
 \qquad
 P_i:=\sum_{j=0}^{p-1} U_i(j)V_i(p-1-j)
\]
have degrees $p^{i+1}$ and $(p-1)p^i$.
At $z=1$ they equal $\binom{A_i+B_i}{p}$ and $\binom{A_i+B_i}{p-1}$ by binomial convolution.
The digit identity and $A_i+B_i\leq 2p-2$ show these are the indicators of $A_i+B_i\geq p$ and $A_i+B_i=p-1$, respectively.
Consequently the carry into position $a\geq1$ has degree $p^a$, by the recurrence
\[
 C_1:=G_0,\qquad C_{i+1}:=G_i+P_i C_i\quad(i\geq1).
\]
The digit at $a$ is $A_a+B_a+C_a$ in the field, omitting the carry for $a=0$.

Let $T(d,a)$ bound the leaf count for this construction on $2^d$ bits.
For a single bit the higher digits can be written as $0z^{p^a}$, so $T(0,a)\leq p^a$.
The carry recurrence uses its preceding carry only once.
Each pair $G_i,P_i$ uses at most $2p^2$ factors of the form $A_i-rz^{p^i}$ or $B_i-rz^{p^i}$, counting repeated copies.
We have
\[
 T(d,a)\leq 2T(d-1,a)+2p^2\sum_{i<a}(T(d-1,i)+p^i)
 \leq 4^d(4p^2)^a,
\]
where the last step follows by induction and $2+4p^2/(4p^2-1)<4$.
In particular $T(d,a)\leq 4M^2(p^a)^4$.
Apply the digit identity to $\binom{c}{t}$ and use the same falling products as for $U_i$ on the digits of $c$.
The total degree is $\sum_i t_i p^i=t$ and $\sum_i t_i(p^i)^4\leq t^4$ bounds the leaf count up to the factor $O(M^2)$.
\end{proof}

\begin{lemma}\label{lem:prediction_pencils}
Let a homogeneous formula of degree $D\geq1$ over a field $K$ have $L$ linear leaves in $n$ variables.
There exists a finite free commutative $K$-algebra $A$ of dimension $b$ over which $D$ square matrices of linear forms of common width $w$ have ordered product equal to the formula times $I_w$.
Both $A$ and $w$ may be chosen from the formula tree alone.
We have $bw\leq (D+1)^{D+L}$.
In a fixed basis of $A$ over $K$, the separate coefficient matrices of all stages can be applied with $bw(D+L+n)^{O(1)}$ linear gates over $K$ in total.
\end{lemma}
\begin{proof}
For each $2\leq d\leq D$ take one factor $K[X_d]/(\Phi_d(X_d))$, where $\Phi_d$ is the integer cyclotomic polynomial reduced over $K$.
Take their tensor product over $K$ for $A$, using $K$ for an empty product.
Write $\xi_d$ for the class of $X_d$ and $\xi_1:=1$.
Thus $\xi_d^d=1$ and the product of the monomial bases gives $b\leq (D+1)^D$.

At a node with formula $U$ of degree $a$, construct $a$ copies of a free module of width $w_U$, indexed by grades modulo $a$.
A matrix $L_U$ of linear forms maps each grade to the next and satisfies $L_U^a=U I$.
A leaf uses width one.
Multiplication by a scalar multiplies the transition out of grade zero by that scalar.
For a product $UV$ of degrees $a,c$, take width $w_Uw_V$ and use the $a$ transitions of $U$ on the first tensor factor followed by the $c$ transitions of $V$ on the second factor.
Starting at any grade gives one cyclic traversal of each list after commuting maps on the two factors.
The product is therefore $UV I$, even for a vanishing factor.

For a sum $U+V$ of degree $d$, take the tensor product of the two graded modules, assigning grade $i+j$ modulo $d$ to a pair of grades $i,j$.
Each grade has width $d w_Uw_V$.
Let $Z$ act on grade $i$ of the first factor by $\xi_d^i$.
Take
\[
 L_{U+V}:=L_U\otimes I+Z\otimes L_V.
\]
Both terms advance the grade.
Writing them as $X,Y$ in that order gives $YX=\xi_d XY$.
Hence $(X+Y)^d=X^d+Y^d=(U+V)I$.
Indeed, the coefficient of $X^{d-j}Y^j$ obtained by ordering the factors is the Gaussian binomial polynomial at $\xi_d$.
For $0<j<d$ that integer polynomial vanishes at a complex primitive $d$-th root by the product formula, so is divisible by $\Phi_d$ over the integers.
This proves the identity even if the characteristic divides $d$.

At the root use the transitions beginning at grade zero.
Only sum nodes add factors to the product of child widths, each at most $D$, so $w\leq (D+1)^L$.
For the cost, expand a transition by leaves without multiplying consecutive transitions.
At any fixed source basis index each leaf gives at most one destination index.
Indeed, at a sum the pair of source grades determines the child transition once the child is chosen, and at a product the grade already chooses the child.
After combining consecutive scalar multiplications, the coefficient is the leaf form times a scalar of $K$ and at most $L$ powers of the $\xi_d$, one per sum on its path.
Each power acts on one tensor factor of the chosen basis by a $K$-matrix of side at most $D$, costing $O(bD)$ gates per element of $A$.
Apply these maps successively, scale by the requested variable coefficient and add the contributions at their destinations.
For each of the $D$ transitions and $n$ variables, there are $w$ sources and at most $L$ contributions per source, each costing $O(b(1+LD))$ gates.
This bounds the total by $O(bwDnL(1+LD))$ even if the inputs to different coefficient matrices are unrelated.
\end{proof}

\subsection{One matrix for the powers of the characteristic}

\begin{lemma}\label{lem:matrix_pencil_for_all_prime_powers}
In the commutative algebra
\[
 B:=K[x_1,\ldots,x_a]/(x_1^2,\ldots,x_a^2)
\]
write $e_j:=\sum_{|S|=j}\prod_{i\in S}x_i$.
For $p:=\operatorname{char} K>0$ there is a matrix $L:=\sum_i C_i x_i$ of side $W$ and a diagonal coordinate projection $H$ of rank at least $W/8$ such that
\begin{equation}\label{eq:projected_prime_power_identity}
 H L^{p^k}H=e_{p^k}H\qquad(1\leq p^k\leq a).
\end{equation}
Here $\log W\leq(1+a)^{O(1)}$, the $C_i$ are over the prime field and each has row and column sparsity $(1+a)^{O(1)}$.
\end{lemma}
\begin{proof}
For each $t$ with $d_t:=p^t\leq a$, take the degree $d_t$ digit formula of Lemma~\ref{lem:prediction_digits} on $a$ variables and set $z=0$.
It equals $e_{d_t}$ in $B$.
Indeed, at $z=1$ the formula agrees on bits with $e_{d_t}$, since both count the $d_t$-subsets of the ones in the field.
The multilinear reduction on bits is unique by successive evaluation at zero and one in each variable.
By homogeneity only squarefree monomials free of $z$ can contribute to its degree $d_t$ part.
These are exactly the terms surviving at $z=0$ in $B$.

Use the graded construction of Lemma~\ref{lem:prediction_pencils} on this formula, keeping all $d_t$ grades.
All sum nodes have degree $p^i$ or $(p-1)p^i$ for some $i\geq0$.
Indeed the digit and carry sums have the first form and the sums defining $P_i$ there have the second form.
The falling factors after setting $z=0$ use the digit alone.
At a sum of degree $d=b p^i$, $b\in\{1,p-1\}$, use an element of order $b$ in the prime field for the grade multiplier.
For the two terms $X,Y$ of the sum this gives
\[
 (X+Y)^d=(X^b+Y^b)^{p^i}=X^d+Y^d .
\]
The first equality follows by the Gaussian binomial identity of Lemma~\ref{lem:prediction_pencils}, and the second follows since $X^b,Y^b$ commute.
This includes $b=1$ and $p=2$.
Consequently the resulting matrix $L_t$ advances its grade by one modulo $d_t$ and satisfies $L_t^{d_t}=e_{d_t}I$ in $B$.

Each formula has $(1+a)^{O(1)}$ leaves and the graded space has dimension at most $d_t(d_t+1)^{(1+a)^{O(1)}}$.
For each given source and leaf there is at most one destination, as in Lemma~\ref{lem:prediction_pencils}.
The reverse statement follows by traversing the grades backwards.
At a product the preceding grade determines the active child, and at a sum the leaf determines which child's grade to decrement.
Hence each coefficient matrix has polynomial row and column sparsity.

Take the tensor product of the graded spaces and let $L:=\sum_t L_t$, extending by identities on the other factors.
This satisfies the dimension and sparsity bounds, and the summands commute.
Since $e_{d_t}^p=0$ in $B$, we have
\[
 L^{p^k}=e_{p^k}I+\sum_{t>k} L_t^{p^k}.
\]
To eliminate all the latter terms at once, for the grades $s_t$ use the point
\[
 \theta:=\sum_{t\geq1}\frac{c_t s_t}{d_t}\pmod{1},\qquad
 c_t:=\begin{cases}(p^t-1)/2 & p\text{ odd},\\
 (2^t-(-1)^t)/3 & p=2 .
 \end{cases}
\]
These numbers label basis elements on the real circle.
For $t>k$ the change due to $L_t^{p^k}$ is $p^k c_t/d_t$ modulo one.
For odd $p$ its fractional part is $(1-p^{k-t})/2$, at least $1/3$ and at most $1/2$.
For $p=2$ it is within $1/6$ of $1/3$ or $2/3$.
Partition the circle into eight half-open arcs of equal length and take $H$ to retain the most populated one.
No such change stays in that arc, proving Eq.~\eqref{eq:projected_prime_power_identity}.
\end{proof}

\subsection{Evaluation on the central interval of weights}

\begin{lemma}\label{lem:pos_traversal}
Under the hypotheses of Theorem~\ref{thm:involution_products_from_restricted_subset_transfers}, with the padded matrices of Lemma~\ref{lem:matrix_pencil_for_all_prime_powers} and $\mathcal M,Z_\sigma^\pm$ as in the proof of the theorem, each of
\[
 Z_\sigma^-\mathcal M,\qquad \mathcal M Z_\sigma^+
\]
costs $O(\sqrt d A)$ gates per entry on all the occupied bits.
\end{lemma}
\begin{proof}
Substitute $x_i:=\partial_i^-\otimes \Omega_i$ in $B$, which is possible since these operators commute and square to zero.
Put $d_k:=p^k$ and $B_k:=e_{d_k}$ after substitution.
Products of elementary symmetric functions satisfy $e_i e_j=\binom{i+j}{i}e_{i+j}$ by counting disjoint choices, setting $e_j=0$ for $j>d$.
Thus we have
\begin{equation}\label{eq:base_p_factorization_of_the_deletion_operator}
 Z_\sigma^-=\sum_{j=0}^d \sigma^j e_j
 =\prod_{k:d_k\leq d}(\sum_{b=0}^{p-1}\frac{\sigma^{b d_k}}{b!}B_k^b).
\end{equation}
Indeed, for $j=\sum_k b_k d_k$ with $0\leq b_k<p$, the coefficient in $\prod_k B_k^{b_k}$ is $\prod_k b_k!$ times $e_j$, by the base $p$ binomial identity of Lemma~\ref{lem:prediction_digits}.

Extend $H$ by zero on the padding, so it still retains at least a sixteenth of the addresses.
We compute first on these addresses, using a bounded number of batches to cover all addresses.
Equation~\eqref{eq:projected_prime_power_identity} realizes $B_k$ there by $d_k$ successive calls to $L_-$ between two projections $H$.
Write $\beta$ for the largest weight kept by $\mathcal M$, and set
\[
 \tau(j):=\Pr[X\leq \beta-j],\qquad X\sim\operatorname{Bin}(d,1/2).
\]
One call starting on weights at most $\beta-j$ and ending on weights at most $\beta-j-1$ costs at most $A\tau(j)$ per entry.
Since each call lowers the weight by one, the cost of $B_k$ from that initial support is at most $A\sum_{s=0}^{d_k-1}\tau(j+s)$.
All sums may stop when the support becomes empty.
We will use
\begin{equation}\label{eq:binomial_lower_tail_sum}
 \sum_{j\geq0}\tau(j)=\E[(\beta-X+1)_+]
 \leq 1+\sqrt d+\sqrt{d/4}.
\end{equation}

Let $v$ be the input after $H \mathcal M$.
Compute $L_-^j v$ successively up to $j=d$, retaining $H L_-^{d_k}v=B_k v$ at the indicated times without changing the continuing computation.
This costs $O(\sqrt d A)$ per entry by Eq.~\eqref{eq:binomial_lower_tail_sum}.
Now process Eq.~\eqref{eq:base_p_factorization_of_the_deletion_operator} in decreasing order of $k$.
For $d_k>\sqrt d$ maintain the current vector as $v+w$, where $w$ has weights at most $\beta-d_{k+1}$.
Initially $w=0$, and each nonconstant term of the current factor lowers the weight by at least $d_k$, preserving the stated condition at the next index.

Compute the first power on the current vector as $B_k v+B_k w$, using the retained value for the first term.
The extra calls cost at most $A$ times the sum of $\tau(j)$ on $d_{k+1}\leq j<d_{k+1}+d_k$.
For the powers $2$ through $p-1$ apply $B_k$ to the preceding power.
Their total cost is bounded by $A$ times the sum on $d_k\leq j<(p-1)d_k$.
In each of these two families the intervals are disjoint as $k$ varies.
Accumulate the nonconstant terms into $w$, only on their supports.
The additions and scalings, including the addition of the retained first power, cost $O(\sum_{b=1}^{p-1}\tau(b d_k))$ per entry at index $k$.
All the positive integers $b d_k$ in this charge are distinct over the indices and digits.
Thus Eq.~\eqref{eq:binomial_lower_tail_sum} bounds the cost of these factors.

Let $k_0$ be the largest index with $d_{k_0}\leq\sqrt d$.
Form the current vector once.
For index $k_0$ compute all powers successively from that vector, with total charge at most $A\sum_{j\geq0}\tau(j)$ for the calls.
For all remaining indices the number of calls without any restrictions is at most
$\sum_{k<k_0}(p-1)d_k=d_{k_0}-1\leq\sqrt d$.
The additions and scalings have the same bounds, proving the first assertion.

For the second assertion transpose the computation on the subset and auxiliary coordinates over the commutative algebra generated by the $\Omega_i$.
In particular $\Omega_i$ is unchanged and the transpose of a call to $L_-$ becomes a call to $L_+$ with the retained families interchanged.
Selections, assignments, additions and scalings transpose at the same order of cost by propagating output coefficients backwards and summing the contributions to each input.
The reversed computation gives $\mathcal M Z_\sigma^+$.
For a triangular implementation carry out these two constructions with the given calls in the corresponding directions.
Only their diagonal actions are needed in the identities.
\end{proof}

\subsection{Exact cube adjacency over arbitrary fields}

\begin{lemma}\label{lem:positive_sparse_from_cube}
Let $\sigma,N\geq 1$ be integers and $n:=2^{\lceil\log(\sigma^2)\rceil}$.
Suppose the sum of the flips on $n$ bits can be applied exactly and independently on $2^l$ copies at cost $B$ per entry.
Every matrix of side $N$ over the same field with row and column sparsity at most $\sigma$ can be applied exactly and independently on $2^r$ copies at cost $O(1+B)$ per entry whenever
\[
 r\geq l+C(\sigma^2+\sigma\log(2N))
\]
for an absolute constant $C$.
\end{lemma}
\begin{proof}
Use the sites in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}.
For fixed positions of $\diamond$ the sum of the site moves is cube adjacency on at most $\sigma^2$ bits after fixing the invariants in that proof.
Pad with $n$ occupied bits and restrict the sum to the required positions by the double commutator there.
The squared difference of the two diagonal values on a flip is its membership indicator over every field.
All these cube applications are exact on every copy.
In particular the block of the site double commutator from one zero and no $\diamond$ to one $\diamond$ and no zero still has just the single contribution $\mathcal H D\mathcal Y$ at the active site, also in characteristic two.

The fraction of addresses used at each end is bounded below by an absolute constant.
Writing $W$ for the number of independent copies obtained this way, including the padding and the $l$ bits, the ambient volume is $O(NW)$ and
\[
 W\leq 2^{l+n}N^{\sigma-1}2^{\sigma^2}(2^{\lceil\log(\sigma+1)\rceil}+1)^\sigma\leq 2^r
\]
for $C$ large enough.
Partition the requested copies into groups of size $W$, filling any unused positions in the last group with zero.
Since $W\lceil 2^r/W\rceil\leq 2^{r+1}$, the asserted cost follows.
\end{proof}

\begin{lemma}\label{lem:positive_divided_rises}
On $D$ bits let $\partial_i^+:=e_1e_0^{\mathsf T}$ act on bit $i$.
For each $u\geq 0$ the map
\[
 Y^{[u]}:=\sum_{S\subseteq\{1,\ldots,D\},\ |S|=u}\prod_{i\in S}\partial_i^+
\]
can be applied over every field using $(1+u)^{O(1)}$ applications of matrices of row and column sparsity at most $D$ on the same space and $(1+u)^{O(1)}$ further operations per entry.
\end{lemma}
\begin{proof}
The cases $u=0$ and $u>D$ are immediate.
For a variable $T$ define
\[
 a_i(x):=\sum_{j<i}x_j,\qquad
 Y(T)e_x:=\sum_{i:x_i=0}T^{a_i(x)}e_{x+e_i},\qquad
 f_u(T):=\prod_{j=1}^u(1+T+\cdots+T^{j-1}).
\]
The exponents here are integers.
We have
\[
 Y(T)^u e_x
 =f_u(T)\sum_{\substack{S\subseteq\{i:x_i=0\}\\ |S|=u}}
 T^{\sum_{i\in S}a_i(x)}e_{x+{\bf1}_S}.
\]
Indeed an ordering of the rises contributes one extra power of $T$ for each pair in increasing order.
Inserting the largest member of a set of size $j$ in the $j$ possible places adds $0,\ldots,j-1$ such pairs once each, giving the product formula.

Let $b$ be the order of vanishing of $f_u(T)$ at $T=1$ over the ground field and let $c$ be the coefficient of $z^b$ in $f_u(1+z)$.
The polynomial is monic, so $0\leq b\leq\binom u2$ and $c\ne 0$ in every characteristic.
The coefficient of $z^b$ in $Y(1+z)^u$ is exactly $cY^{[u]}$.
Initialize with the input as a constant vector and apply $Y(1+z)$ successively $u$ times modulo $z^{b+1}$.
Each coefficient matrix of $Y(1+z)$ has row and column sparsity at most $D$, and the coefficients $\binom{a_i(x)}j$ are prescribed scalars.
Ordinary coefficient convolution needs $O(u(b+1)^2)$ sparse applications and as many additional operations per entry.
Extract degree $b$ and multiply by $c^{-1}$.
\end{proof}

\begin{lemma}\label{lem:exact_cube_adjacency_over_arbitrary_fields}
Over arbitrary fields write $B(q)$ for one plus the supremum of the exact cost per entry of the sum of the flips on $n$ bits, $1\leq n\leq q$, applied independently on $2^{q^4}$ copies.
For every integer $q\geq 2$,
\[
 B(q)\leq (1+\log q)^{O(1)}.
\]
\end{lemma}
\begin{proof}
In the notation of Lemma~\ref{lem:path_isolate} put $P_i:=e_0e_0^{\mathsf T}$ on color $i$ and
\[
 F(s):=\sum_\pi\chi_\pi(s)\prod_{i\in C_\pi}P_i,\qquad
 H(z):=\prod_{i=1}^D(I+z\partial_i^+)=\sum_{u=0}^D z^uY^{[u]} .
\]
The fixed diagonal $F(s)$ costs $O(1)$ per entry.
Since $(\partial_i^+)^2=0$, we have $H(z)^{-1}=H(-z)$ and
$(I+z\partial_i^+)P_i(I-z\partial_i^+)=P_i+z\partial_i^+$.
Thus the coefficient of $z^p$ in $H(z)F(s)H(-z)$ is the middle map of Lemma~\ref{lem:path_middle}, namely
\[
 L(s)=\sum_{u+v=p}(-1)^v Y^{[u]}F(s)Y^{[v]}.
\]
By Lemma~\ref{lem:positive_divided_rises} it suffices to make $(1+p)^{O(1)}$ sparse applications on side $2^D$ of sparsity $D$, with $(1+p)^{O(1)}$ additional operations per entry.
For any $q'\geq 2D^2$, Lemma~\ref{lem:positive_sparse_from_cube} bounds each such application by $O(B(q'))$ per entry with $(q')^4+O(D^2)$ reserved bits.
The same reserve can be used for every application because the action on the copies is exact.

Take a dyadic number $n=2^\nu\leq q$ of bits, with $\nu$ sufficiently large.
Use the matching of Lemma~\ref{lem:path_isolate} and the permutations and subset sums of Lemma~\ref{lem:path_route}.
The sign cancellation in the latter proof uses only $1+(-1)=0$, and all remaining corrections there are permutations and signs, so the routing is valid over the present field.
The slot, color and address registers take
$2\nu^2+D+\nu|\mathcal P|\leq n^3$ bits.
On the matched fraction $\Omega(1/\nu^2)$ the computation is exact on all address settings.
Use $O(\nu^2)$ groups of copies with zero padding in the last group, leaving the remaining reserve intact within each group.
The subset sums take $O(\nu^2)$ operations per entry by the one-bit algorithm.

For $x:=\log q$ sufficiently large choose $q':=2^{\lfloor x^{4/5}\rfloor}$.
Since $D\leq 2^{O(\nu^{2/3}\log \nu)}$ and $p\leq \nu/8$, uniformly for these $\nu$ we have
\[
 2D^2\leq q',\qquad q^3+(q')^4+O(D^2)\leq q^4.
\]
Consequently the cost is $x^{O(1)} B(q')$ per entry.
For general $n\leq q$ partition its bits according to the binary expansion of $n$ and sum the corresponding adjacencies on the original input.
Use direct summation for bounded dimensions.
There are at most $1+\log q$ parts, so $B(q)\leq x^C B(q')$ for an absolute $C$.
On iteration the logarithms of the factors sum to at most $C\log x\sum_{i\geq0}(4/5)^i$ before the argument is bounded.
This proves the claim.
\end{proof}

\begin{lemma}\label{lem:exact_sparse_maps_over_arbitrary_fields}
Over every field a matrix of side $N$ with row and column sparsity at most $\sigma\geq1$ admits an exact computation on independent copies at cost $(1+\log \sigma)^{O(1)}$ per entry using $O(\sigma^8+\sigma\log(2N))$ occupied copy bits.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:positive_sparse_from_cube} with $q:=\max\{2,2^{\lceil\log(\sigma^2)\rceil}\}$ and $l:=q^4$ using Lemma~\ref{lem:exact_cube_adjacency_over_arbitrary_fields}.
\end{proof}

\subsection{Sparse equations over finite fields}

\begin{lemma}\label{lem:erasure_recovery_over_a_finite_dimensional_algebra}
For every field $K$ and every positive integer $m$ there is a commutative $K$-algebra $R$ of dimension $a\leq 2^{O(m)}$ and an $R$-linear map $\mathcal D$ on $R^m$ with the following properties.
Any $m$ positions of $(u,\mathcal D u)$ can be prescribed arbitrarily and determine all positions uniquely.
In a fixed $K$-basis of $R$, the relation $v=\mathcal D u$ has a description by $O(ma)$ homogeneous $K$-linear equations with $O(ma)$ auxiliary unknowns and $O(ma)$ nonzero coefficients in total.
\end{lemma}
\begin{proof}
Take the bipartite graph in Lemma~\ref{lem:sparse_equations_for_erasure_recovery}, with $e=O(m)$ edges.
Index the edges by $0,\ldots,e-1$ and put the weight $T^{2^j}$ on edge $j$.
Every square determinant obtained after deleting any $m$ nonauxiliary columns is a nonzero polynomial in $K[T]$ of degree less than $2^e$.
Indeed there is a perfect matching, and distinct matchings give distinct exponents by the uniqueness of binary expansion.

Let $F$ be the product of these determinants.
Then $F\ne0$ and $f:=\deg F\leq 4^m2^e$.
Take
\[
 L:=2^e(1+f),\qquad R:=K[T]/(1+T^LF(T)),\qquad a:=L+f .
\]
We have $a\leq 2^{O(m)}$ and $F$ is a unit in $R$ with inverse $-T^L$.
Since $R$ is commutative, each determinant is a unit and the corresponding matrix is invertible by its adjugate.
Prescribing the first $m$ positions gives the map $\mathcal D$.

Use the power basis $1,T,\ldots,T^{a-1}$.
To multiply by $T^b$ with $b=2^j$, shift the coefficient array and reduce the at most $b$ excess coefficients by long division from the highest degree down.
Each step subtracts a scaled shift of $1+T^L F(T)$, with at most $f+2$ terms.
Thus the gate count is $O(a+b(f+2))=O(a)$.
Give each gate an auxiliary variable and its defining equation, and sum the resulting vectors at the equation vertices.
Over all $e=O(m)$ edges the number of scalar equations, unknowns and nonzero coefficients is $O(ma)$ as claimed.
\end{proof}

\begin{lemma}\label{lem:positive_thresholds}
Over every field the direct sum of the $m$ threshold maps $\Theta_i$ of Lemma~\ref{lem:triangular_batches_for_subset_thresholds} has a triangular batch of cost $O(1)$ per entry and size $2^{O(m)}$.
\end{lemma}
\begin{proof}
Use the lists, splitting equations and tests of Lemma~\ref{lem:triangular_batches_for_subset_thresholds} over $R$ with $\mathcal D$ as in Lemma~\ref{lem:erasure_recovery_over_a_finite_dimensional_algebra}.
The subset summation matrix $\Sigma$ is unit triangular over $K$, so its columns give a basis also over $R$.
At a fixed subset of size $w$, the first list specifies $m-w$ entries of $\mathcal D \mathcal B_\delta$ to be zero, leaving the first $w$ entries of $\mathcal B_\delta$ free.
The second list specifies $w$ entries of $\mathcal D \mathcal C_\delta$ to be zero, leaving the last $m-w$ entries of $\mathcal C_\delta$ free.
These completions exist uniquely by Lemma~\ref{lem:erasure_recovery_over_a_finite_dimensional_algebra}, and every free position precedes all determined positions in its list.
The increasing-time argument therefore works over $R$ and shows that the actual outputs are unique, with diagonal action $\Theta_i$ and dependence otherwise only on earlier times.

Expand the full system in the power basis over $K$.
It has $O(m^2 2^m a)$ unknowns and nonzero coefficients, since each list at each subset coordinate costs $O(ma)$.
Keep all desired output columns and a basis chosen from the other columns.
A dependence involving a desired column would contradict uniqueness for the zero input.
Retaining independent rows now yields an invertible square system of order at most $O(m^2 2^m a)$ and the same outputs by consistency.
Apply Lemma~\ref{lem:triangular_solution_of_sparse_linear_systems} over $K$ and order its own copy index before time and then the power basis index.
The diagonal time coefficient $\Theta_i$ is defined over $K$, so it acts independently on the $a$ power basis coordinates.
There are $m^2 2^m a$ input entries per system and the cost per system copy is $O(m^2 2^m a)$.
The number of copies including time and the power basis is $O(m^3 2^m a^2)=2^{O(m)}$.
\end{proof}

\begin{lemma}\label{lem:positive_shorten}
The path and shortening assertions in Lemmas~\ref{lem:marked_paths_for_commuting_involutions} and~\ref{lem:shortening_products_of_commuting_involutions} hold over arbitrary fields.
The within-interval subset sum in Theorem~\ref{thm:triangular_walsh_batch_bound} has the same sparse reduction in every characteristic.
\end{lemma}
\begin{proof}
The identities $\mathcal B(\Omega)^2=I$ and $(\mathcal S \mathcal B(\Omega))^3=\operatorname{diag}(\Omega,\Omega)$ in Lemma~\ref{lem:marked_paths_for_commuting_involutions} are polynomial identities over the integers modulo $\Omega^2=I$.
In particular they remain valid when $-1=1$.
The count of paths, rise bound and probabilities in that proof concern only the control addresses.
For each addition $I+T$ the source and destination are disjoint, whence $T^2=0$ and its inverse is $I-T$.
Changing the sign of the source conjugates the addition to its inverse, and multiplying the addition by that sign on one side makes an involution.
In characteristic two the sign is the identity and the addition is already an involution.
Thus the restoration and volume estimates in Lemma~\ref{lem:shortening_products_of_commuting_involutions} hold unchanged.
The insertions $\widehat{\partial}_i^+$ in Theorem~\ref{thm:triangular_walsh_batch_bound} commute and satisfy $(\widehat{\partial}_i^+)^2=0$.
The sign of a group conjugates $I+\widehat{\partial}_i^+$ to $I-\widehat{\partial}_i^+$ for every member and fixes all other factors, also in characteristic two.
Consequently the same group products are commuting involutions, and the sparsity bound by the number of possible insertions is independent of the field.
\end{proof}

\subsection{Sharing in characteristic two}

\begin{lemma}\label{lem:positive_majority}
Let $K$ contain a primitive cube root $\omega$ and write $\mathcal Z:=\{1,\omega,\omega^{-1}\}$.
Use $2\kappa$ rows and $\kappa$ columns with two formal variables $z_{sj,b}$ per cell, $b\in\{1,-1\}$.
There is a polynomial $P$ with $2^{O(\kappa)}$ monomials, each using at most one variable in each row and with the sum of the indices $b$ in each column equal to one modulo three.
For $\upsilon_j\in\mathcal Z$ we have
\[
 P((\upsilon_j^b(1-e_{sj,b}))_{s,j,b})
 =(\prod_j \upsilon_j)
 (1+\sum_\alpha \tau_\alpha
 \prod_{(s,j,b)\in S_\alpha} e_{sj,b})
\]
with $2^{O(\kappa)}$ terms, each on more than $\kappa/2$ distinct rows.
This identity holds for matrices commuting between distinct rows.
\end{lemma}
\begin{proof}
For a single column on $u$ rows let $\mu_u$ be the function on $\mathcal Z^u$ returning the strict majority symbol if it exists and zero otherwise.
Put $\mu_0:=0$.
Expand in the character basis with exponents $0,1,-1$ in each row, replacing each occurrence of a nonzero exponent $b$ by the corresponding variable $z_{sj,b}$.
The character basis exists because $3$ is invertible in $K$.
Simultaneously multiplying all symbols by $\omega$ multiplies the majority by $\omega$, so every monomial has total exponent one modulo three.

Use the recursion of Lemma~\ref{lem:multilinear_polynomial_for_sign_products}, summing the prefix differences $\mu_u-\mu_{u-1}$ times the polynomial on the remaining rows and columns.
Use one on no columns and zero if rows run out first.
There are at most $2^{2\kappa}$ increasing sequences of prefix endpoints, and for a fixed sequence at most $3^{2\kappa}$ monomials since each difference is supported on at most $3^u$ characters.
The required row and column conditions follow.

Given $a$ remaining columns and $t\geq a+2h$ remaining rows, the recursion returns the product of the correct symbols whenever at most $h$ rows contain any incorrect symbol.
Indeed, if a prefix of $u$ rows contains fewer than $\lfloor u/2\rfloor$ incorrect rows, the correct first symbol is a strict majority at both lengths $u-1$ and $u$.
Thus a nonzero difference requires at least $h'\geq\lfloor u/2\rfloor$ incorrect rows in the prefix.
Then $t-u\geq a-1+2(h-h')$ and induction on $a$ applies to the suffix.
The differences telescope and the final majority is correct.

Factor out $\prod_j \upsilon_j$ by the exponent condition.
The constant coefficient of the remaining polynomial is one.
Fix a nonempty set of at most $\kappa/2$ cells in distinct rows.
Change each selected symbol independently by a factor $\omega^{c}$, $c=1,-1$, or leave it unchanged.
The factored value stays one by the preceding paragraph.
Taking mixed differences against the unchanged settings leaves only coefficients supported on precisely the selected cells.
Their two possible exponent labels per cell are tested by the tensor power of the matrix $(1-\omega^{bc})_{b,c\in\{1,-1\}}$.
Its determinant is $3(\omega^{-1}-\omega)\ne0$, so these coefficients vanish.
Substitution increases the count by at most $2^{2\kappa}$, and no term uses two positions in a row.
This also proves the matrix assertion.
\end{proof}

\begin{lemma}\label{lem:positive_ternary_share}
In characteristic two over a field containing a primitive cube root $\omega$, the sharing and restriction bounds of Lemma~\ref{lem:shared_computation_of_walsh_multipliers} hold with ternary data and cells, phases $\upsilon_{ij}:=\omega^{\lambda_{ij}\cdot \mu_{ij}}$ of ternary linear lists of length $\beta$, and the Fourier transform on $u=4\kappa^2 \beta$ trits in place of the Walsh transform.
\end{lemma}
\begin{proof}
First replace the signed flips in Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}.
For families $A_i,B_i$ with $A_i B_j=B_j A_i$ on the original coordinates, give each index a private occupied bit with rise $\partial_i^+$ and fall $\partial_i^-$.
Distinct bits commute and $\operatorname{comm}_{\partial_i^+}(\partial_i^-)=I$ in characteristic two, so
\[
 \operatorname{comm}_X(Y)=\sum_i A_i B_i,\qquad X:=\sum_i \partial_i^+ A_i,\quad Y:=\sum_j \partial_j^- B_j.
\]
The two new control factors are partial permutations.
Every recursive split in Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} may use this identity with fresh bits, assigning any inherited marker factor to one of its groups.
The directions remain a bounded set since the digit size is an absolute constant.

Use Lemma~\ref{lem:digit_construction_for_cyclic_phases} on the ternary cells, with lists $b'\lambda_{ij},\mu_{ij}$ for $b'=1,-1$.
The digit rank calculation uses $\operatorname{rank}(I-\rho)=2$, valid in characteristic two, and the cancellation for the cell directions uses the skew matrix over the ternary address group.
The Fourier changes on the cells are invertible since the characteristic is two.
Thus we have $\mathcal B=\upsilon_{ij}^{b'}(I-\mathcal R)$ for each exponent label with the same digit rank ratio $\delta=(2/3)^\ell$.
Substitute these matrices into Lemma~\ref{lem:positive_majority} on the paths of Lemma~\ref{lem:matching_paths_with_marker_pairs}.
The expanded digit matrix units and directions give the same grouping as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}, using the identity above.

After substitution there are at most $2^{C\kappa}$ error terms including paths and control indices, with $C$ absolute and independent of $\ell$.
Each includes more than $\kappa/2$ rank factorizations on distinct rows.
Choose $\ell$ so $2^C\sqrt\delta\leq 1$.
The injection of Lemma~\ref{lem:packing_products_of_walsh_signs} fits all tuples in the original digit space.
The exponent labels travel with the recorded term and specify the corresponding cell operations in compression and expansion.
The intervening phase is exactly $\prod_j \upsilon_{ij}$, obtained using $\mathcal S_{u'} \mathcal H_{u'v'}\mathcal S_{v'}^{-1}=\upsilon_{ij}I$ on the first $\kappa$ path rows.
After these corrections the matched addresses give independent copies as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}.
Encoding the whole tuple of cells and digits together in binary costs a factor less than two in volume.
Every branch has one control factor, and the changes on cells and translations on the data preserve the stated frequency property and restriction bounds.
\end{proof}

\begin{lemma}\label{lem:positive_ternary_conjugate}
In the setting of Lemma~\ref{lem:positive_ternary_share}, on at most $2^\kappa$ disjoint sets of at most $2\kappa \beta$ trits the sum of conjugates of local diagonals by the respective ternary Fourier transforms has the same call and volume bounds.
\end{lemma}
\begin{proof}
Pad each odd set by one occupied trit with identity action.
For a pair of equal halves let $F^{(i)}$ be the Fourier multiplier with symbol $\omega^{\lambda\cdot\mu}$.
By the kernel identity in Lemma~\ref{lem:row_widths_for_cyclic_products} the local Fourier matrix is a product of $F^{(i)}$ and monomial matrices on its two sides.
That identity follows by summing characters over a ternary half and uses only the inverse of its order.
Reflection $R_i$ on the second half conjugates $F^{(i)}$ to $(F^{(i)})^{-1}$.
Thus by absorbing local monomial conjugations into the diagonals or into a common monomial conjugation on all sets, it suffices to realize $\sum_i F^{(i)} L_i (F^{(i)})^{-1}$ for local diagonals $L_i$.

On a private occupied bit for each $i$ write $\partial_i^+,\partial_i^-$ for the rise and fall and $P_{i,1}:=\partial_i^+ \partial_i^-$, $P_{i,0}:=\partial_i^- \partial_i^+$.
Set
\[
 X:=\sum_i \partial_i^+ F^{(i)},\qquad Y:=\sum_i \partial_i^- (F^{(i)})^{-1},\qquad
 \Lambda:=\sum_i(P_{i,0}L_i+P_{i,1}R_i L_i R_i).
\]
Operators on distinct sets commute, and multiplication on one bit gives
\[
 \Lambda-\operatorname{comm}_X(\operatorname{comm}_Y(\Lambda))
 =\sum_i(P_{i,1}F^{(i)} L_i (F^{(i)})^{-1}
             +P_{i,0}(F^{(i)})^{-1}R_iL_i R_i F^{(i)}).
\]
Conjugating by the product of the $R_i$ controlled on marker zero gives the desired sum independently of all markers.
The map $\Lambda$ is diagonal.
Each of $X,Y$ uses Lemma~\ref{lem:positive_ternary_share}, partitioning the frequency lists into at most $\kappa$ lists of length at most $\beta$ and negating the first list in each pair for the inverse phase.
The additional markers and padding take $O(2^\kappa)$ bits.
\end{proof}

\subsection{Counter shifts and sparse reduction}

\begin{lemma}\label{lem:positive_counters}
In the setting of Lemma~\ref{lem:removing_counter_permutations_by_triangular_batches} over an arbitrary field with at most $B_0\geq1$ letters, an even length $\lambda$ with $\log \lambda=O(\log(2B_0))$ suffices to obtain the same triangular conclusion at additional cost $O(1)$ per entry.
\end{lemma}
\begin{proof}
In characteristic two take $\lambda=2$.
The cyclic shift already has characteristic polynomial $(z-1)^2$, so there is no correction.
Otherwise let $H$ be the least power of four at least $\max\{4,B_0^5\}$.
In characteristic zero or characteristic $p>H$, take $\lambda=H$ and apply Lemmas~\ref{lem:unipotent_replacement_of_a_cyclic_shift}, \ref{lem:cost_of_replacing_cyclic_shifts} and~\ref{lem:removing_counter_permutations_by_triangular_batches}.
All divisions in the binomial formula use positive integers at most $H$, the evaluation points stay distinct, and the polynomial division is by monic polynomials, so these proofs apply.

For odd characteristic $p\leq H$ take $k$ the least power of $p$ at least $B_0$ and $\lambda:=2k$.
Thus $\lambda\leq2HB_0$.
Let $\mathcal V$ be the companion of $(z-1)^\lambda=(z^k-1)^2$.
It agrees with the forward cyclic shift $C$ except that $\mathcal V e_\lambda=-e_1+2e_{k+1}$.
Also $\mathcal V^{-1}e_1=-e_\lambda+2e_k$ and all other inverse columns agree with $C^{-1}$.
Each correction therefore uses at most two rows, one column and a bounded number of gates.
In the prefix recurrence of Lemma~\ref{lem:cost_of_replacing_cyclic_shifts} the cost per layer is now $O(M/\lambda)$ and the number of new affected rows is at most $2M/\lambda$.
Summing over all letters costs $O(B_0M/\lambda)=O(M)$.
In every case use the reverse counter order of Lemma~\ref{lem:removing_counter_permutations_by_triangular_batches}, since the corrected shifts are unipotent.
\end{proof}

\begin{lemma}\label{lem:positive_colors}
In characteristic two with a primitive cube root, use trits as colors in Lemma~\ref{lem:colored_slot_path_matching}, and let the middle translation in Lemma~\ref{lem:color_translations_on_matched_paths} add one modulo three on every selected color.
The matching has constant density and the middle map uses ternary Fourier transforms of width $O(\eta \nu^2)$ with the sparse, volume and copy bounds of that lemma.
The routing of Lemma~\ref{lem:routing_bit_flips_through_matched_paths} then gives the same triangular conclusion with the two subset sums kept as subset sums.
\end{lemma}
\begin{proof}
Keep the desired color moves from zero to one.
The probability of a fixed move is $\theta:=4^{-\nu}3^{-p}$, and the conflict moment in Lemma~\ref{lem:colored_slot_path_matching} becomes
\[
 \E[4^u3^v]\leq
 (1+(a-1)/\nu)^\nu+\Lambda^{-1}(1+(a-1)/\eta)^\nu,
 \qquad a:=4\cdot 3^{C_1},
\]
since $v\leq C_1u$.
Taking $\Lambda=\lceil\exp(C_0\nu/\eta)\rceil$ with $C_0\geq a$ bounds this by an absolute constant.
The same sampling with $\lfloor c/\theta\rfloor$ paths gives constant density and at most $4^\nu3^p=2^{O(\nu)}$ paths.
For fixed slot letters every family's middle action is now a sum of translations on its own ternary coordinates, diagonalized by their Fourier transform.
Apply Lemma~\ref{lem:positive_ternary_conjugate} with $\kappa=\lceil C_2\nu/\eta\rceil$ and $\beta=\lceil C_3\eta^2\nu/(2\kappa)\rceil$ as in Lemma~\ref{lem:color_translations_on_matched_paths}.
For $\nu$ sufficiently large depending on $\eta$, the width $4\kappa^2\beta$ is $O(\eta \nu^2)$.

The slot permutation tests in Lemma~\ref{lem:routing_bit_flips_through_matched_paths} still use all zero, all one, and the identity otherwise.
A common color still prevents two conflicting slots from having opposite types.
No changed color is incident to an unselected slot, so the same cancellation applies outside the path.
Grade by slot weight plus the number of colors equal to one.
An increment modulo three increases this contribution by at most one, with equality only from zero to one.
Thus equality in the bound $2\nu+p$ on the grade increase again forces the isolated full move.
On that diagonal move all selected colors are zero before and one after, so the counter words and corrections of Lemma~\ref{lem:routing_bit_flips_through_matched_paths} are unchanged, using Lemma~\ref{lem:positive_counters} for their final triangularization.
The additional trit in the alphabet changes the logarithm of the color space by only an absolute factor.
\end{proof}

\begin{lemma}\label{lem:positive_triangle}
Fix a nonempty set $\mathcal P$ of primes, which may be the set of all primes.
For fields of characteristic $p\in\mathcal P$ put $\ell:=\ell(p)$, where $\ell(p)=2$ for odd $p$ and $\ell(2)=3$.
For the latter case use working fields containing $\mathbf F_{64}$.
Put $K_p:=\mathbf F_p$ for odd $p$ and $K_2:=\mathbf F_{64}$.
With $D_\ell$ as in Lemma~\ref{lem:upper_shear}, put
\[
 \Xi_\ell(k):=\sup_{p\in\mathcal P}\ell^{-k}C_{K_p}(D_\ell^{\otimes k}),\qquad
 \Psi_\ell(k):=\max\{1,\max_{1\leq j\leq k} \Xi_\ell(j)/\sqrt j\}.
\]
The triangular sparse bound of Theorem~\ref{thm:triangular_sparse_matrix_cost} holds over every working field with this $\Psi_\ell$ in place of $\Psi$.
If $\Psi_\ell$ is unbounded then the triangular cost per entry of $D_\ell^{\otimes k}$ is $o(\sqrt k \Psi_\ell(k))$ on at most $\operatorname{tow}_d((1+k)^C)$ copies for absolute $d,C$.
\end{lemma}
\begin{proof}
For each $p\in\mathcal P$, the field $K_p$ is itself allowed and its circuits extend to every working field of characteristic $p$.
Changing the primitive cube root only permutes the outputs of the transform.
Thus $\Xi_\ell(k)$ is exactly the supremum of the cost per entry over these positive-characteristic working fields.
The sparse induction stays over the given field throughout and does not require $\Psi_\ell$ to be unbounded.
Both estimates are uniform in $p\in\mathcal P$.
In odd characteristic the binary sharing in Lemmas~\ref{lem:multilinear_polynomial_for_sign_products} through~\ref{lem:sum_of_walsh_conjugates} uses only inverses of powers of two.
In particular interpolation on the signs is invertible, the signed flip identity applies and the digit rank calculation is unchanged.
Use the original binary colors there, and in characteristic two use Lemma~\ref{lem:positive_colors}.
In either case apply Lemma~\ref{lem:positive_counters}.
Use the factorization from Lemma~\ref{lem:upper_shear} for the subset sums and their inverses on $2\nu^2$ bits in the routing.
It uses a bounded number of layers of direct sums of $D_\ell^{\otimes j}$ for $j\leq \nu^2$, up to monomial factors.
Inverses require only permutation and scaling in addition to the forward transform.
Thus in the notation of Theorem~\ref{thm:triangular_sparse_matrix_cost} with $\ell_\sigma=\lceil\log(2\sigma)\rceil$ the total Fourier cost per entry is $O(\ell_\sigma \Psi_\ell(\lceil C \ell_\sigma^2\rceil))$ for fixed $\eta$.
The sparse calls still have logarithmic sparsity at most $C_6\ell_\sigma/\eta$ and absolute bounded total relative volume independent of $\eta$.
Choosing $\eta$ and applying induction exactly as in that theorem proves its bound, with unchanged fixed tower height up to an absolute increase.

Use Lemmas~\ref{lem:positive_thresholds} and~\ref{lem:positive_shorten} in the subset sum part of Theorem~\ref{thm:triangular_walsh_batch_bound}.
For $1\leq \ell_{\rm cut}\leq\sqrt k$, $b:=\lceil k/\ell_{\rm cut}^2\rceil$ and $\eta:=\ell_{\rm cut}\log(2b)$, the resulting triangular cost for $\Sigma$ on $k$ bits is
\[
 O(k/\ell_{\rm cut}+\eta \Psi_\ell(\lceil C\eta^2\rceil)).
\]
The copies for the threshold and sparse calls satisfy the same fixed tower bound as in Theorem~\ref{thm:triangular_walsh_batch_bound}.
If $g:=\Psi_\ell(k)$ tends to infinity then $g=O(\sqrt k)$ by the direct tensor bound.
Taking $\ell_{\rm cut}=\lfloor\sqrt{k/g}\rfloor$ yields $\eta=O(\sqrt{k/g}\log(2g))$ and $\lceil C\eta^2\rceil\leq k$ eventually.
The displayed cost is $o(\sqrt k \Psi_\ell(k))$.

Gaussian elimination factors $D_\ell$ into a bounded number of monomials and elementary shears, since $\ell\leq3$ and $D_\ell$ is invertible.
Each shear is monomially conjugate to the one-bit subset sum on two coordinates, fixing any remaining coordinate.
Tensoring each factor $k$ times gives, up to monomials, direct sums of subset sums of widths $0\leq j\leq k$, by fixing the coordinates outside the active pairs.
Use one copy factor per width and reuse it for all summands of that width.
Their product remains bounded by $\operatorname{tow}_d((1+k)^C)$ after increasing the constants, and the triangular property follows by Lemma~\ref{lem:composition_of_triangular_batches}.
The maximum of the costs for $j\leq k$ is $o(\sqrt k \Psi_\ell(k))$ by monotonicity of $\sqrt k \Psi_\ell(k)$, separating finitely many small $j$.
This gives the desired triangular bound.
\end{proof}

\section{Products of cyclic Fourier transforms in positive characteristic}\label{sec:positive_rows}

\subsection{Reduction to shorter transforms}

\begin{theorem}\label{thm:positive_rows}
Let $K$ have characteristic $p>0$ and contain a primitive root of order $\varpi=\ell^e$, where $e\geq1$, $\ell:=2$ for odd $p$ and $\ell:=3$ for $p=2$.
Use compatible roots for all smaller orders.
Charge one for a gate over $\mathbf F_p$ and $\varpi$ for any other gate, including a scaling outside $\mathbf F_p$.
Take
\[
 G:=\prod_{i=1}^e(\mathbb Z/\ell^i\mathbb Z)^{m_i},
 \quad N:=|G|,\quad m:=\log N,\quad
 \nu\geq2,\qquad \rho:=\lceil\log(2\nu)\rceil,\qquad \kappa:=C_0 \rho
\]
for an integer $\nu$ and a sufficiently large absolute integer $C_0\geq5$.
Suppose $\varpi^2\leq \kappa$ and $m\geq \nu \kappa^2 \varpi^{20}(1+e)^2$.
For $\Lambda:=2^{20}$ there are groups $L_t$ of exponent dividing $\ell^{e-t}$, $0\leq t<e$, such that
\[
 u_t:=\log |(L_t)^{4\kappa^2}|,\qquad
 u_0=\Theta(m/\nu),\qquad
 \frac{m}{\nu \varpi^{21}}\leq u_t\leq \frac{u_0}{\Lambda^t}.
\]
Suppose the Fourier transforms on $(L_t)^{4\kappa^2}$ have triangular batches of costs $W_t$ per entry and ordered lengths $h_t$, with any further occupied coordinates restored on their diagonals.
Put
\[
 \ell_{\rm ord}:=\prod_{t<e}h_t,\qquad A:=S+\sum_{t<e}656^t W_t .
\]
The Fourier transform on $G$ has a triangular batch of length $\ell_{\rm ord}$ and cost $O(\sqrt \nu A)$ per entry.
In particular exact changes give an exact batch.
For an absolute $C$ either of the following choices is available, in addition to one child copy space per depth,
\[
 \begin{array}{c|c}
 S & \text{additional occupied bits}\\ \hline
 \nu^C & O(u_0+\nu^C)\\
 \kappa^C & O((m+1)\nu^C).
 \end{array}
\]

If $p>\nu$ and exact changes on the same groups are also available at costs $W_t^{\rm ex}$ per entry, put $A_{\rm ex}:=S+\sum_{t<e}656^t W_t^{\rm ex}$.
Allowing the additional exact copy spaces, there is an exact batch of cost
\[
 O(\sqrt \nu A)+\kappa^{O(1)}\ell_{\rm ord}(A+A_{\rm ex})
\]
per entry.
\end{theorem}
\begin{proof}
Use the rows of Lemma~\ref{lem:positive_row_profile}.
Shorten the $\rho^2$ commuting involutions per row by Lemma~\ref{lem:positive_row_steps}, using the same schedule on independent controls.
The signed permutations in one step combine into a single signed permutation.
Signs can be accumulated on the wires up to the next linear operation, with at most one final scaling per output.
Work on the parts specified by the active rows as in Lemma~\ref{lem:positive_row_steps}.

For a nonempty part with $d$ active rows use Theorem~\ref{thm:involution_products_from_restricted_subset_transfers} with the involutions of these rows.
Lemma~\ref{lem:positive_row_steps} supplies both sums and their restrictions at cost parameter $O(A)$ with the same ordered index of length $\ell_{\rm ord}$.
The operations of Theorem~\ref{thm:involution_products_from_restricted_subset_transfers} outside those calls use only prime field coefficients, including its nonzero digit factorials.
Thus the cost per entry on the part is $O(\sqrt d A)$.
All parts can use the same registers, carrying unused coordinates identically.
If a step touches a fraction $\alpha$ of the controls of each row, the relative sizes of the parts are their probabilities under independent uniform row controls.
Hence $\E[d]=\nu\alpha$ and $\E[\sqrt d]\leq\sqrt{\nu\alpha}$.
Skip the empty part.
The cost per entry of the step is $O(\sqrt{\nu\alpha}A)$.
Since $\sum\sqrt\alpha=O(1)$ and the weighted preprocessing and postprocessing cost $O(\varpi^2)$, the first assertion follows.
The same ordered index suffices in every composition by Lemma~\ref{lem:composition_of_triangular_batches}.
With exact children take all $h_t=1$.

For the second assertion use the ordinary insertion and deletion sums of Lemma~\ref{lem:positive_row_steps} on every nonempty part and apply Lemma~\ref{lem:positive_large_pass}.
The extra cost per entry on the part is $O(\ell_{\rm ord}(A+A_{\rm ex}))$.
Disjointness gives the same bound for the step.
There are $\kappa^{O(1)}$ steps, proving the exact estimate.
\end{proof}

\subsection{The common lists and their phase corrections}

\begin{lemma}\label{lem:positive_row_profile}
Under the hypotheses of Theorem~\ref{thm:positive_rows} choose groups $L_t$ as in that theorem.
The transform on $G$ reduces to a product of $\nu$ rows of $\rho^2$ commuting involutions on disjoint registers, with $\nu \rho^2$ occupied bits and $O(\varpi^2)$ other weighted operations per entry.
At fixed data frequency each involution is
\[
 \begin{pmatrix}0&\upsilon^{-1}\\ \upsilon&0\end{pmatrix}
\]
on its private bit, where $\upsilon=\psi(\lambda,\mu)$ is a phase on $L_0$ as in Lemma~\ref{lem:digit_construction_for_cyclic_phases}.
Both $\lambda$ and $\mu$ are homomorphisms of the data frequency.
\end{lemma}
\begin{proof}
Pair coordinates of each order, leaving at most one unpaired per order.
Direct summation on the unpaired coordinates costs $O(\varpi\sum_i\ell^i)=O(\varpi^2)$ per entry.
Distribute the pairs of each order as evenly as possible among $\nu \rho^2$ blocks.
Set
\[
 n_i:=\Lambda^e\lceil\frac{\lfloor m_i/2\rfloor}{\nu \rho^2\Lambda^e}\rceil
 +{\bf1}_{i=e}\Lambda^e\lceil\frac{m}{e\nu \rho^2\Lambda^e\log\ell}\rceil,
 \qquad
 L_t:=\prod_{i=1}^{e-t}(\mathbb Z/\ell^i\mathbb Z)^{n_{i+t}/\Lambda^t}.
\]
Extend a block's paired frequency lists by zero homomorphisms to fit $L_0$.
This uses no additional data.
For $\beta_t:=\log|L_t|$ we have $u_t=4\kappa^2 \beta_t$ and
\[
 \frac{m}{\nu \rho^2}\leq \beta_0\leq
 \frac{3m}{2\nu \rho^2}+O(\Lambda^e(1+e)^2),\qquad
 \frac{(e-t)m}{e\nu \rho^2\Lambda^t}\leq \beta_t\leq\frac{\beta_0}{\Lambda^t}.
\]
The lower bounds use just the extra summand at order $\varpi$.
Since $\Lambda^e\leq \varpi^{20}$, $e\leq \varpi$ and $\kappa=C_0 \rho$, these estimates imply the claimed widths.

On the two halves of a block the kernel identity in Lemma~\ref{lem:row_widths_for_cyclic_products} follows by character summation over the first half, dividing only by its order, which is prime to $p$.
Thus the paired transforms are a multiplier with symbol $\psi(\lambda,\mu)$ together with monomial maps on either side.
The displayed involution followed by a bit flip gives the multiplier on bit zero and its inverse on bit one.
Reflection on the second half before and after these operations on bit one gives the multiplier on both.
The monomial maps and reflections across the blocks combine at each end into a single weighted permutation.
\end{proof}

\begin{lemma}\label{lem:positive_row_lists}
Take at most $2^\kappa$ lists, each with at most $\kappa$ phases on $L_0$ as in Lemma~\ref{lem:positive_row_profile}.
At depth $t<e$ pad each list by ones to length $\kappa$, writing its phases as $\upsilon_j$.
For integers $c_j$ satisfying $\sum_j |c_j|\leq\lfloor \kappa/\Lambda\rfloor$, the correction
\[
 \prod_j(\upsilon_j^{-\ell})^{c_j}
\]
is a product of at most two lists of at most $\kappa$ phases each on $L_{t+1}$, taking $L_e$ trivial.
The rule can be iterated with at most $2^{120\kappa}$ possible lists at every depth.
\end{lemma}
\begin{proof}
For each of the $|c_j|$ copies of a phase discard the factors of order $\ell$.
Reduce both arguments of every remaining factor modulo its order divided by $\ell$ and multiply the first argument by $-\operatorname{sgn}(c_j)$.
Compatibility of roots gives the required power.
Split each new order into $\Lambda$ consecutive equal parts, possible by the divisibility in the definition of $L_t$.
The resulting phases on $L_{t+1}$ number at most $\Lambda\sum_j|c_j|\leq \kappa$.

Use the ordered forests of Lemma~\ref{lem:recursive_lists_for_cyclic_phases}, recording on each edge its part and also the sign used.
In detail, start with one root per phase, attach children for the new phases in order, and remove vertices without retained descendants.
From a forest of at most $4\kappa$ vertices one gets at most $5\kappa$.
Split its depth-first order into two nearly equal consecutive pieces and in each retain the new leaves and their ancestors.
The required preceding vertices lie on the ancestor chain of the first vertex of the piece.
Thus each new forest has at most $\lceil5\kappa/2\rceil+e\leq4\kappa$ vertices.
The initial list index and root positions use at most $2\kappa$ bits, the forest shape at most $8\kappa$ parenthesis bits, and each of at most $4\kappa$ edges at most $21$ label bits.
These data specify the phases and their order, giving the asserted bound even with variable lengths.
\end{proof}

\subsection{Sharing cyclic phases in either radix}

\begin{lemma}\label{lem:positive_row_share}
On the lists of Lemma~\ref{lem:positive_row_lists} at depth zero, let $L$ be the sum of their phase products times control matrices of row and column sparsity $2^{O(\kappa)}$.
Use the child batches in Theorem~\ref{thm:positive_rows}.
There is a triangular implementation on their common product index of length $\ell_{\rm ord}$.
It uses $O(u_0+2^{O(\kappa)})$ occupied bits apart from the child spaces and any registers for sparse maps.
At depth $t<e$ the total relative volume of the Fourier calls on $(L_t)^{4\kappa^2}$ is $O(656^t)$.
The sparse calls have row and column sparsity $2^{O(\kappa)}$ and summed relative volume $\kappa^{O(1)}$.
The remaining weighted work costs $\kappa^{O(1)}$ per entry.

With exact sparse maps the implementation preserves data frequencies and at each frequency has the form $\sum_i A_i\otimes B_i$, where $A_i$ are the original control matrices and $B_i$ act only on copies.
For restriction to specified input and output controls all volume and work bounds scale by the larger retained fraction for the same operator.
\end{lemma}
\begin{proof}
At depth $t<e$ start with at most $2^{120\kappa}$ lists and control sparsity at most $2^{c\kappa}$ for a fixed $c$ at least $140$ and large enough for the initial bound.
Use $w:=\kappa+\lfloor \kappa/\Lambda\rfloor$ slots of the marker construction of Lemma~\ref{lem:matching_paths_with_marker_pairs} on $4\kappa^2$ rows.
For $\theta:=4^{-w}$, the overlap moment is $(1+3/(2\kappa))^w<5$.
Put $a:=\lfloor1/(20\theta)\rfloor$.
By the conflict estimate in Lemma~\ref{lem:matching_paths_with_marker_pairs}, the expected fraction of isolated moves among all marker addresses is at least
\[
 a\theta(1-2(a-1)\theta(1+3/(2\kappa))^w)
 \geq (1/20-\theta)/2\geq 1/41.
\]
Indeed $2(a-1)\theta(1+3/(2\kappa))^w\leq1/2$, and the last inequality is equivalent to $4^w\geq820$.
Here $w\geq \kappa\geq5$ by the choice of $C_0$ in Theorem~\ref{thm:positive_rows}.
Even for $\kappa=w=4$ the first expression with $a=12$ gives $12\cdot4^{-4}(1-22\cdot4^{-4}(11/8)^4)>1/41$.
Fix a family attaining the stated density.
Use one binary encoding of the full cell and digit tuple, including any ternary coordinates.
Rounding the size up to a power of two costs a factor less than two.
Consequently at most $82$ batches suffice, each of at most the original volume.

For $\ell=2$ use the prefix construction of Lemma~\ref{lem:multilinear_polynomial_for_sign_products}, with exponent label $b=1$ on every occurrence.
It uses interpolation at the two distinct signs and division only by powers of two.
For $\ell=3$ use Lemma~\ref{lem:positive_majority} with exponent labels $b=1,-1$.
Both proofs on $w$ available rows give tolerance $\lfloor(w-\kappa)/2\rfloor$ and at most $2^{6\kappa}$ monomials, since the prefix endpoints have at most $2^w$ choices and each product of characters has at most $3^w$ choices.
For each occurrence in column $j$ substitute the digit operator $\mathcal B=\upsilon_j^b(I-\mathcal R)$ given by Lemma~\ref{lem:digit_construction_for_cyclic_phases} on $L_t$, multiplying the first list argument by $b$.
This digit identity is valid since the shift calculation is integral, $I-\rho$ has rank two in every characteristic, and $|L_t|$ is invertible.

Let $r_j$ be the number of occurrences in column $j$, and $s_j$ their sum of exponent labels as integers.
Then $s_j\equiv1\bmod\ell$ and $r_j\geq1$.
Put $c_j:=(s_j-1)/\ell$.
For $\ell=2$ we have $c_j=(r_j-1)/2$.
For $\ell=3$ a single occurrence has label one, and for $r_j\geq2$ we have $|c_j|\leq(r_j+1)/3\leq r_j-1$.
Thus $\sum_j|c_j|\leq w-\kappa$.
Multiply the monomial by the correction of Lemma~\ref{lem:positive_row_lists}.
After removing the common factor $\prod_j \upsilon_j$, the polynomial is evaluated on the factors $I-\mathcal R$ with all correct symbols equal to one.
Every error term contains more than $\lfloor(w-\kappa)/2\rfloor$ erasures on distinct rows, hence more than $\kappa/(2\Lambda)$.

Use the compression and expansion of Lemma~\ref{lem:packing_products_of_walsh_signs} for these terms.
Counting lists, paths, monomials and expansions of $I-\mathcal R$ gives at most $2^{140\kappa}$ tuples of labels before specifying digit values.
Choose the fixed digit parameter so that its rank ratio $\delta$ satisfies $2^{140}\delta^{1/(2\Lambda)}\leq1$.
Thus all rank factorizations fit into the original digit space.
On each compressed label apply $\prod_j \upsilon_j$ directly by $\mathcal S_u \mathcal H_{uv}\mathcal S_v^{-1}=\upsilon_j I$ in one row per column.
The separate digit values used in compression and expansion contribute only $2^{O(\kappa)}$ choices since the digit size is fixed.
Group the directions by Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises} for odd $p$ or the rise and fall identity in Lemma~\ref{lem:positive_ternary_share} for $p=2$.
The only changes of basis are on $(L_t)^{4\kappa^2}$.

For the uncompressed monomials, index by $\alpha$ the list and monomial, at most $2^{126\kappa}$ choices, summing all paths within each index.
Write $B_\alpha$ for this uncorrected term including its control factor, and $P_\alpha,Q_\alpha$ for the two correcting phase products.
At fixed frequency the latter are scalars.
As in Lemma~\ref{lem:cyclic_phase_sum_at_one_node}, use two successive pairings to give $\sum_\alpha B_\alpha P_\alpha Q_\alpha$.
For odd $p$ use the signed flips there.
For $p=2$ use fresh marker pairs of rises and falls $\partial_\alpha^{+},\partial_\alpha^{-}$ and $\partial_\alpha^{+'},\partial_\alpha^{-'}$ on two disjoint sets of occupied bits.
Put
\[
 X:=\sum_\alpha \partial_\alpha^{+} B_\alpha,\quad
 Y:=\sum_\alpha \partial_\alpha^{-} \partial_\alpha^{+'} P_\alpha,\quad
 Z:=\sum_\alpha \partial_\alpha^{-'} Q_\alpha.
\]
Then the same sum is $\operatorname{comm}_X(\operatorname{comm}_Y(Z))$.
The inner commutator pairs the primed bits and the outer one pairs the unprimed bits.
After grouping equal lists the new controls have sparsity at most $2^{126\kappa}$.
In both cases there are at most eight child calls per batch, hence at most $656$ per node.
At depth $e$ use a single sparse map since all phases are one.

The accounting of Lemma~\ref{lem:shared_cyclic_phase_products} now applies.
Along any branch $\sum_t u_t=O(u_0)$ and the additional $2^{O(\kappa)}$ bits per depth still total $2^{O(\kappa)}$.
Since $e\leq\log \kappa$, the number of nodes is polynomial in $\kappa$.
At depth $t$ there are at most $656^t$ nodes of at most the original volume, with a bounded number of Fourier and sparse calls per node.
Weighting other operations costs at most a further $\varpi\leq \kappa$ factor.
Use one common copy space at each depth, repeated identically on complementary coordinates, and the lexicographic product over depths.
Forward changes give inverse changes by reflection and a prime field scaling.

Every expanded branch contains one original control factor, with changes on cells and copies and translations on the data elsewhere.
This gives the frequency assertion also below the triangular diagonal.
In the two indexed pairings only the uncorrected sum containing $B_\alpha$ uses the original controls.
Run the other sums only on retained inputs before that factor or retained outputs after it.
Within the uncorrected sum and the separate packed correction, restrict at the unique control factor as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers}, padding the smaller side by zeros.
This gives the restriction of the same operator without a further loss at each depth.
\end{proof}

\subsection{Combining the active rows}

\begin{lemma}\label{lem:positive_row_steps}
For the rows of Lemma~\ref{lem:positive_row_profile} there is a schedule with $\kappa^{O(1)}$ steps of signed permutations and products of commuting row involutions.
Each step of the latter type has an active fraction $\alpha$ of each row's controls, with $\sum\sqrt\alpha=O(1)$.
Partitioning by the set of active rows gives independent parts.
For a part with $d\geq1$ active rows and corresponding involutions $\Omega_i$, both sums in Theorem~\ref{thm:involution_products_from_restricted_subset_transfers} and their restrictions have cost parameter $O(A)$, ordered length $\ell_{\rm ord}$, and the occupied bit counts of Theorem~\ref{thm:positive_rows}.
The same holds with all pencil matrices replaced by the scalar one, and with parameter $O(A_{\rm ex})$ when exact changes are supplied.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:positive_shorten} to $\rho^2$ involutions per row, taking independent row controls with the same schedule.
In each addition negate the source on one side to make an involution and account separately for the sign.
The touched controls are preserved and the other controls are fixed, so the stated parts are invariant.
On the active controls the involution is a sum of $2^{O(\rho)}$ weighted partial permutations times products of $O(\rho)$ of the block involutions, including a signed identity contribution.
Project each term to those controls on both sides.
The count of steps and the sum bound follow from Lemma~\ref{lem:shortening_products_of_commuting_involutions}.

Allocate $\nu$ subset bits, using those of the active rows, and a common reserve of $(1+\nu)^{O(1)}$ bits for the coefficient matrices from Theorem~\ref{thm:involution_products_from_restricted_subset_transfers}.
At fixed frequency expand the two transitions of each block involution.
Either sum in that theorem is a sum of at most $\nu2^{O(\rho)}$ terms, each consisting of at most $O(\rho)$ phases on $L_0$ times a control matrix.
An inverse phase negates the first argument.
The control matrix includes the corresponding insertion or deletion, the partial permutation and the coefficient matrix or its transpose.
Its row and column sparsity is $(1+\nu)^{O(1)}$ by Lemma~\ref{lem:matrix_pencil_for_all_prime_powers}.
The same count holds with scalar coefficients.
Taking $C_0$ sufficiently large gives at most $2^\kappa$ lists of length at most $\kappa$ and sparsity $2^{O(\kappa)}$.

Apply Lemma~\ref{lem:positive_row_share}.
The additional row controls, subset bits and private bits take $O(\nu \rho^2)$ bits.
Including the pencil and sharing registers the required number is $O(u_0+2^{O(\kappa)})$ bits.
Every sparse call then has side at most $2^{O(m+2^{O(\kappa)})}$ and row and column sparsity $2^{O(\kappa)}$, since it repeats independently on the child copy spaces.
Direct application costs $2^{O(\kappa)}$ per entry without any extra bits.
Alternatively Lemma~\ref{lem:exact_sparse_maps_over_arbitrary_fields} gives exact calls at cost $\kappa^{O(1)}$ per entry using a common reserve of $O((m+1)2^{O(\kappa)})$ bits.
This also applies to rectangular restrictions by padding to the larger side.
In the weighted model these costs increase by at most $\varpi\leq \kappa$.
Both choices absorb the polynomial summed relative volume of the sparse calls and all work outside the Fourier calls by increasing the exponent in $S$.
Since $2^{O(\kappa)}=\nu^{O(1)}$, this gives both space estimates and the stated costs, including restrictions to any input and output families of subset bits.
\end{proof}

\begin{lemma}\label{lem:positive_large_pass}
On the part of Lemma~\ref{lem:positive_row_steps} with $d\geq1$, assume $p>\nu$ and take the ordinary sums
\[
 \mathcal A^+:=\sum_i \partial_i^+\otimes \Omega_i,\qquad \mathcal A^-:=\sum_i \partial_i^-\otimes \Omega_i.
\]
The triangular and exact calls of that lemma give the exact product of the $\Omega_i$ on the same occupied coordinates with cost
\[
 O(\sqrt d A+\ell_{\rm ord}(A+A_{\rm ex}))
\]
per entry.
\end{lemma}
\begin{proof}
For $\mathcal D=\mathcal A^+,\mathcal A^-$ let $\widetilde {\mathcal D}$ denote the triangular implementation with scalar pencil coefficients.
By the last assertion of Lemma~\ref{lem:positive_row_share}, every term at fixed frequency carries its own row's insertion or deletion.
The rest of its original control factor acts only on that row, while the copy factor acts only on copies.
Consequently $\widetilde {\mathcal D}$ changes subset weight by one in the required direction.
Also $\operatorname{comm}_{\mathcal D}(\widetilde{\mathcal D})=0$.
Indeed terms of the same row give zero in either order by the repeated insertion or deletion, and terms of different rows commute since the exact term acts trivially on all copies.

Products of more than $d$ operators of this same direction vanish.
Since $d\leq \nu<p$, the factorials through $d!$ are units in $\mathbf F_p$.
All exponentials in the proof of Lemma~\ref{lem:involution_products_by_subset_transfers} can therefore be used through degree $d$.
For clarity, the products over individual bits in Theorem~\ref{thm:involution_products_from_restricted_subset_transfers} are these exponentials, because in degree $j$ every set of $j$ changed bits occurs in $j!$ orders.
For $\sigma=1,-1$ we have
\[
 \exp(\sigma \mathcal D)=\exp(\sigma\widetilde {\mathcal D})
 \sum_{j=0}^{\min\{d,\ell_{\rm ord}-1\}}\frac{\sigma^j(\mathcal D-\widetilde {\mathcal D})^j}{j!}.
\]
To see this, use commutation and the binomial theorem through degree $d$.
Higher degrees vanish by weight, and $(\mathcal D-\widetilde {\mathcal D})^{\ell_{\rm ord}}=0$ by strict triangularity.
The polynomial may be put on either side.

Take $\mathcal M$ from Theorem~\ref{thm:involution_products_from_restricted_subset_transfers}.
Apply the correction polynomial before $\mathcal M\exp(\sigma\widetilde {\mathcal A^+})$ and after $\exp(\widetilde {\mathcal A^-})\mathcal M$, at cost $O(\ell_{\rm ord}(A+A_{\rm ex}))$ per entry by successive unrestricted applications.
For the latter exponential compute successive powers on the projected input.
For the former compute the descending recurrence of Lemma~\ref{lem:involution_products_by_subset_transfers} with coefficients $1/j!$.
In either case at step $j$ only weights at most $\beta-j$ are needed, where $\beta$ is the largest weight retained by $\mathcal M$.
For deletion this follows by support and for insertion it follows because higher weights cannot reach $\mathcal M$ after the remaining insertions.
The restriction bound and Eq.~\eqref{eq:binomial_lower_tail_sum} give total cost $O(\sqrt d A)$ per entry.
All scalings in these operations lie in the prime field.
The three corrected factors in the projected product identity of Theorem~\ref{thm:involution_products_from_restricted_subset_transfers} and the bounded number of assignments to $\mathcal M$ give the asserted exact computation.
\end{proof}

\section{Transfer in positive characteristic}\label{sec:pos_transfer}

\subsection{From short cyclic factors to arbitrary lengths}

\begin{theorem}\label{thm:transfer_from_short_cyclic_factors}
Fix a family of positive characteristics $p$.
Put $\ell:=2$ for $p$ odd and $\ell:=3$ for $p=2$.
For a power $\varpi=\ell^b$ with $b\geq1$, put $F:=\mathbf F_p(\zeta_\varpi)$ for a primitive $\varpi$-th root $\zeta_\varpi$.
Give weight one to linear gates over $\mathbf F_p$ and weight $\varpi$ to all other linear gates over $F$, including output scalings outside $\mathbf F_p$.

Suppose that for fixed $j\geq1$, $c\geq0$ and all sufficiently large $m$, uniformly in the family, the Fourier transform of any product $G$ of cyclic groups of orders dividing $\varpi$ with
\[
 m=\log |G|,\qquad \varpi\leq\mathcal L_j(m)
\]
has an exact circuit over $F$ of weighted cost $O(|G| H(m))$, where
\[
 H(x):=\sqrt{1+x}2^{c\tau(2+x)} .
\]
Then over every field $K$ of these characteristics, in the models of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero},
\[
 C_K(T)=O(JN H(\lceil\log N\rceil)),\qquad
 M_K(n)=O(n H(\lceil\log n\rceil)).
\]
In particular $c=0$ gives the square root bound.
If the hypothesis is available only for $\varpi=\ell$, both conclusions hold with $2^{O(\tau(2+x))}$ in place of $2^{c\tau(2+x)}$ in $H(x)$.
In either version, if the hypothesis is restricted to $p\geq\mathcal L_s(m)$ for a fixed positive integer $s$, the two conclusions hold for $p\geq\mathcal L_s(\lceil\log N\rceil)$ and $p\geq\mathcal L_s(\lceil\log n\rceil)$, respectively, for all sufficiently large widths.
\end{theorem}
\begin{proof}
Put $D(x):=1$ under the full hypothesis and $D(x):=2^{d\tau(2+x)}$ for a sufficiently large absolute $d$ when only the prime radix is available.
For polynomial multiplication put $T:=\lceil\log n\rceil$. Lemma~\ref{lem:asymptotic_polynomial_multiplication} gives $M_K(n)=O(n D(T) H(T))$.
As in Lemma~\ref{lem:upper_grid}, fixing one operand and computing the linear parts gives fixed convolution by binary linear gates.
A product of length at most $2N$ reduces to four of length $N$ and $O(N)$ additions by splitting each operand in two.
Thus Lemma~\ref{lem:upper_newton} handles every axis longer than $N^{1/24}$ on its fibers in $O(N D(t)H(t))$ gates at $t:=\lceil\log N\rceil$.
There are at most $24$ such axes.

For the other axes use the bounded number of groups in Lemma~\ref{lem:upper_grid}, of volumes $B\leq N^{1/12}$, each with $h:=N/B$ independent inputs.
Keep its auxiliary lengths $b_a$ with coprime factors at most $3t^2$.
Include the additional roots of Lemma~\ref{lem:asymptotic_cyclic_transform_word} for these factors when choosing a primitive root $\xi$ of the combined order.
For $E:=K(\xi)$ its degree $e$ satisfies
\[
 e\leq 2^{O((1+\log t)^2)}24t^2 B^4
\]
by the calculation in Lemma~\ref{lem:upper_grid}.
All orders are prime to $p$.
Use the common ring $R$ of Lemma~\ref{lem:asymptotic_cyclic_transform_word}, of rank $f$ over $E$.
Since $f\leq 1+\log t$, we have $ef\leq h$ and $2ef\leq N$ for large $t$.
Use that lemma on the coprime factors, then lift each original axis and synchronize as in Lemmas~\ref{lem:upper_lift} and~\ref{lem:upper_sync}.
The result has $O(D(t))$ layers on $O(B)$ registers, since the lifting and synchronization preserve the allowed layers by Lemma~\ref{lem:asymptotic_cyclic_transform_word}.

Pack the inputs in at most $2h/(ef)$ batches of $ef$, padding the last by zeros.
The final matrix is over $K$.
By Lemma~\ref{lem:batch_packing_and_ground_field_costs} each layer costs
\[
 O(Bef(H(t)+\mu_K(2ef)))=O(Bef D(t) H(t))
\]
linear gates per batch, using the product estimate above for lengths at most $N$.
Here $\mu_K$ is defined in Lemma~\ref{lem:upper_product_jets}.
Summing over batches, layers, groups and the $J$ transforms costs $O(JN D(t)^2 H(t))$.
This gives each claimed bound.
All uses of the product estimate are at lengths at most $N$, so any lower threshold on $p$ is inherited by monotonicity of the iterated logarithm above a fixed cutoff.
Direct circuits suffice below all fixed cutoffs.
\end{proof}

\subsection{Shortening and scalar costs}

\begin{lemma}\label{lem:asymptotic_cyclic_transform_word}
Use $j,\ell,p$ and $D$ of Theorem~\ref{thm:transfer_from_short_cyclic_factors} and its proof.
For $t$ sufficiently large consider a collection of cyclic Fourier transforms of sides $a\leq3t^2$ prime to $p$ over a field $E$ containing their roots.
Allow further roots of unity of combined order prime to $p$ and at most $2^{O((1+\log t)^2)}$, included in $E$.
There is a common $E$-algebra $R$ of rank $f\leq1+\log t$ for which either direction of any tensor of these transforms has a word with restoration of length $O(D(t))$ on a constant times the original volume.
The layers are monomial and shear layers over $R$ as in Lemma~\ref{lem:upper_lift} and, under the full hypothesis, direct sums of Fourier transforms of products of cyclic groups of orders dividing a common $\varpi=\ell^b\leq\mathcal L_{j+2}(t)$.
In this case $R=E[z]/(Q(z))$ where $Q$ is the minimal polynomial of $\zeta_\varpi$ over $\mathbf F_p$, and these additional layers use powers of $z$ as roots.
In the prime radix version take $R=E$.
\end{lemma}
\begin{proof}
At a sufficiently large side $a$, use the primes in $[\log a,(\log a)^2]$ excluding $p$ and $\ell$.
Their product exceeds $2a$ by the prime number theorem, uniformly after these exclusions.
Take the longest prefix of product $P<2a$ and the least $u$ with $P\ell^u\geq 2a$.
Then $2a\leq P\ell^u<6a$ and $\ell^u\leq3(\log a)^2$ by comparison with the next prime.
The Chinese remainder isomorphism and its dual give a tensor on the coprime factors.
For this and all subsequent shortenings it suffices to include all prime power roots of orders at most $C(1+\log t)^2$ prime to $p$, for absolute $C$.
The logarithm of the least common multiple of these orders is $O((1+\log t)^2)$ by the prime number theorem.

Apply Lemma~\ref{lem:upper_lift} at each step and synchronize the child words.
Fix a constant register ratio covering lifting when the larger transform needs only its own registers.
For all sufficiently large $a$ there are enough coprime factors that Lemma~\ref{lem:upper_sync} realizes their tensor on its own registers, since each factor has size at most $3(\log a)^2$ and their product is at least $2a$.
For bounded axes use elimination over $E$.
Thus the ratio stays bounded, and one plus the length grows by at most a fixed factor per step.
Two iterations of $x\mapsto 3(\log x)^2$ give at most $\log x$ for large $x$.
In the prime radix version continue to bounded axes, proving the $O(D(t))$ estimate.

Under the full hypothesis, a fixed number of steps depending only on $j$ leaves sides at most $\tfrac18\mathcal L_{j+2}(t)$.
For each remaining side $a\geq2$ lift once more to the least $\ell$-power $v\geq2a$, so $v<6a$.
Let $\varpi$ be the largest such power across the whole collection, or $\ell$ if none occurs.
Use $z^{\varpi/v}$ for the primitive $v$-th root in $R$.
Indeed $Q$ divides $z^\varpi-1$, which has distinct roots, and every root of $Q$ is primitive of order $\varpi$.
Consequently $R$ is a product of fields, contains $F=\mathbf F_p[z]/(Q)$ and has rank $f=\deg Q\leq \varpi$.
The inverse Fourier formulas hold in each factor and each required difference $z^{i\varpi/v}-1$ for $0<i<v$ is a unit.
Each factor has at least three elements, since $p$ is odd or the factor contains a primitive cube root.
Hence any element $a'$ of $R$ is a sum of two units by choosing, in every factor, an element different from both zero and the component of $a'$.
A shear of coefficient $a'$ is therefore a product of two shears diagonally conjugate to the unit shear.
This verifies the lifting proof over $R$, including coefficients obtained by diagonalizing a circulant.
The additional Fourier layers are closed under direct sums and tensor products, and inversion needs only a permutation and a normalization besides a forward transform.
Allowing one more slot per step gives the synchronization proof of Lemma~\ref{lem:upper_sync} over $R$ as well.
\end{proof}

\begin{lemma}\label{lem:batch_packing_and_ground_field_costs}
Use the notation and circuit models of Theorem~\ref{thm:transfer_from_short_cyclic_factors}, with $K$ of characteristic $p$ in the given family and $t$ sufficiently large.
Suppose $E=K(\xi)$ has degree $e$ and let $R,f$ be as in Lemma~\ref{lem:asymptotic_cyclic_transform_word}.
Consider a word of the indicated types on $V=O(2^t)$ registers with final matrix over $E$.
One can pack $f$ independent $E$-valued inputs, or $ef$ independent $K$-valued inputs if the final matrix is over $K$.
For each packed batch a shear layer costs $O(Vef H(t))$ gates over $K$ under the weighted circuit hypothesis of Theorem~\ref{thm:transfer_from_short_cyclic_factors} at $\varpi=\ell$.
For the additional Fourier layers of Lemma~\ref{lem:asymptotic_cyclic_transform_word} the same bound holds under the full weighted circuit hypothesis of that theorem.
If the hypothesis includes a lower threshold on $p$, assume $p\geq\mathcal L_s(t)$ for these two estimates.
The packing and monomial bounds require no weighted circuit hypothesis.
A monomial layer costs $O(Vef\mu_K(2ef))$ gates.
These bounds hold for binary linear gates and for arithmetic gates in the respective models of Theorem~\ref{thm:transfer_from_short_cyclic_factors}.
\end{lemma}
\begin{proof}
Use the basis $\xi^i z^k$ with $0\leq i<e$ and $0\leq k<f$, omitting $z$ when $R=E$.
The packing follows by linearity over the field of definition.
Shears act separately on all $ef$ coordinates.
Use the factorization of Lemma~\ref{lem:upper_shear} with the hypothesis at $\varpi=\ell$.
The working field contains $\mathbf F_p(\zeta_\ell)$ and has degree at most six over $K$.
In a basis over $K$ beginning with $1$, each gate costs a bounded number of base field gates, and projection to the first coordinate recovers the output since the shear is defined over $K$.
For a block $U^{\otimes u}$, $u\leq t+O(1)$, all required transforms have width at most $(u/2)\log 3\leq t$ for large $t$.
Bounded widths cost a constant per entry.
This proves the shear estimate, including under the lower threshold on $p$.

For each additional Fourier block of width $m$ split its cyclic axes, if necessary, into at most three groups of widths at most $t$.
Indeed $m\leq t+O(1)$ and each axis has width at most $\log \varpi=o(t)$.
Apply the group transforms successively on their fibers.
For a resulting width $x\geq t^{1/3}$ we have $\varpi\leq\mathcal L_{j+2}(t)\leq\mathcal L_j(x)$.
Use the weighted circuit over $F$ from the full hypothesis.
For both layer types every width $y$ at which the hypothesis is invoked satisfies $y\leq t$, so any required threshold follows from $p\geq\mathcal L_s(t)\geq\mathcal L_s(y)$.
Each prime field gate acts separately on the $ef$ coordinates.
A scaling in $F$ acts by a fixed matrix of side $f$ over $\mathbf F_p$ separately on each of the $e$ slices, since $Q$ is over $\mathbf F_p$.
Its cost is $O(ef^2)\leq O(ef \varpi)$.
Thus the weighted bound gives the claimed cost.
For $x<t^{1/3}$ the ordinary radix $\ell$ decomposition in Lemma~\ref{lem:upper_word} costs $O(1+x\varpi)=O(\sqrt t)$ per entry with these weights.
An inverse transform uses a permutation and prime field normalization in addition.

Finally, to multiply by a fixed scalar of $R$, represent both operands in variables $Y,z$ of respective degrees below $e,f$, with $Y$ representing $\xi$.
Substitute $Y=w$ and $z=w^{2e-1}$.
One fixed product of operand length at most $2ef$ separates all coefficient products.
Reduce at most $2f-1$ polynomials modulo the minimal polynomial of $\xi$ and then $e$ polynomials modulo $Q$ if $R\ne E$.
The reversal argument of Lemma~\ref{lem:upper_product_jets} uses fixed products of operand lengths at most $2e$ and $2f$, respectively, with total length $O(ef)$.
All fixed products admit linear circuits by Lemma~\ref{lem:upper_grid}, and each binary linear gate requires at most three arithmetic gates.
The fixed products here use the formal circuits counted by $\mu_K$, so extracting linear parts is valid over every $K$.
This proves the monomial estimate.
All choices of bases, circuits and coordinate projections are fixed independently of the input values.
\end{proof}

\subsection{The multiplication recurrence}

\begin{lemma}\label{lem:asymptotic_polynomial_multiplication}
Under the hypotheses of Theorem~\ref{thm:transfer_from_short_cyclic_factors}, take $D$ as in its proof.
For $T:=\lceil\log n\rceil$ we have $M_K(n)=O(nD(T)H(T))$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:upper_product_parameters} include the further roots of Lemma~\ref{lem:asymptotic_cyclic_transform_word} at $t=T$ for all listed axes before selecting the prefix.
Adjoin a primitive root $\xi$ of the combined order.
Indeed roots of orders $A,B'$ prime to $p$ generate together a primitive root of order $\operatorname{lcm}(A,B')$ and conversely.
The degree of the enlarged extension thus increases by at most a factor $2^{O((1+\log T)^2)}$.
The calculation there still gives
\[
 E=K(\xi),\quad e=[E:K],\quad
 8n\leq erN\leq9n,\quad r\geq B,\quad
 T':=\lceil\log(6er)\rceil=O(T^{4/5}\log T).
\]
In particular $f\leq r$.

Use Lemma~\ref{lem:upper_product_packing}.
The Chinese remainder isomorphism sends the exponent $j$ to $(j\bmod p_i)_{i=1}^d$ and identifies cyclic convolution with convolution on the product of these residue groups.
Every $p_i$ is invertible in $E$ and the required roots lie in $E$.
On each axis, evaluation at the powers of its primitive root takes products modulo $x_i^{p_i}-1$ to pointwise products.
The Fourier matrix is invertible over $E$ and hence also over $E[z]/(z^r)$.
The cyclic product thus uses two forward and one inverse tensor Fourier transforms of volume $N$ on the prime axes and $N$ products in $E[z]/(z^r)$.
Each Fourier matrix is over $E$, so the $r$ coefficients at each register give independent inputs to a common word of Lemma~\ref{lem:asymptotic_cyclic_transform_word}.
Pack them in at most $2r/f$ batches of $f$, padding the last with zeros.
By Lemma~\ref{lem:batch_packing_and_ground_field_costs} and $2ef\leq6er$, all transforms together cost
\[
 O(erN D(T)(H(T)+\mu_K(6er))).
\]
The products and all remaining work are covered by this bound by Lemmas~\ref{lem:upper_product_jets} and~\ref{lem:upper_product_packing}.
Thus
\[
 M_K(n)/n\leq C D(T)(H(T)+\mu_K(6er)).
\]
For large $T$ we have $6er<n$ and
\[
 \frac{D(T')H(T')}{H(T)}
 \leq D(T)\sqrt{\frac{1+T'}{1+T}}
 =O(D(T)T^{-1/10}\sqrt{\log T})=o(1).
\]
Here $D(T)=T^{o(1)}$ in both versions.
Induct on $n$ with bound $C'D(T)H(T)$ per coefficient.
We carry out the induction in the polynomial ring over $K$ in all input coefficients.
Direct multiplication gives the required formal identities at bounded lengths.
At larger lengths the packing and coefficient extraction of Lemma~\ref{lem:upper_product_packing} are linear maps, and the Fourier identities hold after extending scalars to this polynomial ring.
The jet products and reductions of Lemma~\ref{lem:upper_product_jets} and the fixed products of Lemma~\ref{lem:batch_packing_and_ground_field_costs} use smaller formal products of lengths at most $6er<n$.
All inverses in the construction are fixed independently of the inputs.
Consequently the recurrence bounds formal multiplication circuits, to which Lemma~\ref{lem:upper_grid} applies even over a finite field.
All smaller lengths inherit the lower threshold on $p$ if imposed, with bounded lengths covered directly.
The term containing $C'$ on the right contributes at most half the claimed bound above a uniform cutoff.
Increasing $C'$ for the first term, the additive one in $\mu_K$ and direct multiplication below the cutoff proves the lemma.
\end{proof}

\section{Uniform dependence on the characteristic}\label{sec:characteristic_gap}

\subsection{A bound with absolute constants}

\begin{theorem}\label{thm:characteristic_gap}
For a field $K$ of characteristic $p>0$ put
\[
 \Delta_p(x):=\max\{0,\tau(2+x)-\tau(p)\}\quad (x\geq0).
\]
There are absolute constants $C,B$ such that the following estimates hold.
For the direct sum $T$ defined in Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}, assume that $N$ is invertible in $K$ and the indicated roots lie in $K$. For $t=\lceil\log N\rceil$,
\[
 C_K(T)\leq C JN\sqrt{1+t}\cdot 2^{B\Delta_p(t)} .
\]
For polynomial multiplication over every field of characteristic $p$,
\[
 M_K(n)\leq C n\sqrt{1+\lceil\log n\rceil}\cdot 2^{B\Delta_p(\lceil\log n\rceil)} .
\]
In particular the constants are uniform in the number of iterated logarithms separating $p$ from the respective width.
\end{theorem}
\begin{proof}
Direct circuits cover bounded widths, so we may assume that the relevant width $x$ is sufficiently large.
For $p$ below a sufficiently large absolute cutoff, use Lemma~\ref{lem:positive_exact_radix} and the prime radix case of Theorem~\ref{thm:transfer_from_short_cyclic_factors}.
Indeed every nontrivial cyclic order dividing $\varpi=\ell$ is $\ell$, and the weighted bound in that lemma applies over $\mathbf F_p(\zeta_\ell)$, including $\ell=3$ when $p=2$.
The factor $2^{O(\tau(2+x))}$ is at most $2^{O(1+\Delta_p(x))}$ since $\tau(p)$ is bounded in this case.
For larger $p$ use Lemma~\ref{lem:gap_product} for multiplication and fix one operand as in Theorem~\ref{thm:transfer_from_short_cyclic_factors} for fixed convolutions.
As there, transforms on axes longer than $N^{1/24}$ use this bound with lengths at most $N$, splitting the longer products in two on each side.
Monotonicity of $\Delta_p$ for fixed $p$ gives the required estimate for these axes.

On each short group of volume $B_0\leq N^{1/12}$ use the word of Lemma~\ref{lem:gap_word} on its auxiliary lengths.
The bound on further roots is unchanged, so the field degree $e$ and ring rank $f$ in Theorem~\ref{thm:transfer_from_short_cyclic_factors} still satisfy $ef\leq N/B_0$ and $2ef\leq N$.
For the $ef$ packed copies, Lemma~\ref{lem:gap_layers} bounds each layer by
\[
 O(B_0ef)(\sqrt{1+t}\cdot 2^{O(\Delta_p(t))}+\mu_K(2ef)).
\]
By Lemma~\ref{lem:gap_product} the second term is also at most $\sqrt{1+t}\cdot 2^{O(1+\Delta_p(t))}$.
There are $2^{O(1+\Delta_p(t))}$ layers, at most $2N/(B_0ef)$ batches per group and a bounded number of groups.
Multiplying these bounds, then summing over the $J$ independent transforms, proves the claim.
Throughout, the exponents in a product of a bounded number of factors of the indicated type add, so one absolute $B$ suffices.
\end{proof}

\subsection{Exact recursion in all positive characteristics}

\begin{lemma}\label{lem:positive_exact_radix}
Let $p>0$ be the characteristic and let $\ell:=2$ for odd $p$ and $\ell:=3$ for $p=2$.
Over $F:=\mathbf F_p(\zeta_\ell)$ the exact transform on $u$ cyclic factors of order $\ell$ has cost per entry
\[
 O(\sqrt m)2^{O(\tau(m))},\qquad m:=u\log\ell,
\]
with the weights of Theorem~\ref{thm:transfer_from_short_cyclic_factors}.
\end{lemma}
\begin{proof}
Use Theorem~\ref{thm:positive_rows} with $\varpi=\ell$ and exact children.
There is just one child width $v=\Theta(x/\nu)$ at current width $x$.
Write $w(v)$ for the cost per entry of the child batch.
The parent batch costs at most $C_0\sqrt \nu(S+w(v))$ per entry, where $S\leq \nu^C$ on $O(v+\nu^C)$ additional occupied bits, or $S\leq(1+\log \nu)^C$ on $O((x+1)\nu^C)$ additional occupied bits, enlarging $C$ for either estimate.
Every child acts exactly and independently on all its copies.
Thus we reserve its bits separately and reuse them at all calls.

First take $\nu:=\lceil x^\epsilon\rceil$ with fixed $0<\epsilon<1/4$ small enough that $\nu^C\leq x^{1/4}$ for large $x$.
Then $v=\Theta(x^{1-\epsilon})$ and the first choice uses $O(x^{1-\epsilon})$ bits.
Next consider $\nu:=\lfloor x/(\log x)^a\rfloor$ with a fixed integer $a>2C+10$.
Here $v=\Theta((\log x)^a)$ and the second choice uses $O(x^P)$ bits for fixed $P$.
In both cases the row hypotheses hold for large $x$, $S=O(\sqrt v)$ and $v\leq x/2$.
In particular
\[
 1+\frac{w(x)}{\sqrt x}\leq C_1(1+\frac{w(v)}{\sqrt v})
\]
for an absolute $C_1$, by choosing the parent circuit just constructed.

Take a fixed number $k$ of steps of the first kind with $P(1-\epsilon)^k<1$ and continue with steps of the second kind down to a fixed cutoff.
The first $k$ steps together use $O(m^{1-\epsilon})$ bits.
The second part starts at $x_0=O(m^{(1-\epsilon)^k})$, so its sum of bit counts is $O(x_0^P)=o(m)$ by geometric decay.
Two consecutive steps of the second kind reduce $x$ to $O((\log\log x)^a)\leq\log x$ for sufficiently large $x$.
There are $O(1+\tau(m))$ steps.
Using direct circuits at bounded widths and multiplying the displayed inequalities gives the asserted estimate on $2^{o(m)}$ exact copies.

Partition the axes as evenly as possible into two parts.
On each part the other part supplies at least as many copies as needed for large $m$.
Partition into batches, filling unused positions in the last batch with zeros.
This costs at most twice the batch rate in each part and gives a single exact transform.
\end{proof}

\subsection{A fixed number of reductions}

\begin{lemma}\label{lem:positive_scales}
Fix an integer $s\geq1$ and put $L(x):=\mathcal L_s(x)$ for sufficiently large $x$.
At smaller arguments extend $L$ to a nondecreasing function at least one, cutting off at the point where the displayed expression equals one.
For $m$ large let $p$ be odd with $p\geq L(m)$.
Use the weighted model of Theorem~\ref{thm:positive_rows} over $F:=\mathbf F_p(\zeta_\varpi)$ with $\varpi=2^e$.
Fix $d,c$.
For a sufficiently large fixed $j$ suppose $2\leq \varpi\leq\mathcal L_j(m)$.
Let $B(x)\geq1$ be nondecreasing.
Suppose products of cyclic groups of orders dividing $\varpi$ of sufficiently large widths $u\leq m$ with $\varpi\leq u^{1/4}$ have triangular batches of cost at most
$\delta(u)\sqrt u B(u)$ per entry on at most $\operatorname{tow}_d((1+u)^c)$ copies, with $\delta$ bounded.
Suppose also that exact single transforms on $v\leq m$ binary axes are available at cost $O(\sqrt v B(m))$ per entry over $\mathbf F_p$.
Then the transform on a product of cyclic groups of orders dividing $\varpi$ of total width $m$ has an exact batch on $2^{o(m)}$ copies of cost $O(\sqrt m B(m))$ per entry.
If $\delta(u)\to0$ uniformly, the cost is $o(\sqrt m B(m))$.
\end{lemma}
\begin{proof}
Choose $C$ large enough in the two space and cost bounds of Theorem~\ref{thm:positive_rows}.
At the very first step take
\[
 \nu_*:=\lfloor L(m)^\epsilon\rfloor
\]
for fixed $0<\epsilon<1/4$ with $2C\epsilon<1/4$.
Thus $\nu_*\to\infty$ and $\nu_*<p$.
Here $\kappa=\Theta(\log \nu_*)$.
For $j>s+2$ we have $\varpi^2\leq \kappa$ eventually.
The size condition of the theorem holds since $\nu_* \kappa^2 \varpi^{20}(1+e)^2=m^{o(1)}$.
Take $S=\nu_*^C$ and reserve $O(m/\nu_*+\nu_*^C)=o(m)$ bits.

At a later node of width $x$ keep the same $\varpi$ even if the exponent has decreased.
First take $\nu=\lceil x^\epsilon\rceil$ for a fixed number $k$ of steps using $S=\nu^C$.
Next take $\nu=\lfloor x/(\log x)^a\rfloor$ for $b:=d+s+6$ steps using $S=\kappa^C$, where $a>2C+40$ is fixed.
At either type of node we have
\[
 x/(\nu \varpi^{21})\leq u_t\leq C_2 x/(\nu \Lambda^t),\qquad
 S=o(\sqrt{x/\nu}),\qquad \Lambda=2^{20}.
\]
Indeed if $\varpi\leq(\log x)^{1/4}$ then $\varpi^2\leq \kappa$, the row size condition holds and every child width is at least $(\log x)^2$, by the choices of $\epsilon,a$.
The first step also has this last lower bound.
Induction from the root therefore gives all these conditions for $j>k+b+s+10$, as each step loses at most one logarithm in the lower bound for width.
Every bottom width $u$ tends to infinity, and $\varpi\leq u^{1/4}$ there.
The upper bounds, iterating $u_t\leq 2C_2(\log x)^a$ in the last $b$ steps, give $u=O(\mathcal L_b(m)^a)$.

We verify that the copy counts fit.
The last $b$ steps require $O(x^P)$ additional bits at a node of width $x$ for a fixed $P$.
Fix $k$ so that $P(1-\epsilon)^k<1$.
The largest width entering those steps is $O(m^{(1-\epsilon)^k})$.
At each of the preceding $k$ steps the additional bits number $O(m^{1-\epsilon})$.
The number of nodes whose registers must coexist is at most $(2+e)^{1+k+b}=m^{o(1)}$, by reusing the child space for each depth within a node.
Hence apart from the ordered indices all registers together take $o(m)$ bits, including the initial step.
At the bottom
\[
 \operatorname{tow}_d((1+u)^c)\leq\mathcal L_{s+3}(m),
\]
as follows by taking $d$ logarithms and using $b=d+s+6$.
The combined ordered length $h$ therefore satisfies
\[
 \log h\leq(2+e)^{1+k+b}\mathcal L_{s+4}(m)=o(\mathcal L_{s+1}(m)).
\]
Here $e=\log \varpi\leq \mathcal L_{j+1}(m)$.
In particular $h=\nu_*^{o(1)}$.

Let $w_t$ be the cost per entry at a child and let $\eta$ be the maximum of $w_t/(\sqrt{u_t} B(u_t))$ over children of a node.
By monotonicity and the upper bound on $u_t$,
\[
 \sum_{t<e}656^t w_t
 \leq \eta\sqrt{C_2x/\nu} B(x)\sum_{t\geq0}(656/1024)^t.
\]
Consequently each parent triangular cost divided by $\sqrt x B(x)$ is $O(\eta)+o(1)$.
The same estimate holds at the first step.
There are only a fixed number of steps, so this gives the desired bounded or vanishing ratio for the triangular cost.

Apply the exact recovery clause of Theorem~\ref{thm:positive_rows} at the first step only.
An exact transform of width $u_t$ there can use the usual radix two factorization, with the stages synchronized by digit position as in Lemma~\ref{lem:upper_word}.
At each of at most $e$ stages the binary changes use the assumed prime field circuits on at most $u_t$ axes.
The diagonal and permutation cost at most $O(\varpi)$ per entry per stage, so the exact cost per entry is $O(e(\varpi+\sqrt{u_t}B(m)))$.
Because $u_t\geq m/(\nu_*\varpi^{21})$, the $\varpi$ term is absorbed.
The geometric sum therefore gives $A+A_{\rm ex}=O((1+e)\sqrt{m/\nu_*}B(m))$ at the first step.
Since $\kappa=O(\log \nu_*)$, $e=O(\log \kappa)$ and $h=\nu_*^{o(1)}$, the recovery costs at most
\[
 \nu_*^{-1/2+o(1)}\sqrt m B(m)=o(\sqrt m B(m)).
\]
This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:positive_binary}
For every fixed $s\geq1$ and all odd $p\geq L(m)$ with $L$ from Lemma~\ref{lem:positive_scales}, the cost per entry of the exact Walsh transform on $m$ bits over $\mathbf F_p$ is $O_s(\sqrt m)$.
\end{lemma}
\begin{proof}
Write
\[
 \Xi_{2,s}(m):=\sup_{p\ {\rm odd},\ p\geq L(m)}
 2^{-m} C_{\mathbf F_p}(D_2^{\otimes m}),\qquad
 \Psi_{2,s}(m):=\max\{1,\max_{1\leq i\leq m}\Xi_{2,s}(i)/\sqrt i\},
\]
where the supremum ranges over primes.
Suppose $\Psi_{2,s}$ is unbounded.
We check the applicability of Lemma~\ref{lem:positive_triangle} with this restricted running maximum.
In its sparse induction at logarithmic sparsity $z$, assume $p\geq L(\lceil C z^2\rceil)$.
Every exact Fourier call has width at most $\lceil C z^2\rceil$ and every recursive sparsity parameter is smaller than $z$.
Thus the field is eligible for each of these uses by monotonicity of $L$.
This proves the sparse estimate $O(z\Psi_{2,s}(\lceil C z^2\rceil))$ under the indicated threshold with no change of copy count.

For the cut argument of Lemma~\ref{lem:positive_triangle} at width $u$ take $g=\Psi_{2,s}(u)$ and $\ell=\lfloor\sqrt{u/g}\rfloor$.
Since $1\leq g\leq \sqrt u$, we have $\ell\geq1$ and $b=\lceil u/\ell^2\rceil=O(g)$.
The largest argument of $\Psi_{2,s}$ needed by the sparse estimate is at most $O(u\log^2(2g)/g)$, hence at most $u$ for all sufficiently large $u$ since $g\to\infty$.
Thus $p\geq L(u)$ suffices throughout.
In particular the triangular Walsh cost divided by $\sqrt u \Psi_{2,s}(u)$ is $O((1+\log(2g))/\sqrt g)=o(1)$, with uniform fixed tower height for the number of copies.

Apply Lemma~\ref{lem:positive_scales} with $\varpi=2$ and $B=\Psi_{2,s}$.
For each binary width $v\leq m$, eligibility of $p$ gives the exact bound $\sqrt v \Psi_{2,s}(m)$ by definition.
For the bottom widths eligibility follows from $u\leq m$.
This yields an exact batch of cost $o(\sqrt m \Psi_{2,s}(m))$ per entry on $2^{o(m)}$ copies.
Apply it to two nearly equal halves as in Lemma~\ref{lem:positive_exact_radix}.
Each half inherits the characteristic threshold, giving $\Xi_{2,s}(m)=o(\sqrt m \Psi_{2,s}(m))$.
This contradicts $\Xi_{2,s}(m)=\sqrt m \Psi_{2,s}(m)$ at the arbitrarily large strict records of the unbounded running maximum.
\end{proof}

\begin{lemma}\label{lem:positive_mixed}
Fix $s\geq1$. For some fixed $j$ and all sufficiently large $m$, let $p\geq L(m)$ be an odd prime, $\varpi=2^e\leq\mathcal L_j(m)$ with $e\geq1$, and $G$ a product of cyclic groups of orders dividing $\varpi$ with $N=|G|$ and $m=\log N$.
The exact cost over $\mathbf F_p(\zeta_\varpi)$ in the weighted model of Theorem~\ref{thm:transfer_from_short_cyclic_factors} is $O_s(\sqrt m)$ per entry.
\end{lemma}
\begin{proof}
We first obtain the triangular input for Lemma~\ref{lem:positive_scales}.
Consider any sufficiently large $u\leq m$ with $\varpi\leq u^{1/4}$.
Pair the axes of each order and apply the multiplier identity in Lemma~\ref{lem:positive_row_profile} to each pair, with a private occupied bit.
The preprocessing and postprocessing each form one monomial map.
The unpaired axes cost $O(\varpi^2)=O(\sqrt u)$ per entry, since their orders sum to $O(\varpi)$.
At most $e(e+1)/2$ bits of width are unpaired, so the paired factors and their private bits have combined width $\Theta(u)$.
Each resulting involution has width at most $2e+1=o(u^{1/3})$.

Use the construction of Lemma~\ref{lem:triangular_batches_for_small_involution_factors}, with Lemma~\ref{lem:positive_shorten} for its control additions.
The exchange and prefix constructions of Lemmas~\ref{lem:matrix_decomposition_with_a_shared_register} and~\ref{lem:sparse_reduction_of_small_matrix_products} use permutations, signs, decomposition by subsets of the control labels and the given factor matrices.
All identities in these constructions hold over $\mathbf F_p(\zeta_\varpi)$.
For a sparse call in this argument the logarithmic sparsity $z$ is at most $C_3\sqrt u$ and the dimension at most $2^{O(u)}$.
In Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} every map except for the bounded number of uses of the summed diagonal has prime field coefficients.
For the site cube use the triangular sparse induction of Lemma~\ref{lem:positive_triangle} over the prime field itself.
The logarithmic sparsity of that cube is $O(z)$.
The exact binary widths needed anywhere in the induction are at most $C_4u$ for fixed $C_4$.
Split any such transform into at most $\lceil C_4\rceil$ tensors on disjoint sets of at most $u$ bits and apply them successively.
Each piece is covered by Lemma~\ref{lem:positive_binary} since $p\geq L(u)$.
For a width $y\leq C_4u$ the sum of the square roots of the piece widths is $O(\sqrt y)$ by Cauchy--Schwarz.
Thus the sparse induction costs $O_s(z)$ per entry, including all the smaller recursive calls.
The diagonal uses another $O(\varpi)$ per entry.

The sparse calls cost $O_s(\sqrt u+\varpi)$ in total per entry by Lemma~\ref{lem:positive_shorten}.
The direct suffix work of Lemma~\ref{lem:sparse_reduction_of_small_matrix_products} has unweighted cost $O(1)$ per entry of the restricted space, hence contributes $O(\varpi)$ after weighting and summation.
The number of copies is bounded by $\operatorname{tow}_d((1+u)^c)$ for fixed $d,c$ as in Lemma~\ref{lem:triangular_batches_for_small_involution_factors}.
This verifies the triangular hypothesis of Lemma~\ref{lem:positive_scales} with $B=1$ and bounded $\delta$.
Its exact binary hypothesis follows from Lemma~\ref{lem:positive_binary}.
We obtain an exact batch on $2^{o(m)}$ copies of cost $O_s(\sqrt m)$ per entry.

Partition the axes into two sets of widths $m/2+O(\log \varpi)$ by taking successive axes.
Increasing $j$ by one ensures the size bound on $\varpi$ for both sets.
As in Lemma~\ref{lem:positive_exact_radix}, each set supplies enough copies for the other.
This gives the claimed single transform.
\end{proof}

\subsection{Stopping the exact recursion}

\begin{lemma}\label{lem:gap_stopping}
Fix $c,a>0$, a positive integer $k$ and $b>0$.
For all sufficiently large $p,x$, a decreasing sequence starting at most $c x^b$ whose successive terms satisfy $y'\leq c(\log y)^a$ while $y>\mathcal L_k(\min\{p,x\})$ reaches this threshold within
$O_{c,a,b,k}(1+\Delta_p(x))$ steps.
The same holds for a larger threshold.
\end{lemma}
\begin{proof}
For $y$ large enough two steps reduce $y$ to at most $c(\log(c(\log y)^a))^a\leq\log y$.
Put $z:=\min\{p,x\}$ and $R:=\mathcal L_k(z)$, increasing the absolute lower cutoffs for $p,x$ to make $R$ larger than the cutoff for two steps.
At most $\max\{0,\tau(cx^b)-\tau(R)+1\}$ pairs of steps suffice, stopping early on reaching $R$.
Indeed, a strictly smaller iterated logarithm count implies a strictly smaller number.
Now $\tau(cx^b)\leq1+\tau(x)$ for large $x$, and $\tau(R)=\tau(z)-k$.
These give the result.
\end{proof}

\begin{lemma}\label{lem:gap_mixed}
For a sufficiently large fixed integer $j$ and sufficiently large $m$ and prime $p$, the following holds.
Use the weights of Theorem~\ref{thm:transfer_from_short_cyclic_factors} over $F=\mathbf F_p(\zeta_\varpi)$ for a power of two $\varpi\geq2$.
If
\[
 \varpi\leq\mathcal L_j(\min\{p,m\}),
\]
the transform on a product of cyclic groups of orders dividing $\varpi$ of width $m$ has exact single-input cost
$\sqrt m\cdot2^{O(1+\Delta_p(m))}$ per entry.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:positive_mixed} with $s=1$ and denote its fixed number of logarithms by $j_0$.
We will take $j\geq j_0+4$.
A node of width $x\leq p$ uses that lemma immediately if $\varpi\leq\mathcal L_{j_0}(x)$.
If $m\leq p$ this applies at the root.

For $m>p$ use Theorem~\ref{thm:positive_rows} with exact children at every node with $x>p$, keeping the same $\varpi=2^e$ throughout.
Choose $C$ slightly larger than needed in its cost and space estimates.
As in Lemma~\ref{lem:positive_exact_radix} take $\nu:=\lceil x^\epsilon\rceil$ with $0<\epsilon<1/4$ sufficiently small for a fixed number $k$ of levels, followed by $\nu:=\lfloor x/(\log x)^a\rfloor$ with $a>2C+40$ a fixed integer.
Every internal node has $\varpi\leq\mathcal L_j(p)\leq(\log x)^{1/4}$.
Consequently the hypotheses for the two choices and the estimates from Lemma~\ref{lem:positive_scales} hold.
In particular $S=O(\sqrt{x/\nu})$ and
\[
 (\log x)^2\leq\frac{x}{\nu \varpi^{21}}\leq u_t\leq C_1x/(\nu \Lambda^t),\qquad \Lambda=2^{20}.
\]
Each child is smaller than $x/2$ for large $p$.
At every leaf the width $u$ satisfies $(\log p)^2\leq u\leq p$.
This ensures $\varpi\leq\mathcal L_{j_0}(u)$.
Hence the leaf cost per entry is $O(\sqrt u)$, uniformly by the single choice $s=1$.

For cost per entry $w$ put $r(x):=1+w(x)/\sqrt x$ at each node.
Theorem~\ref{thm:positive_rows} gives
\[
 r(x)\leq C_2\max_{t<e}r(u_t)
\]
because
\[
 \sum_{t<e}656^t\sqrt{u_t}\leq\sqrt{C_1x/\nu}\sum_{t\geq0}(656/1024)^t.
\]
After the first $k$ levels every step has $u_t\leq 2C_1(\log x)^a$.
Lemma~\ref{lem:gap_stopping} bounds the total depth by $O(1+\Delta_p(m))$, even if different branches stop at different levels.
The claimed cost follows on the constructed batch.

In the first $k$ levels each node uses $O(m^{1-\epsilon})$ additional bits.
At the later nodes the use is $O(x^P)$ for fixed $P$ and $x\leq C_3m^{(1-\epsilon)^k}$.
Fix $k$ so $P(1-\epsilon)^k<1$.
There are at most $(2+e)^{O(1+\tau(m))}=m^{o(1)}$ nodes for which spaces must coexist.
Indeed $e\leq\log m$, and $(1+\tau(m))\log\log m=o(\log m)$.
The sum of all reserved bits is therefore $o(m)$ uniformly, with no auxiliary bits at the leaves.
To obtain a single input, apply this batch argument to two groups of axes of widths $m/2+O(\log \varpi)$.
Increasing $j$ by one ensures the hypothesis at both widths since $\min\{p,m/3\}\geq\min\{p,m\}/3$.
Each group gives enough independent inputs for the other and the original $\Delta_p(m)$ bounds both new gaps.
\end{proof}

\subsection{Shortening and descent}

\begin{lemma}\label{lem:gap_word}
With $j$ as in Lemma~\ref{lem:gap_mixed}, for sufficiently large $p,t$ the full word construction of Lemma~\ref{lem:asymptotic_cyclic_transform_word} holds with length $2^{O(1+\Delta_p(t))}$ and a power of two
\[
 2\leq \varpi\leq \mathcal L_{j+2}(\min\{p,t\}).
\]
All bounds on required roots, register volume and rank over the coefficient field are as in that lemma.
\end{lemma}
\begin{proof}
Put $z:=\min\{p,t\}$.
Use the shortening there, stopping on an axis when it reaches side at most $\mathcal L_{j+2}(z)/8$.
We take $p,t$ so large that this threshold exceeds the fixed cutoff for the shortening and synchronization step.
Each internal side $y$ gives child sides at most $3(\log y)^2$, starting at most $3t^2$.
Since $\mathcal L_{j+3}(z)\leq\mathcal L_{j+2}(z)/8$ eventually, Lemma~\ref{lem:gap_stopping} gives depth $O(1+\Delta_p(t))$.
The bound on the number of registers compared with the volume stays fixed at each step by restoration on the child tensor.
One plus the word length increases by at most a constant factor per level.
Use the last lift of Lemma~\ref{lem:asymptotic_cyclic_transform_word} to a binary power on each stopped axis.
It multiplies the side by less than six, giving the desired bound on $\varpi$.
The intermediate primes and the final coefficient algebra satisfy the same bounds as there.
\end{proof}

\begin{lemma}\label{lem:gap_layers}
In the setting of Lemmas~\ref{lem:gap_word} and~\ref{lem:batch_packing_and_ground_field_costs}, write $e$ for the extension degree, $f$ for the algebra rank and $V=O(2^t)$ for the number of registers.
A packed shear or Fourier layer costs
$Vef\sqrt{1+t}\cdot 2^{O(1+\Delta_p(t))}$ gates over $K$.
A monomial layer costs $O(Vef\mu_K(2ef))$.
\end{lemma}
\begin{proof}
Use the basis and packing of Lemma~\ref{lem:batch_packing_and_ground_field_costs}.
In a shear layer the binary Fourier calls have widths $y\leq t$ for large $t$, by the decomposition in Lemma~\ref{lem:upper_shear}.
Use Lemma~\ref{lem:gap_mixed} with $\varpi=2$ for sufficiently large $y$ and direct circuits otherwise.
In a Fourier layer split each sufficiently large block into at most three groups of widths $x\leq t$ as in Lemma~\ref{lem:batch_packing_and_ground_field_costs}.
For $x\geq t^{1/3}$ we have $\min\{p,x\}\geq\min\{p,t\}^{1/3}$.
Hence the bound on $\varpi$ in Lemma~\ref{lem:gap_word} implies $\varpi\leq\mathcal L_j(\min\{p,x\})$.
Lemma~\ref{lem:gap_mixed} applies and $\Delta_p(x)\leq\Delta_p(t)$.
A weighted gate costs $O(ef)$ per unit weight by the power basis calculation of Lemma~\ref{lem:batch_packing_and_ground_field_costs}.
For smaller $x$ use the direct binary stages at weighted cost $O(1+x\varpi)=O(\sqrt t)$ per entry.
Monomial layers use the same fixed convolutions as in Lemma~\ref{lem:batch_packing_and_ground_field_costs}.
\end{proof}

\begin{lemma}\label{lem:gap_product}
For $p$ sufficiently large and $T:=\lceil\log n\rceil$, multiplication over $K$ costs $n\sqrt{1+T}\cdot2^{O(1+\Delta_p(T))}$ arithmetic gates.
\end{lemma}
\begin{proof}
Take $D_p(T):=2^{A(1+\Delta_p(T))}$ with an absolute $A$ covering both Lemmas~\ref{lem:gap_word} and~\ref{lem:gap_layers}.
Use the cyclic embedding and parameters of Lemma~\ref{lem:asymptotic_polynomial_multiplication}.
The bound on further roots has not changed, so $T':=\lceil\log(6er)\rceil=O(T^{4/5}\log T)$ and $f\leq r$.
Using Lemmas~\ref{lem:gap_word} and~\ref{lem:gap_layers} at $t=T$ for the three transforms yields
\[
 M_K(n)/n\leq C_0 D_p(T)
 (D_p(T)\sqrt{1+T}+\mu_K(6er)).
\]
Induct on $n$ with upper bound $C_1 D_p(T)^2\sqrt{1+T}$ per coefficient.
By monotonicity of $D_p$ the fraction of this upper bound used by the recursive term is at most
\[
 C_0 D_p(T)\sqrt{\frac{1+T'}{1+T}}
   = O(2^{A(1+\tau(2+T))}T^{-1/10}\sqrt{\log T})=o(1)
\]
uniformly in $p$.
For large $T$ this is at most one half.
Increase $C_1$ to cover the other terms and all direct circuits below the fixed cutoff.
\end{proof}

\section{Exact products from triangular implementations}\label{sec:positive_ordered_product}

\subsection{The product bound}

\begin{theorem}\label{thm:positive_ordered_product}
Work over a field $K$ of characteristic $p>0$, using binary logarithms.
A binary linear gate over $\mathbf F_p$ has weight one and other gates
have weight $\varpi\geq1$. Output scalings outside $\mathbf F_p$ also cost $\varpi$.
All costs below are per scalar entry including the occupied factors,
which index independent inputs to be restored on output.

Let $\Omega_1,\ldots,\Omega_r$ be commuting involutions acting on the data.
Extend them by the identity on a common ordered factor of length $\ell_{\rm ord}$
and any further occupied factors. Suppose $1\leq \ell_{\rm ord}\leq q\leq\sqrt r$
with $q$ integral. In the coordinates of this order suppose each
$Y_i:=\Omega_i+D_i$ costs at most $T$ per entry, where $D_i$ maps every
ordered index strictly forward and commutes with $\Omega_j$ for $j\ne i$.
No commutations between the $D_i$ are required.

On $r$ further bits indexed by subsets $S$ of $\{1,\ldots,r\}$,
let $\partial_i^+$ insert $i$ when absent and return zero otherwise. Put
\[
 Z:=\prod_{i=1}^r (I+\partial_i^+\Omega_i).
\]
Suppose that for any family of disjoint intervals of subset weights,
each containing at most $3q$ weights, the direct sum of the restrictions
of $Z$ to these intervals costs at most $W$ per entry of the full array.
Both ends of each restriction are in its own interval.
Then $\prod_i \Omega_i$ can be applied exactly at cost
\begin{equation}\label{eq:ordered_involution_product_cost}
 O(W+1+(1+\sqrt r/q)
       \frac{rT+\varpi r^2\log^2(2r)}{q})
\end{equation}
per entry, using $O(r)$ additional occupied bits besides the spaces
of the given implementations.
\end{theorem}
\begin{proof}
Use the central projection in Theorem~\ref{thm:involution_products_from_restricted_subset_transfers}.
Let $\mathcal M$ retain the weights within $\sqrt r$ of $r/2$, let $\mathcal C$ complement
the subset and let $\mathcal E$ multiply subset $S$ by $(-1)^{|S|}$.
Put $Z^-:=\mathcal C Z\mathcal C$. We have
\[
 Z\mathcal E Z^-=\mathcal C(\prod_i\Omega_i)Z,\qquad Z^{-1}=\mathcal E Z\mathcal E.
\]
Indeed for $\Omega=\Omega_i$ the one-bit calculation is
\[
 \begin{pmatrix}I&0\\\Omega&I\end{pmatrix}
 \begin{pmatrix}I&0\\0&-I\end{pmatrix}
 \begin{pmatrix}I&\Omega\\0&I\end{pmatrix}
 =
 \begin{pmatrix}0&\Omega\\\Omega&0\end{pmatrix}
 \begin{pmatrix}I&0\\\Omega&I\end{pmatrix}.
\]
The factors at distinct bits commute, and $\mathcal E$ negates each insertion
under conjugation. Since insertions cannot leave the central interval
and return, $\mathcal M Z\mathcal M Z^{-1}\mathcal M=\mathcal M$. Thus
\[
 \mathcal C \mathcal M Z\mathcal E Z^-\mathcal M Z^{-1}\mathcal M=(\prod_i\Omega_i)\mathcal M.
\]

Lemma~\ref{lem:positive_central_inputs} gives $Z\mathcal M$, hence also $Z^-\mathcal M$ and
$Z^{-1}\mathcal M$ by the two conjugations. To obtain $\mathcal M Z$, apply the same lemma
to $\Omega_i^{\mathsf T}$ with $Y_i^{\mathsf T}$ in reverse ordered coordinates.
The new insertion product is $\mathcal C Z^{\mathsf T}\mathcal C$, so its interval
hypothesis follows by reflecting the intervals and transposing.
Transposing its central computation and conjugating by $\mathcal C$ give $\mathcal M Z$.
Transposition costs at most a constant times the original cost plus
a constant per entry. Propagate contributions backwards along the circuit
edges and add the contributions at each wire. Each old gate gives
only two coefficients, with nonprime coefficients charged to that gate,
and output scalings carry their original weights.
Finally the uniform subset weight has variance $r/4$, so $\mathcal M$ retains
at least three quarters of the addresses. Two assignments of independent
inputs to these addresses, with unused positions filled by zeros,
suffice. Undoing the assignments restores the occupied factors.
\end{proof}

\subsection{Extension across a gap in the weights}

\begin{lemma}\label{lem:positive_projection_gap}
Use the operators of Theorem~\ref{thm:positive_ordered_product}. For $\ell_{\rm ord}\leq \rho\leq r$
let $\Pi_{<\rho}$ keep weights below $\rho$ and put $a:=r-\rho+\ell_{\rm ord}-1$. Suppose
$a+q\leq r$. Given $x=\Pi_{<\rho}Zv$ with $v$ supported on weights at most
$\rho-q-\ell_{\rm ord}+1$, one can recover $Zv$ exactly at cost
\[
 O(\frac{rT+\varpi r^2\log^2(2r)}q)
\]
per entry on independent copies, with $O(\log(2r))$ extra occupied bits.
\end{lemma}
\begin{proof}
Use $q$ independent signal coordinates. Choose $r$ distinct elements
$\lambda_i$ of a finite extension of $\mathbf F_p$ of degree
$e=O(\log(2r))$. Use the $r$ by $r$ matrix
$V_{ki}:=\lambda_i^{k-1}$ for $1\leq k,i\leq r$, taking the
first row to be all ones. Its first $s$ rows on any $s$ columns are
invertible by the Vandermonde determinant. Represent the coefficients
by multiplication matrices on one further occupied factor of size $e$
over $\mathbf F_p$. The determinant assertion gives inverse maps
by the same representation, also over $K$. All these coefficient maps
commute with the given operators, which are repeated identically on
this factor.

Use one vector $u_i$ per label, supported on subsets missing $i$.
Each has a single signal coordinate and retains the full data,
ordered and other occupied factors. Define
\[
 w_i:=(I+\partial_i^+Y_i)u_i,\qquad w:=(w_1,\ldots,w_r)^{\mathsf T}.
\]
At subset $S$ and ordered index $\tau\in\{0,\ldots,\ell_{\rm ord}-1\}$ put
\[
 n:=r-|S|,\qquad b:=a-\tau,\qquad d:=n-b,\qquad
 c:=\min\{q,\max\{0,d\}\}.
\]
Here $0\leq b\leq r-q$. Impose the equations
\begin{equation}\label{eq:positive_projection_rows}
 (Vw)_k=0\quad(1\leq k\leq\min\{n,b\}),\qquad
 (Vw)_{b+k}=x_k\quad(1\leq k\leq c).
\end{equation}
Return the $q$ rows $(Vw)_{b+k}$ for $1\leq k\leq q$.

Process physical subsets in increasing cardinality. At $S$ the
coordinates $w_i$ for $i\in S$ are already known from the smaller
subsets $S\setminus\{i\}$. The other $n$ coordinates are free.
At each $\tau$, Eq.~\eqref{eq:positive_projection_rows} prescribes just the first
$\min\{n,b+q\}$ rows. Set any unused free coordinates to zero and
solve on as many free columns as there are equations. This always
works by the determinant assertion. Once all ordered coordinates
are determined, apply each $Y_i$ for $i\notin S$ to the whole array
$u_i(S)=w_i(S)$ to supply the value at $S\cup\{i\}$.

For verification only, put a hat on vectors to indicate application
of $Z^{-1}$. At fixed $\tau$ the subsets where any particular equation
in Eq.~\eqref{eq:positive_projection_rows} is imposed are closed under taking subsets.
Both $Z$ and its inverse at $S$ use only subsets of $S$. Thus the same
equations hold with hats, and the returned rows with hats are
$(V\widehat w)_{b+k}$. We have
\[
 \widehat w_i=(I+\partial_i^+D_i)\widetilde u_i,\qquad
 \widetilde u_i:=\prod_{l\ne i}(I-\partial_l^+\Omega_l)u_i.
\]
Indeed all factors with $l\ne i$ commute through $I+\partial_i^+Y_i$, and
$(I-\partial_i^+\Omega_i)(I+\partial_i^+Y_i)=I+\partial_i^+D_i$ by $(\partial_i^+)^2=0$.
The vector $\widetilde u_i$ is still supported on sets missing $i$.
For $i\in S$ the value $\widehat w_i(S,\tau)$ therefore depends
only on $\widehat w_i(S\setminus\{i\},\tau')$ with $\tau'<\tau$.
From such a predecessor to the current address $d$ increases by
$\tau-\tau'-1\geq0$.

The identity
\[
 \widehat x=v-Z^{-1}(I-\Pi_{<\rho})Zv
\]
shows that $\widehat x$ is supported on weights at most $\rho-q-\ell_{\rm ord}+1$
and weights at least $\rho$. In the first range $d\geq q$ and in the
second $d\leq0$. At $d<q$ every prescribed right side with hats
is therefore zero, since $c=0$ in the second range.
Inducting on $|S|$, the incoming hatted values at these addresses
vanish by the predecessor property. The first $n$ rows are prescribed
there, so the remaining $n$ values vanish as well. At $d\geq q$ all
$q$ returned entries with hats equal $\widehat x$. Thus the returned
vector with hats is exactly $v$, which proves the claim.

The scalar systems and the returned rows are fixed linear maps at
each address. Direct implementation costs $O(\varpi r^2 e^2)$ per address
and data entry, shared over the $qe$ independent signal and extension
coordinates. There are at most $r$ calls on single signals per subset,
each repeated on the extension coordinates. This gives the stated
bound. Rounding the number $qe$ of copies up to a power of two uses
at most two assignments, since the recovered action is independent
on every one of these copies.
\end{proof}

\subsection{Central inputs and disjoint intervals}

\begin{lemma}\label{lem:positive_central_inputs}
In Theorem~\ref{thm:positive_ordered_product}, with $\mathcal M$ as in its proof, $Z\mathcal M$
has the cost in Eq.~\eqref{eq:ordered_involution_product_cost} and uses $O(r)$ further
occupied bits.
\end{lemma}
\begin{proof}
For bounded $r$ one can take a single ordered diagonal block of each
$Y_i$ by zero padding and selection at cost $O(\ell_{\rm ord}T)$ per entry,
and use the defining product for $Z$. For sufficiently large $r$,
partition the central weights into consecutive intervals starting at
$l$, of $q$ weights each except possibly the last. Their number is
$O(1+\sqrt r/q)$. For an interval beginning at $l$ put
$\rho:=l+2q+\ell_{\rm ord}$. Since $l$ lies within $\sqrt r$ of $r/2$ and
$\ell_{\rm ord}\leq q\leq\sqrt r$, the hypotheses on $\rho$ in
Lemma~\ref{lem:positive_projection_gap} hold.

Write $v$ for the input on this interval alone. Compute $\Pi_{<\rho}Zv$
by restricting $Z$ to the weights $l,\ldots,\rho-1$, since lower outputs
are zero. Each enlarged interval has at most $3q$ weights. Taking
the original intervals in order modulo three gives three families of
disjoint enlarged intervals. In each family place the input on the
original intervals and zeros elsewhere, then apply the given direct
sum. This costs $O(W+1)$ per entry in total.

For each original interval separately the input weights are at most
$l+q-1\leq \rho-q-\ell_{\rm ord}+1$. Apply Lemma~\ref{lem:positive_projection_gap} with
zeros outside the corresponding enlarged interval, and add all
recovered vectors. The same extra copies work for every interval.
The number of intervals gives Eq.~\eqref{eq:ordered_involution_product_cost}, including
the additions since $r^2/q\geq1$. The subset bits and the extra
copies together use $O(r)$ occupied bits.
\end{proof}

\section{Short intervals of subset weights}\label{sec:positive_weight_intervals}

\subsection{A reduction with a small coefficient on exact calls}

\begin{theorem}\label{thm:positive_weight_intervals}
Let $\ell:=2$ for odd characteristic $p$ and $\ell:=3$ for $p=2$.
Work over a field containing a primitive root of order $\varpi:=\ell^e$,
$e\geq1$, using compatible roots and weight $\varpi$ on nonprime gates.
For a product $G$ of cyclic groups of orders dividing $\varpi$ put
$m:=\log|G|$. Fix $0<\delta<1/4$ and put
\[
 r:=\lceil\log m\rceil,\quad q:=\lfloor\delta\sqrt r\rfloor,\quad
 f:=\delta\log(2/\delta),\quad \Lambda:=2^{20}.
\]
For sufficiently large $m$ depending on $\delta$, suppose $\varpi\leq\log\log m$.
There are groups $L_t$, $0\leq t<e$, and an integer $Q$ as in
Lemmas~\ref{lem:positive_interval_profile} and~\ref{lem:positive_interval_sum}. Write
$\beta:=\log |L_0|$ and $u_t:=4Q^2\log |L_t|$. We have
\[
 \beta=\Theta(m/r),\qquad \sqrt m\leq u_t\leq C f^2 m/\Lambda^t.
\]
Suppose exact single transforms on $L_t^{4Q^2}$ cost at most
$B\sqrt{u_t}$ per entry, and a triangular Fourier transform on $L_0^2$
costs at most $U\sqrt \beta$ per entry, with ordered length $\ell_{\rm ord}\leq q$
and $o(m)$ other occupied bits. The verification basis change acts on
the $\ell_{\rm ord}$ coordinates alone. In that basis the map is block lower
triangular, with the required transform tensored with identity on all
other occupied registers on each diagonal block. The same ambient
weight $\varpi$ is used throughout.
Then the transform on $G$ has an exact batch of cost per entry
\begin{equation}\label{eq:positive_interval_cost}
 C_1 f B\sqrt m+C_\delta U\sqrt m+m^{o(1)}
\end{equation}
on at most $C_2 f^2m+o(m)$ occupied bits. Here a bit count means the
logarithm of the number of independent inputs. The constants
$C,C_1,C_2$ are absolute.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:positive_interval_profile} to obtain $r$ involutions. For the $i$th
one put its two halves into corresponding positions of $L_0^2$,
using an additional occupied $L_0^2$ register and swapping in the original
coordinates. Use the triangular transform on that register, apply the
private bit switch with the two frequency phases, then use the triangular
inverse and undo the swaps. The inverse uses the same forward circuit,
reflection and scaling by the inverse group order. In the phases omit
the dummy coordinates. On the diagonal of the ordered factor the
result is $\Omega_i$ tensored with the identity on every auxiliary address.
The entire implementation acts trivially on the other data blocks and
their private bits. Hence its error commutes with $\Omega_j$ for $j\ne i$,
even though we reuse the padding and ordered space.

Use the same ordered basis for every $i$. If this is a verification
basis as in Lemma~\ref{lem:composition_of_triangular_batches}, perform the two basis changes explicitly
on the $\ell_{\rm ord}$ coordinates of each fiber, at cost $O(\varpi \ell_{\rm ord})$ per entry.
Thus $T=O(U\sqrt \beta+\varpi \ell_{\rm ord})$ in Theorem~\ref{thm:positive_ordered_product}.
The register for padding has $2\beta=o(m)$ bits.
By Lemma~\ref{lem:positive_interval_sum}, the interval cost $W$ satisfies
\[
 W\leq O(B\sum_{t<e}656^t\sqrt{u_t})+m^{o(1)}
 \leq O(fB\sqrt m)\sum_{t\geq0}(656/1024)^t+m^{o(1)}.
\]
In Theorem~\ref{thm:positive_ordered_product} use $q\geq\delta\sqrt r/2$
and $\beta=O(m/r)$. The contribution involving $T$ is
$O(\delta^{-2}U\sqrt m)+m^{o(1)}$. The other scalar work, including
the monomial maps and unpaired coordinates, is $m^{o(1)}$.
The interval calculation uses $O(u_0)+o(m)$ bits. The remaining
registers together take $o(m)$ bits. This proves Eq.~\eqref{eq:positive_interval_cost}.
\end{proof}

\subsection{The common groups}

\begin{lemma}\label{lem:positive_interval_profile}
In Theorem~\ref{thm:positive_weight_intervals} one can reduce the transform to a product
of $r$ involutions on disjoint data blocks and private bits, with
$O(\varpi^2)$ extra cost per entry. At fixed data frequency the $i$th
involution acts on its private bit by
\[
 \Omega_i=\begin{pmatrix}0&\upsilon_i^{-1}\\ \upsilon_i&0\end{pmatrix},
 \qquad \upsilon_i=\psi(\lambda_i,\mu_i),
\]
where $\lambda_i,\mu_i$ are the two frequency lists of its block extended by
zeros to $L_0$, and $\psi$ is the product of the standard pairings on
the cyclic factors. The groups can be chosen with
\[
 m/r\leq \beta\leq 2m/r,\qquad
 \frac{(e-t)m}{er\Lambda^t}\leq\log|L_t|\leq \beta/\Lambda^t .
\]
\end{lemma}
\begin{proof}
Use the pairing construction of Lemma~\ref{lem:positive_row_profile} with $r$ blocks in
total. If $m_i$ counts axes of order $\ell^i$, pair axes of each order
and distribute the pairs as evenly as possible over the blocks.
Define
\[
 n_i:=\Lambda^e\lceil\frac{\lfloor m_i/2\rfloor}{r\Lambda^e}\rceil+
 {\bf1}_{i=e}\Lambda^e\lceil\frac{m}{er\Lambda^e\log\ell}\rceil,\qquad
 L_t:=\prod_{i=1}^{e-t}(\mathbb Z/\ell^i\mathbb Z)^{n_{i+t}/\Lambda^t}.
\]
The second summand alone gives the lower bounds. Rounding gives
$\beta\leq 3m/(2r)+O(\Lambda^e(1+e)^2)$, and $\Lambda^e\leq \varpi^{20}$, so the upper
bounds follow. The remaining single axes cost $O(\varpi\sum_i\ell^i)=O(\varpi^2)$.

On a block with unpadded half-group $L$ the multiplier $\mathcal F$ of the phase
has matrix entries
\[
 \mathcal F_{(u,w),(x,y)}=|L|^{-1}\psi(x-u,w-y)
 =|L|^{-1}\psi(u,-w)\psi(x,-y)\psi(x,w)\psi(u,y).
\]
The first equality follows by summing over the first frequency and
the second by bilinearity. Thus monomial maps at the two ends yield the
two Fourier transforms. Following $\Omega_i$ by a bit flip gives $\mathcal F$ and
$\mathcal F^{-1}$ on the respective slices. Reflecting the second argument
before and after on the latter gives $\mathcal F$ on both. All such monomial
maps combine at each end across the disjoint blocks.
\end{proof}

\subsection{Simultaneous evaluation of intervals}

\begin{lemma}\label{lem:positive_interval_sum}
For the involutions of Lemma~\ref{lem:positive_interval_profile} set
\[
 b:=\lceil r/q^2\rceil,\qquad Q:=\lceil C_0q\log(2b)\rceil
\]
with a sufficiently large absolute $C_0\geq5$. The widths in
Theorem~\ref{thm:positive_weight_intervals} satisfy its bounds. For any family of disjoint
weight intervals of length at most $3q$, let $W_t$ be the cost per
entry of an exact single Fourier transform on $L_t^{4Q^2}$. The
interval map in Theorem~\ref{thm:positive_ordered_product} costs at most
\[
 O(\sum_{t<e}656^t W_t)+m^{o(1)}
\]
per entry on $O(u_0)+o(m)$ additional occupied bits, with absolute
constants on the sum and on $u_0$.
\end{lemma}
\begin{proof}
Kill insertions outside the intervals or crossing their endpoints.
The restrictions $\widehat{\partial}_i^+$ of $\partial_i^+$ commute since any insertion order stays in the
interval when the endpoints do. Mask the input and output outside
the family. Partition the $r$ labels into $q^2$ groups of size at most
$b$. For each group $B'$ take
\[
 \Omega_{B'}:=\operatorname{diag}((-1)^{|S\cap B'|})
             \prod_{i\in B'}(I+\widehat{\partial}_i^+\Omega_i).
\]
The sign conjugates each factor in the group to its inverse and fixes
the others. Thus these are commuting involutions, also in characteristic
two. Their product followed by the combined sign is the desired map.

By Lemmas~\ref{lem:shortening_products_of_commuting_involutions} and~\ref{lem:positive_shorten} the product uses $O(q^2)$ occupied bits,
signed permutations and $q^{O(1)}$ control additions with touched
fractions $\alpha$ satisfying $\sum\sqrt\alpha=O(1)$. In an addition there
are at most $2^{O(q)}$ terms, each on at most $C_3q$ groups with a
weighted partial permutation on the controls. Cancel repeated groups.
Expanding a term, one can insert at most $3q$ labels from among at most
$C_3qb$ candidates. For each insertion there are two private bit
directions, each giving one phase or its inverse. The number of choices
per term is at most
\[
 2^{3q}\sum_{s=0}^{3q}\binom{\lceil C_3qb\rceil}{s}
 \leq (2b)^{3q}(1+1/b)^{\lceil C_3qb\rceil}.
\]
After $C_0$ is fixed sufficiently large this gives at most $2^Q$ lists
per addition, each of length at most $Q$. Inversion negates one list
argument. For fixed choices the mask, subset insertions, signs, private
bit switches and control transfer give a weighted partial permutation.
They use no data frequency. Grouping identical lists leaves control
sparsity at most $2^Q$ in each row and column.

Apply Lemmas~\ref{lem:positive_row_lists} and~\ref{lem:positive_row_share} with capacity $Q$. Their list
construction needs the multiplicities divisible as in $L_t$,
the homomorphisms into $L_0$, and $\varpi^2\leq Q$, all of which hold here.
For the marker estimate in Lemma~\ref{lem:positive_row_share},
$Q\geq5$ gives $\theta:=4^{-Q-\lfloor Q/\Lambda\rfloor}\leq4^{-5}$,
so $(1/20-\theta)/2\geq1/41$.
The phase correction at depth $t$ divides orders by
$\ell$ and splits the remaining coordinates into $\Lambda$ equal parts,
giving precisely $L_{t+1}$. Neither the initial number of blocks nor
the choice of the subsets affects this construction. Work just on the
touched controls of each addition, as both endpoints lie there. The
total Fourier volume at depth $t$ is $O(656^t\sum\alpha)=O(656^t)$.
The sparse maps have sparsity $2^{O(Q)}$ and polynomial total relative
volume in $Q$. Direct evaluation with weight at most $\varpi$ thus costs
$m^{o(1)}$, since $Q=O(\sqrt{\log m})$. The other operations have the
same bound. Reuse the $O(u_0+2^{O(Q)})$ bits of Lemma~\ref{lem:positive_row_share}
at every addition. Exact single changes require no extra copies.

Finally $b\leq 1+4/\delta^2$ for large $m$, giving
$Q\leq C_4 f\sqrt r$ and $u_t\leq 8 C_4^2 f^2m/\Lambda^t$ by
Lemma~\ref{lem:positive_interval_profile}. Its lower bound gives
$u_t\geq 4Q^2m/(er\Lambda^t)\geq\sqrt m$ for large $m$, since
$\Lambda^t\leq \varpi^{20}$. All estimates on the Fourier volume are independent
of $\delta$.
\end{proof}

\section{An explicit constant in positive characteristic}\label{sec:explicit_positive_characteristic_bound}
\subsection{The worst-case bound}
\begin{theorem}[Formal version of Theorem~\ref{thm:positive_informal}]\label{thm:fourier_and_multiplication_in_positive_characteristic}
Use binary logarithms and the gate conventions of Theorem~\ref{thm:fourier_and_multiplication_in_characteristic_zero}. Let $K$ have characteristic $p>0$ and let $N,n\ge2$ be integers. The following bounds hold in the worst case for exact circuits, uniformly in $p$.
\[
\begin{array}{ll}
\toprule
\text{Problem} & \text{Gate bound}\\
\midrule
\text{Finite abelian Fourier transform or its inverse} & 2^{167} N\sqrt{\log N}\\
\text{Polynomial multiplication} & 2^{167} n\sqrt{\log n}\\
\bottomrule
\end{array}
\]
The first bound counts binary linear gates over $K$ for either direction on a group of order $N$, provided that $p\nmid N$ and $K$ contains a primitive root of order the group exponent. The second counts binary additions, subtractions and multiplications, including by constants, for the formal product of two polynomials of degree below $n$. It requires no division, root or coprimality condition. All choices are fixed before receiving the input values.
\end{theorem}
\begin{proof}
Throughout this section put $C:=2^{167}$. Write $M_K(j)$ for the minimum gate count for a formal product at length $j$.

For polynomial multiplication put $T:=\lceil\log n\rceil$, $v:=\log T$ and $S:=\sqrt{1+T}$. For $v<305$ use Lemma~\ref{lem:positive_base}, since $15.7\cdot306(1+T)/\sqrt{\log n}<C$. Otherwise $S\le1.0001\sqrt{\log n}$. Lemma~\ref{lem:explicit_polynomial_multiplication_costs} proves the product estimate since $1.0001\cdot .998<1$.

For the Fourier transform put $t:=\lceil\log N\rceil$, $v:=\log t$ and $S:=\sqrt{1+t}$. For $v<308$ Lemma~\ref{lem:positive_base} suffices since $1.25(10.3\cdot346+4)\sqrt{\log N}<C$. Otherwise $S\le1.0001\sqrt{\log N}$. To process a cyclic axis of length $a$ individually, take a primitive $a$-th root $q$ in $K$ and write
\[
 q^{ij}=q^{\binom i2}q^{\binom{j+1}2}d_{i-j},\qquad
 d_k:=q^{-\binom k2},\qquad d_{k+a}=(-1)^{a-1}d_k.
\]
The last relation follows from $q^a=1$ and $q^{a/2}=-1$ for even $a$. Thus the middle convolution uses one fixed product of length $a$ folded modulo $X^a-(-1)^{a-1}$. With scaling, folding and possible inverse normalization at most $4a$ extra gates per fiber suffice. In particular, an individual axis of length at least $N^{.006}$ costs at most $.451CN\sqrt{\log a}$ by Lemma~\ref{lem:explicit_polynomial_multiplication_costs}, since $1+\lceil\log a\rceil\le1.00001\log a$. For $v<1800$ it costs at most $.225CN\sqrt{\log a}$ since $\log\lceil\log a\rceil\le v$.

For $v<1800$ take $\delta:=1/8$ and remove all axes of length at least $N^\delta$, at most eight of them, processing them individually. For $v\ge1800$ take $\delta:=.006$ and remove just one such axis if available. In either case, after a removal the other axes form at most one group of volume at most $N^{1-\delta}$. If no axis was removed, group axes until the volume first reaches $N^\delta$, giving a group of volume below $N^{2\delta}$ and a remaining group of volume at most $N^{1-\delta}$.

For each remaining group of volume $B$ use Lemma~\ref{lem:positive_parameters} with
\[
 T_0:=\begin{cases}\lceil t/8\rceil&v<1800,\\ t&v\ge1800,\end{cases}
 \qquad n:=2^{T_0},\qquad T:=T_0 .
\]
Every axis in this group has length at most $2^{T_0}$, since in the first case all axes of length at least $N^{1/8}$ were removed. Take the algebra of Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths} for $v<1800$, and that of Lemma~\ref{lem:explicit_batched_transform_word} otherwise. In both cases $\log(ef)\le256t^{.911}<.0005t$. Round $N/(Bef)$ up to a multiple $h$ of $2^{\lceil12(\log B)/326\rceil}$ for $v<1800$, or up to an integer $h$ otherwise. As $\log(N/B)\ge\delta(t-1)$, these batches fit the independent inputs with $h\ge1024$, $hBef\le1.0001N$, $hB\le2^{2t}$ and $\log h\ge.005t$.

For $308\le v<1800$ we have $T_0\ge2^{305}$ and $\sqrt{(1+T_0)/(1+t)}<.354$. Take $(w,X,A,D):=(52,16100,.246,.328)$ if $\log T_0<382$, and $(8,32000,.49,.051)$ otherwise. The linear column in the proof of Lemma~\ref{lem:explicit_polynomial_multiplication_costs} gives $\mu_L/(C\sqrt{1+T_0})<10^{-6}w$. In Lemma~\ref{lem:batched_transforms_at_moderate_lengths} we have $W_5\le X$, so the cost of this group is at most $CN(A\sqrt{\log B}+DS)$ gates, since
\[
 1.0001 X/2^{16}<A,\qquad
 1.0001(17800\cdot10^{-6}w\cdot.354+.00001)<D .
\]
If eight axes were removed their product is already $N$ and no nontrivial group remains. With one through seven removed axes use Cauchy--Schwarz on their logarithms together with the remaining log volume. With no removals the smaller log volume is at most $(\log N)/4$. Since $\sqrt y+\sqrt{1-y}$ increases through $y=1/2$, its value at $1/4$ suffices. Thus the total cost divided by $CNS$ is at most
\[
 \max\{\sqrt8\cdot.225,\sqrt{7\cdot.225^2+A^2}+D,\ A(\sqrt{3/4}+\sqrt{1/4})+2D\}<.996 .
\]

For $v\ge1800$ apply Lemma~\ref{lem:explicit_polynomial_multiplication_costs} to the smaller products. By Lemma~\ref{lem:positive_batch} at $i=5$ the cost per group is at most $CN(.885\sqrt{\log B}+.0011 S)$ since $3710000\cdot1.0001/2^{22}<.885$. Thus the total divided by $CNS$ is at most
\[
 .0022+\max\{\sqrt{.451^2+.885^2},\ .885(1+\sqrt{.012})\}<.996 .
\]
This proves the result since $1.0001\cdot.996<1$.
The field constants and all choices in existence arguments are fixed for the entire map. The sampling arguments below select finite collections of paths or translates before the circuit is used. The cost averages over addresses are independent of the input values. The model counts circuit gates and does not charge for constructing the circuit.
\end{proof}

\subsection{Small lengths and the coefficient field}
\begin{lemma}\label{lem:positive_base}
Put $t:=\lceil\log N\rceil$ and $T:=\lceil\log n\rceil$. In Theorem~\ref{thm:fourier_and_multiplication_in_positive_characteristic} the Fourier transform or its inverse costs at most $2^{10}N(1+t)(1+\log t)$ and polynomial multiplication costs at most $2^8n(1+T)(1+\log T)$.
For $\log T\le u$ with $u\ge300$, the product costs at most $15.7(1+u)n(1+T)$, or $10.3(1+u)n(1+T)$ binary linear gates when one operand is fixed. For $\log t\le345$ the transform costs at most $1.25(10.3\cdot346+4)N\log N$.
\end{lemma}
\begin{proof}
In odd characteristic the signed cyclic product of Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero} uses only roots supplied by the quotient algebra and inverses of powers of two. The recurrence in that proof is valid for every $T\ge3$ and gives at most $4T(3\log T+90)$ gates per coefficient for ordinary products. For $T<3$ use direct multiplication. Since $4(3\log T+90)\le 2^8(1+\log T)$ for $T\ge3$, both bounds are at most $2^8(1+T)(1+\log T)$.

For $u\ge300$ use $4(3u+90)\le15.7(1+u)$. For a fixed operand precompute its forward transform, leaving two transforms and fixed products at the next level. Thus the corresponding linear cost per entry satisfies $A_L(k)\le2 A_L(\lceil k/2\rceil+1)+2k+16$ for $k\ge6$ in the notation of Lemma~\ref{lem:initial_length_bounds_in_characteristic_zero}. By the same induction, using $2k+16\le2(k-3)+25$ and taking linear parts in the base cases, we get $A_L(k)\le(k-3)(2\log(k-3)+90)-25$ for $k\ge4$. Thus $4(2u+90)\le10.3(1+u)$ suffices.

For characteristic two let $A(k)$ be cost per entry modulo $X^{2\cdot3^k}+X^{3^k}+1$. Write $a:=3^{\lfloor k/2\rfloor}$, $b:=3^{\lceil k/2\rceil}$. Split each operand into $2a$ blocks of length $b$. Use a cyclic product of length $3a$ over $K[X]/(X^{2b}+X^b+1)$, padding with zeros. The root $X^{b/a}$ has order $3a$ on every component since every root of the defining polynomial has order $3b$ and the polynomial is squarefree. No block product reaches degree $2b$. Substitute $X^b$ for the block variable and fold, using $X^{3ab}=1$ modulo the target polynomial.

Multiplication by any power of $X$ takes at most $b$ additions. Shift cyclically on $3b$ positions, then fold the last third. In each class modulo $b$ only two input positions can be occupied, so at most one addition suffices. In each radix-three butterfly at most two inputs need twiddles by the radix factorization. For the three-point part put $\omega:=X^b$ and represent each class as $A+\omega B$. Form $s:=x_1+x_2$, $v:=x_0+x_2$ and $x_0+s$ with six additions per class. The other outputs are $v+\omega s$ and $v+\omega s+s$. Form their first coordinates in this order starting with $v_A+s_B$ and adding $s_A$. Form their second coordinates in reverse order starting with $v_B+s_A$ and adding $s_B$. This gives four further additions. The inverse reflects indices and needs no scalar since the length is odd. Compute only the pointwise products at indices not divisible by three. Set the other entries to zero before inversion. Indeed the omitted contribution in the block variable $Y$ has coefficients periodic with period $a$, since the root raised to $3a$ equals one. Lifting each coefficient to its unique representative of degree below $2b$ preserves periodicity. Thus the omitted polynomial is divisible by $1+Y^a+Y^{2a}$, which vanishes after the target substitution and reduction. Exactly $2a$ products remain, giving ratio $(2a)(2b)/(2ab)=2$. Each of the three transforms uses $a$ butterflies per stage at cost at most $12b$ each. Substitution and reduction take at most ten additions per entry, since at most $6ab$ terms are collected modulo $X^{3ab}-1$ before folding the last third. Thus
\[
 A(k)\le 2 A(\lceil k/2\rceil)+18(1+\lfloor k/2\rfloor)+10\qquad(k\ge4).
\]
For $k=1,2,3$ direct convolution and folding take at most $2d+3$ gates per entry at dimension $d:=2\cdot3^k$. For $k\ge2$ we get
\[
 A(k)\le(k-1)(9\log(k-1)+160)-40 .
\]
Indeed the initial bounds are $39,111$ for $k=2,3$, and the induction uses $2(\lceil k/2\rceil-1)\le k-1$ and $18(1+\lfloor k/2\rfloor)+10\le9(k-1)+40$. Choose $3^k\ge n$ minimal. Then $k-1\le T/\log3$ and $2\cdot3^k<6n$. For $k\ge2$ the cost per coefficient is at most $6T(9\log T+160)/\log3$, within $2^8(1+T)(1+\log T)$ when $\log T\ge2$. For $T<4$ direct multiplication suffices. These computations hold with indeterminate inputs.

For the sharper estimates in characteristic two choose the least $h3^k\ge n$ with $6\le h\le17$ integral and $k\ge0$. Then $h3^k\le7n/6$ for $n\ge6$ by consecutive ratios, and $k-1\le T/\log3$. Use the modulus $X^{2h3^k}+X^{h3^k}+1$ and keep $h$ fixed throughout. Leave $a$ unchanged and take $b:=h3^{\lceil k/2\rceil}$. The coefficient ring need not be reduced. In every residue field $X^h$ has order $3^{\lceil k/2\rceil+1}$, so $X^{b/a}$ has order $3a$ there. Thus its nontrivial powers differ from one by units in the coefficient ring, and the geometric sums and inverse formula hold. All shift, fold, butterfly and periodicity calculations are unchanged.

Precomputing the forward transform of a fixed operand leaves two transforms, with fixed products at every smaller length. Thus the arithmetic and fixed linear costs per entry satisfy, for $k\ge2$,
\[
 A_h(k)\le 2 A_h(\lceil k/2\rceil)+2c(1+\lfloor k/2\rfloor)+10
\]
with $(c,D)=(9,500)$ and $(6,284)$ respectively. Indeed already at $k=2$ we have $a=3$. At $k=1$ direct convolution and folding at dimension $d=6h\le102$ take at most $2d+3\le207$ arithmetic gates or $d+3\le105$ linear gates per entry. For the latter use one binary linear form at a time to accumulate each fixed convolution coefficient. Thus at $k=2$ we have $A_h(2)\le D-40$, by $2\cdot207+46=460$ and $2\cdot105+34=244$. For $k\ge2$ we get $A_h(k)\le(k-1)(c\log(k-1)+D)-40$ by induction since $2c(1+\lfloor k/2\rfloor)+10\le c(k-1)+40$. For $n<6$ or $k<2$ use direct multiplication since $n\le51$. For $k\ge2$ the bounds follow from
\[
 \frac{7(9u+500)}{3\log3}\le15.7(1+u),\qquad
 \frac{7(6u+284)}{3\log3}\le10.3(1+u)\qquad(u\ge300).
\]

For the Fourier bound use the chirp formula in Theorem~\ref{thm:fourier_and_multiplication_in_positive_characteristic} with one fixed product of length $a$ and at most $4a$ extra gates per fiber. Take linear parts as in Lemma~\ref{lem:upper_grid}. Since $\sum_a(1+\lceil\log a\rceil)\le3\log N$ over the nontrivial axes, and each axis costs at most $2^8(1+\lceil\log a\rceil)(1+\log t)+4$ per entry, summing gives the bound. For $\log t\le345$ substitute $10.3\cdot346$ for $2^8(1+\log t)$. On axes with $a\ge256$ use $1+\lceil\log a\rceil\le1.25\log a$. For $2\le a<256$ use the Fourier matrix directly at cost at most $256$ per entry, including inverse scaling. Summing gives the last assertion.
\end{proof}

\begin{lemma}\label{lem:primes_with_smooth_predecessors}
For $u:=\log x\ge309$ the sum of binary logarithms of odd primes $l\le x$ for which $l-1$ has no prime divisor above $x^{.911}$ exceeds $.0652x$.
\end{lemma}
\begin{proof}
Put $L:=\ln x$, $X:=x^{.089}$. Each omitted odd prime has the form $kq+1$ with $q>x^{.911}$ prime and $k\le X$ even. For each such $k$ use the sieve of Lemma~\ref{lem:bounds_for_primes_and_prime_pairs} with
\[
 z:=x^{.48}/\sqrt k,\qquad
 D(k):=\prod_{\ell\mid k,\ \ell>2}(1+1/(\ell-2)),
 \qquad C_\infty:=\prod_{\ell>2}(1+1/(\ell(\ell-2))).
\]
Here $\ell$ runs over primes. Both $q$ and $kq+1$ exceed $z$. In the notation of that proof we have
\[
 G\ge G_0/D(k)\ge C_\infty(\ln z-.65)^2/(8D(k)).
\]
Indeed deleting one prime at a time gives the first comparison as there. For the second inequality use the odd squarefree weights $c(d):=\prod_{\ell\mid d}1/(\ell(\ell-2))$. The local identity
$(1+c(\ell))(1-1/\ell)^{-2}-1=2/(\ell-2)$
gives
\[
 G_0\ge\sum_d c(d)\sum_{ab\le z/d,\ 2\nmid ab}1/(ab)
 \ge\sum_d c(d)\max(0,\ln z-\ln d)^2/8 .
\]
The first inequality groups triples by the radical of $dab$. The second integrates the unrestricted harmonic sum twice and removes powers of two by two geometric series. Apply convexity since the mean of $\ln d$ under weights $c(d)/C_\infty$ is $\sum_{\ell>2}\ln\ell/(\ell-1)^2<.65$. Indeed sum through $11$ and then bound the odd tail at $2j+1$ for $j\ge6$ by integrating $\ln(2t+1)/(4t^2)$ from $5$ to infinity. Since $\ln(2t+1)\le\ln(11t/5)$ there, the resulting bound is
\[
 \frac{\ln3}4+\frac{\ln5}{16}+\frac{\ln7}{36}+\frac{\ln11}{100}
 +\frac{1+\ln11}{20}<.65 .
\]

For fixed $k$ the main term is $x/(2kG)$. Put $A:=.48L-.65$ and $F(t):=(A-(\ln t)/2)^{-2}$ for $1\le t\le X$. Then $F$ increases, $F(t)/t$ decreases and $F(X)/F(1)<1.23$. We claim
\[
 \sum_{j\le X/(2d)} F(2dj)/j\le\int_1^X F(t)\frac{dt}t
\]
for each odd $d$. If $d\ge3$ and $2d\le X$, bound the first term by the integral through $2d$ using $\ln6>1.23$, and the others by monotonicity. For $d=1$ the excess of the first eight terms over the integral from $2$ to $16$ is at most
\[
 F(16)(\sum_{j=1}^8 1/j-\ln 8)<.64F(16)<(\ln2)F(1)
\]
since $F(16)/F(1)<1.03$. Here integrate on $[2j,2j+2]$ using $F(2j)$ for $1\le j<8$. The remaining terms are covered by the integral from $16$ to $X$. Expanding $D(k)=\sum_{d\mid k}dc(d)$ on odd squarefree divisors and writing $k=2dj$, the main terms times $u/x$ sum to at most
\[
 2u\int_1^X F(t)\frac{dt}t
 =\frac{2u\ln X}{A(A-(\ln X)/2)}<1.24497 .
\]
For the last bound use $u\ge309$ after dividing by $L^2$.

Retain the sieve weights in the counting error, writing $\nu(d):=dg(d)$ for squarefree $d$. Since $\nu(\operatorname{lcm}(d,e))\le\nu(d)\nu(e)$, the error is at most the square of
\[
 \sum_{d\in\mathcal D}|\lambda_d|\nu(d)
 =G^{-1}\sum_{m\in\mathcal D} h(m)\prod_{\ell\mid m}(1+\ell)
 \le 6.4 G^{-1}z(1+\tfrac14\ln z).
\]
The equality follows by inserting the inversion formula of Lemma~\ref{lem:bounds_for_primes_and_prime_pairs} and grouping by $m=db$ since $\nu(d)/g(d)=d$. For the inequality use $h(\ell)(1+\ell)\le2(1+3/(\ell-2))$. Expand the product of the second factors over divisors $a$ of $m$. Summing $2^{\omega(m/a)}$ over the remaining odd squarefree parts gives at most $(z/a)(1+\tfrac14\ln z)$ by the odd factor count of that lemma. The constant follows from
\[
 \prod_{\ell>2}(1+6/(\ell(\ell-2)))<6.4,\qquad
 \prod_{\ell>2}(1+(D(\ell)^2-1)/\ell)<2.8,\qquad C_\infty>1.5 .
\]
Multiply through $43$ and for the first two products allow the factors $\exp(6/86),\exp(3/86)$, respectively, using $\sum_{j\ge23}1/((2j-1)(2j-3))=1/86$.

Expanding the second product gives $\sum_{k\le X,\ 2\mid k}D(k)^2/k\le2.8(1+\ln X)/2$. Thus the errors times $u/x$ sum to at most
\[
 \frac{6.4^2\cdot2.8u(1+.12L)^2(1+.089L)2^{-.04u}}
 {2(1.5(.4355L-.65)^2/8)^2}<.01864 .
\]
Use $u=309$ after dividing numerator and denominator by $L^4$, since the resulting ratio decreases. By the factorial estimate of Lemma~\ref{lem:short_prime_interval} the total odd prime log weight exceeds $1.329x-15\log(2+x)-\sqrt x\log x-1>1.3289x$. Subtracting the two bounds proves the claim.
\end{proof}

\begin{lemma}\label{lem:positive_parameters}
Let $T:=\lceil\log n\rceil$, $v:=\log T\ge305$ and $S:=\sqrt{1+T}$. In this lemma put $B:=16T$ and $H:=2^{60}T$. There are odd primes at most $B$, distinct from $p$ and above $2^{20}$, of product greater than $2^{1.04T}$. There is a simple extension $E/K$ of degree $e$ containing roots of these orders, all orders through $4096v$ prime to $p$, and all powers through $2^{42}T$ of $2,3,5$ prime to $p$. For $p=2$ it contains $\mathbf F_{64}$. For odd $p$ it may also contain a primitive root of twice the largest two-part of the cyclic axes in the given group. For packing one can choose a prefix of the primes with product $N$ and an integer $r$ satisfying
\[
 2n\le erN\le2.001n,\qquad 2H\le r\le3BH,\qquad
 T':=\lceil\log(6er)\rceil\le21T^{.911}.
\]
One may choose $\alpha\in E^\times$ with $E=K(\xi)$ for $\xi:=\alpha^N$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:primes_with_smooth_predecessors} with $x=B$. Since $16\cdot.0652=1.0432$, deleting $p$ and primes at most $2^{20}$ leaves more than $1.04T$, as the deleted log mass is at most $3\cdot 2^{20}+\log B$. List the remaining primes in increasing order. Their predecessor least common multiple has log at most $1.62B^{.911}+\sqrt B\log B$. Indeed all prime factors are at most $B^{.911}$, so the first powers use the upper bound in the proof of Lemma~\ref{lem:short_prime_interval}, and all higher powers come from primes at most $\sqrt B$.

Adjoin a primitive root of the combined order. Over the prime field the degree for the listed primes divides the predecessor least common multiple by Fermat's theorem. For further orders take the product through $4096v$ and one largest power for each of $2,3,5$, always omitting multiples of $p$. This bounds the additional degree before the optional doubling. The order $63$ supplies $\mathbf F_{64}$ when required. The optional extension has degree at most two since $K$ already contains the preceding root. If $K$ is finite enlarge the resulting field by a further degree $4T$ so $|E|\ge2^{4T}$. The extension is simple and separable in all cases. We have
\[
 \log e\le1.62B^{.911}+\sqrt B\log B+2^{12}(1+v)^2,
\]
as the extra log cost is at most $4096v\log(4096v)+3(42+v)+1+\log(4T)$. Take the longest prefix with $eN\le n/H$. The next prime gives $eN>n/(BH)$. Put $r:=\lceil2n/(eN)\rceil$. These choices give the claims since $1.62\cdot16^{.911}<20.26$ and
$8\cdot2^{v/2}(v+6)+2^{12}(1+v)^2+2v+75<.7\cdot2^{.911v}$ for $v\ge305$.

For finite $K$ take $\alpha$ generating $E^\times$. The order of $\alpha^N$ is at least $(|E|-1)/N>|E|^{1/2}$, excluding every proper subfield. For infinite $K$ take a generator $\beta$ of $E/K$ and set $\alpha:=\beta+c$ for $c\in K$. For each pair of distinct conjugates $\beta_1,\beta_2$, the polynomial $(\beta_1+c)^N-(\beta_2+c)^N$ is nonzero since $p\nmid N$. Avoid its roots for every pair and avoid $\alpha=0$, giving $e$ distinct conjugates of $\alpha^N$.
\end{proof}

\subsection{Shortening on pairs of fibers}
\begin{lemma}\label{lem:positive_pair}
Let $E$ be as in Lemma~\ref{lem:positive_parameters} and $V_a(q)$ a Fourier matrix over $E$ with primitive root $q$, $2\le a\le 2^T$ and $\eta^a=(-1)^{a-1}$ for some $\eta\in E$. Work in a product of extension fields of $E$ with a componentwise primitive $b$-th root, $a\le b<3a$ prime to $p$. A pair of fibers can be transformed in three successive additions. Each addition uses $2b$ registers and restores all temporary registers by its end. It uses four Fourier layers, each on two length-$b$ arrays, and at most $2+2\lceil(b-a)/a\rceil$ layers of disjoint unit shears, up to monomial maps.
\end{lemma}
\begin{proof}
The block identity of Lemma~\ref{lem:upper_lift} gives $\operatorname{diag}(V_a(q),V_a(q)^{-1})$ up to monomial maps in three additions between the two fibers, using $V_a(q)$ or its inverse. A scaled reflection converts the inverse into the forward transform. Put $d_j:=\eta^j q^{\binom j2}$. This sequence is periodic modulo $a$ and $d_{i+j}=d_i d_j q^{ij}$. Thus, up to diagonal maps, we need only add a Toeplitz matrix with entries $d_{i-j}$ or $1/d_{i-j}$, by expanding $d_{i-j}$.

Extend this periodic Toeplitz matrix to side $b$. Complete source and destination to that length by arbitrary spare registers. Before the addition subtract each spare source from its original position modulo $a$ and add each original destination to all its spare copies. Undo these shears after the addition. Indeed the source column sums in each residue class now equal the true inputs. Every output change is repeated in its entire class, so all spare destinations are restored. The two preparations run in parallel in $\lceil(b-a)/a\rceil$ layers, as do their inverses.

Write the extended Toeplitz matrix as $L_1+D L_2 D^{-1}$ for circulants $L_1,L_2$ and $D_{jj}=s^j$. Choose $s\in E^\times$ with $s^b\ne1$, possible since $E$ contains roots of the full product of primes in Lemma~\ref{lem:positive_parameters}. For each displacement $1\le i<b$, the two coefficients of the circulants solve the equations with rows $(1,s^i),(1,s^{i-b})$ for the entries at differences $i,i-b$. At zero only one equation is needed. Vary the split of the zero displacement to make both circulants invertible. Indeed each determinant has degree $b$ in this split, with nonzero leading coefficient, and $|E|>2b$ by the same prime product. To add either circulant, transform both arrays, add the source scaled by the diagonal of the circulant in that basis, and apply both inverses. Every diagonal entry is a unit on all field components, so the additions are diagonal conjugates of disjoint unit shears. This proves the layer counts.

For later use, if a distinguished fiber occurs twice, two transforms give one up to monomial maps between and around them. Indeed with $D_0:=\operatorname{diag}(d_j)$ the entries of $D_0 V_a(q) D_0 V_a(q) D_0$ are $q^{-ij}\sum_k d_k$ by translating by $i+j$. The sum is nonzero by invertibility. Take $\eta=1$ for odd $a$, and a primitive root of twice its two-part for even $a$.
\end{proof}

\begin{lemma}\label{lem:positive_lengths}
Under Lemma~\ref{lem:positive_parameters}, for $w:=\log a>80$ a regular lift can use $a\le b\le1.003a$ with an even number of pairwise coprime factors, each at least $1024$. For $w>2^{24}$ we can require $b/a\le1+2^{-15}$. In an outer lift with $a\le2^T$ these factors are at most $2^{36}T$. In an inner lift with $w\le38+v$ they are at most $2^{36}w$. All required roots including those for the doubling in Lemma~\ref{lem:positive_pair} on these factors are available from Lemma~\ref{lem:positive_parameters}. If a factor exceeds $2^{80}$ and $v\ge1800$, the factors of size at most $2^{50}$ have total log greater than $2^{48}$.

For $w>4096$ and $J=256$ or $16384$, one can instead take the product $n'$ of the factors in the same bounds with $a\le Jn'\le1.003a$ and $Jn'/a\le1+2^{-15}$ when $w>2^{24}$. Here the root and factor assertions refer to $n'$.

For $8192<w\le38+v$ and $J=256$ we can alternatively require $a\le Jn'\le (1+2^{-15})a$ and every factor in $[2^{18},2^{52}w]$, with the same coprimality, parity and root conditions.

For $v>2^{24}$ and $w>2^{32}$ the variant with target $a/J$ also works with $J:=2^{20}$ and ratio at most $1+2^{-24}$, retaining the outer and inner factor bounds.
\end{lemma}
\begin{proof}
Use parameters $(m,j,P):=(36,11,8192)$ for $w\le2^{24}$ and $(42,18,2^{20})$ otherwise. Use the increasing list of primes in Lemma~\ref{lem:positive_parameters} for the outer lift. For the inner lift use primes in $(P,1024w]$ excluding $p$, in increasing order. Their total log is at least $512w-3P-\log(1024w)>w+1$ by Lemma~\ref{lem:bounds_for_primes_and_prime_pairs}. Take the longest prefix of product below $a/2^m$. If its size is odd append $l^3$ with $l:=11$ or $l:=13$ if $p=11$. Dividing $a$ by this product leaves $2^{m-12}<R_0\le2^m s$ by the next prime $s$.

Take $c:=\ell$ and choose $i$ with $2^j\le y:=R_0/c^i<2^jc$. Among the first three odd integers at least $y$ choose $d$ coprime to $pc$ and to $l$ if used. Besides two, $pc$ has just one prime divisor, excluding at most one of the three, and $l$ excludes at most one. Then $d<y+6<P$ and $d/y<1+6/2^j$. Both $c^i$ and $d$ are above $1024$, and $c^i\le2^{m-j}s$. Completing the product with these two factors proves the ratio and size bounds since $m-j\le25$ and $s\le1024w$ or $s\le16T$, respectively. The extra orders satisfy $d<3\cdot 2^{18}+6\le4096v$ and in the inner case $1024w\le4096v$.

If a factor exceeds $2^{80}$ then $s>2^{54}$. The prefix therefore includes all primes in $(2^{20},2^{50}]$ other than $p$, since in the outer case $(16T)^{.911}>2^{50}$ for $v\ge1800$. Their total log exceeds $2^{49}-3\cdot 2^{20}-50>2^{48}$ by Lemma~\ref{lem:bounds_for_primes_and_prime_pairs}.

For the variant simply use the target $a/J$ in place of $a$ in the prefix comparison and the numerator defining $R_0$. Keep $w$ and the two choices of parameters unchanged. The target need not be integral and still exceeds $2^m$. Thus the same bounds on $R_0$, the factors and the ratio apply.

For the last assertion use the inner list, target $a/J$ and $(m,j,P)=(60,18,2^{20})$. Again $512w-3P-\log(1024w)>w+1$. If the prefix has odd size append $5^8$ or, when $p=5$, append $7^7$. These powers lie between $2^{18}$ and $2^{20}$ and are coprime to $p\ell$. Thus $2^{40}<R_0\le2^{60}s$. Choose $d$ as before, avoiding the additional prime when used. Then $c^i>2^{18}$ and $c^i\le2^{42}s\le2^{52}w$. These orders and the optional doubling are available since $2^{53}w\le2^{42}T$, the other factors are at most $4096v$ and all are odd except possibly $c^i$.

For $J=2^{20}$ take $(m,j,P)=(52,27,2^{29})$, omitting primes at most $P$ also in the outer list. Its remaining log weight exceeds $1.04T$ since at most $3P$ is lost. For the inner list $512w-3P-\log(1024w)>w+1$. The target exceeds $2^{52}$ and the proof again gives $2^{40}<R_0\le2^{52}s$. Thus $c^i>2^{13}/3>1024$, $m-j=25$, $d<3\cdot2^{27}+6<P<4096v$ and $6/2^{27}<2^{-24}$. If $s>2^{54}$ the primes in $(P,2^{50}]$ other than $p$ still have total log above $2^{49}-3P-50>2^{48}$.
\end{proof}

\begin{lemma}\label{lem:tensor_shears_by_fourier_layers}
Use the field $E$ of Lemma~\ref{lem:positive_parameters} and a product of extension fields of $E$ with a componentwise primitive $\ell$-th root. A layer of direct sums of $U^{\otimes j}$ as in Lemma~\ref{lem:upper_shear} uses, up to monomial maps, at most $d$ Fourier layers on powers of the length-$\ell$ transform and one ordinary disjoint shear layer. On a $j$-bit block the sum of the log sizes of the Fourier blocks along any route is at most $qj$, with
\[
 (d,q):=(12,10)\quad(p=2),\qquad (d,q):=(3,3)\quad(p\ne2).
\]
\end{lemma}
\begin{proof}
For odd $p$ let $D_2$ denote the two-point transform. The matrix
$D_2\operatorname{diag}(a,1)D_2\operatorname{diag}(1,(a+1)/(a-1))D_2$
is lower triangular with nonzero subdiagonal if $a\ne0,\pm1$ and $a^2\ne-1$. The field $E$ permits such a choice. Rescale and tensor the three factors.

Suppose $p=2$. For $w\in\mathbf F_8\setminus\{0,1\}$ take the circulant $C_w$ with first column $(1,w,w^2)^{\mathsf T}$. It is invertible since $1+wz+w^2z^2$ is nonzero at every cube root $z$ by $w^3\ne1$. Choose two distinct such values $u,v$. Let $D$ scale the columns of $C_v$ so its first row becomes that of $C_u$. After dividing each column of each circulant by its first entry, its second row takes value $w$ except at a single position where it is $w^{-2}$. Its third row takes value $w^{-1}$ except at a single position where it is $w^2$. Each exceptional position is independent of $w$. In either row the two values for $v$ are therefore an affine function of the corresponding two values for $u$, of nonzero slope and nonzero intercept. Indeed the ratios of exceptional to ordinary entries are $w^{-3}$ and $w^3$, respectively, and cubing permutes $\mathbf F_8^\times$.

Consequently $C_v D C_u^{-1}$ has nonzero diagonal and nonzero entries below the first diagonal entry in column one, with all other entries zero. Each circulant costs two Fourier layers. By diagonal changes and transposition we may add one entry to two others or two entries to one in four layers. On four entries first add $x_2+x_4$ to $x_1$, then $x_4$ to both $x_2,x_3$, then the current $x_3+x_4$ to $x_1$. This gives $U^{\otimes2}$ in twelve layers. Tensor as in Lemma~\ref{lem:upper_shear}, using one ordinary layer for any leftover bit. Each Fourier layer on that block has log size at most $(j/2)\log 3$, giving the claim.
\end{proof}

\subsection{Synchronizing the shortened transforms}
\begin{lemma}\label{lem:paired_fiber_addition_rounds}
Consider $h\ge1024$ fibers of length $a\ge1024$ as in Lemma~\ref{lem:positive_pair}. They can be transformed on their own registers by $3\lceil h/2\rceil$ additions as in that lemma. For $b<\ell a$ these fit in $3\ell+1$ rounds. For $a\le b\le1.003a$ they fit in six rounds, in which the fractions of active registers, including temporary registers, are bounded successively by
\[
 1,\quad1,\quad1,\quad .009+4\cdot2.006/1024,\quad2.006/1024,\quad2.006/1024.
\]
\end{lemma}
\begin{proof}
Use $g:=\lfloor h/2\rfloor$ disjoint pairs. If $h$ is odd pair the remaining fiber with a distinguished fiber from the first pair, after the first pair finishes. Lemma~\ref{lem:positive_pair} handles the repeated fiber. At most $c:=\lfloor ha/(2b)\rfloor$ additions may run at once, using unused registers as temporary storage. They are restored at the end of each round. Thus each pair needs three distinct rounds in increasing order.

For $b<\ell a$, reserve one place in each round. In those places schedule the first pair in rounds one to three and the extra pair, if needed, in rounds four to six. Distribute the other $g-1$ pairs by listing each three times consecutively and assigning the list cyclically to $3\ell+1$ rounds. Sort each pair's three assigned rounds chronologically. This fits since
$3(g-1)\le(3\ell+1)(h/(2\ell)-2)\le(3\ell+1)(c-1)$.

For the regular lift, in each of the first three rounds omit $g-c$ pairs, choosing the omitted sets disjoint and avoiding the first pair. Indeed $3(g-c)\le g-1$ since $c\ge h/2.006-1$. In the fourth round finish the omitted pairs and start the extra pair if present. This uses a fraction at most
\[
 (3(g-c)+1)2b/(ha)\le3(b/a-1)+4\cdot2.006/h.
\]
Only the extra pair needs the last two rounds.
\end{proof}

\begin{lemma}\label{lem:regular_lift_cost_recurrence}
Consider a tensor of axes of lengths $a\ge1024$ as in Lemma~\ref{lem:positive_pair}. Use the regular lifts of Lemma~\ref{lem:positive_lengths}, and as terminal lifts take the least $\ell$-powers $b\ge a$. Assume the required roots and compatible radix decompositions into at most $r_0$ slots as in Lemma~\ref{lem:explicit_batched_transform_word}. Suppose the number of axes is even or there are at least $1024$ identity fibers. Up to monomials, there is a common schedule on the given registers of at most
\[
 D=2(3\ell+1)(4r_0+2\ell d)
\]
Fourier slots for terminal lifts, using $d,q$ from Lemma~\ref{lem:tensor_shears_by_fourier_layers}. Writing $M$ for the sum of the axis logarithms, there are common positive weights $u_j$ on the slots with
\[
 \sum_j u_j\le R^2,\qquad \sum_j\E[m_j]/u_j\le M,
\]
where $m_j$ is the log size on a uniform register and $R=\sqrt{AD}$, with $A:=84$ for $p=2$ or $34$ otherwise. For $r_0=53$ in characteristic two or $82$ otherwise we can take
\[
 D_0:=5680,\qquad R_0:=691\ (p=2),\quad R_0:=403\ (p\ne2).
\]
With these terminal bounds, allowing $k$ successive regular lifts before termination on each branch, we can take
\[
 D_k:=48D_{k-1}+6300,\qquad R_k:=18.21R_{k-1}+\begin{cases}715&p=2,\\410&p\ne2.\end{cases}
\]
\end{lemma}
\begin{proof}
We use the weighted form of Lemma~\ref{lem:word_width}. With weights of sum at most $U$ and weighted width at most $VM$, the coefficient bounding $\sum_j\E[\sqrt{m_j}]/\sqrt M$ is $\sqrt{UV}$, and multiplying weights by $V$ gives the normalization in the statement. Common weights work under synchronized tensor products and direct sums, adding the reference logarithms in a tensor product and averaging by volume in a direct sum. A schedule of coefficient $R$ used with reference width at most $cM$ thus has coefficient $\sqrt c R$ relative to $M$. For successive schedules with normalized coefficients $R_i$ and the same reference $M$, multiply their normalized weights by $(\sum_jR_j)/R_i$ to obtain coefficient $\sum_iR_i$. If the reference widths sum to at most $M$, concatenate normalized weights without a change, giving $\sqrt{\sum_iR_i^2}$. We omit vacuous schedules and pad active ones by identities.

Pair the axes, using the identity index if needed, and handle the two positions successively, in parallel across pairs. Synchronize Fourier calls and shear slots separately. Keep the latter as direct sums of $U^{\otimes j}$ until all tensoring is complete, then use Lemma~\ref{lem:tensor_shears_by_fourier_layers}. All $d$ expanded slots from one shear slot have the same weight. Thus we may charge $qj$ before expansion, since exponents add upon tensoring. For a singleton position in a pair whose partner is inactive we still have at least $1024$ identity fibers.

For terminal lifts Lemma~\ref{lem:paired_fiber_addition_rounds} gives $3\ell+1$ rounds per position, each with four Fourier calls on $2b$ registers and at most $2\ell$ shear slots. In one addition, the two circulants each use a shear on at most $2b$ registers and preparation and restoration together use $8(b-a)$ register incidences. Since $3\lceil h/2\rceil/h\le1.502$ for $h\ge1024$ fibers, at $y:=\log a\ge10$ the mean total charge divided by $y$ on that axis is at most
\[
 1.502(8\ell(1+(\log\ell)/y)+q(4\ell+8(\ell-1))/y)\le A.
\]
Unit weights before normalization give the first bound.

The given terminal counts give $D\le5680$ and $\sqrt{AD}\le691$ or $403$, respectively.

For regular lifts use six rounds per position by Lemma~\ref{lem:paired_fiber_addition_rounds}, each with four child calls and four shear slots. Use the Chinese remainder permutation and its dual on each child, giving an even number of axes. Append a terminal schedule for all axes stopping early. The shear slots have squared coefficient at most
\[
 48d\cdot1.502q(4\cdot1.003+8\cdot.003)/80
\]
by the same charge estimate, giving coefficient below $21$ for $p=2$ and $6$ otherwise. In one position of active axes with total logarithm $M'$ the mean child log volume in a call of a round with active fraction bound $\gamma$ is at most $\gamma(1+\log(1.003)/80)M'$. Indeed we tensor the active arrays and average by volume. Using the common child weights for this call, then combining the two positions by the disjoint reference widths, the multiplier of $R_{k-1}$ is at most
\[
 4\sqrt{2(1+\log(1.003)/80)}
 (3+\sqrt{.009+4\cdot2.006/1024}+2\sqrt{2.006/1024})<18.21.
\]
Adding the shear and early terminal schedules proves the recurrences.
\end{proof}

\begin{lemma}\label{lem:common_schedule_with_reserved_axes}
Use the normalized schedules of Lemma~\ref{lem:regular_lift_cost_recurrence}, allowing a designated multiplier $s_j>0$ at each slot by replacing $m_j$ there with $s_j^2m_j$. Consider $s$ axes with log lengths above $Y$ where $Y\in\{4096,2^{24}\}$. For $0<s<2^{20}$ require at least $2^{20s+60}$ identity fibers. Take lifts $b$ as in Lemma~\ref{lem:positive_pair}, with $b/a\le1+\epsilon$, using $\epsilon:=.003$ for $Y=4096$ and $\epsilon:=2^{-15}$ otherwise. Suppose each length-$b$ call on its own registers admits a common schedule with $D$ slots, coefficient $R$ and reference width $\log b$. Use multiplier $\alpha$ on shear expansions in the lift. Then the axes can be transformed with a common schedule of at most
\[
 4(16D+16d)\ \text{slots},\qquad
 GR+24\alpha\ \text{as coefficient},\qquad
 G:=\begin{cases}13.25&Y=4096,\\12.06&Y=2^{24}.\end{cases}
\]
\end{lemma}
\begin{proof}
All the weight rules of Lemma~\ref{lem:regular_lift_cost_recurrence} still hold since the designated multiplier of a slot is common to all synchronized calls. The coefficient now bounds $\sum_j s_j\E[\sqrt{m_j}]$ divided by the square root of the reference width.

Write $M$ for the sum of the log lengths of the large axes. Following Lemma~\ref{lem:word_independent}, when $s\ge2^{20}$ reserve the $\lceil(20s+60)/Y\rceil$ shortest of these axes. Their combined log length is at least $20s+60$ and at most $\delta M$, where
\[
 \delta:=(20+60/2^{20})/Y+2^{-20},
\]
by their average. First process all other large axes using the reserved indices as copies. Then reverse the roles, since the remaining log length is also at least $20s+60$. For $0<s<2^{20}$ use the assumed copies and omit the second part.

In either part, for $s'$ active axes make disjoint sets of $2^{20s'}$ copies and use one further set of the same size for any remainder, overlapping as needed. Process the disjoint sets together and the further set separately. On the intersection insert the tensor of the diagonal maps of Lemma~\ref{lem:positive_pair} between applications, with the corresponding endpoint monomials, so that the two transforms there give one. The further set uses at most a $2^{-60}$ fraction. Thus for the four computations the respective average reference widths are at most $c_j M$, with
\[
 (c_1,c_2,c_3,c_4):=(1,2^{-60},\delta,2^{-60}\delta),
 \qquad H:=\sum_j\sqrt{c_j}=(1+\sqrt\delta)(1+2^{-30}).
\]

Inside a set, split the copy index into $s'$ independent indices of size $2^{20}$ and tensor the schedules on the corresponding axes. Lemma~\ref{lem:paired_fiber_addition_rounds} needs just four rounds on each, as the copy count is even. The last round uses at most a fraction $\gamma:=3\epsilon+4\cdot2.006/2^{20}$. Each round uses four length-$b$ calls and four shear slots. Use the assumed common schedules independently within the active arrays.

As in Lemma~\ref{lem:regular_lift_cost_recurrence} the shear coefficient is at most $21\alpha$ per computation, and the child multiplier is at most $4(3+\sqrt\gamma)\sqrt{1+\log(1.003)/80}$. There is only one position for each axis. Combining the computations using the bounds $c_j M$ gives the stated coefficient since
\[
 21H<24,\qquad 4H(3+\sqrt\gamma)\sqrt{1+\log(1.003)/80}<G.
\]
\end{proof}

\begin{lemma}\label{lem:two_fiber_block_transform}
Use $a,q,\eta,E$ as in Lemma~\ref{lem:positive_pair}. Suppose
\[
 b=J n,\qquad J\ge2,\quad 0\le b-a<n,\qquad p\nmid n,
\]
with $J,n$ integral. Assume a componentwise primitive $n$-th root is available.
On $2b$ registers two fibers of length $a$ can be transformed with the remaining registers restored, using up to monomial maps
\begin{itemize}
 \item eight layers of length-$n$ transforms on all $2b$ registers,
 \item four more such layers each on at most $4n$ registers,
 \item at most $6J+6$ layers of disjoint unit shears.
\end{itemize}
No root of order $b$ is needed.
\end{lemma}
\begin{proof}
Use the periodic sequence $d_j$ of Lemma~\ref{lem:positive_pair} and let $T$ be the circulant with entries $d_{i-j}$. Since $d_{i-j}=d_i d_{-j}q^{-ij}$, this is $V_a(q)$ up to monomial maps. It is invertible and its inverse is also a circulant, since it commutes with cyclic shift. We have
\[
 \begin{pmatrix} I&T\\0&I\end{pmatrix}
 \begin{pmatrix} I&0\\-T^{-1}&I\end{pmatrix}
 \begin{pmatrix} I&T\\0&I\end{pmatrix}
 =
 \begin{pmatrix} 0&T\\-T^{-1}&0\end{pmatrix}.
\]
Both nonzero blocks are the desired transform up to monomial maps. Apply these maps at the two outer ends only.

Extend each of the three additions to length $b$ by periodic repetition as in Lemma~\ref{lem:positive_pair}. In each array the spare positions $a,\ldots,b-1$ pair with positions $0,\ldots,b-a-1$. Thus the preparation and its inverse each take a single layer of disjoint shears, and touch only the first and last of $J$ consecutive blocks of size $n$. Because each addition restores the spare positions, the same ones may serve in all three.

In the extended matrix of each addition every $n$ by $n$ block is Toeplitz. Fix one $s\in E^\times$ with $s^n\ne1$ and $D:=\operatorname{diag}(s^j)_{0\le j<n}$ throughout all additions. Such a choice is possible since $|E|>2b$. Decompose each block as $L_1+D L_2D^{-1}$ with both circulants invertible by the displacement equations in Lemma~\ref{lem:positive_pair} at length $n$. The zero displacement can be chosen separately in each block. This splits the addition into two commuting additions with the same source and destination.

Write $F$ for the length-$n$ transform. For the first type change every block of both arrays by $F$ and for the second by $F D^{-1}$, undoing the respective changes afterwards. In either basis the corresponding addition is a $J$ by $J$ matrix added from the source to the destination separately at each frequency. The entries are units, being eigenvalues of invertible circulants on each component. Split this matrix according to the difference of the two block numbers modulo $J$. Each part needs only one layer of disjoint unit shears up to diagonal maps, giving $6J$ shear slots in total besides the preparations and their inverses.

Use the two types in order $1,2$ in the first and third additions and in order $2,1$ in the middle one. At each of the two junctions the outgoing inverse basis change and incoming basis change cancel on every block except the first and last in each array. Indeed the intervening restoration and preparation act only on these exceptional blocks. Keep both changes on those blocks. Of the original twelve transform layers this leaves eight full layers and the four indicated partial layers.
\end{proof}

\begin{lemma}\label{lem:common_schedule_for_block_lifts}
Use the hypotheses on $s$ axes, identity fibers, multipliers and common weights of Lemma~\ref{lem:common_schedule_with_reserved_axes}. For each axis $a$ take the lengths of Lemma~\ref{lem:two_fiber_block_transform} with $b/a\le1+2^{-15}$ and $\log a>Y$, allowing also $Y=1800$ and $Y=8192$ with the same copy condition, or $Y=2^{32}$ with copy condition $2^{24s+60}$ when $0<s<2^{20}$ and stronger ratio $b/a\le1+2^{-24}$, and assume common schedules of $D$ slots and coefficient $R$ at the lengths $n$, relative to $\log n$. Use the following parameters.
\[
 \begin{array}{c|rrrrr}
 Y&J&t&G&P\ (\ell=2)&P\ (\ell=3)\\ \hline
 1800&256&16&9.22&440&440\\
 8192&256&16&8.792&54&197\\
 2^{24}&16384&20&8.103&73&265\\
 2^{32}&2^{20}&24&8.017&1060&1060
 \end{array}
\]
There is a common schedule on the given registers with at most
\[
 96D+8(6J+6)d\quad\text{slots and coefficient}\quad GR+P\alpha
\]
relative to the sum of the axis logarithms.
\end{lemma}
\begin{proof}
Use $h:=2^t$ copies per active axis in the construction of Lemma~\ref{lem:common_schedule_with_reserved_axes}. For $s\ge2^{20}$ reserve the $\lceil(ts+60)/Y\rceil$ shortest axes and process the two sets successively as there. The fraction of total log width reserved is at most $\delta:=(t+60/2^{20})/Y+2^{-20}$. Both parts supply at least $ts+60$ bits of copies for the other. For smaller positive $s$ use the assumed identity fibers. The disjoint sets and the extra overlapping set have size $h^{s'}$ per set for $s'$ active axes, using the same monomial correction on repeated fibers. Thus for the four computations the sum of square roots of the relative reference bounds is at most
\[
 H:=(1+\sqrt\delta)(1+2^{-30}).
\]

Within each set split the copy index and pair the $h$ fibers at each axis. Run all three additions of Lemma~\ref{lem:two_fiber_block_transform} on $\lfloor ha/(2b)\rfloor$ pairs simultaneously, then run them on the remaining pairs. This fits since in the second batch the fraction of registers needed including temporary space is at most
\[
 (h/2-ha/(2b)+1)2b/(ha)
 \le\epsilon+2.006/h=:\gamma<1 .
\]
Here $\epsilon:=2^{-24}$ at $Y=2^{32}$ and $\epsilon:=2^{-15}$ otherwise. Temporaries are borrowed from the other batch and returned before switching. Across the axes use the tensor of these schedules.

For one batch with fraction bound $\sigma=1$ or $\gamma$, a full transform layer has mean reference log width at most $\sigma$ times that of the active axes since $\log n\le\log a$. A partial layer uses at most $2/J$ of this bound. Each shear slot before expansion contributes at most one active bit per participating axis, of mean at most $\sigma$. The number of active axes is at most their reference log width divided by $Y$. Therefore after Lemma~\ref{lem:tensor_shears_by_fourier_layers} the coefficient for this slot is at most $\alpha\sqrt{dq\sigma/Y}$ by the common-weight rule of Lemma~\ref{lem:regular_lift_cost_recurrence}. Here $d,q$ are the two bounds of Lemma~\ref{lem:tensor_shears_by_fourier_layers}. With $H':=H(1+\sqrt\gamma)$ we obtain
\[
 H'(8+4\sqrt{2/J})<G,\qquad
 H'(6J+6)\sqrt{dq/Y}<P
\]
using $dq=9$ and $120$, respectively. Each of the four computations uses two batches with at most twelve child layers per batch, giving the slot count.
\end{proof}

\begin{lemma}\label{lem:short_terminal_lift_schedule}
In Lemma~\ref{lem:regular_lift_cost_recurrence} the terminal lifts at $10\le\log a\le80$ have a common schedule of at most $5680$ slots with coefficient $552$.
\end{lemma}
\begin{proof}
Put $y:=\log a$, $t:=1+\lceil10/\log\ell\rceil$, $g:=2(3\ell+1)$ and let $r_0$ be $53$ or $82$ as in Lemma~\ref{lem:regular_lift_cost_recurrence}. Split the reference width of each axis as $10+(y-10)$. Use the same terminal schedule as in that lemma. Charge the first $t$ radix slots of each call and all shear slots to the first part. On an axis the radix slots so charged have total mean width at most
$1.502\cdot8\ell t\log\ell$ by the count of additions there.
For all shear slots together the total mean charge after expansion is bounded by $1.502q(4\ell+8(\ell-1))$. Thus on the first part a coefficient is
\[
 U:=\sqrt{4gt\cdot1.502\cdot8\ell t\log\ell/10}
 +\sqrt{2g\ell d\cdot1.502q(4\ell+8(\ell-1))/10}
\]
by Cauchy--Schwarz on each set of slots and the common weights of Lemma~\ref{lem:regular_lift_cost_recurrence}.
The later slots have total mean width at most $1.502\cdot8\ell(y-10)$ since $\log b\le y+\log\ell$. Hence by disjointness of the reference widths the combined coefficient is at most
$\sqrt{U^2+4g(r_0-t)\cdot1.502\cdot8\ell}<552$ for either radix.
\end{proof}

\begin{lemma}\label{lem:common_schedule_for_bounded_axis_lengths}
Use the field and root assumptions of Lemma~\ref{lem:explicit_batched_transform_word} with $v\ge1800$ and $z_4\le1100$. Consider axes with log lengths $y$ and total log length $M$ satisfying
\[
 M\ge8184,\qquad 18\le y\le\min(1156,54+\log M).
\]
They admit a common schedule on their own registers at order $\ell$ with multiplier one, with at most $2^{18}$ slots and coefficient $506$ for $\ell=2$, $595$ for $\ell=3$, relative to $M$ in Lemma~\ref{lem:regular_lift_cost_recurrence}.
\end{lemma}
\begin{proof}
Set $(Y_0,\ldots,Y_4):=(18,48,150,450,1156)$. For each axis of length $a$ choose the first $i$ with $1\le i\le4$ and $y\le Y_i$. Use the following parameters, with each tuple indexed from one to four.
\[
\begin{array}{c|c|c|c}
 \ell & j_i & 10000u_i & 10000v_i \\ \hline
 2 &(4,8,16,30)&(1426,901,2134,4077)&(768,136,232,326)\\
 3 &(1,2,4,8)&(1766,878,1784,2963)&(1663,202,319,425)
\end{array}
\]
Take the largest integer $r$ with $j_i n<a$ for $n:=\ell^r$, and put $J:=\lceil a/n\rceil$, $b:=Jn$. Then $j_i<J\le\ell j_i$ and $0\le b-a<n$. For this axis use $2J$ copies. On the $J$ pairs run Lemma~\ref{lem:two_fiber_block_transform} on the first $J-1$ pairs simultaneously, then on the last pair alone. Indeed $2b(J-1)<2Ja$, and the fraction of the registers used in the second batch is $n/a<1/j_i$. In each batch the partial layers use at most $2/(j_i+1)$ of the fraction used by the full layers.

First suppose each active axis has the required copy index, and tensor these schedules as in Lemma~\ref{lem:common_schedule_for_block_lifts}. We give common slot weights totaling one and bound the weighted width contributed by each axis. Put $L:=\log\ell$, $D_h:=\lfloor Y_h/L\rfloor$ for $1\le h\le4$, $S_h:=6\ell j_h+6$, $D_0=S_0:=0$. Use $D_4$ radix positions for each length-$n$ layer and $S_4$ shear positions before expansion. In each batch pad each of the six runs of $J$ shears in Lemma~\ref{lem:two_fiber_block_transform} separately on the right to $\ell j_4$ positions. Keep the six preparation and restoration positions in place. This preserves the order relative to the radix layers. Group one includes these six fixed positions and the first $\ell j_1$ positions of every run. Group $h>1$ includes positions $\ell j_{h-1}+1$ through $\ell j_h$ of every run. Thus group $h$ has $\Delta S_h:=S_h-S_{h-1}$ shear positions. Use radix positions $D_{h-1}+1$ through $D_h$ of each layer for that group, with padding on the right and $\Delta D_h:=D_h-D_{h-1}$. Put
\[
 z:=3j_h/2,\qquad
 f_{hi}:=(1+1/\sqrt z)(1+\sqrt z/j_i),\qquad t_h:=\sqrt{2/(z+1)}.
\]
Allocate $u_h$ to its radix positions and $v_h$ to its shear positions. In each allocation split the weight between batches in ratio $1:1/\sqrt z$. In a batch distribute the radix weight among the eight full and four partial layers proportionally to $1$ per full layer and $t_h$ per partial layer. Otherwise distribute uniformly over positions, including equal weights on the $d$ slots of each shear expansion.

The weighted width for the axis is at most
\[
\begin{aligned}
 C_i(r)&:=\sum_{h=1}^4 f_{hi}(
 \frac{(8+4t_h)(8+8/((j_i+1)t_h)) L\Delta D_h r_h}{u_h}
 +\frac{dq(\Delta S_h)^2}{v_h}{\bf1}_{h\le i}),\\
 r_h&:=\max(0,\min(D_h,r)-D_{h-1}).
\end{aligned}
\]
Indeed each active radix position has width $L$, and the reciprocal weights multiply the second batch charge by $\sqrt z$ and the partial charge by $1/t_h$ before normalization. Each unexpanded shear has charge at most $q$ on one participating axis by Lemma~\ref{lem:tensor_shears_by_fourier_layers}.

For each axis put $p_a:=\log(2\ell j_i)/y+.012$. With $R:=506$ or $595$, respectively, we have
\[
 (1+3p_a)C_i(r)\le .8y(R/(1+2^{-10}))^2 .
\]
For an explicit finite verification, for each $i$ run $r$ from $0$ to $D_i$ and substitute $y=\max(Y_{i-1},rL+\log j_i)$, which can only strengthen the test. The upper bounds on $(1+2^{-10})\sqrt{(1+3p_a)C_i(r)/(.8y)}$ are $504$ and $591$, respectively. One may round the positive logarithms and square roots outward to six decimal places throughout.

It remains to supply the copies. Order the axes by increasing $C_i(r)/y$ and reserve the shortest prefix whose log volume reaches $20+\sum_a\log(2\ell j_i)$. The volume in bits of this prefix is at most $\sum_a p_a y$ since $20+54+\log M\le.012M$. Also $p_a<.3$ on each range. Thus each part supplies the required copy volume for the other with at least twenty excess bits. By the ordering, the sum of $C_i(r)$ in the prefix is at most $\sum_a p_a C_i(r)$, since the latter uses fractions $p_a$ with at least the same total log volume.

Process the complement and prefix successively with weight allocations $.8$ and $.2$. For each, split the copies into complete sets of size $\prod_a(2J)$ over its active axes, and use one extra set for any remainder as in Lemma~\ref{lem:common_schedule_with_reserved_axes}. On repeated fibers apply the monomial correction of Lemma~\ref{lem:positive_pair}. Split each weight allocation in ratio $1:2^{-10}$ between complete and extra sets, since the latter have fraction at most $2^{-20}$. This costs a factor at most $(1+2^{-10})^2$ in weighted width. Hence the total weighted width is at most
\[
 (1+2^{-10})^2\sum_a (1+3p_a)C_i(r)/.8\le R^2 M.
\]
Multiplying the weights by $R^2$ gives the required normalization. There are at most $8(12D_4+dS_4)<2^{18}$ slots.
\end{proof}

\begin{lemma}\label{lem:ten_copy_schedule}
Use the notation of Lemma~\ref{lem:common_schedule_with_reserved_axes}. Take $v\ge1800$ and $s$ axes with $80<\log a\le\min(8192,v+38)$, requiring the same supply of copies if $0<s<2^{20}$. At designated order $\ell$ with multiplier one there is a common schedule with at most $670000$ slots and coefficient at most $2198$ or $1833$ for $\ell=2,3$ respectively for the sum of the axis logarithms.
\end{lemma}
\begin{proof}
Take $j$ with $3\le y:=a/\ell^j<3\ell$. For $\ell=3$ round $y$ up to the first of $5,7,9$ at least $y$. For $\ell=2$ do the same with $4,5,6,8$, omitting multiples of $p$. In both cases the ratio is at most $5/3$. Absorb all factors of $\ell$ in the rounded number into the power. This gives
\[
 a\le b=c\ell^i\le5a/3,\qquad 1\le c\le7,\qquad \gcd(c,p\ell)=1 .
\]
All needed roots are present by Lemma~\ref{lem:positive_parameters}, since $\log b<39+v$. Split the length-$b$ calls by the Chinese remainder permutation and its dual. On the factor $c$ the triangular decomposition described in the proof of Lemma~\ref{lem:explicit_batched_transform_word} padded to eight positions gives at most $14$ layers of disjoint shears up to monomials. On the other factor use $i$ radix layers of width $\log\ell$.

On ten copies pair the fibers into five pairs. Index rounds and pairs by residues modulo five. Assign each pair to the rounds with its own index and the next two indices cyclically, taking the three additions of Lemma~\ref{lem:positive_pair} in chronological order. There are just three additions per round, using $6b\le10a$ registers including all temporary space. Each round has four length-$b$ calls and at most four other shear slots, so there are twenty of each.

Use the construction in Lemma~\ref{lem:common_schedule_with_reserved_axes} with ten copies per axis. For $s\ge2^{20}$ reserve the $\lceil(3.33s+60)/80\rceil$ shortest axes instead. Their fraction of the total logarithm is at most $\delta:=(3.33+60/2^{20})/80+2^{-20}$. Each part supplies at least $3.33s+60$ bits of copies for the other. For $s'$ active axes the extra overlapping set has size $10^{s'}$, at most a $2^{-60}$ fraction. On that intersection use the two-transform identity of Lemma~\ref{lem:positive_pair} as before. Thus the sum of square roots of the four relative reference widths is at most $(1+\sqrt\delta)(1+2^{-30})<1.205$, also valid with the given external copies for smaller $s$.

Split the reference width of each active axis as $80+(\log a-80)$. Charge the first $t:=\lceil81/\log\ell\rceil$ radix slots of each call and all shears to the first part. In a shear slot each axis contributes at most one active bit. Use Lemma~\ref{lem:tensor_shears_by_fourier_layers} and the common weights of Lemma~\ref{lem:regular_lift_cost_recurrence}. The coefficient for these operations is at most $20(t\sqrt{\log\ell}+15\sqrt{dq})/\sqrt{80}$. For the remaining $t':=\lfloor8193/\log\ell\rfloor-t$ slots per call use unit weights. On each axis their total width per call is at most $\max(0,\log b-81)\le\log a-80$. Their coefficient for the second part is at most $20\sqrt{t'}$. Thus with both parts and all copy sets the coefficient is at most
\[
 1.205\cdot20\sqrt{(t\sqrt{\log\ell}+15\sqrt{dq})^2/80+t'}<\begin{cases}2198&\ell=2,\\1833&\ell=3.\end{cases}
\]
The slot count is at most $4\cdot20(8193+15d)<670000$.
\end{proof}

\begin{lemma}\label{lem:common_schedule_for_large_iterated_logarithms}
In Lemma~\ref{lem:explicit_batched_transform_word} suppose $z_4>1100$ and the axes satisfy $1024\le a\le2^{38}z_3$. Suppose they meet the pairing condition of Lemma~\ref{lem:regular_lift_cost_recurrence}. For the axes with $\log a>2^{32}$ assume the copy condition of Lemma~\ref{lem:common_schedule_for_block_lifts} at $Y=2^{32}$, counting the other axes as available copies. With the multipliers of Lemma~\ref{lem:explicit_batched_transform_word} there is a common schedule of at most $2^{40}$ slots with coefficient $898$ for the sum of the axis logarithms.
\end{lemma}
\begin{proof}
Here $\alpha=2^{-20}$. On sides of log length through $2^{32}$ use terminal lifts of Lemma~\ref{lem:regular_lift_cost_recurrence}, borrowing an identity partner from the other set or the given copies if necessary. The slot count and coefficient are bounded by
\[
 D':=2(3\ell+1)(4\lceil(2^{32}+2)/\log\ell\rceil+2\ell d)<2^{39},
 \qquad \alpha\sqrt{84D'}<10.
\]

For each other axis use Lemma~\ref{lem:common_schedule_for_block_lifts} with $Y=2^{32}$ and $J=2^{20}$. To choose $b=Jn$, take $i$ with $2^{27}\le y:=a/(J\ell^i)<2^{27}\ell$. Let $u$ be the first odd integer at least $y$ coprime to $p\ell$. Then $u<y+6<2^{29}$. Thus $n:=u\ell^i$ gives $1\le b/a\le1+2^{-24}$ and $b-a<n$. Use the Chinese remainder permutation and its dual.

On $u$ use a terminal lift with the $\ell^i\ge1024$ copies from the second factor. Since $\log u<29$, Lemma~\ref{lem:regular_lift_cost_recurrence} with $r_0=31$ gives at most $4200$ slots and coefficient at most
$\alpha\sqrt{84\cdot4200}<.001$ relative to $\log n$.
For the second factor such an axis forces $z_4>2^{32}-38$. Thus
\[
 \log\varpi>1.04z_4-\log3,\qquad \log(\ell^i)\le\log b\le39+z_4<\log\varpi .
\]
Use a single layer of order dividing $\varpi$. The total width is $\log(\ell^i)$, giving coefficient $112$ relative to $\log n$. All required roots are present since $u<4096v$ and $\ell^i\le2^{42}T$.

Combining the disjoint reference widths and applying Lemma~\ref{lem:common_schedule_for_block_lifts} gives
\[
 \begin{aligned}
 D'+96\cdot4201+8(6\cdot2^{20}+6)d&<2^{40},\\
 100+(8.017(112+.001)+1060\alpha)^2&<898^2 .
 \end{aligned}
\]
\end{proof}

\begin{lemma}\label{lem:explicit_batched_transform_word}
Use Lemma~\ref{lem:positive_parameters} at $v\ge1800$. Write $z_0:=T$, $z_{j+1}:=\log z_j$ through $j+1=4$. For $z_4\le1100$ take $\varpi:=\ell$. Otherwise take $\varpi$ the largest positive power of $\ell$ with $\varpi\le 2^{1.04z_4}$, or $\varpi:=\ell$ if none exists. Use $R:=E[z]/(Q)$ where $Q$ is the minimal polynomial of a primitive $\varpi$-th root over $\mathbf F_p$, of degree $f\le\min(2\varpi/3,1+v)$. For $h\ge1024$ simultaneous copies of a tensor of volume $B$, take $i=4$ for axes from the selected primes, and $i=5$ for original axes as in Theorem~\ref{thm:fourier_and_multiplication_in_positive_characteristic}. Require $\log B\ge T/2$ for $i=4$ and $\log h\ge.005T$ for $i=5$.

The transform in either direction has a word on its own registers. Besides monomials and disjoint shears it uses Fourier layers with cyclic orders dividing $\varpi$ and roots given by powers of $z$. For a uniformly chosen register let $m_j$ be the log size of the Fourier block at layer $j$, zero on identities. Designate each slot as having order $w_j=\ell$ or $\varpi$, using only powers of the corresponding primitive root $z^{\varpi/w_j}$ and cyclic orders dividing $w_j$. Give the slots of order $\ell$ multiplier $\alpha:=64$ for $v\le2^{24}$, $\alpha:=1$ for $v>2^{24}$ and $z_4\le1100$ and $\alpha:=2^{-20}$ otherwise. Only for $z_4>1100$ use additional slots of order $\varpi$, with multiplier $112$. Write $s_j$ for the multiplier. Put $W:=\sum_j s_j\E[\sqrt{m_j}]$. The following table bounds the counts and $W/\sqrt{\log B}$ for $B>1$, with $W=0$ at $B=1$.
\[
\begin{array}{cc|cc|cc}
 v&i&\text{Fourier}&\text{Other}&p=2&p\ne2\\ \hline
 z_4\le1100&4&2^{68}&2^{70}&405000&345000\\
 z_4>1100&4&2^{68}&2^{70}&463000&463000\\
 v\ge1800&5&2^{68}&2^{70}&3710000&3710000\\
\end{array}
\]
For $1800\le v\le2^{24}$ the two counts are at most $2^{33}$.
\end{lemma}
\begin{proof}
The algebra is a product of fields by squarefreeness. The degree bound uses $f\le\varphi(\varpi)$ and $\varpi\le v$. Synchronize monomial maps, Fourier calls and shear slots as in Lemma~\ref{lem:regular_lift_cost_recurrence}. A regular lift uses Lemma~\ref{lem:positive_lengths}, splitting the product of its factors by the Chinese remainder permutation and its dual. The number of coprime factors is even, so the child schedules need no external copies. A terminal lift takes the least $\ell$-power $b\ge a$. Here $b\le2^{42}T$ for the terminal sizes below. For a power $b$ at designated order $w$, take $z^{\varpi/b}$ if $b\le w$. Otherwise choose the root componentwise to have $(b/w)$-th power $z^{\varpi/w}$, possible since $E$ contains the $b$-th roots. Radix splitting as in Lemma~\ref{lem:upper_word} uses $\lceil\log b/\log w\rceil$ compatible layers of total width $\log b$. Inverses use reflection and scaling.

Original axes below $1024$ form a separate tensor. Up to monomials each such axis needs at most $2048$ layers of disjoint unit shears. Indeed use triangular factorization with row permutations. For a triangular factor, pad the indexing to $1024$ by isolated identity coordinates. Recursively factor the two diagonal blocks in parallel. This leaves a rectangular off-diagonal block between two identity matrices. Use the cyclic matchings between halves in succession, since the additions have disjoint source and target sets and commute. At size $2^j$ this adds $2^{j-1}$ layers. Their sum is at most $1023$ per factor. A nonzero coefficient is a unit in $E$, so conjugate by diagonal scalings, omitting zero entries. Unused coordinates take no part in this schedule. Synchronization costs at most $12\cdot2048$ extra Fourier slots, each of width at most $\log B$. Within each factor align the slots by increasing block size, padding each axis only to the least sufficient power of two. At slots $2^{j-1}$ through $2^j-1$, for $1\le j\le10$, participating axes have log length at least $\max(1,j-1)$. Each contributes at most one bit before expansion, so by Lemma~\ref{lem:tensor_shears_by_fourier_layers} the coefficient at multiplier one is at most
\[
 2\sum_{j=1}^{10}2^{j-1}\sqrt{120/\max(1,j-1)}<8100 .
\]

Write $J_0:=12\cdot2048$ for this extra cost, absent for $i=4$. Expand all shears with designated order $\ell$. For the other layers count at most one ordinary shear layer per Fourier slot and one more monomial than the total of Fourier and ordinary shear layers, merging consecutive monomials.

Take $v\ge1800$. On sides above $2^{80}$ allow one outer lift when $i=5$, then at most three inner lifts. Before inner lift $j+1$ the side is at most $2^{38}z_j$. Indeed a continuing branch has $z_{j+1}>42$ and $2^{36}(38+z_{j+1})\le2^{38}z_{j+1}$. First describe the levels for $v>2^{24}$. Use $k=i-1$ levels, decrementing $k$ at each continuing lift. Normally use $(Y,J)=(2^{24},16384)$ for $z_4\le1100$, and $(Y,J)=(2^{32},2^{20})$ otherwise. For $k\ge1$ process sides with $\log a\le Y$ by the paired schedule of Lemma~\ref{lem:regular_lift_cost_recurrence} at order $\ell$. One inner lift suffices above log length $80$ since it produces factors of log length at most $68$. For all other sides use Lemma~\ref{lem:common_schedule_for_block_lifts} with $b=Jn$, taking $n$ from the variant of Lemma~\ref{lem:positive_lengths} at the indicated $J$. The factors of $n$ form the next level. At $k=0$ for $z_4>1100$ take Lemma~\ref{lem:common_schedule_for_large_iterated_logarithms}, since after three inner lifts the side is at most $2^{38}z_3$.

When $z_4\le1100$, modify only the levels $k=1,0$. At $k=1$ use $Y=8192$ and $J=256$. Process the sides with $\log a\le Y$ by Lemma~\ref{lem:ten_copy_schedule} above log length $80$ and Lemma~\ref{lem:short_terminal_lift_schedule} otherwise. This gives at most $670000+5680<2^{20}$ slots with coefficient at most $2270$ or $1920$ for $\ell=2,3$ respectively, by taking the Euclidean norm of the two coefficients. For the other sides take Lemma~\ref{lem:common_schedule_for_block_lifts} with the last variant of Lemma~\ref{lem:positive_lengths}. At $k=0$ the resulting factors satisfy Lemma~\ref{lem:common_schedule_for_bounded_axis_lengths}. Indeed the preceding log length $w$ satisfies $8192<w\le38+z_3$, the sum $M$ of the factor logarithms is at least $w-8$, and $52+\log w\le\min(1156,54+\log M)$.

For $1800\le v\le2^{24}$ use only levels $k=1,0$ for $i=4$ and $k=2,1,0$ for $i=5$. First count coefficients without the multiplier $64$. Use the same schedules at $k=1,0$ as in the preceding paragraph. Here the log lengths at $k=1$ are at most $38+v$ for both choices of $i$, so Lemma~\ref{lem:ten_copy_schedule} applies on the short sides above log length $80$. When $w>8192$ the last variant of Lemma~\ref{lem:positive_lengths} still gives the required profile since $52+\log w\le\min(77,54+\log M)$. In this range at $k=0$ replace Lemma~\ref{lem:common_schedule_for_bounded_axis_lengths} by Lemma~\ref{lem:short_terminal_lift_schedule} on the even number of factors, since their log lengths are between $18$ and $77$. Its proof with $18$ in place of $10$ in the initial width and in the definition of $t$ gives coefficients below $350,520$ for $\ell=2,3$ respectively. Thus in the formula for $\widehat R_1$ below we may take $\widehat R_0=350,520$ respectively on this range.

At $k=2$ in this range take $Y=1800$ and $J=256$. Use Lemmas~\ref{lem:ten_copy_schedule} and~\ref{lem:short_terminal_lift_schedule} through log length $Y$, with unweighted coefficient at most $2270$. Above $Y$ use Lemma~\ref{lem:common_schedule_for_block_lifts} with the outer list of Lemma~\ref{lem:positive_lengths} at target $a/J$, taking $(m,j,P)=(42,18,2^{20})$ even if $w\le2^{24}$. Indeed the list starts above $2^{20}$, the target exceeds $2^{42}$ and the proof there gives the ratio $1+6/2^{18}<1+2^{-15}$ as well as the same factor sizes and supply of smaller factors. In particular the next level has sides at most $2^{36}T$.

We check the copy hypotheses. For each schedule using copies, axes processed separately in another schedule can supply identity fibers. At the first level with fewer than $2^{20}$ active axes, for $i=4$ the other axes have total logarithm at least $T/2-2^{20}(v+6)$ since the primes are at most $16T$. For $i=5$ we have $\log h\ge.005T$. Both bounds exceed $24\cdot2^{20}+60$. At a child, use the common schedule separately on the even number of factors of each lift. If any factor exceeds $2^{80}$, the original factor bound in Lemma~\ref{lem:positive_lengths} supplies inactive factors of total log greater than $2^{48}$, sufficient whenever fewer than $2^{20}$ axes are active. This applies also at $k=0$ for Lemma~\ref{lem:common_schedule_for_large_iterated_logarithms}. The child schedules tensor in common slots even when the choices of reserved indices differ.

At $J=2^{20}$ we have $J2^{-24}<1$. At the other cuts $J2^{-15}<1$, so $b-a<n$ as required. An inactive axis or the external copies can always supply a missing identity partner to the paired schedules.

For $1800\le v\le2^{24}$ use $D'_0:=2^{18}$ and $D'_j:=2^{20}+96D'_{j-1}+8(6\cdot256+6)d$ through $j=2$. Then $3(D'_2+J_0)+1<2^{33}$, including the other layers. With $\widehat R_1$ defined below, the coefficients including all multipliers are bounded by
\[
 64\widehat R_1<345000,\qquad
 64(\sqrt{2270^2+(9.22\widehat R_1+440)^2}+8100)<3600000
\]
for $i=4,5$ respectively, since $\widehat R_1<5141$ on this range.

For $v>2^{24}$ use
\[
 \widehat D_0:=2^{40},\qquad
 \widehat D_k:=2^{20}+96\widehat D_{k-1}+8(6\cdot2^{20}+6)d .
\]
For the coefficients at $z_4\le1100$ take
\[
 \widehat R_0:=\begin{cases}506&\ell=2,\\595&\ell=3,\end{cases}
 \quad
 \widehat R_1:=\begin{cases}
 \sqrt{2270^2+(8.792\widehat R_0+54)^2}&\ell=2,\\
 \sqrt{1920^2+(8.792\widehat R_0+197)^2}&\ell=3 .
 \end{cases}
\]
At $z_4>1100$ take $\widehat R_0:=898$. In all remaining cases use
\[
 \widehat R_k:=\sqrt{(\alpha R_1)^2+(G\widehat R_{k-1}+P\alpha)^2},
\]
where $(G,P)=(8.103,73),(8.103,265)$ respectively for $z_4\le1100$ and $(G,P)=(8.017,1060)$ for $z_4>1100$. We use $D_1<2^{20}$, $R_1<7750,13500$ respectively in Lemma~\ref{lem:regular_lift_cost_recurrence}. The square roots combine disjoint reference widths. Substitution gives $\widehat D_4+J_0<2^{68}$, $\widehat R_3<345000,405000$ respectively at $z_4\le1100$, and $\widehat R_3<463000$ otherwise. In both cases $\widehat R_4+\alpha J_0<3710000$.
\end{proof}

\subsection{Packing and the multiplication recurrence}
\begin{lemma}\label{lem:cyclotomic_algebra_for_moderate_lengths}
In Lemma~\ref{lem:positive_parameters} take $H:=2^{60}T$ and $305\le v<1800$. Put
\[
 V:=\ell^\nu,\quad q:=V/\ell,\quad
 G:=E[Y]/(1+Y^q+\cdots+Y^{(\ell-1)q}),\qquad
 R:=G\otimes_{\mathbf F_p}\mathbf F_{p^3},
\]
where $V$ is the least $\ell$-power at least $2^{38}T$. Define
\[
 g:=(\ell-1)q,\qquad f:=3g,\qquad
 \mu:=1+\max_{1\le j\le6er} D_K(j)/j.
\]
For arithmetic gates take $D_K:=M_K$, and for linear gates take $D_K:=L_K$, where $L_K(j)$ is the maximum over fixed operands of the minimum binary linear gate count for that product at length $j$. Then $R$ is a product of fields with $E$-dimension $f\le2^{42}T$, and $Y$ is componentwise primitive of order $V$. Per $K$-coordinate in $R$ the following operations have the indicated bounds for arithmetic gates, also valid for linear gates for linear maps.
\begin{enumerate}
\item Multiplication by a fixed element of $G$ costs at most $4\mu$.
\item Multiplication by a power of $Y$ times a prime-field scalar, or by an element of $\mathbf F_{p^3}[Y^q]$, costs at most $12$.
\item A transform over the powers of $Y^q$ on a product of cyclic groups of order $\ell$, of log volume $1\le m\le 2^{1801}$, costs at most $\lambda C\sqrt m/2^{16}+1$, where $C:=2^{167}$. Take $\lambda:=1$ for linear gates or $p=2$, and $\lambda:=2$ for arithmetic gates when $p$ is odd.
\end{enumerate}
An output matrix over $E$ computes $f$ independent $E$-inputs per batch, and one over $K$ computes $ef$ independent $K$-inputs.
\end{lemma}
\begin{proof}
The defining polynomial is $(Y^V-1)/(Y^q-1)$. It is separable since $p\nmid V$, and adjoining a finite separable field by tensor product preserves a product of fields. Use the power bases of $\xi$ and $Y$, with a fixed prime-field basis of $\mathbf F_{p^3}$. Then $f\le3V\le2^{42}T$, and packing follows by linearity.

For the first assertion act separately on each of the three slices. Use a separated product of length at most $2eg\le6er$, keeping the unreduced coefficients in the variable for $\xi$ of degree below $2e$. Reduce first in $Y$, since the modulus has prime-field coefficients. Fold cyclically at length $V$ and then use $Y^{(\ell-1)q}=-(1+\cdots+Y^{(\ell-2)q})$. The first fold needs at most $2g-V\le g/2$ additions and the second at most $g$ additions or subtractions per coefficient position for $\xi$. This costs at most $3eg$ in total.

Only $g$ reductions of degree $e$ remain. As in Lemma~\ref{lem:upper_product_jets}, each uses two length-$e$ products and at most $e$ subtractions. The reversed quotient computation is modulo the $e$-th power of the variable, and in computing the low $e$ coefficients of the remainder one omits the leading monomial of the modulus. Thus the total cost is at most $4eg(\mu-1)+4eg$. Each product has one fixed operand, so the linear estimate uses $L_K$ directly.

Multiplying by a power of $Y$ is a cyclic shift on $V$ positions followed by the same sparse fold. For the other multipliers of the second assertion, fix a coordinate of $E$ and a residue modulo $q$ of the exponent of $Y$. Multiplication on the remaining $3(\ell-1)\le6$ coordinates is a fixed prime-field matrix. This proves the second assertion.

Finally $\mathbf F_p[Y^q]$ is $\mathbf F_p$ for odd $p$ and $\mathbf F_4$ for $p=2$. For a transform use Lemma~\ref{lem:positive_finite} with $2^{151}\le C/2^{16}$ since $\log m\le1801<24000$. On each of the three slices, fix a coordinate of $E$ and the residue modulo $q$. In characteristic two, a prime-field gate acts on two coordinates separately and a nonprime gate uses at most six additions on the two coordinates, within twice its weight. For odd $p$ every gate is over the prime field. For arithmetic cost represent a wire up to a nonzero scalar. In each nonzero linear combination absorb one nonzero adjusted coefficient into the output scalar and use at most one multiplication and one addition. Allow one multiplication per output for the final scalings.
\end{proof}

\begin{lemma}\label{lem:batched_transforms_at_moderate_lengths}
Use the notation of Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths}. Consider $h\ge1024$ batches on a tensor of volume $B$ with $hB\le2^{2^{1801}}$. Take $i=4$ for the selected prime axes, or $i=5$ for original axes as in Theorem~\ref{thm:fourier_and_multiplication_in_positive_characteristic} of lengths at most $2^T$. In the latter case require $2^{\lceil12(\log B)/326\rceil}\mid h$. In either direction the packed gate cost divided by $hBef$ is at most
\[
 (\lambda C/2^{16}) W_i\sqrt{\log B}+A_i\mu+.00001CS,
\]
where
\[
 W_4:=\begin{cases}\sqrt{60v\cdot84}&p=2,\\ \sqrt{60v\cdot34}&p\ne2,\end{cases}
 \qquad W_5:=32000,\qquad A_4:=650,\quad A_5:=17800.
\]
If $v<382$ we may take $W_5:=16100$.
\end{lemma}
\begin{proof}
Use the paired schedule of Lemma~\ref{lem:regular_lift_cost_recurrence} with designated order $\ell$, and the treatment of axes below $1024$ in Lemma~\ref{lem:explicit_batched_transform_word}. For $i=4$ use terminal lifts directly. Each side is at most $16T$. A terminal transform needs at most $\lceil(v+8)/\log\ell\rceil$ radix layers. Thus
\[
 2(3\ell+1)(4\lceil(v+8)/\log\ell\rceil+2\ell d)\le60v
\]
using $v\ge305$. The mean charge estimate of Lemma~\ref{lem:regular_lift_cost_recurrence} gives the bound $W_4$ for $\sum_j\E[\sqrt{m_j}]/\sqrt{\log B}$, using the notation for widths in Lemma~\ref{lem:explicit_batched_transform_word} and omitting trivial tensors.

For $i=5$ use terminal lifts directly for $1024\le a\le2^{36}T$. On sides $a>2^{36}T$ use Lemma~\ref{lem:two_fiber_block_transform} with $b=32n$ and $b/a\le1.003$. Indeed use the outer list in Lemma~\ref{lem:positive_lengths} at target $a/32$ instead of $a$. Its proof works unchanged since $a/32>2^{42}$, keeping $w=\log a$ in the choice of parameters. It supplies the roots for the even number of factors of $n$ and for their required doublings. Split each length-$n$ transform by the Chinese remainder permutation and its dual, and apply terminal lifts to the factors. Thus all terminal sides are at most $2^{36}T$, so the powers used have orders at most $2^{38}T\le V$. Each terminal schedule uses at most $64v$ Fourier slots by the same inequality with $v+38$ and $64v$ in place of $v+8$ and $60v$. By Lemma~\ref{lem:regular_lift_cost_recurrence} its coefficient is at most $R_0:=\sqrt{64v\cdot84}$.

For the $s$ axes above $2^{36}T$ use $2^{12}$ copies per axis, possible by $326s\le (36+v)s\le\log B$ and the divisibility condition. Use the two batches of Lemma~\ref{lem:common_schedule_for_block_lifts} on each copy index, with no reserved axes or incomplete sets. With $J=32$ the second batch occupies a fraction at most $\gamma:=.003+2.006/2^{12}$. Thus the contribution relative to the log volume of these axes has coefficient at most
\[
 (1+\sqrt\gamma)((8+4\sqrt{2/32})R_0+(6\cdot32+6)\sqrt{120/326})
 \le9.54R_0+128 .
\]
Indeed this is the full and partial layer count and shear estimate in the proof of Lemma~\ref{lem:common_schedule_for_block_lifts}, using $\log n\le\log a$.

For axes below $1024$ use the triangular factors in Lemma~\ref{lem:explicit_batched_transform_word}. Align shear slots within each factor by increasing block size. Each axis of length $a$ needs only $2^{\lceil\log a\rceil}-1$ slots per factor, taking the least sufficient padding. Thus at slots $2^{j-1}$ through $2^j-1$, for $1\le j\le10$, participating axes have log length at least $\max(1,j-1)$. Each contributes at most one bit before expansion, so the coefficient for these axes is bounded by
\[
 2\sum_{j=1}^{10}2^{j-1}\sqrt{120/\max(1,j-1)}<8100 .
\]
Combining disjoint reference widths and counting the slots gives
\[
 \begin{aligned}
 (9.54R_0+128)^2+R_0^2+8100^2&<32000^2,\\
 25\cdot64v+12(396+2048)&<1800v .
 \end{aligned}
\]
For $v<382$ the first left side is below $16100^2$ by substitution. Take the primitive root $Y^{V/b}$ on a terminal power $b$. Thus every Fourier slot after shear expansion uses only powers of $Y^q$, and its blocks have log volume at most $\log(hB)\le2^{1801}$. Summing the third bound of Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths} gives the first cost term, apart from one operation per slot and coordinate.

Count separately the monomials requiring the first bound of Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths}. In a terminal round synchronize the preparations of Lemma~\ref{lem:positive_pair}, the two circulant additions and the restorations in this order. The preparations and restorations use only signs and disjoint unit shears up to permutations. Keep changes of basis for the Toeplitz representation outside these operations, with the preparatory changes on the original fibers before preparation and their inverses after restoration. Between preparation and restoration the four entire Fourier calls and two shear slots of the circulant additions need at most seven monomial layers, counting both ends. These include the diagonal conjugations by the circulant eigenvalues. Between rounds allow one more layer for the exterior maps, merging adjacent monomials. This also covers repeated fibers by placing their correction between the two uses. The coefficients here are in $G$ since the roots and Toeplitz scalings are in $E$ and the terminal roots are in $G$.

There are at most $2(3\ell+1)\le20$ rounds on the two positions together. Hence $8\cdot20+1=161$ layers suffice, including the first exterior layer. For $i=5$ the twenty-four terminal schedules of the two batches and the separate terminal schedule give at most $25\cdot161$ layers. We allow a further $397$ layers for the $396$ shear slots in the two batches and their endpoints. Any monomial between consecutive terminal schedules can be merged into a terminal endpoint. Indeed the block operations have coefficients in $E$ and permutations at the interfaces can be absorbed into adjacent layers. The triangular factors on original axes below $1024$ use only $K$ coefficients since the given Fourier matrices and their inverses are over $K$. Process their tensor separately. Its at most $2049$ monomial layers cost at most one operation per coordinate each. Consequently
\[
 4\cdot161\le650,\qquad 4(25\cdot161+397)\le17800,
\]
giving the claimed $A_i\mu$.

Inside each terminal call the radix twiddles are powers of $Y$ and the normalization is in the prime field. Use synchronized radix stages padded with identities. The monomials between these stages remain powers of $Y$ times prime-field scalars under tensor products. Inside each shear slot apply Lemma~\ref{lem:tensor_shears_by_fourier_layers} after tensoring. Take its auxiliary constants in the copy of $\mathbf F_{p^3}$ in $R$, which supplies $\mathbf F_8$ when $p=2$ and more than five choices in odd characteristic. All the internal monomials then have coefficients in $\mathbf F_{p^3}[Y^q]$. Their required inverses lie there as well, since multiplication by a unit in $R$ is injective on this finite subalgebra. Use the second bound of Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths} for both kinds of internal layers, keeping their endpoints separate from the previously counted layers.

The internal monomial layers number at most three times the Fourier slots after expansion. Indeed a call with $j$ slots needs at most $j+1$ such layers and a shear expansion with $j$ slots and at most one ordinary shear needs at most $j+2$. Thus the remaining costs, including the sign and ground-field layers, ordinary shears and the extra output gates, are bounded by $50\cdot1800v<.00001CS$ per coordinate.
\end{proof}

\begin{lemma}\label{lem:arithmetic_cost_of_transform_recovery}
Use Theorem~\ref{thm:positive_recovery} in odd characteristic and at $e\ge2$, writing $2^M$ for its general additive coefficient apart from the unit. Give cost one to a prime-field addition, subtraction or multiplication by a prime-field constant. Give cost $2\varpi$ to any other linear gate or scaling in that theorem, including nonprime output scalings. If the exact child bound there holds in this accounting, one may replace $2^M$ by $1.3\cdot2^M$ in the conclusion with the same coefficient on the child bound.
\end{lemma}
\begin{proof}
An arbitrary prime-field linear gate can always be paid for with three operations. We check the charges where this coarse factor would propagate to the leading coefficient.

Run the induction of Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms} with the same coefficient. Its direct binary steps use signed additions, including the base cases. The paired operators cost at most $37$ per entry since their inverse scalings combine. Hence Lemma~\ref{lem:private_bit_weight_thresholds} applies with the same $W=60$, as all remaining operations there are signs and signed additions. The final subtraction costs one. Lemma~\ref{lem:triangular_sparse_maps_over_working_fields} already allows three times the costs outside its supplied calls. Tripling the direct allowance of $1000$ in Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms} still fits $.01m/\ell_{\rm cut}$ since $m/\ell_{\rm cut}>10^6$. These changes preserve the copies and the induction.

At a leaf of Lemma~\ref{lem:positive_tree} we have $u\ge2^{1000\cdot1024}$. Write $B_t\ge2^{64}$ for the general coefficient in Lemma~\ref{lem:weighted_triangular_batches_at_terminal_widths}. In its large-width case apply Lemma~\ref{lem:weighted_triangular_sparse_matrices} with the original leading term and three times the endpoint allowance. The former contributes at most $1.1 B_t\sqrt u$ by that same proof. Tripling every remaining charge, including the companion state sums, adds at most
\[
 3(2\cdot2^{38}\varpi+2\varpi^2+10\varpi+10)\le .01 B_t\sqrt u
\]
since the transfer dimension ratio is below two and $\varpi^2\le\sqrt u$. In the smaller-width radix case even the full tripled charge $3\cdot2^{61}\sqrt u$ suffices. Thus the leaf factor is at most $1.11$.

Track the cost through the four reductions of Lemma~\ref{lem:positive_tree}. At a node with original child allowance $Z\ge2^{38}$, let $c\ge1$ be the factor used on that allowance. All Fourier calls, including individual calls, now take at most $c$ times their original budgets. Everything outside such calls costs at most three times its original budget. Through step two in Lemma~\ref{lem:cost_of_batched_row_updates} and subsequently in Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions} keep the same row counts and cutoffs. In particular the padded dimensions of the direct additions and both ratios $q/\sqrt\nu$ and $\sqrt\nu/q$ are unchanged. In the individual term the fixed sparse and scaling charges still fit $1.42cZR$ since
\[
 1.001\sqrt{.501}+.003/Z<1.42/2 .
\]
The traversals have leading cost at most $c2^F ZR$. Through step two the eighteen narrow calls use the very same staggered copies and groupings of Lemmas~\ref{lem:staggered_row_transfers} and~\ref{lem:phase_products_for_staggered_transfers}. The coefficient and scalar charges, including the direct scalar operations on the separated transitions, may be tripled within the estimates there. In particular the separated fraction times $3\cdot2^{2k^5}$ is still below $2^{-46}$. The bound on the remaining work of Lemma~\ref{lem:cost_of_batched_row_updates} allows this factor. On each of the fourteen steps with a small side in Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions} the cost divided by $cZR\sqrt\nu$ is at most
\[
 3.01\cdot2^{-20}(2^{18.54}+3)+3(40/R+16\cdot2^{20}(2^{-100}+1/R))<1.46 .
\]
In the latter rate estimate all other charges outside the supplied calls, including the extra unit, are at most
$3(200(\epsilon+2^{-23}/\epsilon)+1)R\sqrt\nu$, using the estimates before division by $Z$. With $2^{-16}\le\epsilon<1/32$ this adds less than $.001$ to the factor on $2^C ZR\sqrt\nu$. Thus $1.12$ times the original triangular allowance suffices after all four steps.

Finally use Lemma~\ref{lem:exact_single_transform_from_triangular_batches} with its original row and interval choices. Leave every exact child allowance $B$ unchanged and multiply the individual triangular allowance $U$ by $1.12$. The cost estimates of Lemmas~\ref{lem:subset_shears_for_commuting_transfers} and~\ref{lem:narrow_row_transfers_with_exact_children} on these two types of supplied calls are linear separately. All remaining charges may be tripled. The bounds by powers $x^{1/8}$ and $x^{1/4}$ there absorb this factor, since $x\ge2^{k^2}$, $\nu\le2^k$ and $k\ge2^{1001}$, so even $3\cdot2^{50}\sqrt\nu x^{1/8}\le x^{1/4}$. The small parts and exterior terms still fit $.0001(1+B)\sqrt x$ by the same inequalities with a factor three, since $\rho\le513k$ and $\nu>2^{k-2}$. This leaves the coefficient on $B$ unchanged and proves the asserted allowance.
\end{proof}

\begin{lemma}\label{lem:positive_batch}
Under Lemma~\ref{lem:explicit_batched_transform_word} assume $M_K(j)/j\le C\sqrt{1+\lceil\log j\rceil}$ through $6er$. Write $\mu:=1+\max_{1\le j\le6er}M_K(j)/j$. For $h$ batches of a tensor of volume $B$ satisfying that lemma, the packed cost divided by $hBef$ is at most $(C/2^{22})\lambda W+.001CS$. Take $\lambda:=1$ for linear gates or $p=2$, and for arithmetic gates in odd characteristic take $\lambda:=2$ at $z_4\le1100$, $\lambda:=1.3$ otherwise. An output matrix over $E$ allows $f$ independent $E$-inputs per batch, and one over $K$ allows $ef$ independent $K$-inputs.
\end{lemma}
\begin{proof}
Use the power bases of Lemma~\ref{lem:batch_packing_and_ground_field_costs}, so packing follows by linearity. Lemma~\ref{lem:positive_parameters} gives
\[
 \mu/(CS)\le2\cdot4.6\cdot2^{-.0445v}<2^{-53}
\]
since $1+T'\le 1+21T^{.911}<4.6^2T^{.911}$.
For multiplication by a fixed element of $R$, the separated product uses operand lengths at most $2ef\le6er$. A reduction modulo a fixed monic polynomial of degree $d$ uses two products of length at most $2d$ and at most $2d$ subtractions by Lemma~\ref{lem:upper_product_jets}. At most $2f-1$ reductions of degree $e$ and $e$ of degree $f$ thus cost, together with the first product, at most $32ef\mu$. The latter reductions work separately on the $e$ coordinates because $Q$ is over the prime field. For linear maps take linear parts wire by wire as in Lemma~\ref{lem:upper_grid}.

For a Fourier block of width $m\ge T^{1/3}$ use the order designated in Lemma~\ref{lem:explicit_batched_transform_word}. Write $C':=C/2^{22}=2^{145}$. For $z_4:=\mathcal L_4(T)\le1100$ use the prime bounds of Theorem~\ref{thm:positive_weight}. When $v\le2^{24}$ the all-width coefficient $2^{151}$ is at most $64C'$, as allowed by $\alpha=64$. When $v>2^{24}$ we have $\log m\ge v/3>2^{22}$, so the stronger coefficient $2^{145}\le C'$ applies. For $z_4>1100$ apply Theorem~\ref{thm:positive_recovery} for $r_0:=48+\lceil3z_4\rceil$ levels at the same field and order. Every width $m'$ encountered satisfies
\[
 m'\ge T^{1/3^{1+r_0}},\qquad
 \mathcal L_2(m')\ge z_2-(1+r_0)\log3\ge z_2/2,\qquad
 \mathcal L_4(m')\ge z_4-1\ge.95z_4.
\]
Indeed $z_2=2^{2^{z_4}}$ and the third logarithm loses at most one. This verifies both the threshold and the order bound since $\varpi\le 2^{1.04z_4}\le 2^{1.1\cdot.95z_4}$.
At the leaves Theorem~\ref{thm:positive_weight} applies at both orders. Relative to $C'$ its normalized bound is at most $1$ at prime order since $\log m'>2^{22}$, and at most $2^8(1+2^{2.08z_4})\le2^{9+2.08z_4}$ at the other order by the definition of $P$. Theorem~\ref{thm:positive_recovery} now gives the following two bounds on the normalized coefficients for linear gates relative to $C'$,
\[
 2^{-r_0}+2(2^{120}+1)/C'<2^{-20},\qquad
 2^{9+2.08z_4-r_0}+2(2^{150.65}+1)/C'<112 .
\]
Here we used $115.30<120$ for prime order and $150.46<150.65$ for the general additive term in Theorem~\ref{thm:positive_recovery}. These fit the multipliers of Lemma~\ref{lem:explicit_batched_transform_word}. For odd characteristic and arithmetic gates, at the prime order we can double the first bound within $2^{-20}$. At the higher order use Lemma~\ref{lem:arithmetic_cost_of_transform_recovery} in all $r_0$ applications. At leaves charge three times the linear cost to allow arbitrary prime-field gates and the increased nonprime charge. Thus the ratio at the root is bounded by
\[
 3\cdot 2^{9+2.08z_4-r_0}+2(1.3\cdot2^{150.65}+1)/C'<1.3\cdot112 .
\]

At either designated order $w$, write $g:=[\mathbf F_p(\zeta_w):\mathbf F_p]$. Use a basis of $\mathbf F_p(z)$ over $\mathbf F_p(z^{\varpi/w})$, and within the latter field use its power basis. Here the fields denote the copies in $R$ generated by the indicated roots over the prime field. On each of the $e$ slices the basis conversions are fixed prime-field linear maps of side $f$. The gates act on $f/g$ separate groups of $g$ coordinates in each slice. A prime-field gate acts coordinatewise. In the accounting of Lemma~\ref{lem:arithmetic_cost_of_transform_recovery} such a gate is an ordinary addition, subtraction or constant multiplication costing one arithmetic gate per coordinate. For odd $p$ outside this accounting the arithmetic cost of a prime-field gate is at most two per coordinate by representing each wire up to a nonzero prime-field factor. For a nonzero linear combination absorb one nonzero adjusted coefficient into the output factor, leaving at most one multiplication and an addition. For odd $p$, at a nonprime gate incorporate any input factors into the coefficients and reset the output factor to one. Each output coordinate there uses at most $2g$ inputs, costing at most $2g\le w$ linear or $4g\le2w$ arithmetic gates since $w$ is a power of two. For $p=2$ pair the $2g$ inputs arbitrarily and precompute the sum of each pair. Each binary linear combination is a sum of at most $g$ available terms. This costs at most $g+g(g-1)=g^2$ additions per group, within $gw$. The same bounds allow output scalings, with one arithmetic gate per coordinate for the final prime-field factor.

For $m<T^{1/3}$ direct radix stages take at most $8(1+m)\varpi\le16 S$ weighted operations per entry. The small widths, conversions and extra scalings cost at most $2^{68}\cdot 100 S$ per coordinate, since the two conversions use at most $4f$ gates per coordinate. For $1800\le v\le2^{24}$ the other layers contribute at most $2^{33}\cdot32\mu$. For $v>2^{24}$ use $\mu/(CS)<2^{-100}$ and at most $2^{70}$ other layers. The extra charge divided by $CS$ is bounded by
\[
 2^{68}\cdot100/C+\max\{2^{33+5-53},2^{70+5-100}\}<.001.
\]
These estimates and the table of Lemma~\ref{lem:explicit_batched_transform_word} give the claims.
\end{proof}

\begin{lemma}\label{lem:explicit_polynomial_multiplication_costs}
Put $T:=\lceil\log n\rceil$ and $S:=\sqrt{1+T}$ for $n\ge1$. With $L_K$ from Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths}, we have
\[
 \frac{M_K(n)}{nCS}\le .998,\qquad
 \frac{L_K(n)}{nCS}\le .45.
\]
For $n\ge2$ with $v:=\log T<1800$ these bounds may be replaced by $.60$ and $.224$, respectively.
\end{lemma}
\begin{proof}
Induct on $n$, using one gate at length one. For $n\ge2$ put $v:=\log T$. If $v<305$ the two ratios are at most $.208$ and $.137$, respectively, by Lemma~\ref{lem:positive_base}. Indeed $1+T\le 2^{305}$, so $15.7\cdot306S<.208C$ and $10.3\cdot306S<.137C$.

Otherwise apply Lemma~\ref{lem:positive_parameters}. For $2\le j\le6er$ we have $j<n$ and $\log\lceil\log j\rceil\le\log T'<4.4+.911v$. For $v\ge1800$ we obtain the induction hypothesis of Lemma~\ref{lem:positive_batch}. Below $1800$ use the following table.
\[
 \begin{array}{c|rr|rr|rr}
 [a,b)&P&Q&10^6u&10^6w&P'&Q'\\ \hline
 {[305,329)}&.208&.137&79&52&.60&.224\\
 {[329,382)}&.60&.224&109&41&.60&.224\\
 {[382,435)}&.60&.224&22&8&.60&.224\\
 {[435,1800)}&.60&.224&5&2&.60&.224
 \end{array}
\]
The columns $P,Q$ bound the two ratios for the smaller lengths. In the first interval this parameter is below $305$ since $4.4+.911\cdot329<305$. On all subsequent intervals use strong induction, since $4.4+.911b<b$ and the previous bounds at smaller lengths are at least as strong. The last two columns are the bounds to prove. In Lemma~\ref{lem:cyclotomic_algebra_for_moderate_lengths} write $\mu_M,\mu_L$ for the values of $\mu$ with arithmetic and linear gates respectively. From $1+T'\le4.6^2 T^{.911}$ we have
\[
 \frac{\mu_M}{CS}\le (10^{-6}+P)4.6\cdot2^{-.0445a}<u,\qquad
 \frac{\mu_L}{CS}\le (10^{-6}+Q)4.6\cdot2^{-.0445a}<w
\]
by substitution in the table, absorbing the initial unit in $\mu$ since $10^{-6}C>1$.

Use the algebra $E[Y]/(Y^{rN}-\xi)$ with $\xi=\alpha^N$ from Lemma~\ref{lem:positive_parameters}. The first $erN$ powers of $Y$ form a basis over $K$ since $Y^{jrN+b}=\xi^j Y^b$ for $0\le j<e$, $0\le b<rN$. Thus the ordinary product is recovered by reading its coordinates, since $2n-2<erN$. The factors $Y^r-\alpha\rho$ over all $N$-th roots $\rho$ are pairwise coprime by their constant differences, even if $p$ divides $r$. Reducing to these factors amounts to scaling and a Fourier transform. Indeed for $0\le b<r$ the coefficient in position $b$ becomes
\[
 \sum_{j=0}^{N-1} x_{rj+b}\alpha^j\rho^j
\]
on input coefficients $x_i$ over $E$. The inverse uses the inverse transform and inverse scalings. By the Chinese remainder permutation on $N$ and its dual these transforms are tensors on the selected prime axes.

Use Lemma~\ref{lem:batched_transforms_at_moderate_lengths} for $v<1800$ and Lemma~\ref{lem:positive_batch} otherwise for each of the three transforms with $h:=\lceil r/f\rceil$. In both cases $f\le2^{42}T$ and $r\ge2^{61}T$, so $h\ge1024$ and $hf\le1.0001r$. Also $hN\le rN\le2.001n<2^{2T}$ and $T/2\le\log N\le T$ since $erN\ge2n$ and $\log(er)\le21T^{.911}$. Each product modulo $Y^r-\alpha\rho$ takes at most $21er\mu$ gates. Indeed one separated product of length at most $2er$ and at most $2r$ reductions of degree $e$ cost at most $14er\mu$ by Lemma~\ref{lem:upper_product_jets}. Fold the high terms by at most $r$ fixed multiplications in $E$ and $r$ additions. Including the three sets of scalings, the work outside the transforms costs at most $40erN\mu$. All identities hold in the polynomial ring in the input coefficients. Only fixed monic polynomials occur as divisors, with reciprocals precomputed as constants.

With one fixed operand precompute its Fourier values, leaving two transforms at linear cost. In this case all products outside the transforms have a fixed operand, including both products in each reduction. Thus for $v<1800$ use $\mu_M$ for the arithmetic calculation and $\mu_L$ throughout the linear one. For $v\ge1800$ the arithmetic product bound also suffices for these linear maps by taking linear parts.

Below $1800$ we have $\lambda W_4\le 2\sqrt{60b\cdot34}$ for arithmetic gates and $W_4\le\sqrt{60b\cdot84}$ for linear gates. Using $erN\le2.001n$ and $hf\le1.0001r$, the respective cost bounds divided by $nCS$ satisfy
\[
 \begin{aligned}
 6.01(\tfrac1{2^{15}}\sqrt{60b\cdot34}+650u+.00001)+81u&<P',\\
 4.01(\tfrac1{2^{16}}\sqrt{60b\cdot84}+650w+.00001)+81w&<Q'
 \end{aligned}
\]
on each interval, proving the indicated intermediate bounds. For $v\ge1800$ the two columns of Lemma~\ref{lem:explicit_batched_transform_word} give $\lambda W\le690000\sqrt T$ and $W\le463000\sqrt T$ respectively. Lemma~\ref{lem:positive_batch} and $\mu/(CS)<2^{-53}$ give
\[
 \begin{aligned}
 6.01(690000/2^{22}+.001)+81\cdot2^{-53}&<.998,\\
 4.01(463000/2^{22}+.001)+81\cdot2^{-53}&<.45 .
 \end{aligned}
\]
This closes both inductions.
\end{proof}

\section{A numerical bound for the weighted transforms}\label{sec:weighted_transform_bound}
\subsection{The induction at all widths}
\begin{theorem}\label{thm:positive_weight}
Write $\ell:=2$ for odd $p$ and $\ell:=3$ for $p=2$. Put $\varpi:=\ell^e$ with $e\ge1$, $F:=\mathbf F_p(\zeta_\varpi)$ and $m:=\log |G|\ge1$ for a product $G$ of cyclic groups of orders dividing $\varpi$. Charge one for prime-field linear gates and $\varpi$ for other linear gates over $F$, including nonprime output scalings. Put
\[
 \operatorname{tow}_0(s):=s,\qquad \operatorname{tow}_{i+1}(s):=2^{\operatorname{tow}_i(s)},\qquad T_*:=\operatorname{tow}_4(1024).
\]
Put $a(m):=4$ below $\operatorname{tow}_4(4)$ and $a(m):=\mathcal L_4(m)$ otherwise. Define
\[
 L(m):=a(m).
\]
The weighted cost of one exact forward transform per entry is at most
\[
 2^{153}\sqrt m  P(m,\varpi),\qquad P(m,\varpi):=1+\varpi^2/L(m).
\]
For $\varpi=\ell$ the bound improves to $2^{151}\sqrt m$, and to $2^{145}\sqrt m$ when $\log m\ge2^{22}$.
\end{theorem}
\begin{proof}
First take $\varpi=\ell$. For $m<T_*$ use Lemma~\ref{lem:positive_finite}. To obtain the stronger bound when $\log m\ge2^{22}$ and $m<T_*$, take instead a part with width between $2^{-20}m$ and $2^{-19}m$, grouping axes up to the lower limit since each has width at most $\log3$. In each part we have $z_0\ge2^{22}-20>4\cdot10^6$. Use Lemma~\ref{lem:schedule_to_the_two_reduction_range} through $z_0=2^{1100}$ and Lemma~\ref{lem:four_reductions_below_the_width_threshold} above it. Including the last two reductions of Lemma~\ref{lem:two_reduction_batch_cost}, using normalized terminal bound $2^{87.35}$ for final log widths in $[60000,65536]$, the coefficient before the split loss is at most
\[
 \max(2^{3\cdot19.19+87.35},2^{57.42+87.35})=2^{144.92}.
\]
Each reduction now uses fewer than $2^{-30}x_0$ additional bits, by $x_0^{.995}$ for the first reductions. For the last two this follows from the proof of Lemma~\ref{lem:two_reduction_batch_cost} and Lemma~\ref{lem:prime_radix_terminal_reduction}, since the cube exponents are at most $.96z_0$, the site and row exponents at most $.86z_0+1$ or $1504$, and even $16\cdot2^{.96z_0}<2^{-30}x_0$. Thus the smaller part still supplies sufficient independent inputs for all six reductions with rounding loss below $1.001$. The coefficient after the split is at most $1.001(1+2^{-19/2})2^{144.92}<2^{145}$.

At and above $T_*$ induct on the number of axes. All children in Theorem~\ref{thm:positive_recovery} have log width at least $2^{22}$ since their widths are at least $m^{1/3}$. The stronger induction closes since $.5\cdot2^{145}+2^{140}+1<2^{145}$. This uses only triangular terminal bounds proved separately in Theorem~\ref{thm:positive_terminal}.

For general $\varpi$ synchronize the radix stages across all axes, using identities on finished axes. For one step at order $\ell^i$ put $a:=\ell^{i-1}$ and write $x=x_0+a x_1$ and $y=y_1+\ell y_0$ with $x_1,y_1$ single digits. For a primitive root $\xi$ we have
\[
 \xi^{xy}=(\xi^a)^{x_1y_1}\xi^{x_0y_1}(\xi^\ell)^{x_0y_0}.
\]
Thus the digit transforms precede a diagonal and the remaining transforms. The digit tensor has entries in $\mathbf F_p(\zeta_\ell)\subseteq F$ and its circuit extends to arbitrary inputs over $F$. If $p=2$, represent a gate over $\mathbf F_4$ on two coordinates over $\mathbf F_2$ in the basis $1,\zeta_3$. Insert each input in the first coordinate, extend the represented calculation to $F$, and recombine the two output coordinates. This works by linearity since the first column of multiplication by $a+b\zeta_3$ is $(a,b)^{\mathsf T}$. A prime-field gate needs two prime-field gates. Any other binary linear gate needs at most six, since each of two outputs uses at most four scalar inputs and all binary coefficients are in $\mathbf F_2$. This is at most twice its weight at $\varpi=3$. Recombination uses one gate of weight at most $\varpi$, and a stage diagonal uses at most one further such gate per entry.

It remains to consider $e\ge2$. Put $d:=1$ in odd characteristic and $d:=2$ otherwise. Write $m_j$ for the log volume of the active digit tensor at stage $j$. Each digit occurs at exactly one stage, so $\sum_j m_j=m$. By Cauchy--Schwarz the general cost per entry is at most
\[
 d 2^{151}\sum_j\sqrt{m_j}+2e\varpi\le d\sqrt e 2^{151}\sqrt m+2e\varpi .
\]
For $m<T_*$ we have $L(m)\le1024$. Thus $d\sqrt e\le3.95P(m,\varpi)$. For $\ell=2$ this holds directly through $e=15$, and for $\ell=3$ through $e=3$. From $e=16$ and $e=4$, respectively, use $d\sqrt e\le\ell^{2e}/1024$, by the initial values and successive ratios. Also $2e\varpi\le2\varpi^2\le2^{11}P(m,\varpi)$. At larger widths with $\varpi>L(m)$ use $d\sqrt e\le2\varpi$, $\varpi\le \varpi^2/L(m)$ and $2e\varpi\le 2\sqrt m P(m,\varpi)$ since $L(m)\le\sqrt m$. Both cases give the claim since $3.95\cdot2^{151}+2^{11}<2^{153}$.

Otherwise induct on the total number of digits at fixed $\varpi$ and $F$. For $v\ge m^{1/3}$ we have $a(v)\ge a(m)-2$. Indeed the second logarithm loses at most $\log 3$, and subsequent logarithms do not increase this difference since the arguments exceed two. As $a(m)\ge1024$, $L(v)\ge .997L(m)$ and $P(v,\varpi)\le1.004P(m,\varpi)$. Since $L(m)=a(m)\le2^{.4a(m)}$, Theorem~\ref{thm:positive_recovery} gives normalized cost
\[
 .5\cdot1.004\cdot2^{153}P(m,\varpi)+2^{150.46}+1\le2^{153}P(m,\varpi).
\]
Every child has fewer digits, and the ambient order remains unchanged.
\end{proof}

\subsection{Doubling the interval length}
\begin{lemma}\label{lem:doubling_the_weight_interval}
Use the operators of Theorem~\ref{thm:positive_ordered_product}, with $r\ge2^{14}$, $\ell_{\rm ord}\le q\le\sqrt r$ and $\mathcal M$ the projection onto weights within $4\sqrt r$ of $r/2$. Write $f:=\lceil\log r\rceil$.
Suppose the direct sum of restrictions of $Z$ to disjoint intervals of at most $2q+\ell_{\rm ord}-1$ weights costs at most $W$ per entry of the full array.
One can compute $Z\mathcal M$ using at most three such calls. In addition one uses the $Y_i$ and fixed prime-field linear maps of side at most $2rf$. If these cost at most $T$ and $B$ per entry respectively, the additional cost per entry is at most
\[
 \frac rq(5.01T+10.1 B+20).
\]
If $\ell_{\rm ord}=1$ or $\ell_{\rm ord}\le q/1024$, it suffices to assume the interval bound through $2q$ weights. In this case two interval calls suffice and $5.01$ can be replaced by $3.51$.
This uses at most $\lceil\log(4096rf)\rceil$ further occupied bits. In the forward direction the additive $20$ can be replaced by $2$. The same estimates with $20$ apply to $\mathcal M Z$ if the hypotheses also cover the transposed scalar maps. In both statements the bounds include the additions needed to sum the outputs of the calls.
\end{lemma}
\begin{proof}
Put $\delta:=0$ if $\ell_{\rm ord}=1$ or $\ell_{\rm ord}\le q/1024$, and $\delta:=\ell_{\rm ord}-1$ otherwise.
Use scales $h=2^i q$ starting at $q$ and ending at the first $h_*\ge8\sqrt r+1$. Write $N$ for the number of scales.
Choose a common shift $a\in\{0,\ldots,h_*-1\}$, to be fixed below.
At scale $h$ use the blocks of $h$ consecutive weights starting at the integers $l\equiv a\bmod h$. Retain only blocks meeting the central interval. Each nonfinal block lies in a unique parent of length $2h$.

For each retained block let $v_l$ be the input on its central weights, zero elsewhere. Retain the vector
\[
 \Pi_{<\rho} Z v_l,\qquad \rho:=l+2h+\delta,
\]
where $\Pi_{<\rho}$ keeps weights strictly below $\rho$. Its support is in $[l,\rho)$. Initially compute these vectors by grouping the enlarged intervals by $(l-a)/q$ modulo three, or modulo two for $\delta=0$. The intervals of a given color are disjoint, so the hypothesized calls suffice.

At every scale $h<16\sqrt r+2$ and $r/2-4\sqrt r-h<l\le r/2+4\sqrt r$, so $l>0$ and $\ell_{\rm ord}\le \rho\le r$.
Use Lemma~\ref{lem:positive_projection_gap} with
\[
 g_h:=h+\delta-\ell_{\rm ord}+1,\qquad (1023/1024)h\le g_h\le h
\]
signals in place of $q$. Its proof requires only $\ell_{\rm ord}\le \rho\le r$, $r-\rho+\ell_{\rm ord}-1+g_h\le r$ and input weight at most $\rho-g_h-\ell_{\rm ord}+1=l+h$, all of which hold.

For each child compute its contribution only up to the parent's cutoff. In the physical recursion of that lemma all unknowns below $l$ vanish by homogeneity and induction, and nothing at or above the parent's cutoff is needed, since each transfer increases weight by one. Add the two contributions to obtain the required parent vector, taking zero for an absent child. At the final scale there are at most two retained blocks. Run each solve to the top weight and sum the answers.

At each subset $S$ compose the scalar solve and return of Lemma~\ref{lem:positive_projection_gap} in one prime-field map. Use extension degree $f$, so the $g_h$ signals together with the known or returned components fit on either side in $(r+g_h)f\le2rf$ entries. The outgoing transfers need at most $(r-|S|)f$ individual calls per data entry including the ordered index. There are $g_h f$ independent copies. Use the same binary register of size at least $4096rf$ at all scales, padding its last incomplete batch with zeros. This costs a factor at most $1.001$ separately at each scale. Each truncated solve acts independently on the copies on the specified inputs by the gap identity, so after it the copies may be regrouped.

At a nonfinal scale the two solves for the parent starting at $b$ use only weights in
\[
 [b,b+4h+\delta),\qquad [b+h,b+4h+\delta),
\]
respectively. The starts $b$ are $2h$ apart, so each weight occurs at most five times, or four for $\delta=0$. Since the mean of $r-|S|$ over all subsets is $r/2$ and $\sum_h1/h\le2/q$, the transfer coefficient is at most $5\cdot1.001$ in units of $r/q$ when $\delta>0$.

For $\delta=0$ average over uniform $a$. At each nonfinal scale $a$ is uniform modulo $2h$. For each fixed weight the expected multiplicity is at most $(4h+3h)/(2h)=3.5$, by counting both intervals over the full grid before omitting unused blocks. At the final scale the multiplicity is at most two. Thus one fixed shift makes the total transfer coefficient at most
\[
 1.001(1024/1023)\cdot3.5<3.51 .
\]
This choice depends only on the counts, and all remaining estimates hold for every shift.

Indeed with $c:=1.001(1024/1023)$, multiplicity five before the final scale and two there give scalar volume at most
\[
 c(10r/q-8r/h_*+5N-3)<10.1r/q
\]
using $\sum_h 1/h=2/q-1/h_*$. Here
$5N\le5(2+\log(8\sqrt r+1))<8r/(16\sqrt r+2)\le8r/h_*$ for $r\ge2^{14}$, by checking the endpoint and comparing derivatives.

For $\mathcal M Z$ use the construction with transposed operators and reversed ordered index, then transpose the whole calculation and complement the subset as in Theorem~\ref{thm:positive_ordered_product}. Treat the interval, transfer and scalar maps as single operations for this purpose. The interval maps after transposition are the original restrictions with reflected endpoints, the transfers use the original $Y_i$, and the scalar maps are transposed. No circuit for $Y_i^{\mathsf T}$ is required. The forward calculation outside these maps uses only wiring, zeros and at most five additions per array entry per scale. For reversal count one addition for each input port of a map, two for each scalar addition and one for each final output. Counting the scalar map by its actual side $(r+g_h)f$ gives the bound
\[
 c\sum_h\frac5h(r/2+r+h)+10N+4\le20r/q
\]
by the estimate for $5N$ and $q\le\sqrt r$. The forward additions alone take at most $5N\le2r/q$.
\end{proof}

\subsection{A truncated computation on the active rows}

\begin{lemma}\label{lem:active_involution_product_cost}
Let $\Omega_i$, $1\le i\le d\le \nu$, be the commuting active involutions in Lemma~\ref{lem:positive_row_steps}. Use insertion or deletion on $d$ subset bits as in Theorem~\ref{thm:involution_products_from_restricted_subset_transfers}. One can compute their product using individual $\Omega_i$ calls, fixed prime-field maps of side at most $2d\lceil\log(2d)\rceil$, and sums
\[
 \sum_{i=1}^d C_i\otimes \partial_i^\pm\otimes \Omega_i
\]
with prime-field coefficients $C_i$. Each row and column has at most $32\nu^{2.322}$ coefficient transitions summed over $i$. At most $2^{10}\nu^{2.701}(1+\log \nu)$ occupied bits suffice, besides the subset bits and the spaces for the calls.

Suppose the displayed sums cost at most $A$ per entry, the individual calls at most $I\ge1$ and the fixed maps at most $B\ge1$, including the transposed coefficient and scalar maps. For every $0<\epsilon\le1/16$ the cost per entry is at most
\[
 \sqrt d(26\epsilon A+\epsilon^{-1}(13I+40(B+1))).
\]
The result holds on a common ordered index with triangular implementations. No estimates on restricted calls are needed.
\end{lemma}
\begin{proof}
If $\epsilon\sqrt d<13$, multiply directly. Otherwise $d\ge2^{14}$. First use exact calls. Put $q:=\lceil\epsilon\sqrt d\rceil$ and take $Z,\mathcal M$ from Lemma~\ref{lem:doubling_the_weight_interval} at $r=d$, $\ell_{\rm ord}=1$ and $Y_i=\Omega_i$. On disjoint intervals of at most $2q$ weights, the restriction of $Z$ needs only degrees through $D:=2q-1$ in its insertions. Use the insertion maps killed on leaving the intervals, masking both ends. These maps commute since all insertion orders stay in the interval when their two endpoints do.

For $X_i:=\partial_i^+\Omega_i$ with these restrictions, the $X_i$ commute and $X_i^2=0$. For $\delta=p^h\le D$, Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} supplies a matrix $L_\delta=\sum_i C_i X_i$ satisfying $L_\delta^\delta=e_\delta(X)I$ on its entire coefficient space, where $e_\delta$ is elementary symmetric. Thus a separate matrix can be used for each power $\delta$. Evaluate the corresponding factor of Lemma~\ref{lem:pos_traversal} truncated to
\[
 \sum_{b=0}^{\min\{p-1,\lfloor D/\delta\rfloor\}} e_\delta(X)^b/b!.
\]
Obtain each successive power by another $\delta$ calls. Each index $b$ in this sum is below $p$, so every factorial used here is a unit. The product is correct through degree $D$ by the binomial digit identity. In fact $e_i e_j=\binom{i+j}i e_{i+j}$ in the square-zero algebra. For each total degree the digits give the unique choice of the indices $b$, with the products inside each digit contributing its factorial and the combinations across distinct digits contributing one. The largest $\delta$ contributes at most $D$ calls and the preceding terms together contribute at most $\sum_{p^i<\delta}(p-1)p^i=\delta-1$. Different coefficient spaces can reuse the same bits. Each power $L_\delta^\delta$ restores them. For any required coefficient factor of size $b$, reserve a binary register of size $B'\ge 4096 b$, using the same register for all such factors. Assign its entries to $\lceil B'/b\rceil$ batches, padding with zeros. This loses a factor below $1.001$ since the action after a complete power is independent on the $b$ copies. The same applies after the complete recovery below.

Thus one interval calculation and its formal transposition each take at most $1.001\cdot 2D A+20(1+D)$ per entry. Indeed accumulating a power needs at most two scalar gates per term. To reverse, transpose the individual matrix calls with their coefficients and subset actions, retaining the original involutions as in Lemma~\ref{lem:doubling_the_weight_interval}. At most one addition per matrix input, two per old scalar gate and one per output suffice. Mask each right endpoint as a source before every insertion, even between adjacent intervals, and reverse these masks for the transposed sums. This uses only zeros and wiring. The occupied bits of Lemmas~\ref{lem:doubling_the_weight_interval} and~\ref{lem:coefficient_matrices_for_one_prime_power}, including twelve extra bits for coefficient batching, fit the allowance.

Use two forward calls and one reversed call in the projection identity of Theorem~\ref{thm:positive_ordered_product}. That identity is unchanged for this wider symmetric interval, since no insertion path leaves the interval and returns. The variance $d/4$ implies that at least $63/64$ of the addresses are retained. Use $4096$ additional independent copies to assign all entries to the retained positions in $\lceil4096\cdot64/63\rceil$ batches, padding with zeros. This fits the stated bits and costs a factor below $1.02$. Since $D\le(2+1/13)\epsilon\sqrt d$ and $d/q\le\sqrt d/\epsilon$, the cost is bounded by
\[
\begin{split}
 1.02(6(1.001\cdot2D A+20(1+D))+
 3(d/q)(4.01 I+10.1B+8)+12)\\
 \le\sqrt d(26\epsilon A+\epsilon^{-1}(13I+40(B+1))),
\end{split}
\]
where $(2\cdot2+20)/3=8$ averages the two addition bounds and the last constant on the first line allows for signs.

For triangular calls execute this same construction, using the indicated forward and transposed-coefficient sums, with all other maps repeated on the common ordered index. On each diagonal block the complete computation just proved applies, including the solve with $\ell_{\rm ord}=1$. Transposition concerns only the formal computation, without reversing an actual triangular circuit.
\end{proof}

\begin{lemma}\label{lem:coefficient_matrices_for_one_prime_power}
For $1\le d=p^h\le3\sqrt a$ with $h$ a nonnegative integer, use the square-zero algebra of Lemma~\ref{lem:matrix_pencil_for_all_prime_powers} on $a$ commuting variables.
There are prime-field matrices $C_i$ with
\[
 (\sum_i C_i X_i)^d=e_d(X) I .
\]
For $d=1$ use scalars.
For $d\ge2$ the side is $p^{a(d-1)}$ and the matrices together are a sum of at most
\[
 a(L+1+(d-2)(L+1)^2/4),\qquad L:=\lceil\log a\rceil ,
\]
weighted partial permutations, each on at most two radix-$p$ digits and assigned to a single variable.
In particular the number of transitions summed over variables in either direction at any address is at most $32a^{2.322}$, and the ceiling of the binary logarithm of the side is at most $2^8 a^{2.701}(1+\log a)$.
\end{lemma}
\begin{proof}
For $d=1$ take $C_i=1$ throughout.
Otherwise adjoin variables $z_{j,l}$ for $1\le j<d$ and $1\le l\le a$, each truncated by $z_{j,l}^p=0$.
Set $z_{d,l}:=1$.
Take $D$ to be a derivation annihilating the coefficient algebra. Specify its action on the generators and define a linear polynomial $f$ by
\[
 Dz_{j,l}:=\sum_{i>l}X_i z_{j+1,i},\qquad f:=\sum_i X_i z_{1,i}.
\]
The truncations are respected because the characteristic is $p$.
Write $M_f$ for multiplication by $f$.
We claim that for every $p$-power $c\le d$,
\[
 (D+M_f)^c=D^c+M_{D^{c-1}f}.
\]

In fact, for a derivation $E$ and multiplication by $g$, the product rule gives
$(E+M_g)^p(v)=E^p(v)+(E+M_g)^p(1)v$,
since the intermediate binomial coefficients vanish.
The second coefficient is
\[
 (E+M_g)^p(1)=\sum_{\pi}\prod_{B\in\pi} E^{|B|-1}g,
\]
where $\pi$ ranges over the set partitions of $p$ letters.
Inductively, multiplication creates a singleton and differentiation puts the new letter into an existing block.
The cyclic permutation of the letters leaves just the single-block and discrete partitions fixed.
Indeed a block of an invariant partition has size dividing $p$ by transitivity.
All other contributions cancel in orbits of size $p$.
Thus the coefficient is $E^{p-1}g+g^p$.
For $E=D^c$, $g=D^{c-1}f$ we have a derivation by the iterated product rule, and $g^p=0$ since every term contains some $X_i$.
This proves the claim by induction from $c=1$.
Now $D^d$ is a derivation killing every generator.
Also $D^{d-1}f=e_d(X)$, since each strictly increasing sequence of $d$ indices contributes once. This is zero if $d>a$.
Hence $D+M_f$ has the required power on the entire truncated polynomial space.

For sparse coordinates take a full binary tree of height at most $L$ with the $a$ leaves in index order.
Use a variable $y_{j,B}$ for the interval of leaves $B$ at the root and at each left child, with
\[
 z_{j,l}=\sum_{B\ni l} y_{j,B}.
\]
These $a$ indicator columns span all prefix indicators by disjoint decomposition, hence form a basis.
The change of variables preserves the truncations in both directions by the $p$-power identity.
If the path to $i$ has $v_i$ right turns, then multiplication by $z_{j,i}$ is a sum of at most $L+1-v_i$ coordinate multiplications.
Moreover $\sum_{l<i}\partial/\partial z_{j,l}$ is the sum of the $v_i$ derivatives in the $y$ variables for the left siblings at these turns, as is seen by testing on all $z_{j,l}$.

The coefficient of $X_i$ in $D$ is the sum over $1\le j<d$ of the prefix derivative followed by multiplication by $z_{j+1,i}$.
In the monomial basis each derivative and each coordinate multiplication is a weighted partial permutation on one digit.
Together with $M_f$ this takes at most
$L+1+(d-2)v_i(L+1-v_i)$ terms for $i$, proving the count and support bounds.
The weaker estimates follow from $d\le3\sqrt a$, $\log p\le\log d$ and $(2+\log a)^2\le10a^{.822}$ by differentiation.
\end{proof}

\subsection{Exact sparse calls over arbitrary fields}

\begin{lemma}\label{lem:exact_flip_sums_and_sparse_maps}
Over any field the sum of the flips on $2^d$ bits has exact per-entry cost at most
$B_d:=2^{1000}(1+d)^{400}$ on $2^{7d}$ additional occupied bits.
A matrix of side $N$ with at most $\sigma$ nonzero entries per row and column costs at most $2^{20}B_j$ per entry on at most
\[
 2^{7j}+8\sigma^2+\sigma\log(2N)+1,\qquad j:=\lceil\log(\sigma^2)\rceil
\]
occupied bits, with $\sigma\ge1$. The sparse bound holds also with a common data register when each edge includes a translation on this register and has weight independent of the data. Count parallel edges with multiplicity. These counts are unweighted.
\end{lemma}
\begin{proof}
The second assertion at index $j$ follows from the first at $j$. The site proof in Theorem~\ref{thm:exact_sparse_translations} uses at most 128 batches with at most 32 adjacency calls per batch, the rest costing below $2^{16}$ gates per entry in total. These counts use only permutations, diagonal maps and the two double commutators valid in all characteristics by Lemma~\ref{lem:positive_sparse_from_cube}. The site space is the rounded-up logarithm in Theorem~\ref{thm:exact_sparse_translations}. In the version with data, include the prescribed translation in the site permutation for each matching. Actions at distinct sites still commute since the sites have separate controls and all translations commute. Thus the same single-site terms survive with their prescribed translations, using only one data register. Any unused reserve can be carried independently.

For $0\le d\le6000$ use direct summation, since $d\le1000+400\log(1+d)$ by concavity and the endpoints. For larger $d$ induct using the one-bit slots and routing of Lemma~\ref{lem:cube_step} with $a:=\lceil d/32\rceil$ slots per row and $h:=48$. Write $p_0$ for the number of covering sets, $D_0$ for the number of colors and $j:=\lceil\log(D_0^2)\rceil$. We arrange
\[
 d^{1/3}\le p_0\le5d,\qquad j<d,\qquad
 2^{98}d^7(1+j)^{400}\le(1+d)^{400}.
\]
The one-bit matching and routing require no division, since the sign on a path cancels the inverse subset-sum signs before summation. For the middle map use Lemmas~\ref{lem:positive_divided_rises} and \ref{lem:exact_cube_adjacency_over_arbitrary_fields} with this same path sign in their diagonal $F$. For $u\le p_0$ the coefficient calculation takes at most $u(1+\binom u2)^2\le p_0^5$ sparse calls of degree $D_0$ and side $2^{D_0}$. Use the second assertion at $j$ for each. The $p_0+1$ products of two such calculations, including diagonal scalings, coefficient additions, slot sums and output signs, cost at most $2^{24}p_0^6 B_j$ per batch. The coefficient sums require at most one gate per contribution per entry and the two slot sums cost at most $2d^2\le 2p_0^6$. With $2^{h+6}d$ batches this is at most $2^{98}d^7 B_j$. The reusable child reserve takes at most $2^{7j}+8D_0^2+D_0(1+D_0)+1$ bits including the sites. The parent uses at most $d^2+D_0+d2^{d+p_0}$ further bits by Lemma~\ref{lem:cube_step}. Their sum is below $2^{7d}$.

For $6001\le d\le2^{21}$ use the affine plane cover of Lemma~\ref{lem:cube_planes} with the following table. In each range $[l,u]$ write $R:=r^2+r+1$, $p_0:=rR$, $m_0:=r(\lfloor l/r^2\rfloor-1)$. Then $u^{1/3}\le p_0\le5l$ and
\[
 m_0\log((1+\lceil l/32\rceil)/2)\ge R+1+\log r .
\]
Thus the common-color moment after tilting is below two by that lemma. The tilt normalization is at most $\exp(32)<2^{47}$. A bound $Y$ for $(1+j)/(1+d)$ follows from
\[
 (3+2\log p_0)/l+2(r+1)(1/r^2+1/l)\log\lceil u/32\rceil\le Y.
\]
The last column is a lower bound on $400\log(1/Y)-98-7\log u$. All tests are by substitution.
\[
\begin{array}{rrrrrr}
l&u&r&m_0&Y&\text{margin}\\ \hline
6001&10499&29&174&0.69&20\\
10500&21999&37&222&0.60&90\\
22000&49999&47&376&0.51&170\\
50000&2097152&61&732&0.58&65
\end{array}
\]
For $d\ge2^{21}$ instead take $b:=\lfloor2d^{1/3}\rfloor$ blocks and all unions of one to three blocks as in Lemma~\ref{lem:cube_tail}. Now $d\le p_0=(b^3+5b)/6\le2d$. With $i$ whole blocks agreeing, the common-color count is at most $ip_0/b\le2i\lfloor d/b\rfloor$. The common-color moment under the tilt is at most $(1+(8/(a+1))^{\lfloor d/b\rfloor})^b\le2$. From $D_0\le p_0a^{3\lceil d/b\rceil}$, $b\ge1.99d^{1/3}$ and $z:=\log d$, we have
\[
 (1+j)/(1+d)\le3.1z2^{-z/3}\le0.52\cdot2^{-(z-21)/4}.
\]
The last inequality follows at $z=21$ and by logarithmic differentiation. This gives the cost test and proves the induction.
\end{proof}

\begin{lemma}\label{lem:reduced_space_for_sparse_maps}
At unchanged cost in Lemma~\ref{lem:exact_flip_sums_and_sparse_maps} one can replace the term $2^{7j}$ in the sparse reserve by $2^{1.15j}+2^{7\cdot 2^{28}}$.
\end{lemma}
\begin{proof}
For the cube itself improve the allowance of Lemma~\ref{lem:exact_flip_sums_and_sparse_maps} to
$2^{1.15j}+2^{7\cdot2^{28}}$ bits by induction. Below $j=2^{28}$ use the original bound. Above and at the cutoff take $b=\lfloor.8j^{1/3}\rfloor$ blocks in the last construction of that proof. Then $b\ge.79j^{1/3}$ and $j^{1/3}\le p_0=(b^3+5b)/6\le.09j$, so the same moment estimate holds. The next index $j'$ satisfies, for $w=\log j\ge28$,
\[
 (1+j')/(1+j)\le 8w2^{-w/3}\le .35\cdot2^{-(w-28)/4}.
\]
The first inequality follows from $D_0\le p_0\lceil j/32\rceil^{3\lceil j/b\rceil}$, the second at 28 and by logarithmic differentiation. Thus $400\log((1+j)/(1+j'))>98+7w$ as needed. The parent uses at most $j^2+2^j+j2^{1.09j}$ bits, and $8D_0^2+D_0(1+D_0)+1\le2^{j'+4}$ site bits suffice at the child. Together with $2^{1.15j'}$ these are below $2^{1.15j}$. The fixed additive allowance is passed down just once since calls reuse space.
\end{proof}

\subsection{A common choice of row length}
\begin{lemma}\label{lem:choosing_block_length_for_involution_products}
For every integer $Q\ge2$ one can choose a positive integer $u$ with $\rho:=\sqrt u$ and $1\le Q/\rho\le128$ such that the product on $u$ commuting block involutions has a control schedule as in Lemma~\ref{lem:positive_row_steps}. It uses at most $2^{10}u$ control bits and at most $2^{22}u^2$ steps, with $\sum\sqrt\alpha\le17$. At a step the involution on the touched controls is a sum of at most $2^{2Q}$ weighted partial permutations times products of at most $Q$ phases, including all private transitions. For $Q\ge2^{24}$ take $Q/\rho\le94$ and $\sum\sqrt\alpha\le9.84$.
\end{lemma}
\begin{proof}
For $Q\le2^{14}$ take $u=Q$ with one full step, expanding the product directly. For $Q\ge2^{24}$ take Lemma~\ref{lem:mixed_lengths}. Its controls and signs work in positive characteristic by Lemma~\ref{lem:positive_shorten}.

In the intervening range set $u:=15\lfloor(Q/110)^2/15\rfloor$, so $\rho\ge148$ and $110\le Q/\rho\le111$. Use the construction in the proof of Lemma~\ref{lem:mixed_lengths} with just the top level of grouping, into blocks of $15$. The three lists each have length $u/15$. Insert the same subdivisions into $32$ nearly equal pieces until the lengths are at most $1024$, then take individual instructions and their basic children. The position and bit bounds still hold, since the tree has $3u$ basic leaves and fewer than $12u$ entry and exit positions. Mark both ends with the tests of that proof. Its bounds on the numbers of intervals per depth continue to hold, and inherited sets shrink by a factor at least $31$ at each subdivision. Thus the same marked fraction estimates apply.

In detail, for $t_1:=2.8$, $t_2:=4.1$, $t_j:=3.35\sqrt j$ thereafter, the one complete list and two boundary chains in the level-one estimate there give at most
\[
 2+\frac \rho{\sqrt{15}}(2t_1+
 2\sum_{j\ge1}(.18)^{j-1}(t_j+t_{j+1}))<6.23\rho
\]
rises, using the geometric bound with ratio $.18\sqrt{4/3}$ from $j=3$. This gives at most $15(6.23\rho+1)<Q$ basic factors. There are at most $u/5<31000\rho$ binary choices, specified by the rises since all other choices are stays. Their count is at most $(\exp(1)31000/6.23)^{6.23\rho}<2^{86\rho}$ by the binomial bound. The two endpoints, termination and signed identity take at most $2(12+4\log \rho)+2<\rho$ further bits. Thus $Q$ bits suffice before private transitions, with at most $Q$ more for those transitions.

In both marked constructions the nonglobal positions satisfy $\sum \mu_x^{1/3}<.068$ and $\sum \mu_x<4\cdot10^{-6}$ by Lemma~\ref{lem:mixed_lengths}. Use the four-array grouping and the sweep count at the end of the proof of Lemma~\ref{lem:power_of_eight_shortening}. Each of two groups at a nonglobal position touches at most $\mu_x^{2/3}$ of the controls, since $(\mu_x+2.068\mu_x^{2/3})/4\le \mu_x^{2/3}$. Only one sweep per restored addition uses the direct transfer between both ends. This gives
\[
 \sum\sqrt\alpha\le 6(4\cdot.136+\sqrt{2.001/4}+3\sqrt{1.001/4})<17 .
\]

For $Q\ge2^{24}$ use the grouping for general involutions in Lemma~\ref{lem:parallel_pass}. Its estimates concern addresses only. Use $2^{16}$ pairs in two batches, processing all except one and then the last one. The internal positions use less than $2^{16}\cdot4\cdot10^{-6}<2$ arrays and the unused pair supplies this space. In units of four arrays per pair the internal groups have sum of square roots below $.0251$ in one sweep. Thus on the full register
\[
 \sum\sqrt\alpha\le3\sqrt2(1+2^{-8})
 (4\cdot.0251+\sqrt{2.000004/4}+3\sqrt{1.000004/4})<9.84.
\]
The two groups per position, four sweeps per addition, three restored additions and two batches fit the same step bound since there are at most $2^{12}u^2$ positions. The additional seventeen bits fit the control allowance of Lemma~\ref{lem:mixed_lengths} by its construction.
\end{proof}

\subsection{Exact sparse maps with a shared register}
\begin{lemma}\label{lem:flip_sum_space_and_coordinate_restrictions}
At index $d$ the flip sum of Lemma~\ref{lem:exact_flip_sums_and_sparse_maps} admits the same cost on at most $2^{1.01d}+2^{7\cdot2^{60}}$ extra bits.
For maps $M_i$ on separate tensor factors and disjoint coordinate projections $P_i,Q_i$ within each factor, $\sum_i P_iM_iQ_i$ takes seven calls to $\sum_iM_i$ and permutations and coordinate restrictions, in every characteristic.
\end{lemma}
\begin{proof}
For $d<2^{60}$ use Lemma~\ref{lem:exact_flip_sums_and_sparse_maps}. Otherwise take $b:=\lfloor .3 d^{1/3}\rfloor$ blocks in the last construction of that lemma. We have $b\ge .29d^{1/3}$ and
$d^{1/3}\le p_0=(b^3+5b)/6\le.005d$.
The common-color moment estimate there holds since $ip_0/b\le2i\lfloor d/b\rfloor$. With $w:=\log d$, the next index $j$ satisfies
\[
 (1+j)/(1+d)\le24w2^{-w/3}\le.01\cdot2^{-(w-60)/4}
\]
by the bound $D_0\le p_0\lceil d/32\rceil^{3\lceil d/b\rceil}$ and logarithmic differentiation. Thus $400\log((1+d)/(1+j))>98+7w$. As in Lemma~\ref{lem:reduced_space_for_sparse_maps}, the parent bits $d^2+2^d+d2^{1.005d}$, child sites of size at most $2^{j+4}$ bits and $2^{1.01j}$ bits for the next cube fit $2^{1.01d}$. The additive constant passes down once.

For the second assertion assign labels $0,1,3$ to $Q_i,P_i$ and the remaining coordinates of factor $i$. Partition by the sum of these labels modulo seven. For each input part retain the output part one higher modulo seven. Exactly the indicated transitions survive, since each term affects only one factor.
\end{proof}

\begin{lemma}\label{lem:weighted_local_permutations_and_binary_shifts}
Let $k\ge2^{1000}$ be integral and $T:=2^{\lceil2.75k\rceil}$. On a product register consider a sum of $T$ or fewer weighted partial permutations. Each underlying permutation may be specified on a subproduct of at most $k^{10}$ bits of log cardinality, fixing the rest. Its weight may depend on the full input address. Alternatively, on a binary register allow arbitrary fixed binary shifts with such weights. In both cases the exact weighted cost per entry is at most $2^{8000}k^{1400}\varpi$ on at most $2^{2.822k}$ additional occupied bits.
\end{lemma}
\begin{proof}
Use the recursion of Lemma~\ref{lem:shift_recursion} with the following details. Take $K:=2^{\lceil(\log T)/64\rceil}$. At depth $j$ there is a sum over at most $K^j$ separate factors with at most $K^{64-j}$ terms per factor, acting on that factor alone. Fix independently the unused coordinates outside the union of the local supports. In the shift case fix the coset of the span of the shifts and use binary coordinates in that span. The log cardinality per factor is now at most $k^{10}K^{64-j}$. These choices can be made afresh on each slice.

Take all fixed points in one diagonal. To treat moving edges, encode each constituent coordinate separately in binary, dropping singletons. The possible nonzero binary differences between endpoints number at most $K^{64}2^{4k^{10}}$ on each factor since any term uses at most $2k^{10}$ encoded bits. In the shift case use the shifts themselves. Choose $k^{11}$ binary linear forms detecting all nonzero differences on a factor. Independent uniform forms miss any given difference with probability $2^{-k^{11}}$, so the union bound suffices. Assign edges by their first detecting form and its input value. These tests only change the weights. In each of $2k^{11}$ rounds, simultaneously on all factors, each local map now goes between disjoint address sets.

At depth $64$ each such map is one matching. Make the side even if necessary with an additional independent bit per factor. Permute the pairs to the two ends of one bit, with unused pairs of weight zero. Fix the other addresses. The required sum is a sum of weighted rises on distinct bits. For the sum $\mathcal Q$ of the bit flips take $\operatorname{comm}_D(\mathcal Q)$ with $D$ the diagonal sum of the bits times their prescribed weights. Keep just the rises by Lemma~\ref{lem:flip_sum_space_and_coordinate_restrictions}.

For $j<64$, split each factor's list into $K$ groups of size at most $K^{63-j}$. Use the $K$ sites of Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} independently on this factor, one copy of the factor on each site. At symbol $\iota$ the middle operation applies group $\iota$ on that site's copy, and the site permutation merely exchanges zero and star. This gives the same selected block as in that lemma, since only $RDA$ survives and the two flips must agree. For all factors together use the double commutator of the three sums. Operators from different sites commute. Fixing the site symbols and flip bits in the middle call leaves exactly the next recursion on separate factors. For the two outer sums, fixing stars and the invariants as in Theorem~\ref{thm:exact_sparse_translations} gives cube adjacency up to permutation, restricted by the double commutator of Lemma~\ref{lem:positive_sparse_from_cube}.

Round the number of copies per parent to a power of two and set the site actions to zero on padding, fixing the padding status independently before each commutator. The selected block provides at least $1/128$ of the rounded copies by the fraction calculation in Theorem~\ref{thm:exact_sparse_translations}. For each parent distribute its requested copies among $128$ batches fitting that block. In any batch place their source and target sets in the corresponding selected addresses. The sets on each side of this assignment are disjoint, so the assignment extends to one permutation per parent. Extract all these blocks simultaneously by Lemma~\ref{lem:flip_sum_space_and_coordinate_restrictions} and conjugate back. Summing over the same batch number on every factor acts on all copies, even when the permutations differ by factor.

At a nonterminal depth the sites take at most
\[
 K^j(8K^2+K(1+k^{10}K^{64-j}))\le10k^{10}K^{65}
\]
bits. There are at most $K^{65}$ flip bits simultaneously, including the final depth. Pad to at most $2K^{65}$ bits. Since $\log K\le 2.75k/64+2$ and $1.01\cdot65\cdot2.75/64<2.821$, the site counts over all depths, terminal bits, padding and the reserve of Lemma~\ref{lem:flip_sum_space_and_coordinate_restrictions} together fit $2^{2.822k}$. The restricted sums cost at most $2^{2000}k^{400}\varpi$ per entry each by Lemma~\ref{lem:exact_flip_sums_and_sparse_maps}. For each round and batch seven double commutators take at most $28$ middle and $56$ restricted outer calls. Thus the costs satisfy
\[
 C_{64}\le2^{2020}k^{411}\varpi,\qquad
 C_j\le2^{20}k^{11}(C_{j+1}+2^{2000}k^{400}\varpi).
\]
Iteration gives the assertion.
\end{proof}

\begin{lemma}\label{lem:weighted_translations_with_a_shared_binary_register}
With $k,T$ as in Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts}, take ordinary controls of side $N$ with $\log(2N)\le k^{10}$, a common data group and a shared binary register $z$. Each ordinary edge may carry a translation on the data and a fixed binary shift of $z$, with a weight depending on the incoming $z$ and independent of the data. Allow up to $T$ edges per ordinary endpoint, counting multiplicities before testing $z$. There is an exact implementation of weighted cost at most $2^{9000}k^{1400}\varpi$ per entry on at most $2^{2.823k}$ extra bits.
\end{lemma}
\begin{proof}
In the site argument of Lemma~\ref{lem:shared_shifts} take $64$ positions and $T$ sites, using the binary vector space of size $2K$ at each position with $K:=2^{\lceil(\log T)/64\rceil}$. Decompose the ordinary graph into $T$ matchings after padding, using Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}. Assign distinct tuples of nonzero elements to the matchings. Each site has its own ordinary control. Keep just one copy of the data and of $z$.

As in Lemma~\ref{lem:shared_shifts} include the prescribed data translation in the site permutation and let the middle operator act by the prescribed weighted shift on $z$. The commutator calculation uses no division. In particular, each raising or conjugated lowering commutes with all operators at other sites, as it acts trivially on $z$ and the data translations commute. The middle operators need not commute with one another. In the selected block only the word with all raisings before the middle operator and all lowerings afterwards survives, with coefficient one. The bit flips cancel, leaving the required sum.

Use the invariant slices of that proof for each position. Extract the directed part of the adjacency by Lemma~\ref{lem:flip_sum_space_and_coordinate_restrictions} instead of Lemma~\ref{lem:local_block}, using the local sets with the given symbol coordinate zero or nonzero on nonstar sites. Conjugate for the reverse move. At the middle operator fix all ordinary controls and symbols and use Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts} on at most $T$ weighted shifts. For $S:=(2K)^{64}+1\le2^{128}T+1$, the selected fraction $T(1-2/S)^{T-1}/S$ exceeds $2^{-133}$. At most $2^{134}$ assignments after rounding and $2^{128}$ words per assignment, each of $128$ directed sums and one middle call, fit the cost bound. Indeed the padded adjacency has at most $4TK$ bits and costs at most $2^{2000}k^{400}\varpi$ per entry. The sites use at most $1+T(128K+\log S+\log N)$ bits. Adding the padding, the reserve from Lemma~\ref{lem:flip_sum_space_and_coordinate_restrictions} and the middle reserve $2^{2.822k}$ proves the space bound.
\end{proof}

\begin{lemma}\label{lem:sparse_map_cost_for_full_traversals}
In Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals} use the matrices of Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} and put $k':=\lfloor .706k\rfloor$.
For full traversals the sparse maps, including the separate coefficient sum, can be taken to cost at most $2^{9000}(k')^{1400}\varpi$ each per entry, on a reusable reserve of at most $2^{2.823k'}$ bits.
\end{lemma}
\begin{proof}
Here $k\ge2^{1001}$, so $k'\ge2^{1000}$ and $1.941k<2.75k'$.
Use Lemmas~\ref{lem:selection_operators_in_cyclic_phase_lists} and~\ref{lem:weighted_translations_with_a_shared_binary_register} at $k'$ on the phase side, since $2^{40}\kappa^2<(k')^{10}$.

For the other side let $a\le\nu$ be the number of active rows and let $d=p^h\le3\sqrt a$ be the power required in Lemma~\ref{lem:active_involution_product_cost}.
In the direct cases of Lemmas~\ref{lem:active_involution_product_cost}, \ref{lem:traversal_cost_with_remainder_terms} and~\ref{lem:positive_shear} there is no such power.
Otherwise $d\le 2q-1\le 2\sqrt a$ in Lemma~\ref{lem:active_involution_product_cost}, and $d\le q\le\sqrt a$ for the calls of Lemma~\ref{lem:subset_shears_for_commuting_transfers}.
For $d=1$ one scalar per row suffices.
Otherwise the coefficient register in Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} takes at most $3\nu^{1.5}(k+2)$ bits before rounding.
The coefficient matrices together are a sum of at most
\[
 3\nu^{1.5}(k+2)^2<\nu^{1.55}
\]
weighted partial permutations, each assigned to one row, supported on at most two coefficient digits.
The same holds for the transposed coefficients.
In particular the coefficient registers with the rounding and batching of Lemma~\ref{lem:active_involution_product_cost} use fewer than $\nu^{1.55}$ bits.
Indeed rounding and batching take at most thirteen extra bits, and even adding the $\lceil\log(4096a\lceil\log a\rceil)\rceil$ bits of Lemma~\ref{lem:doubling_the_weight_interval} for $a\ge 2^{14}$ or of Lemma~\ref{lem:subset_shears_for_commuting_transfers} for $a\ge 2^{12}$, together with twelve bits for any final projection, stays below this bound.
Each term expands into at most $2^{.67s}$ terms on the controls of its row, giving fewer than $2^{1.85k}$ terms in all.
The two coefficient digits, the row controls, a subset bit and a pairing bit take at most
$2(k+2)+2^{12}\rho^2+2<(k')^{10}$ bits of log cardinality.
All signs and tests can be placed in the weights.
Apply Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts} at $k'$ on each complete coefficient copy, with zeros on unused padding.
This argument uses the full sums, so it requires no identification between different restricted address sets.
\end{proof}

\subsection{Exact sparse calls at intermediate widths}
\begin{lemma}\label{lem:sparse_matrix_cost_from_cube_adjacency}
Suppose a matrix of side $N$ has degree at most the integer $\sigma$ in both directions. Put $c:=\lceil\log\sigma\rceil$ and take $3\le n\le16$ with $c\ge5n$. Write $l:=c+\lceil(c+1)/n\rceil$. Given exact cube adjacency on $2^l$ bits of unweighted cost $A\ge 2^{66}$ per entry, the matrix has exact unweighted cost at most $57nA$ per entry on at most $2^{l+9}+\sigma\log(2N)$ additional bits beyond the adjacency reserve. When $\sigma=2^c$ one can take $40.1nA$. This holds over any field, including for edges carrying translations on common data, counting parallel edges separately.
\end{lemma}
\begin{proof}
Take binary vector spaces of orders $b_1\le\cdots\le b_n=:b$ whose dimensions sum to $c+1$ and differ by at most one. A rooted tree has vertices the prefixes of tuples with one nonzero element of each space. There are
\[
 L:=\prod_i(b_i-1)\ge2^{c+1}(31/32)^{16}>\sigma+9
\]
leaves. Take two such trees and identify corresponding leaves. Write $o$ for the first root and $\diamond$ for the second. Use heights from $0$ at $o$ through $n$ at the leaves to $d:=2n$ at $\diamond$. Pad to $S:=2^{c+1}+1$ symbols with isolated symbols. Indeed each tree has at most $(31/30)L/(b-1)$ non-leaf vertices since every branching number is at least $31$. The required size divided by $2^{c+1}$ is at most $(1-1/b)^3+2(31/30)/b<1$.

We assign invertible maps to the leaves whose sum is the matrix on two copies. Drop zero edges and give every remaining edge its nonzero weight times the identity on an extra binary coordinate. Complete the bipartite graph to degree $L$ with groups of two or three parallel edges, each group of total weight zero and with trivial translations. Indeed each vertex has deficit $s\ge9$. Use zero triples at even deficits and one at odd deficits. The numbers of triples on the two sides have the same parity, since total deficits agree. Raise the smaller number to the larger by adding two triples at selected vertices, possible since each vertex can accommodate two further triples and the difference is at most $N$. Fill the remaining deficits by pairs. Match these groups across the two sides. Give pairs weights $1,-1$ and triples $1,1,-2$, times the identity, except that in characteristic two give triples the weights $I,W,W^2$ where
\[
 W:=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad I+W+W^2=0.
\]
Thus all weights are invertible and commute. Decompose into $L$ perfect matchings as in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips} and assign these to distinct leaves. Each matching acts by a permutation on the ordinary controls, a translation on the common data and an invertible matrix on the binary coordinate, conditional on the ordinary input.

Use $\sigma$ sites, each with one symbol, one ordinary control of side $N$ and $b-1$ bits, sharing the data and the extra binary coordinate. Group each parent with its children, coloring the group by the parity of its lower height. At each site the groups of one color are disjoint, including at the common leaves. For one color fix the group at each site, treating leftover symbols as singletons. In a group of size $b_i$ identify the parent with zero and the children with the nonzero vectors. For each nonzero vector allow addition of that vector to the symbol with a simultaneous flip of an assigned bit among the $b-1$ bits. Use the same bit assignments on corresponding groups of the two trees. The other bits give pure flips. On a singleton use all pure flips. These moves act freely as a binary cube, since each changes a separate bit.

On second-tree groups conjugate the moves by applying the assigned map conditional on a leaf before the moves and undoing this conditional map afterwards. In particular leaving a leaf for its parent applies the assigned map. Operations at distinct sites commute even on the shared coordinates. Indeed they have independent ordinary controls, add translations and use commuting matrices. Thus for one color apply a single simultaneous conjugation across the sites. Its combined matrix on the binary coordinate is fixed for each setting of the symbols and ordinary controls and costs at most one linear gate per entry, as does its inverse. Between them the sum of moves is a permuted cube adjacency on $\sigma(b-1)\le2^l$ bits with independent copies. Complete the cube by further pure flips on separate bits. Write $X$ for the sum of both colors including padding. It costs at most $2A+5$ per entry.

Take $F$ the diagonal counting sites at $o$. Compute
\[
 \operatorname{comm}_X^d(F)=\sum_{j=0}^d(-1)^j\binom dj X^{d-j}F X^j.
\]
This is a sum of single-site iterated commutators, since every other site and all padding flips commute with a site's diagonal and moves. Keep inputs with an odd number of sites at either root and with the first such site at $o$. Keep outputs with that same parity and the first such site at $\diamond$. In a single-site term, changing membership in the set of root sites would change the parity. Thus this set is preserved and the first root site must change from $o$ to $\diamond$. Every move there must increase height, so only $j=0$ contributes in its local commutator. Each leaf has one such path. The flips cancel and the leaf map acts once with coefficient one. Thus the sum gives the requested matrix on both copies. After identifying $\diamond$ with $o$ at the first root site, all extra coordinates are restored, with the ordinary input and output placed at that site by permutations.

The retained fraction on either side is
\[
 \frac{1-(1-4/S)^\sigma}{4}\ge\frac{1-\exp(-4\sigma/S)}4
\]
by the parity count and symmetry of the two roots. We have $\sigma/S>.24$, and $\sigma/S>.49$ for $\sigma=2^c$. For the combined extra cardinality $M$ use $\lceil\log(128M)\rceil$ bits and all complete copies, retaining a factor at least $127/128$. Thus $J:=7$ assignments suffice in general and $J:=5$ for $\sigma=2^c$. The additional bits beyond the ordinary controls are at most $2^l+\sigma\log S+10\le2^{l+9}$.

Generate powers of $X$ on the input in increasing order and combine the terms by Horner evaluation in that same order. All diagonals are fixed. The cost per entry is at most
\[
 J(2d(2A+5)+3d+4)\le(8J+.01)nA,
\]
which proves both estimates.
\end{proof}

\begin{lemma}\label{lem:sparse_evaluation_of_weighted_rise_jets}
For the parameters $P,M$ in Lemma~\ref{lem:cube_adjacency_with_norm_graphs} let $Y(T)$ be the $D$-bit weighted rise of Lemma~\ref{lem:positive_divided_rises}.
Over a field of characteristic $p>0$ put
\[
 b_i:=\sum_{h\ge1}(p^h-p^{h-1})\lfloor i/p^h\rfloor,
 \qquad B:=1+b_P .
\]
In characteristic zero take $b_i:=0$, $B:=1$.
One application of $Y(1+z)$ modulo $z^B$ can be made by scalar sparse calls of degree at most $D$ in both directions on sides at most $M2^D$, of total volume at most $M2^D$, and at most $2^{10}M^2$ other gates per original entry.
\end{lemma}
\begin{proof}
For $B=1$ take the original unweighted rise. Otherwise put
\[
 m:=\min\{p^a:a\ge0,\ p^a\ge B\},\qquad
 f:=\min\{a\ge1:p^a\ge 2B\}.
\]
We use the cheaper of two bounds $m$ and $2Bf^2$.
For the first, lift each input polynomial of degree below $B$ by replacing $z$ with $T-1$, and compute in the basis of powers of $T$ modulo $T^m-1=(T-1)^m$. Every weight is a monomial in $T$, hence acts by a cyclic permutation. This gives one call on side $m2^D$. Substitute $T=1+z$ again and truncate. This is valid since $m\ge B$.

For the second, truncate every matrix entry and input modulo $z^B$ before multiplying. Evaluate both at $2B$ distinct points of $\mathbf F_{p^f}$. More precisely, over the prime field use $f$ coordinates for each value. At each point, every pair of an input and an output coordinate gives one sparse matrix with the original support, using the corresponding entries of the scalar multiplication matrices. Interpolate the degree at most $2B-2$ result, take its ground-field coordinates and truncate. These operations are prime-field linear maps, so the same circuit extends by linearity to the given field whether or not it contains the evaluation points. The changes of coordinates, evaluation, summation and interpolation together cost at most $10(2Bf)^2$ scalar gates per entry in this option, and the two substitutions together at most $4m^2$ in the first.

The table bounds $\min(m,2Bf^2)$ by $M$. For clarity the finite test for each distinct $r$ is to take $P=r(r^2+1)$ and run $p$ through the primes at most $P$. Start with $B=1$, and for $q=p,p^2,\ldots\le P$ add $(q-q/p)\lfloor P/q\rfloor$ to $B$. Take the first powers reaching $B$ and $2B$ respectively, and maximize the smaller of the first power and $2B$ times the square of the second exponent. These give the displayed values of $M$. Larger primes have $B=1$.
\end{proof}

\begin{lemma}\label{lem:cube_adjacency_with_norm_graphs}
For each row of the following table, over any field, cube adjacency on $2^d$ bits for $0\le d\le U$ has exact unweighted cost at most $2^E$ per entry with at most $2^Q$ additional occupied bits.
\[
\begin{array}{rrrrrrrrrr}
 U&r&b&A&M&j&n&V&E&Q\\ \hline
119&4&7&16&488&62&0&0&73&200\\
136&4&8&16&488&67&0&0&78&218\\
153&4&9&16&488&72&0&0&83&235\\
170&4&10&16&488&77&0&0&88&252\\
187&4&11&16&488&82&0&0&93&269\\
204&4&12&16&488&87&0&0&98&286\\
234&5&9&14&1331&92&0&0&104&378\\
260&5&10&14&1331&98&0&0&110&405\\
272&4&16&16&488&107&9&119&110&405\\
312&5&12&14&1331&110&13&119&112&457\\
323&4&19&16&488&122&9&136&113&457\\
340&4&20&16&488&127&15&136&114&457\\
364&5&14&14&1331&122&9&136&116&509\\
416&5&16&14&1331&134&8&153&121&561\\
442&5&17&14&1331&140&11&153&121&587\\
520&5&20&14&1331&158&14&170&127&666\\
624&5&24&14&1331&182&9&204&136&770\\
650&5&25&14&1331&188&12&204&136&796\\
750&7&15&10&4913&185&10&204&140&1116\\
800&7&16&10&4913&193&5&234&145&1166\\
900&7&18&10&4913&209&9&234&146&1266\\
1100&7&22&10&4913&241&8&272&152&1467\\
1550&7&31&10&4913&313&12&340&156&1917\\
1700&7&34&10&4913&337&13&364&158&2067\\
2405&8&37&10&6859&415&16&442&165&2943\\
3690&9&45&9&12167&550&6&650&180&4446\\
5490&11&45&9&29791&683&11&750&188&6851\\
6832&11&56&9&29791&815&10&900&194&8193\\
9860&13&58&9&77850&1006&11&1100&202&12090\\
12322&11&101&9&29791&1355&7&1550&203&13684\\
18761&16&73&9&138258&1526&9&1700&210&22894\\
27260&17&94&9&166338&2011&6&2405&217&32211\\
41268&19&114&9&279841&2673&3&3690&233&48168\\
49956&19&138&9&279841&3153&6&3690&234&56856\\
66780&23&126&9&427698&3590&3&5490&243&78993\\
106420&25&170&9&923521&5084&13&5490&247&122093\\
137970&27&189&9&923521&6063&8&6832&253&157704\\
196800&32&192&9&1874161&7408&4&9860&262&229624\\
210125&32&205&9&1874161&7837&3&12322&270&242949\\
287000&32&280&9&1874161&10312&3&18761&346&319825\\
410000&32&400&9&1874161&14272&3&27260&466&442825\\
533000&32&520&9&1874161&18232&3&27260&587&565826\\
\end{array}
\]
\end{lemma}
\begin{proof}
Use induction down the table from the first row, putting
\[
 t:=r^2+1,\quad U=bt,\quad P:=rt,\quad a:=2^{b+r},\quad D:=Pa^{r+1},\quad j:=\lceil\log D\rceil .
\]
If $d<t$ take the preceding row, or direct summation for the first row. Otherwise divide $d$ bits among the $t$ rows as equally as possible, with each row receiving between one and $b$ bits. Use the grouped slots and the norm graph with the point at infinity of Lemma~\ref{lem:walsh_medium_cubes}, giving each row $a$ slots of its own length. There are $P$ sets of size $r+1$, since each displayed $r$ is a prime power. Each triple lies in exactly one set by coverage and $P\binom{r+1}3=\binom t3$.

With $i$ common slots two paths therefore have at most $v_i:=\lfloor i(i-1)(i-2)/(r^3-r)\rfloor$ common colors. The overlap moment at either end is bounded by
\[
 C:=\sum_{i=0}^t\binom ti 2^{v_i-ri},\qquad 4C<.999 A .
\]
Indeed each specified agreement has probability $1/a$ and saves at most $b$ binary tests. The last comparison follows by multiplying by $2^P$ and summing integers in each row.
At density $\theta:=2^{-d-P}$ sample $\lfloor(\ln 2)/(C\theta)\rfloor$ independent paths. Use the source-degree-one selection of Lemma~\ref{lem:walsh_join} with $(\ln 2)/C$ in place of $.4$. Since $\theta\le2^{-68}$ and $C\le4$, the same integration gives matched fraction at least $.999(1/2-1/4)/C>1/A$.
Give the all-zero, all-one and other slot words weights $-1,1,0$ respectively. Write $W$ for their total weight. Let $G$ be the diagonal from Lemma~\ref{lem:exact_cube_adjacency_over_arbitrary_fields} using zero-bit projections on the chosen colors and the sign $\chi_S(w):=(-1)^{\sum_{v\in S}w_v}$ on the chosen bits $S$ from Lemma~\ref{lem:cube_step}. Write $J$ for color Hamming weight.

For $n=0$ conjugate $G$ by $H:=\prod_i(I+\partial_i^+)$ on the $D$ colors. Each path then contributes the product of the zero-bit projection plus the rise on each of its $P$ colors, times the sign. This follows from $(I+\partial_i^+)P_i(I-\partial_i^+)=P_i+\partial_i^+$ for the projection $P_i$. Take a most frequent matched source residue of $W+J$ modulo $2t+P+1$ and only its matched targets. For $n>0$ take the coefficient of degree $P$ as in that lemma, and use $W$ alone modulo $2t+1$.

Use the subset sums and controlled permutations of Lemma~\ref{lem:path_route}. Even for a partial set of color rises, the controlled permutation factors outside the selected slots cancel. Indeed no changed color is incident to such a slot, and the factors commute separately at each color setting by Lemma~\ref{lem:path_actions}. Thus summation over the two intermediate values cancels any change outside the selected slots. On the selected slots all changes are monotone, increasing $W$ by at most $2t$, with equality only for full changes from the all-zero to the all-one words. The increase in $J$ lies between zero and $P$. The imposed residue therefore forces full changes on both slots and colors in either construction. By matching we now have exactly the selected moves. The sign cancels the inverse subset-sum sign on every intermediate word, including in characteristic two. Lemmas~\ref{lem:path_actions} and~\ref{lem:path_route} with the actual row lengths give all $2^d$ flips once.

For $n=0$ set $l=Q_0=0$. The two color changes of basis take at most $2D$ gates per entry. Including the diagonal, subset sums and assignments the cost bound follows from
\[
 A(2t+P+1)(2Ua+2D+1)\le2^E .
\]
For $n>0$ use Lemmas~\ref{lem:positive_divided_rises} and~\ref{lem:exact_cube_adjacency_over_arbitrary_fields}. Write $Y:=Y(1+z)$ in the notation for divided rises, with
$Y^u=z^{b_u}c_uY^{[u]}+O(z^{b_u+1})$
and $c_u\ne0$, including $b_0=0$ and $c_0=1$. The orders are those of Lemma~\ref{lem:sparse_evaluation_of_weighted_rise_jets}, since the $i$th geometric sum has order $p^{\nu_p(i)}-1$ at one in characteristic $p$. Work modulo $z^B$ there. From the input $v$ form the powers through $Y^Pv$ successively, storing $v_i:=Y^{[i]}v$ by reading and scaling the leading coefficient at each step. The desired output is the coefficient of $z^{b_P}$ in
\[
 \sum_{i=0}^P Y^{P-i} z^{b_P-b_{P-i}} c_{P-i}^{-1}(-1)^i G v_i .
\]
Horner evaluation takes $P$ more applications of $Y$. Use Lemma~\ref{lem:sparse_evaluation_of_weighted_rise_jets} for each application. Use Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $\sigma=D$, giving $l:=j+\lceil(j+1)/n\rceil\le V$ and $j\ge5n$. Take $E_0,Q_0$ from the earlier row at $V$ and take the upper bound $H_0:=85n$. All the scalar calls together in one application cost at most $MH_{0}2^{E_0}$ per original entry. The polynomial coefficients are internal wires. The remaining coordinate operations, extractions, diagonal actions and accumulations use at most $2^{12}M^2$ gates per application per entry. The cost test for $n>0$ and the reserve test for all rows are the integer comparisons
\[
\begin{split}
 A(2t+1)(2Ua+2PM(H_{0}2^{E_0}+2^{12}M))&\le2^E,\\
 Ua+D+U2^{U+P}+2^{l+9}+D(1+D+\lceil\log M\rceil)+2^{Q_0}&\le2^Q.
\end{split}
\]
The first two terms in the reserve count slots and colors, the third counts path addresses, and the rest cover sites and one reusable child reserve.
\end{proof}

\begin{lemma}\label{lem:cube_adjacency_with_colored_slots}
For each row below and $0\le d\le U$, cube adjacency on $2^d$ bits over any field has exact unweighted cost at most $2^E$ per entry with at most $2^Q$ additional occupied bits.
\[
 \begin{array}{rrrrrrr}
 U&r&b&a&A&E&Q\\\hline
119&4&7&320&41221&66&234\\
136&4&8&640&42012&71&251\\
156&5&6&216&165027&73&370\\
182&5&7&432&172891&79&396\\
200&7&4&84&1497896&83&763\\
208&5&8&864&176957&85&422\\
250&7&5&168&1926975&91&813\\
260&8&4&100&4634424&93&1093\\
300&7&6&336&2184576&99&863\\
187&4&11&5120&42715&86&303\\
204&4&12&10240&42766&91&320\\
260&5&10&3456&180066&98&475\\
 \end{array}
\]
\end{lemma}
\begin{proof}
Take $t:=r^2+1$, $P:=rt$, $U=bt$ and $D:=Pa^{r+1}$. For $d\le65$ use direct summation. Otherwise use the grouped slots and triple cover of Lemma~\ref{lem:cube_adjacency_with_norm_graphs} with $a$ slots per row and $d$ bits divided as equally as possible among the $t$ rows. Each slot has its row's length. Each path $\pi$ chooses one slot in each row and specifies $P$ colors $C_\pi$ among $D$. We require only the selected slots to change from all zero to all one in the matching.

For a random path the density is $\theta:=2^{-d}$. The ratios of the two incidence means to $\theta$ in Lemma~\ref{lem:walsh_join} are at most
\[
 C:=(1+\frac{2^b-1}a)^t<2^{20}
\]
since agreement in each row has probability $1/a$ and saves at most $b$ binary tests. Use $\lfloor(\ln 2)/(C\theta)\rfloor$ independent paths. As in Lemma~\ref{lem:cube_adjacency_with_norm_graphs}, integration gives a matching of density at least $.999/(4C)$ since $C\theta<2^{-45}$. Keep a most frequent matched source residue modulo $2t+1$ of the slot weight $W$ there, and the associated targets. Every sampled move between retained addresses is then a prescribed pair with a unique path. Use all color words, translating each selected color by one modulo $s$, with $s=2$ in characteristic other than two and $s=3$ in characteristic two.

To describe the permutations, append sixteen further bits to the data, of total length $m:=2^d+16$. For every sampled $\pi'$ and every pattern $\sigma\in(\mathbb Z/s\mathbb Z)^{C_{\pi'}}$ take a $d$-bit register $y_{\pi',\sigma}$ and a binary $m$ by $2^d$ matrix $L_{\pi',\sigma}$. These binary matrices describe permutations of indices only. For this register $y$ and matrix $L$, let $V$ add $Le_y$ to the data. A slot of $\pi'$ writes its word by binary addition to the corresponding coordinates of $y$ when all incident colors of $C_{\pi'}$ agree with $\sigma$. It uses the conjugate of this write by $V$ when they all agree with $\sigma+1$, and otherwise acts trivially. Take the product over the registers at each slot. These actions commute for fixed colors by Lemma~\ref{lem:path_actions}, since every two slots of a path share an incident color. Distinct registers translate the data independently.

Use the two subset sums with these controlled permutations as in Lemma~\ref{lem:path_route}. In the middle sum the color translations of the sampled paths, each multiplied by the sign of Lemma~\ref{lem:cube_adjacency_with_norm_graphs} on its chosen slots. Since only colors incident to the chosen slots change, factors outside these slots cancel. Thus the slot weight residue forces the full move as there. Matching gives the designated path $\pi$ and the sign cancels the inverse subset sign for every intermediate $d$-bit word $h$. Restore the colors at its target by the inverse translation.

Fix a matched pair and input colors. For a path $\pi'\ne\pi$ the unchanged common color from the triple cover in Lemma~\ref{lem:path_actions} excludes opposite types across the two settings on the common slots, for each pattern separately. On $\pi$ itself, consider any one pattern. Agreement with the pattern before translation is equivalent to agreement with the pattern plus one afterwards, on each slot's incident colors. If any such slot occurs, all nontrivial actions before translation are writes and all those afterwards are conjugated writes on exactly this same set of slots. For $s=2$ the reverse case also occurs, with the two types interchanged. For $s=3$ an initial conjugated write and a final write cannot coexist because a common color would have to agree with both $\sigma+1$ and $\sigma-1$.

Consequently every register using both types returns to its initial value, adding
\[
 L(e_y+e_{y\oplus h_K})
\]
to the data, where $h_K$ is $h$ restricted to the activated slots and zero elsewhere. This formula holds in either order. In particular the register for $\pi$ and its exact input pattern uses $h_K=h$. Conjugate away each remaining register of conjugated type by its own $V$ at both ends. This leaves only binary translations $T_h$ on the remaining registers, commuting with all the data shifts. Remove the common sum of the $Le_y$ at the output.

On each fixed setting of the returned registers the remaining data translations are by
\[
 v_h:=\sum L e_{y\oplus h_K},
\]
summed over the registers using both types. Choose all matrices independently uniformly. Conditional on every matrix except that of the exact input pattern on $\pi$, these vectors are independent uniform binary $m$-vectors since that matrix contributes a distinct column to each. Their probability of linear dependence is below $2^{-16}$ by a union bound over nonzero binary combinations. Fix matrices with good fraction at least $1-2^{-16}$ on average over pairs, colors and returned registers. Keep the good settings. On each, change binary coordinates by a permutation sending the $v_h$ to the first $2^d$ unit vectors. The controlled permutation of Lemma~\ref{lem:path_route} now removes the $T_h$. The retained settings are not changed by these translations. All selections are fixed before the input is received.

For the middle sum use one Fourier change and its inverse on the $D$ colors with one fixed diagonal between them. In odd or zero characteristic the two binary changes cost $2D$ per entry. In characteristic two use two copies and simulate $\mathbf F_4$ by binary coordinates. A ternary change takes five extension additions and one multiplication by a primitive cube root $\omega$. Indeed with $u=x_1+x_2$ and $v=x_0+x_2$ form $x_0+u$, $v+\omega u$ and $v+\omega u+u$. This takes at most eleven binary additions on six coordinates in the power basis. The inverse uses the same bound by permuting outputs. The maps extend from the prime field by linearity. Thus $4D+8$ gates per entry cover both changes and the diagonal. For the colors use $\lceil D\log s\rceil+12$ bits and all complete copies. The retained fraction including this rounding is at least $.997/(4C(2t+1))$. The following comparisons by substitution give the assignments, cost and space, including all pattern registers.
\[
 4C(2t+1)<.997 A,\qquad
 A(2Ua+4D+8)\le2^E,\qquad
 Ua+2D+U2^U3^P+128\le2^Q .
\]
\end{proof}

\begin{lemma}\label{lem:cube_adjacency_by_poisson_sampling}
For the following rows and every $0\le d\le U$, the cube adjacency on $2^d$ bits over any field has exact unweighted cost at most $2^E$ per entry with at most $2^Q$ additional occupied bits.
\[
 \begin{array}{rrrrrrrr}
 U&r&a&h&x&y&E&Q\\\hline
142&5&120&5&117647&271448&67&356\\
146&5&128&5&108516&249081&67&360\\
156&5&168&4&98067&215545&69&370\\
163&5&192&5&99056&214734&71&377\\
170&4&2048&5&200000&345000&78&286\\
187&4&4096&5&208793&350142&82&303\\
199&7&48&7&23064&176799&77&762\\
204&4&8192&5&209031&350006&87&320\\
214&5&768&5&123713&230048&83&428\\
231&7&84&7&43557&196377&83&794\\
250&7&96&6&31539&116994&84&813\\
260&5&2688&5&167607&280838&93&475\\
262&7&128&6&42711&144579&87&825\\
300&7&192&6&43931&111407&92&863
 \end{array}
\]
\end{lemma}
\begin{proof}
Use the construction of Lemma~\ref{lem:cube_adjacency_with_colored_slots} with $t:=r^2+1$, $P:=rt$, $D:=Pa^{r+1}$. Use all $U$ bits, with $b_i:=\lceil(U-i)/t\rceil$ bits in each of the $a$ slots of row $0\le i<t$. Put $p_i:=2^{-b_i}$. A path chooses a slot in every row independently and uniformly. Its source test requires all zero words there and its move replaces them by all one words. The density of each endpoint set is $\theta:=2^{-U}$.

Sample a Poisson number of paths with mean $\lambda/\theta$, $\lambda:=2^{-h}$. Keep only the moves from sources of degree one and select one such incoming move per target wherever possible. As in Lemma~\ref{lem:walsh_join}, for each move with $I$ other occurrences possible at the source and $J$ others possible at the target we can credit
\[
 {\bf1}_{I=0}/(1+J)=\int_0^1 {\bf1}_{I=0} z^J\,dz .
\]
Indeed the total credit at a target is at most one and can be positive only at a retained target. To average the sum of credits, first distinguish one random path and a uniform word in its source set. The other paths still have the original Poisson law when weighting by the number of choices of the distinguished occurrence. This follows from $j\Pr[N=j]=(\lambda/\theta)\Pr[N=j-1]$ for the sample count $N$. The outside factor for the fraction of words is $(\lambda/\theta)\theta=\lambda$.

Let $Z_i,O_i$ count the all-zero and all-one words among the $a-1$ unchosen slots in row $i$. The probabilities of incidence of one more path at the source and target are $\theta X$ and $\theta Y$, respectively, where
\[
 X:=\prod_i(1+Z_i)/(a p_i),\qquad Y:=\prod_i(1+O_i)/(a p_i).
\]
Conditional on the distinguished move the expected integrand is at least $\exp(-\lambda X-\lambda(1-z)Y)$. Indeed the generating function of a single further occurrence is at least $1-\theta X-(1-z)\theta Y$, since incidence at both ends is already excluded by the source test. Now use the Poisson generating function and integrate. The expected matched fraction is at least
\[
 \lambda \E[\exp(-\lambda X)g(\lambda Y)],
 \qquad g(v):=(1-\exp(-v))/v .
\]

For each unchosen slot toss two independent coins with success probabilities $p_i$ and $p_i/(1-p_i)$. Count a one on success of the first, and a zero on failure of the first and success of the second. This gives the exact joint law of the two indicators. Counting every success of the second in the zero count only increases $X$, and the increased variable is independent of $Y$. Thus put
\[
 D_j:=\prod_i \frac{1+B_{ij}}{a p_i},\qquad
 B_{ij}\sim{\rm Bin}(a-1,1/(2^{b_i}-j)),\qquad j=0,1,
\]
independently. We obtain the lower bound $\lambda\E[\exp(-\lambda D_1)]\E[g(\lambda D_0)]$. The two expectations are at least $10^{-6}x$ and $10^{-6}y$ in table order.

Here are finite integer comparisons for the last two bounds. Write $[v]$ for rounding down to a multiple of $2^{-80}$. For each $j$ start with mass one at index zero. For each row $i$ put $R:=2^{b_i}-j$. For $0\le l\le40$ take
\[
 w_l:=[\binom{a-1}l(R-1)^{a-1-l}/R^{a-1}],\qquad
 s_l:=\lceil64\log((1+l)2^{b_i}/a)\rceil.
\]
Replace the mass at each integer $k$ simultaneously by the rounded down sum of $w_l$ times the old mass at $k-s_l$. Omitted counts and all probability roundings decrease the mass. The final index $k$ represents an upper bound $2^{k/64}$ on its products. Put $k-64h=64m+r'$ with $0\le r'<64$, and take
\[
 v:=2^{m-64}\lceil2^{64+r'/64}\rceil .
\]
Both this ceiling and those for $s_l$ can be evaluated by comparing powers of exponent $64$. For $j=1$ take $u:=[\max(0,1-v/2^{30})]$ and replace $u$ by $[u^2]$ thirty times. For $j=0$ use
\[
 u:=[(1-1/L)/v],\qquad L:=\sum_{l=0}^7 v^l/l! .
\]
These are lower bounds by the exponential inequalities and the decrease of $g$ seen from its integral. Sum mass times $u$ over the final indices and round down. Multiplication by $10^6$ gives at least the displayed integer in each column.

Discard samples with more than $2^U$ paths. By the variance the loss is at most $\lambda\theta/(1-\lambda)^2<2^{-90}$. Thus fix a matching of density at least $f:=\lambda xy/10^{12}-2^{-90}$. Retain one residue of the slot weight modulo $2t+1$ as in Lemma~\ref{lem:cube_adjacency_with_colored_slots}. This gives its full routing with at most $A:=1+\lfloor1000(2t+1)/(997f)\rfloor$ assignments including the good settings and the complete copies there.

For $d<U$ keep the slots of the same sizes and multiply each path's intermediate sign by the indicator that its last $U-d$ chosen bits are zero in slot order. This does not affect cancellation outside the path or the slot weight test. The intermediate words are now precisely the $2^d$ words completed by zeros. Use $U$-bit address registers and binary matrices with $2^U$ columns and $2^d+16$ rows. The distinguished register still supplies distinct columns for all surviving words. Thus the linear independence estimate and removal of the residual translations in Lemma~\ref{lem:cube_adjacency_with_colored_slots} apply without change. The new indicators are part of the same fixed color diagonal. Finally integer substitution gives
\[
 A(2Ua+4D+8)\le2^E,\qquad Ua+2D+U2^U3^P+128\le2^Q .
\]
\end{proof}

\begin{lemma}\label{lem:recursive_cube_bounds_in_positive_characteristic}
In positive characteristic the cube bounds of Lemma~\ref{lem:cube_adjacency_by_poisson_sampling} hold also in the following rows.
\[
\begin{array}{rrrr|rrrr}
 U&V&E&Q&U&V&E&Q\\\hline
 364&142&98&503&1105&250&118&1636\\
 450&146&101&809&1200&300&125&1561\\
 500&156&103&859&3416&500&138&4770\\
 520&156&104&1050&4369&500&142&8494\\
 550&163&105&910&5494&900&151&6245\\
 900&250&117&1260&12670&1105&156&19562\\
 &&&&120100&3416&184&237815\\
 &&&&200753&4369&191&462979
\end{array}
\]
\end{lemma}
\begin{proof}
Proceed in increasing order of $U$. Use Lemma~\ref{lem:cube_adjacency_by_poisson_sampling} or the preceding bound here at $V$. For $U=364,450,520,550$ use the parameters of the last table in the proof of Lemma~\ref{lem:cube_bounds_with_unequal_row_capacities}. For $U=900,1200,5494$ take the corresponding rows of Lemma~\ref{lem:cube_bounds_from_binary_matching}. For the remaining values take the rows of Lemma~\ref{lem:cube_bounds_with_binary_slot_colors}. These constructions use the child only for the cube with index at most $V$ or to handle the initial range directly. The reserve at $V$ is unchanged and the new exponents there are at least $67$ for the binary flips and $84$ for the rows of Lemma~\ref{lem:cube_bounds_from_binary_matching}. In particular the cost hypothesis of Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} holds.
With $A,P,a,n$ from the indicated rows, let $J:=A(2t+1)$ for Lemma~\ref{lem:cube_bounds_from_binary_matching} and $J:=A$ otherwise. Substitution of the child exponent $E_0$ gives
\[
 J(2Ua+2P(1+\lceil\log P\rceil)41n2^{E_0}+20P^2)\le2^E .
\]
Indeed the child exponent decreases by $3,4,4,4$ for the four rows of Lemma~\ref{lem:cube_bounds_with_unequal_row_capacities}, by seven on the three rows of Lemma~\ref{lem:cube_bounds_from_binary_matching} and by four or seven on all remaining rows. Substituting in the full expression includes the terms independent of the child cost.
\end{proof}

\begin{lemma}\label{lem:cube_bounds_from_binary_matching}
Over fields of positive characteristic the conclusion of Lemma~\ref{lem:cube_adjacency_with_colored_slots} holds also for the following rows.
\[
 \begin{array}{rrrrrrrrrr}
 U&r&b&A&j&c&n&V&E&Q\\\hline
323&4&19&16&122&140&9&156&102&400\\
340&4&20&16&127&145&14&156&103&417\\
364&5&14&14&122&140&9&156&104&503\\
408&4&24&16&147&165&10&182&108&485\\
425&4&25&16&152&170&15&182&109&502\\
442&5&17&14&140&159&7&182&109&581\\
468&5&18&14&146&165&10&182&110&607\\
494&5&19&14&152&171&16&182&111&633\\
520&5&20&14&158&177&8&200&114&764\\
550&7&11&10&153&174&7&200&114&910\\
572&5&22&14&170&189&10&208&116&712\\
600&7&12&10&161&182&11&200&116&960\\
650&7&13&10&169&190&11&208&118&1010\\
700&7&14&10&177&198&4&250&123&1060\\
900&7&18&10&209&231&13&250&124&1260\\
1200&7&24&10&257&279&14&300&132&1561\\
1235&8&19&10&253&276&12&300&133&1766\\
2080&8&32&10&370&394&13&425&143&2612\\
3116&9&38&9&480&505&12&550&150&3866\\
5494&9&67&9&770&797&8&900&158&6245\\
9272&11&76&9&1055&1083&10&1200&168&10628\\
12336&16&48&9&1101&1131&11&1235&172&16462\\
17000&13&100&9&1594&1624&4&2080&179&19225\\
26390&17&91&9&1957&1989&3&3116&188&31335\\
106934&29&127&9&4695&4732&7&5494&201&131369\\
197280&37&144&9&6894&6933&3&9272&215&247988\\
 \end{array}
\]
\end{lemma}
\begin{proof}
Read the table from top to bottom, using the row at $V$ in Lemma~\ref{lem:cube_adjacency_with_colored_slots} or earlier in this table. Write $E_0,Q_0$ for its exponents. Put
\[
 t:=r^2+1,\quad P:=rt,\quad U=bt,\quad a:=2^{b+r},\quad D:=Pa^{r+1},
 \qquad j:=\lceil\log D\rceil .
\]
For $d<t$ use the row at $V\ge t$. Otherwise repeat the binary matching and slot routing of the case $n>0$ of Lemma~\ref{lem:cube_adjacency_with_norm_graphs}. Its overlap test is
\[
 4000\sum_{i=0}^t\binom ti 2^{P-ri+\lfloor i(i-1)(i-2)/(r^3-r)\rfloor}<999A2^P
\]
by integer substitution, giving at most $A(2t+1)$ assignments. We give a different implementation of the degree-$P$ middle map with the same diagonal $G$.

Write $H_i$ for the elementary symmetric polynomial of degree $i$ in the $D$ commuting square-zero color rises, so $H_0=I$. The desired operator is
\[
 \sum_{i=0}^P(-1)^iH_{P-i}G H_i .
\]
In characteristic $p$ put $q_i:=p^{\nu_p(i)}$ for $1\le i\le P$. Then
\[
 H_i=\binom i{q_i}^{-1} H_{q_i} H_{i-q_i}.
\]
Indeed repeated rises vanish and every surviving monomial occurs $\binom i{q_i}$ times. This coefficient is a unit by taking degree $q_i$ in $(1+X^{q_i})^{i/q_i}$. Form all $H_i v$ for the input $v$ by increasing $i$. To apply the left factors start accumulators $w_j:=(-1)^{P-j}G H_{P-j}v$. In decreasing order of $j$ from $P$ to $1$ add $\binom j{q_j}^{-1}H_{q_j}w_j$ to $w_{j-q_j}$. This preserves $\sum_{i=0}^j H_iw_i$ after removing the processed term, by commutation. The final $w_0$ gives the desired output.

Use Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} with $D$ variables for each $H_{q_i}$, as $q_i\le P\le\sqrt D$. This takes $q_i$ sparse maps of degree at most
\[
 D(j+1+(P-2)(j+1)^2/4)\le2^c
\]
in either direction. The total count is at most $2P(1+\lceil\log P\rceil)$, since $\sum_{i=1}^P q_i\le\sum_{p^h\le P}p^h\lfloor P/p^h\rfloor$ with $h$ starting at zero. Use the largest required coefficient space throughout. Its side is a power of $p$, divisible by the side needed for every smaller power, and every completed power restores the coefficient register. Together with the colors the side $N$ satisfies $\log(2N)\le m:=1+DP\lceil\log P\rceil+D$, since for $p>P$ only the scalar case is needed. Use a binary register of length twelve plus the ceiling of the logarithm of the coefficient side. Group it into complete copies and pad the last incomplete copy with zeros, projecting back only after the entire pencil power restores the register. This costs a factor at most $1+2^{-12}$.

Take $\sigma=2^c$ in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency}. The table has $c\ge5n$, $E_0\ge70$ and $l:=c+\lceil(c+1)/n\rceil\le V$. Thus $41n2^{E_0}$ covers each sparse operation including rounding, since $40.1(1+2^{-12})<41$. All other diagonal operations, additions and scalar factors fit $20P$ per entry per assignment. In addition to the slot, color and path bits use the coefficient register, one set of sparse sites and one child reserve. The cost and space comparisons by substitution are
\[
\begin{split}
 A(2t+1)(2Ua+2P(1+\lceil\log P\rceil)41n2^{E_0}+20P)&\le2^E,\\
 Ua+D+U2^{U+P}+2^{l+9}+2^cm+m+2^{Q_0}+100&\le2^Q .
\end{split}
\]
\end{proof}

\begin{lemma}\label{lem:intermediate_cube_space_bound}
For cube adjacency at index $d$ in Lemma~\ref{lem:exact_flip_sums_and_sparse_maps}, the reserve may be replaced by $2^{1.84d}+2^{7\cdot2^{17}}$ bits. For $d\le 2^{1102}$ this also gives cost at most $2^{20000}$ per entry. For $d\le2^{40}$ the cost is at most $2^{1440}$ per entry.
\end{lemma}
\begin{proof}
Through $2^{17}$ use Lemma~\ref{lem:exact_flip_sums_and_sparse_maps}, at cost at most $2^{7801}$. Above this cutoff put $w:=\log d$ and divide the rows into $b:=\lfloor1.68d^{1/3}\rfloor$ nearly equal blocks. Use the unions of one to three blocks as in the proof of Lemma~\ref{lem:cube_tail}, with $a=d$ slots per row. Set
\[
 P:=(b^3+5b)/6,\quad D:=P d^{3\lceil d/b\rceil},
 \quad B:=1+\lfloor P(\log P)/2\rfloor .
\]
Since $d^{1/3}>50.79$, we have $b\ge1.66d^{1/3}$ and $.76d\le P\le.791d$. With $i$ whole blocks agreeing the number of common colors is $v=(i^3+5i)/6\le iP/b\le3i\lfloor d/b\rfloor$. Under the tilt of Lemma~\ref{lem:cube_planes} the expectation of $2^v$ is at most $(1+(16/(d+1))^{\lfloor d/b\rfloor})^b\le2$, since $\lfloor d/b\rfloor\ge2$ and $b\le d$. The normalization is $(1+1/d)^d\le\exp(1)$, so $h=3$ suffices.

Use the one-bit routing of Lemma~\ref{lem:cube_step}. Conditional on a move, the source slot weight has variance $d(d-1)/4$. The window of radius $d$ about its mean misses at most $1/4$ of the acting sources. With conflict probability at most $1/2$ this gives at most $2^{h+4}(2d+1)$ assignments by choosing a most frequent weight. Pad the colors to $D$ bits. Apply the Horner calculation of Lemma~\ref{lem:cube_adjacency_with_norm_graphs} using $B$ coefficient coordinates directly, since the precision $1+b_P$ defined as in Lemma~\ref{lem:sparse_evaluation_of_weighted_rise_jets} is at most $B$. Indeed $b_P=0$ in characteristic zero, and $b_P\le(1-1/p)P\log_p P\le P(\log P)/2$ in characteristic $p>0$.

On these coordinates each of the $2P$ applications of $Y(1+z)$ modulo $z^B$ is a scalar matrix of degree at most $DB$ and side $B2^D$. Use Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $n=8$ and $c:=\lceil\log(DB)\rceil\ge40$. For a child cost bound $A\ge2^{70}$ each application costs at most $42\cdot2^{16}BA$ per original entry. The extractions, diagonal scalings, monomial shifts and additions use at most $8B$ further gates per application per entry, and the two subset sums use at most $2d^2$ per assignment. Since $B\ge d$, this gives one recursive index $l$ and cost multiplier at most $2^K$, with
\[
 \begin{split}
 l&=c+\lceil(c+1)/8\rceil\le 2.05w d^{2/3}\le .687d,\\
 K&:=13+\log((2d+1)PB)+16+\log50\le 3w+\log(w+4)+50.
 \end{split}
\]
Indeed $3\lceil d/b\rceil\le1.81d^{2/3}$, $\log(PB)\le2w+\log(w+4)$ and $l\le9c/8+2$. The first bound gives
\[
 \frac{1+l}{1+d}\le 2.05w2^{-w/3}+2^{-w}\le .687\cdot2^{-(w-17)/5}
\]
by substitution at $17$ and logarithmic differentiation. Thus $K\le400\log((1+d)/(1+l))$, proving the original cost bound by induction. The parent and site bits before the recursive reserve are bounded as in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} by
\[
 2^d+d^2+D+d2^{d+P}+2^{l+9}+DB(1+D+\log B).
\]
Since $D\le DB\le2^l$ and $\log B\le D$, each term as well as $2^{1.84l}$ is at most $2^{1.80d}$. Their sum fits $2^{1.84d}$. The fixed additive allowance passes down once.

From $w\le1102$ successive upper bounds for $\log l$ by rounding $2w/3+\log(2.05w)$ up to multiples of $1/4$ are
\[
\begin{gathered}
746,\ 508,\ 348.75,\ 242,\ 170.5,\ 122.25,\ 89.5,\ 67.25,\ 52,\\
41.5,\ 34.25,\ 29,\ 25.25,\ 22.75,\ 20.75,\ 19.25,\ 18.25,\ 17.5,\ 17 .
\end{gathered}
\]
Summing $\lceil3w\rceil+\lceil\log(w+4)\rceil+50$ from $1102$ through $17.5$ along these bounds gives $12116$. Adding $7801$ proves the second estimate.

For $w\le40$ stop at the same cutoff, now using $U=196800$ in Lemma~\ref{lem:cube_adjacency_with_norm_graphs} at cost at most $2^{262}$ with reserve at most $2^{229624}$ bits, within the fixed allowance. Starting at $40$ the rounded logarithms after reduction are
\[
 33.25,\ 28.5,\ 25,\ 22.5,\ 20.75,\ 19.25,\ 18.25,\ 17.5,\ 17.
\]
The same sum through $17.5$ is $1176$, giving the last bound.
\end{proof}

\subsection{Prime-radix phases on short lists}
\begin{lemma}\label{lem:subset_shears_for_commuting_transfers}
Let $2^{12}\le d\le\nu$ and partition an array into spaces $H_S$ indexed by subsets $S$ of $\{1,\ldots,d\}$, possibly of different dimensions. Let $T_i$ commute and map $H_S$ to $H_{S\cup\{i\}}$ for $i\notin S$, killing $H_S$ otherwise. Use
\[
 q:=ap^j\le\sqrt d,\qquad 1\le a\le p,\quad j\ge0
\]
with integral $a,j$. Suppose the following costs hold.
\begin{itemize}
\item Each $\sum_i C_i\otimes T_i$ for the matrices of Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} through power $q$ costs at most $A$ per entry.
\item On a common order of length $h:=\ell_{\rm ord}$ with $h=1$ or $h\le 2^{-40}q$, suppose $Y_i=T_i+D_i$ has the same subset transitions, with $D_i$ strictly forward on this order and commuting with $T_j$ for $j\ne i$. The cost on each transition is at most $I/2$ times the sum of its input and output dimensions, including the order.
\item Fixed prime-field linear maps of side at most $2d\lceil\log(2d)\rceil$ cost at most $B$ per entry, padding to the larger side.
\end{itemize}
Here the exact $T_i$ leave the order intact. Then $Z:=\prod_i(I+T_i)$ can be applied exactly at cost per entry at most
\[
 .668q A+40q+(d/q)(cI+8(B+1)),\qquad
 c:=\begin{cases}.501&h=1,\\1.001&h>1.\end{cases}
\]
Use the same coefficient and batching spaces as Lemma~\ref{lem:active_involution_product_cost}. With $h=1$ the entire assertion also holds on the diagonal of a further common triangular order.
\end{lemma}
\begin{proof}
Write weight for $|S|$ and put $n_S:=d-|S|$. Use $q$ independent signals and extension degree $f:=\lceil\log(4d)\rceil$ as in Lemma~\ref{lem:positive_projection_gap}, so all scalar operations over the extension act on $f$ copies by prime-field matrices. Here and below signals repeat independently of the occupied factors used within pencil calls. Let $M$ be a Cauchy matrix of $d+2q$ rows and $d+q$ columns over this extension. Indeed $2d+3q\le4d$, so take disjoint sets of distinct row and column points and use the reciprocal differences. Every square submatrix is invertible, since a combination of $r$ columns vanishing at $r$ points gives after clearing denominators a polynomial of degree below $r$ with $r$ roots. Evaluating the zero polynomial at each column point gives the assertion. Let $R$ consist of the last $q$ rows of $M$.

First describe a system for the desired output $Zv$ on the $q$ input signals $v$. Use $d+q$ vectors $w_i$ with one extension coordinate each. At $S$ the incoming values for $i\in S$ are obtained by applying $Y_i$ to $w_i(S\setminus\{i\})$. The other $n_S+q$ entries are free, including the last $q$ at every subset. Prescribe
\[
 (Mw)_k(S)=0\quad(1\le k\le n_S),\qquad (Rw)(S)=(Zv)(S).
\]
These conditions uniquely determine $w$ by increasing weight, using the square submatrix on the free columns. This description uses the desired output only for verification.

As in Lemma~\ref{lem:positive_projection_gap} use hats for application of $Z^{-1}$. The zero conditions still hold with hats, since for fixed $k$ they are imposed on a family closed under subsets. The last equations become $R\widehat w=v$. For $i\le d$ let $u_i$ be the part of $w_i$ on sets missing $i$. Then
\[
 \widehat w_i=Z^{-1}(I+Y_i)u_i=(I+D_i)\prod_{j\ne i}(I-T_j)u_i ,
\]
since $T_iY_i=0$. The product before $I+D_i$ remains supported on sets missing $i$. Thus the hatted incoming rule uses $D_i$ in place of $Y_i$. In particular the hatted system uniquely determines $\widehat w$ from $v$, with dependence along any path through at most $h-1$ transfers since each advances the order strictly.

We will first obtain
\[
 b_k(S):=(M\widehat w)_k(S)\qquad(n_S<k\le n_S+q).
\]
When $h=1$ the hatted system has zero incoming entries and this is one fixed scalar map at each address. For $h>1$ partition the weights into consecutive blocks of $4096h$ weights with a common shift, clipping at the ends. Enlarge each block by the preceding $h-1$ weights where available. On each enlarged interval apply the system with all transitions restricted to that interval. The identities just proved hold there, since insertions only raise weight, so restrictions preserve all required commutations and the subset argument inside the interval. In particular a prescribed zero row still vanishes on passing to hats. On the original block the hatted solutions agree with the full ones, since every path of dependence is contained in its enlarged interval.

To execute this local calculation first apply the restricted $Z$ to the interval inputs. Solve the unhatted system by increasing weight with those known returns, and form the next $q$ rows $(Mw)_k(S)$ for $n_S<k\le n_S+q$. Apply the restricted $Z^{-1}$ separately for these row indices and keep the results on the original block. More precisely, for each fixed $k$ only the weights with
\[
 k-q\le n_S\le k-1
\]
are needed. At lower weights outside this range the row vanishes by the first equations, and higher weights cannot contribute. For any given residue of $k$ modulo $q$ these ranges are disjoint, so place the rows in $q$ coordinates by residue. One interval calculation of the inverse then gives all the required $b_k$, using the intersections of the displayed ranges with the enlarged intervals and processing alternating blocks separately.

Now apply $Z$ to the $b_k$ globally in the same residue coordinates and with the same displayed ranges. This gives $(Mw)_k(S)$ for $n_S<k\le n_S+q$ since again the earlier omitted entries of the hatted row vanish. Thus the first $n_S+q$ rows of $Mw$ are known at every $S$. Use these rows to solve the unhatted system by increasing weight, applying $Y_i$ on the incoming transitions. The square submatrix on the free columns is invertible, so this recovers the very same $w$ by induction. Return $Rw=Zv$.

For the global calculation, give row $k$ at $S$ the local index $r:=k-n_S$ in $\{1,\ldots,q\}$. This is a permutation of the residue coordinates separately at every subset. Let $J$ shift this index up by one, killing the last position. It acts only on the signal index and leaves the extension coordinates intact. An insertion decreases $n_S$ by one, so keeping $k$ fixed increases $r$ by one. Thus the required global operation on these coordinates is exactly
\[
 \prod_i(I+J\otimes T_i).
\]
In particular the reindexing is valid also at the two extreme subset weights. All intermediate insertions of a product with both ends in range stay in range.

Use the digit expansion in Lemma~\ref{lem:active_involution_product_cost} through total degree $q-1$, since $J^q=0$. For $\delta=p^l$ with $0\le l\le j$ let $m_l=p-1$ if $l<j$ and $m_j=a-1$. The factor for this digit is
\[
 \sum_{b=0}^{m_l} J^{b\delta}\otimes e_\delta(T)^b/b! .
\]
To form the $b$-th power from the preceding one for $b\ge1$, only the original indices $1\le r\le q-b\delta$ are needed. On each such index use the $\delta$ consecutive pencil calls of Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} on the entire subset array, and place the result at $r+b\delta$. Indeed the preceding value is present at $r+(b-1)\delta$ and the pencil acts identically at every index. Accumulate the scaled outputs separately and retain the unscaled powers for the next multiplication. The coefficient register is restored after each complete power of the pencil. Begin the next digit with the accumulated array on all $q$ indices. All savings come from omitting entire copies of the pencil.

In units of one pencil on all $q$ indices the total is
\[
\begin{aligned}
 \sum_{l=0}^j\sum_{b=1}^{m_l}p^l(1-bp^l/q)
 &=q-1-\frac{a(a-1)p^{2j}+\frac p{p+1}(p^{2j}-1)}{2q}\\
 &\le q-1-\frac{q^2-1}{3q}\le 2q/3 .
\end{aligned}
\]
The equality sums the geometric series for $l<j$. The first inequality uses $p/(p+1)\ge2/3$ and $(a-1)(a-2)\ge0$. This counts actual copies of the full pencil, including when $q=1$, for which the operation is the identity.

For $h>1$ the two local interval calculations in each of two colors still use the general cutoff estimate of Lemma~\ref{lem:active_involution_product_cost}, at most $2\cdot4097h$ calls each. Mask the inputs outside the intervals and at the last weight of each interval before an insertion. Since the weight increases by one this works even for adjacent intervals and different masks on different signals. The inverse uses conjugation by the weight sign.

Round the coefficient register as in Lemma~\ref{lem:active_involution_product_cost} and use separately the binary register of size at least $4096d\lceil\log d\rceil$ there for the $qf$ copies, padding incomplete batches with zeros. The entire computation returns independent outputs on these copies, and complete coefficient powers restore their register. Since $qf\le d\lceil\log d\rceil$, each rounding costs at most a factor $1+1/4096$. Thus the pencil charge is at most $.668qA$ since $(1+1/4096)^2(2/3+8\cdot4097/2^{40})<.668$. The scalar accumulations and signs fit $40q$, using at most $2(q-1)$ operations for the global digits before rounding and the interval estimate in Lemma~\ref{lem:active_involution_product_cost} for the local calls.

At each subset the scalar solve and formation of the needed rows compose into one prime-field map of side at most $(d+2q)f\le 2d\lceil\log(2d)\rceil$. Including the global solve there are at most three such maps per address, which fit $8(d/q)B$ after sharing over $qf$ copies. For fixed $i$ the sum of the endpoint dimensions over its transitions is exactly the full dimension. Thus the global transfer cost per entry is at most $(1+1/4096)(d/q)I/2$. When $h>1$, average the local charge over shifts uniform modulo $4096h$. Each transition has expected local multiplicity at most $1+1/4096$, by counting enlarged intervals containing its source. Some fixed shift therefore gives total charge at most
\[
 (1+1/4096)(2+1/4096)(d/q)I/2<1.001(d/q)I.
\]
This choice is independent of the input. When $h=1$ and calls are triangular on a further common order, repeat all other operations identically on it and use the entire calculation on the diagonal.
\end{proof}

\begin{lemma}\label{lem:positive_shear}
Use Lemma~\ref{lem:subset_shears_for_commuting_transfers} with $\ell_{\rm ord}=1$, $Y_i=T_i$ and any $1\le d\le\nu$, with the pencil calls available through $\sqrt d$. Put $A=A_0+A_1$, $I=I_0+I_1$ with positive leading terms and nonnegative remainders, and let $\epsilon:=\sqrt{I_0/A_0}\le1/32$. Then $Z$ costs at most
\[
 \sqrt d(1.23\sqrt{A_0I_0}+1.1\epsilon A_1+17\epsilon^{-1}(I_1+B+1))
\]
per entry, on the same spaces and also on a common triangular diagonal.
\end{lemma}
\begin{proof}
Write $y:=.866\epsilon\sqrt d$. If $y<2.1$, apply the $I+T_i$ directly, at cost at most $d(I/2+1)$ by the endpoint count in Lemma~\ref{lem:subset_shears_for_commuting_transfers}. This suffices since $2.1/.866<2.43$, and covers in particular $d<2^{12}$. Otherwise $d\ge2^{12}$. Take $q$ nearest to $y$ on a logarithmic scale among the choices of Lemma~\ref{lem:subset_shears_for_commuting_transfers}. Successive distinct choices have ratio at most two, so for $t:=q/y$ we have
\[
 \max(t,1/t)\le\sqrt2,\qquad t+1/t\le3/\sqrt2,\qquad q\le\sqrt d.
\]
In Lemma~\ref{lem:subset_shears_for_commuting_transfers}, after division by $\sqrt d$, the coefficients of $A,I$ are bounded respectively by $.579t\epsilon$ and $.579/(t\epsilon)$. Since $.579\cdot3/\sqrt2<1.23$, $.579\sqrt2<1.1$, and $8\sqrt2/.866+40\sqrt2\cdot.866\epsilon^2<17$, the stated estimate follows.
\end{proof}

\begin{lemma}\label{lem:traversal_cost_with_remainder_terms}
In Lemma~\ref{lem:active_involution_product_cost} let $A=A_0+A_1$, $I=I_0+I_1$ with positive leading terms and nonnegative remainders, and let $\epsilon:=\sqrt{I_0/A_0}\le1/32$. With the same spaces and call types the cost per entry is at most
\[
 \sqrt d(3.69\sqrt{A_0I_0}+4\epsilon A_1+
 52\epsilon^{-1}(I_1+B+1)).
\]
\end{lemma}
\begin{proof}
On the subset bits use $T_i:=\partial_i^+\Omega_i$ in Lemma~\ref{lem:positive_shear}. The transition between each two neighboring spaces uses $\Omega_i$ on one of the two equal spaces, so the bound $I$ has exactly the required normalization. Only powers through $\sqrt d$ are needed. Use the unprojected identity of Theorem~\ref{thm:positive_ordered_product},
\[
 \prod_i\Omega_i=\mathcal C Z\mathcal E(\mathcal C Z\mathcal C)(\mathcal E Z\mathcal E).
\]
Thus three applications suffice, and up to three signs per entry fit the remaining allowance since $\epsilon\le1/32$. All arguments also hold on the common triangular diagonal.
\end{proof}

\begin{lemma}\label{lem:low_rank_prime_radix_digit}
For $\varpi=\ell$ there is a digit as in Lemma~\ref{lem:digit_construction_for_cyclic_phases} of side $d\le273^2$, with scalar rank factorization of inner size $r\le d/256$ and $6006$ cells per row. Its controlled directions split into at most $441$ classes. In each class they use at most $26$ coordinates on which the skew form vanishes. The off-diagonal operations together with a pure rise admit a pairing of shift and character factors with at most $86428$ labels and a marker of size $1785$ per row. The number of labels bounds degrees in either direction before testing the selection bits.
\end{lemma}
\begin{proof}
For $p=2$ take the cyclic group of order $273$ and the set
\[
 S:=\{0\}\cup\{17+16a+17b:0\le a,b<16,
                 a,b\text{ have disjoint binary supports}\}.
\]
Its indicator satisfies $f(i+17)=f(i)+f(i+1)$ modulo two. Also $|S|=82$, $S\cap(-S)=\{0\}$ and $S$ contains no nonzero multiple of $21$. For an explicit finite check start with $U=\{0\}$ and for $j=0,1,2,3$ replace $U$ by $U\cup(U+16\cdot2^j)\cup(U+17\cdot2^j)$. Adjoin zero to $17+U$ to give $S$. Counting the entries of $S$ by residues modulo $21$ gives
\[
 (1,3,3,5,3,4,5,6,3,4,4,3,5,4,6,4,3,4,4,4,4).
\]
For $i=0,\ldots,272$ the sums of $f(i)f(-i)$ and
$(f(i+17)+f(i)+f(i+1)\bmod 2)$ are $1$ and $0$, respectively, with arguments reduced modulo $273$. Thus $A_0=(f(u-v))_{u,v}$ has rank at most $17$ by the recurrence. Use $A=A_0\otimes A_0$, so $d=273^2$, $r=17^2$.

Let $K$ be the integer skew matrix with $K_{uv}=1$ for $u-v\in S\setminus\{0\}$, minus one for reversed pairs and zero otherwise. Use a block diagonal matrix $B$ with $22$ copies of $K$, one initial block and one for each residue modulo $21$. For a digit $v=(x,y)$ take $p_v$ with units at $x$ in the initial block and $y$ in the block of $x\bmod21$. On a supported nonidentity transition $v\to u$ we have $p_u^{\mathsf T}Bp_v=1$. Indeed if $x$ changes the second units have distinct blocks, and otherwise only the second units contribute. For fixed residues of $x,y$ only $26$ coordinates occur and the form vanishes there.

For odd $p$ take $d=256$, $A$ all ones, $r=1$, the standard unit vectors $p_v$ padded to length $6006$ and the skew matrix with all entries one above the diagonal. Both orientations give one modulo $\ell=2$. Take singleton classes. In either case put
\[
 \mathcal S_v e_z:=\psi(\lambda,p_v^{\mathsf T}Bz)e_{z+p_v\mu}.
\]
Use the erasure $\mathcal R$ obtained by conjugating $A\otimes I$ by these operators. Exactly as in Lemma~\ref{lem:digit_construction_for_cyclic_phases}, $\upsilon(I-\mathcal R)$ has zero diagonal and each supported edge has, besides its scalar, the shift by $h\mu$ and character $\psi(\lambda,h^{\mathsf T}Bz)$ with $h:=p_v-p_u$. The algebra only uses the skew value modulo $\ell$. Each nonzero direction has a unit coordinate.

For the direct pairing in characteristic two partition the edges changing $x$ by its nonzero difference and the residue of the second difference modulo $21$. Within such a class separate components by the source $x$ and source residue of $y$. These data are determined also at the target. The directions within one component are mutually orthogonal for $B$. Their initial components are identical and their two further blocks are distinct, with fixed residues in each. For a second difference residue occurring $n$ times in $S$, number the at most $13n$ edges in each component, reusing numbers between components. For edges changing only $y$ use its exact difference as class and each edge as a component. For odd $p$ likewise use the difference modulo $256$. With one class for a pure rise, the class and label counts are bounded respectively by
\[
 81\cdot21+81+1=1783,\qquad 81\cdot13\cdot82+81+1=86428 .
\]

Use one intermediate marker per class and the two moves $0\to c$, $c\to1$ in each factor. A label gives the class and edge number. In the shift factor use all edges of that number with their digit maps and scalars. In the character factor use their characters without changing digits, testing the component on each move. Explicitly, for a component containing an edge of this number, enable that edge's character on \emph{all} its component's source digits on the first move and on \emph{all} its component's target digits on the second. Give zero on components lacking such an edge. This is unambiguous since the components are disjoint at either endpoint. In a mixed product different classes give zero on collisions. For a common class, a shift edge and a character label either miss each other's component in both orders or meet it in both orders. In the latter case the character uses the same direction at both endpoints and is preserved by the shift by orthogonality. Thus the factors commute across labels and lists. Equal labels give the required full rises, with identity actions for the pure rise. Each fixed label is a weighted partial permutation in each factor after the cell changes on the shift side, proving the degree assertion.
\end{proof}

\begin{lemma}\label{lem:prime_radix_marker_parameters}
For integers $k\ge96$ define $Q,w,R,\eta,\tau$ by
\[
\begin{array}{c|ccccc}
 k& Q&w&R&\eta&\tau\\ \hline
 k<395&\max(1,\lfloor k/224\rfloor)&\lceil.67k\rceil&w&2&9\\
 395\le k<1150&\lfloor k/224\rfloor&\lceil.67k\rceil&\lceil.6w\rceil&5&21\\
 1150\le k\le2^{32}&\lfloor k/224\rfloor&\lceil.67k\rceil&640&
 \lceil.007k\rceil&\lfloor.022k\rfloor\\
 k>2^{32}&\lfloor k/136\rfloor&\lceil.66k\rceil&R_*&
 \lceil.0015k\rceil&\lfloor.006k\rfloor
\end{array}
\]
where $R_*:=\max(4096,\lceil w/2^{36}\rceil)$. Put
\[
 \begin{aligned}
 m&:=\lfloor(w-Q)/3\rfloor+1,\qquad
 H:=\begin{cases}1&Q=1,\\ \binom{w+Q}Q&Q>1,\end{cases}\\
 E&:=k+2Q+w+\log H,\qquad M:=\lceil(E+\tau+1)/8\rceil .
 \end{aligned}
\]
Use $g:=32$ for $k<160$ and $16$ otherwise, $u:=\lceil w/g\rceil$, $U:=u$ up to $2^{20}$ and $U:=4u$ beyond. Take $J:=6$ for $k<160$, $5$ for $160\le k\le2^{32}$, and thereafter $6$ if $R=4096$ and $8$ otherwise. Then $M\le m$, with $m-M\ge.004k$ for $1529\le k\le2^{32}$. Writing $a:=\lceil M/J\rceil$, each of the following is at most $2^{2.4k}$.
\[
 \begin{aligned}
 D_1&:=2^{E+w+\eta},\\
 D_2&:=2^{k+2Q}\min(R^a,2^{w+\eta})\binom wa\binom{a+Q-1}{Q-1}273^{2a},\\
 D_3&:=2^{k+2Q+U}\binom{U+Q}Q(1785\cdot86428)^u .
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For $96\le k<8192$ the following upper bounds result by integer substitution, with the last column giving a lower bound.
\[
 \begin{array}{c|rrrr}
 k&\log D_1/k&\log D_2/k&\log D_3/k&m-M\\ \hline
 96\text{ to }159&2.399&2.28&1.93&0\\
 160\text{ to }447&2.375&2.391&2.38&0\\
 448\text{ to }1528&2.399&2.39&2.27&0\\
 1529\text{ to }8191&2.396&2.39&2.23&.004k
 \end{array}
\]
To reproduce these tests start with $H=1$ and if $Q>1$ multiply successively by $(w+i)/i$ for $i=1,\ldots,Q$. Take the least integer $M$ satisfying $2^{8M}\ge 2^{k+2Q+w+\tau+1}H$. Form the other binomials by the same product and test a bound $b/1000$ by $D_i^{1000}\le2^{bk}$.

For larger $k$ use $\log\binom{n+j}j\le (n+j)\log(n+j)-n\log n-j\log j$, increasing in both arguments. Through $2^{32}$ use $w/k\le.670123$, $Q/k\le1/224$ and $1/k\le1/8192$ for roundings. This gives $E/k<1.7178$, $M/k<.21762$ and $a/k<.04365$, hence $m-M>.004k$. The three normalized logarithms are below $2.396,2.38,2.35$ respectively, using $R^a$ in $D_2$. For $D_3$ use $u/k\le.04201$ through $2^{20}$ and $u/k\le.041877$, $U=4u$ above $2^{20}$. Beyond $2^{32}$ use $w/k\le.660001$, $Q/k\le1/136$ and $1/k<2^{-32}$. Then $E/k<1.7331$, $M/k<.2174<m/k$ and $a/k<.03624$ or $.02718$. Use $R^a$ for $J=6$ and $2^{w+\eta}$ for $J=8$. The three logarithms divided by $k$ are below $2.395,2.31,2.35$, respectively. Here the entropy estimate for $\binom wa$ increases with $a$ up to $w/2$.
\end{proof}

\begin{lemma}\label{lem:balanced_partitions_of_marker_slots}
Use Lemma~\ref{lem:prime_radix_marker_parameters}. Divide $M$ into $J$ nearly equal quotas $M_i$, the larger ones first. There is a family of at most $P$ partitions of the $w$ slots into $J$ parts such that every $m$-set contains at least $M_i$ slots in part $i$ for all $i$ in some partition, where
\[
 P:=\begin{cases}
 2^{21}&96\le k<160,\\
 2^{22}&160\le k\le447,\\
 2^{28}&448\le k\le2^{32},\\
 w^{J-1}&k>2^{32}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
In the last case cut into consecutive intervals after the first $M_1$ elements of the set, then after the next $M_2$, and so on. Otherwise take independent uniform colors on all slots. With counts $r_i\ge2$ summing to $m$ the probability on a fixed $m$-set is
\[
 \frac{m!J^{-m}}{\prod_i r_i!}\ge
 m^{-(J-1)/2}\exp(-\frac Jm\sum_i(r_i-m/J)^2).
\]
Indeed use the Stirling bounds with upper correction $\exp(1/(12r_i))$, $\prod r_i\le(m/J)^J$ and $\ln t\le t-1$. The omitted prefactor is at least $J^{J/2}\exp(-J/24)/(2\pi)^{(J-1)/2}>1$.

For $k\le1528$ use balanced counts, larger ones first. They meet the quotas and $\sum_i(r_i-m/J)^2\le J/4$. Since $m\ge22$ the probability is at least $.65m^{-(J-1)/2}$. Its product with $P$ exceeds $w\ln2$ by $m\le .224k+1$, testing at $159,447,1528$ respectively.

For $1529\le k<2^{19}$ we have $.22k\le m\le.226k$. Perturb each balanced count by an integer in $[-t,t]$ with total perturbation zero, for $t:=\lfloor\min(.0008k,.2\sqrt m)\rfloor$. All counts still meet the quotas since $m-M\ge5t$. There are at least $(2t+1)^4/5$ choices. Indeed the central sum is most frequent, since convolution with the interval preserves symmetry and decrease away from zero by subtracting adjacent window sums. Average over the $10t+1$ sums. Thus success has probability at least
\[
 \frac{(2t+1)^4}{5m^2}\exp(-25(t+1)^2/m).
\]
Through $k=12500$ use $2t+1\ge.0012k$ and $25(t+1)^2/m\le1.11$. Above that use $2t+1\ge.355\sqrt m$ and $25(t+1)^2/m\le1.21$. Both give probability greater than $w(\ln2)/P$, by substitution at $1529$ and $2^{19}$ respectively.

For $2^{19}\le k\le2^{32}$ the failure probability is at most
$5\exp(-2(.0008k-1)^2/m)<\exp(-10^{-6}k)$
by the binomial tail bound applied to each quota. Indeed the mean exceeds each quota by at least $.0008k-1$. Thus in all ranges $P$ independent partitions miss a given set with probability below $2^{-w}$, so there is a covering family.
\end{proof}

\begin{lemma}\label{lem:tagged_paths_for_binary_markers}
Use Lemma~\ref{lem:prime_radix_marker_parameters}. For each of $w$ slots use $R$ binary markers, and let a path choose one marker in each slot, acting by simultaneous rises $0\to1$. There are at most $2^{w+\eta}$ paths with $\tau$-bit tags such that a fraction at least $f$ of sources can each be assigned an acting path with a unique predecessor at its target and tag, where
\[
 f:=\begin{cases}
 .609 &k<395,\\ .91&395\le k\le1528,\\ .985&k\ge1529.
 \end{cases}
\]
Uniqueness holds among all sampled paths acting from the retained sources.
\end{lemma}
\begin{proof}
Sample $2^{w+\eta}$ independent uniform paths, each with an independent uniform tag. With $X$ the number of zeros in one slot at a uniform source and $X\ge1$,
\[
 \frac1X\le\frac1{X+1}+\frac1{(X+1)(X+2)}
 +\frac2{(X+1)(X+2)(X+3)}+\frac{30}{(X+1)(X+2)(X+3)(X+4)}.
\]
Indeed the last numerator may be replaced by $6+24/X$ for equality. By the binomial sum, each reciprocal product of length $i$ on the right has expectation at most $(2/R)^i$, with $2/(R+1)$ for the first. Thus $R/(2X)$, counted as zero when $X=0$, has expectation at most $R/(R+1)+2/R+8/R^2+240/R^3\le1+1.2/R$ for $R\ge65$. The same bound with $1+2/R$ holds for $R\ge50$. If all counts are positive the conditional miss probability is at most $\exp(-2^\eta\prod (2X/R))$ with one count per slot. Apply $\exp(-t)\le1/(\exp(1)t)$ and add the cost of a zero count. Also discard sources having an acting path whose target another path of the same tag can reach. As in Lemma~\ref{lem:mixed_partial_markers} each agreement doubles the probability of reverse incidence there. The ordered-pair count therefore gives the last term of the total failure bound
\[
 w2^{-R}+(1+1.2/R)^w2^{-\eta}/\exp(1)+
 2^{2\eta-\tau}(1+1/R)^w .
\]
For $k<395$ we have $R=w\ge65$, $\eta=2$ and $\tau=9$, giving failure at most
\[
 65\cdot2^{-65}+\exp(.2)/4+\exp(1)/32<.391 .
\]
For $395\le k<1150$ use $R\ge159$ and $w/R\le5/3$, giving failure at most
\[
 770\cdot2^{-159}+\exp(1)/32+\exp(5/3)/2048<.09 .
\]
For $R=640$ the last two terms sum to less than $.061$ from $1150$, and less than $.014$ from $1529$. Use $w\le.67k+1$, $\eta\ge.007k$, $2\eta-\tau\le3-.008k$ and $1+t\le\exp(t)$, giving decreasing bounds. Above $2^{32}$ use $w\le2^{36}R$, $R\ge4096$ and $w\le.66k+1$ to get total failure below $.001$. This proves existence by averaging, choosing one successful path per retained source.
\end{proof}

\begin{lemma}\label{lem:paired_shift_and_character_endpoints}
Consider a shift sum $S$ and a character sum $C_0$ paired in the two orders $SC_0,C_0S$. Suppose $S=F^{-1}TF$ with $F$ a Fourier change on a cell array. Use a physical array of the same size as the logical array. Use $r$ pieces of the marker space, placing each separately on assigned sources and restoring it from assigned targets. Assume the pieces partition the logical addresses, both placements are injective on each piece, and their images consist of complete cell fibers. The assignments are independent of the earlier ordered factors and the occupied factors required for a change. Then the total volume of changes, relative to the whole array of entries, is at most $2r+2$. This holds also on a common earlier triangular diagonal, and with sparse substitutions inside $T$.
\end{lemma}
\begin{proof}
On piece $i$ write $P_i$ for placement with zero extension and $Q_i$ for restoration with projection. Write $D_i,E_i$ for the coordinate projections onto the assigned sources and targets in physical coordinates. Thus $D_iP_i=P_i$ and $Q_iE_i=Q_i$. Both projections commute with $F$ and $F^{-1}$ since they select whole fibers. In the two products
\[
 Q_i C_0 F^{-1}T F P_i,\qquad
 Q_i F^{-1}T F C_0 P_i
\]
evaluate the rightmost $F$ of the first product only on $D_i$ and the leftmost $F^{-1}$ of the second only on $E_i$. In the first case fill the other outputs by zeros. In the second discard the other inputs of that change. Keep the other two changes in full. This argument needs no commutation of $C_0$ or $T$ with either projection. It allows arbitrary coefficients and either sign between the products.

Each endpoint uses total volume one, since the ranks on either side sum to the number of logical entries. If there are $J$ ordered copies, count all $J$ physical copies together. In particular, unused places in a set assigned to one logical index cost nothing at that endpoint. Conditional permutations of rows of cells and digits are outside the displayed changes and carry entire fibers to entire fibers. They need not commute with the changes.

Each retained fiber uses the supplied implementation with all its own occupied factors. On earlier ordered factors the selection is constant. Thus the restricted calls remain triangular and the displayed calculation holds after taking the earlier diagonal. It preserves the entire resulting map on the new indices, including off-diagonal terms. All intervening sparse sums can be kept unchanged, including both orders of an inserted pairing inside $T$. No additional selection bits, sparse operations or independent factors are needed.
\end{proof}

\begin{lemma}\label{lem:prime_radix_direct_monomials}
In the prime-radix setting of Lemma~\ref{lem:positive_row_share} take at most $2^{k+2Q}$ lists of $Q$ phases on $L$, each with one weighted partial permutation. Use Lemmas~\ref{lem:prime_radix_marker_parameters} and~\ref{lem:low_rank_prime_radix_digit}. Consider a sum of direct monomials in the operators $\upsilon(I-\mathcal R)$ on a prescribed row in each slot, with nondecreasing columns on their active slots and at most one term per list and such pattern. The prescribed rows may depend on a common unchanged marker source. Put
\[
 R':=\lceil1.82\cdot1784u\rceil,\qquad V:=6006uR'\log|L|,\qquad
 G:=\begin{cases}2g^2&k\le2^{20},\\320&k>2^{20}.\end{cases}
\]
Provide $R'\ge R$ rows per slot, each with the digit, cells and local marker of Lemma~\ref{lem:low_rank_prime_radix_digit}. With padding to $u$ slots per group the sum uses at most $28G$ exact Fourier changes at width $V$, sparse calls of degree at most $2^{2.4k}$ of total relative volume below $2^{22}$, and at most $2^{22}$ other weighted operations per entry.
\end{lemma}
\begin{proof}
Divide the slots into $g$ nearly equal consecutive groups. Pair on a balanced binary tree as in Lemmas~\ref{lem:grouped_walsh_operations_with_marker_rises} and~\ref{lem:positive_ternary_share}, using signed flips in odd characteristic or rises and falls in characteristic two. At fixed frequency the groups commute across indices since they preserve the prescribing source and act on disjoint slots. At each split pass all controls, scalars and inherited selections to the left. Use the restriction of list and pattern to the right as key, retaining the list in full. Thus on the right take one term per distinct such key carrying only the new selector, and on the left carry the corresponding selector with the original index. There are $g^2$ group occurrences with repetitions.

At each group separate the inherited factors by one further pairing against a sum indexed by distinct local keys of list and local pattern. This gives at most $2g^2$ local sums. For $k>2^{20}$ omit the separation when the inherited index concerns at most four groups. In each subtree of four groups only the leftmost group can retain a longer index, since a right turn resets it. Thus there are at most $16(12+4\cdot2)=320$ local sums. The inherited factors in the unseparated case travel with the shifts below.

For each local sum repeat Lemma~\ref{lem:local_paths} with marker alphabet $D:=1785$ and $u$ slots including unused slots for padding. Use $\lfloor .4/\theta\rfloor$ uniform paths with $\theta:=D^{-u}$. Each agreement multiplies the conditional incidence probability by $D$, so
\[
 (1+(D-1)/R')^u\le\exp(1/1.82)<1.733=:C .
\]
The matching estimate of Lemma~\ref{lem:walsh_join} gives fraction at least
$.999(\exp(-.4C)-\exp(-.8C))/C>1/7$
since $\theta\le1785^{-2}$. On seven pieces permute the local markers to matched sources, and permute the prescribed rows of digits and cells to the matched rows. Restore at the matched targets. These permutations are independent of all monomial indices. All selected rows make full rises including inactive slots, so the matching isolates exactly the required action.

Use the paired shifts and characters of Lemma~\ref{lem:low_rank_prime_radix_digit} on all selected rows with one label per slot. Pair once on the extended indices, giving four changes on the whole cell array of the group. The inherited factors commute with the characters since the prescribing markers are unchanged and local markers are separate. This gives $7\cdot4G$ changes. Before adjoining the paths and labels, each split or inherited selection uses at most $2^E$ indices. A local sum has an index on at most $U$ slots, with patterns counted by choosing active slots then weakly increasing columns. Including paths and labels gives at most $D_3$ of Lemma~\ref{lem:prime_radix_marker_parameters}, bounding both degrees before testing selectors. For the volume and scalar bounds there are fewer than $2g^2$ tree splits and separations and at most $7G$ local pieces. Even charging $40$ calls or weighted operations each for both orders, masks, sums, scalings and inverses gives less than $2^{22}$.
\end{proof}

\begin{lemma}\label{lem:controlled_prime_radix_phase_lists}
Use the lists and parameters of Lemma~\ref{lem:prime_radix_direct_monomials} with $1\le\rho\le Q$, $\rho^2$ integral. Define
\[
 \begin{aligned}
 \xi&:=\max(wR,2\rho^2)\log|L|,\qquad
 A_*:=\begin{cases}1.65&k<395,\\1.1&395\le k\le1528,\\1.02&k\ge1529,\end{cases}\\
 W&:=2(2^{J+1}-2)\cdot 2\cdot512\cdot441\sqrt{26}+10,\\
 K&:=2\cdot2^J(2^{J+1}+2^J-2),\qquad
 S:=K P+2^{31}+100w,
 \end{aligned}
\]
where $P$ is from Lemma~\ref{lem:balanced_partitions_of_marker_slots}. Assume exact Fourier changes at widths $V,\xi,26\xi$ cost $Z$ times the square root of width per entry and weighted sparse maps of degree at most $2^{2.4k}$ cost $B\ge1$ per entry. Then the sum of the controlled phase products costs at most
\[
 A_*((28G\sqrt V+W\sqrt \xi)Z+3SB)
\]
per entry. Besides the implementations it uses at most $gV+26\xi+2^{2.88k}$ bits. The sparse degree counts parallel translations separately and holds before tests on the selecting bits.
\end{lemma}
\begin{proof}
Use the rows and padding of Lemma~\ref{lem:prime_radix_direct_monomials}, with separate binary markers on the first $R$ rows of each slot for Lemma~\ref{lem:tagged_paths_for_binary_markers}. Include fresh padding cells for $26\xi$. For the whole marker, digit and cell tuple of size $N'$ use $\lceil\log(4096N')\rceil$ bits, filling at least $.9997$ of the addresses by complete copies. Batch $4096$ further copies from twelve ignored bits into the retained sources of a single copy, padding by zeros. The relative volume is at most $\lceil4096/(.9997 f)\rceil/4096\le A_*$.

At a retained source use the prescribed path of Lemma~\ref{lem:tagged_paths_for_binary_markers}. Use the polynomial construction of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} on $Q$ columns with budget $s:=m-1$. The interpolation and telescoping through erasure degree $s$ there use only $Q+\ell s\le w$. Substitute the digit factors of Lemma~\ref{lem:low_rank_prime_radix_digit}. Each column occurs once modulo $\ell$, so each term has the desired phase product times factors $I-\mathcal R$. Evaluate the direct polynomial by Lemma~\ref{lem:prime_radix_direct_monomials} and subtract the excess over the phase product. Expand the excess fully into terms having at least $m$ erasures. In either expansion combine equal patterns. Choosing the active slots and nondecreasing columns gives at most $2^w H$ terms per list, hence at most $2^E$ in all.

Assign to each error term a partition from Lemma~\ref{lem:balanced_partitions_of_marker_slots} for its first $m$ erasures. Mark exactly $M_i$ of these in part $i$, in slot order. Use compression and expansion as in Lemma~\ref{lem:packing_row_corrections}, with full path rises and falls respectively, using all sampled paths. The label of list, pattern and tag fits $8M$ bits since $2^{E+\tau}\le2^{8M}$. In the middle retain only the prescribed target and tag pairs. On restricting both external ends to the retained sources, uniqueness in Lemma~\ref{lem:tagged_paths_for_binary_markers} then isolates exactly the prescribed path in both directions. The middle knows the label and path. Apply the phase product with six changes as in Lemma~\ref{lem:packing_products_of_walsh_signs}, using $Q\le w$ slots. For all unmarked erasures apply the simultaneous digit-controlled shifts and characters, then the scalar matrices $A$ of Lemma~\ref{lem:low_rank_prime_radix_digit} one digit at a time, then the inverse controlled operations. This uses four further changes as in Lemma~\ref{lem:packing_row_corrections}, since each specified direction has a unit coordinate and its character is invariant along it. Pad each change to width $\xi$.

At either end use the selection argument of Lemmas~\ref{lem:mixed_packets} and~\ref{lem:interval_digits}. For each part use a key specifying list, marked slots, path there, their columns and full prescribed digits. Its cell factor uses the corresponding $\mathcal S_v$ or inverse on these rows with their marker rises or falls. Use one term per distinct key across all partitions. Each part has at most $a$ marks, so there are at most $D_2$ keys by Lemma~\ref{lem:prime_radix_marker_parameters}. Here path restrictions use at most $\min(R^a,2^{w+\eta})$ possibilities and columns on $a$ marks have $\binom{a+Q-1}{Q-1}$ choices. Join these $J$ sums successively to the central digit and control sum carrying their selections. As in Lemma~\ref{lem:prime_radix_direct_monomials} use a fresh family at each pairing. Across keys, collisions of marker moves kill both orders, and otherwise actions commute at fixed frequency. Indeed the central map carries complementary marker moves and no cell action, and cell factors use prescribed digits independently of the current digits.

Split only the central sum by partition. Within one partition write the label in radices $256^{M_i}$. In each part replace the marked digits by its label digit and $M_i$ rank indices, leaving the other digits in their relative order. This fits since $256r\le d$. Before summing, rearrange each partition by fixed wiring to a common injection. Put all label digits first in fixed radix order, followed by rank indices in part order and finally untouched digits in part order. These lengths are fixed at each partition, independently of the path. Reverse this wiring for expansion, masking unused addresses. The label determines the partition for interpreting this format. Pair the $J$ local digit sums successively with the control sum carrying the complementary moves and their local selections. Distinct parts use disjoint digits. The local key replaces the prescribed digits of the cell key by the local label digit. On the full side of compression use the columns of a right rank factor of $A$, attaching selection of the cell key determined by the actual full digits. For expansion use rows of the left rank factor in reverse placement. For fixed list, marked slots, columns and path restriction there are at most $(256r)^{M_i}$ transitions at the full endpoint, including all local label digits, and at most $d^{M_i}$ at the packed endpoint since the local label digit is then fixed. This gives degree at most $D_2$ in both directions. The control sum specifies list, error pattern and sampled path, which already gives its tag, so has degree at most $D_1$. This also explains why the partition count is paid only in the central sum.

For each cell sum bisect the at most $441$ direction classes of Lemma~\ref{lem:low_rank_prime_radix_digit} by a tree of depth nine, as in Lemma~\ref{lem:fourier_volume_and_sparsity_per_node}. The key fixes every direction, hence all split histories. A leaf uses two changes at width $26\xi$ since the characters are independent of the chosen coordinates. With at most $512$ repetitions per class, and $2^{J+1}-2$ calls of the cell sums per end, this gives $W$ including the middle.

Each central pairing calculation uses $2^J$ control calls and $2^{J+1}-2$ local calls per partition, repeated $2^J$ times per end. Thus $KP$ counts their sparse calls. Allowing two more prime-field gates for each pairing and one addition between successive partitions is covered by $3KPB$, since the number of pairings in an expanded calculation is less than half the number of leaves. Cell sums have at most $2(2^{J+1}-2)4^9$ leaves with repetitions and fewer splits. Even ten operations per leaf including splits and inverses, the direct charge of Lemma~\ref{lem:prime_radix_direct_monomials}, the outer pairings and the middle fit $3(2^{31}+100w)B$. Each selection family has at most $2^{2.4k}$ bits. Families at different partitions or successive calls can reuse bits, since each completed pairing acts identically on them. Even $2^{30}$ simultaneous families and $2^{24}k^2$ ordinary bits for digits, markers and rounding fit $2^{2.88k}$. This proves the estimates.
\end{proof}

\begin{lemma}\label{lem:prime_radix_row_reduction}
Let $\varpi=\ell$, let $x$ be a transform width and put $z:=\log x$. Take $\nu:=2^k$ with integral $k\ge96$ and $z-k\ge20+2\log k$. Suppose the exact child transforms constructed below cost at most $Z>0$ times the square root of their widths per entry, on independent occupied bits. Their log widths are between $z-k$ and $z-k+b$. Given weighted sparse calls including parallel translations of degree at most $2^{2.4k}$ on ordinary controls of side $N$ with $\log(2N)\le1+\nu^{2.9}$ at cost $B\ge1$ per entry, the exact batch at width $x$ costs per entry at most
\[
 2^{C}Z\sqrt x+2^{b_0}k^u B\sqrt\nu,\qquad
 (C,b,b_0,u)=\begin{cases}
 (21.25,28,28,0)&96\le k<160,\\
 (21.48,32,28,0)&160\le k\le447,\\
 (21.64,33,31,0)&448\le k\le1528,\\
 (21.4,39,31,0)&1529\le k\le65536,\\
 (21.6,43,31,0)&65536<k\le2^{20},\\
 (23.32,55,31,0)&2^{20}<k\le2^{32},\\
 (22.03,43,10,8)&k>2^{32}.
 \end{cases}
\]
Besides the child and sparse reserves, $2^{76}x/\nu+\nu^{2.9}$ bits suffice.
\end{lemma}
\begin{proof}
Use $Q,w,R$ from Lemma~\ref{lem:prime_radix_marker_parameters}. Through $k=2^{32}$ take $\rho^2:=Q$ and one full step by direct expansion as in Lemma~\ref{lem:choosing_block_length_for_involution_products}. Beyond this take the schedule there with $Q/\rho\le94$, since $Q\ge2^{24}$. Let $H_*$ be $1$ and $9.84$ respectively, bounding $\sum\sqrt\alpha$ over the steps. Use the pairing in Lemma~\ref{lem:positive_row_profile} with $\nu\rho^2$ blocks. At this prime radix, pad each paired list to $\lceil x/(2\nu\rho^2\log\ell)\rceil$ axes. This fits every block since only pairs of one order occur. Thus the common group $L$ satisfies
\[
 \beta:=\log|L|=\lceil\frac{x}{2\nu\rho^2\log\ell}\rceil\log\ell,
 \qquad .5\le\nu\rho^2\beta/x\le.501 .
\]

At each step of Lemma~\ref{lem:positive_row_steps} there are at most $2^{2Q}$ terms of at most $Q$ phases per active row. Pad by identity phases. For each part with $d$ active rows through $k=2^{32}$ invoke Lemma~\ref{lem:traversal_cost_with_remainder_terms}. For $k>2^{32}$ keep the additions $I+T_i$ of Lemmas~\ref{lem:shortening_products_of_commuting_involutions} and~\ref{lem:positive_shorten} before multiplying by a sign to form an involution. Each has disjoint source and destination controls. The same touched fractions apply by Lemma~\ref{lem:choosing_block_length_for_involution_products}. Partition the touched controls of row $i$ into the two sides, assigning unused controls arbitrarily. Put an address in $H_S$ when it is on the destination side exactly for the rows in $S$. Then the $T_i$ have the transitions of Lemma~\ref{lem:positive_shear} and commute since the rows are disjoint. Restrict the partial permutations to the indicated directions and use that lemma. In a pencil sum separate each term into the coefficient with original control and the scalar phase product at fixed data frequency. Pair these two sums as in Lemma~\ref{lem:prime_radix_direct_monomials}. The first with selectors has degree at most $32\nu^{2.322}2^{2Q}\le2^{2.4k}$ by Lemma~\ref{lem:active_involution_product_cost}. The second has at most $2^{k+2Q}$ lists with one partial permutation per list, so Lemma~\ref{lem:controlled_prime_radix_phase_lists} applies. Both orders together use two calls of each sum. This includes the transposed-coefficient case.

With the notation of Lemma~\ref{lem:controlled_prime_radix_phase_lists}, the table gives upper bounds $X$ for $\log(\nu V/x)$ and $Y$ for $\log(\nu \xi/x)$, and an exponent $F$ satisfying
\[
 2A_*(28G\cdot2^{X/2}+W\cdot2^{Y/2})\le2^F.
\]
\[
\begin{array}{c|rrr}
 k&X&Y&F\\ \hline
 96\text{ to }159&27.3&12.5&37.13\\
 160\text{ to }447&31.72&15.47&37.58\\
 448\text{ to }1528&32.64&16.11&37.90\\
 1529\text{ to }65536&38&15.8&37.25\\
 65536<k\le2^{20}&42&15.6&37.65\\
 2^{20}<k\le2^{32}&54&15.6&41.25\\
 k>2^{32},\ R=4096&41.31&5.7&35.25\\
 R>4096&41.31&.01&35.25
\end{array}
\]
Indeed, writing $l:=\lceil w/g\rceil$, use
\[
 \nu V/x\le.501\cdot6006l\lceil1.82\cdot1784l\rceil/\rho^2,
 \qquad \nu \xi/x\le.501\max(wR/\rho^2,2).
\]
Through $8191$ substitute the integers as in Lemma~\ref{lem:prime_radix_marker_parameters}. From $8192$ through $2^{32}$ use $k/Q\le231$, $w/k\le.67+1/k$ and $l/k\le(w/k)/16+1/k$, bounding $1/k$ at the lower endpoint of each range and $k$ at the upper. Thereafter use $k/\rho\le136.001\cdot94$, $l/k\le.041251$ and, when $R>4096$, $R\le1.001w/2^{36}$. Each change has at least $2\rho^2$ copies of $L$ since $l\ge Q\ge\rho$, giving the lower width bound as well.

For an individual active involution or transfer swap its data into a padded register of width $v':=2\rho^2\beta$. Reserve $\lceil v'\rceil+12$ bits, grouping them into as many complete copies as fit. Repeat over $4096$ ignored addresses as in Lemma~\ref{lem:controlled_prime_radix_phase_lists}, with loss at most $1.001$. Transform, apply the expanded private map at fixed frequency and transform back. Its degree is at most $2^{2Q}$, and the other scalar maps of Lemma~\ref{lem:active_involution_product_cost} also fit the sparse bound. Inverses use reflection and prime-field scaling. For a transfer transform just the source, and transform back just the destination. Thus the two changes together cost at most $1.001\sqrt{1.002}Z\sqrt{x/\nu}$ times the sum of the endpoint sizes. Pad the sparse map to the larger side. This fits the half-sum convention of Lemma~\ref{lem:positive_shear}. Thus take
\[
 \begin{aligned}
 A_0&:=2^F Z\sqrt{x/\nu},& A_1&:=8A_*SB,\\
 I_0&:=2.01Z\sqrt{x/\nu},& I_1&:=2B+6.
 \end{aligned}
\]
Here $A_1$ includes twice the additional cost in Lemma~\ref{lem:controlled_prime_radix_phase_lists}, two other sparse calls and the pairing additions and scalings.

The mean of $\sqrt d$ on parts of touched fraction $\alpha$ is at most $\sqrt{\nu\alpha}$. Combine the signed permutations across rows at each step. With $\epsilon:=\sqrt{2.01/2^F}$, apply Lemma~\ref{lem:traversal_cost_with_remainder_terms} with $c:=4.53$ through $k=2^{32}$ and Lemma~\ref{lem:positive_shear} with $c:=1.51$ above it. Both give the claim by
\[
 \begin{aligned}
 H_*c\sqrt{2.01\cdot2^F}&\le2^C,\\
 H_*(160\epsilon A_* S+650/\epsilon)+1&\le 2^{b_0}k^u.
 \end{aligned}
\]
For the second inequality through $2^{32}$ use $w\le k$ at the upper endpoint of each table line, with $A_*\le1.65$ through $1528$. Beyond that use $S\le2^{19}k^7$. The extra one covers the outer signs, monomials and possible unpaired axis, which together cost at most $2^{26}(1+\rho)^4\le\sqrt\nu$ by the step count of Lemma~\ref{lem:choosing_block_length_for_involution_products}.

Besides the cells and extra pairing bits the row, private and subset controls and the space of Lemma~\ref{lem:active_involution_product_cost} take at most $2^{12}\nu\rho^2+\nu+2^{10}\nu^{2.701}(1+k)$ bits. Adding $gV+26\xi+2^{2.88k}+v'+25+2^{k+2Q}$ gives the claimed reserve. The original data register and cells stay outside $N$. Indeed in each sparse call of Lemmas~\ref{lem:controlled_prime_radix_phase_lists} and~\ref{lem:prime_radix_direct_monomials} the cell addresses are fixed in the basis of that call, and their characters give translations on the original data. Conditional changes of cell coordinates are separate permutations. For individual calls the transformed axes are fixed during the sparse transitions. These axes or cells can therefore be frozen independently for each sparse call. The remaining prime-field maps do not mix data. Exact changes allow reuse of the maximum child reserve.
\end{proof}

\subsection{The last reductions at finite widths}
\begin{lemma}\label{lem:traversal_cost_for_exact_calls}
In Lemma~\ref{lem:traversal_cost_with_remainder_terms} on exact calls with $B\ge 2^{60}$ put
$\widehat A:=A+64$ and $\widehat I:=I+2.2B$.
For $\epsilon:=\sqrt{\widehat I/\widehat A}\le1/32$, the cost per entry is at most
\[
 3.69\sqrt{d\widehat A\widehat I}+3 .
\]
Moreover when $\varpi=\ell$ both cost bounds in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} hold with weights if the cube circuit with cost bound $A$ there is taken over the prime field.
\end{lemma}
\begin{proof}
For the sparse assertion perform the cube calculation on the prime field and extend it by linearity. The site permutations and translations are wiring. Charge the matrices acting on the shared binary coordinate and all scalar gates at weight at most three. Thus with $D:=2n$ and $J=7$ or $5$ as in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} the weighted cost is at most
\[
 J(2D(2A+15)+3(3D+4))\le (8J+.01)nA
\]
using $A\ge2^{66}$.

Use the three applications in Lemma~\ref{lem:traversal_cost_with_remainder_terms}. For each, take $y:=.866\epsilon\sqrt d$ as in Lemma~\ref{lem:positive_shear}. When $y<2.1$, the direct cost $d(I/2+1)$ suffices because $2.1/.866<2.43$ and $\widehat I\ge I+2$. Otherwise $d\ge2^{12}$ and the choice of $q$ there has $t:=q/y$ satisfying $t+1/t\le3/\sqrt2$.

In Lemma~\ref{lem:subset_shears_for_commuting_transfers} the common order has length one. Before the interval calculation the $q$ hatted rows are obtained from $q$ signals at each subset by a single fixed map, since the hatted incoming entries vanish. In the global solve, use one map at that subset taking the $|S|$ incoming coordinates and the $q$ known rows to the $d-|S|$ outgoing coordinates and $q$ final outputs. The other prescribed rows are zero. Both maps act on the $f$ prime-field coordinates of each signal. Their sides are bounded by $qf$ and $(d+q)f$ respectively. Thus by the same batching the two maps cost per entry at most
\[
 (1+2^{-12})(d+2q)B/q<1.05(d/q)B
\]
since $q\le\sqrt d$. This replaces $8(d/q)(B+1)$, retaining the other charges there. Since $.668\cdot64>40$ and $.501\cdot2.2>1.05$, one application therefore costs at most
\[
 .668q\widehat A+.501(d/q)\widehat I
 \le .579(t+1/t)\sqrt{d\widehat A\widehat I}.
\]
Since $3\cdot.579\cdot3/\sqrt2<3.69$, adding at most three signs proves the estimate.
\end{proof}

\begin{lemma}\label{lem:cube_bounds_with_binary_slot_colors}
Over fields of positive characteristic the conclusion of Lemma~\ref{lem:cube_adjacency_with_colored_slots} holds for the following rows as well.
\[
\begin{array}{rrrrrrrrrrr}
 U&r&b&f&A&j&c&n&V&E&Q\\\hline
390&5&15&28&530&126&145&14&156&103&529\\
500&7&10&24&3114&126&146&15&156&107&859\\
520&8&8&28&5099&125&146&15&156&109&1050\\
1105&8&17&48&2008&213&235&16&250&125&1636\\
3416&11&28&192&1853&438&464&13&500&142&4770\\
4369&16&17&288&5036&440&468&15&500&146&8494\\
12670&19&35&1152&3983&917&947&6&1105&163&19562\\
120100&49&50&7680&26357&3163&3201&15&3416&188&237815\\
200753&64&49&7168&58228&4036&4076&14&4369&195&462979\\
\end{array}
\]
\end{lemma}
\begin{proof}
Use induction in the order displayed, taking the bound at $V$ from Lemma~\ref{lem:cube_adjacency_with_colored_slots} or an earlier row. Put
\[
 t:=r^2+1,\quad U=bt,\quad P:=rt,\quad a:=f2^b,\quad D:=Pa^{r+1},\quad j:=\lceil\log D\rceil .
\]
Use the bound at $V$ directly for $d\le V$. Otherwise $d>V\ge t$ and $d>156$. Use the matching, slots and pattern registers of Lemma~\ref{lem:cube_adjacency_with_colored_slots} with these $a$ and $b$, taking binary colors in every characteristic. Indeed each $r$ is a prime power and
\[
 C:=(1+(2^b-1)/a)^t<2^{20},\qquad 4C(2t+1)<.997 A
\]
by substitution. The matching and routing proof there for binary colors uses no division by two. The two possible orientations of a pair of writes give the same binary translation. For each matched pair and initial color word, precisely one path survives. Consequently one may also allow a sign depending on the colors and this path, removing it at the output. We supply the required sum of simultaneous flips up to such signs.

For color $i$ write $S_{e_i}$ for its flip and $B_i$ for the diagonal projection onto zero. Put
\[
 H(z):=\prod_{i=1}^D(I+zS_{e_i})=\sum_{i=0}^D z^iH_i .
\]
Work in formal series through degree $P$. At the intermediate slot word of Lemma~\ref{lem:cube_adjacency_with_colored_slots} take the diagonal
\[
 G(z):=(1-z^2)^{P-D}(1+z^2)^{-P}
 \sum_\pi \chi_\pi\prod_{i\in C_\pi}
 (B_i+\frac{z^2}{1-z^2}I),
\]
where $\chi_\pi$ is the prescribed slot sign. For one color we have
\[
 (I+zS_{e_i})(B_i+\frac{z^2}{1-z^2}I)(I-zS_{e_i})
 =(1+z^2)B_i+z(S_{e_i}B_i-B_iS_{e_i})
\]
since $S_{e_i}B_iS_{e_i}=I-B_i$. The unselected factors give $1-z^2$ each. Hence each path in $H(z)G(z)H(-z)$ gives its slot sign times
\[
 \prod_{i\in C_\pi}(B_i+\frac{z}{1+z^2}(S_{e_i}B_i-B_iS_{e_i})).
\]
Take the coefficient of $y^P$ after substituting $z=z(y)$ with $z/(1+z^2)=y$. Such a series exists in every characteristic by solving $z=y(1+z^2)$ in increasing degrees from zero constant term. The resulting map for each path flips all its colors with a sign, as required. In particular partial flips do not enter this coefficient.

Here is the cost of this coefficient operation. Write $G_i$ for the fixed diagonal given by taking the coefficient of $y^P$ in $z(y)^iG(z(y))$. The answer on $v$ is
\[
 \sum_{a'+b'\le P}(-1)^{b'}H_{a'}G_{a'+b'}H_{b'}v .
\]
As in Lemma~\ref{lem:cube_bounds_from_binary_matching} put $q_i:=p^{\nu_p(i)}$ for $1\le i\le P$. For $u+v'=i$ the elementary products now satisfy
\[
 H_u H_{v'}=
 \sum_{h=0}^{\min(u,v')}\binom{i-2h}{u-h}\binom{D-i+2h}{h}H_{i-2h}.
\]
Indeed two subsets of intersection size $h$ leave their symmetric difference of size $i-2h$. For a fixed difference choose the portion coming from the first subset and then the common elements outside the difference. At $u=q_i$ the leading coefficient is a unit by Lemma~\ref{lem:cube_bounds_from_binary_matching}. Thus $H_i$ is a multiple of $H_{q_i}H_{i-q_i}$ plus a scalar combination of lower $H_j$.

Form all $H_i v$ in increasing order using this recurrence. For the left factors first form the $P+1$ accumulators of the diagonal sums grouped by $a'$. Eliminate the largest remaining $H_i$ in decreasing order, using the same recurrence to add its contributions to lower accumulators. This uses two applications of $H_{q_i}$ per $i$, with all scalar and diagonal operations including signs bounded by $20P^2$ per entry. Indeed each recurrence has at most $1+P$ terms and the diagonal sums together use at most $(P+1)^2$ terms.

Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} still implements $H_q$ for $q=q_i$ on commuting flips. In its proof at each power $c'<q$ the polynomial $D^{c'-1}f$ in the notation there is linear in the truncated generators at level $c'$, hence its $p$-th power vanishes independently of the variables being flipped. The increasing-index identity at power $q$ is unchanged. Thus the degree and coefficient register bounds in Lemma~\ref{lem:cube_bounds_from_binary_matching} apply, since $P\le\sqrt D$ and
\[
 D(j+1+(P-2)(j+1)^2/4)\le 2^c,\qquad c\ge5n,\qquad l:=c+\lceil(c+1)/n\rceil\le V .
\]
Writing $E_0,Q_0$ for the bounds at $V$ and $m:=1+DP\lceil\log P\rceil+D$, we obtain the cost and space tests
\[
\begin{split}
 A(2Ua+2P(1+\lceil\log P\rceil)41n2^{E_0}+20P^2)&\le2^E,\\
 Ua+D+U2^{U+P}+2^{l+9}+2^cm+m+2^{Q_0}+200&\le2^Q .
\end{split}
\]
Take $\sigma=2^c$ in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency}, so $40.1(1+2^{-12})<41$ covers the rounding. These follow by integer substitution, using $2^P$ patterns per sampled path. All diagonal coefficients are fixed in the prime field before any input is given.
\end{proof}

\begin{lemma}\label{lem:cube_bounds_with_unequal_row_capacities}
The cube bound of Lemma~\ref{lem:cube_adjacency_with_colored_slots} holds also at the following parameters.
\[
\begin{array}{rrrrrrr}
 U&r&b&a&A&E&Q\\\hline
 126&5&5&94&203256&66&340\\
 142&5&6&142&276590&70&356\\
 146&5&6&156&296431&71&360\\
 163&5&7&246&298196&75&377\\
 199&7&4&71&5336881&82&762\\
 214&5&9&1040&187863&87&428\\
 231&7&5&110&10118933&88&794\\
 262&7&6&174&8391714&93&825
\end{array}
\qquad
\begin{array}{rrr}
 U&E&Q\\\hline
 364&101&503\\
 450&105&809\\
 520&108&1050\\
 550&109&910
\end{array}
\]
\end{lemma}
\begin{proof}
In the first table put $t:=r^2+1$, $P:=rt$, $D:=Pa^{r+1}$ and $v:=U-(b-1)t$. Use $v$ rows with capacity $b$ bits and $t-v$ rows with capacity $b-1$ bits. For $d\le U$ allocate the $d$ bits as equally as possible respecting these capacities. For $d\le65$ use direct summation. Otherwise the incidence ratio in Lemma~\ref{lem:cube_adjacency_with_colored_slots} is bounded by
\[
 C:=(1+\frac{2^b-1}a)^v
     (1+\frac{2^{b-1}-1}a)^{t-v}
\]
since the slots in a row agree with probability $1/a$ and an agreement saves at most that row's capacity in binary tests. The density is still $2^{-d}$ and the path uses the same $P$ colors. By integer substitution in each row,
\[
 C<2^{20},\quad 4000C(2t+1)<997A,\quad
 A(2Ua+4D+8)\le2^E,\quad Ua+2D+U2^U3^P+128\le2^Q .
\]
Thus the matching and circuit of that lemma give the first table.

For the second table use the binary flips of Lemma~\ref{lem:cube_bounds_with_binary_slot_colors} with these parameters, where $l$ denotes the recursive cube index.
\[
\begin{array}{rrrrrrrrrr}
 U&r&b&f&A&j&c&n&V&l\\\hline
 364&5&14&13&1461&114&132&14&142&142\\
 450&7&9&21&4130&116&136&14&146&146\\
 520&8&8&29&4721&125&146&15&156&156\\
 550&7&11&22&3737&133&153&16&163&163
\end{array}
\]
At $V$ use $(E_0,Q_0)=(70,356),(71,360),(73,370),(75,377)$ respectively from the first table or, at $156$, Lemma~\ref{lem:cube_adjacency_with_colored_slots}. In the recursive case one still has $d>V\ge t$ and $C2^{-d}<2^{-45}$, the only size requirements on $d$ there. With $a=f2^b$ and $t,P,D$ as above, substitution gives $j=\lceil\log D\rceil$, $C=(1+(2^b-1)/a)^t<2^{20}$, $4000C(2t+1)<997A$ and
\[
 D(4(j+1)+(P-2)(j+1)^2)\le4\cdot2^c,\quad
 c\ge5n,\quad c+\lceil(c+1)/n\rceil=l .
\]
The two final cost and space expressions of Lemma~\ref{lem:cube_bounds_with_binary_slot_colors} are at most $2^E$ and $2^Q$ with the displayed exponents. This proves the remaining bounds.
\end{proof}

\begin{lemma}\label{lem:single_phase_pattern_counts}
For a single phase per list in the setting of Lemma~\ref{lem:controlled_prime_radix_phase_lists}, use the following parameters.
\[
\begin{array}{c|rrrrrrrr}
 m&w&R&\eta&\tau&J&M&P&A_*\\\hline
 32&63&65&2&9&5&22&160&1.65\\
 32&63&65&2&9&4&31&2220&1.65\\
 64&127&50&11&33&5&45&150&1.04\\
 64&127&50&11&33&5&50&250&1.04
\end{array}
\]
One can use at most $2^w$ patterns per list in each expansion, with at least $m$ erasures in every error. The assignment factor is at most $A_*$, and $P$ partitions suffice to mark $M$ erasures in balanced quotas across the $J$ parts.
\end{lemma}
\begin{proof}
In odd characteristic use the polynomial $M_{m-1}$ from the proof of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}. Its single-column interpolation works for every nonnegative index and uses $1+2(m-1)=w$ slots. All monomials have odd degree, so each carries the required phase $\upsilon$ of order dividing two.
In characteristic two put $\delta:=-1$ for $m=32$ and $\delta:=1$ for $m=64$. Take the first phase argument multiplied by $\delta$, including in the erasure operators. Sum over the $m$-subsets of the slots the products of the corresponding $\upsilon^\delta(I-\mathcal R)$ operators. The common phase is $\upsilon$ since $m\delta\equiv1\pmod3$. Use the rescaled first frequency for the prescribed digit operations, and the original phase $\upsilon$ in the middle of the error calculation. After extracting it, the coefficient of an erasure monomial of degree $j<m$ is $\binom{2m-1-j}{m-j}$ modulo two. This equals one for $j=0$ and zero for $1\le j<m$ by
\[
 (1+t)^{2m-1-j}=(1+t^m)(1+t)^{m-1-j}.
\]
Thus the remaining errors have the required degree, and combining equal subsets gives the pattern counts.

Apply Lemma~\ref{lem:tagged_paths_for_binary_markers} with $b=1.2$ for $R=65$ and $b=2$ for $R=50$ in its reciprocal count. The failure bound
\[
 w2^{-R}+(1+b/R)^w2^{-\eta}/\exp(1)+2^{2\eta-\tau}(1+1/R)^w
\]
is below $.391$ and $.033$, respectively. Hence the $4096$-copy rounding of Lemma~\ref{lem:controlled_prime_radix_phase_lists} fits $A_*$.

For the partition assertion let $M_i:=\lfloor(M+i-1)/J\rfloor$ for $1\le i\le J$. Put $a_0(0)=1$, $a_0(j)=0$ for $1\le j\le m$, and compute
\[
 a_i(j):=\sum_{b=M_i}^j\binom jb a_{i-1}(j-b)\qquad(1\le i\le J).
\]
These count assignments to the first $i$ colors meeting their quotas. Substitution gives $P a_J(m)/J^m>65,43.9,91,90$ respectively, each greater than $w\ln 2$. Thus $P$ independent uniform colorings miss a given $m$-set with probability below $2^{-w}$. A union bound gives the partitions.
\end{proof}

\begin{lemma}\label{lem:one_digit_transform_cost}
For $\varpi=\ell$ a single forward transform of width $x$ costs at most $1.48x$ per entry by one-digit stages. For $x\ge2^{50}$ it costs at most $1.053x$ per entry.
\end{lemma}
\begin{proof}
In odd characteristic use one addition or subtraction per entry. In characteristic two, with $\omega$ the required cube root, form
\[
 u:=x_1+x_2,\qquad v:=x_0+x_2,\qquad
 y_0:=x_0+u,\qquad y_1:=v+\omega u,\qquad y_2:=y_1+u.
\]
These are the correct outputs since $1+\omega=\omega^2$. The cost per unit of width is $7/(3\log 3)<1.48$.

For the improvement take $x\ge2^{50}$. The binary bound suffices for odd $p$. For $p=2$ first consider two independent copies of a tensor of ternary transforms. Represent the coefficients on the basis $1,\omega$ of $\mathbf F_4$ over $\mathbf F_2$, where $\omega$ is a primitive cube root. The ten binary gates in the proof of Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms} implement a represented digit on six entries. Use the same two coordinates throughout the tensor. Diagonalize multiplication by $\omega$ over $\mathbf F_4$ at the two ends, at cost at most twelve weighted gates per entry. Since representation preserves products, this gives the two conjugate transforms. Reflect each output axis of the second to obtain the desired two copies.

Set aside fourteen axes. This gives $3^{14}$ independent copies for the remaining tensor. Pair them, adding one zero input copy and discarding its output. Compute the fourteen axes separately by the one-digit stages above. The cost per entry is at most
\[
 (1+3^{-14})(\frac{10x}{6\log3}+12)+1.48\cdot14\log3<1.053x .
\]
The zero copy requires no additional independent input.
\end{proof}

\begin{lemma}\label{lem:refined_cube_cost_exponents}
The following exponents $E$ also give the cube bounds of Lemmas~\ref{lem:cube_adjacency_by_poisson_sampling} and~\ref{lem:recursive_cube_bounds_in_positive_characteristic} at the same $U$ with their original reserves.
\[
\begin{array}{r|rrrrr}
 U&142&156&199&231&250\\\hline
 E&66.20&68.70&76.75&82.15&83.90
\end{array}
\qquad
\begin{array}{rr|rr}
 U&E&U&E\\\hline
 364&96.10&3416&135.50\\
 450&100.10&4369&139\\
 500&101.45&120100&180.60\\
 520&102.70&200753&186.40
\end{array}
\]
\end{lemma}
\begin{proof}
For the first table substitute the original integers of Lemma~\ref{lem:cube_adjacency_by_poisson_sampling} into $A(2Ua+4D+8)$ and compare hundredth powers with $2^{100E}$.

For the second use the binary flips in Lemma~\ref{lem:cube_bounds_with_binary_slot_colors} with exactly the parameters of Lemma~\ref{lem:recursive_cube_bounds_in_positive_characteristic}. Count their calls for $q_i:=p^{\nu_p(i)}$ by writing $q_i-1$ as a telescoping sum. We have
\[
 \sum_{i=1}^P q_i
 =P+\sum_{h\ge1,\ p^h\le P}(p^h-p^{h-1})\lfloor P/p^h\rfloor
 \le P(1+(1-1/p)\log_p P)
 \le P(1+(\log P)/2),
\]
where $2(1-1/p)\le\log p$ by equality at two and differentiation thereafter. There are two applications for each $i$, each using $q_i$ sparse calls. Every other operation and the maximum simultaneous space are unchanged.

Proceed in increasing order of $U$, taking the first table or an earlier bound of the second table at $V$, and the original exponent $67$ at $V=146$. Explicitly the parameters from Lemmas~\ref{lem:cube_bounds_with_unequal_row_capacities} and~\ref{lem:cube_bounds_with_binary_slot_colors} are
\[
 \begin{array}{r|rrrrr}
 U&V&A&P&a&n\\\hline
 364&142&1461&130&13\cdot2^{14}&14\\
 450&146&4130&350&21\cdot2^9&14\\
 500&156&3114&350&24\cdot2^{10}&15\\
 520&156&4721&520&29\cdot2^8&15\\
 3416&500&1853&1342&192\cdot2^{28}&13\\
 4369&500&5036&4112&288\cdot2^{17}&15\\
 120100&3416&26357&49\cdot2402&7680\cdot2^{50}&15\\
 200753&4369&58228&64\cdot4097&7168\cdot2^{49}&14
 \end{array}
\]
For child exponent $E_0$ put $b:=\lceil100\log P\rceil$ and $D_0:=\lceil2^{E_0}\rceil$. Substitution in each row gives
\[
 A(2Ua+2P(1+b/200)41nD_0+20P^2)<2^E .
\]
For integer comparisons take the least $b$ with $2^b\ge P^{100}$ and the least $D_0$ with $D_0^{100}\ge2^{100E_0}$. Clear denominators and compare hundredth powers. Each child exponent is at least $66$ as required in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency}.
\end{proof}

\begin{lemma}\label{lem:prime_radix_terminal_reduction}
In the prime-radix case $\varpi=\ell$, one-digit stages cost at most $1.48x$ per entry at width $x$. For $z_0:=\log x_0\ge24000$ and $s:=\log x$ in the ranges below, one reduction gives an exact batch at width $x$ using fewer than $2^{1504}$ additional bits and costing at most $2^L\sqrt x$ per entry, where
\[
 L:=\begin{cases}
 68.30&218\le s<262,\\
 70.18&262\le s<286,\\
 70.82&286\le s<299,\\
 72.35&299\le s<333.
 \end{cases}
\]
For $z_0\ge1850$ the fourth bound holds throughout $196<s<333$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:one_digit_transform_cost} for the one-digit bound.

Use the construction of Lemma~\ref{lem:prime_radix_row_reduction} with $k:=\lfloor s-T\rfloor$, $\nu:=2^k$, $h:=x/\nu$ and
\[
 \begin{array}{c|rrrrr}
 L&T&M&P&c&c_1\\\hline
 68.30&88&31&2220&385&331\\
 70.18&91&45&150&463&378\\
 70.82&92&50&250&475&408\\
 72.35&95&50&250&505&438
 \end{array}
\]
For the additional case use the fourth row with $T=95$. Thus $k$ lies in $[130,173]$, $[171,194]$, $[194,206]$ or $[101,237]$ in table order and $s-k\ge20+2\log k$. Use one full step with $Q=\rho=1$, $g:=16$ and $G:=256$ by Lemma~\ref{lem:binary_tree_direct_monomials} on a full tree of depth four. In the first line of the table use the second row of Lemma~\ref{lem:single_phase_pattern_counts}, in the second line use its third row, and in the last two lines use its fourth row. Put $u:=\lceil w/16\rceil$ and $a:=\lceil M/J\rceil$.
The label with the path tag fits since $k+2+w+\tau+1\le8M$. With at most $a$ marks per part the three degrees in Lemma~\ref{lem:prime_radix_marker_parameters} are bounded by
\[
 2^{k+2+2w+\eta},\quad
 2^{k+2}R^a\binom{w}{a}273^{2a},\quad
 2^{k+2+u}(u+1)(1785\cdot86428)^u .
\]
Each is at most $2^c$, since for $a=8$ the three exponents are at most $k+130,k+212,k+118$, for $a=9$ at most $k+267,k+243,k+231$, and for $a=10$ only the second bound increases to $k+268$. For the coefficient side use the count $3\nu^{1.5}(k+2)^2$ in the proof of Lemma~\ref{lem:sparse_map_cost_for_full_traversals} from Lemma~\ref{lem:coefficient_matrices_for_one_prime_power}, valid here by $d\le3\sqrt\nu$ for the pencil power $d$. Four terms per row still give fewer than $2^c$ terms. All these bounds include the transposed coefficients. Thus the packing, pairings and sparse maps in the two cited constructions apply with these parameters.

Use a full tree of depth nine for the $441$ direction classes. For each first index of Lemma~\ref{lem:reduced_width_for_tree_cell_sums} put sixteen classes under one vertex at depth five and the other five under one vertex at depth six. This fits since the eleven remaining vertices at depth five supply twenty-two children. Pad unused leaves by empty classes. On each of the indicated subtrees keep the first set of coordinates transformed throughout as in that lemma. The character independence there is unchanged on restricting keys. At each split keep the inherited selectors on the left and on the right use one term per distinct restriction to that subtree. The restriction specifies the list and those marked slots, selected rows and full digits whose directions lie there. It determines the entire right operation. Pair the sums on this restricted key as in Lemma~\ref{lem:prime_radix_direct_monomials}, since marker collisions still kill both orders. A leaf whose last three choices include a right turn inherits at most four classes from its last right turn. Each class has at most $13^2$ digits, including the singleton case in odd characteristic. Thus for each of these $448$ leaves the degree bound improves to
\[
 2^{k+2}\sum_{j=0}^a\binom wj (4\cdot169R)^j\le 2^{c_1}
\]
since after subtracting $k$ the three log bounds at $a=8,9,10$ are $158,182,201$. This includes surviving and departing slots since their full digits fix the later splits. Other leaves keep the original bound, since restriction can only decrease the key count.

Use Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with degrees padded to $2^c,2^{c_1},2^{k+8}$ for the general pencil calls, these cheaper leaves and scalar maps respectively. The two scalar maps of Lemma~\ref{lem:traversal_cost_for_exact_calls} have sides at most $(\nu+\sqrt\nu)(k+2)<2^{k+8}$ since $k\le237$. In table order the triples $(n,U,E)$ for these three applications using Lemmas~\ref{lem:cube_adjacency_by_poisson_sampling}, \ref{lem:recursive_cube_bounds_in_positive_characteristic} and~\ref{lem:refined_cube_cost_exponents} are
\[
 \begin{array}{ccc}
 (6,450,100.10)&(11,364,96.10)&(11,199,76.75)\\
 (13,500,101.45)&(6,450,100.10)&(8,231,82.15)\\
 (11,520,102.70)&(10,450,100.10)&(7,250,83.90)\\
 (12,550,105)&(8,500,101.45)&(15,262,87).
 \end{array}
\]
Each index fits $U$. For the three triples set $B_a,B_1,B_i$ respectively equal to $41n2^E$ by Lemma~\ref{lem:traversal_cost_for_exact_calls} on the prime field cubes. Use Lemma~\ref{lem:individual_calls_at_half_width} for the individual change. At fixed first frequency evaluate the at most four terms directly, since each translates the second half with the prescribed control permutation. Thus $I_1:=32$ covers these terms including scalings.

Apply Lemma~\ref{lem:separating_phases_in_one_application} to the coefficient pairing. The central calculations use $2\cdot2^J(3\cdot2^J-2)P$ sparse calls by Lemma~\ref{lem:controlled_prime_radix_phase_lists}, of which $4^JP$ carry the original control in compression. Insertion replaces each of these by four calls. Thus for $J=4,5$ we have respectively $K'P$ central calls and $L'$ cell calls with
\[
 (K',L')=(2240,60),(9088,124).
\]
Each cell call has $512$ repetitions per leaf, one sparse map per repetition. The direct and middle calls fit $2^{17}$. Indeed each of the $7G$ direct pieces uses two orders, each with one character sum and two orders of a shift and an inherited sum by Lemma~\ref{lem:binary_tree_direct_monomials}. Even allowing four sparse calls per such sum and $100w$ middle operations gives $40\cdot7G+100w<2^{17}$. Take
\[
 A_1:=(A_*+.01)((K'P+2^{17})B_a+
 L'\cdot512(64B_a+448B_1)).
\]
The allowance covers $100$ weighted operations per sparse call for pairings, scalings and additions since $B_1\ge2^{104}$.

Take $A_0:=2^H\cdot1.053h$ and $I_0:=1.01\cdot1.053h$, with $H=41.05$ on the first line and $H=42.22$ otherwise. Indeed $v'\le.501h$ and
\[
 A_*(16G V/h+W'\xi/h)<2^H,\qquad
 W':=2L'(512\cdot441+2016)13+10
\]
by $V/h\le.501\cdot6006u\lceil1.82\cdot1784u\rceil$, $\xi/h\le.501wR$ and Lemmas~\ref{lem:binary_tree_direct_monomials} and~\ref{lem:reduced_width_for_tree_cell_sums}. Indeed per cell sum there are $21(32+64)=2016$ pairs of changes for the first sets and $512\cdot441$ pairs for the second sets, all at width $13\xi$. The ten middle changes have width $\xi$. By $v'\ge.5h$ and $V,\xi\ge h$ all changes meet the threshold in Lemma~\ref{lem:one_digit_transform_cost}. Thus we charge $1.053$ times the actual width per entry for each change. In Lemma~\ref{lem:traversal_cost_for_exact_calls} use
\[
 \widehat A:=A_0+A_1+64,\qquad \widehat I:=I_0+32+2.2B_i.
\]
Their ratio $\widehat I/\widehat A$ is below $2^{-10}$ by $h\ge2^{88}$ and $B_i<2^{104}$. The normalized cost is at most $3.69\sqrt{\widehat A\widehat I/h}+2/\sqrt h$. The final term covers signs and exterior operations as in Lemma~\ref{lem:prime_radix_row_reduction}. In $\log h$ the expression inside the square root is a sum of positive exponentials and a constant. Bounding it at $T,T+1$ and using $2/\sqrt h<1$ gives exponents below $68.20,69.93,70.61,72.31$ in table order. The reserves fit using the row count there with $2^{c+32}$ more bits for selectors. Indeed there are at most $2^{30}$ simultaneous families with at most $2^c$ bits each, $s-k+76\le195$, $c+\max(2.9k,c+32)<1500$ and the cube reserve exponents are below $1200$.
\end{proof}

\begin{lemma}\label{lem:separating_phases_in_one_application}
In the traversal sums of Lemmas~\ref{lem:prime_radix_row_reduction} and~\ref{lem:large_width_prime_radix_row_bound}, one application of the phase construction suffices for the Fourier charge in the separation of coefficients from phases. The sparse calls keep their degree and support bounds, and the sparse and scalar work increases by a factor of at most eight compared with a single phase construction, allowing the coefficient calls the same cost bound per entry as the phase-side sparse calls.
For $96\le k\le2^{32}$ one can decrease $C$ in Lemma~\ref{lem:prime_radix_row_reduction} by $.5$ with the same sparse bound. For $k>2^{32}$ the bound of Lemma~\ref{lem:prime_radix_row_reduction} can be replaced by
\[
 2^{21.53}Z\sqrt x+2^{32}k^8 B\sqrt\nu .
\]
\end{lemma}
\begin{proof}
Use the substitution of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals}. In Lemmas~\ref{lem:controlled_prime_radix_phase_lists} and~\ref{lem:phase_lists_for_ten_slot_groups} take as the original phase control just the selection factor paired with the row and pencil coefficient. Mark the sparse sums carrying that factor. Each branch of the direct construction carries it on the inherited side of each split, then on the sparse side of the extra separation at a leaf, or on the shift side if the separation was omitted. In the packed errors it occurs only in the central control sum on compression. In either construction the conditional permutations, projections and changes act identically on the original control and these selection bits. Thus each branch meets exactly one marked sum, and distributing the coefficient pairing at these sums gives the claimed substitution. Use the two orders separately as there, so no edge lists are multiplied. At the location of a marked sum the coefficient sum can still freeze all cell and phase registers. The two calls of each sum, addition and any scaling fit the factor eight without extra space.

For $96\le k\le2^{32}$ write $\epsilon$ for the choice in Lemma~\ref{lem:prime_radix_row_reduction}. Divide $A_0$ by two and use $A_1:=24A_*SB$ by the factor eight above applied to Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Leave $I_0,I_1$ unchanged. In Lemma~\ref{lem:traversal_cost_with_remainder_terms} the new parameter is $\sqrt2\epsilon<1/32$ and the leading charge decreases by $\sqrt2$. The remaining terms satisfy the old bound since
\[
 4\sqrt2\epsilon\cdot24 A_* S\le160\epsilon A_*S,\qquad
 52(3B+7)/(\sqrt2\epsilon)\le650 B/\epsilon .
\]
In particular, when using Lemma~\ref{lem:splitting_sparse_calls_by_list_blocks} split each sparse sum separately, completing it before the next. The coefficient calls still use only the original selector and controls, and all list and selector counts on the phase side are unchanged.

For $k>2^{32}$ in Lemma~\ref{lem:prime_radix_row_reduction} take $F=34.25$ because its two phase applications contributed equally. Use $A_1:=2^{30}k^7 B$, sufficient by $S\le2^{19}k^7$ in that proof. Use the other parameters unchanged. With $\epsilon:=\sqrt{2.01/2^{34.25}}$ the two comparisons are
\[
 9.84\cdot1.51\sqrt{2.01\cdot2^{34.25}}<2^{21.53},\qquad
 9.84(20\epsilon\,2^{30}k^7+650/\epsilon)+1<2^{32}k^8 .
\]
\end{proof}

\begin{lemma}\label{lem:padding_one_half_of_a_transfer_row}
Consider one transfer on one row in either of the schedules of Lemma~\ref{lem:storage_for_paired_multiplier_schedules} for the paired multipliers of Lemma~\ref{lem:paired_block_multiplier_schedules}. Use the lists of Lemma~\ref{lem:grouping_and_rounding_paired_axes}. Let $L_0$ be their group and put $b:=\rho^2\log|L_0|$. At cost one Fourier change of width $b$ on each source and one inverse change of width $b$ on each destination, the middle map is a sum of at most $2^Q$ weighted partial permutations of the row controls, each with a translation of the remaining data for each fixed transformed address. It is enough to pad one half of the row. This construction works also on a common triangular diagonal of the Fourier changes.
\end{lemma}
\begin{proof}
In each pair of Lemma~\ref{lem:positive_row_profile} write $\lambda$ for the first frequency and $\mu$ for the second. Permutations and scalings exterior to the row product are left at the ends. Each row term before the individual change is a partial permutation of controls times a product
\[
 \prod_j\psi(\lambda_j,\mu_j)^{c_j},\qquad c_j\in\mathbb Z ,
\]
where $j$ indexes the blocks of this row and the frequencies in a block are padded by zeros to the corresponding lists. Indeed the three lists in Lemma~\ref{lem:paired_block_multiplier_schedules} use the set multipliers and their inverses. A path multiplies these symbols. Restricting between marked states, taking disjoint copies and forming the signed transfers of Lemmas~\ref{lem:internal_states_between_marked_visits} and~\ref{lem:storage_for_paired_multiplier_schedules} preserve this description term by term, including identities with all $c_j=0$. The ordered placements are outside the row schedules. The corrections in the implementation of traversal sums are absent in the individual call.

Transform just the first half, using the padded group $L_0^{\rho^2}$ and ignoring unused frequencies. For fixed first frequencies the displayed product is a character of the second frequency group by bilinearity. It therefore acts on the untransformed second half by one translation, since a translation by $t$ has Fourier multiplier $\mu\mapsto\mu(t)$ in the positive-exponent convention. The control weights and this translation are independent of the second data address. The inverse first change restores the padding because the symbol is independent of all unused frequencies. For triangular changes, repeat the intervening steps identically on the order and take the common diagonal, using the same forward change with a reflection and normalization for the inverse.
\end{proof}

\begin{lemma}\label{lem:full_step_with_paired_row_transforms}
In a single full step of Lemma~\ref{lem:prime_radix_row_reduction} with $\rho^2=Q\le k^2$, write $h:=x/\nu$. Suppose exact transforms on the actual paired data of each row have normalized cost at most $Z$. Their widths $v'$ satisfy $.999h\le v'\le1.002h$. In the individual calls one may take
\[
 I_0:=1.005 Z\sqrt h,\qquad I_1:=2B+6.
\]
No new register is required. In particular, for $96\le k\le2^{32}$ in this full step, one may decrease the exponent $C$ of Lemma~\ref{lem:prime_radix_row_reduction} by one using Lemma~\ref{lem:separating_phases_in_one_application}, with the same sparse allowance and with the child log widths now bounded below by $z-k-1$.
\end{lemma}
\begin{proof}
On a fixed input word of the private bits the row involution flips the word and applies a product of paired multipliers or their inverses by Lemma~\ref{lem:positive_row_profile}. Use only the actual pairs in each block. The other frequencies in the lists are zero and have no effect on the symbol. For the two halves of a block with pairing $\psi$ on $L$, the multiplier has kernel
\[
 |L|^{-1}\psi(u,-w)\psi(x',-y)\psi(x',w)\psi(u,y)
\]
from $(x',y)$ to $(u,w)$ by Lemma~\ref{lem:row_widths_for_cyclic_products}, whose character sum is valid since $p\nmid |L|$. Reflection on the second half conjugates it to its inverse. Thus on all blocks together the factors $\psi(x',w)\psi(u,y)$ form one Fourier transform on the complete row, up to exchanges. All input and output monomials cost at most six weighted gates per entry, since $\varpi\le3$. The private word chooses the reflections by wiring and changes to its complement. No such replacement is made in a traversal sum.

Distributing the pairs as in Lemma~\ref{lem:prime_radix_row_reduction} gives $|v'-h|\le(2Q+1)\log\ell$. Since $h\ge2^{20}k^2$, this proves the width bounds and $\sqrt{v'}<1.005\sqrt h$. The individual call acts between two equal spaces in Lemma~\ref{lem:traversal_cost_with_remainder_terms}, so this is exactly its required normalization. All controls outside the active row leave the requisite independent copies for that call unchanged.

With insertion the leading pencil term is halved. The new individual leading term is also half the original one since $1.005=2.01/2$. Hence $\epsilon$ in Lemma~\ref{lem:traversal_cost_with_remainder_terms} is unchanged and the leading coefficient is halved. With $A_1=24A_*SB$ as in Lemma~\ref{lem:separating_phases_in_one_application}, the two remaining terms fit the original comparisons since $4\cdot24\le160$ and $52(3B+7)\le650B$ for $B\ge1$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:individual_calls_at_half_width}
For the individual calls in Lemma~\ref{lem:prime_radix_row_reduction}, including the other schedules there obtained from Lemmas~\ref{lem:choosing_block_length_for_involution_products} and~\ref{lem:paired_block_multiplier_schedules}, write $h:=x/\nu$. With the same sparsity allowances and reserves, one may use
\[
 .5\le v'/h\le.501,\qquad I_0=1.42 Z\sqrt h,\qquad I_1=2B+6
\]
when exact changes are supplied at the new individual width $v'$ at normalized cost $Z$.
\end{lemma}
\begin{proof}
Put $v':=\rho^2\log|L|$. Use Lemma~\ref{lem:padding_one_half_of_a_transfer_row} with one paired block per index, retaining the full changes in every traversal sum. Its description of the individual terms applies also to Lemma~\ref{lem:choosing_block_length_for_involution_products}. Indeed in a full step each term is the original product of paired phases. At a marked step the grouping identities use only signs, selection of a partial permutation and multiplication of the corresponding phases. The restored additions use only those terms and identities, also after restriction to source and destination controls. Thus each term at fixed first frequency gives one translation of the second half, with exactly the same ordinary control action.

The unchanged first frequencies can be frozen separately. Lemmas~\ref{lem:sparse_matrix_cost_from_cube_adjacency} and~\ref{lem:weighted_translations_with_a_shared_binary_register} allow these translations and count parallel terms. No additional ordinary labels or selectors are required. Use the padded register and the complete copies of Lemma~\ref{lem:prime_radix_row_reduction} at the smaller width. Each endpoint costs at most $1.001\sqrt{.501} Z\sqrt h<.71 Z\sqrt h$ for its Fourier change. This gives the claimed sum on a full step and the same half-sum normalization on disjoint source and destination sets.
\end{proof}

\begin{lemma}\label{lem:paired_bit_marker_paths}
In Lemma~\ref{lem:controlled_prime_radix_phase_lists} replace each binary marker by a pair of bits per row. A path on $n$ slots chooses one row per slot and raises both bits of that row. For $R\ge1024$ rows per slot, sample $2^{2n+\eta}$ independent uniform paths with independent uniform $\tau$-bit tags. The expected failure fraction for the assignment in Lemma~\ref{lem:tagged_paths_for_binary_markers} is at most
\[
 n(3/4)^R+\exp(3.1n/R)2^{-\eta}/\exp(1)+
 2^{2\eta-\tau}\exp(3n/R).
\]
With such an assignment and the same keys, the $J$ cell sums at each end use widths $13\xi,273\xi$ instead of $26\xi$. For exact changes of common normalized cost $Z$ the corresponding coefficient of $Z\sqrt \xi$ including the middle is at most
\[
 W_J:=2(2^{J+1}-2)\cdot 2\cdot2\cdot496(\sqrt{13}+\sqrt{273})+10 .
\]
The direct calculation uses the same widths, marker alphabet and label bound as before. The packed ends require no increase in degrees or key counts beyond that from the new paths, and the sparse operation counts in the cell sums still suffice.
\end{lemma}
\begin{proof}
Let $X$ count the $00$ pairs at a uniform source in one slot. The estimate in Lemma~\ref{lem:tagged_paths_for_binary_markers} gives
\[
 \E[(R/(4X)){\bf1}_{X>0}]
 \le R/(R+1)+4/R+32/R^2+1920/R^3
 \le1+3.1/R ,
\]
taking zero at $X=0$. Indeed use $1/4$ as the success probability there. Conditional on all counts being positive the probability of no acting path is at most $\exp(-2^\eta\prod(4X/R))$. Each agreement between paths multiplies the reverse incidence probability by four. Thus the same miss and collision estimates give the asserted bound.

In characteristic two write a digit as $(x,y)$ as in Lemma~\ref{lem:low_rank_prime_radix_digit}. Split its prescribed operation into the part on the initial block and the part in the block indexed by the residue of $x$. At fixed frequency these commute even across keys, since they use separate cells. The first part has $21$ classes indexed by the residue of $x$, each using at most $13$ coordinates. Classify the second by the residue of $y$, allowing all $21$ blocks for the first residue, now using at most $273$ coordinates per class. The form vanishes on the indicated coordinates in each case by Lemma~\ref{lem:low_rank_prime_radix_digit}. In odd characteristic write the $256$ letters as pairs from a $16$-set. Use an initial block of $16$ coordinates and one further block of $16$ for each first letter, with the skew matrix of that lemma within each block, padded to $6006$ cells overall. Put units at the first letter and at the second letter in the corresponding block. On distinct letters only the first changed component contributes, giving one modulo two. Each nonzero difference has a unit coordinate. Thus all direct identities hold, still using one class per nonzero difference of the digit indices modulo $256$, each edge its own component. The two prescribed parts have $16$ classes each by first and second letter, of widths one and $16$, respectively.

Within each cell sum use one further pairing on its full key between the two parts. The first raises the first marker bit on every selected row and the second the second bit, using falls instead on expansion. Include any pure marker moves in the corresponding parts. All cross operations commute at fixed frequency. On each side separately use a binary tree with $16$ leaves at depth four and split five of these leaves once more. Assign the at most $21$ classes to the resulting leaves, keeping the key and assigning pure marker moves to a fixed class. In these pairings a collision on a row kills both products by the repeated move on that side's bit. Thus the argument of Lemma~\ref{lem:controlled_prime_radix_phase_lists} applies with the new widths. A leaf at depth $d$ occurs $2^d$ times since both orders of the pairing are evaluated at each split. Thus there are $11\cdot16+10\cdot32=496$ occurrences per side. Allow two repetitions of each side, two changes per occurrence and both ends to get $W_J$. Each new pairing uses one selector per incoming key. Even the $4\cdot4^5$ leaf occurrences of the two sides together are fewer than $4^9$ per cell sum, with room for the extra pairing. Outside these sums both marker moves are supplied together, as required for the original assignment and uniqueness argument.
\end{proof}

\begin{lemma}\label{lem:paired_marker_parameters}
In Lemma~\ref{lem:controlled_prime_radix_phase_lists} for $3200\le k\le65536$ use the paired markers of Lemma~\ref{lem:paired_bit_marker_paths} and
\[
 Q:=\lfloor k/160\rfloor,\quad w:=\lceil.703k\rceil,\quad
 R:=1280,\quad\eta:=\lceil.007k\rceil,\quad\tau:=\lfloor.022k\rfloor.
\]
Keep $m,H,E,M$ as defined in Lemma~\ref{lem:prime_radix_marker_parameters}. Use $P:=2^{21}$ through $k=16000$ and $P:=2^{20}$ thereafter. One can use $J:=5$, $A_*:=1.02$, $g:=16$, $G:=320$ with $u:=\lceil w/16\rceil$ and $U:=4u$. The sparse degrees, counting all terms before tests on the selectors, are at most $2^{2.5k}$. The claimed bounds for sparse volumes and work retain their form with these parameters.
\end{lemma}
\begin{proof}
By the binomial estimate of Lemma~\ref{lem:prime_radix_marker_parameters} with $w/k\le.703313$ and $Q/k\le1/160$ we have
\[
 E<1.76746k,\quad M<.2241k,\quad .232k\le m\le.235k,
 \quad m-M>.008k.
\]
Indeed $m\ge(.703-1/160)k/3$. As in Lemma~\ref{lem:balanced_partitions_of_marker_slots} perturb the five balanced counts of sum $m$ by integers of sum zero in $[-t,t]$, taking $t:=\lfloor.0016k\rfloor$ up to $16000$ and $t:=\lfloor.4\sqrt m\rfloor$ above that. Thus $5t\le m-M$ and all quotas hold. The number of perturbations is
\[
 \binom{5t+4}4-5\binom{3t+3}4+10\binom{t+2}4
 \ge (2t+1)^4/2
\]
by inclusion-exclusion and expansion. Under the uniform choice among these perturbations, each coordinate has mean zero and second moment at most $t(t+1)/3$. Indeed its weight is proportional to the number of ways to sum to its negative on the other four coordinates, symmetric and decreasing in absolute value by the convolution argument of Lemma~\ref{lem:balanced_partitions_of_marker_slots}. Thus averaging the square gives no more than for uniform weight on $[-t,t]$. By convexity in the probability bound there, the success probability of one coloring is at least
\[
 \frac{(2t+1)^4}{2m^2}\exp(-25(t(t+1)/3+1/4)/m).
\]
The exponential factor is at least $\exp(-1.67)$ by $m\ge.232k$. The numerator uses $2t+1\ge.00288k$ and $2t+1\ge.78\sqrt m$ in the respective ranges. Substituting at $3200$ and $65536$, using $2^{19}\cdot .78^4\exp(-1.67)>.703313\cdot65536\ln2$ in the second range, shows that the probability exceeds $w(\ln2)/P$, proving the covering assertion.

For the sampled paths of Lemma~\ref{lem:paired_bit_marker_paths} on all $w$ slots the expected failure fraction is below $.00005$ by substitution, using $2\eta-\tau\le3-.008k$. Retain sources in which the fractions of both $00$ and $11$ pairs in every slot are at most $.335$, losing at most $2w\exp(-2R(.085)^2)<.001$. On the central control sum of Lemma~\ref{lem:controlled_prime_radix_phase_lists} impose the same tests at both ends with bound $.34$. This does not change the assigned calculations. In the paired expansion at a slot, each part and the central term make at most one complete pair move apiece. The intermediate fractions thus differ from the source by at most $6/R<.005$, reading expansion backwards from its retained output. Equivalently one may expand the outer pairings before imposing the tests.

At any test word and any fixed $M$ marked slots the number of sampled paths selecting $00$ on all other slots has mean at most $H_*:=2^{2w+\eta}(.34)^{w-M}$. This holds also for $11$. The probability of exceeding $2H_*$ is at most $\exp(-(2\ln2-1)H_*)$ by the moment of two to the count. Since $H_*\ge2^{.3k}$, the union bound over $2^{2Rw+w+1}$ tests costs less than $.001$. Counting all sources lost on failure and averaging, fix a path list with retained fraction above $.985$, sufficient for $A_*$.

The central degree in either direction is at most $2^{E+1}H_*<2^{2.44k}$ since each list and pattern fixes the marked slots. In the two other bounds $D_2,D_3$ of Lemma~\ref{lem:prime_radix_marker_parameters} use $R^a$, $a:=\lceil M/5\rceil\le.04514k$, and $u\le.04427k$. The binomial bound there gives $D_2<2^{2.49k}$ and $D_3<2^{2.44k}$. The direct construction takes the four-group rule in Lemma~\ref{lem:prime_radix_direct_monomials} throughout, since this is exactly the degree estimate with $U=4u$. All selector families on the phase side use list, pattern, local or cell keys as in Lemma~\ref{lem:controlled_prime_radix_phase_lists}, still with at most $2^{2.5k}$ choices. In particular there is no selector family indexed by all sampled paths together with all patterns. Use the two ends of Lemma~\ref{lem:paired_bit_marker_paths}, keeping the same central calculations, direct pieces and middle maps. This proves all the bounds.
\end{proof}

\begin{lemma}\label{lem:two_reduction_batch_cost}
Let $\varpi=\ell$, $x_0$ be the initial width with $z_0:=\log x_0\ge24000$, and $z:=\log x$ at a descendant. If
\[
 z\in[3682,4000]\cup[60000,65536],\qquad z\le4000\text{ if }z_0<10^6,
\]
an exact batch costs at most $2^{87.35}\sqrt x$ per entry in two reductions, with at most $x_0/32$ additional bits per reduction. For $z\le4000$ the coefficient improves to $2^{85.80}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:prime_radix_row_reduction} with Lemma~\ref{lem:paired_marker_parameters} for the paired markers and phase sums. Use the following parameters, with $A$ and $I$ the cube cost exponents on the pencil and individual sides, respectively.
\[
 \begin{array}{c|rrrrrrrr}
 z&T&X&L&F&A&I&U_a&U_i\\\hline
 [3682,4000]&219&33.52&68.30&99.49&156&151&12670&5494\\
 {[60000,65536]}&260&37.55&68.30&102.43&186.40&180.60&200753&120100
 \end{array}
\]
Take $k:=\lfloor z-T\rfloor$, $\nu:=2^k$ and $h:=x/\nu$. Thus $3200\le k\le65536$ and $T\le\log h<T+1$. By Lemma~\ref{lem:prime_radix_row_reduction} the individual width $v'$ and the widths $V,\xi,13\xi,273\xi$ from Lemma~\ref{lem:paired_bit_marker_paths} satisfy
\[
 .999\le v'/h\le1.002,\qquad 1\le V/h\le2^X,\qquad 1\le \xi/h\le2^{16.22}.
\]
Indeed $\rho^2=Q$ and we use Lemma~\ref{lem:full_step_with_paired_row_transforms} on the individual calls, without the padding on that side. For $k\ge t$ use $k/Q\le160/(1-160/t)$ and $u/k\le.703/16+1.0625/t$ in the formulas of Lemma~\ref{lem:prime_radix_row_reduction}. With $t=3200$ take $k\le3781$ for the first line. For the second line take $t=16000$, since $59740\le k\le65276$. All log widths lie in $[218,255)$ in the first line and $[259,299)$ in the second, with the individual log width below $262$ there. In the second line the packed changes through width $273\xi$ have log widths below $261+16.22+\log273<286$. Thus Lemma~\ref{lem:prime_radix_terminal_reduction} applies. Use Lemma~\ref{lem:separating_phases_in_one_application} for a single phase application. Put
\[
 A_0:=2^F\sqrt h,\qquad I_0:=1.005\cdot 2^L\sqrt h
\]
for the leading terms. For direct and packed changes respectively take $(L_*,L_p):=(68.30,68.30)$ on the first line and $(70.82,70.18)$ on the second by Lemma~\ref{lem:prime_radix_terminal_reduction}. Each direct sum in Lemma~\ref{lem:paired_marker_parameters} uses the marker placements of Lemma~\ref{lem:prime_radix_direct_monomials}. Lemma~\ref{lem:paired_shift_and_character_endpoints} gives total relative volume $16$ for its seven pieces since the marker assignments are independent of the cells and all inherited selections act inside the shift sum or outside the pairing. Also $W_5<2^{22.25}$ by Lemma~\ref{lem:paired_bit_marker_paths} and
\[
  1.02(16\cdot320\cdot 2^{L_*+X/2}+2^{L_p+22.25+8.11})<2^F.
\]

Use Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with degrees padded to $2^c$, taking $n=3$ on the individual and scalar maps and $n=4,5$ respectively for the pencil. Take $c:=\lceil2.5k\rceil$ for the pencil sum and $c:=k+18$ for the individual and scalar maps, covering both $2^{2Q}$ and $2\nu(k+1)$ on this latter side. The indices $c+\lceil(c+1)/n\rceil$ are at most $U_a,U_i$ respectively. Thus Lemmas~\ref{lem:recursive_cube_bounds_in_positive_characteristic}, \ref{lem:refined_cube_cost_exponents} and~\ref{lem:traversal_cost_for_exact_calls} give $B_a:=41n_a2^A$ and $B_i:=123\cdot2^I$ with $n_a:=4,5$ in the respective rows.

Take $A_1:=1.04 S B_a$ with $S:=9088P+2^{31}+100w$. As in Lemma~\ref{lem:prime_radix_terminal_reduction} at $J=5$, insertion gives $9088P$ central sparse calls. The cell, direct and middle calls fit $2^{31}+100w$ by Lemma~\ref{lem:controlled_prime_radix_phase_lists}, allowing four calls per direct sparse operation. The bound includes assignments and at most $100S$ additional weighted operations per assignment, since $A_*=1.02$.
Take $I_1:=2B_i+6$ and $B:=B_i$. The schedule consists of one full step. Use Lemma~\ref{lem:traversal_cost_for_exact_calls} with
\[
 \frac{\widehat A}{\sqrt h}:=2^F+(1.04 S B_a+64)/\sqrt h,\qquad
 \frac{\widehat I}{\sqrt h}:=1.005\cdot 2^L+(4.2B_i+6)/\sqrt h .
\]
In each row the second expression is below $2^{80}$ while the first exceeds $2^{99}$. By substitution at $h=2^T$ in these two decreasing bounds, with $P=2^{21},2^{20}$ respectively and $w\le65536$, the cost normalized by $\sqrt x$ is at most
\[
 3.69\sqrt{\widehat A\widehat I/h}+2/\sqrt h
 <\begin{cases}2^{85.80}&z\le4000,\\
 2^{87.35}&z\ge60000 .
 \end{cases}
\]
The last term covers signs and exterior operations as in Lemma~\ref{lem:prime_radix_row_reduction}. The cube reserve exponents are at most $19562$ and $462979$ in the respective rows, both at most $.96z_0$, $5.4k+2\le.86z_0$ and $z-k+76\le457$. Thus sites, rows and cube reserves fit $x_0/32$ besides the child.
\end{proof}

\begin{lemma}\label{lem:initial_width_single_reduction}
Take $\varpi=\ell$ and $524\le X:=\log x_0\le50000$. For $z:=\log x\le D_0$, where $D_0:=196$ for $X<1850$ and $D_0:=332.8$ otherwise, an exact batch at width $x$ costs at most $2^{72.35}\sqrt x$ per entry in at most one reduction, using at most $x_0/32$ additional bits.
\end{lemma}
\begin{proof}
Through $z=144$ use Lemma~\ref{lem:one_digit_transform_cost}, since $1.48\cdot2^{25}<1.053\cdot2^{72}<2^{72.35}$, using the first estimate below $z=50$. For $196<z\le332.8$ we have $X\ge1850$, so use the fourth bound of Lemma~\ref{lem:prime_radix_terminal_reduction}.

For the remaining widths use the proof of Lemma~\ref{lem:prime_radix_terminal_reduction} with $Q=\rho=1$, $g=16$, $u=4$, $G=256$ by Lemma~\ref{lem:binary_tree_direct_monomials} on a full tree of depth four, using $g^2=256$ and the first row of Lemma~\ref{lem:single_phase_pattern_counts}. Put $\nu:=2^k$ and $h:=x/\nu$. Take
\[
 \begin{array}{c|rrrr}
 z&k& n_a& n_i&\log h\\\hline
 (144,183]&86&7&4&(58,97]\\
 (183,196]&98&10&6&(85,98]
 \end{array}
\]
We use the construction directly also at $k=86$, without the parameter table of Lemma~\ref{lem:prime_radix_row_reduction}. Indeed $z-k\ge58>20+2\log k$, so the paired block bound $.5h\le\log|L|\le.501h$ holds at $Q=\rho=1$. Take the single block itself as one full step. Separate the at most four terms on each row exactly as in the proof of Lemma~\ref{lem:prime_radix_row_reduction}, using the substitution in the proof of Lemma~\ref{lem:separating_phases_in_one_application}. The proof of Lemma~\ref{lem:prime_radix_direct_monomials} uses $u=4$, $R'=\lceil1.82\cdot1784u\rceil\ge65$ and seven pieces here. We check the degree, label and space bounds separately.
The label fits since $k+2+63+9+1\le8\cdot22$. With at most five marks per part the three degree exponents are at most
\[
 k+130,\qquad k+2+\log\binom{63}5+5\log(65\cdot273^2),
 \qquad k+6+\log 5+4\log(1785\cdot86428)
\]
and hence at most $c:=k+136$. The coefficient count $12\nu^{1.5}(k+2)^2$ fits $2^c$. For the $448$ leaves with restricted keys in Lemma~\ref{lem:prime_radix_terminal_reduction} use $c_1:=k+102$, since
\[
 4\sum_{j=0}^5\binom{63}j(4\cdot169\cdot65)^j<2^{102}.
\]
Pad to $2^c,2^{c_1},2^{k+8}$ as there. With parameters $n_a,16,n_i$ the indices in Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} are at most $260,214,126$ respectively. Thus Lemmas~\ref{lem:cube_adjacency_by_poisson_sampling}, \ref{lem:cube_bounds_with_unequal_row_capacities} and~\ref{lem:traversal_cost_for_exact_calls} give
\[
 B_a:=41n_a2^{93},\qquad B_1:=41\cdot16\cdot2^{83},\qquad B_i:=41n_i2^{66},
\]
using $r=5$ throughout and the original $U=126$ row. For space the cube reserves use at most $2^{475}$ bits. In particular, for both values of $k$,
\[
 2^{12}\nu+\nu+2^{10}\nu^{2.701}(1+k)+2^{24}k^2+1<2^{2.9k},
 \qquad 2^{26}(1+\rho)^4<\sqrt\nu ,
\]
covering the ordinary bits besides selectors and the exterior operations as in Lemma~\ref{lem:prime_radix_row_reduction}. Including the largest site reserve and all selectors in the row count of Lemma~\ref{lem:prime_radix_terminal_reduction} gives fewer than $x_0/32$ extra bits since
\[
 2^{c+2.9k}+2^{2c+32}+2^c+2^{475}+2^{269}+2^{2.9k}+2^{180}<2^{519}.
\]

Use the insertion and the individual half change from Lemma~\ref{lem:prime_radix_terminal_reduction}. All changes have width at least $.5h\ge2^{57}$. By Lemmas~\ref{lem:one_digit_transform_cost} and~\ref{lem:binary_tree_direct_monomials} take $A_0:=2^{41.70}\cdot1.053h$ and $I_0:=1.01\cdot1.053h$, since
\[
 1.65(16G\cdot.501\cdot6006u\lceil1.82\cdot1784u\rceil
 +W'\cdot.501wR)<2^{41.70}
\]
with $W'$ from Lemma~\ref{lem:prime_radix_terminal_reduction} for $L'=124$. With the same central and cell counts at $J=5$ put
\[
\begin{aligned}
 \widehat A&:=A_0+1.7((9088P+2^{17})B_a+124\cdot512(64B_a+448B_1))+64,\\
 \widehat I&:=I_0+32+2.2B_i .
\end{aligned}
\]
Since $\widehat I/\widehat A<2^{-10}$ by $h\ge2^{58}$, Lemma~\ref{lem:traversal_cost_for_exact_calls} gives normalized cost at most
\[
 3.69\sqrt{\widehat A\widehat I/h}+2/\sqrt h<2^{72.35}.
\]
Indeed use $2/\sqrt h<1$ and convexity of $\widehat A\widehat I/h$ in $\log h$. Substituting both endpoints of each interval gives exponents below $72.34$ and $71.84$ respectively.
\end{proof}

\begin{lemma}\label{lem:splitting_sparse_calls_by_list_blocks}
In Lemma~\ref{lem:prime_radix_row_reduction} take $X\ge524$, $96\le k\le.333X$ with $k\le.331X$ if $X<24000$, and put $R_0:=\lfloor.465X\rfloor$. For $300.8\le X<524$ also allow $96\le k\le K$ in the following table.
\[
 \begin{array}{c|rrrr}
 X &[300.8,366)&[366,428)&[428,482)&[482,524)\\\hline
 K&99&114&138&158\\
 R_0&141&175&194&222
 \end{array}
\]
In the last range also allow $R_0=228$ for $k\le146$. Each sparse call can be summed in at most $2^{1+\max(0,2.4k-R_0)}$ blocks of degree at most $2^{R_0}$. After fixing unchanged addresses separately for each block, its ordinary side $N'$ satisfies $2^{R_0}\log(2N')\le2^{.989X}$ for $X\ge524$ and $2^{R_0}\log(2N')\le2^{.993X}$ otherwise. The Fourier calls are unchanged.
\end{lemma}
\begin{proof}
Outside the phase calculation of Lemma~\ref{lem:controlled_prime_radix_phase_lists}, group matchings by Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}. We may use at most
\[
 3\nu^{1.5}(k+2)+32+2^{12}\nu\rho^2+\nu+2^{k+2Q}
\]
ordinary bits by the coefficient space calculation of Lemma~\ref{lem:large_width_prime_radix_row_bound}. Indeed a power $p^h>1$ in Lemma~\ref{lem:active_involution_product_cost} is at most $3\sqrt\nu$ and the side in Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} has logarithm at most $\nu(p^h-1)\log p$. The bound includes the selectors separating coefficients from phases. It also suffices for the individual and scalar maps, fixing addresses as in Lemma~\ref{lem:prime_radix_row_reduction}.

For the phase calculation pad the list index to $2^{k+2Q}$ possibilities. Put $j:=\max(0,\lceil2.4k-R_0\rceil)$. Then $j\le k+2Q$. For $X<524$ use $1.4k<R_0$. For $X\ge524$ and $k\le.331X$ this follows from $1.4k<.465X$ and $Q\ge1$. Otherwise $X\ge24000$ and $k>4096$, so $Q\ge k/240$ and $(1.4-2/240)\cdot.333<.464$. In each sparse sum indexed by lists, group its terms by the first $j$ list bits. Only this sum is split. Its entire output is formed before the next operation.

Retain the full list in each key even when dropping inherited selectors. The degree bounds $D_1,D_2,D_3$ in Lemma~\ref{lem:prime_radix_marker_parameters} all contain the factor $2^{k+2Q}$. For a fixed list the counts omit this factor. In $D_1$ we count patterns and paths. In $D_2$ we count marked slots, path restrictions, columns and full digits for the cell keys. For the local digit transitions count full digits at one end or label digits and rank indices at the other as in Lemma~\ref{lem:controlled_prime_radix_phase_lists}. In $D_3$ the local patterns, paths and direct labels of Lemma~\ref{lem:prime_radix_direct_monomials} remain to be chosen. Hence each group has degree at most $2^{2.4k-j}\le2^{R_0}$ before testing selectors, including parallel translations.

The same bound counts the bits that can change in any one selector family. Before the local pairings the original patterns use at most $2^E$ keys. Local label digits have no more choices than full digits, and a cell split can keep the whole cell key. Local direct pairings use at most $D_3$ keys. Each of these counts is again divided by $2^j$. At most $32$ families are simultaneous. Indeed one can allocate them by nesting depth since successive calls at the same depth restore these bits. Besides the outer coefficient selector, the direct calculation uses at most five group splits, one separation and one final pairing. The packed calculation uses at most eight cell pairings followed by either nine splits or eight local digit pairings. The middle uses none of these additional selections. Freeze all selector bits unchanged by that group on each call, allowing dependence of the weights on their fixed values. In particular signed flips may read earlier bits without changing them. The same argument applies to rises and falls. The unindexed middle calculations use no selectors and may be split by ordinary matchings. On each complete copy the remaining digit and marker bits number at most $2^{24}k^2$ by Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Packing replaces digits, and the cell addresses are fixed in the basis of each call.

Thus $\log(2N')\le2^{1.56k}+2^{5+R_0}$ for $k\ge160$, using $3(k+2)\le.96\cdot2^{.06k}$ there and $\rho^2\le k^2$. Below $160$ replace $1.56$ by $1.587$, using $3(k+2)\le.96\cdot 2^{.087k}$ for $k\ge96$. For $X<524$ the maxima of $R_0+1.587K$ and $2R_0+5$ in the four ranges are at most $298.12,355.92,413.01,472.75$, respectively, giving the claimed bound after adding the two terms. Otherwise $.465+1.56\cdot.333<.985$ and $.465X+1.6\cdot160<.954X$. Since $X\ge524$,
\[
 2^{.985X}+2^{.93X+5}<2^{.989X}.
\]
Each block restores the site registers, which can therefore be reused.
\end{proof}

\begin{lemma}\label{lem:binary_tree_direct_monomials}
With the digit and marker construction of Lemma~\ref{lem:prime_radix_direct_monomials} use $g\le32$ groups on a binary tree of depth at most five, with $u:=\lceil w/g\rceil\ge2$ and $R'\ge R$. Denote the leaf depths by $d_i$ and put $G:=\sum_i2^{d_i}$. Suppose the number of original indices is at most $2^E$ including the lists. One may use Fourier changes of total relative volume at most $16G$, with the same $2^{22}$ bounds for the sparse volume and the other work. The degree and number of selectors in each family are at most
\[
 \max\{2^E,2^{k+2Q+u}\binom{u+Q}Q(1785\cdot86428)^u\}.
\]
For the phase side of Lemma~\ref{lem:separating_phases_in_one_application} the outer insertion still applies, with its original sparse multiplier. If both index bounds include the full list factor with the corresponding per-list bounds, fixing $j$ list bits in a sparse sum saves the factor $2^j$ there also for the number of selector bits changed per family.
\end{lemma}
\begin{proof}
Pair as in Lemma~\ref{lem:prime_radix_direct_monomials}. In every leaf separate the inherited index from the local key, taking the latter to consist of the full list and its pattern on just this group. Write this pairing as $C\circ H$ as in Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals}. Here $C$ carries the inherited factors and one selection move for the local key. In $H$ put one term per distinct local key with the complementary move.

Apply the seven pieces and the shift and character pairing of Lemma~\ref{lem:prime_radix_direct_monomials} to $H$. Put the local key move only on the shift sum. Each branch through $H$ encounters exactly one such sum $S$. The inherited map commutes with the placements on a piece, since any prescribing source is unchanged. It acts identically on local markers, digits, cells and the fresh selectors for the shift and character pairing. In particular it commutes with the character side. For each branch $P S Q'$ we therefore have
\[
 C\circ(P S Q')=P(C\circ S)Q'.
\]
Replace $S$ by the two orders of the two sparse sums with their indicated coefficients. Thus the changes outside this substitution are paid just once. There are $2^{d_i}$ occurrences of leaf $i$ and four change positions per piece. By Lemma~\ref{lem:paired_shift_and_character_endpoints} the seven pieces together have relative volume at most $16$ per occurrence. Indeed the two ends select local marker words independently of cells and occupied factors. The prescribed rows are carried by conditional permutations of entire rows. The substitution just made lies between the changes of the shift sum. If a further coefficient pairing is required, the original phase control occurs only in the inherited sum on its branch, once in either order above. Insert the coefficient pairing there by Lemma~\ref{lem:separating_phases_in_one_application}. This does not repeat a Fourier change.

The inherited keys are restrictions of the original indices. For the separate shift and character sums use the count in Lemma~\ref{lem:prime_radix_direct_monomials} with $U=u$, since only local keys are extended by the paths and labels. Separating the calls avoids multiplying their degrees. Every key retains the list, so the same counts after fixing list bits apply both to transitions before selector tests and to changed selector bits. In the direct calculation before outer insertion there are at most $7G$ pieces and fewer than $G$ tree joins with repetitions. Per piece there are two orders for the shift and character pairing, each using a character sum and two orders of the inherited and shift sums. Even allowing $200$ calls or weighted operations per piece or join, including masks, scalings and additions, gives less than $2^{22}$ since $G\le1024$. The same registers suffice since the paired orders are evaluated separately.
\end{proof}

\begin{lemma}\label{lem:reduced_width_for_tree_cell_sums}
For the cell sums in Lemma~\ref{lem:controlled_prime_radix_phase_lists} one may replace the changes of width $26\xi$ by changes of width $13\xi$ and take
\[
 W:=2(2^{J+1}-2)\cdot2(208768+1984)\sqrt{13}+10
\]
with unchanged degree, sparse cost and space bounds. The keys can retain their full lists and prescriptions.
\end{lemma}
\begin{proof}
Use the two blocks of each prescribed operation as in Lemma~\ref{lem:paired_bit_marker_paths}, including its construction on pairs of letters from a $16$-set in odd characteristic. Use just the original single marker per row. Index the classes by the two residues modulo $21$ in characteristic two and by the two letters otherwise, adding empty classes to obtain a square of side $21$. Place any pure marker move in one fixed class. For each first index there are at most $13$ initial coordinates. For each pair of indices there are at most $13$ more coordinates in the block specified by the first index. Pad the sets separately with unused coordinates when needed.

Use the bisection of Lemma~\ref{lem:controlled_prime_radix_phase_lists} on the classes, retaining the key at each split. Consider a subtree all of whose leaves have the same first index. Make the change on its initial coordinates in every row of every slot just once upon entering the subtree and undo it upon leaving. This is a common change of basis for every operation inside. Indeed at fixed data frequency the initial characters read only complementary coordinates by the vanishing of the skew form on the selected coordinates. The shifts on the selected coordinates become characters on their transformed addresses. The other blocks are disjoint from the initial block, and markers and selectors act on separate registers. Thus the transformed addresses stay fixed. At each leaf change and restore only the second set of coordinates. In the resulting sparse maps both sets of addresses are fixed and the characters still give translations on the original data. This also works with inverse operations and falls. Conjugation distributes over sums and products, so the common change and its inverse cancel between successive factors even when only some slots are active. Both orders and all collision identities are preserved. There is no pairing between the two sets of coordinates and no new family of selectors.

Begin at depth five with $32$ vertices and split ten. For each first index put sixteen classes below one vertex at depth five, using four further levels. Put its other five classes below one further vertex, using the remaining vertex at depth five and the twenty at depth six. For each set of five use three leaves at relative depth two and two at relative depth three. The total depth is at most nine. A node at depth $d$ occurs $2^d$ times from the two orders at every split. Thus the counts of pairs of changes on the first and second sets per cell sum are respectively
\[
 21\cdot32+32+20\cdot64=1984,\qquad
 21\cdot32\cdot256+(32+20\cdot64)(3\cdot4+2\cdot8)=208768 .
\]
Use $2^{J+1}-2$ cell sums at either end and keep the ten middle changes. The depth bound preserves the sparse count and both sets together fit the original space.
\end{proof}

\begin{lemma}\label{lem:full_step_at_intermediate_widths}
Consider the single full step in Lemma~\ref{lem:prime_radix_row_reduction} at $96\le k\le16550$ with $\rho^2=Q$, $h:=x/\nu$. Use the child and sparse hypotheses there, permitting also individual log widths down to $z-k-1$. The pencil cost per entry is at most
\[
 2^F Z\sqrt h+24A_*SB,\qquad
 F:=\begin{cases}34.48&k<160,\\35.16&k\ge160.\end{cases}
\]
Here $S$ is defined as in Lemma~\ref{lem:controlled_prime_radix_phase_lists} with $P$ of Lemma~\ref{lem:balanced_partitions_of_marker_slots}, $J=5$ throughout. Take $A_*$ from the table below. The space, upper child log widths and sparse splitting of Lemmas~\ref{lem:prime_radix_row_reduction} and~\ref{lem:splitting_sparse_calls_by_list_blocks} are unchanged. One may use the individual estimate of Lemma~\ref{lem:full_step_with_paired_row_transforms}.
\end{lemma}
\begin{proof}
Keep $Q,g$ of Lemma~\ref{lem:prime_radix_marker_parameters} and put $w:=\lceil.67k\rceil$ except where specified. Use
\[
 \begin{array}{c|cccc}
 k&R&\eta&\tau&A_*\\\hline
 96\text{ to }252&w&2&9&1.65\\
 253\text{ to }859&\lceil.6w\rceil&5&21&1.10\\
 860\text{ to }1149&320&7&22&1.12\\
 1150\text{ to }1528&320&\lfloor.007k\rfloor&\lfloor.022k\rfloor&1.12\\
 1529\text{ to }16550&320&\lfloor.007k\rfloor&\lfloor.022k\rfloor&1.05
 \end{array}
\]
Override $(w,R,\eta,\tau)$ at the following integers.
\[
 \begin{array}{c|rrrrrrr}
 k&96,97&113&114&115&116&117,118&137,138\\\hline
 w&64&73&73&73&73&79&91\\
 R&51&65&75&90&95&65&65\\
 \eta&3&3&3&2&2&3&4\\
 \tau&12&11&10&9&8&16&16
 \end{array}
\]
Use $u:=\lceil w/g\rceil$, $U:=u$ and the formulas for $m,H,E,M,a,D_1,D_2,D_3$ of Lemma~\ref{lem:prime_radix_marker_parameters}. At each integer we have
\[
 M\le m,\qquad 250(m-M)\ge k\quad(k\ge1529),\qquad D_i^5\le2^{12k}\quad(1\le i\le3).
\]
For these finite comparisons compute the binomials by successive multiplication and division as there, choosing the least integer $M$ with $2^{8M}\ge2^{k+2Q+w+\tau+1}H$. For $k\le1528$ we still have $22\le m\le.224k+1$ and $w\le\lceil.67k\rceil$. Hence the balanced count test of Lemma~\ref{lem:balanced_partitions_of_marker_slots} applies even with five parts below $160$. For $k\ge1529$ the perturbation test there applies unchanged.

The failure estimate of Lemma~\ref{lem:tagged_paths_for_binary_markers} gives respective bounds
\[
 .391,\quad .09,\quad .10,\quad .10,\quad .04
\]
in the five ranges. In the first range use the original estimate outside the overrides. For the overrides with $R\ge65$ substitution gives less than $.367$. At $96,97$ use
\[
\begin{gathered}
 51/52+2/51+8/51^2+240/51^3<1+1.28/51,\\
 64\cdot2^{-51}+\exp(1.28\cdot64/51-1)/8+\exp(64/51)/64<.30 .
\end{gathered}
\]
In the next two ranges use $R\ge102$, $w/R\le5/3$ and $R=320$, $w\le770$ respectively. In the last two the bound
\[
 11090\cdot2^{-320}+\exp(1.2(.67k+1)/320-1)2^{1-.007k}
 +\exp((.67k+1)/320)2^{1-.008k}
\]
decreases, so substitute the left endpoints. In every case $f$ equal to one minus the indicated bound satisfies $\lceil4096/(.9997f)\rceil/4096\le A_*$.

Now apply Lemma~\ref{lem:controlled_prime_radix_phase_lists} with these parameters, using Lemma~\ref{lem:binary_tree_direct_monomials} on the complete balanced tree, so $G=g^2$. For the cell sums use the changes of width $13\xi$ and the value of $W$ from Lemma~\ref{lem:reduced_width_for_tree_cell_sums}. Insert the coefficient sum by Lemma~\ref{lem:separating_phases_in_one_application} also inside the direct calculation as justified in Lemma~\ref{lem:binary_tree_direct_monomials}. This gives the claimed sparse term, using the same supports and at most the same number of simultaneous families as in Lemma~\ref{lem:splitting_sparse_calls_by_list_blocks}.

Put $X':=.501\cdot6006u\lceil1.82\cdot1784u\rceil/Q$ and $Y':=.501wR/Q$. Then $V/h\le X'$ and $\xi/h\le Y'$ by Lemma~\ref{lem:prime_radix_row_reduction}. With the revised $W$, upper bounds for the logarithms of the indicated quantities are
\[
 \begin{array}{c|rrrrr}
 k&96\text{--}159&160\text{--}447&448\text{--}1149&1150\text{--}1528&1529\text{--}16550\\\hline
 \max(X',26Y')&28&32&33&33&39\\
 A_*(16g^2\sqrt{X'}+W\sqrt{Y'})&34.48&35.16&35.16&35.09&34.98
 \end{array}
\]
For each successive integer $k$ round each square root, including $\sqrt{13}$ in $W$, up to the next multiple of $2^{-32}$ by squaring integers, and compare hundredth powers. We have $u\ge Q$ and $R'\ge R$ throughout, so the lower width and bit comparisons of Lemma~\ref{lem:prime_radix_row_reduction} apply as well. The individual estimate uses only $Q$ and the full step.
\end{proof}

\begin{lemma}\label{lem:five_reduction_batch_bound}
For $\varpi=\ell$ and $524\le X:=\log x_0\le50000$, an exact batch at width $x_0$ costs at most $2^{150.47}\sqrt{x_0}$ per entry in at most five reductions with at most $x_0/32$ additional bits per reduction.
\end{lemma}
\begin{proof}
Use $D_0$ from Lemma~\ref{lem:initial_width_single_reduction} and $A_i:=72.35+19.53i$ for $0\le i\le4$. Put $E_*:=125$ for $X<1850$ and $194$ otherwise. For $i=1,\ldots,4$ put $D:=D_{i-1}$ and define
\[
\begin{aligned}
 K_i&:=\lfloor\min\{.331X,(.465X+(D-40)/2-E_*-47+A_i-5)/2.4\}\rfloor,\\
 D_i&:=D+K_i-40 .
\end{aligned}
\]
Then $D_4\ge X$. Indeed replace each floor by its argument minus one. The resulting recurrence is increasing in $D$. Its fourth value is concave in $X$ on each range. In the first range it exceeds $564$ and $1946$ at $524$ and $1850$, respectively. In the second range it exceeds $2082$ and $52242$ at $1850$ and $50000$. All $K_i\ge96$ by evaluating at each left endpoint and using monotonicity.

We prove a bound of $2^{A_i}\sqrt x$ per entry for $z:=\log x\le\min(X,D_i)$. Lemma~\ref{lem:initial_width_single_reduction} gives the initial bound. For $D<z\le D_i$ take $k:=\max(96,\lceil z-D+39\rceil)\le K_i$. Since $k\le.331X\le16550$, every child in Lemma~\ref{lem:full_step_at_intermediate_widths} has log width at most $D$, and $z-k\ge D-40$ unless $k=96$, when $z-k>D-96$. Thus $z-k\ge20+2\log k$.

Take $R:=\lfloor.465X\rfloor$. Use Lemma~\ref{lem:splitting_sparse_calls_by_list_blocks} and apply Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $n=9$ and $c=R$ on each block padded to degree $2^c$, so the cube index $l:=R+\lceil(R+1)/9\rceil$ is at most $.52X+3$. Use the rows at the following $U$ in Lemmas~\ref{lem:cube_adjacency_with_norm_graphs}, \ref{lem:cube_bounds_from_binary_matching} and~\ref{lem:recursive_cube_bounds_in_positive_characteristic}, taking the last applicable row.
\[
 \begin{array}{c|l}
 X<1850&425,572,700,900,1200\\
 X\ge1850&1235,1700,2405,3690,5494,6832,9272,12336,17000,26390
 \end{array}
\]
In either line the intervals $[Q/.98,(U-3)/.52]$ overlap successively and cover the indicated range through $50000$, and all exponents satisfy $E\le E_*$. Take the cube circuits over the prime field as in Lemma~\ref{lem:traversal_cost_for_exact_calls}. Including weight and addition gives at most $2^{E+12}$ per block, since $3\cdot41\cdot9+1<2^{12}$. The normalized sparse term has exponent at most
\[
 W:=1+\max(0,2.4k-R)+E+12+30.50-(z-k)/2.
\]
For $k=96$ instead take $c=231\le R$, $n=8$, giving $l=260$ and $E=93$ by Lemma~\ref{lem:cube_adjacency_by_poisson_sampling}, so $W\le 1+93+12+30.50-(196-96)/2=86.50$. Otherwise if $2.4k\le R$ there is just one block. Omitting the initial $1$ in $W$ and using $41\cdot9+1<2^{8.6}$, the exponent is then at most $E_*+39.10-(D_0-40)/2\le86.71$. When $2.4k>R$ we have
\[
 W\le2.4K_i-.465X+47+E_*-(D-40)/2\le A_i-5.
\]
Since $86.71\le A_1-5$, it suffices to obtain leading exponent $19.47$ with the same sparse allowance. Apply Lemma~\ref{lem:full_step_at_intermediate_widths} with $Z:=2^{A_{i-1}}$ and $h:=x/\nu$. Thus for Lemma~\ref{lem:traversal_cost_with_remainder_terms} take
\[
 A_0:=2^{35.16} Z\sqrt h,\quad I_0:=1.005 Z\sqrt h,
 \quad A_1':=24A_*SB,\quad I_1':=2B+6,
\]
writing primes on the remainders to distinguish them from the induction exponents. With $\epsilon:=\sqrt{1.005/2^{35.16}}$ we have
\[
 3.69\sqrt{1.005\cdot2^{35.16}}<2^{19.47},\qquad
 96\epsilon A_*S+650/\epsilon+1<2^{30.50}.
\]
For the second bound use $A_*\le1.65$, $w\le16550$ and the first three bounds on $P$ in Lemma~\ref{lem:balanced_partitions_of_marker_slots} with $J=5$. Thus $2^{19.47-19.53}+2^{-5}<1$ proves the induction.

The site, cube and row reserves fit $x_0/32$ since $2.9k<.96X$, $l+9\le.96X$ and
\[
 2^{.989X}+2^{.98X}+2\cdot2^{.96X}+2^{X-20}<2^X/32 .
\]
\end{proof}

\subsection{The remaining finite widths}
\begin{lemma}\label{lem:segmented_prime_radix_phase_lists}
Use the prime-radix phase setting of Lemma~\ref{lem:prime_radix_direct_monomials} with $k\ge180000$ and
\[
 Q:=\lfloor k/70\rfloor,\quad w:=\lceil.711k\rceil,\quad
 R:=\max(1280,\lceil w/2^{36}\rceil),\quad u:=\lceil w/32\rceil .
\]
Let $V$ be as in Lemma~\ref{lem:prime_radix_direct_monomials}, and $\xi$ as in Lemma~\ref{lem:controlled_prime_radix_phase_lists} for $1\le\rho\le Q$ with $\rho^2$ integral.
Use exact child changes with normalized cost at most $Z$ at widths $V,\xi,13\xi,273\xi$.
For at most $2^{k+2Q}$ lists with one weighted partial permutation each the Fourier cost per entry of the sum is at most
\[
 1.02(28\cdot1280\sqrt V+2^{27.30}\sqrt \xi)Z .
\]
When $k\ge700000$ one may instead take $u:=\lceil w/26\rceil$ in $V$ and replace $1280,27.30$ by $736,25.30$ respectively. There are at most $2^{100}k^{10}$ sparse or weighted scalar operations and selector families. The sparse degree is at most $2^{1.86k}$ before testing selectors. For the phase side of a separation as in Lemma~\ref{lem:prime_radix_row_reduction}, the degree and number of selector bits changed per family in a list-indexed sparse sum both decrease in this upper bound by a factor $2^j$ on fixing $j$ of the $k+2Q$ list bits. Besides child and sparse reserves, $32V+273\xi+2^{1.90k}$ bits suffice.
\end{lemma}
\begin{proof}
Use the cells, digits and direct pairing of Lemma~\ref{lem:prime_radix_direct_monomials} with $32$ groups. Use the polynomial and full error expansion of Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Put
\[
 \begin{aligned}
 m&:=\lfloor.232k\rfloor+1,\qquad
 E:=k+2Q+w+\log\binom{m-1+Q}Q,\\
 \eta&:=\lceil.000026k\rceil+12,\qquad
 \tau:=\lceil.000077k\rceil+41,\qquad M:=\lceil(E+100\tau)/8\rceil.
 \end{aligned}
\]
Use budget $m-1$ in Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}, so $Q+3(m-1)\le w$. First count the column lengths of total index at most $m-1$, then a subset of the slots. Thus in either expansion there are at most $2^E$ terms after combining repetitions, with at least $m$ erasures in each error. The binomial estimate of Lemma~\ref{lem:prime_radix_marker_parameters} gives
\[
 E<1.81826k,\qquad E+100\tau<1.85k,\qquad M<.232k<m,
\]
using $w/k\le.711006$ and $1/k\le1/180000$ for the roundings.

Take $R$ pairs of binary markers per slot on the first $R$ rows as in Lemma~\ref{lem:paired_bit_marker_paths}. Divide the slots into $100$ fixed consecutive blocks of nearly equal sizes. On each block of $n\le.00712k$ slots take the $2^{2n+\eta}$ paths with $\tau$-bit tags of Lemma~\ref{lem:paired_bit_marker_paths}. The expected failure fraction on a block is at most
\[
 n(3/4)^R+\exp(3.1n/R)2^{-\eta}/\exp(1)+\exp(3n/R)2^{2\eta-\tau}<.00011 .
\]
Indeed $n\le2^{36}R$, $R\ge1280$, and for the last two terms use $n/R\le.00712k/1280$ and substitute $k=180000$ after bounding $2\eta-\tau\le-.000025k-15$. Fix lists with common retained fraction above $.989$ by the union bound. Choose an acting path with unique predecessor at its target and tag on each retained block source, depending only on that source. Their concatenation prescribes one row per slot for the direct calculation and for the errors. The assignments on complete copies as in Lemma~\ref{lem:controlled_prime_radix_phase_lists} cost a factor below $1.02$.

For the direct part separate inherited indices only when they concern more than four groups, as in Lemma~\ref{lem:prime_radix_direct_monomials}. This gives $32(24+2\cdot8)=1280$ local sums by the eight four-group subtrees. The local degree and selector count are bounded by
\[
 2^{k+2Q+4u}\binom{4u+Q}Q(1785\cdot86428)^u<2^{1.80k},
\]
using $u/k\le.02224$. The direct Fourier charge follows.

In each error term mark its first $M$ erasures. Make ten consecutive intervals of whole blocks, allowing empty intervals, by giving weight three to each slot and an additional $16.2$ per mark. Cut at the first block ends reaching successive tenths of the total weight. Every interval with $n$ slots and $a$ marks satisfies
\[
 3n+16.2a\le(3w+16.2M)/10+19.2\cdot.00712k<.726k .
\]
Include all $100$ tags in the list and error label. Its integer fits in $256^M$ positions. In the middle use the common placement of Lemma~\ref{lem:controlled_prime_radix_phase_lists}, storing this integer, then all rank indices in slot order and the untouched digits in row order. Retain only assigned target and tag pairs on each block. The pairs identify the prescribed paths and their sources on the blocks. Thus full path rises on compression and falls on expansion isolate exactly the prescribed calculation, since the external sources are retained and the path assignment is fixed per block. The middle knows the directions, slots and columns and uses the ten changes of that lemma, including the unmarked erasures.

Here are details of the two ends. For compression sum first over fixed interval boundaries and mark counts. For any such choice split the label integer in radices $256^a$ in interval order. In each interval use a local digit key consisting of the list, its marks and their columns, the local label digit and the tags of its blocks. In the local digit sum include all paths on the interval with these tags. The map acts on digits only apart from selectors. It uses the right rank factor at the marks and the local label digit in the fixed placement of Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Attach the selector for the cell key specifying the interval, list, marks and columns, those paths and the full values of the marked digits. Pair the ten local digit sums with the central sum carrying their key selections, coefficient and original control. This central sum chooses the list, pattern and tags, with no path choice. Different intervals have disjoint digits, so these pairings apply. Rearrange by fixed wiring on valid tuples to the common placement, possible because the radices and counts are now fixed.

Sum over the boundaries and counts before pairing successively with the ten cell sums. In each of these use one term per distinct cell key across all choices. It supplies the prescribed cell operations and all path rises in its interval, including pure rises on the unmarked slots. Overlapping marker moves give zero in both orders and disjoint moves commute as in Lemma~\ref{lem:packed_error_cost_per_assignment}, even for different interval boundaries, since the cell action uses exactly the raised rows. The digit calculation has no cell or marker action. For expansion reverse the placement and use the left rank factor, the outgoing digits, falls and inverse operations, without the original control. Use the two sets of $21$ classes in Lemma~\ref{lem:paired_bit_marker_paths} for the cell sums, assigning any pure moves per bit to a fixed side. This gives $W_{10}<2^{27.30}$, paid once for all boundary and count choices.

The central degree is at most $2^{E+100\tau}$. Each cell key count and local digit degree is bounded by
\[
 (w+1)^3 2^{k+2Q+2n+100\eta}\binom na
 \binom{a+Q}Q273^{2a}<2^{1.86k}.
\]
Indeed the paths specify the local tags. For fixed list, marks, columns and paths the full digit endpoint has at most $(256r)^a$ choices and the packed endpoint at most $d^a$ by Lemma~\ref{lem:low_rank_prime_radix_digit}. Use $\log d\le 2\log273<16.2$, $\binom na\le2^n$, $a\le M$ and $\log\binom{M+Q}Q<.079k$. The same counts bound the local key families. Each count above contains the full list factor, so fixing $j$ list bits gives the stated decrease, keeping the list in every key.

There are at most $101^9(w+1)^9$ choices for the nine inner boundaries and the first nine counts, since the last count is determined by $M$. In Lemma~\ref{lem:controlled_prime_radix_phase_lists} the multiplier $K$ is below $2^{23}$ at ten intervals. The central and local digit sums thus use fewer than $2^{89}k^{10}$ operations including additions and scalings. At either end the cell leaves with repetitions number at most $2^{12}4^9$, and the middle has at most $100w$ other operations. These counts, the direct bound and assignments fit the stated budget even with ten operations per split. All selector families fit $2^{1.90k}$ bits, even with disjoint allocation and the $2^{25}k^2$ ordinary marker and digit bits of Lemma~\ref{lem:phase_lists_for_ten_slot_groups}, proving the claim.

For $k\ge700000$ use $400$ blocks and eight intervals. Set
\[
 \eta:=\lceil.0000063k\rceil+15,\qquad
 \tau:=\lceil.0000189k\rceil+49,\qquad M:=\lceil(E+400\tau)/8\rceil .
\]
Then $E+400\tau<1.855k$, $M/k<.232$ and the block lengths are at most $.00178k$. Since $3.1\cdot.00178/(1280\ln2)<.0000063$ and $2\eta-\tau\le-.0000063k-17$, the failure per block is at most
\[
 2^{36}R(3/4)^R+2^{-15}/\exp(1)+2^{-17}<.000019 .
\]
Thus the retained fraction still exceeds $.989$. With cuts by eighths each interval satisfies
\[
 (3n+16.2a)/k\le(3\cdot.711006+16.2\cdot.232)/8+19.2\cdot.00178<.771 .
\]
As $n\ge a$, this gives $a\le .771k/19.2$, hence $\log\binom{a+Q}Q<.046k$. The local logarithms divided by $k$ are below
$1+2/70+.001+400(.0000063+16/700000)+.771+.046<1.86$.
The number of boundary and count choices is at most $401^7(w+1)^7$ and $K<2^{19}$, so the previous operation and space bounds suffice. The same two sets of classes give $W_8<2^{25.30}$.

For this variant use Lemma~\ref{lem:binary_tree_direct_monomials} with $26$ groups, splitting ten of the sixteen vertices at depth four. Hence $G=6\cdot16+20\cdot32=736$. The degree bound there is below $2^{1.86k}$ by $E<1.81826k$ and
\[
 2^{k+2Q+u}\binom{u+Q}Q(1785\cdot86428)^u<2^{1.839k}
\]
using $u/k\le.711006/26+1/700000$. This preserves the full list factor and uses at most $26V$ bits for the direct cells.
\end{proof}

\begin{lemma}\label{lem:exact_schedule_for_grouped_block_multipliers}
For integral $Q\ge2^{15}$ the paired block multipliers of Lemma~\ref{lem:paired_block_multiplier_schedules} have an exact schedule with $1\le\rho\le Q$, $\rho^2$ integral and $Q/\rho\le25$. Use at most $2^{12}\rho^2$ control bits and $2^{24}\rho^4$ steps per row. Each addition has disjoint source and destination controls and uses at most $2^{2Q}$ weighted partial permutations with at most $Q$ phases per term, allowing inverses. Excluding at most $32$ further steps as in Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, the sum of the square roots of the touched fractions is at most $7.5$.
\end{lemma}
\begin{proof}
Use the paired multipliers before introducing any private bits. For $Q\ge2^{27}$ take the construction in the proof of Lemma~\ref{lem:short_exact_block_multiplier_schedule} with $P:=2Q$ and sets of six blocks. Thus $108\le P/r\le108\sqrt{257/256}$, $r>2\cdot10^6$ and $\rho^2=6r^2$. The same choice of $i$ is possible since $(P/108)^2\ge256\cdot64K_2$. The grouped bits, markings and descriptions are unchanged, as they use only the number of sets. Each segment has at most $6(7.65r+1)<Q$ phases and the description fits $P$ bits. This gives $1<Q/\rho<23$.

For $2^{15}\le Q<2^{27}$ put
\[
 r:=2\lfloor Q/160\rfloor,\qquad n:=r^2,\qquad \rho^2:=11n .
\]
Then $408\le r\le2^{27}/80$ and $1<Q/\rho\le80(205/204)/\sqrt{11}<25$. Take the three top lists on $n$ sets of eleven blocks as in Lemma~\ref{lem:paired_block_multiplier_schedules}, using inverse products in the middle list. Keep the two flips, the band restriction before the first flip and the complement-closed endpoint restriction of density $1/16$. For the band use radius $t_0r$ with $t_0:=.042$. Indeed as in Lemma~\ref{lem:short_exact_block_multiplier_schedule} its mass is at least
\[
 2(.042-1/r)\cdot.7978(1-2\cdot.045^2)>1/16
\]
by the successive ratios about the central coefficient. The proof of the projection identity uses only monotonicity and complementation. As in Lemma~\ref{lem:phase_lengths} discard weights outside the band in the first list, below it in the second list and above it in the third list. These restrictions preserve all contributing paths.

Use no further grouping bits. Take $t_1:=3$, $t_2:=4.5$ and $t_j:=4\sqrt j$ for $j\ge3$. Mark the global ends and mark just before the second flip when the weight exceeds $n/2+t_1r$. Subdivide each list of length above $128$ into $128$ consecutive pieces of sizes differing by at most one, recursively. At both ends of each depth-$j$ node with $j\ge2$ test its bit set and that of its parent as in Lemma~\ref{lem:refined_schedules_for_large_block_multipliers}, marking a deviation above $t_j$ times the square root of the set size. Keep the ends separate. There are at most $3\cdot128^{j-1}$ nodes at depth $j$. With the factor sixteen the distinguished internal fraction is at most $16\exp(-18)$ and the sum of the square roots of the other internal fractions is bounded by
\[
 \sum_{j\ge2}6\cdot128^{j-1}\sqrt{64}\exp(-t_j^2)<.000011
\]
by the binomial tail bound and the ratio $128\exp(-16)$ from $j=3$. Thus both internal size hypotheses of Lemma~\ref{lem:internal_states_between_marked_visits} hold.

Within each list the set bits only rise. A child of a node of length $l>128$ has at most $l/128+1\le l/64$ bits. The level-one estimate of Lemma~\ref{lem:refined_schedules_for_large_block_multipliers} therefore bounds the number of rises between successive marks by
\[
 256+r\max\{4t_0+2t_1,\ 3t_0+t_2+
 \frac{t_2+t_3}{8}+\frac{t_3+t_4}{64(1-\sqrt{4/3}/8)}\}<7r .
\]
Indeed the complete children at a boundary use the two tests on their parent, with the successive square root sizes decreasing by a factor at least eight. At a terminal piece meeting an endpoint we instead count all its at most $128$ instructions, giving the initial $256$. If the second flip is internal its unmarked weight supplies the two bounds for the adjacent lists as there.

The rise positions among $3n$ instructions specify the partial permutation between the indicated ends, with the phases determined by the set and list. We need at most $11\cdot7r<Q$ phases. The description of the positions of rises costs at most
\[
 7r\log(3\exp(1)r/7)<147r
\]
bits before rounding by the binomial sum bound. There are fewer than $12n+4$ ends by counting the leaves and internal nodes. The two ends and ten additional bits fit $r$ bits. Thus $2Q\ge160r$ suffices including rounding.

In both ranges apply Lemma~\ref{lem:storage_for_paired_multiplier_schedules} with $2^{20}$ pairs and the additions involving $F,U$ kept together. The involution and the exterior permutations are those of Lemma~\ref{lem:paired_block_multiplier_schedules}. The internal sizes satisfy Lemma~\ref{lem:internal_states_between_marked_visits}, giving the sum bound $7.29<7.5$ and at most $32$ further steps. The updates are signed selections of the transfers between specified ends, with identities allowed, so the descriptions above suffice. There are fewer than $2^{12}\rho^4$ positions, at most $128$ updates per position including endpoints, and fewer than $2\rho^2$ grouping bits before the array indices. This proves all the bounds.
\end{proof}

\begin{lemma}\label{lem:three_width_reductions}
For $\varpi=\ell$ and $10^6\le X:=z_0\le2^{1100}$ three reductions suffice to reach $64000\le z\le64056$. Each costs at most $2^{19.98} Z\sqrt x$ per entry given child costs bounded by $Z$ times the square root of width, $Z\ge1$. When $X\ge4\cdot10^6$ the factor $2^{19.98}$ can be replaced by $2^{19.19}$. Each uses at most $x_0^{.995}$ further occupied bits besides children.
\end{lemma}
\begin{proof}
Put $\Delta:=64000$, $R_0:=\lfloor .48X\rfloor$ and take
\[
 k:=\lfloor\min(z-\Delta,
                  \frac{z+2R_0-\Delta}{4.72})\rfloor-1 .
\]
The steps below have $z-k-1\le z'\le z-k+53$ for all child log widths, whence
\[
 \frac{3.72z-.96X+\Delta}{4.72}\le z'
 \le\max\{\Delta+56,(3.72z-.96X+\Delta+270)/4.72\}.
\]
The first two lower iterates from $X$ exceed $.57X,.257X$, respectively. Thus throughout $180000\le k\le .427X$ and $z-k\ge\Delta\ge20+2\log k$. Writing $a:=(3.72/4.72)^3$, the third upper affine iterate is
\[
 (a-.96(1-a))X+(1-a)(\Delta+270)<\Delta .
\]
Hence the desired interval is reached, stopping there.

Use Lemma~\ref{lem:prime_radix_row_reduction} with Lemma~\ref{lem:segmented_prime_radix_phase_lists} on the phase side. Take its $Q=\lfloor k/70\rfloor$. Put $b:=16$ for $X<4\cdot10^6$ and $b:=15$ otherwise. Through $k=70\cdot2^b$ take $\rho^2=Q$ and one full step. Above this range take the schedule of Lemma~\ref{lem:exact_schedule_for_grouped_block_multipliers}. If $b=16$ then $k\le.427X<70\cdot2^{16}$ throughout. When $b=15$ all three values of $k$ exceed $700000$ since $z\ge.257X$ and $\Delta/X\le.016$. In both cases there are at most $2^{2Q}$ terms of at most $Q$ phases per active row after permitting inverses by negating the first argument. Above the cutoff we have $Q/\rho\le25$ and $\sum\sqrt\alpha\le7.5$ apart from the further steps.

Keep the additions on disjoint address sets for Lemma~\ref{lem:positive_shear}, with signs in either direction as in Lemma~\ref{lem:prime_radix_row_reduction}. For $h:=x/\nu$ we have
\[
 1\le V/h\le2^{X_1},\quad
 1\le \xi/h\le2^{Y_1},\quad
 (X_1,Y_1,F):=
 \begin{cases}
 (40.50,14.97,36.15)&b=16,\\
 (40.10,14.97,34.27)&b=15,\ k\le70\cdot2^{15},\\
 (34.39,9.26,31.41)&b=15,\ k>70\cdot2^{15}.
 \end{cases}
\]
Indeed use the formulas of Lemma~\ref{lem:prime_radix_row_reduction} with $k/Q\le70.03$, $w/k\le.711006$ and $u/k\le.02224$ for $b=16$ or $u/k\le.711006/26+1/700000$ for $b=15$. Use the second construction of Lemma~\ref{lem:segmented_prime_radix_phase_lists} when $b=15$. Bound $k^2/\rho^2$ by $70.03\cdot70\cdot2^b$ and $(70.03\cdot25)^2$, respectively. For $\xi/h$ above the cutoff with $R=1280$ use $k>70\cdot2^b$ in $.501(w/k)R(k/\rho)^2/k$, retaining the padding to $2\rho^2\beta$. Above the cutoff when $R>1280$ use $R\le1.001w/2^{36}$. The lower bounds follow by $u\ge Q$ and the padding in $\xi$. In the full step use Lemma~\ref{lem:full_step_with_paired_row_transforms} for the individual calls with $.999\le v'/h\le1.002$ and put $I_*:=1.005$. In the other case use Lemma~\ref{lem:individual_calls_at_half_width} with $.5\le v'/h\le.501$ and put $I_*:=1.42$. Thus the claimed width comparison holds for all calls including $13\xi,273\xi$.

For sparsity use the following decomposition, always evaluating a full sparse sum before the next operation. At a pencil expand the coefficients by Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} before pairing with the phases. As in Lemma~\ref{lem:large_width_prime_radix_row_bound} there are at most $\nu^{1.55}2^{2Q}<2^{1.86k}$ weighted partial permutations with selectors. Each is supported on at most $2(k+2)+2^{12}\rho^2+2$ ordinary bits besides the data, counting the subset and pairing bits. Group these terms into blocks of at most $2^{R_0}$ terms and freeze unchanged coordinates separately in each block. The individual sparse map and scalar maps already have degree at most $2^{R_0}$ on ordinary sides of log size at most $2(k+2)+2^{12}\rho^2$. For a list-indexed phase-side sum fix the first $j:=\max(0,\lceil1.86k-R_0\rceil)$ list bits after padding. Here $j\le k$ since $.86k<R_0$. Lemma~\ref{lem:segmented_prime_radix_phase_lists} gives degree at most $2^{R_0}$ per block, with at most $2^{R_0}$ changed bits per selector family. Freeze all other selectors as in Lemma~\ref{lem:splitting_sparse_calls_by_list_blocks}. The unindexed middle maps use no selectors and have degree at most $273^2$ or are single translations. Freeze the cell addresses in the appropriate basis as in Lemma~\ref{lem:prime_radix_row_reduction}.

Consequently each sparse sum uses at most $2^{1+\max(0,1.86k-R_0)}$ blocks. In each one the ordinary log size $\log(2N')$ is at most $2^{R_0+110}k^{11}$ by the term supports, $2^{100}k^{10}$ selector families and $2^{25}k^2$ marker and digit bits. Apply Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $c=R_0$ and $n=12$, padding the degree. Its cube index $l\le.52X+2$ gives weighted cost per block including addition at most $2^{20028}$ by Lemma~\ref{lem:intermediate_cube_space_bound}. Write $B$ for this bound multiplied by the number bound on blocks.

Use one application of Lemma~\ref{lem:segmented_prime_radix_phase_lists} per traversal by Lemma~\ref{lem:separating_phases_in_one_application}, marking only inherited direct controls and the original compression control as there. The resulting phase sum has Fourier coefficient relative to $Z\sqrt h$ bounded by
\[
 1.02(c_G G\cdot2^{X_1/2}+2^{W+Y_1/2})<2^F ,
\]
where $(c_G,G,W)=(28,1280,27.30)$ or $(16,736,25.30)$ respectively for $b=16,15$. In the latter case insert the coefficient on the inherited side as in Lemma~\ref{lem:binary_tree_direct_monomials}. In Lemmas~\ref{lem:traversal_cost_with_remainder_terms} and~\ref{lem:positive_shear} take $A_0:=2^F Z\sqrt h$, $I_0:=I_* Z\sqrt h$, $A_1:=2^{106}k^{10}B$, $I_1:=2B+6$. The remainder allows the factor eight for insertion, additions, signs and scalings. For each further step use all $\nu$ rows. Its pencil has at most $3\nu^{1.5}(k+2)^2$ terms by Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} and the scalar side has at most $2\nu(k+1)$ entries per row. Thus the same decomposition gives cost $B$ for each sum. Use Lemma~\ref{lem:positive_shear} as in Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, with pencil cost $B$, individual allowance $B/4096$ and zero remainders. All $32$ steps together cost at most $2^{17}B\sqrt\nu$. With $(H_*,c_*)=(1,3.69)$ or $(7.5,1.23)$ respectively and $\epsilon:=\sqrt{I_*/2^F}$, averaging as in Lemma~\ref{lem:prime_radix_row_reduction} gives
\[
 H_* c_*\sqrt{I_*\cdot2^F}<2^{C_*},\qquad
 H_*(20\epsilon A_1+650B/\epsilon)+(2^{17}+1)B<2^{116}k^{10}B .
\]
Here $C_*:=19.97$ at $b=16$ and $C_*:=19.18$ at $b=15$. The normalized sparse remainder is below one since
\[
 (z-k)/2\ge\Delta/2+\max(0,1.86k-R_0),\qquad
 117+10\cdot1100+20028<32000 .
\]
The exterior signs and permutations cost at most $2^{30}(1+\rho)^4<\sqrt\nu$ per entry, covered by the final unit of $B$. This proves the cost bound.

The site term $2^{R_0}\log(2N')$ fits $2^{.97X}$ by $110+11\log X<.01X$. We have $1.84l\le.958X$, $7\cdot2^{17}\le.918X$. Including the coefficient bits as in Lemma~\ref{lem:large_width_prime_radix_row_bound}, the row bits and the allowance of Lemma~\ref{lem:segmented_prime_radix_phase_lists} fit $2^{1.95k}+2^{76}h$, at most $2^{.91X}$ since $z-k\le.9X$. All these reserves together fit the stated bound.
\end{proof}

\begin{lemma}\label{lem:phase_cost_with_paired_markers}
In Lemma~\ref{lem:segmented_prime_radix_phase_lists} allow $10000\le k\le430000$, taking $Q=\lfloor k/280\rfloor$ and setting
\[
 w:=\lceil.700k\rceil,\qquad R:=1280,\qquad u:=\lceil w/32\rceil .
\]
Use pairs of binary markers and supply exact changes at $V,\xi,13\xi,273\xi$ with common normalized cost bound $Z$. The Fourier cost per entry is at most
\[
 1.33(28\cdot1280\sqrt V+2^{30.30}\sqrt \xi)Z .
\]
The sparse degree is at most $2^{1.86k}$ with the same decrease on fixing list bits. The sparse or scalar count and the number of selector families are at most $2^{140}k^{13}$ each. The occupied bit bound outside children and sparse reserves is $32V+273\xi+2^{1.9k}$.
\end{lemma}
\begin{proof}
Use the construction of Lemma~\ref{lem:segmented_prime_radix_phase_lists} with $41$ blocks and thirteen intervals. Use Lemma~\ref{lem:paired_bit_marker_paths} with $2^{2n+\eta}$ paths per block of $n$ slots as there. Weight each slot by three and each mark by a further $16.2$ in the interval cuts. Put
\[
 \begin{aligned}
 m&:=\lfloor.232k\rfloor+1,\qquad E:=k+2Q+w+\log\binom{m-1+Q}Q,\\
 \eta&:=\lceil .000149k\rceil+6,\qquad
 \tau:=2\eta+\lceil.000124k\rceil+10,\qquad
 M:=\lceil(E+41\tau)/8\rceil .
 \end{aligned}
\]
Since $Q+3(m-1)\le w$ the same polynomial applies. Use $w/k\le.7001$, $Q/k\le1/280$ and $1/k\le .0001$ in the binomial estimate of Lemma~\ref{lem:prime_radix_marker_parameters}. Then $E/k<1.734$, $\eta/k\le.000849$, $\tau/k\le.002922$, $E+41\tau<1.854k$ and $M/k\le.2319$. Hence the label fits and $M\le m$. For each block of $n\le.01718k$ slots the failure estimate in Lemma~\ref{lem:paired_bit_marker_paths} gives
\[
 n(3/4)^{1280}+\exp(3.1n/1280-1)2^{-.000149k-6}
       +\exp(3n/1280)2^{-.000124k-10}<.0068 .
\]
For the first term use $k\le430000$. The other two bounds decrease with $k$, so use $k=10000$. Fix each block separately with success fraction at least $.9932$. The retained sets form a Cartesian product, so the fraction is at least $.9932^{41}$. The resulting assignment factor is below $1.33$.

Use $u/k\le.02199$ for the direct calculation. Separate inherited indices when they concern more than four groups, giving $32(24+2\cdot8)=1280$ local sums by Lemma~\ref{lem:prime_radix_direct_monomials}. The degree is below $2^{1.72k}$ by the formula in Lemma~\ref{lem:segmented_prime_radix_phase_lists} with $4u$ in the exponent and binomial coefficient. In the error calculation cut the blocks by thirteenths of the weight, so that on an interval with $n$ slots and $a$ marks
\[
 3n+16.2a\le (3w+16.2M)/13+19.2\cdot.01718k<.782k .
\]
The paths on the interval use at most $2n+41\eta$ bits, so the log count for the local keys and digit degrees divided by $k$ is less than
\[
 1+2/280+.004+41\cdot.000849+.782+.027<1.86 .
\]
Here $3\log(w+1)\le.004k$ and $\log\binom{M+Q}Q<.027k$. These bounds and the central count $2^{E+41\tau}$ keep the full list factor. With thirteen intervals the cell coefficient $W_{13}$ of Lemma~\ref{lem:paired_bit_marker_paths} is below $2^{30.30}$. There are at most $42^{12}(w+1)^{12}$ boundary and count choices. For each, $K<2^{29}$ in Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Thus even ten operations per occurrence in the central and local digit calculations, $20\cdot2^{15}4^9$ cell operations, $100w$ middle operations and the direct cost fit $2^{140}k^{13}$ including assignments. The selector and ordinary bit allowances fit since $140+13\log k+1<.04k$. The placements, selections and commutations in Lemma~\ref{lem:segmented_prime_radix_phase_lists} use only the block boundaries, the quotas and the unique selected paths, so the same calculation applies with these counts.
\end{proof}

\begin{lemma}\label{lem:schedule_to_the_two_reduction_range}
Suppose $50000\le X:=z_0\le2^{1100}$ and $\varpi=\ell$. One can reach the range of Lemma~\ref{lem:two_reduction_batch_cost} in at most three steps with at most $x_0^{.995}$ additional bits per step outside its children. For $X<10^6$ one reaches $3900\le z\le4000$, with normalized cost factor at most $2^{21.65}$ per step. For larger $X$ one reaches $64000\le z\le64056$, with factor at most $2^{19.98}$, or $2^{19.19}$ for $X\ge4\cdot10^6$. Here normalized child bounds are taken to be at least one.
\end{lemma}
\begin{proof}
For $X\ge10^6$ use Lemma~\ref{lem:three_width_reductions}. Otherwise use the individual calls of Lemma~\ref{lem:full_step_with_paired_row_transforms} and put $\Delta:=3900$ and
\[
 R_0:=\lfloor .48 X\rfloor,\qquad
 k:=\lfloor\min(z-\Delta,(z+2R_0-\Delta)/4.72)\rfloor-1 .
\]
Use the reductions in Lemma~\ref{lem:three_width_reductions} with Lemma~\ref{lem:phase_cost_with_paired_markers} on the phase side. Take $\rho^2:=Q$, so there is one full step. For $10000\le k\le.42X$ we have $z-k\ge\Delta+1\ge20+2\log k$. With $h:=x/\nu$, the individual width $v'$ satisfies $.999\le v'/h\le1.002$ and
\[
 1\le V/h\le2^{39.1},\qquad 1\le \xi/h\le2^{16.99}
\]
by the width formulas in Lemma~\ref{lem:prime_radix_row_reduction}, using $k/Q\le289$, $u/k\le.02199$, $w/k\le.7001$ and $k\le430000$. Thus $z-k-1\le z'\le z-k+40$ for each child, giving
\[
 \frac{3.72z-.96X+\Delta}{4.72}\le z'\le
 \max\{\Delta+42,(3.72z-.96X+\Delta+205)/4.72\}.
\]
Indeed $k\le 1.96X/4.72<.42X$. For $b:=3.72/4.72$ the first two lower iterates from $X$ are at least $(1.96b^2-.96)X+(1-b^2)\Delta>14000$ since $X\ge50000$. Hence all three choices have $k\ge10000$. The upper affine iterate after three steps is
$(1.96b^3-.96)X+(1-b^3)(\Delta+205)<\Delta$.
This proves the width assertions.

As in Lemma~\ref{lem:three_width_reductions}, group coefficient terms into blocks of size at most $2^{R_0}$. Indeed $3\nu^{1.5}(k+2)^2 2^{2Q}<2^{1.86k}$. For the phase terms fix the first $\max(0,\lceil1.86k-R_0\rceil)$ list bits, at most $k$ bits. The support argument there with $2^{140}k^{13}$ selector families bounds $\log(2N')$ in each sparse block by $2^{R_0+150}k^{14}$. Use Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $c=R_0$ and $n=12$. The cube index $l\le.52X+2$ is covered by a row of Lemma~\ref{lem:cube_adjacency_with_norm_graphs} with $Q\le.96X$ and $E\le587$. Indeed the intervals $[Q/.96,(U-3)/.525]$ from $18761$ through $533000$ overlap and cover this range. Thus each full sparse sum costs at most
\[
 B:=2^{1+\max(0,1.86k-R_0)+600}
\]
per entry with weight and additions since $3\cdot85\cdot12+1<2^{13}$. The site term fits $2^{.98X}$ by $150+14\log X<.02X$. Also $l+9<.53X$, $z-k<.9X$ and the row and selector bits fit $2^{1.95k}+2^{76}h$ by the counts of Lemmas~\ref{lem:three_width_reductions} and~\ref{lem:phase_cost_with_paired_markers}. Together these reserves fit $x_0^{.995}$.

Apply Lemma~\ref{lem:separating_phases_in_one_application} to the two constructions used in Lemma~\ref{lem:phase_cost_with_paired_markers}. The original control occurs only on the inherited side for direct terms and in the central sum on compression for errors. Interval assignments and marker tests do not act on the coefficient selectors. Thus one Fourier charge suffices, and each marked sparse sum is replaced separately before splitting it and the coefficient calls into blocks. Since
\[
 1.33(28\cdot1280\cdot2^{19.55}+2^{30.30+8.495})<2^{39.30},
\]
take $A_0:=2^{39.30}Z\sqrt h$, $I_0:=1.005 Z\sqrt h$, $A_1:=2^{144}k^{13}B$ and $I_1:=2B+6$ in Lemma~\ref{lem:traversal_cost_with_remainder_terms}. This covers the factor eight of Lemma~\ref{lem:separating_phases_in_one_application}. With $\epsilon:=\sqrt{1.005/2^{39.30}}$ the leading coefficient is $3.69\sqrt{1.005\cdot2^{39.30}}<2^{21.55}$. The remainder after division by $\sqrt x$ is at most
\[
 (4\epsilon A_1+520B/\epsilon+1)/\sqrt h
 \le 2^{150}k^{13}B/\sqrt h<1
\]
since $(z-k)/2\ge1950+\max(0,1.86k-R_0)$ and $150+260+601<1950$. This gives the stated factor.
\end{proof}

\begin{lemma}\label{lem:partitioning_marker_slots_into_ten_parts}
For an integer $k\ge2^{1005}$ put
\[
 \begin{aligned}
 Q&:=\lfloor k/50\rfloor, &w&:=\lceil.74k\rceil,
 & m&:=\lfloor(w-Q)/3\rfloor+1, & a&:=\lceil.02394 k\rceil,\\
 R&:=\lceil2^{-150}k\rceil, &\eta&:=\lceil.00001k\rceil,
 &\tau&:=\lfloor.00004k\rfloor .
 \end{aligned}
\]
There are at most $2^{28}$ partitions of $w$ slots into ten parts of sizes between $a$ and $.08k$, such that each $m$-set meets every part of some partition in at least $a$ elements.

Give each slot $R$ binary markers. For every part of size $n$ in each partition there is a family of at most $2^{n+\eta}$ paths on the part with $\tau$-bit tags, a path simultaneously raising one marker in each of its slots. There is a common set of at least $.99999$ of the global marker sources with an assigned acting path for each such part. At its target and tag this path and its source on the part are unique among all acting paths there.
\end{lemma}
\begin{proof}
Give each slot an independent uniform color from ten choices. The expected size of a part is at most $.074001k$. The expected count from a fixed $m$-set is at least $.024k$, exceeding $a$ by at least $.000059k$. By the binomial tail bound the probability of any oversize part or insufficient count is at most
\[
 10\exp(-2(.005k)^2/w)+10\exp(-2(.000059k)^2/m)
 <\exp(-2^{-26}k).
\]
Hence $2^{28}$ independent trials miss some $m$-set with probability at most $2^w\exp(-4k)<1$. Keep the partitions whose part sizes are in the required range.

For each part sample the indicated number of independent uniform paths and tags as in Lemma~\ref{lem:tagged_paths_for_binary_markers}. The failure bound in its proof, counting a zero slot, missing all paths or having a competing path at an acting target and tag, is
\[
 n2^{-R}+(1+2/R)^n2^{-\eta}/\exp(1)+2^{2\eta-\tau}(1+1/R)^n<2^{-100}.
\]
Indeed $n/R\le2^{150}$, $2\eta-\tau\le3-.00002k$ and $k\ge2^{1005}$. Sum over the at most $10\cdot2^{28}$ parts and fix the samples by averaging. In each part choose one successful path as a function only of the local source. Discard all global sources failing in any part.
\end{proof}

\begin{lemma}\label{lem:phase_lists_for_ten_slot_groups}
Use the setting and lists of Lemma~\ref{lem:prime_radix_direct_monomials} with the parameters of Lemma~\ref{lem:partitioning_marker_slots_into_ten_parts}. Put
\[
 u:=\lceil w/32\rceil,\quad R':=\lceil1.82\cdot1784u\rceil,
 \quad V:=6006uR'\log|L|,\qquad \xi:=wR\log|L|.
\]
With exact Fourier changes of normalized cost at most $Z$ at widths $V,\xi,26\xi$ and sparse calls of cost at most $B\ge1$ per entry, the sum of controlled phase products costs per entry at most
\[
 1.001(28\cdot1280\sqrt V+2^{62}\sqrt \xi)Z+2^{40}kB.
\]
The sparse degree is at most $2^{1.92k}$ before testing selection bits. Besides the implementations $32V+2^{1.94k}$ bits suffice.
\end{lemma}
\begin{proof}
Use $R'$ rows per slot as in Lemma~\ref{lem:prime_radix_direct_monomials}, and the separate binary markers on the first $R$ rows for Lemma~\ref{lem:partitioning_marker_slots_into_ten_parts}. Use the common retained sources there for all calculations. Round the entire tuple of markers, digits and cells into complete copies as in Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Taking $4096$ further copies for batching gives loss at most $\lceil4096/(.9997\cdot.99999)\rceil/4096\le1.001$.

Evaluate the direct polynomial of Lemma~\ref{lem:controlled_prime_radix_phase_lists} on the first row of each slot. Use the same full error expansion. The number of terms of either kind including the list is at most
\[
 2^E:=2^{k+2Q+w}\binom{w+Q}Q<2^{1.914k}.
\]
Here and below use $w/k\le.740001$, $Q/k\le1/50$ and the binomial estimate of Lemma~\ref{lem:prime_radix_marker_parameters}. Use Lemma~\ref{lem:prime_radix_direct_monomials} with $32$ groups, separating inherited indices only at groups retaining more than four groups of information. Its proof gives $32(24+2\cdot8)=1280$ local sums. A local leaf has at most
\[
 2^{k+2Q+4u}\binom{4u+Q}Q(1785\cdot86428)^u<2^{1.84k}
\]
indices, using $u/k\le.023126$. Thus the stated direct charge follows.

Each error term has at least $m$ erasures. Assign it to one partition in Lemma~\ref{lem:partitioning_marker_slots_into_ten_parts} for its first $m$ erasures, marking exactly $a$ of these per part in slot order. Compute each partition's sum separately. At a retained source, in each slot interchange the first digit and cell row with the row of the assigned local path. Undo these permutations on the restored marker source after expansion. These interchanges cover every slot, including unmarked erasures evaluated only in the middle.

In each part use the full local path rises in compression and the corresponding falls in expansion. Pack the list and error pattern with all ten tags as an integer in ten fixed radices $256^a$, possible since
\[
 E+10\tau<1.915k<80a.
\]
In the middle retain just assigned target and tag pairs in every part. They identify the local paths and their sources. From any retained input, any surviving combination must therefore use all its assigned paths, and the same holds backwards from a retained output. Each path assignment depends only on its part's source. Consequently the two external marker strings agree, even if some other combination of sources is absent from the common retained set. Use the ten middle changes of Lemma~\ref{lem:controlled_prime_radix_phase_lists} at width $\xi$. Only $Q\le w$ rows are required for the phase product and each controlled stage uses at most one coordinate per row. In particular the middle acts on the unmarked erasures at their assigned rows and leaves other unused digits and cells alone. After undoing the interchanges this is the correction on the same first rows as in the direct polynomial. Summing over partitions therefore subtracts precisely the full excess.

For the end operations use the two sequences of ten pairings of Lemma~\ref{lem:controlled_prime_radix_phase_lists} with the following placements. The central control sum carries list, pattern, tags and one selection per part for its local digit key. This key consists of the list, marks and columns in the part, local label digit and local tag. Thus the central degree is at most $2^{E+10\tau}$, since the central sum does not choose any paths.

In the local digit sum include all paths of its specified tag. For each such path replace the selected digits at the marks by their rank indices and the local label digit as in Lemma~\ref{lem:controlled_prime_radix_phase_lists}. Use the fixed common placement there with rank indices and untouched digits in part order. Attach the selection for a cell key specifying list, marks, columns, the entire local path index and the prescribed full digits at the marks. The cell factor carries all the local path rises, including pure rises on unmarked slots. For expansion reverse placement and use falls and the inverse cell operators. Digit maps have no marker or cell action, and distinct parts are disjoint. Thus the indicated pairings are valid even with different local path indices. When bisecting direction classes in a cell sum assign pure moves to a fixed child at each split. Collisions still give zero in both orders. With $n$ slots in the part the cell key count and both local digit degrees are at most
\[
 2^{k+2Q+n+\eta}\binom na\binom{a+Q-1}{Q-1}273^{2a}
 <2^{1.64k},
\]
using $n\le.08k$, $a/k\le.023941$, $\binom na\le2^n$. Indeed the path specifies the local tag. For fixed path, list, marks and columns the full endpoint allows at most $(256r)^a$ transitions and the packed one at most $d^a$ by Lemma~\ref{lem:low_rank_prime_radix_digit}.

At $J=10$ the formula for $W$ in Lemma~\ref{lem:controlled_prime_radix_phase_lists} gives $W<2^{34}$. The $2^{28}$ sums therefore fit the stated change bound. Per partition each end has at most $(2^{11}-2)4^9$ cell leaves and fewer splits, and fewer than $3\cdot 2^{20}$ central or local digit calls. Ten operations per occurrence, $100w$ for the middle and the direct costs of Lemma~\ref{lem:prime_radix_direct_monomials} fit $2^{40}kB$ including assignments. There are fewer than $2^{14}k^2$ rows including padding. Digits and markers thus cost at most $2^{24}k^2$ bits. Even $2^{40}k$ disjoint families of $2^{1.92k}$ selection bits fit $2^{1.94k}$ together with those bits and rounding. All cells fit the $32$ direct arrays.
\end{proof}

\begin{lemma}\label{lem:large_width_prime_radix_row_bound}
For $\varpi=\ell$ take $x,z,k,\nu$ as in Lemma~\ref{lem:prime_radix_row_reduction}, with $k\ge2^{1005}$. Put $k':=\lfloor.699k\rfloor$. Given exact child transforms at normalized cost at most $Z>0$ per entry with log widths between $z-k-150$ and $z-k+40$, the exact batch at width $x$ costs at most
\[
 2^{19.28}Z\sqrt x+2^{9000}k^{1401}\varpi\sqrt\nu
\]
per entry. Besides children it uses at most $2^{60}x/\nu+2^{1.96k}+2^{2.823k'}$ bits.
\end{lemma}
\begin{proof}
Take $Q$ from Lemma~\ref{lem:partitioning_marker_slots_into_ten_parts}. Use the third choice in Lemma~\ref{lem:paired_block_multiplier_schedules} at $2Q\ge2^{980}$ before private bits with the exact improvement of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, treating its further steps separately. Thus $50\le k/\rho\le900$, $\sum\sqrt\alpha\le7.29$ and each active row has at most $2^{2Q}$ terms of at most $.992Q\le Q$ phases. Use the padded paired lists and the individual calls of Lemma~\ref{lem:prime_radix_row_reduction} with Lemma~\ref{lem:individual_calls_at_half_width}. For a pencil sum use the same two-factor separation there, now using Lemma~\ref{lem:phase_lists_for_ten_slot_groups} on the phase side. Write $X:=\nu V/x$, $Y:=\nu \xi/x$. Then
\[
 1<X<2^{31.98},\qquad 2^{-150}<Y<2^{-125}.
\]
Indeed $\nu\rho^2\log|L|/x$ lies between $.5$ and $.501$, $u/k\le.023126$ and $2^{-150}\le R/k\le2^{-149}$. These give the claimed child range also for $26\xi$ and the individual changes. Use one application of the phase construction by Lemma~\ref{lem:separating_phases_in_one_application}. We have
\[
 1.001(28\cdot1280\sqrt X+2^{62}\sqrt Y)<2^{31.13}.
\]

Here $k'\ge2^{1000}$ and $1.92k<2.75k'$. Use sparse cost $B:=2^{9000}(k')^{1400}\varpi$ per entry. For the coefficient side apply the proof of Lemma~\ref{lem:sparse_map_cost_for_full_traversals}. Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} gives at most $3\nu^{1.5}(k+2)^2<\nu^{1.55}$ partial permutations in total, each assigned to one row and using at most two coefficient digits. Expansion on that row introduces at most $2^{2Q}$ choices, so $2^{1.92k}$ bounds the count including transposed coefficients. The log size of the support of each permutation is at most $2(k+2)+2^{12}\rho^2+2<(k')^{10}$, including one subset and one selection bit. Thus Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts} applies with signs and masks in the weights. The scalar maps in Lemma~\ref{lem:active_involution_product_cost} and the individual private maps at fixed frequency meet Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register}, since their ordinary log sizes are at most $2(k+2)+2^{12}\rho^2$ and their degrees at most $2\nu(k+1)+2^{2Q}$.

On the phase side keep all selection bits on the shared binary register of Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register}. The original list controls there are just selection operators from the separation. Each term specifies its flips independently of the bit values, with signs and rise or fall tests in the weights. The degrees of Lemma~\ref{lem:phase_lists_for_ten_slot_groups} include all labels, local paths and directions before those tests. The ordinary log size on each complete copy is at most $1+2^{24}k^2<(k')^{10}$ since only digits and the two sorts of markers are needed. Packed labels and tags replace digit positions. As in Lemma~\ref{lem:selection_operators_in_cyclic_phase_lists}, fix the cells separately at each sparse call. In the direct sum the shift factors use transformed addresses and character factors use ordinary addresses. In the packing, each direction class and each middle stage uses the corresponding fixed basis for its own call. Thus the only dependence on data frequency is by characters, giving translations on the common data. All changes of placement and conditional changes of cell coordinates are separate permutations. This verifies Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register} on this side as well.

Use the disjoint source and destination controls in the proof of Lemma~\ref{lem:prime_radix_row_reduction}, with the same endpoint normalization. Apply Lemma~\ref{lem:positive_shear} with
\[
 A_0:=2^{31.13}Z\sqrt{x/\nu},\quad A_1:=2^{46}kB,\quad
 I_0:=1.42 Z\sqrt{x/\nu},\quad I_1:=2B+6 .
\]
These allowances include the calls outside the phase sum and their scalings. Average on parts as in Lemma~\ref{lem:prime_radix_row_reduction}. With $\epsilon:=\sqrt{1.42/2^{31.13}}$ the tests are
\[
 \begin{aligned}
 7.29\cdot1.51\sqrt{1.42\cdot2^{31.13}}&<2^{19.28},\\
 7.29(20\epsilon\cdot2^{46}k+650/\epsilon)+2^{17}+1&<2^{50}k,\qquad
 2^{50}(k')^{1400}<k^{1400}.
 \end{aligned}
\]
For the $32$ further steps use the last calculation in Lemma~\ref{lem:storage_for_paired_multiplier_schedules} with $D=k'$ and $P=B$. Indeed $3\nu^{1.5}(k+2)^2\le2^{2.75k'}$ and the same support bounds apply by $k'\ge.698k$. Each step thus costs at most $2^{12}B\sqrt\nu$ using the same sparse reserve. Again one covers outer signs and unpaired operations after division by $B\sqrt\nu$.

The coefficient space including rounding takes at most $3\nu^{1.5}(k+2)+32$ bits by Lemma~\ref{lem:coefficient_matrices_for_one_prime_power}, with at most $2(k+2)+32$ more for Lemma~\ref{lem:subset_shears_for_commuting_transfers} and batching. Together with the $2^{12}\nu\rho^2+\nu$ row, private and subset bits, $2^{k+2Q}$ selectors, the individual register and Lemma~\ref{lem:phase_lists_for_ten_slot_groups} this fits $2^{60}x/\nu+2^{1.96k}$. The separate reusable sparse reserve is $2^{2.823k'}$.
\end{proof}

\begin{lemma}\label{lem:prime_radix_reduction_with_large_width_gap}
In the prime-radix case write $z:=\log x$, with $z>k\ge2^{1005}$ and $k$ integral and $z-k\ge5000\log z$. Given exact child changes of cost per entry at most $Z$ times the square root of width, $Z\ge1$, at log widths in $[z-k-150,z-k+40]$, one reduction gives an exact batch at $x$ at cost per entry at most $2^{15.48} Z\sqrt x$. Besides children it uses at most $2^{60}x/2^k+2^{380k}$ bits.
\end{lemma}
\begin{proof}
Use the construction of Lemma~\ref{lem:large_width_prime_radix_row_bound} with $Q:=k$ and $k':=128k$. We give the altered phase construction and check its parameters. By the third choice of Lemma~\ref{lem:paired_block_multiplier_schedules} at $2Q$, with the exact improvement of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, we have $17\le k/\rho\le18$, $\sum\sqrt\alpha\le7.29$ and at most $2^{2Q}$ terms per row, each with at most $Q$ phases. Write $\nu:=2^k$ and $h:=x/\nu$. The common group $L$ is padded as in Lemma~\ref{lem:prime_radix_row_reduction}, so $.5\le\rho^2\log|L|/h\le.501$.

Use the construction of Lemma~\ref{lem:partitioning_marker_slots_into_ten_parts} with
\[
 w:=7k,\qquad m:=2k+1,\qquad a:=\lceil.19k\rceil
\]
and the same $R,\eta,\tau$. There are at most $2^{27}$ partitions into ten parts of sizes at most $.8k$ with the same covering property. Indeed the means of a part size and its intersection with an $m$-set are $.7k$ and at least $.2k$, respectively. The failure probability per trial is bounded by
\[
 10\exp(-2(.1k)^2/w)+10\exp(-2(.009k)^2/m)<\exp(-2^{-24}k).
\]
Hence the union bound gives $2^w\exp(-8k)<1$. The same marker-path sampling works unchanged since each part has size below $k$.

Use the polynomial and full error expansion of Lemma~\ref{lem:controlled_prime_radix_phase_lists} with erasure budget $m-1$, since $Q+3(m-1)=w$. In either expansion the list and pattern count satisfies
\[
 2^E:=2^{k+2Q+w}\binom{w+Q}Q\le 2^{10k}(8\exp(1))^k<2^{14.5k}.
\]
For the direct sum take just one group in the construction of Lemma~\ref{lem:prime_radix_direct_monomials}, of length $u:=w$. No split or separation of inherited indices is needed. Carry these indices with the shifts as at an unseparated leaf there. This is valid since the inherited factors commute with the characters at fixed frequency and the prescribed markers are unchanged. With $R':=\lceil1.82\cdot1784u\rceil$ this uses seven pieces with four changes each at width $V:=6006uR'\log|L|$. The indices at that leaf including paths and labels number at most
\[
 2^E(1785\cdot86428)^u<2^{210k}.
\]
For the errors use both ends and the middle from Lemma~\ref{lem:phase_lists_for_ten_slot_groups}, with exactly $a$ marks per part. The labels fit since $E+10\tau<15k<80a$. The terms are again assigned by their first $m$ erasures, with path-dependent row interchanges covering every slot. For a part of size $n\le.8k$ the local bound is
\[
 2^{k+2Q+n+\eta}\binom na\binom{a+Q-1}{Q-1}273^{2a}<2^{12k}
\]
by bounding each binomial by two to the power of its upper index. Thus the same key, path and selection argument applies at degree at most $2^{210k}$ before selection tests. At $\xi:=wR\log|L|$ the changes for the errors on widths $\xi,26\xi$ still have coefficient at most $2^{61}$ relative to $\sqrt \xi$, since $W<2^{34}$ for ten parts in Lemma~\ref{lem:controlled_prime_radix_phase_lists} and here there are at most $2^{27}$ partitions. The direct and error calculations use at most $2^{44}k$ sparse calls and other weighted operations per entry by the counts there, allowing a factor of ten for the increased $w$.

With $X:=V/h$ and $Y:=\xi/h$ we obtain
\[
 1<X<2^{37.2},\qquad 2^{-150}<Y<2^{-138},\qquad
 1.001(28\sqrt X+2^{61}\sqrt Y)<2^{23.5}.
\]
Indeed use $R/k\in[2^{-150},2^{-149}]$ and the bounds on $k/\rho$. This verifies the child range, including the individual change since its width is between $.5h$ and $.501h$ by Lemma~\ref{lem:individual_calls_at_half_width}. Use a single phase construction by Lemma~\ref{lem:separating_phases_in_one_application}. The coefficient expansion from Lemma~\ref{lem:large_width_prime_radix_row_bound} has at most $\nu^{1.55}2^{2Q}<2^{4k}$ terms. The same support estimates there apply, since $2^{12}\rho^2+2(k+2)+2$ and even $2^{32}k^2$ bits for digits and markers are below $(k')^{10}$. The selection bits are kept on the shared binary register as there. As $210k<2.75k'$, Lemmas~\ref{lem:weighted_local_permutations_and_binary_shifts} and~\ref{lem:weighted_translations_with_a_shared_binary_register} give
\[
 B:=2^{9000}(k')^{1400}\varpi=2^{18800}k^{1400}\varpi .
\]
Besides the $V$ bits and the fresh padding for $26\xi$ the selector families fit $2^{212k}$ bits, even with $2^{44}k$ families. The sparse reserve is at most $2^{2.823k'}$. These bounds, the row and coefficient counts in Lemma~\ref{lem:large_width_prime_radix_row_bound} with $2^{k+2Q}$ selectors and the individual register fit the stated space.

In Lemma~\ref{lem:positive_shear} take $A_0:=2^{23.5}Z\sqrt h$, $I_0:=1.42 Z\sqrt h$, $A_1:=2^{50}kB$, $I_1:=2B+6$, allowing the factor eight for insertion. With $\epsilon:=\sqrt{1.42/2^{23.5}}$ the same averaging as in Lemma~\ref{lem:large_width_prime_radix_row_bound} gives the bounds
\[
 7.29\cdot1.51\sqrt{1.42\cdot2^{23.5}}<2^{15.47},\qquad
 7.29(20\epsilon A_1+650B/\epsilon)+(2^{17}+1)B<2^{60}kB .
\]
This includes the further steps of Lemma~\ref{lem:storage_for_paired_multiplier_schedules} by the same argument as in Lemma~\ref{lem:large_width_prime_radix_row_bound}, with $D=k'$ now larger. The normalized remainder is below one since $2^{60}kB/\sqrt h<1$ by $z-k\ge5000\log z$ and $\varpi\le3$. This proves the claim.
\end{proof}

\begin{lemma}\label{lem:exact_phase_lists_for_large_rows}
In the prime-radix list problem of Lemma~\ref{lem:prime_radix_direct_monomials} take $k\ge2^{1005}$, at most $2^{k+P}$ lists of $Q$ phases with their control terms, and parameters from either row,
\[
\begin{array}{c|rrrrrr}
 &P&Q&d_0&g&G&D\\ \hline
 1&\lfloor.075k\rfloor&\lceil.0223k\rceil&\lfloor.235k\rfloor&100&11008&1.92\\
 2&48k&8k&\lfloor15.4k\rfloor&1&1&6200
\end{array}
\]
Put $w:=Q+3d_0$, $u:=\lceil w/g\rceil$, $R:=\lceil2^{-150}k\rceil$, $\beta:=\log|L|$, $V:=252018u^2\beta$ and $\xi:=wR\beta$. Given exact changes of normalized cost $Z$ at widths $V,\xi,136\xi$, the Fourier charge per entry is at most
\[
 1.001(14G\sqrt V+2^{76}\sqrt \xi) Z
\]
in the first case, with $2^{76}$ replaced by $2^{28}$ in the second. The sparse degrees before testing selections and the individual selector family sizes are at most $2^{Dk}$. Sparse calls, weighted scalar work per entry and auxiliary families each number at most $2^{100}k$. At most $gV+136\xi$ bits for cells and $2^{40}k^2$ further bits besides selectors and supplied implementations suffice.
\end{lemma}
\begin{proof}
Use the eight-layer digit and cells of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}, with the exact placements of Lemma~\ref{lem:matching_across_eight_marker_layers}. The same digit works for both radices. Its side $d$ and rank parameter $r'$ satisfy $290r'\le d<2^{38}$. For prescribed directions group by the five binary and three ternary colors, giving $864$ groups. Each uses at most $43+30+24+17+13+9=136$ coordinates on which the form vanishes, as in Lemma~\ref{lem:packed_binary_and_ternary_digit}. Indeed take the coordinates of the indicated color at each binary prefix. In each ternary layer the three vectors of one color at the indicated prefix belong to distinct triples of Lemma~\ref{lem:layered_ternary_digit_and_erasure}, extend to an integral basis in their respective two-coordinate blocks and pair to zero. Each single direction extends by itself to a basis as well. Thus the middle operations of Lemma~\ref{lem:controlled_prime_radix_phase_lists} still use one coordinate per selected row.

Use the polynomial of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} on $Q$ columns with budget $d_0$. As in Lemma~\ref{lem:controlled_prime_radix_phase_lists}, expand the excess fully, combining equal terms. Each error has at least $d_0+1$ erasures. The counts of direct and error terms, including the list, are each at most
\[
 2^E:=2^{k+P+w}\binom{d_0+Q}Q
 <\begin{cases}2^{1.912k}&\text{in row one},\\2^{124.884k}&\text{in row two} .\end{cases}
\]
Indeed first choose the block indices of total at most $d_0$ and then a subset of their slots, either for a monomial or for the erasures. Each phase has multiplicity one modulo $\ell$ before erasure expansion. The numerical bounds here and below use
$\log\binom{a+b}a\le(a+b)\log(a+b)-a\log a-b\log b$.

For the direct calculation use $g$ groups, padded to $u$ slots each, with the prescribed row one throughout. Pair on a binary tree as in Lemma~\ref{lem:prime_radix_direct_monomials}, carrying the original controls only down the left branch at each split. With $g=100$ split $36$ of the $64$ vertices at depth six into leaves. Thus $28\cdot64+72\cdot128=11008$ group applications suffice. With $g=1$ use a single group. In each application separate the inherited factors from the local keys, keeping the list, local active slots and their nondecreasing columns. The inherited side has at most $2^E$ terms, counting restrictions of original indices. Insert this pairing into the sparse shift sums as in Lemma~\ref{lem:separating_phases_in_one_application}. Indeed the local key selector occurs only in the shift sum, once per branch, and the inherited side acts identically on the local markers, cells, digits and internal selectors. It thus commutes with all other factors. Inserting both orders there uses the same Fourier changes without multiplying sparse degrees.

In layer $j$ take $b_ju$ rows per slot with $b_j$ of Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers}. Their total width is $V$ by the cell counts of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. Since $u>2^{900}$ the matching of Lemma~\ref{lem:matching_across_eight_marker_layers} uses six pieces, four changes each, by the proof of Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products}. As the assignments select whole fibers by the separate markers, Lemma~\ref{lem:paired_shift_and_character_endpoints} bounds the total relative volume per group application by $14$ even with the substitution above. Including the twofold path bound, five extension bits, up to four marker transitions per layer and $\log\prod_jD_j<31.47$, the local degree and selector counts are bounded by
\[
 2^{6+k+P+u}\binom{u+Q}Q 2^{(62+31.47+16)u}<2^{Dk},
\]
using $u/k\le.007274,54.2$ respectively.

For the errors in row one use the construction of Lemma~\ref{lem:partitioning_marker_slots_into_ten_parts} with $16$ parts, at most $2^{31}$ partitions, maximum part size $.05k$, and $a:=\lceil.01464k\rceil$ marks per part. Indeed for a set of $d_0+1$ erasures the mean intersection exceeds $a$ by at least $.000046k$, and the mean part size is at most $.04546k$. The failure bound per trial is
\[
 16\exp(-2(.004k)^2/w)+16\exp(-2(.000046k)^2/(d_0+1))<\exp(-2^{-27}k).
\]
Thus the union bound is at most $2^w\exp(-16k)<1$. In row two use one part, marking the first $a:=d_0$ erasures. In either row use $\eta:=\lceil.00001k\rceil$ and $\tau:=\lfloor.00004k\rfloor$ in the marker construction of that lemma. For every part of size $n\le54.2k$, its displayed failure bound is below $2^{-100}$ since $n/R\le54.2\cdot2^{150}$. Hence there is a common retained set of fraction at least $.99999$. Use the first $R$ rows in all layers jointly, with one binary marker per such row and slot. Complete copies and the $4096$ assignments of Lemma~\ref{lem:phase_lists_for_ten_slot_groups} cost at most the stated factor $1.001$.

Apply the compression, middle and expansion of Lemma~\ref{lem:phase_lists_for_ten_slot_groups}, including its conditional interchanges from row one to the assigned path and back. The middle knows the prescribed paths and applies the phase and the remaining erasures using ten changes of width $\xi$. With $J=16,1$ parts, respectively, each local label uses radix $290^a$, possible since $E+J\tau<aJ\log290$. The central degree is at most $2^{E+J\tau}$ and the local digit degrees and cell key counts are at most
\[
 2^{k+P+n+\eta}\binom na\binom{a+Q}Q 2^{38a}<2^{Dk}.
\]
Indeed $290r'\le d$, and the full endpoint can use all $290^a$ label values with the rank indices. These bounds include every path before selection tests, and use $n\le.05k,54.2k$ respectively. The fixed placements and marker restrictions are as in that lemma. Thus summing over partitions recovers precisely the full excess.

Bisect the $864$ direction groups to depth ten in each cell sum. The bound per partition in units of $Z\sqrt \xi$ is at most
\[
 2(2^{J+1}-2)\cdot2\cdot4^{10}\sqrt{136}+10 ,
\]
by Lemma~\ref{lem:controlled_prime_radix_phase_lists}, giving the two stated coefficients after summation. There are fewer than $2^{40}$ central, digit and cell calls with multiplicities per partition by the same count, and the middle scalar digit maps use at most $100w$ further calls, of degree at most $d$. Even $2^{12}$ operations per call including splits and inverse scalings fit the claimed work and family bounds with the direct sums. The total number of rows is at most $gu^2\sum_j b_j<2^{24}k^2$, so digits, markers, extension and rounding fit the remaining space.
\end{proof}

\begin{lemma}\label{lem:term_and_phase_bounds_for_short_schedules}
For $P\ge2^{980}$ integral the exact schedule of Lemma~\ref{lem:short_exact_block_multiplier_schedule} admits the following parameters in place of $P=46k$. Each row uses at most $2^P$ terms per transfer and the indicated number of phases per term. The eighteen additions with one small side have that side of fraction at most $\sigma$, while the remaining additions have $\sum\sqrt\alpha<3.005$, excluding the $32$ further steps of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}.
\[
\begin{array}{c|cccc}
  &\rho/P&\text{phases}&\sigma&\text{set size }g\\\hline
 1&[.01766,.01770]&.291P&2^{-46}&4\\
 2&[.150,.152]&21.39P&2^{-46}&292
\end{array}
\]
The step and control bounds in terms of $\rho$ and the individual construction of Lemma~\ref{lem:padding_one_half_of_a_transfer_row} still hold.
\end{lemma}
\begin{proof}
In the grouping of Lemma~\ref{lem:short_exact_block_multiplier_schedule}, choose the scale as there with $113$ in both rows. Then $P/r$ lies between $113$ and $\sqrt{257/256}$ times it. Put $\rho=\sqrt g r$. This proves the first column. The position count and grouping bits before assigning arrays depend only on the number $r^2$ of sets and the grouping tree. Both bounds still hold since $g\ge2$. In both rows change only $t_1$ to $4.02$. The one-sided integral estimate in Lemma~\ref{lem:short_exact_block_multiplier_schedule} applies at this threshold as well, since $r>2\cdot10^6$. The distinguished fraction is below $16\cdot.21\exp(-2t_1^2)/t_1<2^{-46.8}$. The other fractions have sum below $2^{-48}$ and sum of square roots below $2^{-17}$ as there, so their sum with the distinguished fraction is below $2^{-46}$. The sweep and touched fraction bounds are unchanged upper bounds.

In the rise estimate the first entry of the maximum becomes $.16+2t_1=8.20$. Thus $H_1<8.21r$ including the entry rises, while $H_2<.512r$ and the higher levels total less than $.075r$. Both string lengths still fit $17000r$ and $28270r$, as they depend on the higher rises. The description length divided by $r$ including endpoints and rounding is at most
\[
 8.21\log(17000\exp(1)/8.21)+.59\log(28270\exp(1)/.59)+.01<113 .
\]
Indeed $\rho<18r$ and the two positions and ten further bits fit $.01r$. The phase bounds follow from $4(8.21r+1)<.291P$ and $292(8.21r+1)<21.39P$. The multipliers on each set retain the product form and all changes in the construction are independent of the input values.
\end{proof}

\begin{lemma}\label{lem:staggered_row_transfers}
Let $k\ge2^{1001}$ be an integer, $2^{k-2}<\nu\le2^k$ integral, $f:=\lceil\log(4\nu)\rceil$ and $\sigma=2^{-a}$ with $a\in\{40,46\}$. Require $2^{a-1}\mid\nu$. Use a product of $\nu$ row controls of log size at most $k^5$ each. Let $T_i$ be commuting transfers from a source set on row $i$ to a disjoint destination set on that row, fixing the other controls. Suppose either all source fractions or all destination fractions are at most $\sigma$. Take the common order of each call to have length one after taking any earlier triangular diagonal. Use a common data factor on every control tuple. Suppose the following estimates hold per entry, also for the abstract sums and transfers used in the transposed factorization of Lemma~\ref{lem:row_transfers_with_small_source_or_target} when the destinations are small. Charge rectangular maps on the larger side.
\begin{enumerate}
\item The pencils of Lemma~\ref{lem:subset_shears_for_commuting_transfers} have cost at most $A\ge1$. For each row with the other controls fixed, its transfer costs at most $A$ times the sum of its endpoint dimensions.
\item Put $m:=2\sigma\nu$. On $m$ slots of $f$ coordinates apiece the following sum costs at most $A$. At an input tuple list its source rows in increasing order. For each such row $i$ read the slot at its position in this list, apply $T_i$ and distribute the result among the output slots by any prescribed fixed column for $i$ over the extension of degree $f$. Sum the contributions, omitting all terms at tuples with more than $3\sigma\nu/2$ source rows.
\item Fixed prime-field maps on at most $2\nu f$ coordinates at each tuple cost at most $B\ge1$.
\end{enumerate}
Then the product of $I+T_i$ costs at most
\[
 \sqrt\nu(3\sqrt\sigma A+2^{30}(B+1))
\]
per entry. Besides the calls and registers of Lemma~\ref{lem:subset_shears_for_commuting_transfers}, at most $4k$ more occupied bits suffice. The estimate holds on a common triangular diagonal.
\end{lemma}
\begin{proof}
Take small sources, assigning unused addresses to the other side. Put $S$ equal to the set of rows on that other side, $n_S:=\nu-|S|$. Use the Cauchy procedure of Lemma~\ref{lem:row_transfers_with_small_source_or_target}, taking $q$ largest admissible at most $2\sqrt{\sigma\nu}$. Thus $q=t\sqrt{\sigma\nu}$ with $1\le t\le2$. Its initial map and global calculation give the first $n_S+q$ prescribed rows at each tuple. Use the charge $.668qA+40q$ from Lemma~\ref{lem:subset_shears_for_commuting_transfers} for the global calculation.

As in Lemma~\ref{lem:row_transfers_with_small_source_or_target}, at weight $j$ aggregate the incoming columns on the first $n_S+q$ and last $q$ rows before solving, and pass up just the $n_S$ outgoing columns, indexed by rows $i\notin S$. Separate the contributions whose source tuples have $n_S>3\sigma\nu/2$. For uniform tuples the source indicators are independent, each of mean at most $\sigma$. Thus this fraction is at most
\[
 \exp(\sigma\nu/2)(3/2)^{-3\sigma\nu/2}<\exp(-.1\sigma\nu)
\]
by taking the mean of $(3/2)^{n_S}$. For row $i$ the test on a source is just a test on the other rows since row $i$ contributes one. On these transitions apply individual transfers with the other row controls fixed. Accumulate the required rows directly. Each source tuple uses at most $\nu$ row choices and at most $2^{k^5}$ possible output addresses per choice, without changing the common data dimension. Thus even allowing full rectangular padding and dense scalar operations, the charge per entry averaged over tuples is at most
\[
 2^{2k^5}\exp(-.1\sigma\nu) A\le 2^{-a} A .
\]
Indeed at most $2\nu f$ scalar outputs are needed per target and only $f$ coordinates occur per incoming column. This counts all exceptional addresses and their additions for every input.

For the remaining transitions store the outgoing columns by rank. Use the first $m-q$ and last $q$ rows of the Cauchy matrix as a fixed list for the column maps in the second hypothesis. There is room for every required row because $3\sigma\nu/2+2q\le m$. Unused slots and rows are zeroed or ignored. The map from one weight to the next is the corresponding part of the sum in that hypothesis. We explain how to charge its full cost just once, even though the input at a weight is known only after solving there.

Use $D:=4096\cdot2^k$ independent copies of the complete calculation. At time $s$, for every $j$ from $0$ to $\nu-1$ put the outgoing values of weight $j$ from copy $s-j$ in their slots. Use zero when this copy index lies outside $\{1,\ldots,D\}$. Apply one full sum and route its outputs at weight $j+1$ back to that same copy. Indeed every term increases the weight by exactly one, so no other copy contributes to those outputs. Add the separated contributions of that transition and solve there before time $s+1$. Starting the weight-zero solves from their prescriptions, induction on time gives exactly the increasing solves in each copy. There are at most $D+\nu$ times. Apart from the independent copies only the slots and their field coordinates are needed, with the intermediate values on circuit wires. The copies use $k+12$ independent bits and $mf$ slots use at most $2k$ further bits, fitting $4k$ in all.

Including the $qf$ rounding in Lemma~\ref{lem:subset_shears_for_commuting_transfers}, the contribution from these sums and the global pencils divided by $A\sqrt{\sigma\nu}$ is at most
\[
 .668t+(1+2^{-12})^2 2/t <2.7 .
\]
The last inequality follows by convexity from the endpoints $t=1,2$, and $\nu/D\le2^{-12}$. Together with the separated contributions this fits the asserted coefficient. The initial and final scalar maps, including the solves and formation of outgoing values, have total padded side at most $4\nu f$ per tuple. With the same batching their charge and the global scalar operations fit $40q+16(\nu/q)(B+1)$, giving the stated bound.

For small destinations reverse the abstract maps of this factorization as in Lemma~\ref{lem:row_transfers_with_small_source_or_target}, routing the wires in reverse order. In particular a reversed sum is the transpose of the whole sum, and copied inputs require only the corresponding additions, already covered by the scalar and separated allowances. In the triangular case perform all routing identically on the common order and take its diagonal throughout.
\end{proof}

\begin{lemma}\label{lem:phase_products_for_staggered_transfers}
For the second hypothesis of Lemma~\ref{lem:staggered_row_transfers} suppose each $T_i$ is a sum of at most $2^P$ terms, each with a weighted partial permutation on that row and a phase product on the data. Use one selector per term in the separation of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} or~\ref{lem:separating_phases_in_one_application}. Suppose $k'\ge2^{1000}$, $k'\ge.69k$, $P\le.1k$ and the ordinary row controls have at most $k^5$ bits each. The Fourier cost for this sum is that of one application of the separated phase construction on at most $\nu2^P$ lists with the same phases. The original control sum at each marked occurrence costs at most $2^{9000}(k')^{1400}\varpi$ per entry using the reserve of Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts} at $k'$. These conclusions also hold in the reversed calculation, using the corresponding phase construction on reflected frequencies.
\end{lemma}
\begin{proof}
Partition the $\nu$ rows into $\nu/m=2^{a-1}$ groups of size $m$, numbering the rows within each group by the slots. Evaluate the original control sum over the groups and add their results. For one group use fixed wiring at each source tuple to put the selected input for each $i$ into its group slot. Use zero when the term is omitted or the row is absent. The ranking and the cutoff depend only on the control tuple, so this routing is by wires independent of the selectors.

Within each slot apply the row control sum for its row, with the selection move assigned to each term. This is a sum of at most $\nu2^P$ weighted partial permutations altogether, each acting just on the slot index, a row and a selector bit. Any sign test on the other bits goes into the weight. Thus the support has log size at most $k^5+k+1<(k')^{10}$ and $\nu2^P<2^{2.75k'}$. Apply Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts}. Now apply the fixed prime-field matrix on the $mf$ coordinates formed by the columns of these $m$ rows. This too uses Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts}, by splitting into at most $mf$ matchings acting on the slot and field indices. The two calls per group and the additions fit the given allowance, with the same reusable reserve. All three operations compose to the required coefficient map, since the Cauchy column depends only on $i$.

Writing $A_{it}$ for the slot and row map of term $t$ on row $i$, the inserted control sum is $\sum_{i,t}A_{it}a_{it}$ for the original selection moves $a_{it}$. A single selection move per term suffices even when its column has many nonzero entries, since the whole column multiplies the same phase. Its slot maps leave the phase-side registers untouched. Hence the two orders in the cited insertion arguments use this sum with no repetition of the Fourier changes across groups. For the reversed map transpose the slot matrix first, reverse the row control permutations and return each slot to the indicated rank, adding over groups. Use the same selector convention for the new pairing. The phase products are treated as in Lemma~\ref{lem:row_transfers_with_small_source_or_target}. The same bounds follow.
\end{proof}

\begin{lemma}\label{lem:two_cost_bounds_for_large_width_reductions}
In the setting of Lemma~\ref{lem:large_width_prime_radix_row_bound}, take $k\ge2^{1005}$ with $z-k\ge5000\log z$, and require $Z\ge1$. Take $\nu:=2^k$ rows. With the same child log width range $[z-k-150,z-k+40]$, there are exact reductions with these cost bounds per entry and extra bit counts besides children,
\[
 \begin{array}{c|cc}
 &\text{cost}&\text{bits}\\\hline
 1&2^{16.36} Z\sqrt x&2^{62}x/2^k+2^{1.96k}+2^{2.823\lfloor.699k\rfloor}\\
 2&2^{11.97} Z\sqrt x&2^{62}x/2^k+2^{100000k}.
 \end{array}
\]
\end{lemma}
\begin{proof}
For row two use Lemma~\ref{lem:large_width_reduction_with_projected_rows} below. For row one use the first row of Lemma~\ref{lem:exact_phase_lists_for_large_rows}. Use row one of Lemma~\ref{lem:term_and_phase_bounds_for_short_schedules} at $P:=\lfloor .075k\rfloor$, so each term has at most $.291P\le Q$ phases. Then $.00132<\rho/k<.00133$. Put $h:=x/\nu$. The padded lists of Lemma~\ref{lem:prime_radix_row_reduction} again satisfy $.5\le\rho^2\beta/h\le.501$ since $h\ge z^{5000}$.

Use the pencil separation and individual calls of Lemmas~\ref{lem:large_width_prime_radix_row_bound} and~\ref{lem:individual_calls_at_half_width}. For the phase side apply Lemma~\ref{lem:exact_phase_lists_for_large_rows}. The insertion of Lemma~\ref{lem:separating_phases_in_one_application} costs no further Fourier changes. In the direct part substitute on the inherited side at the leaf using the original control, before either order of the local pairing. In the errors substitute in the compression control sum as before. Each branch uses one such sum. Put $X:=V/h$, $Y:=\xi/h$. By the bounds on $\rho/k$ and $R/k\in[2^{-150},2^{-149}]$,
\[
 1<X<2^{21.90},\qquad 2^{-150}<Y<2^{-131},\qquad
 1.001(14G\sqrt X+2^{76}\sqrt Y)<2^F,\quad F:=28.26 .
\]
This verifies the child log widths also for $136\xi$ and the individual calls since $\log h=z-k$.

Put $k':=\lfloor.699k\rfloor$, and $B:=2^{9000}(k')^{1400}\varpi$. Then $Dk<2.75k'$. For the coefficients use the decomposition of Lemma~\ref{lem:sparse_map_cost_for_full_traversals}. Even the count $3\nu^{1.5}(k+2)^2 2^P<2^{Dk}$ permits all the row expansions, and each support has at most $2(k+2)+2^{12}\rho^2+2$ ordinary bits. The phase calculations meet Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register} as in Lemma~\ref{lem:large_width_prime_radix_row_bound}, fixing the cells in their current basis at each sparse operation. The five extension bits of the marker calculation belong to the ordinary controls. Every term specifies one translation and one selection shift with weights allowed to test the incoming selection bits. All ordinary log sizes are at most $2^{41}k^2<(k')^{10}$. This gives sparse cost $B$ by Lemmas~\ref{lem:weighted_local_permutations_and_binary_shifts} and~\ref{lem:weighted_translations_with_a_shared_binary_register}, including individual and scalar maps with degrees at most $2^P+2\nu(k+2)$. The $32$ further steps cost at most $2^{17}B\sqrt\nu$ together as in Lemma~\ref{lem:large_width_prime_radix_row_bound}.

For each of the eighteen additions with one small side use Lemma~\ref{lem:staggered_row_transfers}. For its column maps use Lemma~\ref{lem:phase_products_for_staggered_transfers} with this $k'$ and the same lists as in the phase calculation. Indeed the insertion above carries all slot and original control operations on the coefficient side. Each row has log size at most $2^{10}\rho^2<k^5$. Thus the control call still costs at most $B$ and the Fourier cost is unchanged. For reversed sums reflect the frequencies and reverse the row control permutations as in Lemma~\ref{lem:row_transfers_with_small_source_or_target}. The products of paired symbols are unchanged by reflecting both arguments. The individual and scalar maps use the same estimates also in this direction.

Set $R_*:=\sqrt h$. The sparse and scalar work per traversal, even including insertion, fits $2^{106}kB<2^{-100}R_*$ since $k\ge2^{1005}$, $k'\le k\le z$, $\varpi\le3$ and $R_*\ge z^{2500}$. All individual calls fit $I_0=1.42ZR_*$, $I_1=2^{-98}R_*$ in the half-sum normalization by Lemma~\ref{lem:individual_calls_at_half_width}. These include transfers with the other row controls fixed. Thus both the pencil and column bounds in Lemma~\ref{lem:staggered_row_transfers} are at most $(2^F Z+1)R_*$. The further steps together with the exterior signs and monomials cost at most $2^{17}B\sqrt\nu+2^{30}(1+\rho)^4<R_*\sqrt\nu$. Apply row one of Lemma~\ref{lem:cost_of_batched_row_updates} with $R_*$ in place of $R$ there, giving the claimed cost.

The cells and individual padding together use fewer than $2^{60}h$ bits. The selectors and ordinary phase registers fit $2^{1.95k}$ bits by Lemma~\ref{lem:exact_phase_lists_for_large_rows}. Adding the row, subset and coefficient controls of Lemma~\ref{lem:large_width_prime_radix_row_bound}, including the $2^{k+P}$ selectors and $4k$ bits of Lemma~\ref{lem:staggered_row_transfers}, and the reusable sparse reserve of $2^{2.823k'}$ bits gives the stated space.
\end{proof}

\begin{lemma}\label{lem:row_transfers_with_small_source_or_target}
Let $k\ge2^{20}$ be integral, $2^{k-2}<\nu\le2^k$ integral, $f:=\lceil\log(4\nu)\rceil$ and $\sigma:=2^{-40}$. In one addition on each of $\nu$ disjoint rows let $T_i$ be the transfer from one control set to a disjoint control set, as in Lemma~\ref{lem:subset_shears_for_commuting_transfers}. Suppose either every source fraction or every destination fraction is at most $\sigma$. Each $T_i$ has at most $2^P$ terms, each a weighted partial permutation of controls times a product of at most $H$ paired phases as in Lemma~\ref{lem:padding_one_half_of_a_transfer_row}. Assume that
\begin{enumerate}
\item a sum of up to $2\nu^2f^2 2^P$ such terms on arbitrarily numbered controls with at most $H$ phases per term costs $A$ per entry,
\item a fixed prime-field scalar map of side at most $2\nu f$ costs $B$ per entry.
\end{enumerate}
Use the larger side for rectangular maps. With the coefficient and batching spaces of Lemma~\ref{lem:subset_shears_for_commuting_transfers}, the cost of $\prod_i(I+T_i)$ per entry is at most
\[
 \sqrt\nu(3.01\cdot 2^{-20}A+40+16\cdot2^{20}(B+1)).
\]
The same assertion holds on a common triangular diagonal. In using the first hypothesis the extra control indices take at most $4k$ bits beyond the row and pencil registers.
\end{lemma}
\begin{proof}
First let the sources be small. Use all rows and place all unused controls on the destination side. Assign a tuple to $S$ when its destination coordinates are precisely those in $S$. Write $D_j$ for the number of tuples at weight $j$ and $D_*:=\sum_jD_j$. By counting source coordinates we have
\[
 \sum_{j=0}^{\nu}(\nu-j)D_j\le\sigma\nu D_* .
\]
Use the Cauchy calculation of Lemma~\ref{lem:subset_shears_for_commuting_transfers} with $d=\nu$ at order length one, taking the largest $q=ap^b\le2^{-19}\sqrt\nu$ with $1\le a\le p$ and $b\ge0$ integral. Thus $q=t2^{-20}\sqrt\nu$ with $1\le t\le2$ by the successive ratios. Use $q$ signals with $f=\lceil\log(4\nu)\rceil$ field coordinates each. At order length one there are no hatted incoming values. The initial scalar map and global interval calculation therefore give the first $\nu-j+q$ prescribed rows of $Mw$ at weight $j$, of which the first $\nu-j$ are zero. The interval calculation uses at most $1.001qA$ per entry. Indeed its pencils have at most $3\nu^{1.5}f^2 2^P$ terms by the coefficient count in the proof of Lemma~\ref{lem:sparse_map_cost_for_full_traversals}, using only the decomposition of Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} through power $q$.

In the increasing solve at a subset $S$ of weight $j$ put $n:=\nu-j$. Sum the contributions of all incoming columns on the first $n+q$ and last $q$ rows of the Cauchy matrix $M$. The first group suffices to solve for the $n+q$ free columns from the prescribed values by the invertible square submatrix. The second gives the incoming part of the returns. Only $n$ of the free columns have outgoing edges. Thus from weight $j-1$ to $j$ the two sides are
\[
 f(n+1)D_{j-1},\qquad f(n+2q)D_j .
\]
Number the indicated slots on each side, padding to the larger side by zeros. Keep the data and the independent copies of the supplied calls unchanged. Fix a row $i$, an output index of $M$, two field coordinates and one term of $T_i$. Its contribution, with the corresponding coefficient of $M$, is a weighted partial permutation since the transition inserting $i$ is injective and the outgoing slot and target index are fixed on each tuple. The phase count is unchanged. Thus at most $\nu(\nu+2q)f^2 2^P$ terms suffice. Each side uses at most $2\nu f$ slots per tuple, so even including the weight and both endpoint indices costs at most $4k$ bits beyond the original controls.

Summing these sides over $1\le j\le\nu$ gives at most $fD_*(2\sigma\nu+2q)$ by the source count. Divide by $qfD_*$. Including the $qf$ rounding in Lemma~\ref{lem:subset_shears_for_commuting_transfers}, the relative charge for intervals and aggregates is at most
\[
 1.001q+(1+2^{-12})(2\sigma\nu/q+2)
 \le3.01\cdot2^{-20}\sqrt\nu
\]
by $t+2/t\le3$. The initial map uses $qf$ coordinates at each tuple. Combining the nonzero prescriptions and incoming sums, solving and returning is one scalar map of side at most $(\nu+3q)f$. Together their padded sides sum to at most $3\nu f$ per tuple. Even allowing additions for copied wires, the scalar charge is bounded by $40q+16(\nu/q)(B+1)$ including interval accumulations. The rectangular wires are intermediate values.

When destinations are small, factor the transposed product by this procedure and reverse the individual linear maps before implementing them. Transposition reverses a partial permutation and reflects both frequencies of each paired symbol, which preserves that symbol by bilinearity. The interval and aggregate sums therefore satisfy the same bounds, and each reversed scalar map has the same padded side. At a branch, accumulating the reversed contributions needs at most one addition per input incidence, included in the scalar allowance. These factorizations apply identically on a common diagonal by using the supplied forward circuits for the indicated sums after any reversals.
\end{proof}

\begin{lemma}\label{lem:large_width_reduction_with_projected_rows}
The second row of Lemma~\ref{lem:two_cost_bounds_for_large_width_reductions} holds at $\nu:=2^k$.
\end{lemma}
\begin{proof}
Write $h:=x/\nu$ and $R_*:=\sqrt h\ge z^{2500}$. Use Lemma~\ref{lem:short_exact_block_multiplier_schedule}, with $.60k<\rho<.61k$, and the padded paired lists of Lemma~\ref{lem:prime_radix_row_reduction}. Thus $.5\le\rho^2\beta/h\le.501$. Each active row has at most $2^{46k}$ terms with at most $8k$ phases each, negating one argument for an inverse. Separate the eighteen additions with a small side and the $32$ further steps. For the former apply Lemma~\ref{lem:row_transfers_with_small_source_or_target} with $P=46k$, $H=8k$. For the remaining additions with phases use Lemma~\ref{lem:positive_shear} on the touched sets. In both cases put each weighted partial permutation on its own list, using Lemma~\ref{lem:coefficient_matrices_for_one_prime_power} for the interval sums. The respective list counts are at most
\[
 2\nu^2(k+2)^2 2^{46k},\qquad
 3\nu^{1.5}(k+2)^2 2^{46k},
\]
both below $2^{49k}$ as needed in row two of Lemma~\ref{lem:exact_phase_lists_for_large_rows}.

In that row $54.19k\le w\le54.2k$ and $2^{-150}\le R/k\le2^{-149}$. Thus
\[
 1\le V/h\le.501\cdot252018(54.2/.60)^2<2^{29.95},\qquad
 2^{-150}\le \xi/h<2^{-142}.
\]
This places the child log widths in the asserted range, including $136\xi$ and the individual changes at width $\rho^2\beta$ from Lemma~\ref{lem:individual_calls_at_half_width}. Each traversal has Fourier cost per entry below $2^{19.60}ZR_*$ since
\[
 1.001(24\cdot2^{29.95/2}+2^{28-71})<2^{19.60}.
\]

Use Lemma~\ref{lem:exact_flip_sums_and_sparse_maps} with degree padded to $2^{6200k}$ and index $12400k$. Even for arbitrary numberings in Lemma~\ref{lem:row_transfers_with_small_source_or_target} only the degree is required. Freeze the cell addresses in their current bases as in Lemma~\ref{lem:prime_radix_row_reduction}. The translations of the common data are allowed, including the individual translations at fixed first frequencies. The weighted cost per sparse or scalar map is at most $B:=2^{1022}(1+12400k)^{400}$ since $\varpi\le3$. The ordinary log sizes including all selectors are below $2^{6300k}$, using at most $2^{100}k$ families of at most $2^{6200k}$ bits, the coefficient registers of Lemma~\ref{lem:subset_shears_for_commuting_transfers}, the $4k$ bits of Lemma~\ref{lem:row_transfers_with_small_source_or_target} and the ordinary registers of Lemma~\ref{lem:exact_phase_lists_for_large_rows}. Thus the site and cube reserves together with these bits fit $2^{100000k}$, since $7\cdot12400<100000$. The cells and individual padding use less than $2^{62}h$ bits.

The remaining cost of a traversal is at most $2^{105}kB<2^{-100}R_*$ by $k\ge2^{1005}$ and $z\ge k$. Use $A=(2^{19.60}Z+1)R_*$ in Lemma~\ref{lem:row_transfers_with_small_source_or_target}. In Lemma~\ref{lem:positive_shear} take
\[
 A_0:=2^{19.60}ZR_*,\quad A_1:=R_*,\qquad
 I_0:=1.42ZR_*,\quad I_1:=2B+6 .
\]
The further steps together cost at most $2^{17}B\sqrt\nu$ by the same estimate as in Lemma~\ref{lem:three_width_reductions}, since their smaller degrees also fit. The exterior signs and monomials cost below $2^{30}(1+\rho)^4<\sqrt\nu$. With $\epsilon:=\sqrt{1.42/2^{19.60}}$, average over the touched fractions as in Lemma~\ref{lem:prime_radix_row_reduction}. Dividing by $Z\sqrt x$ the coefficient is at most
\[
 3.005\cdot1.23\sqrt{1.42\cdot2^{19.60}}
 +18\cdot3.01\cdot2^{-20}(2^{19.60}+1)+2<2^{11.97}.
\]
Indeed all remaining terms are bounded by
\[
 3.005(1.1\epsilon+17(3B+7)/(\epsilon R_*))+
 (18(40+16\cdot2^{20}(B+1))+2^{17}B+1)/R_*<2 .
\]
\end{proof}

\begin{lemma}\label{lem:last_reduction_to_bounded_log_width}
In the prime-radix case of Lemma~\ref{lem:prime_radix_row_reduction} take $4.9\cdot10^6\le k\le2^{1037}$, $60001\le z-k<60002$, $\nu:=2^k$ and $h:=x/\nu$. Given normalized child bounds $Z\ge1$ at log widths in $[60000,60037]$, an exact reduction costs at most $2^{12.73}Z\sqrt x$ per entry. It uses at most $2^{30000k}$ further bits besides the children.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:short_exact_block_multiplier_schedule} to the paired multipliers of Lemma~\ref{lem:prime_radix_row_reduction} without private bits. Thus $.60k<\rho<.61k$. Keep the additions between disjoint addresses and the individual changes of Lemma~\ref{lem:individual_calls_at_half_width}. Each active row has at most $2^{46k}$ terms with at most $Q:=8k$ phases or inverse phases. An inverse is accommodated by negating one argument. Separate the eighteen additions with a small side and the $32$ further steps. For the former use Lemma~\ref{lem:row_transfers_with_small_source_or_target} with $P=46k$ and $H=8k$. Its list bound fits since $2\nu^2(k+2)^2 2^{46k}<2^{49k}$. For the other additions with phases use the touched sets and Lemma~\ref{lem:positive_shear}. The pencils there need at most $3\nu^{1.5}(k+2)^2 2^{46k}<2^{49k}$ terms by Lemma~\ref{lem:coefficient_matrices_for_one_prime_power}. Thus in both cases put the weighted partial permutation for each term directly on its list.

Use the eight-layer digit of Lemma~\ref{lem:exact_phase_lists_for_large_rows}, with the first five layers in one part and the final three in another. For at most $2^{49k}$ lists use
\[
 m_0:=\lfloor15.4k\rfloor,\qquad w:=Q+3m_0,\qquad
 E:=49k+w+\log\binom{m_0+Q}Q<124.884k
\]
by the binomial bound of that lemma. Thus with budget $m_0$ there are at most $2^E$ terms of either kind. Mark the first $m_0$ erasures of each error term. Choose
\[
 R:=\max(3072,\lceil w/2^{36}\rceil),\qquad
 \eta:=\lceil.12k\rceil,\qquad \tau:=\lfloor.4k\rfloor.
\]
Use the two-bit paths of Lemma~\ref{lem:paired_bit_marker_paths} on all $w$ slots. Their failure bound is below $.00001$ by $w\le2^{36}R$ and $w/R\le54.2k/3072$. Thus the assignment factor fits $1.001$ as in Lemma~\ref{lem:phase_lists_for_ten_slot_groups}, and $E+\tau<m_0\log290$ accommodates the label with its tag.

Write $\beta:=\log|L|$ for the common padded width of Lemma~\ref{lem:prime_radix_row_reduction}, so $.5\le\rho^2\beta/h\le.501$. In layer $j$ give each slot $3b_j w$ rows with $b_j,D_j$ from Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers}, sufficient for the first $R$ rows. With the cell counts from Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements} put
\[
 V:=756054w^2\beta,\qquad \xi:=\max(wR,2\rho^2)\beta .
\]
Apply the direct construction in one group, using seven pieces by the proof of Lemma~\ref{lem:cell_placements_for_layered_digits}. Indeed $\sum_j(D_j-1)/(3b_j)<.526<1/1.82$, and for its sampling estimate the only size test is $(\prod_jD_j)^{-w}\le1785^{-2}$. Use the prescribed common row in every layer as in Lemma~\ref{lem:exact_phase_lists_for_large_rows}. Thus the direct calculation uses $28$ changes at width $V$. Including the extension, paths and marker transitions its degree and selector count are below $2^{6200k}$ since
\[
  5+E+(62+31.47+16)w<6200k.
\]

Use one group of marks in the packed ends of Lemma~\ref{lem:controlled_prime_radix_phase_lists} and split the cell factor by the two marker bits as in Lemma~\ref{lem:paired_bit_marker_paths}. The first five layers have $32$ color strings using $127$ coordinates per string by Lemma~\ref{lem:exact_phase_lists_for_large_rows}. The last three have $27$ color strings, now allowing all $32$ earlier prefixes, so use at most $32\cdot9=288$ coordinates per string. These are unions on separate prefix blocks, still with vanishing form. The two parts act on disjoint layers, so the proof of Lemma~\ref{lem:paired_bit_marker_paths} gives widths $127\xi,288\xi$ and the coefficient including the middle at width $\xi$ is
\[
 2\cdot2\cdot2\cdot2\cdot32(32\sqrt{127}+27\sqrt{288})+10<2^{18.68}.
\]
Here both sets of classes have depth at most five. The central and local degree and selector counts are below $2^{6200k}$ even allowing all lists and patterns, paths and full digits, since $E+2w+\eta+38m_0<6200k$. The ten middle changes use the common prescribed paths as in Lemma~\ref{lem:exact_phase_lists_for_large_rows}. Including the direct calls, $2^{40}k$ sparse or weighted scalar operations and selector families suffice, since the two ends have at most $8\cdot4^5$ cell leaves each with repetitions, and there are at most $100w$ further middle operations.

We have $1\le V/h<2^{31.55}$ and $1\le \xi/h\le1.002$ using $k/\rho\le1/.60$, $R\le3072+w/2^{36}$ and $k\ge4.9\cdot10^6$. For the individual changes $.5\le v'/h\le.501$. Thus all log widths fit. The control map of each list is carried on the inherited side of direct pairings and on the central compression side of error terms. The Fourier coefficient relative to $Z\sqrt h$ is below $2^{21.1}$ since
\[
 1.001(28\cdot2^{31.55/2}+2^{18.68}\sqrt{1.002})<2^{21.1}.
\]
The maps on aggregated slots may use arbitrary numberings since we impose only the degree bound. For all sparse maps including the individual and scalar maps use Lemma~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $c:=6200k$ and $n:=8$. Its cube index is below $7000k<2^{1102}$, so take weighted sparse cost $B:=2^{20028}$ by Lemma~\ref{lem:intermediate_cube_space_bound}. The cells, row controls and ordinary bits including all selectors use at most $2^{6300k}$ bits by the preceding counts, allowing $4k$ bits for the aggregation indices and $2^{40}k^2$ bits for markers, digits, extension and padding. This also bounds the ordinary log sizes. Adding the site and cube reserves fits $2^{30000k}$.

Put $R_*:=\sqrt h$. The sparse and scalar work of each sum fits $2^{46}kB<2^{-100}R_*$ since $k\le2^{1037}$ and $R_*\ge2^{30000}$. On the eighteen additions use Lemma~\ref{lem:row_transfers_with_small_source_or_target} with $A:=(2^{21.1}Z+1)R_*$ and scalar bound $B$. On the remaining steps with phases use Lemma~\ref{lem:positive_shear} with
\[
 A_0:=2^{21.1}ZR_*,\quad A_1:=R_*,\quad
 I_0:=1.42 ZR_*,\quad I_1:=2B+6 .
\]
The further steps cost at most $2^{17}B\sqrt\nu$ together by the proof of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, using the same sparse maps on the smaller degrees. The exterior signs, permutations and unpaired operations cost below $2^{30}(1+\rho)^4<\sqrt\nu$. With $\epsilon:=\sqrt{1.42/2^{21.1}}$, average over the touched fractions as in Lemma~\ref{lem:prime_radix_row_reduction}. Dividing by $Z\sqrt x$, the total is bounded by
\[
 3.005\cdot1.23\sqrt{1.42\cdot2^{21.1}}+
 18\cdot3.01\cdot2^{-20}(2^{21.1}+1)+2<2^{12.73}.
\]
Indeed the remaining terms are at most
\[
 3.005(1.1\epsilon+17(3B+7)/(\epsilon R_*))+
 (18(40+16\cdot2^{20}(B+1))+2^{17}B+1)/R_*<2 .
\]
This gives the required exact reduction.
\end{proof}

\begin{lemma}\label{lem:four_reductions_below_the_width_threshold}
In the setting of Lemma~\ref{lem:prime_radix_row_reduction}, suppose $2^{1100}\le z_0:=\log x_0$ and $x_0<T_*$. One can reach $60000\le z\le60037$ within four reductions. The product of normalized cost factors along each branch is at most $2^{57.42}$, using normalized child bounds $Z\ge1$. The space per step besides children fits $x_0^{.99}$ bits.
\end{lemma}
\begin{proof}
For the first step take $k:=\lfloor z_0/2\rfloor$ and for the second $k:=\lfloor z-5000\log z\rfloor$. Use row one of Lemma~\ref{lem:two_cost_bounds_for_large_width_reductions} in both. After the first step
$.4999z_0<z<.5001z_0$, so at both steps $k\ge2^{1005}$, $k\le.5001z_0$ and $z-k\ge5000\log z$. For $k':=\lfloor.699k\rfloor$ we have $2.823k'<.987z_0$. Thus the extra bits fit $x_0^{.99}$ and each of the first two steps costs a normalized factor at most $2^{16.36}$. After the second step $65536<z\le5000\log z_0+41<.0001z_0$.

If now $z\ge2^{1006}$ take $k:=\lfloor z-5000\log z\rfloor\ge2^{1005}$ in row two of Lemma~\ref{lem:two_cost_bounds_for_large_width_reductions}. This fits the space bound by $100000k<.01z_0$, since $k\le5000\log z_0+41$ and $z_0\ge2^{1100}$. After this optional step we have $65536<z\le2^{1037}$. Indeed $z_0<\operatorname{tow}_3(1024)$ by the notation of Theorem~\ref{thm:positive_weight}. Thus after the second step $z\le8192\operatorname{tow}_2(1024)$ and the optional step gives $z\le8192\operatorname{tow}_1(1024)=2^{1037}$ since $5000(13+u)+41\le8192u$ for $u\ge1024$. If that step is omitted we already have $z<2^{1006}$.

For the last step we have $z>5\cdot10^6$, by $5000\log z_0-150$ or $5000\cdot1006-150$. Use Lemma~\ref{lem:last_reduction_to_bounded_log_width} with $k:=\lfloor z-60001\rfloor$. Indeed $4.9\cdot10^6\le k\le2^{1037}$, and $30000k<.99z_0$ by $z_0\ge2^{1100}$. The exponent bound follows from
\[
 2\cdot16.36+11.97+12.73=57.42 .
\]
\end{proof}

\begin{lemma}\label{lem:positive_finite}
For $\varpi=\ell$ and $1\le m<T_*$ an exact single transform costs at most $2^{151}\sqrt m$ per entry.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:prime_radix_terminal_reduction} below $m=2^{50}$ and Lemma~\ref{lem:one_digit_transform_cost} from there through $m=2^{301.82}$, since $1.48\cdot2^{25}<2^{151}$ and $1.053\cdot2^{150.91}<2^{151}$. Otherwise split the axes into two parts. Through $\log m=50000$ split as equally as possible, so each width $x_0$ lies between $m/3$ and $2m/3$. Above this first group up to width $2^{-20}m$, giving a smaller part of width at most $2^{-19}m$ since each axis has width at most $\log3$. If the larger width is at most $2^{50000}$ revert to the equal split. In both cases $X:=\log x_0\ge300.8$ since the equal split gives each width at least $m/2-\log3$.

For $X<524$ extend the initial log width $D_0$ in two or three steps.
\[
 \begin{array}{c|r|rrr|rrrrr}
 X&D_0&K_1&K_2&K_3&R_0&n&U&E&Q\\\hline
 {[300.8,366)}&224&99&99&-&141&5&170&78&286\\
 {[366,428)}&185&100&113&114&175&15&187&82&303\\
 {[428,482)}&185&109&134&138&194&16&208&85&422\\
 {[482,524)}&185&119&146&158&222&6&260&93&475
 \end{array}
\]
In the last row replace $(R_0,n)$ by $(228,8)$ at steps one and two. Put $D_i:=D_{i-1}+K_i-28$, with final values $366,428,482,524$. We prove by induction through $z:=\log x\le D_i$ a normalized bound of $2^{A_i}$ for $A_i:=D_0/2+.1+c_*i$, taking $c_*:=19.18$ in the first range and $c:=19.29$ otherwise. Through $z\le D_0+38.3i$ use one-digit stages since by Lemmas~\ref{lem:prime_radix_terminal_reduction} and~\ref{lem:one_digit_transform_cost} we have $1.48\cdot2^{25}<2^{A_0}$ below $z=50$ and $1.053<2^{.1}$, covering in particular $i=0$.

For the remaining new widths with $D:=D_{i-1}<z\le D_i$ use $k:=\max(96,\lceil z-D+28\rceil)\le K_i$. Then $z-k>D-29$ unless $k=96$, when $z-k>\max(D,D_0+38.3i)-96$. Thus $z-k>20+2\log k$, and all child log widths in Lemma~\ref{lem:full_step_at_intermediate_widths} are at most $D$. Use Lemmas~\ref{lem:splitting_sparse_calls_by_list_blocks} and~\ref{lem:sparse_matrix_cost_from_cube_adjacency} with $c=R_0$, whose index $l$ is at most $U$ in Lemma~\ref{lem:cube_adjacency_by_poisson_sampling} or, at $208$, Lemma~\ref{lem:cube_adjacency_with_colored_slots}. Use the prime-field cubes of Lemma~\ref{lem:traversal_cost_for_exact_calls}. After padding the degree to $2^{R_0}$ each block costs at most $(41n+1)2^E$ including weight and addition. Apply Lemma~\ref{lem:full_step_at_intermediate_widths}, with $h:=x/\nu$ and child coefficient $Z:=2^{A_{i-1}}$. Put
\[
 B:=2^{1+2.4k-R_0}(41n+1)2^E,\quad
 S_*:=2^{J+1}(3\cdot2^J-2)2^{21}+2^{31}+100\cdot159
\]
with $J=5$. Indeed $2.4k>R_0$ and $S\le S_*$. Apply Lemma~\ref{lem:traversal_cost_for_exact_calls} with
\[
 \widehat A:=2^{34.48}Z\sqrt h+24\cdot1.65 S_*B+64,\qquad
 \widehat I:=1.005Z\sqrt h+4.2B+6 .
\]
Here $B\ge2^{60}$ and $\widehat I/\widehat A<2^{-10}$ by comparing the two pairs of terms. Put $\epsilon:=\sqrt{1.005/2^{34.48}}$ and $b_J:=23$. By the arithmetic-geometric mean inequality the normalized cost including exterior terms is at most
\[
 \frac{3.69}{2\sqrt h}(\epsilon\widehat A+\widehat I/\epsilon)+2/\sqrt h
 \le 2^{19.13}Z+2^{b_J} B/\sqrt h ,
\]
since $3.69\sqrt{1.005\cdot 2^{34.48}}<2^{19.13}$ and
$1.85(24\cdot1.65 S_*\epsilon+4.21/\epsilon)+1<2^{b_J}$.
The sparse term has exponent at most
\[
 1+b_J+2.4k-R_0+E+\log(41n+1)-(z-k)/2<A_i-t .
\]
Here $t:=5$ in the first range and $t:=3.4$ otherwise. Indeed substitute $k=96$ and the second lower bound on $z-k$, or $k=97,K_i$ and the first lower bound, since on $97\le k\le K_i$ the comparison increases with $k$. Thus $2^{19.13-c_*}+2^{-t}<1$ proves the induction. The site terms are bounded respectively by $2^{299},2^{358},2^{415},2^{475}$ by the proof of Lemma~\ref{lem:splitting_sparse_calls_by_list_blocks}. Adding $2^Q+2^{U+9}+2^{2.9K_i}+2^{-20}x_0$ still gives fewer than $x_0/3$ extra bits per step in the first range and $x_0/12$ in the others, by substitution at the four left endpoints.

For $X\ge524$ apply Lemma~\ref{lem:five_reduction_batch_bound} through $50000$, Lemma~\ref{lem:schedule_to_the_two_reduction_range} through $2^{1100}$ and Lemma~\ref{lem:four_reductions_below_the_width_threshold} above that. Finish the latter two schedules with Lemma~\ref{lem:two_reduction_batch_cost}. Use terminal exponent $87.35$ for log widths above $4000$, and otherwise $85.80$. These meet the required lower thresholds. At each step take the largest normalized child bound. Thus the maximum product along a branch gives an upper bound. For $X\le50000$ the three bounds from two steps, three steps and Lemma~\ref{lem:five_reduction_batch_bound} give an exponent at most $\max(150.46,150.47,150.47)=150.47$. Above this it is at most
\[
 \max(3\cdot21.65+85.80,3\cdot19.98+87.35,57.42+87.35)=150.75 .
\]
Reuse the reserve in successive exact calls. With the equal split the reductions need at most $\max(2x_0/3,3x_0/12,6x_0/32)=2x_0/3$ bits and the other part supplies at least $.99x_0$ bits of independent inputs. In the unequal split the smaller part likewise has enough copies. Allow exponent $150.47$ on this part, covering also log widths at most $50000$. On the larger part each reserve fits $2^{-30}x_0$, using $x_0^{.995}$ for the first reductions and the exponents $.96X,.86X+1,1504$ for the last two by Lemmas~\ref{lem:two_reduction_batch_cost} and~\ref{lem:prime_radix_terminal_reduction}. Thus rounding the last batch costs a factor below $1.001$ once per part. The claimed bound follows from
\[
 1.001\max\{\sqrt2\cdot2^{150.47},2^{150.75}+2^{-19/2}2^{150.47}\}<2^{151}.
\]
\end{proof}

\subsection{Four reductions for the large widths}
\begin{lemma}\label{lem:internal_states_between_marked_visits}
Suppose an involution $T$ on a full array is represented as in Lemma~\ref{lem:shortening_products_of_commuting_involutions} by the transfers between consecutive marked visits. Write these transfers as
\[
 \begin{pmatrix}F&U\\ V&D\end{pmatrix}
\]
from input and internal states to output and internal states, with $D$ strictly forward in position. Suppose the internal sizes $\mu_j$ in units of one full array satisfy
\[
 \sum_j\mu_j\le\sigma:=.00000059,\qquad
 \sum_{j\ne j_*}\sqrt{\mu_j}\le .00034
\]
for some position $j_*$. On $N:=2^{20}$ pairs of arrays one can apply $T$ to every array with $\sum\sqrt\alpha\le8.89$, where $\alpha$ is the fraction of all addresses touched by an addition. Only signed permutations and additions between disjoint sets are used. Each addition uses a signed selection of the original transfers and identities, in direct sum over the pairs being processed. For $m$ internal positions there are at most $128(m+1)$ additions.
\end{lemma}
\begin{proof}
Put $A:=I-D$, $G:=A^{-1}$. The successive visits on each path give $T=F+UGV$. A sweep applying $G$ to the internal states solves for their new values by increasing position. The sum of square roots of the touched sizes in units of one array is at most $\eta:=.0039$. To see this, split at position $j_*$. Solve on the left, add all transfers from the left to this position, add all transfers from the left and this position to the right, then solve on the right. The two additions at this split cost at most $2\sqrt\sigma$ in this sum. Recursively split each subinterval at a weighted median of its positions, so the mass on each side is at most half the total. Skip empty intervals. A split of mass $b$ costs at most $2\sqrt b$. Charge each position in it $2\mu_j/\sqrt b$. For a position $j$ of positive mass, summing from its own median split upwards within the recursion gives at most $2\sqrt{\mu_j}/(1-1/\sqrt2)$, by the successive doublings of mass. Thus the bound follows from
\[
 2\sqrt\sigma+2\cdot.00034/(1-1/\sqrt2)<\eta .
\]
There are at most $2m$ additions. Reversing them with opposite signs applies $A$ at the same cost.

To add $Tx$ to $y$ use two internal state arrays $z,w$ with arbitrary initial entries. Make the simultaneous updates
\[
 z\gets z+GVx,\qquad y\gets y-UGw .
\]
To do this first apply $A,G$ respectively to $z,w$, then add $Vx,-Uw$ respectively to $z,y$ in a single addition, and then apply $G,A$ to $z,w$. Next make one addition
\[
 \binom{y}{w}\gets\binom{y}{w}+
 \begin{pmatrix}F&U\\ V&-A\end{pmatrix}\binom{x}{z}.
\]
Undo the simultaneous updates using the current entries. Indeed just before undoing, in terms of the initial values the two changed destinations are $y+Tx+Uz-UGw$ and $w-Az$. Thus undoing gives the desired $y+Tx$ and restores $z$. Finally add $Az$ to $w$ to restore it as well.

One restored addition of this kind uses three additions touching at most $2+2\sigma$ arrays each, one touching at most $2\sigma$ arrays and eight sweeps. For two consecutive additions $y\gets y+Tx$ and $x\gets x-Ty$ we can save a step. In order use
\[
\begin{aligned}
 &y\gets y-Uz,\qquad z\gets z+GVx,\qquad y\gets y+Fx+Uz,\\
 &(z,w)\gets(z-GVx,w+GVy),\\
 &x\gets x-Fy-Uw,\qquad w\gets w-GVy,\qquad x\gets x+Uw .
\end{aligned}
\]
The first three steps give the required $y$ since the two terms involving the initial $z$ cancel. The middle step restores $z$ and prepares $w$ from the new $y$. The last three steps restore $w$ and give the required $x$. The middle step uses a single addition for the two transfers of type $V$, with disjoint domains and ranges. Each update by $\pm GV$ uses two state sweeps, applying $A$ before the transfer and $G$ afterwards.

Follow these two additions by the single restored addition $y\gets y+Tx$. This gives $(-Ty_0,Tx_0)$ from $(x_0,y_0)$ since $T^2=I$. Finish by a signed exchange. Process the first $N-1$ pairs simultaneously and then the last, borrowing both internal arrays per pair from unused or restored addresses of one other pair, possible since $N\sigma<1$. Normalizing by two arrays per pair we obtain
\[
\begin{aligned}
 \sum\sqrt\alpha\le (1+N^{-1/2})(&4\sqrt{1+\sigma}+\sqrt\sigma+
 2\sqrt{(2+\sigma)/2}\\
 &+4\sqrt{(1+\sigma)/2}+16\eta/\sqrt2)<8.89 .
\end{aligned}
\]
Here the simultaneous middle transfer touches at most $2+2\sigma$ arrays. There are at most $2(11+32m)$ additions.
\end{proof}

\begin{lemma}\label{lem:paired_block_multiplier_schedules}
For an integer $Q\ge2^{980}$ take the paired block multipliers of Lemma~\ref{lem:positive_row_profile} before the private bits.
For each choice below there is an integral number $\rho^2$ of blocks per row, for real $\rho$.
\[
 \begin{array}{c|cc}
 &Q/\rho&\text{phases per term}\\ \hline
 1&13.57\text{ to }13.59&3.47Q\\
 2&7.67\text{ to }7.69&10.87Q\\
 3&35.92\text{ to }35.95&.496Q\\
 4&5.465\text{ to }5.47&21.39Q\\
 \end{array}
\]
Up to exterior permutations, there is a schedule of the form of Lemma~\ref{lem:positive_row_steps} with at most $2^{10}\rho^2$ control bits and $2^{22}\rho^4$ steps per row, with $\sum\sqrt\alpha\le8.89$.
Each active involution is a sum of at most $2^Q$ weighted partial permutations of controls times products of phases or inverse phases.

For the schedule on general commuting involutions of Lemma~\ref{lem:choosing_block_length_for_involution_products} at $Q\ge2^{980}$ one can use $\sum\alpha\le7.6$ with the same bit and step bounds and at most $2^Q$ terms of length at most $Q$ before private transitions.
\end{lemma}
\begin{proof}
Use the auxiliary schedule from the proof of Lemma~\ref{lem:phase_lengths}. Before changing the set size we have
\[
 14.2\le Q/\rho\le14.2\sqrt{4097/4096}<14.21.
\]
For the product $W$ of the multipliers on a set, the calculation there is valid in every characteristic, since
\[
 \mathcal B(W)\mathcal S\mathcal B(W^{-1})\mathcal S\mathcal B(W)
 =\begin{pmatrix}0&W^{-1}\\ W&0\end{pmatrix}
\]
with the matrices of Lemma~\ref{lem:marked_paths_for_commuting_involutions}.
Both types of $\mathcal B$ are involutions.
The three lists with the two intervening flips therefore compute an involution, so the path expansion and restored additions work by Lemma~\ref{lem:positive_shorten}.
After a final flip the two actions are $W,W^{-1}$.
Reflect the second halves of the set before and after on the bit-one slice, using the exterior permutations as in Lemma~\ref{lem:positive_row_profile}.
Within the paths each list position already determines the sign of its phase.
The sign on the source converts each addition to an involution, preserving the touched subset.
Different rows commute because the control bits and blocks are disjoint.

We justify the band restriction of Lemma~\ref{lem:phase_lengths} here as well. For $n$ sets use its complement-closed projection $P$ of rank $2^{n-4}$ in the band $J$ of radius $.04\sqrt n$. The central mass estimate in that proof is a count of strings. Let $B_1$ be the product of the first list and $\Omega$ the complete product including the two flips. Since $B_1$ never decreases set weight and $B_1^2=I$, and since $\Omega$ complements the set bits, we have
\[
 P B_1(I-J)B_1P=0,\qquad
 P\Omega B_1 J B_1P=\Omega P .
\]
Thus the insertion of $J$ before the first flip is exact. The subsequent path restrictions use only monotonicity inside each complete list. In particular these assertions remain valid in characteristic two. Count the intermediate labels with the factor of sixteen used there.

We give details for our smaller threshold on $Q$. Put $K:=2^{19}$, $B:=64K$. The level count $i$ of Lemma~\ref{lem:phase_lengths} is at least $78$, since $(Q/14.2)^2>64\cdot4096 B^{77}$. Thus $n=LB^{i-1}$ and all depth-two test sizes exceed $2^{100}$ and are even. For the cube-root estimate the tail for $j>i$ is bounded by
\[
 \sum_{j>i}2^{41+14j}(64j)^{1/3}\exp(-32j/3)<10^{-17},
\]
by a first term below $10^{-18}$ and ratio below $.4$. The tail for the first power is smaller. Thus the marked fractions at the first two internal positions are each below $.000002$, and over the remaining positions the bounds $10^{-10}$ and $.051$ for the two sums still hold. In the boundary counts the increase in both estimates is bounded by $\sum_{j\ge i}100j^2/8^{j-2}<.0001$. Also $2i/\rho<10^{-6}$ and with $C=192/\sqrt B$ the root term $(3/8)C^{i-1}\sqrt L<.001$ since $L<4096B$.
Consequently the auxiliary rise estimates $H_1<.703\rho$, $\sum_{l=2}^i H_l<.106\rho$ hold by that proof. The binary decisions, endpoints and signed identity take fewer than $(14.18+.01)\rho$ bits, using $.809\log(55577\exp(1)/.809)<14.18$.

Keep the same number of sets and replace their size $64$ by $g:=70,219,10$ or $432$. This changes only the product $W$ in each set. The new $\rho$ is multiplied by $\sqrt g/8$. The phase count is at most $g(H_1+1)<.70301g\rho$ in the original units. Dividing by $Q\ge14.2\rho$ gives the displayed bounds. Even for $g=10$ the grouping bits fit, since they number fewer than $2n$ on $gn$ blocks. The position estimate $4\cdot3^i\cdot64n<2^{12}(gn)^2$ holds in all four cases by $n=LB^{i-1}$.

Use $T$ for the complete restricted product before the exterior permutations. For the transfer matrix of Lemma~\ref{lem:internal_states_between_marked_visits} take all paths between consecutive marked visits as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}. The first flip needs no mark, since the band projection there already enforces the stronger deviation bound $.04\sqrt n$. At the second flip the marked size is at most $16\cdot.21\exp(-2\cdot2.7^2)/2.7<.00000058$ in units of one array. Use this as the distinguished position. At the remaining internal positions H\"older's inequality gives
\[
 \sum\sqrt{\mu_j}\le
 (\sum\mu_j^{1/3})^{3/4}(\sum\mu_j)^{1/4}
 \le .051^{3/4}(10^{-10})^{1/4}<.00034 .
\]
Thus the total internal size is below $.00000059$. Apply Lemma~\ref{lem:internal_states_between_marked_visits}. Its $21$ array bits fit the control allowance since the grouping bits are fewer than $\rho^2$. With at most $2^{12}\rho^4$ positions the step bound follows. In every grouped addition the terms are still single transfers or identities. The same partial permutations extend over the pairs using disjoint assigned subarrays. The choices of positions, matrix blocks, termination and signed identity together use fewer than $.01\rho$ bits in the original units, since two position indices and ten further bits suffice and the new $\rho$ is below three times the original one. 

For general involutions use the $2^{16}$ pairs of that proof for Lemma~\ref{lem:mixed_lengths}.
In units of four arrays per pair the sum of square roots of internal touched fractions per sweep is below $.0251$, so the sum of these fractions is at most $.0251^2$.
The global ends touch at most $2.000004$ arrays once and $1.000004$ arrays three times per restored addition, in total over four sweeps.
Adding volumes over the pairs and dividing by $2^{17}$ arrays gives
\[
 \sum\alpha\le 6(4\cdot.0251^2+2.000004/4+3\cdot1.000004/4)<7.6 .
\]
The same position count applies, and the term count before private transitions is the one in Lemma~\ref{lem:mixed_lengths}.
\end{proof}

\begin{lemma}\label{lem:refined_schedules_for_large_block_multipliers}
For the paired multipliers of Lemma~\ref{lem:paired_block_multiplier_schedules} with $Q\ge2^{980}$, one may replace rows $2$ and $4$ as follows, retaining its other bounds.
\[
 \begin{array}{c|cc}
 &Q/\rho&\text{phases per term}\\ \hline
 2&6.380\text{ to }6.381&10.87Q\\
 4&4.541\text{ to }4.543&21.39Q
 \end{array}
\]
The conclusions of Lemmas~\ref{lem:ordered_lift_of_paired_block_multipliers}, \ref{lem:storage_for_paired_multiplier_schedules}, \ref{lem:active_row_fractions_in_batched_updates} and~\ref{lem:padding_one_half_of_a_transfer_row} apply with these replacements.
\end{lemma}
\begin{proof}
Put $K_2:=2^{15}$, $K:=2^{17}$, $B:=64K$. Choose $i$ so that
\[
 4096\le (Q/78.4)^2/(64K_2 B^{i-2})<4096 B .
\]
Take $L$ to be the floor of the middle quantity, $n:=64K_2 LB^{i-2}$ and $r:=\sqrt n$. Thus $i\ge80$ and $78.4\le Q/r\le78.4\sqrt{4097/4096}$. Take $n$ sets of $g:=151$ or $298$ blocks respectively, so $\rho^2:=gn$. This gives the displayed ratios.

Use the three top lists for $W,W^{-1},W$ of Lemma~\ref{lem:paired_block_multiplier_schedules}, where $W$ denotes the multiplier product on a set. Keep the two intervening flips, the complement-closed endpoint restriction of density $1/16$, the band projection before the first flip, the discards and the exterior operations of that proof. In particular the restricted product before the exterior operations is an involution. The set bits form level one and each top list is a depth-one node.

For $2\le j\le i$, group the whole list of each depth-$(j-1)$ node into blocks of $K_2$ instructions for $j=2$, and $K$ thereafter. Write $A$ for the product in a block and introduce one fresh level-$j$ bit per block. Make three passes over the blocks, each using $\mathcal B(A)$ on every block and then flipping all the new bits of this node. The instructions are commuting involutions with disjoint constituent sets within the list. Thus the three passes restore the bits and give the old list product by Lemmas~\ref{lem:marked_paths_for_commuting_involutions} and~\ref{lem:positive_shorten}. Divide each pass before its flip into $64$ equal consecutive pieces, the nodes of depth $j$. In particular the flip is shared across all $64$ pieces. Every depth-$j$ node has length $n/(64K_2 B^{j-2})$ for $j\ge2$ through $i$. Expand the last lists of length $L$ into single nested instructions and then their constituents as in Lemma~\ref{lem:marked_paths_for_commuting_involutions}, treating a set product or its inverse as one basic instruction.

The numbers of nodes are bounded by
\[
 n_j:=3\cdot192^{j-1}\quad(1\le j\le i),\qquad
 n_j:=2^{40+14j}\quad(j>i).
\]
Indeed at $j=i+1+h$, $0\le h\le i$, there are at most $3\cdot192^{i-1}LK^h$ nodes, using $K_2\le K$, $L<4096B$ and $192K<2^{28}$. There are fewer than $2n$ grouping bits by $1+(3/K_2)\sum_{h\ge0}(3/K)^h<2$. There are at most $3^i n$ basic occurrences before path restrictions. Counting both ends at every depth gives fewer than $2^{12}\rho^4$ positions since $2(2i+1)3^i<n$. Flips are deterministic edges.

Use the thresholds of Lemma~\ref{lem:phase_lengths},
\[
 t_0:=.04,\quad t_1:=2.7,\quad t_2:=4,\quad
 t_j:=3.5\sqrt j\ (3\le j\le i),\quad t_j:=4\sqrt j\ (j>i).
\]
Mark both global ends. As in Lemma~\ref{lem:paired_block_multiplier_schedules}, omit the first top flip and mark just before the second when the set weight exceeds $n/2+t_1r$. Take this as the distinguished position. At both ends of each node of depth $j\ge2$ test each inherited bit set of that node and of its parent, with deviation $t_j\sqrt{|S|}$ on a set $S$. These sets are the bits at each level in the corresponding list of nested instructions. For $2\le j\le i$ also test the entire set of level-$j$ bits of the current pass at each of these ends. Mark if any test fails. Keep consecutive ends separate. There are at most $2j$ tests per end.

All depth-two sets have even size above $2^{100}$. By the tail bounds of Lemma~\ref{lem:phase_lengths}, including the factor sixteen, the sum of $\mu_x^b$ over these node ends is bounded by
\[
 2n_2(128\cdot.21\exp(-32)/4)^b+
 \sum_{j\ge3}2n_j(64j\exp(-2t_j^2))^b
 <\begin{cases}10^{-10}&b=1,\\ .00034&b=1/2.\end{cases}
\]
Use ratios $192(4/3)^b\exp(-24.5b)$ through $i$ and $2^{14}(4/3)^b\exp(-32b)$ from $i+1$ onwards. The second flip has marked size at most $16\cdot.21\exp(-2t_1^2)/t_1<.00000058$. This verifies both size hypotheses of Lemma~\ref{lem:internal_states_between_marked_visits}.

Consider a segment with no internal mark and write $H_l$ for its level-$l$ rises. Within any node its inherited bits only rise. For each older level the inherited set shrinks by a factor $64$ from parent to child, since each piece contains one sixty-fourth of the parent's instructions expanded into blocks. The final subdivisions shrink nonempty inherited sets by at least this factor as well, using $L,K_2,K\ge64$. When descending at the two ends of a segment, at most two additional entry rises per level are needed for the expanded instructions meeting these ends, as in Lemma~\ref{lem:marked_paths_for_commuting_involutions}.

For level one the boundary count of Lemma~\ref{lem:phase_lengths} therefore applies. With $T:=t_2+\sum_{j\ge2}8^{1-j}(t_j+t_{j+1})$ it gives
\[
 H_1\le 2+r\max\{4t_0+2t_1,3t_0+T\}<5.62r .
\]
Indeed the first list costs at most $2t_0r$. If the second flip is strictly internal the last two lists cost together at most $2(t_0+t_1)r$. Otherwise in the second list use the lower band bound and the parent test at the last complete depth-two child strictly inside the segment, with cost at most $(t_0+t_2)r$. A remaining boundary chain costs $(T-t_2)r$ by bracketing complete children using the opposite end of their parent and the nearer child test of the parent set. With no such complete depth-two child use two chains, since $T-t_2<t_2$. Read the third list backwards with the upper band bound.

For $2\le l\le i$ there are $9\cdot192^{l-2}$ passes introducing or reusing level-$l$ bits, each on a set of size $R_l^2:=n/(K_2 B^{l-2})$. Within a pass all complete pieces strictly inside the segment together cost at most $2t_l R_l$ rises. Indeed their first and last ends test the same full set, with no intervening flip of that set. This also holds in a pass cut by a segment endpoint. There remain at most two boundary pieces. Descending in them, at depth $j\ge l$ bracket all strictly internal children of a boundary node by the two tests on the parent's inherited level-$l$ set. Its square root size is at most $R_l 8^{l-j-1}$. Hence
\[
 H_l\le 2+R_l(18\cdot192^{l-2}t_l+
 4\sum_{j\ge l}8^{l-j-1}t_{j+1}).
\]
In particular $H_2<.418r$ and $\sum_{l=3}^i H_l<.044r$. To check the numbers, put $c:=192/\sqrt B$, $d:=1/\sqrt B$, $w:=\sqrt{4/3}$. Using $3.5\sqrt j$ for all $j\ge3$, the three bounds after division by $r$, apart from the entry rises, are at most
\[
 \begin{aligned}
 &\max\{5.56,.12+4+(4+t_3)/8+(t_3+t_4)/(64(1-w/8))\}<5.617,\\
 &(72+4t_3/(8-w))/\sqrt{K_2}<.4174,\\
 &(18ct_3/(1-cw)+4dt_3w/((8-w)(1-dw)))/\sqrt{K_2}<.0433 .
 \end{aligned}
\]
The threshold increases and entry terms add less than $.0001$ to each by $2i/r+\sum_{j\ge i}100j^2/8^{j-2}<.0001$, using $c,d<1/8$.

Record stays and rises in two strings, separating level one from all other levels. The first uses at most $K_2(H_2+1)<13700r$ positions. The other uses at most
\[
 3\cdot192^{i-1}L+K(i+\sum_{l=3}^i H_l)<5770r ,
\]
since the root count divided by $r$ is $576\sqrt{L/(64K_2)}c^{i-2}<.001$. Indeed each visited instruction is a root or is reached from a rise or an initially open ancestor, at most one open per level. Pad each string by stays to the floor of its length bound. Given the endpoints the traversal reads from the appropriate string at each visited instruction, so no interleaving information is needed. The binomial bound of Lemma~\ref{lem:mixed_lengths} gives a description length divided by $r$ at most
\[
 5.62\log(13700\exp(1)/5.62)+.462\log(5770\exp(1)/.462)<78.30 .
\]
The two positions and ten further bits for the transfer, termination and signed identity cost below $.01r$ bits since $\rho<18r$, so the total is below $Q$. Each description gives a weighted partial permutation as in Lemma~\ref{lem:marked_paths_for_commuting_involutions}, with all phase signs fixed and at most $g(H_1+1)<5.621gr$ phases, giving the two phase bounds.

Finally apply Lemma~\ref{lem:internal_states_between_marked_visits} as in Lemma~\ref{lem:paired_block_multiplier_schedules}. Its $21$ array bits and $128$ times the position count with one extra position fit the stated reserves. The same descriptions extend over disjoint array copies. The proofs of Lemmas~\ref{lem:ordered_lift_of_paired_block_multipliers}, \ref{lem:storage_for_paired_multiplier_schedules} and~\ref{lem:active_row_fractions_in_batched_updates} use only this transfer representation, its size bounds and the row and control bounds. The symbol calculation of Lemma~\ref{lem:padding_one_half_of_a_transfer_row} uses just products of the set multipliers and their inverses along these paths. This proves the claimed extensions.
\end{proof}

\begin{lemma}\label{lem:short_exact_block_multiplier_schedule}
For an integer $k\ge4.9\cdot10^6$, the paired multipliers of Lemma~\ref{lem:paired_block_multiplier_schedules} admit an exact schedule with $.60k<\rho<.61k$. It has at most $2^{10}\rho^2$ control bits and $2^{22}\rho^4$ steps, with at most $2^{46k}$ terms per active row per step and at most $8k$ phases per term, allowing inverses. Lemma~\ref{lem:padding_one_half_of_a_transfer_row} applies. Besides the $32$ further steps allowed in Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, there are eighteen additions with one side of fraction at most $2^{-40}$. On the remaining steps the sum of $\sqrt\alpha$ is at most $3.005$.
\end{lemma}
\begin{proof}
Use the construction in Lemma~\ref{lem:refined_schedules_for_large_block_multipliers} with $P:=46k$, $K_2:=2^{15}$, $K:=2^{17}$, $B:=64K$. Choose $i\ge2$ so that
\[
 256\le(P/108)^2/(64K_2B^{i-2})<256B .
\]
Take $L$ to be the floor of this quantity, $n:=64K_2LB^{i-2}$, $r:=\sqrt n$ and $g:=2$, so $\rho^2=2n$. Then $108\le P/r\le108\sqrt{257/256}$, giving the stated ratios and $r>2\cdot10^6$. The grouping bits still number fewer than $2n$, and there are at most $2^{12}\rho^4$ positions since $2(2i+1)3^i<n$ by $n\ge64K_2\cdot256 B^{i-2}$. The bound $n_j\le2^{40+14j}$ on the node count holds at all depths. Indeed for $j=i+1+h$ compare $3\cdot192^{i-1}LK^h$ with this bound at $h=i$, using $L<256B$, $192K<2^{28}$ and $K>2^{14}$.

Keep the top band with $t_0:=.04$ and the mark before the second flip with $t_1:=3.74$. To check the band size, the central probability for the even binomial of size $n$ is between $.7978/r$ and $.80/r$ by the Wallis bounds. Within $.04r$ of the center, the ratio to the central mass is at least $1-2(.0401)^2$ by multiplying the successive ratios $(n/2-j+1)/(n/2+j)$ and summing their deficits. Hence the band has mass at least
\[
 2(.04-1/r)\cdot.7978(1-2(.0401)^2)>1/16.
\]
The complement-closed restriction follows. For $a:=3.74$ the one-sided tail in Lemma~\ref{lem:phase_lengths} is at most
\[
 \frac{.80(n+1)}{4n(a-1/r)}
 \exp(-2n(a-1/r)^2/(n+1))<.21\exp(-2a^2)/a .
\]
Indeed the same mass ratio at distance $j$ is at most $\exp(-2j^2/(n+1))$, by $\ln((1-x)/(1+x))\le-2x$, and one bounds the decreasing sum by an integral. Thus the distinguished size including the factor sixteen is below $2^{-40.5}$.

Use $t_2:=4.8$ and $t_j:=6\sqrt j$ at every depth $j\ge3$, with the same tests as in Lemma~\ref{lem:refined_schedules_for_large_block_multipliers}. For $b=1,1/2$ the sum of $\mu_x^b$ over the other internal positions is at most
\[
 1152(128\exp(-2t_2^2))^b+
 \sum_{j\ge3}2^{41+14j}(64j\exp(-72j))^b
 <\begin{cases}2^{-48}&b=1,\\ 2^{-17}&b=1/2.\end{cases}
\]
Here we used the two-sided binomial tail for arbitrary set sizes, at most $2j$ tests per end and the factor sixteen. The series has successive ratios at most $2^{14}(4/3)^b\exp(-72b)$. Thus Lemma~\ref{lem:internal_states_between_marked_visits} applies.

Use the three rise estimates from Lemma~\ref{lem:refined_schedules_for_large_block_multipliers}, with $c:=192/\sqrt B$, $d:=1/\sqrt B$ and $w:=\sqrt{4/3}$. After division by $r$, before the at most $2i/r$ entry rises in total, the upper bounds for level one, level two and all higher levels together are respectively
\[
 \begin{aligned}
 &\max\{7.64,.12+t_2+(t_2+t_3)/8+(t_3+t_4)/(64(1-w/8))\}\le7.64,\\
 &(18t_2+4t_3/(8-w))/\sqrt{K_2}<.511,\\
 &(18ct_3/(1-cw)+4dt_3w/((8-w)(1-dw)))/\sqrt{K_2}<.0742 .
 \end{aligned}
\]
We have $Ki/r<1$ and $2i/r<.0001$, using $r>2\cdot10^6$ for $i=2$ and $r\ge\sqrt{64K_2\cdot256B^{i-2}}$ thereafter. Hence $H_1<7.65r$, $H_2<.512r$ and $\sum_{l\ge3}H_l<.075r$. The two strings of that proof have lengths at most
\[
 K_2(H_2+1)<17000r,\qquad
 3\cdot192^{i-1}L+K(.075r+i)<28270r ,
\]
since $576\sqrt{L/(64K_2)}c^{i-2}\le18432$. Their description length divided by $r$ is below
\[
 7.65\log(17000\exp(1)/7.65)+.59\log(28270\exp(1)/.59)<107 .
\]
Two positions and ten further bits cost below $.01r$, so all descriptions fit $P$ bits. Each path has at most $2(H_1+1)<8k$ phases. No private transitions are needed. Apply the exact procedure of Lemma~\ref{lem:storage_for_paired_multiplier_schedules} on $N=2^{20}$ pairs. In each batch split the three updates involving both $F$ and $U$ into separate additions since neither reads their common destination. As in Lemma~\ref{lem:small_internal_states_for_exact_recovery} this gives three direct additions and nine involving $U$ or $V$ per batch. The latter have one side of size at most $\sigma:=2^{-40}$ by $2^{-40.5}+2^{-48}<\sigma$. Each sweep in Lemma~\ref{lem:internal_states_between_marked_visits} has sum of square roots at most $\eta:=2\sqrt\sigma+2\cdot2^{-17}/(1-1/\sqrt2)$. Thus direct additions and sweeps together have sum at most
\[
 (1+1/\sqrt N)(3+8\eta/\sqrt2)<3.005 .
\]
The coordinate changes are unchanged. The $21$ array bits and at most $128(2^{12}\rho^4+1)+6$ steps fit the stated bounds. The transfer terms are products of the paired symbols and their inverses, so the individual changes of Lemma~\ref{lem:padding_one_half_of_a_transfer_row} apply.
\end{proof}

\begin{lemma}\label{lem:ordered_lift_of_paired_block_multipliers}
For the paired block multipliers in the first assertion of Lemma~\ref{lem:paired_block_multiplier_schedules}, take $\nu$ rows with separate controls. With one additional ordered factor of length $K:=2^{14}\nu$ there is a triangular implementation using the same row sizes, phase counts, term counts, control bits and step bounds. It uses $K':=K+2\nu+1$ physical copies of a schedule of disjoint additions and signed permutations, with
\[
 (K'/K)\sum\sqrt\alpha\le4.45 .
\]
Here the touched fractions are measured on one complete physical copy. The new order is in the ordinary basis and follows all orders used to implement the additions.
\end{lemma}
\begin{proof}
Use $T,F,U,V,D,A,G,N,\sigma,\eta$ from the application of Lemma~\ref{lem:internal_states_between_marked_visits} in Lemma~\ref{lem:paired_block_multiplier_schedules}. For the first $N-1$ pairs in each row use the last pair for storage. In a pair with arrays $x,y$ take two internal arrays $z,w$ from this storage. This fits by $N\sigma<1$. Use the following steps in order, performing the two middle transfers to storage simultaneously.
\[
\begin{aligned}
 &z\gets z+GVy,\qquad x\gets x+Fy+Uz,\qquad
 (z,w)\gets(z-GVy,w+GVx),\\
 &y\gets -y,\qquad y\gets y+Fx+Uw,\qquad
 w\gets w-GVx,\qquad (x,y)\gets(y,x).
\end{aligned}
\]
All storage is restored. The two simultaneous transfers of type $V$ use a single addition as in Lemma~\ref{lem:internal_states_between_marked_visits}. Ignoring dependence on initial storage, the two updates to full arrays before the exchange are $x\gets x+Ty$ and $y\gets-y+Tx$, the latter using the new $x$.

Disregard the added dependence on storage for a moment. Put
\[
 Z:=\begin{pmatrix}I&0\\T&I\end{pmatrix},\qquad
 E:=\operatorname{diag}(I,-I)
\]
and let $C$ exchange the two arrays. Use just two such additions, since
\[
 CZE(CZC)=\operatorname{diag}(T,T)Z
\]
by $T^2=I$. Now apply $T$ exactly to the last pair by the procedure in Lemma~\ref{lem:internal_states_between_marked_visits}, borrowing from a completed pair and restoring it. Give the last pair label $0$ and give the first and second arrays of each other pair labels $1$ and $2$ respectively. Thus on the array index the diagonal action is $T$ and any other contribution strictly increases the label. This includes every dependence on storage. The exterior permutations of Lemma~\ref{lem:paired_block_multiplier_schedules} do not change this index.

Use the same steps simultaneously on the rows. On the diagonal of any earlier orders the row operators act separately, so the total label is between $0$ and $2\nu$, and any change of array indices strictly increases it. The equal-label action is independent on every array tuple and is the required product. The partial permutations in the additions extend over the disjoint addresses as in Lemma~\ref{lem:internal_states_between_marked_visits}. The step count is smaller than the same bound $128(m+1)$ there. The two additions with storage dependence and the exact treatment of the last pair give
\[
 \sum\sqrt\alpha\le
  2\sqrt{(2+\sigma)/2}+2\sqrt{(1+\sigma)/2}
 +\sqrt{1+\sigma}+8\eta/\sqrt2+8.89/\sqrt N .
\]
Multiplication by $K'/K\le1.001$ gives the claimed estimate.

It remains to put the labels on a separate order. Let $P:=(2N)^\nu$ be the number of array tuples. In the $K'$ physical copies group the tuples of each total label into sets of $P$, discarding any incomplete set for that label. There are at least $K'-(2\nu+1)=K$ complete sets. Assign one to each logical index in nondecreasing label order, with a bijection from its $P$ tuples to the assigned set. Use this placement at input and its inverse at output, padding unused addresses with zeros and discarding their outputs. All other coordinates are carried identically. Equal-label contributions restore the tuples and act correctly, and any strict increase between retained addresses goes to a later logical index. This gives the stated ordinary order. The placements and the physical repetitions leave all earlier ordered factors untouched outside the supplied calls, so their triangular diagonals can be taken first.
\end{proof}

\begin{lemma}\label{lem:graded_matching_of_local_marker_words}
In the setting of Lemma~\ref{lem:cell_placements_for_layered_digits} put
\[
 H':=\sum_j\sqrt{D_jr_j},\qquad
 b'_j:=\lceil1.26H'\sqrt{D_j/r_j}\rceil,\quad
 R'_j:=ub'_j,\qquad Y'_m:=\sum_jr_jb'_j.
\]
Use $R'_j$ rows at each slot in layer $j$.
There is a list of $1024(\prod_j D_j)^u$ local paths whose moves admit a matching of more than $.334$ of the local marker words.
Each matched pair uses just one path.
With $R:=R'_1$, the pairs have grades in $\{0,\ldots,R^2\}$ such that any other move of a listed path from a matched source to a matched target goes to a pair of strictly higher grade.
\end{lemma}
\begin{proof}
Write $\theta:=(\prod_j D_j)^{-u}$, $\lambda:=1024$ and $N:=\lambda/\theta$.
Sample $N$ paths with independent uniform row choices.
Use the priority test of Lemma~\ref{lem:terminal_priority}, taking priority to be the chosen row number in the first slot of layer one.
Retain a move if it has strictly smallest priority both at its source and at its target, counting different occurrences separately.
These tests give a matching with unique paths.
Grade a pair by the sum of the row numbers carrying ones in the first slot of layer one of its target.
Any other move at its source increases this sum by strictly more, proving the grade assertion.

Fix a sample index and choose a uniform source admitting that path.
Omit the first slot of layer one for the moment.
At each other slot and layer $i$, abbreviate the alphabet size and row count by $D,n$.
Among the $n-1$ unselected rows let $A,B$ count the zeros and ones respectively, and put
\[
 X_i:=D(1+A)/n,\qquad Y_i:=D(1+B)/n,\qquad
 X:=\prod_i X_i,\qquad Y:=\prod_iY_i,\qquad S:=X+Y .
\]
These pairs are independent since all unselected letters are independent uniform letters.
Their law does not depend on the priority $h$ of the distinguished sample.
A competitor must have priority at most $h$ and be incident to the source or target.
Averaging over the omitted unselected letters, its conditional probability given the path and all the other slots and layers is at most
$\theta S(h+D_1-1)/R$.
Indeed the requirements at the other positions give products $X$ or $Y$ times the corresponding uniform letter probabilities.
In the omitted position agreement at row $h$ is automatic and each earlier row contributes probability $1/D_1$.

Conditioning on all letters the other samples are independent.
By convexity on averaging over the omitted letters, and since every path acts on a fraction $\theta$ of possible sources, the expected matched fraction is at least
\[
 \E[\frac{\lambda}{R}\sum_{h=1}^R
 (1-\theta S(h+D_1-1)/R)_+^{N-1}]
 \ge\E[\frac{1-(1-\theta S)_+^N}{S}]-\frac{\lambda D_1}{R}.
\]
Here $z_+:=\max(z,0)$ and the last step compares the decreasing sum with its integral on $[0,1]$.
As $(1-\theta S)_+^N\le \exp(-\lambda S)\le1/(1+\lambda S)$, the expectation on the right is at least
\[
 \E[\frac1{S+1/\lambda}]
 \ \ge\
 \frac{(\E[(XY)^{-1/2}])^2}
 {\E[1/X]+\E[1/Y]+\lambda^{-1}\E[1/(XY)]}
\]
by Cauchy--Schwarz.

For $U:=X_i,V:=Y_i$ the binomial and multinomial formulas give
\[
 \E[1/U]=\E[1/V]=1-(1-1/D)^n,\qquad
 \E[1/(UV)]\le n/(n+1).
\]
Indeed adding one occurrence of each counted symbol in the corresponding sum gives the probability of seeing zero in $n$ draws, or $n/(n+1)$ times the probability of seeing both symbols in $n+1$ draws.
The denominator in the preceding bound is thus at most $2+1/\lambda$.

We have $\E[(U-V)^2]=2D(n-1)/n^2$.
On $U,V\ge .999$ the function $x^{-1/2}$ has derivative of absolute value below $.501$ between them.
The exceptional event has probability at most $2\exp(-10^{-12}n)$ by the binomial lower tail bound with relative deviation $.001$, since $1\le D\le256$ and $n\ge2^{900}$.
On that event $(U^{-1/2}-V^{-1/2})^2\le n$.
Consequently
\[
 \E[(UV)^{-1/2}]
 =\E[1/U]-\tfrac12\E[(U^{-1/2}-V^{-1/2})^2]
 \ge 1-.2511D/n\ge\exp(-.252 D/n).
\]
Since $\sum_j D_j/b'_j\le 1/1.26$, multiplication gives $\E[(XY)^{-1/2}]\ge\exp(-.2)$.
The expected matched fraction is therefore at least $\exp(-.4)/(2+1/\lambda)-\lambda D_1/R>.334$.
Fix a list attaining that density.
\end{proof}

\begin{lemma}\label{lem:ordered_diagonal_cell_placements}
With an additional ordered index of length $J\ge 2^{16}(R'_1)^2$, Lemma~\ref{lem:cell_placements_for_layered_digits} holds on the ordered diagonal using the rows and widths of Lemma~\ref{lem:graded_matching_of_local_marker_words}, three pieces in place of seven and sparse degree and selection counts enlarged by a factor of $1024$.
The order of any supplied triangular changes precedes the new index.

Consequently one may use the following variants on triangular batches, taking $J$ large enough for every group.
\begin{itemize}
\item In Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals} use $Y'_{32}$ in place of $Y_{32}$ and $2^{38.23}$ in place of $2^{39.70}$, with $2^{36.23}$ sufficient when $e=1$.
\item In Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} use $V':=24^2Y'_7$ in place of $V=24^2Y_7$ for the larger width, and $2^{21.50},2^{18.280}$ in place of $2^{22.97},2^{19.75}$ respectively.
\end{itemize}
The sparse, work and space conclusions, including the form in Lemma~\ref{lem:selection_operators_in_cyclic_phase_lists}, hold with the same bounds apart from this one additional ordered factor.
\end{lemma}
\begin{proof}
Write $R:=R'_1$ and let $M_0>2^{100}$ be the size of the local marker space.
As in Lemma~\ref{lem:ordered_assignments}, use $J$ physical copies of the list and matching of Lemma~\ref{lem:graded_matching_of_local_marker_words}.
In each grade group the pairs into sets of $\lceil M_0/3\rceil$, discarding the last incomplete set.
There are more than
\[
 .334 JM_0/\lceil M_0/3\rceil-(1+R^2)>J
\]
complete sets.
Assign $J$ sets in nondecreasing grade order to the $J$ logical indices.
Split the marker words into three pieces of size at most $\lceil M_0/3\rceil$.
For each piece send the words at every logical index to distinct sources of its assigned set and restore them from the paired targets.
Pad by zeros and project at the two ends.
Use the conditional permutations of Lemma~\ref{lem:cell_placements_for_layered_digits} to carry prescribed cells and digits to their assigned rows and back.
Between placements sum over the sampled list on each physical copy separately by that lemma, using pure rises on inactive slots.
The list is longer than $(\prod_j D_j)^u$ by just the claimed factor.
Every off-pair contribution increases grade, hence strictly increases logical index.
On the diagonal every selected word uses its unique path, giving exactly the prescribed operation after addition of the three pieces.

These placements are separate permutations and restrictions.
The intervening sparse sums are on fixed physical copies, with the same control and frequency conventions as before.
With any supplied triangular changes take their common diagonal first, repeating all other operations identically on their ordered factors.
This leaves the exact intervening sums and proves triangularity with the new index last.
Thus complete group applications may reuse this index in products and sums, with all identities and commutations needed only on the diagonal.
In particular it is external to the complete-copy packings of Lemmas~\ref{lem:shared_computation_of_cyclic_phase_lists} and~\ref{lem:cyclic_phase_sums_at_successive_depths}.
Their assignments, padding, projections and correction pairings outside complete group applications act identically on it.
Original control restrictions still pass through all the placements.

For the numerical comparisons, the formulas of Lemmas~\ref{lem:layered_ternary_digit_and_erasure}, \ref{lem:layer_sizes_for_the_cyclic_phase_digit} and~\ref{lem:graded_matching_of_local_marker_words} give
\[
 Y'_{32}=14525903889776,\qquad Y'_7=1215846,\qquad
 1\le b'_j\le b_j .
\]
For example one can bound each $\sqrt{D_jr_j}$ between consecutive multiples of $10^{-16}$ in both occurrences before taking ceilings.
The inequality also follows from $D_j\ge14$ and $1.26\cdot14/13<1.82$.
The prescribed rows thus still fit since $R'_j\ge u$, and marker and cell counts can only decrease.
For Lemma~\ref{lem:direct_assignment_node_cost} use $\mu':=Y'_{32}(77/(4096\cdot42))^2$ between $1$ and $2^{32}$.
The $1280$ groups and the pairing tree there give charge per application bounded by
\[
 W_*\cdot3\cdot4\sqrt{\mu'}\ Z_t<2^{35.217}Z_t.
\]
The last term count of that proof still lies below $2^{32.11s}$ after multiplication by $1024$, since $s>2^{990}$ and
\[
 23.08+(77/4096)(16\log(1+\sqrt5)+452)<32.09.
\]
This also bounds each selection family as before.
All sparse and scalar step counts suffice with three pieces.
Including the ends of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} and both applications in Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals}, the new coefficient is at most
\[
 2(1+1/128)(4\cdot2^{35.217}+40)<2^{38.23}.
\]
When $e=1$ every phase has order dividing $\ell$ and all correction products $\prod_j \upsilon_j^{-\ell c_j}$ are one.
Omit the correction pairing of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} and its selectors.
Use just one direct application before subtracting the same errors, retaining all original control factors.
Thus the coefficient is at most
$2(1+1/128)(2^{35.217}+40)<2^{36.23}$.
For Lemma~\ref{lem:direct_assignment_depth_cost}, use $V'$ and note that
\[
 10.87+24(14\log6+\log\prod_{j=1}^7D_j)<1698 .
\]
Thus $2^{1800a}$ still bounds the term count including the factor $1024$.
The coefficient in Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} becomes at most
\[
 1.002(3\cdot4\sqrt{V'}+2^{-100})
 \frac{4(1+4/\sqrt{84})}{1-32/84}<2^{21.50}
\]
in general. When $e=1$ omit the single correction pairing as in Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}, giving
$1.002(3\cdot4\sqrt{V'}+2^{-100})<2^{18.280}$.
All unchanged packing and sparse assertions now follow by the same counts, freezing also the physical copy in every intervening sparse call.
\end{proof}

\begin{lemma}\label{lem:coefficient_insertion_in_ordered_traversals}
For a traversal at any step of Lemma~\ref{lem:positive_tree}, separate the coefficient sum from the phase sum as in Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals}.
In both variants of Lemma~\ref{lem:ordered_diagonal_cell_placements}, one application of the phase construction suffices for the Fourier charge of this pairing.
All sparse calls can use the same degree bounds and supports as for the separated calls.
Relative sparse volumes and other work outside the Fourier changes are at most eight times the bounds for a single phase construction, including evaluation of the coefficient sums with each sparse call counted at unit cost per entry.
There is no increase in ordered lengths or occupied bits.
\end{lemma}
\begin{proof}
Write the traversal as $\sum_i A_iT_i$ with $A_i$ on the original controls and $T_i$ a phase product.
Use independent selection bits for this pairing and write $C:=\sum_i A_i a_i$ and $H:=\sum_i b_i T_i$.
In odd characteristic $a_i,b_i$ are the same signed flip and $C\circ H:=(CH+HC)/2$.
In characteristic two use the rise and fall and $C\circ H:=CH-HC$.
Thus $C\circ H$ gives the desired sum by Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}.

In the construction of $H$ mark every sparse sum carrying the original phase control $b_i$.
Every branch of this construction uses exactly one such sum.
Indeed at the initial cyclic depth the direct calculation carries that control in the inherited index of Lemma~\ref{lem:direct_assignment_node_cost} or in Lemma~\ref{lem:direct_assignment_depth_cost}.
In a split only the inherited side carries it.
At the additional leaf pairing of Lemma~\ref{lem:direct_assignment_node_cost} mark the sparse sum on that side.
When a group term itself carries the control, its final local pairing puts the control on the shift side.
In the packed errors only compression carries it, in the central sum of Lemma~\ref{lem:packed_error_cost_per_assignment} or the compression digit sum of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}.
All correction calls use different controls, and assignments and restrictions carry none of the $b_i$.
Each pairing uses both its factors once in either order.
This accounts for every branch, including when $e=1$.

Before implementing the sparse maps, all operations outside the marked sums act identically on the original controls and on these selection bits.
In particular conditional permutations use only phase addresses, and any selectors for inner pairings have their own registers.
Consequently for every branch $P S Q$ with marked sum $S$,
\[
 C\circ(P S Q)=P(C\circ S)Q .
\]
Replace each marked sum by $C\circ S$ directly in the circuit.
This implements the displayed identity by distributivity, without expanding the branches.
For supplied triangular changes take their diagonal first, with identical repetition elsewhere.
The identity holds across the placements in Lemma~\ref{lem:ordered_diagonal_cell_placements} as well, since $C$ does not use the new ordered index.
Thus triangularity is preserved and the required operation holds on the diagonal.
Restrictions of the original controls pass to $C$ on every branch, padding the smaller side once.

Use the two indicated orders of $C,S$ as separate sparse operations, without multiplying their edge lists.
At the location of $S$ one can still evaluate $C$ as in Lemma~\ref{lem:sparse_map_cost_for_full_traversals}, identically on the extra coordinates in whatever basis is in use.
The implementations of $S$ itself stay unchanged.
The four calls, addition and possible prime-field scaling fit the claimed factor on each affected volume.
These operations reuse the sparse reserve and leave all Fourier changes outside the substitution.
\end{proof}

\begin{lemma}\label{lem:short_digit}
At depth one of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}, when $e\ge2$, one may retain the bounds of Lemmas~\ref{lem:selection_operators_in_cyclic_phase_lists} and~\ref{lem:packed_error_cost_per_assignment} and obtain a direct application of Fourier cost at most $2^{33.10} Z_1$ on the order of Lemma~\ref{lem:ordered_diagonal_cell_placements}. Replace the direct width multiplier $\mu'$ there at this depth by
\[
 \mu_1:=1731980169640(\frac{110}{4096\cdot42})^2\in(1,2^{32}).
\]
Use $Z_1$ for the maximum with this replacement.
\end{lemma}
\begin{proof}
The first subdivision is determined by the original list and the multiplicities of its unpadded phases. Thus at depth one there are at most
\[
 2^{17.22s}\binom{\lfloor2.35s\rfloor+s}s<2^{20.17s}
\]
lists by the binomial bound, since $3.35\log3.35-2.35\log2.35<2.95$. Subsequent list counts are unchanged.

In the tensor construction of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit} delete the first two layers and layer $26$, with respective sizes $42,42,12$, and renumber the remaining layers from one through $29$. Keep the formulas there with these new indices, in particular taking one copy for each prefix of the remaining colors. The argument with the first changed letter is identical since there are still two colors in every layer. The rank factors and the direction partition work separately in each layer. The number of direction groups is now $2^{29}$ and each uses at most $931$ coordinates.

With $u:=110s/4096$ use the new rows of Lemma~\ref{lem:graded_matching_of_local_marker_words}. By the products of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit} and the ceiling formulas there and in Lemma~\ref{lem:graded_matching_of_local_marker_words},
\[
 \begin{aligned}
 160&<\log d<161,\qquad \log(d/r')>26.43,\qquad
 E\prod_j D_j<2^{406},\\
 14&\le D_j\le256,\qquad \sum_j b'_j=2268133,\qquad
 \sum_j r_j b'_j=1731980169640 .
 \end{aligned}
\]
For the ceilings one may again enclose each $\sqrt{D_jr_j}$ between consecutive multiples of $10^{-16}$. The density and ordered matching proofs use only these alphabet bounds, $u\ge2^{900}$ and the row formulas. All prescribed binary paths fit as $R'_j\ge u>2^{-392}s$.

For the packing in Lemma~\ref{lem:packed_error_cost_per_assignment}, the two label exponents $29.23,30.98$ decrease to $26.32,28.07$, respectively. We have $26.32+.001<26.43$ and $28.07+.001<(17/16)26.43$. Thus the same geometric sum fits, since each extra mark before the cutoff costs at most twenty bits. The interval estimate still works with $\log d<161$ and $.12\cdot.02\cdot1.12^{160}>1$. All other counts there can only decrease in their bounds, including the degree before selector tests and the repeated changes at the two ends. Keep both packed widths unchanged.

For the direct part take $896$ groups in Lemma~\ref{lem:direct_assignment_node_cost} since $896u\ge24s$. Split the last $384$ leaves of a complete depth-nine tree once more. The subtrees of sixteen leaves still have uniform leaf depth within each subtree. With the full old list retained at each split, the degree exponent divided by $s$, apart from the factor $1024(w+1)^6$, is at most
\[
 20.17+(110/4096)(16\log(1+\sqrt5)+406)<31.81.
\]
Thus $2^{32.11s}$ still bounds degrees and selector sizes. The ordinary size bound in Lemma~\ref{lem:selection_operators_in_cyclic_phase_lists} follows from
$1+187\cdot896u^2\cdot2268133\le2^{40}\kappa^2$.
The cells have width $1731980169640u^2\beta'_1=\mu_1 u_1$ per group. The three pieces on the ordered diagonal now cost in total at most
\[
 (17/16)(128\cdot2^9+768\cdot2^{10})\cdot3\cdot4\sqrt{\mu_1} Z_1
 <2^{33.10} Z_1 .
\]
This uses no extra ordered index.
\end{proof}

\begin{lemma}\label{lem:iterated_star_product}
Let $D,X,Y$ be endomorphisms with $XY=YX$. Write $A\star B:=(AB+BA)/2$ for odd characteristic and $A\star B:=AB-BA$ in characteristic two. On $j$ ordered copies one can compute $(D\star X)\star Y$ on the triangular diagonal by four applications of $D$ and two each of $X,Y$ on $j+1$ copies and at most twenty additional prime-field operations per physical entry.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:two_list_pass}, put
\[
 P(z):=(I+zD)X(I+zD)Y(I+zD)-Y(I-zD)X .
\]
Its constant coefficient vanishes. The coefficient of $z$ is
$DXY+XDY+XYD+YDX$. Its product with $1/4$ in odd characteristic, or with one in characteristic two, is exactly the claimed pairing, since the two minus signs in the commutator expansion are plus signs in characteristic two. Let $z$ shift the copies $0,\ldots,j$ forward by one, killing the last. Append a zero input and read outputs $1,\ldots,j$ with this scaling. Higher powers strictly increase the logical index whenever they survive. The four factors containing $D$ and the final subtraction and scaling give the stated count. Earlier ordered factors can be kept by taking their diagonals first, with identical repetitions across the new copies.
\end{proof}

\begin{lemma}\label{lem:local_marker_alphabets_for_direct_terms}
In positive characteristic the direct calculations of Lemma~\ref{lem:cell_placements_for_layered_digits} admit the following local marker alphabets, keeping the digit, cells per row and label counts of the respective constructions.
\begin{itemize}
\item In the seven layers of Lemma~\ref{lem:layered_ternary_digit_and_erasure} take $D_j:=14,20,26,26,26,26,26$ respectively.
\item In the binary color construction of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}, also with layers deleted and renumbered as in Lemma~\ref{lem:short_digit}, take $D_j:=13$ throughout.
\end{itemize}
Use the row and width formulas of Lemma~\ref{lem:cell_placements_for_layered_digits}, or of Lemma~\ref{lem:graded_matching_of_local_marker_words} on the order of Lemma~\ref{lem:ordered_diagonal_cell_placements}, with these new alphabets. A piece on $u$ slots uses the same four changes and four sparse calls. With $m$ layers and $E_m$ labels per slot the number of selection bits per piece is at most
\[
 1024 M(E_m\prod_j D_j)^u ,
\]
and the sparse degree in either direction is at most this bound times $32\cdot4^{mu}$. There are five further ordinary bits, restored by a complete group application on the diagonal.
\end{lemma}
\begin{proof}
Use a common copy of the degree $32$ extension of the prime field, acting by its multiplication matrices on the five bits. More precisely use its regular representation on $32$ coordinates, extending the matrices to the working field. Thus all these matrices commute and their products and sums obey the field identities. All other operations, including the supplied changes, are repeated independently on these coordinates.

A marker has end states $0,1$ and an intermediate space. For a local label $i$ use the same marker operator in the two factors. It sends state $0$ to a column $x_i$ in the intermediate space, sends that space to state $1$ by a row $y_i$, and kills state $1$. Require
\[
 y_i x_i=1,\qquad y_i x_j=y_j x_i,\qquad
 y_i x_j=0\text{ whenever the two local directions pair nontrivially.}
\]
Use disjoint coordinates for distinct families. A class of mutually orthogonal directions can use one coordinate as before.

For labels carrying two different indices $a,b$ there is a four-coordinate choice with
\[
 y_{a,b} x_{c,d}
 =-\frac{(\lambda_a-\lambda_d)(\lambda_b-\lambda_c)}
 {(\lambda_a-\lambda_b)(\lambda_c-\lambda_d)} .
\]
Here the $\lambda$'s are distinct extension elements within the index set, which has at most $2^{31}$ members. Expansion of the numerator gives four separated products, so these rows and columns exist. The expression is symmetric between the labels, equals one on the diagonal and vanishes if $a=d$ or $b=c$.

For unequal prefixes in a layer, use one single-coordinate class per color for pairs with equal colors. For each unordered pair of distinct colors order the colors once and use the four-coordinate choice with indices the prefixes of those respective colors. If two labels in this family have nonzero product, their colors agree at every common prefix. Thus their directions pair to zero by the local form of Lemma~\ref{lem:layered_ternary_digit_and_erasure} or~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}. This uses $3+3\cdot4$ intermediate coordinates for three colors and $2+4$ for two. For equal prefixes keep the nine classes in the ternary case. In the binary case keep one class for $B_i\to A_i$ and use four coordinates for $A_i\to B_l$ with indices $i,l$. A nonzero product excludes either cross equality, which suffices for orthogonality by the matrix $2I-J$ there. Put zero directions in any single-coordinate class. Including both end states gives $26$ or $13$ states. In the first two ternary layers keep the original $14,20$ states.

For two terms with possibly different path choices, the marker products at a common row are identical in the two orders by symmetry. They vanish together unless the directions at every common row are orthogonal. All other rows are disjoint. Thus the shift and character factors commute across labels at fixed frequency, since the character factor does not read the digit. The extension matrices can be multiplied in any order across all slots and layers. Equal labels give full rises with the identity on the extension coordinates. Hence the original pairing still applies with one selection per index, path and label word. A factor now has at most four marker transitions at either endpoint per selected row. Multiply their coefficients in the extension before representing the result by a single matrix, giving the stated degree. The coefficients are fixed prime-field scalars after this expansion. The path sampling and placement proofs depend only on the row formulas, $u\ge2^{900}$ and the alphabet sizes, all between $13$ and $26$. For the ordered case the tail and reciprocal estimates of Lemma~\ref{lem:graded_matching_of_local_marker_words} use only $1\le D_j\le256$.
\end{proof}

\begin{lemma}\label{lem:sparse_degree_for_ordered_binary_colors}
For the ordered binary color case of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms} with $m=29$ or $32$ and $u\le R'_j\le2^{30}u$, the sparse degree can be bounded by
\[
 2^{16} M(E_m 13^m)^u
\]
before testing selection bits. All other bounds remain unchanged.
\end{lemma}
\begin{proof}
In each slot and layer require each of the thirteen local letters to occur with fraction at most $1.004/13$ in both matched endpoints. The fraction of all marker words failing the condition is below $10^{-6}$ by the binomial tail bound and a union bound over $13mu$ tests, since $u\ge2^{900}$. Restrict both ends of each sparse factor to the wider condition with $1.005$ in place of $1.004$. This does not affect any two-factor product between retained endpoints. Even for different path choices the intermediate word differs from the initial word in at most one row per slot and layer.

Use the independent path samples of Lemma~\ref{lem:graded_matching_of_local_marker_words}. At any one marker word passing the wider test fix a label word, a factor, and an input or output direction for counting. For a given sampled path count the allowed marker transitions at this endpoint before any further tests. This count is at most $4^{mu}$ and has expectation at most $(8.04/13)^{mu}$. Indeed the local operator has at most eight nonzero entries in total, the chosen row is uniform and all row choices of a path are independent. Summing over $1024\cdot13^{mu}$ independent paths gives mean at most $1024\cdot8.04^{mu}$. The probability of exceeding twice this upper bound is at most
\[
 \exp(-(2\ln 2-1)1024(8.04/4)^{mu}),
\]
by dividing each summand by $4^{mu}$ and using $2^x\le1+x$ on the unit interval. There are at most $2^{2^{40}u^2}$ tests, counting marker words, label words with $E_m<2^{297}$ choices per slot, and the two factors and directions. Thus the probability of any failure is less than $10^{-6}$.

Discard all matches on failure. Otherwise discard pairs failing either endpoint test, at a loss of at most $2\cdot10^{-6}$ in matched fraction. The expected fraction still exceeds $.334$, since the lower bound $\exp(-.4)/(2+1/1024)-1024D_1/R'_1$ of Lemma~\ref{lem:graded_matching_of_local_marker_words} exceeds $.3349$. Fix a successful list and proceed with the same placements. Summing the degree bound over indices and label words and multiplying by $32$ for the common extension coordinate proves the claim. All endpoint tests here are on ordinary markers.
\end{proof}

\begin{lemma}\label{lem:mass_of_paired_marker_classes}
Consider marker words on a finite nonempty collection of positions $i$, each with $n_i\ge2^{900}$ rows over an alphabet of $2\le d_i\le256$ letters containing zero and one. Suppose $\sum_i d_i/n_i\le8/9$. A uniform path chooses one row independently at every position, changing each chosen zero to one and requiring all these zeros. Partition the words by their letter counts separately at each position, using disjoint source and target copies of the space. Pair each possible source class with its target class under a path. The sum of the smaller cardinalities of these class pairs exceeds $.5018$ times the number of words.
\end{lemma}
\begin{proof}
Let $\theta:=\prod_i d_i^{-1}$. Choose a uniform path and a uniform word admitting it. Its source and target distributions have densities $X,Y$ relative to the uniform distributions of words on their respective sides. With $n=n_i$, $d=d_i$ and $A,B$ the counts of zeros and ones among the $n-1$ unchosen rows, put $U_i:=d(1+A)/n$, $V_i:=d(1+B)/n$. We have
\[
 X=\prod_i U_i,\qquad Y=\prod_i V_i .
\]
Indeed $\theta X,\theta Y$ are the probabilities of incidence with a uniform path. Counts at one endpoint determine those at the other. Each class pair carries equal probability mass on either side, distributed uniformly there. Thus the required fraction is
\[
 \E[\min(1/X,1/Y)]
 =\E[(XY)^{-1/2}\exp(-|\ln(X/Y)|/2)].
\]

Write $U=U_i,V=V_i$. For $0\le t\le1024$ we claim
\[
 \E[(UV)^{-1/2}\cos(t\ln(U/V))]
 \ge \exp(-.2525(1+4t^2)d/n).
\]
Indeed $\E[1/U]=\E[1/V]=1-(1-1/d)^n$ by the binomial formula and $\E[(U-V)^2]=2d(n-1)/n^2$. The probability of $\min(U,V)<.999$ is at most $2\exp(-10^{-12}n)$ by the binomial lower tail. On the complementary event the difference between $(1/U+1/V)/2$ and the integrand is at most
\[
 \tfrac12(.501^2+t^2/.999^3)(U-V)^2
\]
by the mean value theorem for the inverse square root and logarithm and $1-\cos x\le x^2/2$. On the exceptional event use $2n$. Hence the expectation is at least $1-(.2511+1.004t^2)d/n$, which implies the claim by $\ln(1-x)\ge-x-x^2$ for $0\le x\le1/2$.

The corresponding sine expectations vanish by symmetry. Independence therefore gives the same cosine bound for $X,Y$ with $d/n$ replaced by $8/9$. At all frequencies the absolute expectation is at most one by Cauchy--Schwarz. Use
\[
 e^{-|w|/2}=\frac1\pi\int_0^\infty\frac{\cos(tw)}{t^2+1/4}\,dt ,
\]
by Fourier inversion of the integrable exponential, whose transform follows by integrating on the two half-lines. With $a:=.2525\cdot8/9$, the required fraction is at least
\[
 \frac1\pi\int_0^\infty\frac{e^{-a(1+4t^2)}}{t^2+1/4}\,dt-\frac2{1024\pi}
 =1-\frac2{\sqrt\pi}\int_0^{\sqrt a}e^{-x^2}\,dx-\frac2{1024\pi}.
\]
For the equality both integral expressions before the tail correction equal one at zero and have derivative $-e^{-a}/\sqrt{\pi a}$ for $a>0$ by the Gaussian integral. Using $e^{-x^2}\le1-x^2+x^4/2$ gives the lower bound $1-2\sqrt{a/3.14}(1-a/3+a^2/10)-2/3072>.5018$.
\end{proof}

\begin{lemma}\label{lem:random_path_rounds_on_marker_copies}
In Lemma~\ref{lem:mass_of_paired_marker_classes} put $\theta:=\prod_i d_i^{-1}$ and take $L:=2^{256}$ copies of every marker word. Use $R:=2^{72}$ rounds with $2^{128}/\theta$ independent uniform paths per round. Attach to each occurrence an independent uniform partial permutation on the copies with domain size $2^{80}$. The occurrence acts by the path on markers and by this permutation on copies. There is a matching of expected fraction above $.5015$ with the following property. At its own round each selected edge has a unique occurrence. Any other occurrence between selected endpoints is strictly later than at least one of their matching edges.
\end{lemma}
\begin{proof}
Let $M$ be the number of words. Write $P_{xy}$ for the probability that a uniform path sends word $x$ to $y$, divided by $\theta$. The row and column sums are $X_x,Y_y$ of Lemma~\ref{lem:mass_of_paired_marker_classes}, using zero for infeasible words. Their averages are one. The means of their squares are at most
$\prod_i(1+(d_i-1)/n_i)\le e^{8/9}<3$
by the second moment of a binomial count on all rows. Discard class pairs where either sum exceeds $2^{12}$. This costs less than $6\cdot2^{-24}$ of the smaller cardinalities divided by $M$, using the second moments. Set the omitted rows and columns to zero, now using $X_x,Y_y$ for the new sums.

In each round consider only edges between still available vertices in retained classes, with parallel edges counted. Select all isolated edges and retire every incident vertex permanently, including those of components with collisions. Initially all copies in retained classes are available. This proves the occurrence and ordering assertions, since if an edge had both endpoints still available in its round it either was selected or prevented both endpoints from being selected in that or any subsequent round.

Write $a_x,b_y$ for available fractions of copies. Set $\delta:=2^{-48}$. Compare one round to the deterministic update
\[
 a_x^+=a_x-\delta a_x\sum_y P_{xy}b_y,\qquad
 b_y^+=b_y-\delta b_y\sum_x P_{xy}a_x .
\]
This update preserves the unit cube and is nonexpanding for the sum of absolute differences divided by $M$ over both sides. Indeed every column of its derivative has nonnegative diagonal entry and absolute column sum one.

Condition on all previous rounds. At $x$ count all incident available edges in the current round, divided by $L$. Its mean is the subtracted term since the domain fraction is $\delta/2^{128}$. Its variance is at most $\delta^2 X_x/2^{128}$, since occurrences are independent and each contributes a number between zero and $\delta/2^{128}$. The analogous statement holds at $y$. Thus the expected discrepancy from both mean counts in the stated norm is at most $2\delta 2^{-64}$ by Cauchy--Schwarz. A single vertex at $x$ has independent incidence indicators across occurrences and expected degree at most $\delta X_x$. Thus the expected sum of $d(d-1)$ over both sides for vertex degrees $d$, divided by $ML$, is at most $6\delta^2$. This bounds both the expected discrepancy when replacing counts by retirements and the expected fraction of nonisolated edges, since each such edge has an endpoint of degree at least two.

By the triangle inequality and nonexpansion, the expected selected fraction differs from the deterministic retired fraction on the source side by at most
\[
 R(2\delta 2^{-64}+12\delta^2)<2^{-19}.
\]
In the deterministic process the two fractions stay constant within each class. For one retained pair let $s,t$ be its row and column sums. The remaining fraction $a$ on the smaller side is no larger than that on the other, since equal numbers are retired on each side. Thus $a^+\le a(1-\delta\max(s,t)a)$. Taking reciprocals shows $a\le1/(R\delta\max(s,t))$ at termination. Summing the resulting shortfall as a fraction of $M$ over class pairs costs at most $1/(R\delta)$. Indeed relative to the original path incidence distribution this sum is at most
\[
 (R\delta)^{-1}\E[\min(1/X,1/Y)^2]
 \le (R\delta)^{-1}\E[1/(XY)]\le (R\delta)^{-1}.
\]
For the last step use independence and $\E[1/(U_i V_i)]\le n_i/(n_i+1)$ from Lemma~\ref{lem:graded_matching_of_local_marker_words}. Subtracting all losses from $.5018$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:two_piece_graded_marker_placements}
In the ordered construction of Lemma~\ref{lem:ordered_diagonal_cell_placements} with the alphabets of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms}, take $J\ge2^{2^{74}}$ and $u\ge2^{900}$. In Lemma~\ref{lem:graded_matching_of_local_marker_words} replace $1.26$ by $1.125$ in the row formula, retaining the notation $H',b'_j,R'_j,Y'_m$. Two pieces suffice, each with four changes of width $Y'_m u^2\beta$. In the selection and degree bounds of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms} replace $1024$ by $2^{200}$. For $m=29,32$ with $R'_j\le2^{30}u$ one may instead use the degree bound
\[
 2^{206} M(E_m13^m)^u .
\]
Fewer than $2^{73}$ additional ordinary bits per group suffice beyond the five extension bits. All the new ordinary factors are restored on the diagonal.
\end{lemma}
\begin{proof}
Use one position for each layer and slot. The sum of $d_i/n_i$ in Lemma~\ref{lem:mass_of_paired_marker_classes} is $\sum_jD_j/b'_j\le8/9$ by the row formula. Apply Lemma~\ref{lem:random_path_rounds_on_marker_copies}. In the binary case with the stated row bound apply also the tests of Lemma~\ref{lem:sparse_degree_for_ordered_binary_colors}. Its proof uses just the independent paths for the sparse count, here with $2^{200}$ in place of $1024$. This increases the mean bound proportionally and decreases the failure bound. Counting on ordinary markers before imposing the partial permutations bounds the degree at every copy, since each occurrence gives at most one copy in either direction. Discard the matching on failure and discard pairs failing the two endpoint tests as there. Thus the expected fraction still exceeds $.5014$, and we can fix an outcome achieving this fraction. The twofold allowance in that proof and the extension factor $32$ give the displayed degree bound. Without these tests fix an outcome as in Lemma~\ref{lem:random_path_rounds_on_marker_copies}.

Add an ordinary coordinate $0\le w<2^{R+20}$. On an occurrence of round $k$, increase it by $g_k:=2^R-2^{R-k}$, omitting overflows. Repeat each matched pair at every starting value where its shift fits, losing at most $2^{-20}$ of the space. A pair of round $i$ from $w$ to $w'$ has grade $2w+g_i=2w'-g_i$. For any other occurrence from a matched source of round $i$ to a matched target of round $j$, Lemma~\ref{lem:random_path_rounds_on_marker_copies} gives $k>\min(i,j)$. Thus the target grade minus the source grade is
\[
 2g_k-g_i-g_j=2^{R-i}+2^{R-j}-2^{R-k+1}>0 .
\]
An occurrence of the selected edge itself sends the given $w$ to its paired $w'$.

Let $P>2^{100}$ denote the marker space size including copies and this coordinate, which together use $256+R+20<2^{73}$ bits. On $J$ physical copies form sets of $\lceil P/2\rceil$ pairs in each grade. There are more than
\[
 .501JP/\lceil P/2\rceil-2^{R+21}>J
\]
complete sets. Assign one set per logical index in nondecreasing grade order, and split the space into two pieces. Place and restore each piece separately as in Lemma~\ref{lem:ordered_diagonal_cell_placements}, carrying the prescribed rows by the same conditional permutations. Include the occurrence in the selection key and put its partial permutation and shift only on the shift side. The character side acts identically on both extra factors, so the commutations of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms} are preserved. The occurrence count is $2^{200}(\prod_jD_j)^u$, giving the stated selection and general degree bounds. After taking any earlier diagonals, only paired moves survive on the new diagonal. Adding the two pieces gives the desired operation there.
\end{proof}

\begin{lemma}\label{lem:parameters_for_ordered_cyclic_phase_lists}
Use the cyclic phase setting of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} with the following parameters,
\[
 k\ge2^{1001},\quad s:=2^{410}\lceil\frac{k}{14.05\cdot2^{410}}\rceil,\quad
 \kappa:=21s,\quad w:=24s,\quad\Lambda:=24,\quad\varpi^2\le s .
\]
Keep the definitions of $\beta'_t,u_t$ and $Z_t$, using the direct width of Lemma~\ref{lem:direct_cost_with_an_attached_correction} instead of that in Lemma~\ref{lem:direct_assignment_node_cost}. Allow $2^{14.61s}$ initial lists of at most $12s$ phases each. At every depth one can use lists of at most $12s$ phases with at most $2^{Ls}$ lists, where $L:=14.61$ at depth zero and $L:=19.70$ subsequently. The subdivision uses one child list at depth zero and two thereafter, omitting trivial corrections. The direct expression per list uses at most $15s$ slots and $2^{8.087s}$ monomial indices. In the error description of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} the bounds on labels per list become $2^{7.135s}$ in total and $2^{5.542s+20h}$ for fixed $h<s/16$.
\end{lemma}
\begin{proof}
We have $14.049s\le k\le14.05s$. Use $12s$ columns in Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}, padding by identities to this length. The telescoping argument is an induction on the remaining column count. All blocks therefore fit the first $15s$ slots. Retain $w$ slots, with the rest unused, for Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases}. The monomial bound follows from $\binom{13s}s<2^{5.087s}$. In the last generating function of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} put $12s$ for the column count. For all $h$ use $(z,y,c_i)=(.022,.035,3i)$, and for $h<s/16$ use $(.0425,2^{-20},3i-2)$. The logarithm of the parenthesis times $12$, minus $\log z$ and in the first case also minus $(\log y)/16$, is respectively below $7.1347$ and $5.5412$. The prefactors including summation over $h$ cost less than $.0001s$ bits.

Use the same correction rule as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. In particular discard the padded identity corrections. For each of the at most $s$ occurrences divide the multiplicities into $24$ parts by the order reduction of Lemma~\ref{lem:positive_row_lists}. At depth zero join consecutive pairs to give $12$ phases per occurrence on $L_1^2$. The resulting list is determined by the multiplicities on the original phases in at most $\binom{13s}s$ ways. At later depths use all $24$ subdivisions in parallel on the two factors, splitting the occurrences into two lists. The forest and the subdivision order are as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. We balance also the original phase indices.

At the first split keep one distinguished position for each of the $12s$ original phases, just before the sequence of roots belonging to it in depth-first order. In later splits keep such positions just for the available phase indices in the part being split. Include positions even for available indices with no vertices. Just before each split there are at most $s$ new leaves, at most $1.0001s$ older vertices, and at most $12s$ distinguished positions. This holds at the first split by the occurrence bound. Divide this ordered sequence into consecutive blocks of length $\lfloor10^{-6}s\rfloor$ except possibly at the end. There are fewer than $2^{25}$ blocks. Give each block a fraction in $[0,1]$, requiring the weighted counts of new leaves, older vertices and distinguished positions each to be half their total. Taking all fractions equal to $1/2$ works. We may assume at most three fractions are strictly between zero and one. Otherwise vary these fractions along a nonzero dependence of their three-component count vectors to reach another endpoint.

Assign the whole blocks as indicated by the integral choices. Split each remaining block into a prefix and suffix so that the first part receives exactly half the total leaves rounded down. This is possible since the required residual leaf count is between zero and the number in these blocks. Thus each part has at most $s/2$ leaves. For each of the other two counts the discrepancy from half is at most $3\cdot10^{-6}s$. Restore the ancestors of retained leaves and their original phase indices, pruning all other vertices. Each interval needs at most $e$ extra ancestors and one extra phase index at its left boundary. The added counts are below $10^{-6}s$ since $e\le(\log s)/2$. Hence each retained forest has at most $.5001s$ internal vertices and $1.0001s$ vertices in total. These bounds prove the induction. Each forest produces at most $12s$ phases. If there were $h$ available phase indices, each part now has at most $h/2+.00001s$. Thus the number available at depth two is at most $6.001s$, and from depth three on at most $3.001s$.

For counting, include the descriptions of the available phase indices. Each split restricts the old ordered set to at most $2^{26}$ intervals, with at most $2^{26}$ singletons added. Over all splits along a branch the endpoints take fewer than $2^{30}e\log s<.0001s$ bits.

At depth one there are at most $2^{5.087s}$ lists per initial list as above. For greater depths give each leaf weight $b$ and each internal vertex weight $a$. At depth two use $a=.06,b=.045$. For each root the sum of weights of all possible trees is at most $v:=a((1-b)^{-12}-1)$, since the children have nondecreasing part labels with at most $12$ choices. At depths three and higher take $b=.048$, $a:=b/((1-b)^{-24}-1)$. Below a root the sum of weights of trees of any fixed remaining depth is then at most $b$ by induction, using $24$ part labels, so the same formula for $v$ applies at the root. Summing a sequence of roots per available original phase bounds the number of forests for each available set by
\[
 a^{-.5001s}b^{-s/2}(1-v)^{-h}<2^{5.044s}
\]
by substitution of the two choices and the respective bounds on $h$. Depth fixes the signs and the forest determines the list with repetitions. Since $14.61+5.087<19.70$, this proves the claim.
\end{proof}

\begin{lemma}\label{lem:packed_binary_and_ternary_digit}
In Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists} use a digit with $n$ successive binary color layers followed by three layers of ternary pairs. At depth zero take $n:=18$ and otherwise take $n:=23$, with binary sizes $(n_j)_{j=1}^n$ respectively
\[
\begin{aligned}
 &(\underbrace{85,\ldots,85}_{7},69,54,43,34,27,22,17,14,11,9,7),\\
 &(\underbrace{95,\ldots,95}_{10},93,74,58,46,37,29,23,18,15,12,9,7,6).
\end{aligned}
\]
The cell counts per row and marker sizes for the direct operation are
\[
 (r_j,D_j)=
 \begin{cases}
 (2n_j2^{j-1},7)&j=1,\\
 (2n_j2^{j-1},11)&j=2,\\
 (2n_j2^{j-1},13)&3\le j\le n,\\
 (6\cdot2^n3^{j-n-1},26)&n<j\le n+3 .
 \end{cases}
\]
Use $E:=36^3\prod_{j\le n}n_j(n_j+2)$ labels per slot as an upper bound. The packed conclusions of Lemma~\ref{lem:packed_error_cost_per_assignment} hold with $27.96$ in place of $32.11$.
\end{lemma}
\begin{proof}
Use the tensor digit and direct markers of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}, with the indicated numbers of binary layers. In particular the forms of Lemmas~\ref{lem:layer_sizes_for_the_cyclic_phase_digit} and~\ref{lem:layered_ternary_digit_and_erasure} are repeated once per prefix of preceding colors in each layer. Only the first changed letter contributes to the alternating pairing, and the digit vectors and nonzero edge differences retain a coordinate $\pm1$. All prefix and binary letter index sets have size below $2^{31}$, as required in Lemma~\ref{lem:local_marker_alphabets_for_direct_terms}. The supported scalar entries number $E$, including the diagonal, so this also bounds the off-diagonal labels with a pure rise added.

The side and rank are $d:=9^3\prod_{j\le n}(2n_j)$ and $r':=4^3\prod_{j\le n}(n_j+1)$. Use the rank factors of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}. For each three-cycle factor $I-\rho$ retain two rows and reconstruct the third as minus their sum. The two resulting matrices have degrees at most two at either endpoint, so the tensor factors have degrees at most $r'$. Direct multiplication gives $100<\log d<160$ and, in the two cases, $\log(d/r')>20.500,25.265$ respectively. In particular
\[
 \log(d/r')>\max(L+5.545,16(L+7.138)/17).
\]
Thus the packing inequality of Lemma~\ref{lem:packed_error_cost_per_assignment} holds using $L+5.542$ and $L+7.135$ in place of $29.23$ and $30.98$. Indeed $4\eta+32<.001s$, the first sum is bounded by a geometric series with ratio at most $2^{-1/2}$ and sum below four times its initial term and $16\mid s$.

For the prescribed operations group by the full color string, in fewer than $2^{32}$ groups. For each fixed string take the indicated binary coordinates at its prefixes as in Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}. In each ternary layer the three letters of a fixed color lie in distinct triples of Lemma~\ref{lem:layered_ternary_digit_and_erasure}, since adding $(1,1)$ changes color. Their vectors extend simultaneously to an integral basis, by completing each primitive vector within its own two coordinates. The form vanishes on their span since the differences have coordinate sum zero modulo three. Thus in this basis all shifts in a group use at most $\sum_{j\le n}n_j+9<2000$ coordinates and all characters use only complementary coordinates. The basis changes are fixed permutations within a group. The width at the packed ends still suffices since $2000R_0w\le 2^{-384}4\kappa^2$ for $R_0:=2^{-392}s$.

Use the $32$ intervals and keys of Lemma~\ref{lem:packed_error_cost_per_assignment}. The interval bound there becomes $n'+a\log d\le6.07s$ for length $n'$ and $a$ marks, by $\log d<160$. With $x=.12,y=.02$ we still have $xy(1+x)^{\log d}>1$ and
\[
 (1+x)^{6.07s}(1+y)^{24s}<2^{1.68s}.
\]
Thus both the cell index count and local digit degree are at most $(w+1)^3 2^{(L+.15+6.07+1.68)s}<2^{27.96s}$. The central degree is at most $2^{(L+7.135+1.12)s}<2^{27.96s}$ by Lemmas~\ref{lem:parameters_for_ordered_cyclic_phase_lists} and~\ref{lem:tagged_marker_paths_for_cyclic_phases}. The middle uses the same blocks of at most thirteen positions. The pairings, binary marker restrictions and other counts of Lemma~\ref{lem:packed_error_cost_per_assignment} are unchanged.
\end{proof}

\begin{lemma}\label{lem:triangular_realization_of_nested_star_products}
Let $g\ge2$ and suppose $Y_0,\ldots,Y_{g-1}$ are endomorphisms with $Y_iY_j=Y_jY_i$ for $|i-j|>1$. Write $A\star B:=(AB+BA)/2$ in odd characteristic and $A\star B:=AB-BA$ in characteristic two. The right-nested $\star$ product is realized on a triangular diagonal with an ordinary order of $g+20$ bits, using $g-1$ additional ordinary bits restored on the diagonal. It takes two applications of each endpoint and four of each internal map, with volume multiplier at most $1+2^{-20}$, and at most twenty additional scalar operations per vertex and physical entry.
\end{lemma}
\begin{proof}
For $0\le i<g-1$ take a separate bit for the edge from $i$ to $i+1$. Put a sign $\operatorname{diag}(1,-1)$ on that bit at its left endpoint and a flip at its right endpoint. With $U_i$ the product of the factors at vertex $i$, set $A_i:=Y_i U_i$. Then nonneighbors commute, and the right-nested commutator in the $A_i$ equals
\[
 2^{g-1}H U_0\cdots U_{g-1}
\]
in odd characteristic, with the power of two replaced by one in characteristic two. Here $H$ denotes the required right-nested $\star$ product. Indeed moving $U_i$ past the suffix of later factors introduces one minus sign in odd characteristic, giving the anticommutator, and in characteristic two the signs disappear. Undo the resulting signed permutation and the scalar at the end.

For a central indeterminate $z$ put $P_{g-1}:=A_{g-1}$ and
\[
 a_j:=2^{g-2-j},\qquad
 P_j:=(I+z^{a_j}A_j)P_{j+1}(I-z^{a_j}A_j)
 \qquad(1\le j\le g-2).
\]
The first possible nonzero degree of $\operatorname{comm}_{A_{j-1}}(P_j)$ is $b_j:=\sum_{i=j}^{g-2}a_i$, with coefficient the right-nested commutator starting at $j-1$. This holds at $j=g-1$ with the empty sum. For the induction use $\operatorname{comm}_{A_{j-1}}(P_{j+1})=0$, giving
\[
 \operatorname{comm}_{A_{j-1}}(P_j)=z^{a_j}\operatorname{comm}_{A_{j-1}}(\operatorname{comm}_{A_j}(P_{j+1}))
 -z^{2a_j}\operatorname{comm}_{A_{j-1}}(A_j P_{j+1} A_j).
\]
Since $b_{j+1}<a_j$, the last term has strictly higher degree than $b_j$. This proves the assertion.

Use $J:=2^{g+20}$ logical copies and $J+b_1$ physical copies. Represent $z$ by the forward shift with zeros at the ends. Append $b_1$ zero inputs and retain the outputs starting at index $b_1$ in zero-based numbering after applying $\operatorname{comm}_{A_0}(P_1)$. Thus the diagonal in this new order is the desired coefficient, and higher terms strictly increase the logical index. Since $b_1\le2^g$, the stated volume multiplier suffices. The two products in the commutator give the indicated application counts, and the shifts, signs, additions and final scaling fit the scalar allowance.
\end{proof}

\begin{lemma}\label{lem:direct_cost_with_an_attached_correction}
In the ordered construction of Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists} with the digit of Lemma~\ref{lem:packed_binary_and_ternary_digit} one direct application per assignment, allowing one attached correction sum at either end of its group path as specified below, at depth $t$ has Fourier cost at most $2^B Z_t$ with the table below. Here $g$ groups each have $u:=qs/4096$ slots, and the direct width multiplier in $Z_t$ is
$\mu_t:=Y'(q/(4096\cdot42))^2\in(1,2^{32})$. The bounds in Lemmas~\ref{lem:direct_assignment_node_cost} and~\ref{lem:selection_operators_in_cyclic_phase_lists} on the direct sparse calls and work hold with $27.96$ in place of $32.11$. Use one ordered factor of $754$ bits for this application, after the group order of Lemma~\ref{lem:two_piece_graded_marker_placements} and the orders used by its corrections. The correction sums are counted separately at two calls each with volume at most $1+2^{-20}$ per call.
\[
 \begin{array}{c|rrrrrr}
 t&m&g&q&Y'&B&L\\\hline
 0&21&360&170.75&3998322394&19.464&14.61\\
 t\ge1&26&732&84&120773911344&21.923&19.70
 \end{array}
\]
\end{lemma}
\begin{proof}
Use $m=n+3$ layers and the list bound of Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists}. In both rows $gu\ge15s$, covering the direct slots. Provide rows for all $24s$ slots for the packed calculation, padding up to $1280$ groups. Use the prescribed paths and two pieces for the packed errors as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. The direct calculation uses a single assignment on the whole space, prescribing on each piece the rows at its corresponding marker image.

With $H':=\sum_j\sqrt{D_jr_j}$ put $b'_j:=\lceil1.125H'\sqrt{D_j/r_j}\rceil$ and $R'_j:=b'_j u$. We have $Y':=\sum_j r_j b'_j$ as tabulated and, in the same order,
\[
 \sum_j b'_j=60325,301694,\qquad
 \log E<205.039,267.192,\qquad
 \log\prod_jD_j<79.576,98.078.
\]
The ceilings can be checked by enclosing both square roots in the formulas between consecutive multiples of $10^{-16}$. In particular $2^{-392}s<u\le R'_j\le2^{30}u$.

Use Lemma~\ref{lem:two_piece_graded_marker_placements}, since $7\le D_j\le26$, $\sum_jD_j/b'_j\le8/9$ and $u\ge2^{900}$. Its degree bound per piece becomes $2^{206}M(E\prod_j D_j)^u$. Indeed in Lemma~\ref{lem:sparse_degree_for_ordered_binary_colors} test each of the $D_j$ letters in layer $j$ with bounds $1.004/D_j$ and $1.005/D_j$. As there, the narrower test loses less than $10^{-6}$ of all words, and one move per position stays within the wider test. A fixed factor at a fixed endpoint has at most $4^{mu}$ transitions for one independent path, with mean at most $(\prod_j(8.04/D_j))^u$ by the eight-entry bound of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms}. Across $2^{200}(\prod_jD_j)^u$ paths the upper mean is therefore $2^{200}8.04^{mu}$. The same tail argument bounds the failure probability at twice this mean by $\exp(-(2\ln2-1)2^{200}(8.04/4)^{mu})$ per test. There are fewer than $2^{2^{40}u^2}$ tests as before since $m\le27$, $E<2^{297}$ and $R'_j\le2^{30}u$. Thus the expected retained matching fraction still exceeds $.5014$ as in Lemma~\ref{lem:two_piece_graded_marker_placements}. The degree allowance follows from $8.04^m<\prod_jD_j$ and the five extension bits.

Put one index $I$ on each list and indexed monomial, including repetitions. Their total number is at most $2^{(L+8.087)s}$. For each group $i$ write $T_{i,I}$ for its prescribed product. At fixed path markers and data frequency, these operators commute across different groups even for different indices, since their slots are disjoint. On each edge of the path of $g$ groups use an independent selection family indexed by $I$. At a group use the sum of its $T_{i,I}$, attaching the incident selectors for $I$, with the complementary choices at the two endpoints of every edge as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. Include the scalar, original controls and inherited selections only at the first group.

For an outgoing correction list in Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists}, attach its selector at the last group and append the child correction sum with complementary selectors as the next vertex. For a second outgoing list put its selector at the first group and prepend its child sum. The children have scalar phases at fixed data frequency on the preceding diagonals. Use mutually disjoint selection families. Each child selection uses one key per distinct correction code as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. The list and indexed monomial determine both correction codes, so each end group can supply its specified selector independently.

The right-nested $\star$ product of the resulting path gives the required sum of corrected products. Indeed a pairing with the appended sum first attaches the correct phase to each last group term. Pairing the groups from right to left enforces equality of the full index on each edge. Finally pairing with the prepended sum attaches the second correction, when present. Each step uses exactly the selector identity of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. Nonneighbors commute, including the two children, so apply Lemma~\ref{lem:triangular_realization_of_nested_star_products} after the earlier diagonals. There are at most $g+2$ vertices, allowing padding of its order to $754$ bits. Its extra bits for signed permutations do not enter the sparse calls.

Here is the implementation of one group sum. Pair a sum on the full indices, carrying all the indicated controls, selectors and scalars, against a sum indexed by the distinct local keys for that group. As in Lemma~\ref{lem:direct_assignment_node_cost} keep the list, block lengths, starting column and use status on its slots in a local key. Give each full index the selector for its key, and each key the complementary selector. The full side is sparse with degree at most $2^{(L+8.087)s}<2^{27.96s}$. The degree and selection bound on the local side follows from Lemma~\ref{lem:direct_assignment_node_cost} and the preceding degree estimate, since
\[
 L+(q/4096)(16\log(1+\sqrt5)+\log E+\log\prod_j D_j)<27.94.
\]
This even allows the composition and use status on sixteen groups. The remaining factor $2^{206}(24s+1)^6$ fits below $2^{.02s}$.

Insert the full side in the local sparse shift sums as in Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals}. Explicitly, each branch uses its local key control once in the shift sum $S$. The full side $C$ acts trivially on the data, cells, markers and all intrinsic controls of that calculation. Every outside factor commutes with $C$, since only $S$ uses the key selectors. Hence replacing $S$ by $C\star S$ works by distributivity. Evaluate the two orders separately without forming products of sparse edge lists. This takes just one group application for the Fourier charge. After the earlier diagonals, the identity holds across both pieces and the order placements. There are at most $4g$ such applications with the volume factor of Lemma~\ref{lem:triangular_realization_of_nested_star_products}, giving
\[
 (1+2^{-20})(4g)\cdot2\cdot4\sqrt{\mu_t}<2^B.
\]

Even providing all rows for $1280$ groups, the ordinary log size including the extension coordinate is at most $2^{73}+6+187\cdot1280u^2\sum_j b'_j\le2^{40}\kappa^2$. The cell allowance of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} still applies by $\mu_t<2^{32}$, including all rows needed for the unused slots at depth zero. The two packed widths are unchanged by Lemma~\ref{lem:packed_binary_and_ternary_digit}. The extension bits and the extra registers in Lemma~\ref{lem:two_piece_graded_marker_placements} are reused. Each complete group operation restores them on its diagonal. Even counting the scalar operations of the pairings and chain, there are fewer than $2^{28}$ pairing, group and placement calls with multiplicities, within the allowances of Lemma~\ref{lem:direct_assignment_node_cost}. The tests in Lemma~\ref{lem:sparse_degree_for_ordered_binary_colors} and all new coefficients are independent of the selections and data. Thus the sparse calls have exactly the form required in Lemma~\ref{lem:selection_operators_in_cyclic_phase_lists}.

At depth zero, where no correction sum is prepended, for the outer insertion of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} make the substitution in the full side at the first group only. Every branch of a group calculation uses its full side once, and every branch of the commutator uses the first group once. All other factors act identically on the insertion registers. Thus the insertion passes through both the local pairing and the chain by distributivity.
\end{proof}

\begin{lemma}\label{lem:cyclic_phase_cost_with_ordered_placements}
In Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} with the ordered placements of Lemma~\ref{lem:two_piece_graded_marker_placements}, one may take $V:=273944448$, with exponent $20.232$ in general and $17.018$ for $e=1$. The insertion of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} is available with the same allowances.
\end{lemma}
\begin{proof}
Use one digit with eight successive layers. In the first five take the binary colors and local matrices of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}, using sizes
\[
 (n_1,\ldots,n_5):=(43,30,24,17,13).
\]
In the last three use the pairs of ternary positions in Lemma~\ref{lem:layered_ternary_digit_and_erasure}. Tensor their scalar matrices and rank factors. In each layer put one copy of the local alternating form at each prefix of the previous colors. As in those lemmas, on a supported off-diagonal transition the first changed layer contributes one and all others contribute zero. In particular each later pair of units or local vectors uses different prefixes. The digit vector and every nonzero transition difference still have a coordinate $\pm1$, so all the single-direction and conjugation identities hold integrally. The cell counts and marker sizes per layer are
\[
 \begin{aligned}
 (r_j)&:=(86,120,192,272,416,192,576,1728),\\
 (D_j)&:=(7,11,13,13,13,26,26,26).
 \end{aligned}
\]
Indeed the cell counts use $2n_j2^{j-1}$ for $j\le5$ and $6\cdot32\cdot3^{j-6}$ thereafter. Use the marker operators of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms}. For the first layer only equal prefixes occur, requiring the two endpoints and $1+4$ intermediate coordinates. In the second layer unequal prefixes require just four more coordinates, one per color assignment to the two prefixes. Where these assignments agree, the alternating pairing is zero at every common prefix. The remaining layers use the stated two-color or three-color construction of that lemma. All prefix and letter indices fit its field extension.

The digit side and rank bound are
\[
 d:=9^3\prod_{j=1}^5(2n_j)=159613908480,\qquad
 r':=4^3\prod_{j=1}^5(n_j+1)=549964800.
\]
Hence $d<2^{38}$ and $\log(d/r')>8.181$, the latter also by raising to power $1000$. Thus the packing sum of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} is below one since $2+6.18+4\eta/a<8.181$ and $8<8.181$. In the two ends use at most $4^{38}$ leaves with multiplicity, since the prescribed digit specifies one direction. The same negligible charge follows from
\[
 (8\cdot4^{38}+10)\sqrt{24}\cdot2^{-196}<2^{-100}.
\]

For $u:=24a$ slots use the following multiples of $u$ for the row counts per slot,
\[
 (b'_j):=(209,221,190,160,130,269,156,90).
\]
We have $\sum_jD_j/b'_j<8/9$, so the two-piece construction in Lemma~\ref{lem:two_piece_graded_marker_placements} applies. Indeed Lemmas~\ref{lem:mass_of_paired_marker_classes} and~\ref{lem:random_path_rounds_on_marker_copies} there require only this sum bound, $2\le D_j\le256$ and at least $2^{900}$ rows at every position. The optional degree tests are unnecessary. The prescribed rows fit in all layers. We have $V=24^2\sum_j r_j b'_j$. Use four changes per piece as in Lemma~\ref{lem:cell_placements_for_layered_digits}. In units of $s Z\sqrt{\beta_0}$ the geometric sum of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} is bounded by
\[
 1.002(8\sqrt V+2^{-100})\frac{4(1+4/\sqrt{84})}{1-32/84}
 <2^{20.232}.
\]
Omitting the fraction gives the exponent $17.018$.

Including inactivity, the direct calculation has at most $36^3\prod_{j=1}^5n_j(n_j+2)<2^{62}$ labels per slot. The sparse degrees and selection counts per piece are below $2^{2640a}$ since
\[
 10.87+24(62+\log\prod_j D_j+16)<2639.
\]
This includes four transitions per marker and leaves room for the factor $32\cdot2^{200}$ in Lemma~\ref{lem:two_piece_graded_marker_placements}. At the packed ends the factor for marked digits and ranks is at most $2^{38(4a+2)}$, and the middle degree is at most $2^{38\cdot13}$. Thus $D:=2^{14}s_e$ still suffices. Even with $4^{38}$ leaves and a constant number of operations per split the bound $2^{100}a^4$ in Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} suffices. The ordinary bits for digits, markers, rounding, the common extension and the auxiliary registers of Lemma~\ref{lem:two_piece_graded_marker_placements} number at most
\[
 2^{73}+6+(1+38+6)u^2\sum_jb'_j<D^{10}
\]
at one depth. The cell bounds follow from $V<2^{31}$. The sparse support and insertion proofs are unchanged since these placements are separate permutations and restrictions, all new coefficients are prime-field scalars independent of the data, and only the shift side of a direct term carries its original control.
\end{proof}

\begin{lemma}\label{lem:ordered_placement_exponent}
With the ordered placements of Lemma~\ref{lem:two_piece_graded_marker_placements} the exponent $20.232$ of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements} may be replaced by $17.85$. Use at most $e$ direct widths between $s^2\beta_0$ and $2^{31}s^2\beta_0$ and the packed widths of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}. The sparse, space and insertion bounds continue to hold, with no further ordered factor.
\end{lemma}
\begin{proof}
Take the common diagonal of all supplied changes first. At fixed data frequency write the corrected sum for list $i$ at depth $t$ as
\[
 H_{t,i}=\sum_I T_{t,i,I} H_{t+1,k(i,I)}-E_{t,i}.
\]
Here $I$ indexes the monomials in Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}, $T$ is the direct operator including its scalar, $k(i,I)$ is the next list code, $E$ is the packed error and $H_{e,*}=1$ with just one terminal code. Reserve disjoint local registers at the different depths. Divide the binary marker words at each into two pieces as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}, permuting each into retained sources for the error calculation and back. For each direct calculation prescribe the corresponding rows on the original words. Thus the identity holds on the whole space and $H_{t,i}$ is scalar there. Take complete copies for the product of the registers, rounding once as in Lemma~\ref{lem:no_pair_loss}.

Let $P_{h,i}$ be the sum of products of direct factors through depths $0,\ldots,h-1$ following the correction codes and ending at code $i$, with the original control on the first factor. Let $E_0$ be the initial error including its controls. By substitution the answer is
\[
 P_{e,*}-E_0-\sum_{h=1}^{e-1}\sum_i P_{h,i}E_{h,i}.
\]
We implement each prefix on the diagonal of the same ordered index $J$ as in Lemma~\ref{lem:two_piece_graded_marker_placements}.

Put $r:=4/\sqrt{84}$, $u_t:=24s_t$ and use the cell counts $r_l$, marker sizes $D_l$ and integers $b'_l$ of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. Take
\[
 R_{t,l}:=\lceil b'_l u_t r^{-t}/(1-r)\rceil
\]
rows per slot in layer $l$ at depth $t$. For a prefix of length $h$ use one group on precisely the first $h$ depths, leaving every later depth fixed. In Lemmas~\ref{lem:mass_of_paired_marker_classes} and~\ref{lem:random_path_rounds_on_marker_copies} use all the layer and slot pairs there as positions. Every row count is at least $2^{900}$ and
\[
 \sum_{t<h,l}u_tD_l/R_{t,l}
 \le \sum_{t<h}(1-r)r^t\sum_lD_l/b'_l\le8/9 .
\]
Thus the two pieces and placements of Lemma~\ref{lem:two_piece_graded_marker_placements} apply without optional degree tests. Use the same placements for all ending codes at this $h$. Carry the prescribed rows by conditional permutations and restore them after the moves. Take a single pairing on the entire tuple of paths and local labels, using the original control, coefficients and the ending code restriction on the shift side. The commutations of Lemma~\ref{lem:local_marker_alphabets_for_direct_terms} apply within depths and the factors from different depths act on disjoint rows. Hence on the $J$ diagonal this gives the required prefix. There are four changes per piece on the direct product of the cell groups, of exponent dividing $\varpi$ and width
\[
 v_h:=\sum_{t<h,l} u_t r_l R_{t,l}\beta_t,\qquad
 s^2\beta_0\le v_h\le (273944448/(1-r)^2+1)s^2\beta_0 .
\]
Indeed $s_t^2\beta_t\le r^{2t}s^2\beta_0$, and the ceilings add at most $24s\sum_l r_l/(1-4/84)<s^2$ in units of $\beta_0$.

Apply the full prefix once. At depth $0<h<e$ compress all its errors together, including the list in the label as in Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}. Put $a:=s_h$ and $\eta:=\lceil.0001a\rceil$. With the digit side $d$ and rank $r'$ of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements} the fraction of digit addresses occupied in the middle, counting every list, label, tag and rank index, is at most
\[
 2^{8.18a+4\eta}\sum_{j=0}^a 2^{8j}(r'/d)^{a+1+j}<2^{-.0005a}.
\]
Indeed $j$ extra marks leave $a+1+j$ compressed digits, $\log(d/r')>8.181$, and the geometric sum after removing $(r'/d)^{a+1}$ is below $32$.

After testing the target and tag, apply $P_{h,i}$ on each assigned address according to the list in its label. All earlier registers are available in full, and depth $h$ remains fixed during this call. Repeat on the assigned addresses alone, using the same selector indexing and restricting the ending code by coefficients. Thus only the displayed fraction of the full prefix cost is incurred. No restricting or testing of $J$ is used outside complete group applications. The packed operations act identically on $J$, so the composite is triangular and we may take its diagonal. At fixed frequency the prefix then commutes with the depth $h$ operations for its list since these do not use the original controls. The target and tag identify the path and source, and the list is retained until expansion. Thus even when original addresses overlap, compression, insertion and expansion give exactly the sum of $P_{h,i}E_{h,i}$ on this diagonal.

In units of $s Z\sqrt{\beta_0}$ both pieces for the packed errors at all depths cost less than $2^{-99}/(1-r)$ by Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. The inserted prefixes cost at most $2e\cdot2^{-.0005s}\cdot8\sqrt{2^{31}}<2^{-100}$ since $e\le\log s$. Including rounding, the total coefficient is at most
\[
 1.002(8\sqrt{273944448/(1-r)^2+1}+2^{-95})<2^{17.85}.
\]
For $e=1$ the bound $2^{17.018}$ of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements} still applies.

Each prefix has degree and selection counts per piece at most $2^{2640\sum_{t<h}s_t}$ by multiplying the bounds of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. The joint path count needs only one factor $2^{200}$. Since $\sum_{t<e}s_t<s_e/3$, these fit $2^D$ with $D:=2^{14}s_e$. Reading a fixed label does not enlarge the support. The prefix carries its original control exactly once on the shift side and the initial error only on compression, so Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} applies. All marker and digit bits including copies fit $2^{74}+2^{10}\sum_{t,l}u_t R_{t,l}<D^{10}$ since $r^{-t}<4^t$. The cells use $v_e<2^{31}s^2\beta_0$ bits before rounding. At most $3e$ direct or packed calculations with fewer than $2^{100}s_e^4$ sparse, permutation and scalar steps each fit the work and space bounds of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}, since $s_e\le s^2$ and the selector families may use disjoint bits.
\end{proof}

\begin{lemma}\label{lem:no_pair_loss}
In the setting of Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists} with Lemmas~\ref{lem:packed_binary_and_ternary_digit} and~\ref{lem:direct_cost_with_an_attached_correction}, use the outer insertion of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} and at most $1300e$ additional ordinary order bits. Put $p_0:=1+2^{-20}$ and $Z_t:=0$ for $t\ge e$. The Fourier cost per entry for one traversal after insertion is at most
\[
 2^{19.465}Z_0+2^{21.924}\sum_{h\ge0}(12p_0)^h(Z_{2h+1}+2Z_{2h+2}).
\]
The remaining widths, ordinary support and occupied bit bounds of Lemmas~\ref{lem:shared_computation_of_cyclic_phase_lists} and~\ref{lem:selection_operators_in_cyclic_phase_lists} hold with $2^{27.96s}$ for each phase sparse degree and selection family, $2^{1.992k}$ for the degree bound and $2^{1.992k-2}$ for the noncell bit bound. The sparse and scalar costs fit the allowances of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals}.
\end{lemma}
\begin{proof}
Fix the data frequency after taking the supplied and group diagonals of Lemma~\ref{lem:direct_cost_with_an_attached_correction}. Combine each odd depth $t$ with depth $t+1$ if present. Include depth zero in the first combination. Take one order per combination, with deeper orders first. Each completed sum on its diagonal will act by the scalar phases with the specified incoming controls, leaving every other register fixed. Include the trivial list for missing corrections, reserving its own code. It fits by the strict counting bounds of Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists}.

We describe the selection convention. A direct block consists of the groups of Lemma~\ref{lem:direct_cost_with_an_attached_correction} matched on the full monomial index along the block, with the coefficient and incoming control at its first group. On each edge use independent complementary selectors as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. Contracting a path by the right-nested $\star$ product sums the products of the entries with matching edge labels. Indeed at each step the two sides share selectors only for their joining edge, and otherwise commute. This also works with any block in reverse order. For sibling direct blocks provide disjoint local spaces of markers, digits and cells, using the same prescribed rows on the two pieces for the direct calculation and the packed errors at each block as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. Use the packed errors separately as specified below.

At odd depth $t$ use one direct block, with incoming controls, and put the left and right child selectors at its two ends. Attach one block of depth $t+1$ to each end, first group nearest the parent. Omit both if absent. Each attached block uses its incoming selector at its first group. To supply its own two children at the outer end, give its last group a single selector indexed by the pair $(l,r)$ of required codes. There are at most
\[
 2^{19.70s}\binom{13s}s+1<2^{24.79s}
\]
such pairs, since the split in Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists} can be fixed as a function of the list and the correction multiplicities alone. Use a fixed representative per list. Append two vertices outwards, taking their completed sums at depth $t+2$ with controls respectively
\[
 C_l:=\sum_{r:(l,r)\ \mathrm{allowed}} b_{l,r}a_r,
 \qquad \bar a_r,
\]
where $b_{l,r}$ complements the pair selector and $a_r,\bar a_r$ use a fresh edge. Omit these vertices if $t+2\ge e$. Thus the inner vertex enforces the pair while passing on $r$ to the outer vertex. The same contraction holds on the left where these vertices occur in reverse order. After taking the earlier diagonals, these two vertices act by their controls times scalar phases. Pairing first on $r$ gives the sum indexed by $(l,r)$, and pairing with the last group enforces the required pair.

For a completed sum with controls $C_l$, use a fresh complementary selector per $l$ and insert the sparse sum $\sum_l C_l c_l$ with these selectors by Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} at the first group of its own block and on its packed compression. The sum has at most $2^{24.79s}$ weighted selection shifts. Inside the completed sum all other factors commute with this insertion, and each term of the contracted path has exactly one incoming control. Thus this substitution is valid by linearity on the recovered diagonal even if a polynomial term before recovery omits or repeats that group. Its added work is sparse only. The insertion is local to that combination and is never propagated into its child calculations.

For depth zero use a block $D$ with the original outer insertion and subtract its packed error separately. This suffices if $e=1$. Otherwise splice $D$ immediately before the first group of the depth-one block $G$, between $G$ and its left attached block if present. For each full index $J$ of $D$ let $i(J)$ denote its required depth-one code. Copy $J$ for each possible left child key $k$ of this code, including the trivial key for errors, with only one key when $e=2$. Along $D$ match this augmented index, whose count is at most
\[
 2^{(14.61+8.087)s}(2^{5.087s}+1)<2^{27.96s}.
\]
Move the left child selector from $G$ to the first group of $D$ using $k$, omitting it at $e=2$. Match $(i(J),k)$ on the edge from the last group of $D$ to the first of $G$. For a full index of $G$ use its incoming code and its specified left key on this edge. Use the trivial key for the packed error of $G$, which will omit its right subtree. Thus each compatible pair of indices occurs exactly once. This extra label affects only the full-index sparse side, leaving all local keys unchanged. Insert the original coefficient sum just as above and pad the original controls once, restricting outputs after the complete path and subtraction.

Here is the implementation including the subtractions. For $e=1$ use the path of Lemma~\ref{lem:direct_cost_with_an_attached_correction}. Otherwise cut the path between $D$ and $G$ in the initial combination, and between two groups of the odd-depth block thereafter. Give each vertex the sign and flip factors $U$ of Lemma~\ref{lem:triangular_realization_of_nested_star_products} on the full path, with a separate bit per edge. On each half number vertices from $1$ at the cut to $m$ at the outer end and put $A_i:=Y_iU_i$ for the vertex operator $Y_i$. Form
\[
 P_m:=A_m,\quad
 P_i:=(I+z^{a_i}A_i)P_{i+1}(I-z^{a_i}A_i),\quad
 a_i:=2^{m-i-1},\quad b_i:=\sum_{i\le h<m}a_h.
\]
Construct the polynomials from the outer ends towards the cut. At the first group of either attached block, say vertex $i$, replace its entire $P_i$ by
\[
 P_i-z^{b_i}c_i E_i U_i\cdots U_m,\qquad
 c_i:=\begin{cases}2^{m-i}&p\ne2,\\1&p=2.\end{cases}
\]
Here $E_i$ is its packed error sum with the incoming selector at compression. Make the same substitution at $G_1$ with the incoming selector for $(i(J),k)$ using the trivial key. Subtract the odd-depth error separately in combinations without $D$.

Take the commutator of the two resulting $P_1$'s. To verify it, for either half let $X$ be any operator from the opposite half, including products and their coefficients. The induction of Lemma~\ref{lem:triangular_realization_of_nested_star_products} with $X$ as test vertex at the cut shows that $\operatorname{comm}_X(P_1)$ has no degrees below $b_1$, and at that degree gives the commutator of $X$ with the corrected nested commutator of the half. Indeed for $i>1$ use $A_{i-1}$ as test vertex for $P_i$. It commutes with every later vertex from $i+1$ onwards and with any error inserted there, since such an error acts only on its own block and incoming edge. At $i=1$ the same holds for $X$. For $1<i<m$, the inequality $2a_i>b_i$ puts the quadratic term above degree $b_i$, and the linear term takes the commutator with $A_i$ as in Lemma~\ref{lem:triangular_realization_of_nested_star_products}. Each displayed subtraction alters just the prescribed coefficient at that step, with $c_i$ accounting for the omitted internal edges. There is no commutation needed between a packed error and the direct groups in its own block.

It follows that coefficients below $b_1$ on either half commute with the entire opposite half, so the first possible degree is the sum of the two $b_1$'s. Its coefficient is the commutator of the two corrected nested commutators, by the same test on each side. Across each cut there is exactly one sign and flip pair. Undoing the product of the $U$ factors in the order of the two halves, each from the cut outwards, and the overall factor $2^{g-1}$ for $g$ vertices in odd characteristic, or one in characteristic two, gives the matching contraction with the stated subtractions. In particular the error at $G_1$ selects the trivial left correction. Shift and retain outputs as in Lemma~\ref{lem:triangular_realization_of_nested_star_products}, since the degree extracted is at most $2^g$.

A path has at most $360+3\cdot732+4=2560$ vertices, and with only two depths at most $360+732$ or $3\cdot732$ vertices. Thus $1300e$ order bits suffice, including $20$ per path. Each group and its possible error occur at most four times with volume multiplier $p_0$. On each side the inner completed vertex occurs four times and the outer one twice. Hence the multiplicity to the next combination is at most $12p_0$. Take the product of the local spaces of cardinality $N$ and use $\lceil\log(4096N)\rceil$ bits, padding a last incomplete copy with zeros. Use complete copies through the calculations and restrict the outputs at the end, so rounding costs at most $1+1/4096$ just once. The Fourier bounds now follow from Lemmas~\ref{lem:direct_cost_with_an_attached_correction}, \ref{lem:packed_error_cost_per_assignment} and~\ref{lem:packed_binary_and_ternary_digit}, since
\[
 (1+1/4096)(2^{19.464}+40)<2^{19.465},\qquad
 (1+1/4096)(2^{21.923}+160p_0)<2^{21.924}.
\]

There are fewer than $\kappa^2$ block occurrences even with repetitions, since $12^{e/2}\le\varpi^2\le s$. Two local spaces at a depth still fit the cell allowance of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}, since $\sum_t u_t\le(25/23)u_0$. All new controls consist of weighted selection shifts on separate registers. The path signs and shifts are also separate. Even allowing the factor eight for insertion at each block, Lemmas~\ref{lem:direct_cost_with_an_attached_correction} and~\ref{lem:packed_binary_and_ternary_digit} give fewer than $2^{240}\kappa^{68}$ sparse calls and other weighted operations, including scalar weight $\sqrt\kappa$. Selections and ordinary bits fit since $27.96s+260+72\log\kappa<1.992k-2$. The support argument of Lemma~\ref{lem:selection_operators_in_cyclic_phase_lists} applies before selection tests.
\end{proof}

\begin{lemma}\label{lem:shared_register_sparse_cost_at_large_widths}
In Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register}, for $k\ge2^{1001}$ and $T:=2^{\lceil1.992k\rceil}$, the cost per entry is at most $k^{6300}\varpi$ on at most $2^{1.997k}$ extra bits.
\end{lemma}
\begin{proof}
First, at unchanged cost in Lemma~\ref{lem:exact_flip_sums_and_sparse_maps}, a flip sum at index $d$ uses at most
$2^{1.0001d}+2^{7\cdot 2^{80}}$ extra bits. Indeed below $2^{80}$ use the original bound and otherwise in the proof of Lemma~\ref{lem:flip_sum_space_and_coordinate_restrictions} take $b:=\lfloor .06 d^{1/3}\rfloor$. Then $b\ge.059d^{1/3}$ and
$d^{1/3}\le p_0=(b^3+5b)/6\le.00004d$.
The common-color bound is unchanged since $ip_0/b\le2i\lfloor d/b\rfloor$. With $w:=\log d$ the next index $j$ satisfies
\[
 (1+j)/(1+d)\le110w2^{-w/3}\le .001\cdot2^{-(w-80)/4}
\]
by $D_0\le p_0\lceil d/32\rceil^{3\lceil d/b\rceil}$ and logarithmic differentiation. Thus $400\log((1+d)/(1+j))>98+7w$. The parent bits $d^2+2^d+d2^{1.00004d}$, the sites at the child using at most $2^{j+4}$ bits and its $2^{1.0001j}$ allowance together fit $2^{1.0001d}$. The fixed additive term passes down once.

Put $a:=512$ and $K:=2^{\lceil(\log T)/a\rceil}$. In the proof of Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts} for the weighted binary shifts take $a$ levels in place of $64$. At depth $j$ the $K^j$ factors each have at most $K^{a-j}$ terms, so the same partitions and selected blocks work. We have at most $10k^{10}K^{a+1}$ site bits at a depth. The flip sums after padding have index at most $d_0:=\lceil\log(4K^{a+1})\rceil$. The per-entry costs still satisfy
\[
 C_a\le2^{2020}k^{411}\varpi,\qquad
 C_j\le2^{20}k^{11}(C_{j+1}+2^{2000}k^{400}\varpi),
\]
since the rounds, assignments and commutators at one depth have unchanged counts and $d_0<3k$. This gives $C_0\le2^{13000}k^{6043}\varpi$ by taking a factor $2^{21}k^{11}$ at each step.

Now use the same $a$ positions in Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register}. The middle sum uses the preceding binary shift bound. Since $T\le(2K)^a\le2^{1024}T$, for $S:=(2K)^a+1$ the fraction $T(1-2/S)^{T-1}/S$ exceeds $2^{-1030}$. Thus $2^{1031}$ assignments of at most $2^{1024}$ words each suffice. Each word has one middle sum and $1024$ directed sums on padded adjacencies of at most $4TK$ bits, also of index at most $d_0$. This gives the stated cost since $2^{16000}k^{6043}<k^{6300}$. The outer sites use at most $1+T(1024K+\log S+k^{10})$ bits. Together with all inner sites, padding and the flip reserve they fit since
\[
 1.0001\cdot1.992\cdot513/512<1.9961,\qquad
 2^{20} k^{10}K^{513}+2^{1.0001d_0}+2^{7\cdot2^{80}}<2^{1.997k}.
\]
\end{proof}

\begin{lemma}\label{lem:ordered_row_separation_with_pencil_coefficients}
Use the parameters of Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists} and $2^{k-2}<\nu\le2^k$ rows. Take $Q:=\lfloor .56s\rfloor$ with row two of Lemma~\ref{lem:term_and_phase_bounds_for_short_schedules} at $P=Q$. In Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals} use $\Lambda=24$ and require $x/\nu\ge\kappa^2\varpi^{20}(1+e)^2$. Use the pencil coefficients of Lemma~\ref{lem:sparse_map_cost_for_full_traversals}, the ordered group placements of Lemma~\ref{lem:two_piece_graded_marker_placements} and the orders of Lemmas~\ref{lem:direct_cost_with_an_attached_correction} and~\ref{lem:no_pair_loss}. Then $s/11.832\le\rho\le s$. The width and sparse work bounds of Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals} hold using $2^{1.992k}$ for the degree and noncell bit bounds and the sparse implementations of Lemmas~\ref{lem:sparse_map_cost_for_full_traversals} and~\ref{lem:shared_register_sparse_cost_at_large_widths} for the coefficients and phases respectively. After the insertion of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} the Fourier charge per traversal is bounded by Lemma~\ref{lem:no_pair_loss}.
\end{lemma}
\begin{proof}
The bounds on $\rho$ follow from $Q\ge.55999s$, $\rho\le.152Q$ and the scale in Lemma~\ref{lem:term_and_phase_bounds_for_short_schedules}, which gives $s/\rho\le113\sqrt{257/256}/(.55999\sqrt{292})<11.832$. Apply Lemma~\ref{lem:grouping_and_rounding_paired_axes} with $j:=\nu\rho^2$. The width comparisons in Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals} use only $e\Lambda^e\le\varpi^7$, $1\le\kappa/\rho<2^{12}$ and $2^{-384}\le\mu\le2^{32}$, all still true. Each active row uses at most $2^Q$ terms with at most $21.39Q\le12s$ phases, so the initial list count is at most $\nu2^Q\le2^{14.61s}$. Separate the phase side with one selector per term. Apply Lemmas~\ref{lem:parameters_for_ordered_cyclic_phase_lists}, \ref{lem:packed_binary_and_ternary_digit} and~\ref{lem:direct_cost_with_an_attached_correction}, using the pairings of Lemma~\ref{lem:no_pair_loss}. Only the initial direct calculation and the corresponding packed errors carry the original control, so Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} gives the claim. Its factor eight on the sparse volumes fits $2^{258}\kappa^{72}$ by the bound before insertion in Lemma~\ref{lem:no_pair_loss}.

The support and degree bounds for the phase side suffice for Lemma~\ref{lem:shared_register_sparse_cost_at_large_widths}, since $2^{40}\kappa^2<k^{10}$ and $27.96s<1.992k$. For the coefficient side take $k':=\lfloor .706k\rfloor$ and repeat Lemma~\ref{lem:sparse_map_cost_for_full_traversals}. The number of terms before expanding row controls is bounded by $3\nu^{1.5}(k+2)^2<\nu^{1.55}$ since $\log\nu>k-2$. With the controls there are at most $\nu^{1.55}2^Q<2^{1.85k}$ terms. The same local support bound there holds since $\rho\le s$ and $\log\nu\le k$. All row, subset, pencil and pairing controls together use at most $2^{12}\nu\rho^2+\nu+\nu^{1.55}+2^{14.61s}<2^{1.992k-1}$ bits, so the occupied bit bound follows from Lemma~\ref{lem:no_pair_loss}.
\end{proof}

\begin{lemma}\label{lem:storage_for_paired_multiplier_schedules}
For the paired block multipliers in Lemma~\ref{lem:paired_block_multiplier_schedules}, the exact schedule there and the ordered schedule of Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers} admit the respective bounds
\[
 \sum\sqrt\alpha\le7.29,\qquad (K'/K)\sum\sqrt\alpha\le4.16
\]
if we count separately at most $32$ further steps, each consisting of one signed partial permutation added between disjoint control sets per row. These further steps have no phases. The same control, phase, term, order and total step bounds suffice.

In Lemma~\ref{lem:positive_tree} all further steps together cost less than $\sqrt x/4$ per entry on the same reserve, and in Lemma~\ref{lem:exact_single_transform_from_triangular_batches} at most $32\nu$ per entry.
\end{lemma}
\begin{proof}
Use $T=F+UGV$, $G=A^{-1}$, $N,\sigma,\eta$ of Lemma~\ref{lem:internal_states_between_marked_visits}. For the exact version take a single array $z$ of internal states with arbitrary initial value $z_0$ for each pair $x,y$ of full arrays. Use the following updates in order.
\[
\begin{aligned}
 &(x,y)\gets(x-Uz,y+Uz),\qquad z\gets z+GVy,\\
 &x\gets x+Fy+Uz,\qquad z\gets z+GV(x-y),\\
 &y\gets y-Fx-Uz,\qquad z\gets z+GV(y-x),\\
 &x\gets x+Fy+Uz,\qquad z\gets z-GVy,\\
 &(x,y)\gets(x-Uz,y+Uz).
\end{aligned}
\]
In the three updates using $F$, the state is respectively $z_0+GVy,z_0+GVx,z_0+GVy$ with the current entries, and it is restored to $z_0$ before the last update. Put $a:=Uz_0$. From the original inputs $x_0,y_0$ the three updates therefore give successively
\[
 x=x_0+Ty_0+Ta,\qquad y=-Tx_0-a,\qquad x=Ty_0+a
\]
by $T^2=I$. The final update followed by a signed exchange gives $Tx_0,Ty_0$.

For either simultaneous correction by $Uz$, change coordinates to $(x+y,y)$, add $Uz$ to the second coordinate and undo the change. For a transfer from a difference first replace one coordinate by that difference, use it as the sole source and undo this change. Count each coordinate change and its inverse separately as in the statement. Thus each application of $U$ alone or $V$ alone touches at most $1+\sigma$ arrays. To add $GV$ of an array to $z$ apply $A$ to $z$, add the $V$ transfer, then apply $G$. The negative transfer works the same way.

Process the first $N-1$ pairs in parallel borrowing from the last pair, then the last pair borrowing from one restored pair as in Lemma~\ref{lem:internal_states_between_marked_visits}. There are four uses of $GV$ per pass, and we allow twelve sweeps. Consequently
\[
 \sum\sqrt\alpha\le(1+N^{-1/2})
 (3\sqrt{(2+\sigma)/2}+6\sqrt{(1+\sigma)/2}
 +12\eta/\sqrt2)<7.29 .
\]
For the ordered version use just the state $z$ instead of $z,w$ in Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers}. Replace the two simultaneous transfers by $z\gets z+GV(x-y)$ with the coordinate change above. Thus $z$ goes from $z_0+GVy$ to $z_0+GVx$. Use it in the update to $y$, then restore it by subtracting $GVx$. The two full updates in that proof are unchanged, including the dependence on initial storage when both original states are set to $z_0$. Hence the same grading and placements work after the coordinate changes have been undone. Keep the original exact procedure on the last pair. This gives
\[
 (K'/K)\sum\sqrt\alpha\le
 1.001(2\sqrt{(2+\sigma)/2}+3\sqrt{(1+\sigma)/2}
 +6\eta/\sqrt2+8.89/\sqrt N)<4.16 .
\]
Each addition other than a coordinate change uses the same transfer blocks on disjoint addresses as before. The changes act only on array indices. With $m$ internal positions there are fewer than $128(m+1)$ steps in either construction, since each sweep has at most $2m$ additions and there are at most twenty-four sweeps and forty other steps.

In the exact recovery use the separate steps directly. For the tree put $D$ equal to its sparse parameter and $P:=2^{9000}D^{1400}\varpi$. Each separate step is a product of $I+T_i$ on $\nu$ rows with $T_i$ a signed partial permutation between disjoint control sets. Assign untouched controls to the source side. Thus the spaces indexed by destination subsets satisfy Lemma~\ref{lem:subset_shears_for_commuting_transfers} with $d=\nu$ and order length one. A pencil uses at most $3\nu^{1.5}(k+2)^2$ partial permutations, each on a single row and two coefficient digits by Lemma~\ref{lem:coefficient_matrices_for_one_prime_power}. They use at most $2^{12}\rho^2+2(k+2)<D^{10}$ bits each, and their count is below $2^{2.75D}$ since $D\ge\lfloor.706k\rfloor$. The fixed scalar maps of side at most $2\nu(k+1)$ also split into at most that many partial permutations by Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}. Lemma~\ref{lem:weighted_local_permutations_and_binary_shifts} gives cost at most $P$ per entry for either call, using the same sparse reserve. Use Lemma~\ref{lem:positive_shear} with $A_0=B=P$, $I_0=P/4096$ and zero remainders, since the individual transfers are signed partial permutations. This costs at most $2^{12}P\sqrt\nu$ per step. Including physical repetitions, the further steps cost below $\sqrt x/4$ since
\[
 1.001\cdot32\cdot2^{12}P<(\log x)^{6500}\le2^{-24}\sqrt{x/\nu}
\]
by the parameter inequalities in Lemma~\ref{lem:positive_tree}, which use only widths and orders. These steps use the same coefficient and batching spaces and act independently on all earlier ordered indices.
\end{proof}

\begin{lemma}\label{lem:active_row_fractions_in_batched_updates}
In the two schedules of Lemma~\ref{lem:storage_for_paired_multiplier_schedules} set aside its further steps. On a part of a step let $d$ count active rows among $\nu$ rows. Call the updates involving $F,U,V$ on the first $N-1$ pairs of that proof the main steps, counting an update involving both $F$ and $U$ only once. The entries in the last three columns are upper bounds. Take the means before multiplying by the physical volume factor $v$.
\[
\begin{array}{c|rrrr}
 &\text{main steps }a&\sum_{\rm main}\E[d]/\nu&
 \sum_{\rm other}\E[\sqrt{d/\nu}]&\text{volume }v\text{ at most}\\\hline
 \text{exact}&9&6.00001&.030&1\\
 \text{ordered}&5&3.50001&.026&1.001
\end{array}
\]
For $k\ge2^{1001}$ and $2^{-32}\le\theta\le 2^{-9}$ one can choose $2^{k-2}<\nu\le2^k$ divisible by $2^{46}$ and an admissible $q=bp^j$ of Lemma~\ref{lem:subset_shears_for_commuting_transfers} with
\[
 .999999\theta\le q/\sqrt\nu\le\theta .
\]
The same $q$ works on every main step with $d$ replaced by $d':=\max(d,q^2)$, without changing the operators. The sum of $\E[d']/\nu$ on these steps is at most $b_0:=6.0001$ or $3.5001$, respectively.
\end{lemma}
\begin{proof}
For the first column of means use $\E[d]=\alpha\nu$ from Lemma~\ref{lem:positive_row_steps}. In the exact schedule there are three steps of fraction at most $1$ and six of fraction at most $(1+\sigma)/2$. In the ordered one these counts are two and three. On the other steps use $\E[\sqrt{d/\nu}]\le\sqrt\alpha$. For the first pairs the exact procedure needs only eight sweeps since each of the four updates by $GV$ uses two. Thus the two bounds follow from
\[
 8\eta/\sqrt2+7.29/\sqrt N<.030,\qquad
 6\eta/\sqrt2+8.89/\sqrt N<.026
\]
including the last pair. The volume bounds are those of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}.

Take the greatest allowed $q\le\theta 2^{k/2}$, and $\nu:=2^{46}\lceil(q/\theta)^2/2^{46}\rceil$. Since successive distinct values have ratio at most two, $q>\theta 2^{k/2}/2$, and the increase in rounding up is below $2^{46}$, giving the stated inequalities since $2^{46}\mid 2^k$. Pad with $d'-d$ zero transfers and assign dimension zero to every subset containing an added index. All transitions, restrictions and commutations are preserved. Here $2^{13}\le q^2\le d'\le\nu$, and the total increase in the means is at most $9\cdot 2^{-18}$.
\end{proof}

\begin{lemma}\label{lem:cost_of_batched_row_updates}
In Lemma~\ref{lem:term_and_phase_bounds_for_short_schedules} take $k\ge2^{1001}$ and common bounds $Z\ge1$, $R\ge2^{200}$. Use the following parameters.
\[
 \begin{array}{c|rr}
 \text{row}&F&C\\\hline
 1&28.26&16.36\\
 2&30.38&17.33\\
 2&27.94&16.07
 \end{array}
\]
Put $\epsilon:=\sqrt{1.42/2^F}$ and $\theta:=\epsilon\sqrt{.501/.668}$. Take $\nu=2^k$ in row one. In row two use $\nu,q$ given by Lemma~\ref{lem:active_row_fractions_in_batched_updates} at $\theta$.
Suppose that for each of the eighteen additions with one small side the hypotheses of Lemma~\ref{lem:staggered_row_transfers} hold with $A=(2^F Z+1)R$, $B=2^{-100}R$. On the remaining additions apart from the further steps assume that Lemma~\ref{lem:positive_shear} applies on each active part with
\[
 A_0=2^F ZR,\qquad A_1=R,\qquad I_0=1.42ZR,\qquad
 I_1=2^{-98}R
\]
and the same scalar bound $B$, also with the zero padding of Lemma~\ref{lem:active_row_fractions_in_batched_updates}. Including an allowance of $R\sqrt\nu$ per entry for further steps and exterior operations, the total per entry is at most $2^C ZR\sqrt\nu$. These estimates apply also on a common triangular diagonal.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:staggered_row_transfers} on all rows for each of the eighteen additions. For the three direct additions on the first $N-1$ pairs in row two, apply Lemma~\ref{lem:subset_shears_for_commuting_transfers} with $h=1$ on each active part, padding to $d':=\max(d,q^2)\le\nu$ as in Lemma~\ref{lem:active_row_fractions_in_batched_updates}. With $A=A_0+A_1$, $I=I_0+I_1$, the cost per entry divided by $\sqrt\nu$ is bounded by
\[
 .668\theta A+40\theta+
 \frac{.501 I+8(B+1)}{.999999\theta}.
\]
Dividing by $ZR$ gives leading term at most $2.00001\sqrt{.668\cdot.501\cdot1.42\cdot2^F}$. Here $2^{-32}<\theta<2^{-9}$, and the coefficients of the remainders are at most $1.1\epsilon$ for $A_1$ and $17/\epsilon$ for each of $I_1,B,1$, absorbing $40\theta$ in the last coefficient.

For every other direct addition and the sweeps apply Lemma~\ref{lem:positive_shear} on the nonempty parts and use $\E[\sqrt{d/\nu}]\le\sqrt\alpha$ as in Lemma~\ref{lem:positive_row_steps}. In row one this covers all direct additions. In row two the sum of square roots for the last pair and sweeps is below $.005$, by $3/\sqrt N+(8+8/\sqrt N)\eta/\sqrt2$ in Lemma~\ref{lem:short_exact_block_multiplier_schedule}. Thus with $j:=0$ or $3$ respectively, the total cost divided by $ZR\sqrt\nu$ is at most
\[
 54\sqrt\sigma 2^F+
 (2.00001j\sqrt{.668\cdot.501}+(3.005-j)1.23)\sqrt{1.42\cdot2^F}+2<2^C .
\]
Indeed $2^{-16}<\epsilon<2^{-12}$ and the charges besides the leading terms and the exterior allowance are bounded by
\[
 54\sqrt\sigma+18\cdot2^{30}(2^{-100}+1/R)
 +3.005(1.1\epsilon+17(2^{-98}+2^{-100}+1/R)/\epsilon)<1 .
\]
The last inequality still holds if these charges are tripled.
\end{proof}

\begin{lemma}\label{lem:signed_cyclic_phase_term_count}
At integer budget $a\ge2^{990}$ use $9a$ columns and $12a$ slots in the cyclic phase construction of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}. One can use at most $2^{12a}$ indexed direct terms per list. With the column phases denoted by $\upsilon_j$, each term needs a correction
$\prod_j\upsilon_j^{-\ell c_j}$ with $\sum_j|c_j|\le a$. There are fewer than $2^{4.690a}$ possible correction vectors. After the corrections, the excess over the phase product has the expansion of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} with $a+1+h$ marked erasures, $0\le h\le a$, and fewer than $2^{5.117a+7h}$ labels per list for each $h$. The lists may use either sign on their first arguments. Each unmarked polynomial acts on at most sixteen positions with a fixed signed column per position.
\end{lemma}
\begin{proof}
Use blocks of $3i+1$ slots at index $i$. Let $b_i$ be the least power of two greater than $i$, and $n_i:=i+b_i\le3i+1$. In odd characteristic take $M_i$ of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} on the first $2i+1$ slots. In characteristic two choose $\epsilon_i\in\{1,-1\}$ with $\epsilon_i b_i=1$ modulo three. Use the sum of all products on $b_i$ of the first $n_i$ slots with the first argument multiplied by $\epsilon_i$. In detail, if $\mathcal R_\pm$ denotes the erasure with the corresponding first argument, use the digit operator $\upsilon_j^{\epsilon_i}(I-\mathcal R_{\epsilon_i})$ on each selected slot by Lemma~\ref{lem:digit_construction_for_cyclic_phases}. Factoring out $\upsilon_j^{\epsilon_i b_i}$ leaves the products of $I-\mathcal R_{\epsilon_i}$. A fixed erasure monomial of degree $j\le i$ has coefficient $\binom{n_i-j}{b_i-j}$ in characteristic two. This equals one at zero and vanishes for $1\le j\le i$, since
\[
 (1+X)^{n_i-j}=(1+X^{b_i})(1+X)^{i-j},\qquad i<b_i .
\]
In both characteristics write $M_i$ for the normalized polynomial after removing the scalar of each monomial. Form $\Delta_i:=M_i-M_{i-1}$ for $i>0$ on the same initial slots, with padding by identities, and $\Delta_0:=M_0$. Even if the signs differ, the terms of degree below $i$ cancel since each constant is one and both lower positive-degree parts vanish separately. Use the product sum through total index $a$ as in Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}. To implement this with digit operators, correct each monomial separately so that its scalar phase per column is exactly $\upsilon_j$. In characteristic two, a contribution using $M_i$ has $c=(\epsilon_i b_i-1)/3$. For $b_i>1$ its absolute value is at most $b_i/2\le i$, and it is specified by the integer $b_i/2$. For $b_i=1$ use the code zero. In odd characteristic use $c$ itself, between zero and $i$. Thus the correction codes number at most
\[
 \binom{10a}a\le(10^{10}/9^9)^a<2^{4.690a}.
\]
The same bound counts index tuples. Even allowing $4\cdot8^i$ monomials per positive index and one for index zero gives the stated direct count.

After factoring out the desired product, use the telescoping expansion of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}. It only uses the absence of erasure terms of degrees $1,\ldots,i$ in the normalized $M_i$, and commutation between different slots. Record the full erasure monomial at the stopping block of index $i$ and mark its first $i+1$ erasures. At preceding indices $i>8$ record the full monomial and mark its first $i$ erasures. Each full record has at most $4\cdot8^i$ choices and any remaining erasures can be treated singly. Leave index zero unexpanded at preceding columns.

At each preceding $1\le i\le8$ mark the first $i$ erasures and the next if present. With just $i$ erasures only $M_{i-1}$ contributes. With an extra mark collect the polynomial on the unmarked positions for each record of the first $i+1$ erasures. In characteristic two record also which of the two polynomials contributes, fixing the sign. In odd characteristic both use the same sign and may be collected together. Thus the counts without and with an extra mark are bounded respectively by
\[
 \begin{aligned}
 B_i&:=\max\{\binom{2i-1}i,\binom{n_{i-1}}i\},\\
 C_i&:=\max\{\binom{2i+1}{i+1},
       \binom{n_{i-1}}{i+1}+\binom{n_i}{i+1}\}.
 \end{aligned}
\]
The remaining block uses at most $3i+1-(i+1)\le16$ slots. Put $z:=.0536$ and $y:=2^{-7}$. For $h$ extra marks the count is at most
\[
 \frac{36a}{1-8z}z^{-a}y^{-h}
 (1+\sum_{i=1}^8 z^i(B_i+yC_i)+\frac{4(8z)^9}{1-8z})^{9a}.
\]
Indeed each factor records a preceding column, with the geometric factor outside for the stopping column. The ninth power of the parenthesis divided by $z$ is below $2^{5.116}$ by substitution and comparison of thousandth powers. This proves the label bound.
\end{proof}

\begin{lemma}\label{lem:ordered_cyclic_prefix_with_mixed_digits}
Use the cyclic setting and the precision hypotheses on $s,\varpi$ of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} with $\Lambda:=27$, $s_t:=3^t s$. At each depth $t<e$ put $u_t:=12s_t$. Use three binary layers of sizes $26,20,16$ and four ternary pair layers as in Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. For the direct terms of Lemma~\ref{lem:signed_cyclic_phase_term_count} joined by their successive correction codes, the sum through any prefix of $h$ depths, $1\le h\le e$, admits the following implementations per complete copy, including the initial weighted control and allowing restriction to a fixed ending code. Assume the list counts are at most $2^{2.345s_t}$ at each depth.
\[
 \begin{array}{c|c|c|c}
 &\text{relative volume}&v_h/(s^2\beta_0)\text{ at most}&
 v_1/(s^2\beta_0)\text{ for }e=1\\\hline
 \text{ordered}&6&206000000&36800000\\
 \text{exact}&14&114200000&20400000
 \end{array}
\]
All widths $v_h$ are at least $s^2\beta_0$. Each piece uses at most $2^{2640\sum_{t<h}s_t}$ indices and sparse degree before selector tests. The ordered implementation uses the same order as Lemma~\ref{lem:two_piece_graded_marker_placements} with the row bounds below.
\end{lemma}
\begin{proof}
Use the tensor construction and marker operators of Lemmas~\ref{lem:cyclic_phase_cost_with_ordered_placements} and~\ref{lem:local_marker_alphabets_for_direct_terms}. The numbers of cells and marker letters are
\[
 (r_j):=(52,80,128,48,144,432,1296),\quad
 (D_j):=(7,11,13,26,26,26,26).
\]
Use all slot and layer pairs of the prefix as positions. At depth $t$ give each slot $N_{t,j}$ rows in layer $j$. As in Lemmas~\ref{lem:ordered_placement_exponent} and~\ref{lem:exact_prefix_of_cyclic_phase_products} the width is $\sum_{t<h,j}u_t r_j N_{t,j}\beta_t$. Here $s_t^2\beta_t\le 3^{-t}s^2\beta_0$ by Lemma~\ref{lem:grouping_and_rounding_paired_axes}, whose proof applies unchanged at $27$ since $27^e\le\varpi^7$.

For ordered placements put $r:=1/\sqrt3$ and take
\[
 b'_j:=(197,199,171,394,228,132,76)_j,\qquad
 N_{t,j}:=\lceil b'_j u_t r^{-t}/(1-r)\rceil .
\]
For $e=1$ take just $b'_j u_0$ rows. We have $\sum_jD_j/b'_j<8/9$ and $\sum_jr_j b'_j=255316$. Hence the sum of $D_j/N_{t,j}$ over positions is at most $8/9$. Use the two pieces of Lemma~\ref{lem:two_piece_graded_marker_placements} as in Lemma~\ref{lem:ordered_placement_exponent}. The general width ratio is at most $144\cdot255316/(1-r)^2+1$, with the last unit covering ceilings since $12\sum_j r_j/(1-3/27)<s$.

For exact placements take
\[
 (b_j):=(b_1,88,83,232,134,77,b_7),\qquad
 \sum_j D_j/b_j=A,\qquad \sum_j 1/b_j=B
\]
for the two rational constants in Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers}. Solving for the two reciprocals gives $42<b_1<43$, $44<b_7<45$ and $\sum_jr_j b_j<141568$. Put $\lambda_t:=(3/7)(4/7)^t$ except for $\lambda_{h-1}:=(4/7)^{h-1}$, so their sum is one. Use $N_{t,j}:=\lceil b_j u_t/\lambda_t\rceil$. This gives a width ratio at most
\[
 144\cdot141568\cdot(7/3)/(1-7/12)+1
\]
and at most $144\cdot141568+1$ at $h=1$. Use all rows for $h=e$, with only the first indicated rows for shorter prefixes, as the last weight only increases when a prefix is shortened.

We detail the rounding in the matching test of Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products}. Put $u:=u_0$. Each row count is above $42u_t$, and the sums $A',B'$ of $D_j/N_{t,j},1/N_{t,j}$ over positions differ from $A,B$ by at most $1/u$, by summing $\sum_{t,j}D_j/(42^2u_t)$. There are fewer than $u^2$ positions since $3^e\le s$. The deviation and normal replacement bounds there use only $D_j/N_{t,j}\le1/u$, $A'<2$ and the same upper bound on the number of positions. For the resulting normal pair use the same two standard normal variables as in Lemma~\ref{lem:gaussian_estimate_for_marker_class_counts}. The coefficients $\sqrt{A'/2}$ and $\sqrt{(A'-2B')/2}$ differ from the old ones by at most $4/u$, and $|\exp(A')-\exp(A)|<6/u$. Thus the smoothed expectation differs by less than $10^{14}/u$ by the first derivative bounds there, using $\E[|v|],\E[|w|]\le1$ and $\sup|\chi'|\le10^6$. This leaves the bound $.16695$ in that proof. The duplicate and overlap estimates of Lemma~\ref{lem:matching_across_eight_marker_layers} still hold by $\sum_i a_i^2\le A'/u$ in its notation. We obtain a matching above one sixth and use six pieces.

For each piece prescribe the rows by the permutations of Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products} and pair the shift and character factors once over the entire prefix. Changing the sign of a first argument multiplies a cross pairing by a sign, so all required vanishing and commutation relations still hold. The prescribed rows use the same $2^{-392}s_t$ initial rows in every layer, independently of the signs. All depths use disjoint registers apart from the data. Put the control and coefficient on the shift side. The relative volume in the table counts Fourier changes. There are four positions per piece. The independent marker assignments, including the physical copies and grade coordinate in the ordered case, select whole fibers of all prefix cells. The earlier ordered factors remain intact. Hence Lemma~\ref{lem:paired_shift_and_character_endpoints} gives the entries $2\cdot2+2$ and $2\cdot6+2$. Each depth has fewer than $2^{15s_t}$ choices of list and direct term, and the digit side is below $2^{29}$, giving at most $2^{58}$ edge labels per slot. Including the path bound $2^{200}\prod_jD_j^{\sum_{t<h}u_t}$, five extension bits and $4^7$ possible marker moves per slot gives the asserted degree and index bound. All row counts are below $2^{16}s\cdot6^e$, since the growth per depth is at most $3\sqrt3$ or $21/4$ before taking ceilings.
\end{proof}

\begin{lemma}\label{lem:cyclic_phase_cost_with_mixed_prefixes}
In Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} take $\Lambda:=27$, $s_t:=3^ts$ and allow $2^{2.345s}$ lists of at most $9s$ phases each. With $D:=2^{14}s_e$ the same sparse degree, work and space bounds hold. Allow the ordered placements of Lemma~\ref{lem:two_piece_graded_marker_placements} for triangular children, or exact placements for exact children. The Fourier cost per entry is at most $2^F sZ\sqrt{\beta_0}$ with
\[
 \begin{array}{c|cc}
 &\text{general}&e=1\\\hline
 \text{ordered}&16.41&15.58\\
 \text{exact}&17.21&16.74
 \end{array}
\]
for $F$ in the respective entries. Use the widths of Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits} and packed widths between $2^{-392}s_t^2\beta_t$ and $2^{31}s_t^2\beta_t$, reusing the same placement order throughout in the ordered case.
\end{lemma}
\begin{proof}
At depth $t$ put $a:=s_t$ and pad the lists to $9a$ phases with identities. Use Lemma~\ref{lem:signed_cyclic_phase_term_count} with the digit of Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits}. Each correction uses at most $a$ occurrences. Lower their orders, negating or retaining the first argument according to the sign of $c_j$ as in Lemma~\ref{lem:positive_row_lists}. Split each occurrence into $27$ phases at the next depth. The new length is at most $27a=9s_{t+1}$ and the old list together with the correction vector takes fewer than
\[
 2^{(2.345+4.690)a}=2^{2.345s_{t+1}}
\]
possibilities. At the last depth every correction is one.

Use the tensor of the three binary layers and four ternary pairs as in Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. Its side $d$ and rank bound $r'$ satisfy
\[
 d:=52\cdot40\cdot32\cdot9^4<2^{29},\qquad
 r':=27\cdot21\cdot17\cdot4^4,\qquad
 (d/r')^{1000}>2^{7467}.
\]
Apply Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases} at $a$, keeping all $24a$ binary marker slots. Use only the first $12a$ slots for direct calculations and move the unused markers in the digit sum on the packed ends. Thus only the retention and uniqueness assertions of Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases} are needed. The last $12a$ slots require no digit operations or cells. The first $12a$ slots supply at least $24R_0a$ cells for padding the packed changes. Keep $R_0:=2^{-392}a$ rows per slot for the prescribed path and $\eta:=\lceil.0001a\rceil$. As in Lemma~\ref{lem:ordered_placement_exponent} use two pieces of the binary words, permuting each to retained sources for the errors and prescribing the corresponding rows in the direct calculation on the original words. Inside the packed calculation include the signs of all prescribed columns in the label. For a marked or unmarked erasure these specify precisely the conjugation used to form it. The occupied fraction of the digit register in the middle is bounded by
\[
 2^{(2.345+5.117)a+4\eta}\sum_{h=0}^a
   2^{7h}(r'/d)^{a+1+h}<2^{-.001a}.
\]
Indeed the geometric sum after removing the first rank power is below four. This includes every list, label and path tag, with the entire marker space still available.

Use the compression, target and tag tests, middle and expansion of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}. In each interval key for a marked digit use its signed column. Marker collisions still annihilate both orders and all prescribed shifts are independent of the actual digits. At the ends use at most $4^{29}$ leaves with repetitions by splitting on the prescribed digit. In the middle the unmarked scalar matrices act on blocks of at most sixteen digits, so their degrees are at most $d^{16}$. All gates involving the signs in the lists are implemented by the same character and translation rules. Thus the two ends and middle together cost at most
\[
 (8\cdot4^{29}+10)Z\sqrt{24R_0 a\beta_t}
 <2^{-100}aZ\sqrt{\beta_t}
\]
per piece. The assignments and their inverses are separate permutations. On each binary piece use the restriction to that piece on both ends. In the direct sum the prescribed rows on the original word depend only on its assigned source, so the direct and packed calculations refer to exactly the same cells. On the resulting full register the excess is the difference of the corrected direct polynomial and the required phase.

Use disjoint local spaces at different depths. Take the prefix sums $P_{h,i}$ of Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits} ending at code $i$, including the initial controls. As in Lemma~\ref{lem:exact_cyclic_phase_cost_exponents}, if $E_{h,i}$ is the packed error for list $i$ at depth $h$, and $E_0$ the initial error including controls, successive substitution gives
\[
 P_{e,*}-E_0-\sum_{h=1}^{e-1}\sum_i P_{h,i}E_{h,i}.
\]
Use one complete prefix at $e$. For $0<h<e$ insert the prefix at the middle of the error calculation after testing the assigned target and tag. The label specifies $i$ and remains fixed. Run on just these assigned addresses, using the same selectors with other ending codes masked. The earlier depth registers and the data are present in full. At fixed frequency, after taking the supplied diagonals and then the common placement diagonal when needed, the prefix commutes with the current list operations. Hence expansion gives exactly the displayed contribution. All operations outside complete prefix applications act identically on the placement order.

Use complete copies for the product of local registers and round once as in Lemma~\ref{lem:no_pair_loss}. Since $s_t\sqrt{\beta_t}\le3^{-t/2}s\sqrt{\beta_0}$, the packed and inserted costs in units of $sZ\sqrt{\beta_0}$ before rounding total less than
\[
 2^{-99}/(1-1/\sqrt3)+2e\cdot 2^{-.001s}\cdot24\sqrt{2^{31}}<2^{-95}.
\]
Apply the relative volumes and widths in the table of Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits} to the full prefix and allow the factor $1.002$ including rounding. This gives the four stated exponents.

Each prefix uses fewer than $2^{2640s_e/2}$ indices per piece by the geometric sum. For a packed end, even allowing $2^{(2.345+5.117+7+24)a+\eta}(a+1)$ list, label and path choices and $d^{2(2a+1)}$ digit and rank choices gives fewer than $2^D$ indices and transitions before selector tests. All marker and digit bits fit $D^{10}$ by the row counts in Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits}, using $6^e\le 9^e$ and the per-row bound there from the seven layers. In the exact calculation the longest prefix supplies all rows for every shorter one. The cells therefore fit $2^{31}s^2\beta_0$ before rounding in either case. The work and family counts of Lemma~\ref{lem:exact_cyclic_phase_cost_exponents} still apply since each of at most $3e$ calculations has fewer than $2^{100}s_e^4$ sparse or scalar steps and families, including the $4^{29}$ leaves with repetitions. Since $s_e\le s^2$, these and even disjoint selector families fit the stated bounds.
\end{proof}

\begin{lemma}\label{lem:internal_size_of_the_ordered_multiplier_schedule}
For $Q\ge2^{980}$ the ordered schedule of row two of Lemma~\ref{lem:refined_schedules_for_large_block_multipliers} also allows
\[
 14.39\le Q/\rho\le 14.40,\qquad \sigma:=2^{-40}
\]
with the same term, control and step bounds and at most $3.8Q$ phases per term. Here $\sigma$ bounds total internal size in units of one array. The sum of square roots of the internal fractions outside the second top flip is below $2^{-15}$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:refined_schedules_for_large_block_multipliers} use $102.8$ in place of $78.4$, $g:=51$, $t_1:=3.74$, $t_2:=4.49$ and $t_j:=4\sqrt j$ at every depth $j\ge3$. The same scale choice gives $i\ge80$ and
$102.8\le Q/r\le102.8\sqrt{4097/4096}$, proving the ratios since $\rho=\sqrt{51}r$.
The top band is unchanged. The integral tail bound in Lemma~\ref{lem:phase_lengths} still gives $.21\exp(-2a^2)/a$ on the even sets of size above $2^{100}$ at $a=t_1,t_2$. Thus the distinguished fraction is at most $16\cdot.21\exp(-2t_1^2)/t_1<2^{-40.5}$. The other internal fractions have sum of $b$-th powers at most
\[
 1152(128\cdot.21\exp(-2t_2^2)/t_2)^b+
 \sum_{j\ge3}2n_j(64j\exp(-32j))^b
 <\begin{cases}2^{-45}&b=1,\\2^{-15}&b=1/2.\end{cases}
\]
Use the node counts there with successive ratios bounded by $192(4/3)^b\exp(-32b)$ through $i$ and $2^{14}(4/3)^b\exp(-32b)$ starting at $i+1$. The latter tail is bounded by the geometric sum starting at $81$. This proves the size estimates.

In the three rise estimates of that proof use $c,d,w,K_2$ as there. Before entry rises the bounds divided by $r$ are at most
\[
 \begin{aligned}
 &\max\{7.64,.12+t_2+(t_2+t_3)/8+(t_3+t_4)/(64(1-w/8))\}\le7.64,\\
 &(18t_2+4t_3/(8-w))/\sqrt{K_2}<.4689,\\
 &(18ct_3/(1-cw)+4dt_3w/((8-w)(1-dw)))/\sqrt{K_2}<.0498 .
 \end{aligned}
\]
Including entry rises the bounds are $7.641,.469,.050$. Hence the strings have lengths at most $15369r,6554r$ including roots. The description length divided by $r$, including positions and fixed bits, is at most
\[
 7.641\log(15369\exp(1)/7.641)+.519\log(6554\exp(1)/.519)+.01<102.8.
\]
Also $51(7.641r+1)<3.8Q$. Since $\rho<18r$ and $g\ge2$, the same bounds on positions and controls apply. The ordered construction of Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers} therefore applies with these parameters.
\end{proof}

\begin{lemma}\label{lem:cost_of_the_last_two_ordered_reductions}
Use steps three and four of Lemma~\ref{lem:positive_tree} below with $s\ge512k$, $Q:=\lfloor2.34s\rfloor$ and $D:=2^{14}3^es$. Suppose $k\ge2^{1001}$, $z/3\le k\le z:=\log x$, $R:=\sqrt{x/\nu}\ge z^{7500}$, $D\le z^{4.42}$ and $\varpi\le z^{1.1}$. Put $\epsilon:=\sqrt{1.42/2^F}$ with $F$ as below and take $\nu,q$ as in Lemma~\ref{lem:active_row_fractions_in_batched_updates} at $\theta:=\epsilon\sqrt{.501/.668}$. Use the rows of Lemma~\ref{lem:internal_size_of_the_ordered_multiplier_schedule} in the ordered implementation of Lemmas~\ref{lem:ordered_lift_of_paired_block_multipliers} and~\ref{lem:storage_for_paired_multiplier_schedules}. Assume the following costs on a common triangular diagonal, with $Z\ge1$.
\begin{enumerate}
 \item A sum of at most $2^{2.345s}$ lists of at most $9s$ phases with arbitrary weighted partial permutations on the controls costs at most $(2^F Z+1)R$ per entry. Take $F=18.54$.
 \item The individual and scalar estimates of Lemma~\ref{lem:positive_shear} hold with $I_0=1.42ZR$, $I_1=0$ and $B=2^{-24}R$. For a fixed scalar map of side at most $2\nu(k+2)$ assume also the smaller bound $2^{-100}R$.
\end{enumerate}
Then the node costs at most $2^{10.77} Z\sqrt x$ per entry. This includes an allowance of $\sqrt x$ for the further steps and exterior operations. The same auxiliary registers suffice.
\end{lemma}
\begin{proof}
Use $N=2^{20}$ pairs and $\sigma=2^{-40}$. Split the two updates using $F$ and $U$ in the ordered procedure of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}, writing $F$ here for its direct block. The two summands read separate sources and neither reads the destination. This leaves two direct additions on the first $N-1$ pairs and five additions involving $U$ or $V$ alone. On the last pair use the exact procedure with three direct additions and nine using $U$ or $V$ alone. The same storage and grading apply since the composite maps are unchanged. In each of the fourteen additions using $U$ or $V$ one entire side has relative size at most $\sigma$. By Lemma~\ref{lem:internal_size_of_the_ordered_multiplier_schedule} the sweep estimate in Lemma~\ref{lem:internal_states_between_marked_visits} is at most $\eta:=2\sqrt\sigma+2\cdot2^{-15}/(1-1/\sqrt2)$. The direct additions and sweeps thus have sum of square roots of touched fractions below
\[
 2+3/\sqrt N+(6+8/\sqrt N)\eta/\sqrt2<2.005 .
\]
Keep the separate coordinate changes of Lemma~\ref{lem:storage_for_paired_multiplier_schedules}. The five extra additions fit the step bound since $128(2^{12}\rho^4+1)+5<2^{22}\rho^4$.

Apply Lemma~\ref{lem:row_transfers_with_small_source_or_target} at each of the fourteen additions with one small side. Its hypotheses hold on the common diagonal with $P:=Q$, $H:=3.8Q$, since $s\ge512k$ and
\[
 2\nu^2(k+2)^2 2^Q\le2^{2.345s},\qquad 3.8Q\le9s .
\]
The cost divided by $Z\sqrt x$ is at most
\[
 3.01\cdot2^{-20}(2^F+1)+40/R+16\cdot2^{20}(2^{-100}+1/R)<L
\]
for $L:=1.46$, using $R\ge z^{7500}$.
On the two direct additions on the first $N-1$ pairs use Lemma~\ref{lem:subset_shears_for_commuting_transfers} at $h=1$ with the common $q$, padding by zero transfers as in Lemma~\ref{lem:cost_of_batched_row_updates}. Here $2^{-32}<\theta<2^{-9}$. On the last pair and all sweeps use Lemma~\ref{lem:positive_shear}, averaging by concavity on the active parts. In both cases take $A_0=2^F ZR$, $A_1=R$. The same interval list bound applies since even the padded active count is at most $\nu$. The last pair and sweeps contribute at most $.005$ to the fraction sum above. Thus including $K'/K\le1.001$, the cost divided by $Z\sqrt x$ is at most
\[
 \begin{aligned}
 1+1.001&(14L+(4.00002\sqrt{.668\cdot.501}+.005\cdot1.23)\sqrt{1.42\cdot2^F}\\
 &{}+2.005(1.1\epsilon+17\cdot2^{-23}/\epsilon)).
 \end{aligned}
\]
Substitution gives less than $2^{10.77}$ for the stated value of $F$. All steps have been evaluated on the earlier common diagonal, so the order on the array indices is exactly the one in Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers}.
\end{proof}

\begin{lemma}\label{lem:width_choices_for_four_successive_reductions}
Let $m\ge T_*$, $\sqrt m\le x_0\le m$, $\tau:=\mathcal L_4(m)$ and $\varpi\le2^{1.1\tau}$. Start with $z_0:=\log x_0$. At each of four successive reductions write $z:=\log x$ for the current log width and choose $k:=\lfloor z_0/2\rfloor$ at the first reduction and $k:=\lfloor z-15000\log z\rfloor$ thereafter. Suppose each reduction gives a log width $z'$ in
\[
 z-k-21\log\varpi-410\le z'\le z-k+65.
\]
After the first step $.4999z_0<z'<.5001z_0$. After $i$ further steps, $1\le i\le3$, the new log width lies between $1000\mathcal L_{i+1}(m)$ and $16000\mathcal L_{i+1}(m)$.

At each step before reducing, take $2^{k-2}<\nu\le2^k$. In the first two steps take $s$ of Lemma~\ref{lem:parameters_for_ordered_cyclic_phase_lists} and $D:=\lfloor.706k\rfloor$. In the last two take $s:=2^{410}\lceil\max(512k,\varpi^2)/2^{410}\rceil$ and $D:=2^{14}3^es$. Then
\[
 \begin{aligned}
 2^{1001}&\le z/3\le k\le z,\qquad \varpi^2\le s\le513z^{2.2},\qquad
 D\le z^{4.42},\\
 x/\nu&\ge z^{15000}\ge(513z^{2.2})^2\varpi^{20}(1+e)^2 .
 \end{aligned}
\]
Moreover $\varpi\le z^{1.1}$, and $\varpi\le k^{.4}$ through the second step. These claims also hold through any initial segment of the four reductions.
\end{lemma}
\begin{proof}
Since $\varpi\le 2^{1.1\tau}$, we have $21\log\varpi+410\le 24\tau$. Immediately after step one, $.4999z_0<z<.5001z_0$. After $i$ further steps,
\[
 1000\mathcal L_{i+1}(m)\le z\le16000\mathcal L_{i+1}(m)
 \qquad(1\le i\le3).
\]
Indeed before step two $\log z\ge\mathcal L_2(m)-5$, and subsequently $\log z\ge\mathcal L_{i+1}(m)$ before the $i$th such step. With $y:=\mathcal L_{i+1}(m)\ge \tau$ this gives
\[
 1000y\le15000(y-5)-24\tau\le z'\le15000(y+14)+79\le16000y .
\]
This is a simultaneous induction. Before each of the four applications $z\ge\mathcal L_3(m)=2^\tau\ge2^{1024}$, so $\varpi\le2^{1.1\tau}\le z^{1.1}$, $k\ge z/3$ and $s\ge k/18$. Through step two $z\ge\mathcal L_3(m)^3$, so $\varpi\le k^{.4}$ and $\varpi^2\le z^{2.2/3}\le s$. In the remaining steps this last bound $\varpi^2\le s$ holds by construction.
Since $3^e\le\varpi^{1.6}$ we have $D\le2^{14}\cdot513 z^{2.2}\varpi^{1.6}<z^{4.42}$. Finally $z-k\ge15000\log z$ even in the first step. This gives the stated bounds by $e\le\log\varpi\le1.1\log z$.
\end{proof}

\begin{lemma}\label{lem:positive_tree}
Suppose $m\ge T_*$, $\sqrt m\le x_0=2b\le m$ and $\varpi\le 2^{1.1\mathcal L_4(m)}$. At width $x_0$ one obtains a triangular batch at cost at most $2^{127.01}\sqrt b$ per entry, or $2^{91.36}\sqrt b$ when $e=1$. The ordered factor has length at most $2^{(\log m)^{1/3}}$ and the other additional occupied bits number at most $2^{-100}x_0$.
\end{lemma}
\begin{proof}
Use the four reductions with $z_0,z,k,\tau,s,D$ as in Lemma~\ref{lem:width_choices_for_four_successive_reductions}, verifying its width hypothesis at each step. Choose $\nu$ at each node by Lemma~\ref{lem:active_row_fractions_in_batched_updates} with the parameter of row two of Lemma~\ref{lem:cost_of_batched_row_updates} through step two and that of Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions} thereafter, using the corresponding $F$ below. Thus $2^{k-2}<\nu\le2^k$ and $2^{46}\mid\nu$.
Use Lemma~\ref{lem:ordered_row_separation_with_pencil_coefficients} through step two. In steps three and four put $Q:=\lfloor2.34s\rfloor$ and $\Lambda:=27$. Take $\rho$ from Lemma~\ref{lem:internal_size_of_the_ordered_multiplier_schedule} at this $Q$ and use $j:=\nu\rho^2$ blocks of Lemma~\ref{lem:grouping_and_rounding_paired_axes}. Thus $s/6.16\le\rho\le s\le513\max(k,\varpi^2)$ since $Q\ge2.33999s$. In the first two steps take $s,\rho,\Lambda,Q$ as in Lemma~\ref{lem:ordered_row_separation_with_pencil_coefficients}, where $\rho\le\kappa=21s\le3k$.

For both Lemmas~\ref{lem:ordered_row_separation_with_pencil_coefficients} and~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} use the ordered placements of Lemma~\ref{lem:two_piece_graded_marker_placements} throughout these four reductions. Use Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} in steps one and two. In the last two steps include the coefficient permutations directly in the phase lists, with one list per term after the decomposition of Lemma~\ref{lem:sparse_map_cost_for_full_traversals}.
At each node take the ordered group factor of length $J:=2^{110+4\lceil\log z_0\rceil}$ in the ordinary basis.
Indeed $\max(k,\varpi^2)\le z_0$ by Lemma~\ref{lem:width_choices_for_four_successive_reductions}, $s_e=3^es\le\varpi^2s\le s^2$ in the last two steps, and every group has at most $24(513z_0)^2$ slots, since $\sum_{t<e}s_t<s_e$ for every prefix group of Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits}. Its individual row counts are below $2^{16}s\cdot6^e\le2^{16}s\varpi^4\le2^{54}z_0^2$ since $z\le16000\mathcal L_2(m)$ after step two.
Thus $R'_1\le2^{30}\cdot24(513z_0)^2<2^{54}z_0^2$, and $\log J\ge\mathcal L_2(m)\ge2^{2^{1024}}$, so $J$ suffices for Lemma~\ref{lem:two_piece_graded_marker_placements}.

Use the exact schedule of Lemma~\ref{lem:term_and_phase_bounds_for_short_schedules} in steps one and two, and the ordered schedule of Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers} in steps three and four. Use Lemma~\ref{lem:storage_for_paired_multiplier_schedules} with the splitting of Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions} on the last two steps, treating the further steps separately. Use the ordered placements only outside the complete row calculation, repeating every call over the $K'$ physical copies. On a physical copy take the additions $I+T_i$ of these schedules before converting them into involutions. Omit the source sign used solely for that conversion and its undoing, retaining all other signs and permutations. On a part with $d$ active rows, split the touched controls in each row into the disjoint source and destination sets of its addition as in Lemma~\ref{lem:shortening_products_of_commuting_involutions}. Assign any unused touched addresses arbitrarily to one side. Use the spaces $H_S$ of Lemma~\ref{lem:subset_shears_for_commuting_transfers} where a row is on its destination side exactly for $i\in S$. The transfers $T_i$ commute and have precisely the required direction. Restricting each active involution to its source-to-destination block and adjusting its sign gives these transfers, with no increase in terms or support. In the traversal sums omit the auxiliary subset transition of Lemma~\ref{lem:active_involution_product_cost} and use the same coefficient and phase expansions with these restrictions. The weight interval masks use wiring on the full sums. For the padded parts of Lemma~\ref{lem:active_row_fractions_in_batched_updates} the unused indices have zero coefficients in the transfer sum, and the coefficient and subset registers still suffice since $d'\le\nu$.

Write $\beta_t:=\log|L_t|$ and let $Z\ge1$ bound the weighted child costs per entry divided by the square roots of their widths. For a traversal sum in the first two steps the Fourier cost divided by $Z\sqrt{x/\nu}$ is at most
\[
 42\cdot11.832\sqrt{.501}(2^{19.465}+
 \frac{2^{21.924}(1+2/\sqrt{24})}{\sqrt{12}(1-r_*)})<2^{30.38}
\]
by $s/\rho\le11.832$ and Lemmas~\ref{lem:no_pair_loss} and~\ref{lem:grouping_and_rounding_paired_axes}, where $p_0:=1+2^{-20}$ and $r_*:=12p_0/24$. Indeed $Z_t\le 2\kappa Z\sqrt{\beta'_t}$ with $\beta'_0=\beta_0$ and $\beta'_t=2\beta_t$ for $t>0$.
In steps three and four use up to $2^{2.345s}$ lists of at most $9s$ phases, each with one weighted partial permutation on the controls, as counted in Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions}. Use Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} with ordered placements for the phase side. The corresponding bound is
\[
 2^{16.41}s\sqrt{.501}/\rho\le2^{16.41}\cdot6.16\sqrt{.501}<2^{18.54}.
\]

If $e=1$ the first two steps have only $t=0$ with coefficient at most $2^{19.465}$ and the last two use the coefficient $2^{15.58}$ by Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes}, rounding upwards. Thus for $e=1$ we may replace $30.38$ by $27.94$ in the first two steps and keep $18.54$ in the last two.

In every step use an additional individual child of width $u':=\rho^2\beta_0$ for the individual transfers. This lies between $x/(4096\nu)$ and $.501x/\nu$. All child log widths $z'$ satisfy
\[
 z-k-21\log\varpi-410\le z'\le z-k+65 .
\]
Indeed in the last two steps use $s_t^2=9^ts^2$, $e27^e\le\varpi^8$ and the bounds of Lemmas~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} and~\ref{lem:grouping_and_rounding_paired_axes}. The first two steps use Lemma~\ref{lem:ordered_row_separation_with_pencil_coefficients}. In all four steps $\log(x/\nu)$ is between $z-k$ and $z-k+2$.

This verifies the recurrence of Lemma~\ref{lem:width_choices_for_four_successive_reductions}. Its estimates at the start of each step follow from the preceding steps alone. They give all size hypotheses above, since $\rho\le s$, $\kappa\le3k$ through step two and $x/\nu\ge(513z^{2.2})^2\varpi^{20}(1+e)^2$.

Through step two, for the eighteen additions with a small side use Lemma~\ref{lem:staggered_row_transfers} at $\sigma=2^{-46}$. On the column maps use Lemma~\ref{lem:phase_products_for_staggered_transfers} and the insertion of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} with the same Fourier charge as above. Here $Q<.1k$ and the row control sizes have logarithm at most $2^{10}\rho^2<k^5$. The control matrices and slot numberings act on registers disjoint from the phase construction. Reflection of both frequencies preserves every paired symbol, and reversing the partial permutations preserves all counts and supports. This also gives the transposed factorizations. The extra copies and slots of Lemma~\ref{lem:staggered_row_transfers} fit $4k$ bits.

Through step two use Lemma~\ref{lem:shared_register_sparse_cost_at_large_widths} on the phase sums and Lemmas~\ref{lem:weighted_local_permutations_and_binary_shifts} and~\ref{lem:weighted_translations_with_a_shared_binary_register} at $D:=k'=\lfloor.706k\rfloor\ge2^{1000}$ as in Lemma~\ref{lem:ordered_row_separation_with_pencil_coefficients}. In steps three and four take $D:=2^{14}s_e$ as in Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes}. In these last two steps use Lemma~\ref{lem:exact_flip_sums_and_sparse_maps} for the sparse maps with degree padded to $2^D$, hence $j=2D$. Indeed all sparse degrees of the phase procedure fit this bound even with the supplied partial permutations. The individual control maps have degree at most $2^Q$ and the fixed scalar maps have side at most $2\nu(k+2)$. There is no support restriction on a relabeling of the controls. Freeze unused registers and work separately on physical copies of the group placements. The ordinary log size $\log(2N')$ of each call is below $2^{3D}$, including the data if needed. Indeed $x=2^z$, $z\le3k$, the row and coefficient bits are at most $2^{12}\nu\rho^2+2^{10}\nu^{2.701}(1+k)$, and the phase reserve is at most $2^{42}s^2\beta_0+2^{2D}$. The aggregation indices add at most $4k$ bits. The sparse reserve is thus below $2^{15D}$, and the weighted cost is at most $2^{1020}(1+2D)^{400}\varpi\le2^{9000}D^{1400}\varpi$ per entry.

The sparse maps in these last two steps may mix the numbered control slots of Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions}. The full degree bound suffices because only the enclosing permutations in Lemma~\ref{lem:two_piece_graded_marker_placements} change the copy placement. Each sparse sum acts separately on its physical copies. In all steps $D\le z^{4.42}$ by Lemma~\ref{lem:width_choices_for_four_successive_reductions} and
\[
 2^{264}(513z^{2.2})^{72}(1+(2^{9000}D^{1400}+k^{6300})\varpi)\le z^{6500}\le 2^{-100}\sqrt{x/\nu}.
\]
This covers both the column and ordinary control sums, the factor eight of Lemma~\ref{lem:coefficient_insertion_in_ordered_traversals} when used, all sparse and remaining work in one traversal, and each individual sparse or scalar call.

For the individual call use Lemma~\ref{lem:padding_one_half_of_a_transfer_row}, swapping just the first halves into the padded register of width $u'$ and undoing the swaps afterwards. At fixed first frequencies apply Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register} through step two and Lemma~\ref{lem:exact_flip_sums_and_sparse_maps} thereafter to the one row with degree at most $2^Q$, using the untransformed second halves as its translation group and padding to the larger control side. For the padded data register of side $N$ use $\lceil\log(4096N)\rceil$ bits, processing complete copies and padding a final incomplete copy with zeros. The complete call restores the padding on the diagonal and leaves the ordered index intact there, with relative volume at most $1+1/4096<1.001$. Count one transform per endpoint entry. Since $1.001\sqrt{.501}+.001<1.42/2$, this meets the individual transfer bound of Lemma~\ref{lem:positive_shear} with $R:=\sqrt{x/\nu}$ and
\[
 A_0:=2^F ZR,\quad A_1:=R,\quad I_0:=1.42ZR,\quad I_1:=0,\quad B:=2^{-24}R .
\]
For steps one and two set $(F,C):=(30.38,17.33)$. For the last two set $(F,C):=(18.54,10.77)$. For $e=1$ in the first two steps one may use $(27.94,16.07)$. Thus $\epsilon:=\sqrt{1.42/2^F}<1/32$ and $B+1\le 2^{-23}R$.
Through step two use the smaller scalar bound $2^{-100}R$ just proved, so the individual and column calls meet Lemma~\ref{lem:cost_of_batched_row_updates}, including individual calls at fixed other controls. The unpaired axes and exterior monomials cost at most $8\varpi^2$ by Lemma~\ref{lem:positive_row_profile}, and signs cost at most $2^{24}(1+\rho)^4$ per entry. Together with the further steps in Lemma~\ref{lem:storage_for_paired_multiplier_schedules} these cost below $\sqrt x$ even with the factor $1.001$ for physical repetitions. Thus Lemma~\ref{lem:cost_of_batched_row_updates} through step two and Lemma~\ref{lem:cost_of_the_last_two_ordered_reductions} thereafter give a normalized rate at most $2^C Z$.

Put $D_*:=2.823D$ through step two and $D_*:=15D$ thereafter. The additional bits per node excluding children are at most
\[
 2^{110}x/\nu+2^{2.8D}+2^{D_*}+2^{1.997k}+40\le x_0^{.999}.
\]
Indeed the first term covers cells and individual padding by Lemmas~\ref{lem:ordered_row_separation_with_pencil_coefficients} and~\ref{lem:cyclic_phase_cost_with_mixed_prefixes}. The other terms cover markers, selections, row controls, the bits of Lemma~\ref{lem:active_involution_product_cost} and the reusable sparse reserve. Indeed through step two $1.992k<2.823D$, and later $D\ge2^{14}s$. Through step two $k\le.5001z_0$ and $\max(2.823D,1.997k)\le.9988z_0$. Thereafter $15D\le 15(16000\mathcal L_2(m))^{4.42}\le.1z_0$ since $z_0\ge(\log m)/2$. Throughout $z-\log\nu\le .501z_0$. Use one child per distinct depth and width and one for the individual call, reusing them on all parts and physical copies. The placements in Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers} require only wiring and zeros, with the array bits already included in the control reserve. With at most $(2+41e)^{10}$ nodes the sum fits $2^{-100}x_0$.

At every leaf $\varpi^4\le 2^{4.4\tau}\le2^{1000\tau}\le u\le \mathcal L_3(m)^{16000}$. Thus
\[
 (1+u)^{512}\le \mathcal L_3(m)^{8192512}\le \mathcal L_2(m)/4
\]
since $8192512\tau+2\le2^\tau=\mathcal L_3(m)$. Apply Theorem~\ref{thm:positive_terminal}. Each ordered length has logarithm at most $2^{\mathcal L_2(m)/4}=(\log m)^{1/4}$. Each node has $\log J\le114+4\mathcal L_2(m)$. In steps one and two the additional factors of Lemmas~\ref{lem:direct_cost_with_an_attached_correction} and~\ref{lem:no_pair_loss} add at most $1300e\le1430\tau$ to this logarithm. In the last two steps also use $K$ of Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers}, with $\log K\le14+k\le14+16000\mathcal L_2(m)$ by the bounds after step two. Thus the combined new order at a node still has logarithm at most $(\log m)^{1/4}$. The product order has length $\ell_{\rm ord}$ with $\log \ell_{\rm ord}\le(2+41e)^{10}(\log m)^{1/4}\le(\log m)^{1/3}$ since $e\le1.1\tau$ and $10\log(2+41\cdot1.1\tau)\le\mathcal L_2(m)/12$. Use the tensor of the leaf verification bases and the ordinary bases of the new indices, ordering descendants before their ancestors, and $J$ before either the successive orders of Lemmas~\ref{lem:direct_cost_with_an_attached_correction} and~\ref{lem:no_pair_loss} or the order $K$ within each node. In Lemma~\ref{lem:no_pair_loss}, take the orders of the combinations from deepest to shallowest, including depth zero in the last order. By Lemma~\ref{lem:two_piece_graded_marker_placements} every complete group application is triangular on this order. All other operations outside child calls act identically on the $J$ factors. After taking the $J$ diagonal, Lemma~\ref{lem:no_pair_loss} gives the required triangularity in the first two steps. In the other steps Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} uses only $J$, leaving the grading of Lemma~\ref{lem:ordered_lift_of_paired_block_multipliers} on $K$, with identical repetitions between its two placements. The only new verification bases here are ordinary bases. Thus every ordinary reserve is restored on the diagonal. The final cost per entry is bounded in the two cases by
\[
\begin{aligned}
 2^{70.31+2\cdot17.33+2\cdot10.77}\sqrt{2b}&\le2^{127.01}\sqrt b,\\
 2^{37.04+2\cdot16.07+2\cdot10.77}\sqrt{2b}&\le2^{91.36}\sqrt b\qquad(e=1).
\end{aligned}
\]
\end{proof}

\section{The row and interval calculations}\label{sec:row_and_interval_calculations}
\subsection{Recovery from a short ordered factor}
\begin{theorem}\label{thm:positive_recovery}
Use the weighted model in Theorem~\ref{thm:positive_weight}. For $m\ge T_*$ and $\varpi\le 2^{1.1\mathcal L_4(m)}$ the following implication holds. If all exact single calls required at widths $m^{1/3}\le v\le m/2$ have cost at most $B\sqrt v$ per entry with the same weight and field, the cost at $m$ is at most
$\sqrt m(.5B+2^{150.46}+1)$. For $e=1$ this improves to $\sqrt m(.5B+2^{115.30}+1)$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:exact_single_transform_from_triangular_batches}. A call at width $2b$ with $\sqrt m\le2b\le m$ satisfies its ordered hypothesis by Lemma~\ref{lem:positive_tree}. Substitute $U=2^{127.01}$ or, for $e=1$, $U=2^{91.36}$. Here $127.01+23.45\le 150.46$ and $91.36+23.45\le 115.30$.
\end{proof}

\subsection{Recovering a single transform}

\begin{lemma}\label{lem:gaussian_integral_for_eight_marker_layers}
For the eight layers put
\[
 (D_j):=(7,11,13,13,13,26,26,26),\qquad
 (b_j):=(111,117,101,85,68,143,82,48),
\]
and define
\[
 A:=\sum_j D_j/b_j,\quad B:=\sum_j 1/b_j,\quad
 G:=A-B,\quad P:=\sqrt{A/2},\quad Q:=\sqrt{(G-B)/2}.
\]
Write $\lambda:=1.1$, $c:=\exp(A)-1$ and
\[
 F_c(x,y):=\exp(-z)(1-\exp(-l\exp(-cz))),
 \qquad z:=\lambda\exp(x),\quad l:=\lambda\exp(y).
\]
For independent standard normal variables $v,w$ we have
\[
 2\E[{\bf1}_{v\ge.914}
 F_c(-G/2-Pv+Qw,-G/2+Pv+Qw)]>.16698 .
\]
\end{lemma}
\begin{proof}
Integrate only over $.914\le v\le4.914$, $-5\le w\le5$. On this rectangle multiply the indicated $F_c$ by $\exp(-(v^2+w^2)/2)/\pi$. We give details of a rational lower estimate by the composite Simpson rule.

First consider $F_c$ along any line in $(x,y)$ with each velocity of absolute value at most one and $0<c<4.4$. Let $S(i,j)$ be the Stirling numbers of the second kind, with $S(0,0)=1$, and write
\[
 (M_0,M_1,M_2,M_3,M_4):=(1,.37,.91,3.35,17.1).
\]
With $0^0:=1$, differentiation gives
\[
 |\frac{d^i}{dt^i}\exp(-\exp(t))|
 \le\sum_j S(i,j)(j/\exp(1))^j\le M_i,\qquad 0\le i\le4.
\] Indeed the successive derivatives have terms $(-\exp(t))^j\exp(-\exp(t))$ with these Stirling coefficients by differentiation. In the second factor of $F_c$ all positive derivatives of the inner argument $\ln\lambda+y-cz$ have absolute value at most $1+4.4z$. Thus by the product and chain rules the derivative bound at order $r\le4$ is
\[
 \sum_{i=0}^r\binom ri\sum_{j=0}^i S(i,j)
 \sum_{l'=0}^{r-i} S(r-i,l') M_{l'}
 \sum_{m=0}^{l'}\binom{l'}m4.4^m
 (\frac{j+m}{\exp(1)})^{j+m}.
\]
In fact $S(r-i,l')$ counts the partitions into $l'$ blocks in the repeated chain rule, and we expanded $(1+4.4z)^{l'}$ before maximizing each $z^{j+m}\exp(-z)$. Substitution using $\exp(1)>2.71828$ bounds these five expressions by $1,2,18,652,50000$, respectively.

As $P,Q<1$, these bounds apply in either integration variable. The first five derivative bounds starting at order zero for $\exp(-t^2/2)$ are $1,1,2,4,10$, by differentiation. The product rule and $\pi>3$ therefore bound either pure fourth derivative of the integrand by $20000$. Using step $1/80$ in both variables, the absolute integration error is at most
\[
 40\cdot 2\cdot20000/(180\cdot80^4)<.00022
\]
by the one-dimensional Simpson error bound applied twice, since the weights are nonnegative and sum to the interval length.

Here is an integer comparison for the quadrature sum. We have
\[
 .78825<G/2<.78826,\quad .91391<P<.91392,\quad
 .86097<Q<.86098,\quad c<4.32 .
\]
For the last comparison use the lower bound for $\exp(-A)$ below, which exceeds $1/5.32$. Put $N:=10^{18}$ and $[x]:=\lfloor Nx\rfloor/N$. For $x>-2^{20}$ start at $t:=[1+x/2^{20}]$ and repeat $t:=\min(10^{30},[t^2])$ twenty times. The result $E(x)$ satisfies $E(x)\le\exp(x)$ by $1+y\le\exp(y)$.
At $v=.914+i/80$, $w=-5+j/80$ for $0\le i\le320$, $0\le j\le800$, form
\[
\begin{aligned}
 x_0&:=-.78820-.91391v+.86097w,&
 y_0&:=-.78831+.91391v+.86097w,\\
 z_0&:=-[-\lambda/E(-x_0)],&
 l_0&:=[\lambda E(y_0)],\\
 r&:=[l_0 E([-4.32z_0])],&
 f&:=[E(-z_0)(1-[1/E(r)]-1/N)],\\
 t_{ij}&:=\max(0,[E([-(v^2+w^2)/2])f]).
\end{aligned}
\]
Here $x_0$ bounds the first argument above and $y_0$ bounds the second below, so $z_0\ge z$, $l_0\le l$. Thus $t_{ij}$ is a lower bound for the integrand times $\pi$. With $h_i^{(n)}$ equal to $1$ at $0,n$, $4$ at odd indices and $2$ otherwise, summing these integers gives
\[
 \frac{7\sum_{i,j} h_i^{(320)}h_j^{(800)}Nt_{ij}}
 {22\cdot9\cdot80^2 N}>.1672 .
\]
Use $\pi<22/7$ and subtract the error bound to finish.
\end{proof}

\begin{lemma}\label{lem:gaussian_estimate_for_marker_class_counts}
Use Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers} and take $u\ge2^{900}$ slots, each with all eight layers. Index the $8u$ slot and layer pairs by $i$. In a pair in layer $j$ take $n_i:=b_j u$ independent uniform letters on $d_i:=D_j$ symbols, independently across pairs. Let $z_i,o_i$ count the zero and one letters and put $a_i:=d_i/n_i$. Set
\[
 Z:=\prod_i a_i z_i,\quad
 X:=\prod_i a_i(z_i+1),\quad Y:=\prod_i a_i o_i,\quad
 W:=\sum_i a_i(o_i-z_i-1).
\]
Then
\[
 2\E[{\bf1}_{W>0}\exp(-\lambda Z)
 (1-\exp(-\lambda Y\exp(-\lambda(X-Z))))]>.16695.
\]
\end{lemma}
\begin{proof}
Write $\xi_i:=a_i z_i-1$, $\eta_i:=a_i o_i-1$, $S:=\sum_i\xi_i$, $T:=\sum_i\eta_i$. Each centered pair has equal variances $(d_i-1)/n_i$ and covariance $-1/n_i$. Thus $W=T-S-A$ and the covariance matrix of $(S,T)$ has diagonal $G$ and off-diagonal $-B$.

With probability at least $1-10^{-10}$ we have simultaneously for both sequences
\[
 \max_i|\xi_i|\le u^{-2/5},\qquad
 |\sum_i\xi_i^2-G|\le u^{-1/8}.
\]
Indeed the failure bound for the first test is $16u\exp(-u^{1/5}/512)$ by the binomial tail bound. For the second, $\E[\xi_i^4]\le4a_i^2$, since the fourth moment of a sum of centered indicator variables is at most its variance plus three times the squared variance by expanding and discarding singleton factors. Thus the variance of the sum of squares is at most $2^{16}/u$, and Chebyshev's inequality suffices.

On this event $\ln Z$ and $\ln Y$ are within $2u^{-1/8}$ of $S-G/2$ and $T-G/2$, respectively. Indeed $\ln(1+x)=x-x^2/2$ up to $2|x|^3$ for $|x|\le1/2$. Also
\[
 \ln(X/Z)=\sum_i\ln(1+a_i/(1+\xi_i))
\]
differs from $A=\sum_i a_i$ by at most $4A u^{-2/5}$. In the expectation we may therefore replace the two exponential factors together by $F_c(S-G/2,T-G/2)$ with error below $10^{-8}$, including the exceptional event. This uses the first derivative bounds of Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers} and $|\partial F_c/\partial c|\le1$, since $z\exp(-z)\le1$ and $t\exp(-t)\le1$ for $t\ge0$.

Replace the indicator from below by $\chi(10^4 W)$, where
\[
 \chi(t):=\int_0^{\min(1,\max(0,t))}140y^3(1-y)^3\,dy .
\]
It is three times continuously differentiable, equals one from $t=1$ onwards and has its first three derivatives bounded by $10^6$. For the function
\[
 h(s,t):=\chi(10^4(t-s-A)) F_c(s-G/2,t-G/2)
\]
the third derivative along any line of velocity at most one in each coordinate is therefore bounded by $10^{30}$, using Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers}.

Replace each pair $(\xi_i,\eta_i)$ in turn by an independent centered normal pair of the same covariance. Conditional on all other pairs, Taylor expansion at their sum gives identical expected terms through degree two. For each of the old and new pairs the expected cube of its maximum absolute coordinate is below $10^4 u^{-3/2}$ by the fourth moment bound above, also valid for a normal variable of that variance. Thus the total change of $\E[h(S,T)]$ is at most $16u\cdot10^{34}u^{-3/2}<10^{-8}$. The resulting normal sum has the law of
\[
 (-Pv+Qw,Pv+Qw)
\]
with $v,w$ as in Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers}, by the covariance calculation. For $v\ge.914$ we have $2Pv-A=2P(v-P)>10^{-4}$, so the cutoff is one. The integral lower bound there proves the result.
\end{proof}

\begin{lemma}\label{lem:matching_across_eight_marker_layers}
With the slots and layers of Lemma~\ref{lem:gaussian_estimate_for_marker_class_counts} there is a list of at most $2\theta^{-1}$ paths, $\theta:=(\prod_jD_j)^{-u}$, with a matching on more than one sixth of the local marker words. Each path chooses one row per slot and layer and raises the selected letters from zero to one. Between the retained sources and targets the only moves of listed paths are the matched moves, each with multiplicity one.
\end{lemma}
\begin{proof}
Sample a Poisson number of independent uniform paths with mean $\lambda/\theta$. Equivalently, multiplicities of the individual paths are independent Poisson variables of equal mean, as follows by the multinomial formula. Regard all occurrences as separate edges.

Partition targets by their counts $(z_i,o_i)_i$. The sources for a given class have counts $(z_i+1,o_i-1)_i$, so there are no edges between different classes of pairs. For classes with $W>0$ in Lemma~\ref{lem:gaussian_estimate_for_marker_class_counts} retain the edges from sources of degree one and choose one per target wherever possible. For $W<0$ reverse this rule, and for $W=0$ retain nothing. These choices give the required uniqueness. Swapping zero with one throughout and reversing all arrows sends $W$ to $-W$, since the new target has counts $(o_i-1,z_i+1)$. For the same sampled list the two rules therefore retain equal numbers of pairs in total on the two sides.

Fix a uniform target. We may discard the event that any $z_i$ or $o_i$ is below $n_i/(2d_i)$, with loss below $10^{-9}$ by the first test in Lemma~\ref{lem:gaussian_estimate_for_marker_class_counts}. Given the target, the number $K$ of occurrences ending there is Poisson of mean $\lambda Y$. Given $K$, their paths $\pi_1,\ldots,\pi_K$ are independent uniform choices among the rows carrying ones in each pair $i$. The multiplicities of paths outside this family of possible incoming paths remain independent and unchanged.

For a candidate $\pi$ let $\mathcal B_\pi$ consist of all paths acting from its predecessor. Its mean count before conditioning is $\lambda X$, since each zero set of the target is augmented by the row selected by $\pi$. Among paths that can end at this target it contains just $\pi$. All $\mathcal B_\pi$ contain the common set $\mathcal B_0$ choosing only zeros of the target, of mean $\lambda Z$. When the candidates are distinct, remove from each $\mathcal B_\pi$ its incoming path, $\mathcal B_0$, and every path shared with another candidate. The remaining sets are disjoint and each has mean count at most $\lambda(X-Z)$. If no path in $\mathcal B_0$ occurs, and at least one remaining set is empty, we have a degree-one source for the corresponding candidate unless a removed shared path outside $\mathcal B_0$ occurs. Thus a lower bound for the desired probability before charging duplicates and shared paths is
\[
 \exp(-\lambda Z)(1-(1-\exp(-\lambda(X-Z)))^K).
\]

To charge exceptions, two candidates coincide with probability $\prod_i 1/o_i\le u^{-2}$. For two distinct paths $\pi,\pi'$ the mean count of paths in their intersection outside $\mathcal B_0$ is at most
\[
 \lambda X\sum_{i:\pi_i=\pi'_i}\frac1{z_i+1}.
\]
Indeed a path there must choose a common added row somewhere. Averaging the sum over two independent candidates, with the distinctness indicator bounded by one, gives at most $\sum_i 1/(o_i(z_i+1))\le 2^{16}/u$. Thus using $\E[\binom K2]=(\lambda Y)^2/2$, the mean loss is at most $2^{18}\E[(1+X)Y^2]/u<10^{-9}$. To verify this last bound, for a binomial variable $N$ of mean $a_i^{-1}$ the factorial moments give
\[
 \E[(a_i(N+1))^3]\le 1+6a_i+7a_i^2+a_i^3\le1+7a_i.
\]
Hence the third moments of $X,Y$ are at most $\exp(7A)$ by independence, and $3XY^2\le X^3+2Y^3$.

Average over $K$ using
\[
 \E[(1-\exp(-\lambda(X-Z)))^K]=\exp(-\lambda Y\exp(-\lambda(X-Z)))
\]
for the fixed target. Apply Lemma~\ref{lem:gaussian_estimate_for_marker_class_counts} and the symmetry of the two rules. Even discarding all matches if the number of samples exceeds $2/\theta$, with probability at most $\lambda\theta/(2-\lambda)^2$ by the variance, the expected retained fraction exceeds $1/6$. Fix a list attaining this bound.
\end{proof}

\begin{lemma}\label{lem:exact_prefix_of_cyclic_phase_products}
Use the setting of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} with exact placements and the digit of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. Write $u_t:=24s_t$. For $1\le h\le e$ put
\[
 c_{h,t}:=2^{\min(t+1,h-1)}\quad(0\le t<h),\qquad
 v_h:=V\sum_{t<h} c_{h,t}s_t^2\beta_t,\qquad V:=145162368 .
\]
The sum of direct products over the first $h$ depths, with each term following its own correction codes, uses $24$ changes of width $v_h$. Include the original control on the first factor. One may restrict to any prescribed ending code. The bound is per complete copy. The degree and selection counts per piece are at most $2^{2640\sum_{t<h}s_t}$ before selection tests. One has $Vs^2\beta_0\le v_h\le 2Vs^2\beta_0/(1-32/84)$.
\end{lemma}
\begin{proof}
At depth $t$ take $u_t$ slots and in layer $j$ give each slot $c_{h,t}b_j u_t$ rows with $b_j$ from Lemma~\ref{lem:gaussian_integral_for_eight_marker_layers}. The eight cell counts $r_j$ of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements} give $24^2\sum_j r_j b_j=V$. The direct product of the cell groups has exponent dividing $\varpi$ and width $v_h$. Its first depth gives the lower bound, and the upper bound follows from $\beta_t\le84^{-t}\beta_0$ and $c_{h,t}\le2^{t+1}$.

We verify the matching of Lemma~\ref{lem:matching_across_eight_marker_layers} on these nonuniform row counts $n_i$, where $i$ ranges over the slot and layer pairs at all $h$ depths. For each layer $j$ we have
\[
 \sum_{i\text{ in layer }j}1/n_i
 =\sum_{t<h}1/(c_{h,t}b_j)=1/b_j
\]
by the geometric sum, including its last repeated weight when $h>1$. Thus the covariance parameters $A,B,G$ of Lemma~\ref{lem:gaussian_estimate_for_marker_class_counts} are unchanged. Write $u:=u_0$. There are fewer than $u^2$ pairs since $4^e\le s$. Also $n_i\ge48u$ and $a_i:=d_i/n_i\le1/u$.

Use the same deviations with this $u$. The first union bound is at most $4u^2\exp(-u^{1/5}/512)$ and the sum of the fourth moment bounds is at most $4\sum_i a_i^2\le4A/u$ for each sequence. Thus the simultaneous failure probability is below $10^{-10}$. The Taylor estimates after taking logarithms use just the maximum deviation and the two sums of squares. For the normal replacements the third absolute moments of both the centered pair and its normal substitute are at most $10^4 a_i^{3/2}$ by the fourth moment estimates. Thus the replacement error is at most
\[
 2\cdot10^{34}\sum_i a_i^{3/2}\le 2\cdot10^{34} A/\sqrt u<10^{-8}.
\]
This gives the same expectation bound. In Lemma~\ref{lem:matching_across_eight_marker_layers} use $\theta:=(\prod_j D_j)^{-\sum_{t<h}u_t}$. On the retained count event each $z_i,o_i\ge1/(2a_i)$, so the duplicate estimate still holds and the overlap sum is at most $4\sum_i a_i^2\le4A/u$. The third moment bounds on products use the unchanged $A$. Hence at most $2/\theta$ paths give a matching on more than one sixth of the marker words.

Use six pieces and the row permutations of Lemma~\ref{lem:cell_placements_for_layered_digits}. Prescribe the first $2^{-392}s_t$ rows at each depth for the binary paths, permuting the indicated rows to the matched ones and restoring them at the targets. At fixed data frequency the local factors on distinct depths use disjoint registers. Use one pairing of shift and character sums as in Lemma~\ref{lem:direct_assignment_depth_cost} with the entire tuple of path and local labels. On the shift side carry the original control, coefficients and the restriction to products whose successive list indices are the required correction codes. For a specified ending code impose that last restriction there too. Each piece takes four changes. The path count, labels and selection indices are bounded by multiplying the per-depth bounds of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}, since the joint path bound has only one factor two. This proves the claim.
\end{proof}

\begin{lemma}\label{lem:exact_cyclic_phase_cost_exponents}
For exact changes in Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} one may use exponents $19.00$ in general and $18.145$ for $e=1$. Besides the packed widths use the widths $v_h$ of Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products} with $1\le h\le e$. The sparse, work and space bounds of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths} hold with these calls.
\end{lemma}
\begin{proof}
Use the recursion at fixed data frequency in Lemma~\ref{lem:ordered_placement_exponent}. Take disjoint local registers at the different depths. At each depth split the binary words into two pieces and permute each piece into retained sources for the packed calculation as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. Prescribe the corresponding path on the original word for every direct calculation. Reserve the rows of Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products} for $h=e$. Every shorter prefix uses a subset of these rows containing all prescribed rows, leaving the rest fixed. Use complete copies for the product of the registers and round once as in Lemma~\ref{lem:no_pair_loss}.

Write $P_{h,i}$ for the sum through the first $h$ direct factors ending at code $i$, including the original control. At depth $h$ let $E_{h,i}$ be the packed error for list $i$ without that control. Write $E_0$ for the initial error sum with its controls. Expansion up to the first error gives the required sum as
\[
 P_{e,*}-E_0-\sum_{h=1}^{e-1}\sum_i P_{h,i}E_{h,i}.
\]
Indeed at each list the direct terms multiply their own corrected next lists, and one subtracts the excess on the current list. At $e$ the corrections are one. Use Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products} once for $P_{e,*}$.

For fixed $0<h<e$ compress all the errors at depth $h$ together by Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}, keeping the list in the label. Put $a:=s_h$ and $\eta:=\lceil.0001a\rceil$. Use the digit side $d$ and rank $r'$ of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. For $j$ extra marks the relative number of addresses assigned to a list, label and tag is $(r'/d)^{a+1+j}$, including all rank indices and untouched digits. Thus the fraction of the digit register used in the middle, summed over all lists, labels and tags, is at most
\[
 2^{8.18a+4\eta}\sum_{j=0}^a 2^{8j}(r'/d)^{a+1+j}
 <2^{-.0005a}.
\]
Here $\log(d/r')>8.181$, and the sum after extracting $(r'/d)^{a+1}$ is at most $1/(1-2^{-.181})$. This count already allows the full space of marker targets and cell coordinates.

After the target and tag test and before the middle operations, keep the entire current depth fixed on each assigned address. From its label read $i$ and apply Lemma~\ref{lem:exact_prefix_of_cyclic_phase_products} for $P_{h,i}$ there. Omit all other addresses. In this call all earlier registers and the original controls are available in full, together with the data and separate selection bits. Use the same matching, changes and selector indexing on all addresses, setting the coefficients for other ending codes to zero. Thus these calls act on disjoint copies and their total Fourier charge is bounded by the displayed fraction times the cost for one full prefix, per entry of the entire array. The restriction needs no truncation of a Fourier group, since the compressed digits belong to depth $h$.

To verify the identity, at fixed frequency the complete prefix action commutes with the maps of the chosen list at the current depth. They act on separate registers and only the prefix acts on the original controls. The retained target and tag specify the source and path, and the middle preserves the list label until the expansion. Consequently on expanding the compressed sum each list contributes exactly $P_{h,i}E_{h,i}$, even when different lists use overlapping input or output addresses. The initial error uses its own control on compression and no prefix. This argument uses no ordered positions.

Put $r:=4/\sqrt{84}$. The two pieces for the errors at all depths together cost less than $2^{-99}/(1-r)$ in units of $sZ\sqrt{\beta_0}$ by Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. The inserted prefixes cost at most
\[
 2e\cdot2^{-.0005s}\cdot24\sqrt{2V/(1-2r^2)}<2^{-100}
\]
in these units since $e\le\log s$. With rounding the total coefficient is at most
\[
 1.002(24\sqrt{2V/(1-2r^2)}+2^{-95})<2^{19.00}.
\]
For $e=1$ use $v_1=Vs^2\beta_0$ and $1.002(24\sqrt V+2^{-95})<2^{18.145}$.

Each prefix uses at most $2^{2640s_e/3}$ indices per piece, since $\sum_{t<e}s_t<s_e/3$. Reading a fixed label just restricts terms, and preserves the support assertion for selection controls. In particular parallel copies of a prefix need only one set of selector families. The packed bounds are unchanged. For $D:=2^{14}s_e$ the row counts are below $2^{14}s_e^2$ and the total marker and digit bit count including rounding is below $D^{10}$ by the per-row count of Lemma~\ref{lem:cyclic_phase_cost_with_ordered_placements}. The cells use $v_e<2^{31}s^2\beta_0$ bits before rounding. Each of at most $3e$ direct or packed calculations uses fewer than $2^{100}s_e^4$ sparse, permutation and scalar steps and families by the same counts as there, allowing six pieces in each direct calculation. Since $s_e\le s^2$, these costs, the additions and even disjoint families of at most $2^D$ bits each fit the stated work and space.
\end{proof}

\begin{lemma}\label{lem:small_internal_states_for_exact_recovery}
In row two of Lemma~\ref{lem:refined_schedules_for_large_block_multipliers} one can use $19.88\le Q/\rho\le19.887$ with the same term bound and at most $3.8Q$ phases per term and with total internal size at most $\sigma:=2^{-78}$ in units of one array. Use $N:=2^{20}$ pairs as in Lemma~\ref{lem:storage_for_paired_multiplier_schedules}. Separate the updates involving the direct block from those involving the internal states. Besides the $32$ further steps there are
\begin{enumerate}
\item three direct additions on the first $N-1$ pairs, each of touched fraction at most one,
\item at most eighteen additions with one side of fraction at most $\sigma$,
\item other additions with sum of square roots of touched fractions below $.004$.
\end{enumerate}
There are at most $2^{22}\rho^4$ steps and $2^{10}\rho^2$ control bits per row.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:refined_schedules_for_large_block_multipliers} use $142$ in place of $78.4$, $g:=51$, $t_1:=5.2$, $t_2:=6.2$ and $t_j:=5\sqrt j$ for every $j\ge3$. We still have $i\ge80$, with $142\le Q/r\le142\sqrt{4097/4096}$, giving the asserted ratios. Keep the top band. The one-sided tail estimate in Lemma~\ref{lem:phase_lengths} applies at both new thresholds by substitution in its integral bound for even sizes above $2^{100}$. At the second flip the marked size is at most $16\cdot.21\exp(-2t_1^2)/t_1<2^{-78.6}$. At the remaining internal positions the sum of the $b$-th powers is at most
\[
 1152(128\cdot.21\exp(-2t_2^2)/t_2)^b+
 \sum_{j\ge3}2n_j(64j\exp(-50j))^b
 <\begin{cases}2^{-98}&b=1,\\ 2^{-44}&b=1/2.\end{cases}
\]
Here $n_j$ is unchanged. Use ratios $192(4/3)^b\exp(-50b)$ through $i$ and $2^{14}(4/3)^b\exp(-50b)$ from $i+1$ onwards. This proves the size assertion.

In the three rise estimates of that proof substitute the new thresholds, using $c,d,w,K_2$ from there. Before entry rises the bounds divided by $r$ are at most
\[
 \begin{aligned}
 &\max\{10.56,.12+t_2+(t_2+t_3)/8+(t_3+t_4)/(64(1-w/8))\} \le10.56,\\
 &(18t_2+4t_3/(8-w))/\sqrt{K_2}<.6446,\\
 &(18ct_3/(1-cw)+4dt_3w/((8-w)(1-dw)))/\sqrt{K_2}<.0619 .
 \end{aligned}
\]
Including entry rises the respective bounds are $10.57,.645,.062$, giving string lengths at most $21136r$ and $8127r$, including the roots. Thus
\[
 10.57\log(21136\exp(1)/10.57)+.707\log(8127\exp(1)/.707)+.01<142.
\]
This includes the positions and fixed bits as there, and $51(10.57r+1)<3.8Q$.

Write $F,U,V,G$ as in Lemma~\ref{lem:storage_for_paired_multiplier_schedules}. In its exact procedure split every update involving both $F$ and $U$ into two successive additions. They have the same destination and neither reads that destination. In each of the two batches of pairs there are now three additions involving $F$, five involving $U$ and four involving $V$. For the latter nine, one side consists entirely of internal states. By Lemma~\ref{lem:internal_states_between_marked_visits} a sweep now has sum of square roots at most $\eta:=2\sqrt\sigma+2\cdot2^{-44}/(1-1/\sqrt2)$ in the units there. Counting the three direct steps on the last pair and all sweeps gives
\[
 3/\sqrt N+(1+1/\sqrt N)8\eta/\sqrt2<.004.
\]
The coordinate changes are unchanged. The six extra additions from splitting fit the step bound since the number is at most $128(2^{12}\rho^4+1)+6$. The same control bits suffice.
\end{proof}

\begin{lemma}\label{lem:narrow_row_transfers_with_exact_children}
Use the parameters and exact child hypothesis of Lemma~\ref{lem:exact_single_transform_from_triangular_batches} below. Put $F:=19.80$. Suppose that on each of the $\nu$ rows a transfer $T_i$ as in Lemma~\ref{lem:small_internal_states_for_exact_recovery} goes from one control set to a disjoint control set, and either all source fractions or all destination fractions are at most $\sigma:=2^{-78}$. With the same exact children, the product of $I+T_i$ costs at most
\[
 10\cdot2^{-39}\sqrt\nu\cdot 2^F B R+x^{1/4}
\]
per entry. The auxiliary bits of Lemma~\ref{lem:exact_single_transform_from_triangular_batches} suffice. This estimate uses no triangular child.
\end{lemma}
\begin{proof}
First suppose the sources are small. Use all $\nu$ rows and assign unused controls to the destination side. Partition the control tuples by their set $S$ of destination rows. Write $H_S$ for this part, $n_S:=\nu-|S|$, $D_j$ for the total number of control tuples of weight $j$ and $D_*:=\sum_jD_j$. By counting source coordinates,
\[
 \sum_{j=0}^{\nu}(\nu-j)D_j\le\sigma\nu D_*.
\]
Keep the data factor common throughout. The $T_i$ have the subset transitions of Lemma~\ref{lem:subset_shears_for_commuting_transfers} and commute on different rows.

Take the largest admissible $q=ap^b\le2^{-39}\sqrt\nu$ with $1\le a\le p$, so $q\ge2^{-40}\sqrt\nu$. Use the construction of Lemma~\ref{lem:subset_shears_for_commuting_transfers} at order length one, with $q$ signals and extension degree $f:=\lceil\log(4\nu)\rceil$. Its initial scalar map and global interval calculation produce the first $n_S+q$ prescribed rows of $Mw$ there, including the $n_S$ zeros. The interval calculation uses at most $1.001q$ times the cost per entry of an exact traversal sum, including rounding. The logarithmic bound on $q$ needed for nontrivial orders plays no role.

In the increasing solve, aggregate the contributions from incoming columns before solving for the free columns. At each $S$ we need these contributions on just the first $n_S+q$ rows of $M$ and its last $q$ rows. Indeed subtracting the former from the prescriptions and using the invertible submatrix on the free columns gives all their entries. Add their contributions on the last $q$ rows to obtain the returns. Only the $n_S$ outgoing entries need to be passed up to the next weight, since the last $q$ free columns have no outgoing transfers.

From weight $j-1$ to $j$ put $n:=\nu-j$. The aggregate map on controls and field coordinates has sides
\[
 f(n+1)D_{j-1},\qquad f(n+2q)D_j.
\]
Its entry from the outgoing column $i$ at $S\setminus\{i\}$ to a required row $a$ at $S$ is the multiplication matrix of $M_{ai}$ times $T_i$ restricted to this edge. For fixed $i,a$, a pair of field coordinates and a term of $T_i$, this is one weighted partial permutation times its phase product. Indeed the subset update is injective and the source column and destination row can be positioned separately on each subset. The total list count is at most
\[
 \nu(\nu+2q) f^2 2^Q\le 2^{2.345s}
\]
since $s\ge512k$, $Q\le2.34s$ and $k\ge2^{1001}$. Each list has at most $3.8Q\le9s$ phases. Thus after padding to the larger side use the exact traversal construction of Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} at cost $2^F BR+x^{1/8}$ per entry, including on the interval calculation. Indeed the width and direct sparse estimates in the proof of Lemma~\ref{lem:exact_single_transform_from_triangular_batches} use only the parameters, list bounds and exact child hypothesis. The controls may be relabeled freely because all sparse maps are evaluated directly.

Summing the two sides over $j=1,\ldots,\nu$ and dividing by $qfD_*$ gives a relative volume at most $2\sigma\nu/q+2$. Use the same complete batches of $qf$ copies as in Lemma~\ref{lem:subset_shears_for_commuting_transfers}, with rounding factor at most $1+2^{-12}$. Hence the coefficient on the traversal cost is at most
\[
 1.001q+(1+2^{-12})(2\sigma\nu/q+2)
 <10\cdot 2^{-39}\sqrt\nu .
\]
All scalar maps and additions, even computed directly on sides at most $2\nu f$ at each subset, cost at most $2^{20}\nu^4$ per entry. With the traversal remainders these fit $x^{1/4}$ since $\nu\le2^k$ and $x\ge2^{k^2}$. The weight calculations use ordinary circuit wires. The coefficient and $qf$ registers are the ones of Lemma~\ref{lem:subset_shears_for_commuting_transfers}, and every exact child restores its registers.

If the destinations are small, use this factorization for the transposed product and transpose the resulting sequence of linear maps in reverse order. Do this before implementing each traversal sum. Transposing a term reverses its partial permutation and reflects both frequencies of each paired symbol, preserving that symbol by bilinearity. Thus both the interval sums and the rectangular maps in reverse have the same list and width bounds. The transposed scalar maps have the same direct allowance. Additions where wires were copied, including the branches for outgoing entries and returns, also fit $2^{20}\nu^4$ per entry by the same side bounds and at most $\nu$ weights. This gives the claimed forward product in this case as well.
\end{proof}

\begin{lemma}\label{lem:exact_single_transform_from_triangular_batches}
Use the weighted model of Theorem~\ref{thm:positive_weight} at $m\ge T_*$ with $\varpi\le 2^{1.1\mathcal L_4(m)}$. Suppose for $\sqrt m\le2b\le m$ we have triangular batches of cost at most $U\sqrt b$ per entry with ordered length at most $2^{(\log m)^{1/3}}$ and at most $2^{-100}(2b)$ other occupied bits. Suppose exact single transforms needed at widths $m^{1/3}\le v\le m/2$ cost at most $B\sqrt v$ per entry. Then the exact single transform at $m$ costs at most
\[
 \sqrt m(.5B+2^{23.45}U+1)
\]
per entry.
\end{lemma}
\begin{proof}
Put $K:=\lfloor\sqrt{\log m}\rfloor$ and $\delta:=2^{-K/3}$. Split the axes at the first index reaching total width $\delta m$. This first part has width at most $2\delta m$, since each axis has width at most $\log\varpi\le\delta m$. For either part of width $x$ take $\gamma:=36500$. Use Lemma~\ref{lem:active_row_fractions_in_batched_updates} with $\theta:=\gamma 2^{-37}$ to choose $\nu$ and $q_*$ at the following $k$, and put
\[
 k:=\lfloor\sqrt{\log x}\rfloor,\quad 2^{k-2}<\nu\le2^k,\quad R:=\sqrt{x/\nu},\quad
 s:=2^{410}\lceil512k/2^{410}\rceil,\quad Q:=\lfloor2.34s\rfloor .
\]
Since $x\ge\delta m$, we have $K-1\le k\le K$, $k^2\le\log x\le\log m\le(k+2)^2$ and $k\ge\mathcal L_3(m)^3\ge2^{1024}$ since $\mathcal L_4(m)\ge1024$. In particular $\varpi\le2^{1.1\mathcal L_4(m)}\le k^{.4}$.
Apply Lemma~\ref{lem:small_internal_states_for_exact_recovery} on $\nu$ rows of $\rho^2$ blocks each, using Lemma~\ref{lem:grouping_and_rounding_paired_axes} with $\Lambda=27$. Indeed $s/8.50\le\rho\le s\le513k$ since $Q\ge2.33999s$, and $R^2\ge 2^{k^2-k}\ge s^2\varpi^{20}(1+e)^2$.
Write $\beta:=\log|L_0|$ and $b:=\rho^2\beta$. Then
\[
 R^2/4096\le b\le .501R^2 .
\]
The half width $b$ and every width $v$ used by Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} lie in
\[
 [2^{-404}R^2/\varpi^8,2^{38}R^2]\subseteq[\sqrt m,m/2],
\]
by $e27^e\le\varpi^8$, $9<27$, the joint width bound in Lemma~\ref{lem:ordered_cyclic_prefix_with_mixed_digits} and $2^{31}\cdot.501\cdot8.50^2<2^{38}$. For the lower endpoint use $k^2-k-404-3.2\log k\ge(k+2)^2/2$.

For the eighteen additions with small source or destination side in Lemma~\ref{lem:small_internal_states_for_exact_recovery}, use Lemma~\ref{lem:narrow_row_transfers_with_exact_children} with $F:=19.80$. The coefficient of $B\sqrt x$ from these additions together is at most $180\cdot2^{-39}2^{19.80}<.01$.

Partition each remaining transfer step by its active rows as in Lemma~\ref{lem:positive_row_steps}. On a part with $d$ active rows take the additions $I+T_i$ and the spaces $H_S$ as in Lemma~\ref{lem:positive_tree}. For an individual transfer apply Lemma~\ref{lem:padding_one_half_of_a_transfer_row}, changing only the first halves and evaluating the translated partial permutation sum directly at fixed first frequencies. Only this row's data and controls and common auxiliary registers are involved. Use actual factors of side $|L_0|^{\rho^2}$ for the padded register, swapping the first halves into its assigned coordinates, ignoring padding in the phases and undoing the swaps. The control restrictions and weights are independent of the other rows. The padded register and the other auxiliary registers are restored on the ordered diagonal.
On the three direct steps on the first $N-1$ pairs in Lemma~\ref{lem:small_internal_states_for_exact_recovery}, called main steps here, pad $d$ as in Lemma~\ref{lem:active_row_fractions_in_batched_updates} and take $q=q_*$. Thus $d\ge q_*^2>\nu^{1/4}$ after padding. On the other steps, for small parts $1\le d<\nu^{1/4}$ use the exact calls at $b$ directly on each active row. The cost per entry on the part is at most
\[
 \nu^{1/4}(2.01BR+x^{1/8})
\]
since $2\sqrt{.501}\le 2.01$ and the direct control and scaling costs, bounded by $2^{Q+4}\varpi$, fit $x^{1/8}$.

On other steps with $d\ge\nu^{1/4}$ put $q_0:=1.25\gamma 2^{-37}\sqrt d$. Bracket $q_0$ by successive distinct positive values $q_-,q_+$ of $ap^j$ with $1\le a\le p$ and $j\ge0$ integral. Their ratio is at most two. Either choice, and also the choice $q_*$ on the main steps, satisfies
\[
 2^{-37}\sqrt d\le q\le\sqrt d,\qquad
 \ell_{\rm ord}\le2^{(\log m)^{1/3}}\le2^{k/16}\le 2^{-40}q
\]
for the supplied ordered length at $b$.
Use this same triangular batch of width $b$ and cost per entry at most $U\sqrt{b/2}$ on every active row in the individual call. Change explicitly into and out of the verification basis for the complete individual call. This gives $Y_i$ of Lemma~\ref{lem:subset_shears_for_commuting_transfers} with individual parameter
\[
 I\le 2U\sqrt{b/2}+8\varpi\ell_{\rm ord}+2^{Q+4}\varpi
 \le 1.002UR+x^{1/8}.
\]
Indeed there is one Fourier change per endpoint entry. The inverse uses reflection and normalization. A dense basis change at each end and the middle control sum, padded to the larger side, fit the two remaining terms even after doubling to use the normalization $I/2$. The error is strictly forward in the common order, has the prescribed source and destination, and commutes with all other $T_j$ since those exact operators use only their own rows and leave every auxiliary factor fixed.

Use the relative row index of Lemma~\ref{lem:subset_shears_for_commuting_transfers} in the global calculation, with the degree cutoff $q-1$. Use the shorter intervals there for the local calculations when $h>1$. For its traversal sums use exact changes in Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} with exact placements. To see that this applies, decompose the coefficient matrices into at most $3\nu^{1.5}(k+2)^2<\nu^{1.55}$ weighted partial permutations in total as in Lemma~\ref{lem:sparse_map_cost_for_full_traversals}, since each power used is at most $q\le\sqrt d$. Include the restricted row controls in the partial permutations. This gives at most
\[
 \nu^{1.55}2^Q\le2^{2.345s}
\]
lists of at most $3.8Q\le9s$ phases, since $s\ge512k$. Each successive digit power uses the full pencil on each retained signal coordinate. For the local intervals, mask the inputs outside their union and at each right endpoint. Since every term increases the weight by one, this implements exactly the required restrictions even on adjacent intervals, with zeros and wiring on the full array and no additional padding. The coefficient permutations can stay in the control factor of Lemma~\ref{lem:cyclic_phase_cost_with_mixed_prefixes}, since the sparse maps here are evaluated directly. The cost per entry of each traversal sum is at most
\[
 A:=2^F BR+x^{1/8},
\]
since $2^{17.21}s\sqrt\beta\le 2^{17.21}\cdot8.50\sqrt{.501}R$ and $17.21+\log(8.50\sqrt{.501})<19.80$. For the sparse and other operations use direct evaluation. Indeed $D:=2^{14}3^e s\le2^{24}k\varpi^{1.6}\le k^{1.82}$, so $2^{160}s^{40}(1+\varpi2^D)\le x^{1/8}$. The fixed scalar maps of Lemma~\ref{lem:subset_shears_for_commuting_transfers} cost at most $2\nu(k+1)\le x^{1/8}$ each per entry.

For each such $q$ use Lemma~\ref{lem:subset_shears_for_commuting_transfers} directly. Its interval calls are exact, and its individual calls use the common order just described. The complete exact action restores all auxiliary factors including that order. The cost per entry on the part is at most
\[
 .668q A+40q+(d/q)(1.001I+8(x^{1/8}+1)).
\]
On the other steps use the cheaper bound. It is at most the convex average with mean $q_0$ for $q$. The corresponding mean of $1/q$ is
\[
 \frac{q_-+q_+-q_0}{q_-q_+}
 \le \frac{(q_-+q_+)^2}{4q_-q_+q_0}\le\frac{1.125}{q_0}.
\]
This is only an estimate of the minimum, so one fixed choice suffices for all inputs to the part. Since $2^{50}\sqrt\nu x^{1/8}\le x^{1/4}$, the cost is at most
\[
 \sqrt d R(.668\cdot1.25\gamma\cdot2^{F-37}B+
 1.001\cdot1.002\cdot1.125\cdot2^{37}U/(1.25\gamma))+x^{1/4}.
\]

Average over parts as in Lemma~\ref{lem:positive_tree}, leaving the $32$ further steps separate. On the main steps sum the bound before averaging in $q$, using $q_*/\sqrt\nu\in[.999999\theta,\theta]$ and $\sum\E[d]/\nu\le3.0001$ since each padded value is at most $\nu$. On the direct steps on the last pair and the internal sweeps $\sum\E[\sqrt{d/\nu}]\le.004$ by Lemma~\ref{lem:small_internal_states_for_exact_recovery} and concavity. The remainder per main step also fits $x^{1/4}$ since $\nu/q_*\le 2^{37}\sqrt\nu$. Small parts and all remainders, including signs, unpaired axes and exterior monomials, cost at most $.0001(1+B)\sqrt x$ per entry, since
\[
 2^{22}\rho^4(2.01\nu^{1/4}BR+2x^{1/4})+
 2^{24}(1+\rho)^4+8\varpi^2+32\nu\le .0001(1+B)\sqrt x .
\]
The complementary part supplies at least $\delta m$ bits of independent inputs. Even adding the padded row, ordered batch, cells, controls and all other spaces of Lemmas~\ref{lem:active_involution_product_cost} and~\ref{lem:cyclic_phase_cost_with_mixed_prefixes} gives extra log cardinality at most
\[
 \begin{aligned}
 &4R^2+k+2^{42}s^2\beta+2^{2D}+2^{12}\nu\rho^2+
 2^{10}\nu^{2.701}(1+k)\\
 &\qquad\le 2^{50}R^2\le \delta m/2 .
 \end{aligned}
\]
Indeed $s^2\beta\le.501\cdot8.50^2 R^2$, $D\le k^{1.82}$, $R^2\ge2^{k^2-k}$ and $k\ge K-1$. These factors are fixed for the full part of width $x$, carrying unused registers identically on each active set. Use all complete batches and pad the last with zeros, costing a factor below $1.001$. The two square roots sum to at most $(1+\sqrt{2\delta})\sqrt m\le1.001\sqrt m$. After division by $\sqrt m$ the coefficient of $B$ is at most
\[
 1.001^2(.0001+.01+(3+.004\cdot1.25)\cdot.668\gamma\cdot2^{F-37})<.5 .
\]
The coefficient of $U$ is bounded by
\[
 1.001^3\cdot1.002\frac{2^{37}}\gamma
 (\frac{3.0001}{.999999}+\frac{.004\cdot1.125}{1.25})
 <2^{23.45} .
\]
\end{proof}

\subsection{One exponent per column occurrence}

\begin{lemma}\label{lem:polynomial_for_cyclic_phase_lists}
Let $\ell=2$ in odd characteristic and $\ell=3$ in characteristic two.
Put $s\ge2^{990}$ integral, $\kappa:=21s$ and $w:=24s$.
There is a polynomial on $w$ slots and $\kappa$ columns with at most $2^{8.87s}$ indexed monomials.
Each monomial uses at most one variable per slot and has multiplicities $1+\ell c_j$ in the columns, with $c_j\ge0$ and $\sum_j c_j\le s$.
All occurrences use exponent one.

Substitution of $1-\mathcal R$ for each variable gives one plus an error admitting at most $2^{7.90s}$ labels.
Each label specifies $m=s+1+h$ distinct slots with their columns in nondecreasing order, where $0\le h\le\lfloor s/16\rfloor$.
For $h<\lfloor s/16\rfloor$ at most $2^{6.15s+20h}$ labels occur.
A term is a product of erasures $\mathcal R$ on the specified slots times scalar coefficients and polynomials on disjoint blocks of at most thirteen other slots each, with prescribed column per slot.
This holds with matrix substitutions commuting between different slots.
\end{lemma}
\begin{proof}
For each $i\ge0$ there is a multilinear polynomial $M_i$ on $\ell i+1$ positions, supported on monomials of degree $1$ modulo $\ell$, such that $M_i(1-\mathcal R)$ agrees with one through degree $i$ in the erasures.
To see this, sample a multilinear polynomial $f$ of degree at most $i$ on all Boolean vectors of weights
$h,h+\ell,\ldots,h+\ell i$ in $n\ge\ell i+\max(1,h)$ positions, with $h\ge0$ integral.
These samples determine $f$.
Indeed assume the samples vanish and induct on $i$, starting with constants.
Take the difference between settings $10,01$ on two positions.
It has degree at most $i-1$ and vanishes on weights $h',h'+\ell,\ldots,h'+\ell(i-1)$, where $h'=h-1$ for $h\ge1$ and $h'=\ell-1$ for $h=0$.
Since $n-2\ge\ell(i-1)+\max(1,h')$, the difference vanishes identically.
Thus $f$ is symmetric.
Its values on weight $u$ are a linear combination of $\binom uj$ for $0\le j\le i$.
The evaluation determinant at the given weights is $\ell^{\binom{i+1}2}$, by the Vandermonde formula over the rationals and reduction of the integer determinant.
It is invertible.

Take $h=1$, $n=\ell i+1$.
Evaluation at the zero vector is a linear combination of the samples.
Use the coefficient of the sample on support $V$ as the coefficient of $\prod_{v\in V}z_v$ in $M_i$.
Testing on the squarefree monomials of degree at most $i$ proves the erasure identity.

Use $\Delta_0:=M_0$ and $\Delta_i:=M_i-M_{i-1}$ for $i>0$, embedding the shorter polynomial on the first positions.
Sum over $i_1+\cdots+i_\kappa\le s$ the products of these differences on successive blocks of lengths $\ell i_j+1$ in column order.
Ignore final unused slots.
There are at most $2^{\ell i}$ possible monomials per block since the last position is determined by the other positions.
Thus $\binom{22s}s2^{3s}<2^{8.87s}$ suffices by the binomial bound with success probability $1/22$.
The multiplicities follow from the supports.
After substitution a block of index $i$ has no terms below degree $i$.
Induct on the column count with any remaining budget $a\le s$.
For first index $i\le a$ the remaining product sum equals one through degree $a-i$ by induction.
Multiplying by the first difference and summing over $i$ now gives $M_a$ through degree $a$.
This proves the identity through degree $s$.

Write $F$ for the product sum on any remaining columns and budget $a$.
Subtract one by the identity
\[
 F-1=(M_a-1)+\sum_{i=0}^a\Delta_i(F_i-1),
\]
where $F_i$ is the remaining sum after using the first block of index $i$.
Iterate to a final block $M_a-1$ and expand this block completely in erasures.
Each monomial has at least $a+1$ erasures.
Mark its first $a+1$, recording the full monomial in at most $2\cdot8^a$ ways.
All other blocks are earlier differences, and their indices together with $a$ sum to $s$.

Leave index zero unexpanded.
For $i\ge7$ record the full erasure monomial in at most $2\cdot8^i$ ways and mark its first $i$ erasures.
For $1\le i\le6$ mark the first $i$ erasures, also marking the next one if present until a total of $\lfloor s/16\rfloor$ extra marks has been reached in column order.
Record the marked positions in the block and collect the remaining polynomial.
Before the limit a block without an extra mark has at most $\binom{3i-2}i$ choices since erasure degree $i$ can only come from $M_{i-1}$.
After the limit there are at most $\binom{3i}i$ choices since the first $i$ erasures still avoid position $3i+1$.
With an extra mark there are at most $\binom{3i+1}{i+1}$ choices.
Where a full monomial is recorded leave any further erasures as singleton factors.

For $h$ extra marks the count is bounded by
\[
 \kappa z^{-s} y^{-h}\frac{2}{1-8z}
 (1+\sum_{i=1}^6 z^i
 (\binom{c_i}i+y\binom{3i+1}{i+1})
 +\frac{2(8z)^7}{1-8z})^{\kappa-1}.
\]
For all $h$ take $(z,y,c_i)=(.0135,.035,3i)$, giving logarithm below $7.892s$ including the sum over $h$.
For $h<\lfloor s/16\rfloor$ use $(.0317,2^{-20},3i-2)$ to get logarithm below $6.15s+20h$.
\end{proof}

\begin{lemma}\label{lem:tagged_marker_paths_for_cyclic_phases}
Use $s,\kappa,w$ of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} with $2^{410}\mid s$, and put $R_0:=2^{-392}s$, $\eta:=\lceil .0001s\rceil$.
On $R_0$ one-bit markers per slot there are $2^{w+\eta}$ paths with $4\eta$-bit tags as in Lemma~\ref{lem:mixed_partial_markers}.
Each path chooses one row per slot and raises all its chosen bits.
At least $.999$ of the sources admit a chosen path that is the unique path of its tag into its target.
Their one-fractions in every slot are in $[.4999,.5001]$.
At every word with fractions in $[.4998,.5002]$ and for any $m\le1.1s+1$ marked slots, at most $2^{1.12s}$ paths choose zeros outside the marked slots, and likewise for ones.
On each interval of $n$ slots at most $2^{n+.15s}$ path restrictions occur.
\end{lemma}
\begin{proof}
For completeness use the sampling of Lemma~\ref{lem:mixed_partial_markers} on $512$ consecutive parts of nearly equal size.
In a part of length $l$ sample a list of $2^{l+\eta}$ independent uniform paths.
Given these lists, sample each global path independently by an independent uniform list choice per part and give it an independent tag.
The restriction bound follows from $2\lceil w/512\rceil+512\eta<.15s$.

For two global paths with $U$ agreements the overlap moment is at most
\[
 \prod_{\rm parts}((1+1/R_0)^l+2^{-\eta})
 \le \exp(w/R_0+512\cdot2^{-\eta})<2^\eta,
\]
by separating equal list choices.
At a uniform source a first path acts with probability $2^{-w}$ and then the second acts backwards at its target with probability $2^{U-w}$ for fixed paths.
Including equality of tags, the expected fraction of sources having any such conflict is below $2^{-\eta}$ by the union bound.

Outside a fraction $2w\exp(-R_0 10^{-12}/2)<.0001$ of sources each slot has zero-fraction at least $(1-10^{-6})/2$ and at most $(1+10^{-6})/2$, by the binomial tail bound.
At a fixed such source the mean number of acting list entries in each part is at least $2^\eta(1-10^{-6})^w>2^{\eta/2}$.
By the variance bound all counts reach $.9999$ times their means except with probability $512\cdot10^8 2^{-\eta/2}<.0001$.
Then each global sample acts with probability at least
$2^{-w}(.9999)^{512}(1-10^{-6})^w>2^{-w-\eta/2}$, so the probability of no success is below $.0001$.

For any wider test word and any subset of $b$ slots in a part the count $X$ of list entries choosing only zeros there has mean at most $H:=2^{l+\eta}(.5002)^b\ge2^\eta$.
Hence $\Pr[X>2H]\le\exp(-(2\ln2-1)H)$ by the moment of $2^X$.
The same holds for ones.
On lists passing all tests, each global count outside the $m$ slots has conditional mean at most
$2^{w+\eta+512}(.5002)^{22.9s-1}<2^{1.115s}$.
The probability of exceeding $2^{1.12s}$ is at most $\exp(2^{1.115s})2^{-2^{1.12s}}$.
There are at most $2^{R_0w+w+11}$ tests altogether, so failures have probability below $.0001$.
Charging total loss in case of failure and averaging gives the assertion.
\end{proof}

\subsection{Cyclic phase sums}

\begin{lemma}\label{lem:shared_computation_of_cyclic_phase_lists}
Let $k\ge2^{1001}$ be integral, $s:=2^{410}\lceil k/(16.55\cdot2^{410})\rceil$, $\kappa:=21s$, $w:=24s$.
Use the cyclic phase setting of Lemmas~\ref{lem:positive_row_lists} and \ref{lem:positive_row_share} with $\Lambda:=42$, $\varpi=\ell^e$, $\varpi^2\le \kappa$, including divisibility of the initial multiplicities by $\Lambda^e$.
Allow $2^{17.22s}$ initial lists with at most $2.35s$ phases each, with weighted partial permutations on the original controls.
For the phase calculations use $L_0$ as given and, for $1\le t<e$, replace the group at depth $t$ by $L_t^2$.
Write $\beta'_0:=\log|L_0|$, $\beta'_t:=2\log|L_t|$ for $t>0$ and $u_t:=4\kappa^2\beta'_t$.
Put $a_0:=1$ and $a_t:=2\cdot6^{t-1}$ for $t\ge1$.
At each depth $0\le t<e$ use widths $\mu u_t$ with $\mu=1,2^{-384}$ or $Y_{32}(77/(4096\cdot42))^2$ as in Lemma~\ref{lem:direct_assignment_node_cost}.
For exact or triangular changes with weighted per-entry costs $W_{t,\mu}$ put $Z_t:=\max_\mu W_{t,\mu}/\sqrt\mu$.

The weighted Fourier charge per entry is at most $2^{38.70}\sum_{t<e}a_t Z_t$.
Sparse calls have degree at most $2^{1.941k}$ and summed relative volume at most $2^{250}\kappa^{72}$.
Other weighted work is bounded by this same expression.
Besides the sparse implementations and one child space per depth and width, at most $2^{70}u_0+2^{1.941k-2}$ additional occupied bits suffice.
All sparse maps are implemented exactly.
The triangular order is the product of the supplied orders and the frequency and control restriction conclusions of Lemma~\ref{lem:positive_row_share} hold.
\end{lemma}
\begin{proof}
Here $s>2^{990}$ and $16.549s\le k\le16.55s$.
Pad every phase list with identities to $\kappa$ columns.
Reserve the rows of Lemma~\ref{lem:cell_placements_for_layered_digits} for $m:=32$, $u:=77s/4096$, with their local markers.
Separately provide the binary markers of Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases} on the first $R_0:=2^{-392}s$ rows per slot.
For a prescribed row number take that row in each layer, possible since $R_j\ge u>R_0$.
Thus the packed operations use disjoint concatenations of cells, one per binary marker, and all other rows are left unchanged there.
At fixed frequency substitute $\mathcal B_j=\upsilon_j(I-\mathcal R_j)$ in Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}, on the selected row of each slot.
Use the digit of side $d$ and rank $r'$ of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}, including its integral realization and rank factors at the two packed ends.

For each indexed monomial multiply by $\prod_j \upsilon_j^{-\ell c_j}$.
As in Lemma~\ref{lem:positive_row_lists}, each of at most $s$ occurrences becomes a tuple of phases one order lower, negating the first argument.
Omit corrections of padded identities and preserve the order of the other occurrences, including repetitions.
At depth zero subdivide each occurrence into $21$ phases by joining consecutive pairs of the $42$ parts.
This gives one list of at most $21s$ phases on $L_1^2$ when $e>1$.
Thereafter subdivide into $42$ phases each time, in parallel on the two factors, using the balanced split of Lemma~\ref{lem:mixed_packets} into two lists.
At depth $e$ use trivial phases.
In the pruned ordered forest a vertex is the parent of one such tuple.
The newest vertices are the leaves.
Initially there are at most $s$ vertices, all leaves.
For each subsequent split proceed as follows.
In cyclic depth-first order some interval of half the size rounded down has half the leaves rounded down, by averaging and sliding one place.
Retain the original linear order within each part.
Each of the two parts keeps its leaves and their ancestors, requiring at most $2e$ extra vertices.
Thus each retained forest has at most $s/2$ leaves giving at most $\kappa$ phases.
Its size stays at most $s+4e+2$ since at most $s$ vertices are added before each split.
Its internal vertices number at most $s/2+4e+3$, since the old vertices in either part number at most half the old size plus one.
Signs are fixed by depth.

The first list after depth zero is determined by the multiplicities on the at most $2.35s$ original phases, giving at most $\binom{4s}s<2^{4s}$ choices per original list.
At subsequent depths the number of possible forests per original list is at most $2^{5.86s}$.
Indeed assign weight $b:=.036$ per leaf and $a:=b/((1-b)^{-42}-1)$ per internal vertex.
A rooted tree of any fixed depth has total weight at most $b$, inductively summing over nonempty sequences of subtrees in nondecreasing subdivision order. The bound uses at most $42$ choices per part label and applies also at the first subdivision with $21$ parts.
There is a sequence of roots per original phase.
At fixed depth this bounds the count by
$a^{-s/2-4e-3} b^{-s/2}(1-b)^{-2.35s}<2^{5.86s}$ since $e\le(\log \kappa)/2$.
Thus the list count is at most $2^{23.08s}$.

Use the pairings of Lemmas~\ref{lem:grouped_walsh_operations_with_marker_rises} and \ref{lem:positive_ternary_share} throughout.
For commuting cross-families, attach signed flips and use the half anticommutator in odd characteristic.
In characteristic two attach a rise to one side and a fall to the other and use the commutator on fresh bits, since $\operatorname{comm}_{\partial_i^+}(\partial_j^-)=\delta_{ij}I$.
After the first subdivision pair by each of the two child codes separately.
Attach the two corresponding flips or falls to the direct term, using a single flip or rise per distinct code on its child side.
The child phases are scalar on the frequency diagonal, so the two pairings work in succession outside all assignments.
First sum the direct assignments, retaining the correction selections in each term. Then pair that single sum successively with the two child sums. The pairings require two and four child calls and four direct applications, as in Lemma~\ref{lem:mixed_packets}.
At depth zero use just one pairing, with two child calls and two direct applications. The child controls are partial permutations.
At depth $e$ the phases are one and the sum is sparse.

After correction the common product $\prod_j \upsilon_j$ factors out.
Subtract the errors by Lemma~\ref{lem:packed_error_cost_per_assignment}, using the same path as in the direct computation of Lemma~\ref{lem:direct_assignment_node_cost}.
This leaves the required phase times the identity on the cells and digits.
Partition the full marker space into two pieces.
Permute each piece into retained sources of Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases}, leaving unused markers unrestricted.
On each piece the error calculation uses that permutation and its inverse.
For the direct calculation prescribe to each original marker word the path at its image in the corresponding piece, with no need to change the marker word.
Indeed the direct expression only uses the chosen rows and is the identity on markers.
Thus the direct calculation is made just once on the whole space, with the same rows as for the errors.

For a tuple of digits, cells and local markers of cardinality $N$, use $\lceil\log(128N)\rceil$ bits.
Run the calculations separately on complete copies, padding a final incomplete copy with zeros, then restricting its outputs.
Every copy uses the same auxiliary bits and ordered factors.
The child corrections are independent of these assignments and are paired outside the resulting sum.
The volume ratio is at most $1+1/128$.
By the two lemmas the weighted charge per node is below
$(1+1/128)(4\cdot2^{36.686}+40)Z_t<2^{38.70}Z_t$.
There are $a_t$ occurrences at depth $t$ and at most $\kappa^2$ occurrences in all, since $6^e\le \kappa^{(\log 6)/2}$.
The sparse and scalar estimates below, even allowing $\varpi\le\sqrt \kappa$ per scalar and ten gates per pairing, give the stated bounds.
Auxiliary families of at most $2^{32.11s}$ bits per split fit $2^{1.941k-2}$ bits even with disjoint allocation, since $32.11s+260+72\log \kappa<1.941k-2$.
The cells including padding use at most $(1280\cdot2^{32}+1)u_t$ bits at a depth by Lemma~\ref{lem:direct_assignment_node_cost}.
Reuse the same cells across assignments and occurrences on the exact diagonal.
As $\sum_t u_t\le43u_0/41$, all these registers fit $2^{70}u_0$, with marker, digit and rounding bits charged to the other allowance.

Use each supplied order once, repeating the implementation identically over the complementary addresses as in Lemma~\ref{lem:composition_of_triangular_batches}.
All other operations act identically on the ordered factors, so the identities are required only on their common diagonal.
Every branch preserves data frequencies and has one original control factor.
The restriction argument of Lemma~\ref{lem:shared_computation_of_walsh_multipliers} applies, padding the smaller side just once.
No further order is introduced when all children are exact.
\end{proof}

\begin{lemma}\label{lem:packed_error_cost_per_assignment}
In Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} the whole packed error at a node, per assignment, costs at most $20Z_t$ for the Fourier changes.
The sparse operations have degree at most $2^{32.11s}$.
Their number, the number of other scalar or permutation steps and the number of auxiliary families are each below $2^{220}\kappa^{64}$.
Each family has at most $2^{32.11s}$ bits.
\end{lemma}
\begin{proof}
Use the compression, middle and expansion of Lemmas~\ref{lem:packing_row_corrections}, \ref{lem:mixed_packets} and \ref{lem:interval_digits}.
The number $L_*$ of pairs of list and error label is at most $2^{30.98s}$ by Lemmas~\ref{lem:polynomial_for_cyclic_phase_lists} and~\ref{lem:shared_computation_of_cyclic_phase_lists}.
For $h<s/16$ extra marks there are at most $2^{29.23s+20h}$ such pairs.
For $d,r'$ as in that proof, we have
\[
 2^{4\eta+32}
 (\sum_{0\le h<s/16} 2^{29.23s+20h}(r'/d)^{s+1+h}
 + 2^{30.98s}(r'/d)^{s+1+s/16})<1,
\]
since $\log(d/r')>29.248$, $(17/16)\cdot29.248>31$ and $16\mid s$.
For every pair and tag allocate a disjoint interval of digit addresses comprising rank indices in slot order on the $m=s+1+h$ marks and the untouched digits in row order.
Its relative size is $(r'/d)^m$, so these intervals fit.
Use full marker rises on compression and full falls on expansion.
In the middle retain only the assigned target and tag pairs of Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases}.
Each identifies a unique path and its source.
Any other path from a retained source fails this test since only one path was assigned per source.

At that label apply the desired product of phases by the three stages in Lemma~\ref{lem:packing_products_of_walsh_signs} using six changes of width $u_t$.
For the unmarked polynomials in Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}, use two digit-controlled stages as in Lemma~\ref{lem:packing_row_corrections} taking four further changes.
Between them substitute the rank matrix $PQ$ for each erasure.
Indeed $\mathcal R$ is its conjugate by the digit-controlled cell operations, and conjugation preserves the identity.
Apply a scalar digit matrix on each block of at most thirteen positions, of degree at most $d^{13}$.
The labels identify the blocks without using the unmarked digits.
There are at most $2w+20$ middle operations besides the Fourier changes.

For each list and label split the slots into $J:=32$ consecutive intervals as in Lemma~\ref{lem:four_phase}.
Give weight one to every slot and additional weight $\log d$ to each marked slot.
Cut at the first cumulative weights reaching successive thirty-seconds of the total.
Since $177<\log d<178$, an interval of length $n$ with $a$ marks satisfies
\[
 n+a\log d\le (24s+(17s/16+1)\log d)/32+1+\log d\le6.78s.
\]
For an interval cell operation record the list, endpoints, restricted path, marked slots and their columns and the corresponding full digit values.
With $(x,y):=(.12,.02)$ we have $xy(1+x)^{\log d}>1$, hence
\[
 \binom na\binom{\kappa+a-1}a
 \le (1+x)^{6.78s}(1+y)^{24s}<2^{1.86s}.
\]
By Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases} the cell index count is at most
\[
 (w+1)^3 2^{(23.08+.15+6.78+1.86)s}<2^{32.1s}.
\]
Take one term per distinct index, using the prescribed cell operations $\mathcal S_u$ with the rises on these slots.
The separate digit sum carries the remaining rises, the original control, coefficient and one selection factor for each of the $J$ cell indices.
Pair successively with the $J$ cell sums by the identities of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}.
Across different intervals and indices the cell factors commute since a collision gives zero by a repeated rise.
The separate sum has no cell action.
For expansion use falls, the inverse cell operations, the outgoing digits and no original control.
These pairings are valid also for unequal interval boundaries.

Within each cell sum bisect the $2^{32}$ groups of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit} using Lemma~\ref{lem:fourier_volume_and_sparsity_per_node}.
The indices already determine the subsets at each split.
There are at most $4^{32}$ leaves with multiplicity.
One change and its inverse suffice at each leaf, since the common $931$ coordinates per row include all shifts and the characters use only complementary coordinates.
Use width $2^{-384}u_t$, padding with unused cells since $931 R_0w\le 2^{-384}4\kappa^2$.
The two ends use fewer than $2^{35}$ cell sums including repetitions, so the weighted contribution is below $Z_t$.

For clarity, implement the separate digit sum as in Lemma~\ref{lem:interval_digits}.
Fix the interval lengths and marked counts in at most $(w+1)^{64}$ ways.
For the resulting fixed $h$, the pair and tag integer fits in the product of radices $\lfloor(d/r')^{a}\rfloor$ by the packing inequality, allowing a factor two per floor.
In each interval replace the marked digits by their rank indices and the local label digit.
This fits by definition of the radix.
Afterwards assemble the common encoding by a fixed injection on valid tuples using the fixed lengths and counts.
For the local digit key replace the full values in the cell index by the local label digit.
The local map uses the columns of $Q$ on the marked digits and applies the earlier cell selection factor according to the full digits.
Either endpoint has at most $(r')^a$ possibilities by the factors of Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}.
Thus the local degree is bounded by the same $2^{32.1s}$ since $\lfloor(d/r')^a\rfloor(r')^a\le d^a$.
For expansion use the transposed construction with $P^{\mathsf T}$.

Pair the local maps on these disjoint intervals with the central sum carrying the $J$ key selections, the remaining rises, control and coefficient.
Restrict the central sum on both sides to the wider balance test in Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases}.
This does not affect any expanded product on the chosen sources since at most $J+1$ bits change in a slot and $(J+1)/R_0<.0001$.
For expansion read the products backwards from the retained outputs.
Thus one may justify the pairings before imposing the tests.
The central degree on either side is at most $L_*2^{1.12s}\le 2^{32.1s}$ since each allowed path and label fixes all selections.
Each sequence of $J$ pairings uses fewer than $3\cdot2^J$ sum occurrences.
The direction splits belong to the cell sums, and the enumeration of lengths and counts belongs to the separate digit sum.
Thus one may add the two costs.
Including the outer repetitions, both ends, ten steps per pairing and middle operations gives at most
$2^{80}(4^{32}+(w+1)^{64})<2^{220}\kappa^{64}$ since $w+1\le2\kappa$.
\end{proof}

\begin{lemma}\label{lem:layered_ternary_digit_and_erasure}
In the cyclic phase setting of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} or~\ref{lem:cyclic_phase_sums_at_successive_depths}, let a digit have $2m$ ternary positions.
The digit and conjugated erasure of Lemma~\ref{lem:digit_construction_for_cyclic_phases} work with $m$ layers of $r_j:=6\cdot3^{j-1}$ cells respectively and the same scalar rank $2^{2m}$, in all working fields.
Let $t_j$ be the least positive integer $t$ with $\binom{t}{\lfloor(t-1)/2\rfloor}\ge3^{j-1}$. In each layer use a separate marker of $D_j:=11+3t_j$ states for the direct sum.
With one selected row per layer, put the digit in layer one and concatenate the selected cells.
The direct operator $\upsilon(I-\mathcal R)$ with every selected marker raised from zero to one, or a pure rise, has at most $6^{2m}$ labels.
Each labeled term is a product of a shift factor and a character factor.
At fixed frequency all shift factors commute with all character factors, including across different selected rows and lists.
Each factor is a weighted partial permutation there.
The single-direction changes for prescribed digits and the middle conjugation identity of Lemma~\ref{lem:digit_construction_for_cyclic_phases} still hold.
\end{lemma}
\begin{proof}
Orient the ternary digits with edges $v\to u$ when $u-v$ is nonzero and binary modulo three.
Read consecutive pairs, coloring each by its coordinate sum modulo three.
On one pair define an integer alternating function $b$ by giving it value one on $(1,0),(0,1),(1,1)$, minus one on their negatives and zero elsewhere.
The $9$ by $9$ alternating matrix with entries $b(x-y)$ has vanishing row and column sums on each triple
$\{z,z+(1,1),z+(2,2)\}$, by inspection.
Hence the form descends integrally to six coordinates, using the first two unit vectors in each triple as a basis and representing the last by minus their sum.
Write $h(x)$ for the resulting vector.
For any distinct $x,y$ both $h(x)$ and $h(x)-h(y)$ have a coordinate $\pm1$.

Use one copy of this six-dimensional form per possible prefix of the preceding colors in each layer $j$.
Let $B$ be their direct sum and put $h(v_j)$ at the actual prefix in $p_v$, with zeros at the others.
Then $p_u^{\mathsf T}Bp_v=1$ on every edge, since just the first changed pair contributes.
Indeed the previous pairs agree and the changed pair has nonzero color difference.
Use the scalar matrix $(I-\rho)^{\otimes 2m}$ of Lemma~\ref{lem:ternary_digit_for_walsh_phases}, for a three-cycle $\rho$.
Each factor has rank two in every field by the row sum and a unit minor.
Conjugate its factorization by
\[
 \mathcal S_v e_x:=\psi(\lambda,p_v^{\mathsf T}Bx)e_{x+p_v\mu}.
\]
On an edge put $d:=p_v-p_u$.
Then
\[
 \upsilon\mathcal S_u^{-1}\mathcal S_v e_x
 =\psi(\lambda,d^{\mathsf T}Bx)e_{x+d\mu},
\]
since the extra factor is $\psi(\lambda,-\mu)$.
As both $p_v$ and $d$ have a coordinate $\pm1$, each extends to an integral basis with determinant $\pm1$.
The character is invariant along its direction by alternation.
Thus the one-coordinate operations apply over either cyclic radix, and conjugating the displayed edge by $\mathcal S_u$ on the left and $\mathcal S_v^{-1}$ on the right gives $\upsilon I$.

In layer $j$ partition the directions into at most $D_j-2$ classes as follows.
Encode the $3^{j-1}$ prefixes by distinct binary words $a(x)$ of length $t_j$ and weight $\lfloor(t_j-1)/2\rfloor$. For unequal prefixes $x,y$ assign the edge to one of the $3t_j$ functions
\[
 x\longmapsto a(x)_i+c\pmod3,\qquad 1\le i\le t_j,\quad c\in\mathbf F_3,
\]
taking the two prescribed local colors at $x,y$. Such a function exists since two distinct words have a common zero and differ in both orientations. At any shared prefix of two edges assigned the same function, their local colors agree. Hence the form pairs the local letters to zero there by the definition of $b$. Use one of these classes also for zero directions.

For equal prefixes use nine further classes, indexed by $(a,c)\in\mathbf F_3^2$. Put the three changes
\[
 (a,c)\to(a+1,c+1),\quad
 (a,c-1)\to(a+1,c-1),\quad
 (a-1,c)\to(a-1,c+1)
\]
in the indicated class. Every allowed nonzero change occurs once. Different prefixes have disjoint coordinates. For a common prefix let $\epsilon$ take values $0,1,-1$ on $0,1,2$ respectively. The nine values give
\[
 3b(w)=2\epsilon(w_1)+2\epsilon(w_2)+\epsilon(w_1+w_2)
\]
over the integers. On projecting the three directed changes to the first coordinate, the second coordinate or their sum, all nonconstant changes in each projection have the same unordered endpoints. Thus in each of the three alternating matrices with entries $\epsilon(s-t)$ the projected differences of unit vectors are zero or agree up to sign. They pair to zero. By bilinearity this proves that three times the original pairing is zero over the integers, so the pairing vanishes before reduction in every characteristic.

Label by the edge, or one extra symbol for the pure rise with direction zero.
This gives $3^{2m}(2^{2m}-1)+1\le6^{2m}$ choices.
In both factors at each selected marker use the two moves $0\to c$, $c\to1$ with a separate intermediate state $c$ per class.
The shift factor applies the scalar and digit edge and shifts the cells by $d\mu$.
The character factor applies the displayed character without reading the digit.
For a pure rise both leave the digit and cells unchanged.
On a common row distinct classes kill both orders, while equal classes give commuting operations since their directions pair to zero in that layer.
All unselected rows are fixed.
A matched pair therefore gives exactly its labeled term and all cross commutations hold.
\end{proof}

\begin{lemma}\label{lem:layer_sizes_for_the_cyclic_phase_digit}
In the cyclic phase setting of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} the conclusions of Lemma~\ref{lem:layered_ternary_digit_and_erasure} hold with the following digit, rank, layer sizes and label bound.
Let $m:=32$ and let $(n_j)_{j=1}^{32}$ be
\[
 \begin{aligned}
 &(42,42,42,42,42,42,42,42,41,41,41,41,40,39,39,35,\\
 &\phantom{(}35,34,32,29,26,23,20,17,14,12,10,8,6,5,4,3).
 \end{aligned}
\]
Write $t(N)$ for the least positive $a$ with $\binom a{\lfloor a/2\rfloor}\ge N$.
Use
\[
 d:=\prod_j 2n_j,\quad r':=\prod_j(n_j+1),\quad
 r_j:=2n_j2^{j-1},\quad
 D_j:=5+t(n_j)+t(2^{j-1}).
\]
The label count is at most $E:=\prod_j n_j(n_j+2)$.
Each side of each scalar rank factor has degree at most $r'$.
Moreover the prescribed digit operations $\mathcal S_v$ and their inverses admit $2^{32}$ groups.
Within a group the shifts are supported on a common set of $931$ coordinates, and the characters depend only on the complementary coordinates.
\end{lemma}
\begin{proof}
For $n=n_j$ use letters $A_i,B_i$ for $1\le i\le n$, of colors zero and one respectively.
With $J$ the all-ones matrix and $\mathbf1$ the all-ones column, take
\[
 M:=\begin{pmatrix}I&I\\ I-J&I\end{pmatrix}
 =\begin{pmatrix}I&0\\ I-J&\mathbf1\end{pmatrix}
 \begin{pmatrix}I&I\\0&\mathbf1^{\mathsf T}\end{pmatrix}.
\]
This factorization has rank $n+1$ in every field by the identity block and its Schur complement $J$.
Both factors have row and column degrees at most $n+1$.
The off-diagonal transitions are $B_i\to A_i$ and $A_i\to B_l$ for $i\ne l$.
Each changes color.
On the $2n$ unit vectors use the integral alternating matrix
\[
 K:=\begin{pmatrix}0&2I-J\\ J-2I&0\end{pmatrix}.
\]
It pairs the destination with the source to one on every transition, and vanishes on each color separately.

Tensor the matrices $M$ over the layers, taking their displayed rank factors.
In layer $j$ take one copy of $K$ for each prefix of the earlier colors, and put the letter vector at the actual prefix, as in Lemma~\ref{lem:layered_ternary_digit_and_erasure}.
Only the first changed letter contributes to the pairing on an edge.
The vectors $p_v$ and their nonzero differences have a unit coordinate up to sign.
Therefore the conjugation, single-direction and middle identities follow by the same integral calculation.
The full color string determines all prefixes and specifies a coordinate set of size $\sum_j n_j=931$ by taking the indicated color at each prefix.
This proves the assertion on prescribed operations.

To partition the directions in a layer, first take unequal prefixes.
If the letters have equal colors, use one class per color.
Otherwise label all prefixes by different subsets of size $\lfloor a/2\rfloor$ of an $a$-set for $a:=t(2^{j-1})$.
Use a class specified by an element in the subset at the color-zero prefix and outside the subset at the color-one prefix.
Such an element exists.
In any class, whenever prefixes meet their letters have the same color, so the alternating pairing is zero.

At equal prefixes use one class for $B_i\to A_i$, by symmetry of $2I-J$.
For $A_i\to B_l$ label indices by subsets of equal size as above with $a:=t(n)$ and choose an element in the subset at $i$ but outside that at $l$.
For two transitions in this class the source indices are disjoint from the destination indices.
Thus when their prefixes agree the two cross entries of $2I-J$ are both $-1$, and the directions pair to zero.
Assign zero directions to an existing class.
This gives $D_j-2$ classes.
The tensor has $E$ supported entries including all $d$ diagonal entries, so there are at most $E$ labels including the pure rise.
The two marker moves of Lemma~\ref{lem:layered_ternary_digit_and_erasure} now give the claimed commuting factors.
\end{proof}

\begin{lemma}\label{lem:cell_placements_for_layered_digits}
Use Lemma~\ref{lem:layered_ternary_digit_and_erasure} with $m=7$ or Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit} with $m=32$ on $u\ge2^{900}$ slots. Let $E_m$ denote $6^{14}$ or $E$ respectively. Use cells in a common group of width $\beta$.
Provide $R_j:=b_j u$ rows per slot in layer $j$, with
\[
 H:=\sum_{j=1}^m\sqrt{(D_j-1)r_j},\qquad
 b_j:=\lceil1.82H\sqrt{(D_j-1)/r_j}\rceil,\qquad
 Y_m:=\sum_{j=1}^m r_j b_j .
\]
Suppose one row per slot and layer is prescribed by a separate register, unchanged by all summands, with the same prescription for all of them, and the local markers are to be restored.
For a sum of $M$ products of direct operators or identities on the slots with weighted partial permutations on separate controls, seven pieces suffice.
Per piece one uses four Fourier changes of width $Y_m u^2\beta$ and four sparse sums, with separate permutations, restrictions and scalar work.
The sparse degrees and number of fresh selection bits per piece are at most
\[
 M(E_m\prod_{j=1}^m D_j)^u .
\]
This counts all terms before testing any selection bits.
\end{lemma}
\begin{proof}
A local path chooses one row independently in each layer and slot and raises all its chosen markers from zero to one.
Sample $N:=\lfloor .4/\theta\rfloor$ independent uniform paths, where $\theta:=(\prod_j D_j)^{-u}$.
Keep moves whose source has degree one, then keep one such move per target wherever possible.
For a sampled move from a uniform source admitting it, write the two degrees as $1+X,1+X'$.
Another sample has mean incidence at either end at most $C\theta$, where $C:=1.733$, since an agreement in layer $j$ multiplies the probability by $D_j$ and
\[
 \prod_j (1+(D_j-1)/R_j)^u\le\exp(1/1.82)<C .
\]
For its incidence indicators $I,J$ use $(1-I)z^J\ge1-I-(1-z)J$ for $0\le z\le1$.
Condition on the first move, use independence and then convexity on averaging over that move to get
\[
 \E[{\bf1}_{X=0}z^{X'}]\ge(1-C\theta(2-z))^{N-1}
 \ge .9999\exp(-.4C(2-z)).
\]
Integrating and multiplying by $N\theta$ gives an expected retained fraction at least
$.999(\exp(-.4C)-\exp(-.8C))/C>1/7$,
since the contributions $1/(1+X')$ of the source-unique moves sum to at most one per target.
Fix such a sample.
Between retained sources and targets exactly the matched moves remain because every retained source had degree one in the full sample.

Partition the local marker space into seven pieces.
For each piece permute it into matched sources and carry the prescribed rows of cells and digits to the matched rows by conditional permutations within each layer and slot.
Undo these permutations at the matched targets and restore the original local marker words.
Restrict on the two sides to the assigned endpoints.
Between the permutations sum over all sampled paths using a pure rise for every inactive slot.
The matching proves exactness without any test on the prescribed register in these sums.

For each index, sampled path and label word use the two factors of Lemma~\ref{lem:layered_ternary_digit_and_erasure} or~\ref{lem:layer_sizes_for_the_cyclic_phase_digit}, putting the original scalar and control on the shift side.
Use one pairing by the signed flips or rise and fall identity of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}.
Both sparse sums occur twice.
For each shift sum change all the cells in the group together and change back.
At fixed transformed addresses the shifts give characters in $\mu$ and the character sum already uses characters in $\lambda$, hence both give translations of the original data.
The degree bound follows by counting all indices, since each factor gives a partial permutation on the other addresses and $N\le(\prod_j D_j)^u$.
\end{proof}

\begin{lemma}\label{lem:direct_assignment_node_cost}
One direct application per assignment at a node of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} costs at most $2^{36.686}Z_t$ for the Fourier changes.
The sparse maps have degree at most $2^{32.11s}$.
The number of sparse or scalar steps and auxiliary families is at most $2^{145}\kappa^2$, each family having at most $2^{32.11s}$ bits.
The only additional width multiplier is $\mu:=Y_{32}(77/(4096\cdot42))^2<2^{32}$ in the notation of Lemma~\ref{lem:cell_placements_for_layered_digits}.
\end{lemma}
\begin{proof}
Here we use $\kappa$ as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. Divide the slots into $1280$ consecutive groups of $u:=77s/4096$ slots each, padding with unused slots at the end since $1280u\ge24s$.
Use the binary tree obtained by starting with ten levels of bisection and splitting the last $256$ leaves once more. Assign groups to leaves in order, so each node still covers consecutive groups.
Thus $768$ groups are at depth ten and $512$ at depth eleven. Initially keep one index per list and indexed monomial, at most $2^{31.95s}$.
On every marker word use its prescribed path in every group, leaving the word unchanged. At unused padding slots prescribe the first row.
Across groups the products commute even for different indices by disjointness of slots at fixed marker and frequency.
At each split apply the pairing in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. On the right use one term per distinct restriction to this half, keeping the full list and the column and use status on its slots, with the new selector. On the left carry the corresponding selector with the incoming index, scalar, controls and inherited selections. The pairing recovers precisely the incoming sum since its right product is determined by that restriction.
Each child occurs twice per split. In each subtree on $16$ groups only the leftmost leaf can retain an index concerning more than $16$ groups, since a right turn resets the index.
At that leaf pair the inherited factors once more against the distinct keys of its group, using two applications of the group sum and two sparse sums on the inherited side.
The leaves partition into complete subtrees of $16$ such groups all at the same depth within each subtree, so at most
\[
 W_*:=(17/16)(768\cdot2^{10}+512\cdot2^{11})
\]
group sums occur including repetitions.

Apply Lemma~\ref{lem:cell_placements_for_layered_digits} to each group, including all remaining selections in the original control.
For $m=32$ the formulas there and in Lemma~\ref{lem:layer_sizes_for_the_cyclic_phase_digit} give
\[
 Y_{32}=20444527900632,\quad \sum_j b_j<2^{24},\quad
 \prod_j D_j<2^{155},\quad E<2^{297}.
\]
Hence the change width is $\mu u_t$ and the Fourier charge is at most
\[
 W_*\cdot7\cdot4\sqrt\mu\ Z_t<2^{36.686} Z_t .
\]

The column blocks intersecting a consecutive interval of groups, apart from the first and last and a possible unused suffix, have lengths $1\bmod\ell$.
Having recorded the endpoint lengths, suffix and starting column, the number of such compositions is at most $\varphi^{16u}$ for at most $16$ groups, where $\varphi:=(1+\sqrt5)/2$, by induction since $\sum_{i\ge0}\varphi^{-1-\ell i}\le1$.
Use at most $2^{16u}$ further choices for the active slots.
The local key and all path and label choices therefore give at most
\[
 (w+1)^6 2^{23.08s}((2\varphi)^{16}\cdot2^{452})^u<2^{32.11s}
\]
terms before testing selections.
Here the inherited index on the group side concerns at most $16$ groups, and the local path and label choices concern only the current group. Selections and signs are determined by the index.
The groups, seven pieces per group, fewer than twenty operations per pairing and separate reindexings give the remaining counts.
\end{proof}

\subsection{Traversal sums with cyclic phases}

\begin{lemma}\label{lem:separating_cyclic_phases_in_row_traversals}
Use $k,s,\kappa$ and the other parameters of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}.
Set $\nu:=2^k$ and take the first choice of $\rho$ from Lemma~\ref{lem:paired_block_multiplier_schedules} at $Q:=\lfloor .67s\rfloor$.
In the triangular row calculation of Theorem~\ref{thm:positive_rows} suppose $x:=\log|G|\ge \nu \kappa^2\varpi^{20}(1+e)^2$.
Use $\nu \rho^2$ blocks and $\Lambda=42$ in Lemma~\ref{lem:grouping_and_rounding_paired_axes}.
Suppose the pencil coefficient matrices have summed degree at most $\nu^{1.55}$ on at most $\nu^{1.55}$ bits.
Then each traversal sum and its restrictions satisfy the following bounds.
\[
 \frac{2^{-12}x}{\nu \varpi^{21}}\le u_t\le \frac{2^{26}x}{\nu \Lambda^t},
 \qquad
 \frac{2^{-408}x}{\nu \varpi^{21}}\le\mu u_t\le\frac{2^{59}x}{\nu \Lambda^t}.
\]
The weighted Fourier cost per entry is at most $2^{39.70}\sum_{t<e}a_t Z_t$.
Sparse maps have degree at most $2^{1.941k}$ and total relative volume at most $2^{258}\kappa^{72}$.
The other weighted work is bounded by this same expression.
Besides sparse implementations and the child spaces, $2^{70}u_0+\nu^{1.941}$ occupied bits suffice including all controls.
One common product of the orders over the distinct widths and depths suffices throughout the row calculation.
\end{lemma}
\begin{proof}
Write $\beta_t:=\log|L_t|$.
Lemma~\ref{lem:grouping_and_rounding_paired_axes} gives $x/(4096e\nu\rho^2\Lambda^t)\le\beta_t\le .501x/(\nu\rho^2\Lambda^t)$.
Use $u_t=4\kappa^2\beta'_t$ with $\beta_t\le\beta'_t\le2\beta_t$, $e\Lambda^e\le \varpi^7$, $s/20.3\le\rho\le s$, $1\le \kappa/\rho\le21\cdot20.3<2^{12}$ and Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} for the widths.

At a step of the schedule in Lemma~\ref{lem:paired_block_multiplier_schedules} each active row uses at most $2^Q$ terms of at most $2.35s$ phases, including all control transitions.
Thus there are at most $\nu2^Q\le2^{17.22s}$ terms.
Write them as $A_iT_i$, with $A_i$ on original controls and $T_i$ a phase product.
The only non-permutation coefficient is the pencil, so the summed degree is at most $\nu^{1.55}2^{.67s}<2^{1.941k}$.
Separate the two factors by a single pairing as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}, giving the sparse sum of $A_i$ with fresh selection factors and the phase sum of $T_i$ with the complementary partial permutations.
Use Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} for the latter.
Each sum occurs twice and all additional scalar work fits the stated bounds.
The original control restrictions act only in the former sum.
They pass through the other operations to that sum on every branch, padding the smaller side once.
The row, subset and pencil controls and the fresh selection bits take at most
\[
 2^{12}\nu \rho^2+\nu+\nu^{1.55}+2^{17.22s}<2^{1.941k-1}
\]
bits.
All traversal sums and parts use the same set of widths.
Repeating each implementation identically on the complementary child factors preserves the ordered diagonal under all compositions.
\end{proof}

\begin{lemma}\label{lem:selection_operators_in_cyclic_phase_lists}
In Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists} suppose the original partial permutations are identities or products of the selection operators used in the pairings, with fixed scalar coefficients.
This is the phase side of the separation in Lemma~\ref{lem:separating_cyclic_phases_in_row_traversals}.
Keep all selection bits together as one shared binary register $z$.
Apart from the supplied Fourier changes and separate permutations and restrictions, every sparse call can be made on independent slices with ordinary side $N$ satisfying $\log(2N)\le2^{40}\kappa^2$.
At each ordinary input or output there are at most $2^{32.11s}\le 2^{1.941k}$ terms, counting parallel terms before testing $z$.
Each term has a fixed ordinary edge, a translation on the common data and a binary shift of $z$, all independent of $z$.
Its weight may depend on $z$ and is independent of the data.
\end{lemma}
\begin{proof}
A signed flip shifts a prescribed bit with a sign determined by the incoming string.
A rise or fall on a selection bit is a fixed flip with a zero or one weight.
Products retain this form, since each successive weight is evaluated on the original string shifted by the earlier fixed flips.
In contrast keep the path markers among the ordinary coordinates.

Fix the cell addresses separately at each sparse call, in the basis used there.
In Lemma~\ref{lem:cell_placements_for_layered_digits} the shifts give characters of the second phase argument at the transformed addresses, while the character factors use the first argument at the original addresses.
Each is a character of the data frequency and hence a translation of the original data, leaving all cell addresses fixed.
For Lemma~\ref{lem:packed_error_cost_per_assignment} the same argument applies to each prescribed direction and separately to each stage of the middle product.
The digit maps there have no cell action.
All conditional cell reindexings are separate permutations, before or after the relevant changes.
The choice of frozen addresses can therefore differ between calls.

Only the current node's binary markers, local markers and digits need ordinary addresses.
Work separately on complete copies of the tuple in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}, including the zero-padded last copy.
The packed indices and tags replace digit addresses.
Local markers use at most eight bits per layer row and a digit at most $178$ bits.
Thus with $u:=77s/4096$ we have
\[
 \log(2N)\le1+(1+8+178)1280u^2\sum_j b_j\le2^{40}\kappa^2
\]
by Lemma~\ref{lem:direct_assignment_node_cost}.
All other coordinates outside the data and $z$ are fixed for the call.
The counts of Lemma~\ref{lem:direct_assignment_node_cost} use all monomial indices or the local keys with all path and label choices.
The counts of Lemma~\ref{lem:packed_error_cost_per_assignment} use all local choices or all labels and paths passing the ordinary marker tests.
Each such choice prescribes every selection operator independently of its input bit.
The child sums use one selection per code, with at most $2^{23.08s}$ codes, including at the final sparse level.
Hence none of the degree estimates requires discarding a term by its action on $z$.
\end{proof}

\subsection{One correction list at each depth}
\begin{lemma}\label{lem:grouping_and_rounding_paired_axes}
Use the paired axes of Lemma~\ref{lem:positive_row_profile} at width $x$ with $j$ blocks in total, taking $\Lambda=24,27,42$ or $84$. If
$x/j\ge \varpi^{20}(1+e)^2$, one can use groups with
\[
 \frac{x}{4096ej\Lambda^t}\le \beta_t:=\log|L_t|\le\frac{\beta_0}{\Lambda^t},
 \qquad
 \frac{x}{4096j}\le\beta_0\le\frac{.501x}{j}
 \qquad(0\le t<e).
\]
The phases have the same form and the cyclic multiplicities in $L_0$ remain divisible by $\Lambda^e$.
\end{lemma}
\begin{proof}
Use the same rounding of the paired axes and replace only the extra multiplicity at order $\ell^e$ by
\[
 \Lambda^e\lceil\frac{x}{4096ej\Lambda^e\log\ell}\rceil.
\]
This gives the lower bounds, since at depth $t$ these coordinates still have order at least $\ell$. The true pairs need at most $x/(2j)$ bits before rounding, and all rounding errors cost at most $2\Lambda^e(1+e)^2$ bits. Since $\Lambda^e\le\varpi^7$, the ratio of the total to $x/j$ is at most $1/2+1/4096+2/2^{13}<.501$. The upper comparison between depths follows by lowering the orders and dividing the multiplicities by $\Lambda$ at every step. The extra coordinates use zero homomorphisms, so the multiplier and private involution identities are unchanged.
\end{proof}

\begin{lemma}\label{lem:cyclic_phase_sums_at_successive_depths}
Use the phase lists of Lemma~\ref{lem:positive_row_lists} with $\Lambda=84$, and put $\beta_t:=\log|L_t|$. Let $s\ge2^{1000}$ be divisible by $2^{410}$, with $\varpi^2\le s$. Take at most $2^{2s}$ lists with at most $21s$ phases each and weighted partial permutations on the original controls. Set $s_t:=4^t s$. At each $0\le t<e$ use two Fourier widths $v$ satisfying
\[
 2^{-392}s_t^2\beta_t\le v\le2^{31}s_t^2\beta_t .
\]
With exact or triangular changes of weighted cost at most $Z\sqrt v$ per entry, the Fourier charge per entry for the sum is at most $2^{22.97}s Z\sqrt{\beta_0}$, or $2^{19.75}s Z\sqrt{\beta_0}$ when $e=1$.

Set $D:=2^{14}s_e$. The sparse degree is at most $2^D$, and the sum of relative sparse volumes and other weighted work per entry is at most $2^{160}s^{40}$. Apart from the supplied implementations, at most $2^{42}s^2\beta_0+2^{2D}$ additional bits suffice. The product of the supplied orders suffices. When the original controls are just selection factors, the sparse calls have the form of Lemma~\ref{lem:weighted_translations_with_a_shared_binary_register} with ordinary side $N$ satisfying $\log(2N)\le D^{10}$.
\end{lemma}
\begin{proof}
At depth $t$ write $a:=s_t$, $\kappa:=21a$ and $w:=24a$. Pad each list to $\kappa$ columns by identity phases. Use Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}, substituting the operators $\upsilon_j(I-\mathcal R_j)$ of Lemma~\ref{lem:digit_construction_for_cyclic_phases} on the rows of a prescribed path. Use the digit of side $d:=3^{14}$ and rank $r':=2^{14}$, with the integral realization of Lemma~\ref{lem:layered_ternary_digit_and_erasure} on $14$ positions. The skew calculation is integral and the rank factors work over every characteristic as in Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}.

For a monomial of column multiplicities $1+\ell c_j$ multiply by the correction $\prod_j\upsilon_j^{-\ell c_j}$. For each of the at most $a$ occurrences in this correction, lower the orders by one, negating the first argument, and partition into $84$ phases on $L_{t+1}$ as in Lemma~\ref{lem:positive_row_lists}. This gives just one list since $84a=21s_{t+1}$. The code consists of the old list index and the tuple $(c_j)_j$, so there are at most
\[
 2^{2a}\binom{22a}a<2^{8a}=2^{2s_{t+1}}
\]
codes by the binomial bound. This verifies the hypotheses for the next depth. Pair the direct sum carrying one selection factor per term with the sum of corrections carrying the complementary factor once per code, by the signed flips or the rise and fall commutator of Lemma~\ref{lem:shared_computation_of_cyclic_phase_lists}. The child is scalar at fixed frequency apart from its selection factors on the common diagonal. At depth $e-1$ omit the correction pairing since every correction is one. We count the calls below after regrouping pairs of depths.

The corrected polynomial equals the desired phase times the identity plus errors. Use the error expansion in the proof of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} with the following change. For indices one through six always mark the next erasure if present, without a limit on their total. With $h$ such extra marks the same label bound with $c_i=3i-2$, $z=.031$, $y=2^{-8}$ gives fewer than $2^{6.18a+8h}$ labels. Indeed
\[
 21\log(1+\sum_{i=1}^6 z^i
 (\binom{3i-2}i+y\binom{3i+1}{i+1})
 +\frac{2(8z)^7}{1-8z})-\log z<6.174.
\]
The marked count is $a+1+h\le2a+1$.

Use Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases} at $a$, with $R_0:=2^{-392}a$ and $\eta:=\lceil .0001a\rceil$. Reserve the rows of Lemma~\ref{lem:cell_placements_for_layered_digits} with $m=7$ and $u=w$, using only the first $R_0$ in each layer for the prescribed paths. A binary marker selects all layers at the same row number, so its concatenated cells are disjoint from those of every other binary marker. Only the retention and uniqueness assertions of Lemma~\ref{lem:tagged_marker_paths_for_cyclic_phases} are needed. For the tuple of binary markers, local markers, digits and cells of cardinality $M$ take $\lceil\log(4096M)\rceil$ bits and as many complete copies as fit. At least $.9997$ of the addresses are in complete copies. Use $4096$ further copies, assigning all inputs in batches to the retained sources of complete copies, with zeros on unused inputs and inverse placements at output. The relative volume is at most $\lceil4096/(.999\cdot.9997)\rceil/4096<1.002$. The direct polynomial acts at the prescribed path leaving the marker fixed, as detailed in Lemma~\ref{lem:direct_assignment_depth_cost}.

For each list and label use the compression and expansion of Lemma~\ref{lem:packed_error_cost_per_assignment} in a single interval. Include the tag in the label. There is room since $14\log(3/2)>8.189$ and
\[
 2^{(2+6.18)a+4\eta}\sum_{h=0}^a 2^{8h}(r'/d)^{a+1+h}<1 .
\]
Compress the marked digits into their rank indices and the label, followed by the untouched digits. Use full rises on compression and full falls on expansion, selecting the assigned target and tag in the middle. These uniquely identify the path and source, so both ends give exactly the prescribed action between retained sources. At each end pair the digit sum once with the cell sum. The latter is indexed by the list, label, path and full marked digit values and uses rises on the marked slots, or falls on expansion. The digit sum carries the complementary moves, rank factors and corresponding selections, with the original control on compression. The markers and disjoint actions on cells and digits give the required commutation. Bisect the $d$ possible prescribed directions as in Lemma~\ref{lem:packed_error_cost_per_assignment}, using at most $4^{23}$ leaves with multiplicity. Each leaf needs just one change and its inverse on $R_0w$ coordinates of $L_t$, since there is a single prescribed direction per row. In the middle apply the phase product and the unmarked block polynomials by the ten changes there, also on $R_0w$ coordinates. The two ends and middle therefore contribute at most
\[
 (8\cdot4^{23}+10)Z\sqrt{R_0w\beta_t}<2^{-100}a Z\sqrt{\beta_t}
\]
per assignment.

Write $Y\star H:=(YH+HY)/2$ in odd characteristic and $Y\star H:=YH-HY$ in characteristic two. On the common diagonal use distinct auxiliary registers at distinct depths, sharing only the data and the selections between consecutive depths. At depth $t<e-1$ form $Y_t$ by subtracting the error calculation from the direct sum, giving this subtraction the outgoing selection for the zero correction tuple of the first list. This code is included in the count above and represents the constant one. Retain the incoming control on each summand of both calculations. At the last depth use the same difference without outgoing selections. Thus the corrected sum $H_t$ satisfies
\[
 H_{e-1}=Y_{e-1},\qquad H_t=Y_t\star H_{t+1}\quad(t<e-1).
\]
Indeed pairing selects each monomial's own correction, and selects one on the subtracted terms. These identities hold after the complete assignments at every depth. Empty input lists may be omitted.

Since $Y_t$ and $H_{t+2}$ preserve data frequencies and act on separate remaining coordinates, they commute. Expanding the four products in each characteristic therefore gives
\[
 Y_t\star(Y_{t+1}\star H_{t+2})=(Y_t\star Y_{t+1})\star H_{t+2}.
\]
Apply this identity at successive even depths. Each pair now needs at most four applications of either local map and two calls to the remaining sum. The same local bound covers an incomplete pair. This calculation also keeps precisely one incoming control per expanded branch. On triangular batches take the common diagonal before using the commutations.

Put $r_0:=4/\sqrt{84}$. By $\beta_t\le\beta_0/84^t$ we have $s_t\sqrt{\beta_t}\le r_0^t s\sqrt{\beta_0}$. Together with Lemma~\ref{lem:direct_assignment_depth_cost}, the Fourier coefficient relative to $s Z\sqrt{\beta_0}$ is at most
\[
 1.002(7\cdot4\sqrt V+2^{-100})
 \frac{4(1+r_0)}{1-2r_0^2}<2^{22.97},
\]
where the fraction sums $4(1+r_0)(2r_0^2)^j$ over successive pairs $j\ge0$. When $e=1$ every phase $\upsilon_j$ has order dividing $\ell$ and hence every correction product is one. Omit its pairing and selection bits, retaining the original controls on the direct sum. There is a single depth and the direct application occurs once, with unchanged error terms. The coefficient is then at most $1.002(7\cdot4\sqrt V+2^{-100})<2^{19.75}$. The widths are $R_0w\beta_t$ and $Va^2\beta_t$ for $V$ of Lemma~\ref{lem:direct_assignment_depth_cost}.

For the packed ends there are at most $2^{(2+6.18+8)a+w+\eta}(a+1)$ list, label and path choices. The marked values and all rank choices contribute at most $d^{2(2a+1)}$ possibilities. The direction history is fixed by the values. The middle digit maps on at most thirteen positions at a time have degree at most $d^{13}$. These counts are below $2^D$ before testing any selection bits. The $4^{23}$ leaves, a constant number of operations per split, the middle operations and the direct part require fewer than $2^{100}a^4$ sparse, permutation and scalar steps and auxiliary families. Each depth occurs fewer than $8\cdot2^e$ times. With $2^e\le\varpi\le\sqrt s$, $s_e\le s^2$ and scalar weight at most $\varpi$, this gives the asserted work and volume. Even disjoint selection families fit the $2^{2D}$ allowance together with the markers, digits and rounding bits. The cells use at most
\[
 \sum_{t<e}Vs_t^2\beta_t\le 2^{42}s^2\beta_0
\]
bits, reusing registers at a given depth. Repeat every operation identically on complementary ordered indices as in Lemma~\ref{lem:composition_of_triangular_batches}. All identities are needed only on the common diagonal.

For selection controls, keep their bits together as in Lemma~\ref{lem:selection_operators_in_cyclic_phase_lists}. At each sparse call freeze the cell addresses in the current basis. Each active direction leaves the address fixed and supplies a character of the data frequency, hence a translation. The remaining terms specify ordinary moves and fixed selection shifts whose weights may depend on the incoming selection string. Work separately on the complete copies. The ordinary register of digits and markers uses at most $1+(1+23+6)w^2\sum_{j=1}^7 b_j<D^{10}$ bits including the factor two. Changes of placement are separate permutations. This proves the sparse assertion.
\end{proof}

\begin{lemma}\label{lem:direct_assignment_depth_cost}
At one depth of Lemma~\ref{lem:cyclic_phase_sums_at_successive_depths}, write $a:=s_t$, $w:=24a$ and $V:=24^2Y_7=983774592<2^{31}$ in the notation of Lemma~\ref{lem:cell_placements_for_layered_digits}.
A direct application per assignment has Fourier cost at most
\[
 7\cdot4\sqrt V\ a Z\sqrt{\beta_t}
\]
per entry at width $Va^2\beta_t$.
The sparse degree before testing selections is at most $2^{1800a}$.
The number of sparse, scalar and permutation steps and of auxiliary families is at most $2^{80}a^4$.
\end{lemma}
\begin{proof}
Treat all slots as a single group in Lemma~\ref{lem:cell_placements_for_layered_digits}, with $m:=7$, $u:=w$.
In this case $(b_1,\ldots,b_7)=(2594,1810,1199,771,487,303,181)$, giving the stated $V$.
The prescribed path uses the same row number in each layer and the local markers are separate from the binary path markers.
The original control, scalar and correction selection are on the shift side of the pairing.
There are at most $2^{(2+8.87)a}$ list and monomial choices by Lemma~\ref{lem:polynomial_for_cyclic_phase_lists}.
Including all path and label choices, the number of indices is at most
\[
 2^{10.87a}(6^{14}\prod_{j=1}^7 D_j)^w < 2^{1800a}.
\]
This bounds every selection family as well.
Seven pieces with one pairing and a bounded number of permutations and restrictions each suffice, giving the counts even allowing $100w\sum_j R_j$ steps per piece.
\end{proof}

\section{Triangular terminal circuits}\label{sec:triangular_terminal_circuits}
\subsection{Uniform estimates for the leaves}
\begin{theorem}\label{thm:positive_terminal}
For the weighted transforms of Theorem~\ref{thm:positive_weight} at width $u\ge1$ and $\varpi\le u^{1/4}$ there is a triangular batch of cost at most $2^{70.31}\sqrt u$ per entry, or $2^{37.04}\sqrt u$ per entry when $e=1$, on at most $\operatorname{tow}_2((1+u)^{512})$ copies.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:weighted_triangular_batches_at_terminal_widths}. Its sparse calls use the prime-radix triangular circuits of Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms}, so this estimate is independent of any bound on exact single transforms. For $e=1$ use Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms} directly at $y=u/\log\ell$, since the field is the prime field or $\mathbf F_4$. The only basis changes on the ordered index later charged as gates occur in the recovery argument.
\end{proof}

\subsection{Sparse maps over the working fields}

\begin{lemma}\label{lem:triangular_sparse_maps_over_working_fields}
Work over a field of characteristic $p>0$ containing $\mathbf F_4$ if $p=2$. Put $\ell:=3$ if $p=2$ and $\ell:=2$ otherwise.
Let $\ell_\sigma:=\lceil\log(2\sigma)\rceil$ for integers $1\le \sigma\le N$.
Suppose that for $1\le j\le 2^{49}\ell_\sigma^2$ triangular batches of $D_\ell^{\otimes j}$ and of binary subset summation cost at most $B\sqrt j$ per entry for $B\ge2^{20}$. In this lemma a gate or output scaling costs three when $p=2$ and it uses a nonbinary coefficient, and one otherwise. Denote their respective copy factors by $l_{j,i}$, $i=1,2$.
Every $N\times N$ matrix of row and column sparsity at most $\sigma$ has a triangular batch costing at most $2^{25.37}\ell_\sigma B$ per entry on at most
\[
 \operatorname{tow}_2((\log(2N))^{12})\prod_{\nu=1}^r l_{j_\nu,i_\nu},
 \qquad r\le 2^{\ell_\sigma^2+200},\qquad j_\nu\le 2^{49}\ell_\sigma^2
\]
copies, allowing repetitions.
\end{lemma}
\begin{proof}
Induct on $\ell_\sigma$ with the following additional freedom in the cost estimate. On $N'$ ordinary addresses, count up to $\sigma$ edges per input or output, including parallel edges. Each edge may translate shared data consisting of $D$ coordinates, each binary or of radix $\ell$. Its scalar may include an affine sign on the binary data and a factor depending on at most five binary data coordinates. Translations and tests can vary by edge. Here $\sigma$ may exceed $N'$. Initially $N'=N$ and $D=0$.

Evaluate directly for $\ell_\sigma<38$, since $3\cdot2^{\ell_\sigma-1}\le2^{25.37}\ell_\sigma B$ there. Otherwise use the routing of Lemma~\ref{lem:routing_cost_for_terminal_sparse_maps} with Lemma~\ref{lem:pattern_registers_for_shared_sparse_maps} for the endpoint maps and Lemma~\ref{lem:terminal_cost_of_shared_phase_products} for the shared sums.
Place every inner verification factor before the surrounding factors as in Lemma~\ref{lem:composition_of_triangular_batches}, repeating identically on complementary coordinates.
In case (c) of Lemma~\ref{lem:routing_cost_for_terminal_sparse_maps} the basic width $\xi$ of Lemma~\ref{lem:terminal_cost_of_shared_phase_products} satisfies
\[
 \xi\le 37.5(37/8)^2\cdot685.6(16/7)\cdot .749\kappa d^2 <2^{34.19}\ell_\sigma^2,
\]
using $d\le1.545\ell_\sigma$. All supplied widths, including $36\xi$, are below $2^{49}\ell_\sigma^2$.
Using $\gamma\le .749d/\kappa$, the contribution of the sparse children divided by $2^{25.37}\ell_\sigma B$ is at most
\[
 1.024\cdot4.004\cdot4(1.946\cdot31+1.005(39+55))\gamma/\ell_\sigma<.338 .
\]
In particular every child parameter is below $\ell_\sigma/2$.
Since $R'\le.101w$, the Fourier charge of the shared sums in the same units is at most
\[
 1.024\cdot4.004(1.946\cdot4\cdot6
 +1.005(8\cdot6+6\sqrt{7/74})\sqrt{.101/37.5})2^{34.19/2-25.37}<.653 .
\]
The remaining charge from the route in (c), excluding slot changes and endpoint operations, is below $.0064$ since $3\cdot1.024\cdot2^{69}/(2^{25.37}\ell_\sigma B)<.0064$ for $\ell_\sigma>2^{33.2}/1.545$.

In (a) the middle transforms cost at most $8\cdot2.26d^2 B<.90\cdot2^{25.37}\ell_\sigma B$, using $d\le1.02\ell_\sigma$ for $\ell_\sigma\ge100$ and $d=100$ otherwise. In (b) they cost at most
\[
 7.2\max(\sqrt{.5001}\cdot2^{22}\cdot1.001,\sqrt{1371}\cdot2^{33.2/2}\cdot1.545)\ell_\sigma B<.95\cdot2^{25.37}\ell_\sigma B
\]
using $d\le1.001\ell_\sigma$ in the first range. In both cases all widths are below $2^{49}\ell_\sigma^2$. The other gates in (a) and (b) apart from endpoint operations and slot changes together cost at most $.018\cdot2^{25.37}\ell_\sigma B$, using $\ell_\sigma\ge 2^{21}-2$ in (b).

In every branch the slot changes cost at most $4\cdot2\cdot64dB$ with $d\le3\ell_\sigma$. The endpoints and corrections cost at most $2^{37}$ per retained entry. Including the remaining operations of Lemma~\ref{lem:terminal_cost_of_shared_phase_products} in (c), these charges are below $.001\cdot2^{25.37}\ell_\sigma B$ by $\ell_\sigma\ge38$, counting all gates outside the supplied calls at weight at most three. This closes the induction.

For copies put $X:=\log(2N)$ and use $\ell_\sigma$ for the initial parameter. Unless evaluation is direct, $X>37$ and $\ell_\sigma\le X+1$.
If there are children, then $\ell_\sigma\ge2^{32}$, and at a child $\log(N'+D+2)\le2^{66}\ell_\sigma^2$. Indeed Lemma~\ref{lem:terminal_cost_of_shared_phase_products} uses the current digits, markers and cells as ordinary addresses. The number of binary selections is at most $2^{100\gamma+20}$, and there are at most $2^\gamma(1371d\kappa^2+4)$ color and private coordinates. The slot word affects only the middle diagonal, outside the shared calls. All older data are spectators.
At each node the bits for counters from Lemma~\ref{lem:pattern_registers_for_shared_sparse_maps}, slots, colors, cells, markers, digits, selections, the extra labels of Lemma~\ref{lem:ordered_matching_by_strict_priority} on at most $2^{25}$ bits per application and the ten new order bits are together below $2^{2^{37}\ell_\sigma^2+100X+Y}$, where $Y:=2^{75}\ell_\sigma^2$ if there are children and zero otherwise. For this use $d\le3\ell_\sigma$, at most $2^d$ families, the width bounds above and fewer than $2^{24}$ assignments including repetitions.
One may use a single set of child implementations for all repetitions of a given assignment type. Indeed repetitions place different data into the same matched positions by wire maps, using the same path family, digit maps and inner sparse sums. In the outer route the slot word and extra labels affect only a fixed diagonal outside the sums. Use the same inner factors on the $1025$ positions of the shift, which are parallel copies of the same shared map. Even counting all assignment repetitions the tree branches at most $2^{30}$ ways, since $\lceil256/.978\rceil\cdot6\cdot\lceil256/.5149\rceil\cdot12<2^{30}$. Its depth is at most $1+\log \ell_\sigma$ so there are at most $2^{30(2+\log \ell_\sigma)}\le2^{\ell_\sigma^2}$ nodes. Thus locally added bit counts sum to at most
$2^{\ell_\sigma^2+2^{37}\ell_\sigma^2+100X+Y}\le2^{X^{12}}$.
There are fewer than $2^{36}$ supplied transform or subset calls per node, so the number of factors is below $2^{\ell_\sigma^2+200}$.
All choices by averaging are fixed before the circuit is used.
\end{proof}

\begin{lemma}\label{lem:binary_covering_map_with_few_conflicts}
For $d\ge2^{22}$ divisible by $5000$ there is a binary linear map on $d$ bits with kernel dimension at least $.648d$ admitting the writes, erasures and general monomial maps of Lemma~\ref{lem:binary_code_and_conflict_graph} on a register of size at most $2^{2d}$. Its conflict graph has at most $1371d$ edges including loops.
\end{lemma}
\begin{proof}
Take $a:=11d/250$ checks with values in $\mathbf F_2^8$. Match eleven sockets per row uniformly to $250$ per check and label each pair independently by a uniform nonzero vector. Let $B$ sum the incident row bits with these labels at each check. Thus $\dim\ker B\ge d-8a=.648d$. Write $\#_1(x)$ for the weight of a binary word and $\operatorname{supp}(Bx)$ for the set of checks with nonzero sum. Put $u:=.0134$, so $ud$ is integral. We require
\[
 \begin{aligned}
 &Bx\ne0 &&(0<\#_1(x)\le 2ud+1),\\
 &\operatorname{supp}(Bx)\cap\operatorname{supp}(By)\ne\varnothing
 &&(\#_1(x)=\#_1(y)=ud).
 \end{aligned}
\]
The second requirement tests the two words jointly.

Put $p_0:=10/11$. For a frequency vector $v$ of at most four types on the rows, the sockets have the corresponding type counts multiplied by eleven. With $H(v):=-\sum_{v_i>0}v_i\ln v_i$, we have
\[
 \frac{\binom{d}{dv_1,\ldots,dv_j}}{\binom{11d}{11dv_1,\ldots,11dv_j}}
 \le 11^{j-1}\exp(-10dH(v)).
\]
Indeed for a binomial count $k$ out of $n$ bound ten factors in the beta integral for $1/((11n+1)\binom{11n}{11k})$ by the maximum of $t^k(1-t)^{n-k}$, and integrate the last factor. Apply this successively to the types. Consequently for a one-check polynomial $F$ counting socket colorings by types with coefficients weighted by the probability of the tested event, the expected number of row colorings satisfying it at every check is at most
\[
 11^{j-1} F(v_1^{p_0},\ldots,v_j^{p_0})^a .
\]
In fact the socket coloring is uniform given its counts, and the coefficient at those counts in $F^a$ is at most this evaluation without the factor $11^{j-1}$ divided by $\prod_{v_i>0}v_i^{10dv_i}$. Omit absent types throughout.

For one word at weight $i$ put $z:=i/d$. The polynomial for zero sum with variables $1,x$ is
\[
 f(x):=((1+x)^{250}+255(1-x/255)^{250})/256
\]
by character averaging. With $x:=(z/(1-z))^{p_0}$ the expectation is at most $11(1-z)^{10d}f(x)^a$. Through $z=u$ we have $f(x)-1\le.563(z/u)^{2p_0}$ by nonnegative coefficients starting in degree two and substitution at $u$. Thus this bound is at most $11\exp(-8i)$ since $10-.563\cdot11/(250u)>8$. For $u\le z\le .027$ the one-check evaluation is at most
\[
 (1-u)^{250p_0}+((1-.027)^{p_0}+.027^{p_0})^{250}/256<.15 ,
\]
since $(1-z)^{p_0}+z^{p_0}$ is increasing up to $1/2$.

For a pair at the prescribed weights write the proportions of types $00,10,01,11$ as $w+t,u-t,u-t,t$ where $w:=1-2u$. Put
\[
 A:=(w+t)^{p_0},\quad C:=(u-t)^{p_0},\quad D:=t^{p_0}.
\]
The bad event at a check is that at least one sum is zero. For the first sum the character formula gives
\[
 \frac{(A+2C+D)^{250}+255(A+C-(C+D)/255)^{250}}{256}.
\]
The second gives the same bound. As $0\le A+C-(C+D)/255\le A+C$, the union is bounded by $2(A+C)^{250}+(A+2C+D)^{250}/128$.
The first base $A+C$ decreases in $t$ and is at most $w^{p_0}+u^{p_0}<.995439$. By concavity and maximization over $t\ge0$,
\[
 \begin{aligned}
 A+2C+D
 &\le w^{p_0}+2u^{p_0}+t^{p_0}-p_0(2u^{-1/11}-w^{-1/11})t\\
 &\le w^{p_0}+2u^{p_0}+(2u^{-1/11}-w^{-1/11})^{-10}/11<1.015381 .
 \end{aligned}
\]
The two summands in the union bound therefore total less than $.993$. The probability that either requirement fails is at most
\[
 11/(\exp(8)-1)+11d(.15)^a+11^3(d+1)(.993)^a<1
\]
by $d\ge2^{22}$, summing over the possible intersection sizes.

Fix such a map. Relate all bits in a common check and take conflicts for rows incident to a common check, giving at most $d+\binom{250}2a\le1371d$ edges. Use the allowed triples $(y,\alpha,\beta)$ of Lemma~\ref{lem:bit_flips_by_writing_and_erasing} with disjoint check supports for $\alpha,\beta$. They use $d+16a\le2d$ bits. Let $\mathcal C:=\{Bx:\#_1(x)\le ud\}$. Each member has a unique such lift $\eta$, and if two members differ by $Be_i$, their lifts differ by $e_i$, by the first requirement. Use the conjugating map of Lemma~\ref{lem:binary_code_and_conflict_graph} with index $\xi(y\oplus\eta(\alpha)\oplus\eta(\beta))$ when both syndromes belong to $\mathcal C$, and the identity otherwise.

In a nonconflicting square where both moves pass their tests, start at any corner with both syndromes in $\mathcal C$, if there is one. By the second requirement at least one lift has weight strictly below $ud$. That syndrome stays in $\mathcal C$ across the square, since only one of the moves can change it, by adding one column. If this is $\alpha$, the conjugation is constant along each write edge, including when $\beta$ is outside $\mathcal C$. If this is $\beta$, it is constant along each underlying erasure edge. Thus the moves commute in both cases, and also if no such corner exists. The tests, commutations within a family and return from a kernel word are those of Lemma~\ref{lem:binary_code_and_conflict_graph}, since the zero syndrome has lift zero.
\end{proof}

\begin{lemma}\label{lem:pattern_registers_for_shared_sparse_maps}
For the sparse maps with shared data in the proof of Lemma~\ref{lem:triangular_sparse_maps_over_working_fields}, take $\ell_\sigma\ge38$, $n:=2^{\ell_\sigma}$. For $\ell_\sigma<2^{22}$ put $d:=\max(100,2\lceil(\ell_\sigma+1)/2\rceil)$ and otherwise take $d$ the least multiple of $5000$ at least $(\ell_\sigma+1)/.648$.
The pattern routing of Lemma~\ref{lem:pattern_route} can use $n$ formal monomial maps as in Lemmas~\ref{lem:swap_counters} and~\ref{lem:swap_route}, with at most $2^{54+d}3^{1371d+d^2}$ sets of counters.
The endpoint maps and corrections cost at most $2^{35}$ per retained entry, with at most
$2^{50000d^2+60\log(N'+D+2)}$ counter bits.
Only these endpoint maps and corrections need coefficients from the given sparse matrix.
\end{lemma}
\begin{proof}
Pad the ordinary support by zero edges to a $2^{\ell_\sigma-1}$-regular bipartite multigraph and decompose into perfect matchings as in Lemma~\ref{lem:triangular_sparse_maps_from_cube_flips}. At every edge split the coefficient apart from its sign into a sum of two nonzero values, separately at each setting of its at most five tested bits. This is possible since the field has at least three elements.
We obtain $n$ monomial maps. Use one formal variable per edge, summand and tested setting, at most $32nN'$ variables.
Each column weight is an affine sign times one variable.

For $\ell_\sigma\ge2^{22}$ use the $n$ maps on distinct nonzero words of the kernel in Lemma~\ref{lem:binary_covering_map_with_few_conflicts}, setting the other maps to the identity.
Indeed $d$ is a multiple of $5000$ above $2^{22}$, the kernel dimension is at least $.648d\geq \ell_\sigma+1$, and there are at most $1371d$ conflicts.
For $\ell_\sigma<2^{22}$ take all pairs including loops as conflicts. Use the whole binary $d$-bit register with writes flipping one bit and erasures conjugating these flips by the conditional map $T_h$ at word $h$. Put the $n$ maps at distinct nonzero words, with identities elsewhere. The two families separately commute, and on returning from $h$ to zero the erasure word applies $T_0^{-1}T_h=T_h$.

The generators permute register fibers and have at most $A:=N'2^{2d}$ ordinary control values including this register. The following formal group gives the counter implementation.
Set $H:=16n$. Besides the control permutation and control-dependent translations, retain the affine sign and, for each control and variable, an exponent in $\mathbb Z/H\mathbb Z$ given by a multilinear polynomial of degree at most five in the binary data. These polynomials include all tables on five bits by indicator expansion. Coefficients are unique by successive differences at zero. Translations substitute $1-z$ for a flipped bit $z$, preserving this space. Thus these maps with formal multiplication form a finite group, with no need to evaluate a formal variable in the field yet.

Use the blocks of Lemma~\ref{lem:swap_counters} in the same order. Encode the permutation by the transposition counters, then the translations, sign and exponent coefficients by residues. In left multiplication by a prescribed element, each nonpermutation parameter is incremented by the corresponding parameter of the left factor at the output control, with the current translation substituted. Thus its increment uses only preceding parameters. In particular an exponent update needs no current exponent coefficient.
Update in reverse order with unit shifts. In the transposition proof the prescribed left factor is a conjugated involution as before.
Put $F_0$ equal to the number of counter sets, $B_0:=2ndF_0$, $\epsilon:=1/(8B_0)$. A sufficient number of counters and shift layers per letter in one set is
\[
 C:=A(\lceil A^2\ln(4dA/\epsilon)\rceil+6(D+1)
       +32nN'H(D+1)^5).
\]
Here at most $(D+1)^5$ monomials occur per exponent.
The same success test, exact commutations and multiplication on the projected group of Lemma~\ref{lem:swap_counters} now hold at any common length divisible by $H$ and by the translation radices. The transposition choices work off failure fractions at most $\epsilon$ by that proof, since every counter parity is uniform.

For a designated pattern use the two endpoint maps of Lemma~\ref{lem:swap_route}. More explicitly, if $g$ is the projected element, use the restriction of $g^{-1}$ from the initial register fiber, identifying its image fiber with the data space. Left multiplication by the root word for $T_i$ changes this map $\phi(g)$ to $\phi(g)T_i^{-1}$. Shift all exponent vectors of $\phi$ by one common uniform vector modulo $H$, evaluate using representatives from $0$ to $H-1$, and use the actual inverse at output.
For each successful word and fixed column there is wrap probability at most $1/H$ since $T_i$ contributes just one unit at that column. The affine sign is exact. All prefixes are permutations of addresses, so the sum of exceptional fractions is at most $B_0\epsilon+n/H<1/4$ in expectation. Fix a choice separately on each matched diagonal and color word. Subtract the actual term there on every exceptional column and add the desired monomial term with the always-shift counter word. Two additions per exception suffice.

Put $B_1:=CB_0$ and take $J$ the least power of four at least $B_1^5$.
For $p>J$ take length $L=J$, divisible by $H$ since $B_1\ge H$. There are only binary translations in this case. The shift corrections of Lemmas~\ref{lem:swap_route} and~\ref{lem:positive_counters} cost at most $2^{32}B_1 L^{-1/5}$, with divisions valid since $p>J$.
Otherwise take $L:=a k$, where $a=3H$ in characteristic two and $a=H$ otherwise, and $k$ is the least power of $p$ at least $B_1$. The companion of
$(z-1)^L=(z^k-1)^a$ agrees with cyclic shift except in one column, involving at most $a+1$ rows. Its inverse also differs in one column on at most $a+1$ rows by solving the first coordinate equation.
In the prefix recurrence of Lemma~\ref{lem:positive_counters} the correction vector is therefore updated and accumulated with at most $16a$ gates per cycle per layer, since the shift part only permutes entries and the difference uses one input per cycle. The total is at most $16B_1a/L\le16$ per entry.
Use the same reverse counter order in all blocks. These corrections act on counters with the prescribed monomial on separate coordinates, so the addresses used in choosing a term's weights do not enter the triangular basis change.
Finally $C\le2^{100d}(N'+D+2)^{16}$, $\log L\le 10\log B_1$, and $F_0(2d)C\log L$ fits the stated bound.
\end{proof}

\begin{lemma}\label{lem:lower_bounds_for_paired_marker_class_sizes}
Use the marker and class definitions of Lemma~\ref{lem:mass_of_paired_marker_classes}, with $h$ positions, $J$ rows each and common alphabet size $D$. In the following cases with even $h\ge2^{21}$, the smaller class sizes summed over pairs and divided by the number of words have the indicated lower bounds.
\[
\begin{array}{c|c|c|c}
 &D&J&\text{lower bound}\\\hline
 \mathrm{I}&2&h&.306\\
 \mathrm{II}&2&4096h&.987\\
 \mathrm{III}&30&37.5h&.519
\end{array}
\]
\end{lemma}
\begin{proof}
Use the calculation with $U,V,X,Y$ in Lemma~\ref{lem:mass_of_paired_marker_classes}, now for the smaller row counts in the table. For $0\le t\le T$, where $T=6$ in I and III and $T=512$ in II, we have
\[
 \E[(UV)^{-1/2}\cos(t\ln(U/V))]
 \ge\exp(-.259(1+4t^2)D/J).
\]
Indeed $\min(U,V)<.99$ has probability at most $2\exp(-.01^2(J-1)/(2D))$ by the binomial lower tail. Off this exception the difference from $(1/U+1/V)/2$ is at most
$(1/4+t^2)(U-V)^2/(2\cdot.99^3)$ as in that proof. The exceptional contribution bounded using $2J$, together with the deficiency $(1-1/D)^J$ of the reciprocal mean, is less than $.0001D/J$ in each case. Thus the expectation is at least $1-x$ for $x=.258(1+4t^2)D/J$. We have $x<.001$ and $\ln(1-x)\ge-x-x^2$, proving the estimate.

The cosine expectation for the products $X,Y$ is nonnegative at every frequency, since the single-position expectation is real and raised to an even power. With $a:=.259hD/J$, the integral argument there thus gives the lower bound
\[
 1-2\sqrt{a/3.14}(1-a/3+a^2/10)-\exp(-a(1+4T^2)).
\]
Here the final term bounds the omitted Gaussian tail by its maximum times the total mass of the integration kernel. Substitution gives the three bounds.
\end{proof}

\begin{lemma}\label{lem:path_incidence_in_independent_families}
Take case II of Lemma~\ref{lem:lower_bounds_for_paired_marker_class_sizes} at $h>2^{33.2}$, with $\kappa:=8700$, $\gamma:=16\lceil .748 h/(16\kappa)\rceil$.
Let $P$ denote uniform path incidence divided by $2^{-h}$ as in Lemma~\ref{lem:random_path_rounds_on_marker_copies}. Independently in each of $2^{\gamma-20}$ families choose $\kappa$ allowed rows per position uniformly without replacement, independently across positions. Form $P'$ using a uniform family followed by uniform choices among its allowed rows, independently at each position. For any fixed vector $b$ with entries in $[0,1]$, if $M$ is the number of words then
\[
 M^{-1}\E[\|(P'-P)b\|_1]<2^{-50},
\]
and likewise for the transpose.
\end{lemma}
\begin{proof}
For a fixed word $x$, a single family's contribution before averaging is nonnegative and bounded by its row sum $W_x:=\prod_i 2Z_i/\kappa$, with $Z_i$ the number of allowed zeros at position $i$. Its expectation is $(Pb)_x$. Put $v_0:=h/\kappa>10^6$ and $H:=2^{.743v_0}$. Truncate to zero where $W_x>H$. The truncated variable has second moment at most $H(Pb)_x$. Thus the average expected absolute difference from the truncated mean is at most $\sqrt{H/2^{\gamma-20}}$ by independence and Cauchy--Schwarz, since the row sums of $P$ average to one. The discarded terms and their means cost at most twice the probability of $W_x>H$ when the word and family are sampled with density $W_x$ relative to independent uniform choices.

Under this density the $Z_i$ are independent with law $1+\operatorname{Bin}(\kappa-1,1/2)$. By the moment calculation of Lemma~\ref{lem:terminal_families}, $V_i:=\log(2Z_i/\kappa)$ has mean below $.723/\kappa$. Its second moment is below $3/\kappa$. Indeed put $z:=2Z_i/\kappa-1$. Then $\E[z^2]=1/\kappa$, and for $|z|\le.1$ use $|\ln(1+z)|\le|z|/.9$. Otherwise use $|V_i|\le14$ and probability at most $2\exp(-\kappa/210)$ by the binomial tail bound. For $u=.005$, using $e^x\le1+x+.55x^2$ on $|x|\le.1$ gives
\[
 \Pr[\sum_i V_i>.743v_0]
 \le\exp((-.020u+1.65u^2)v_0)<2^{-80}.
\]
Together these estimates give the stated bound. Counting ones gives the transpose assertion.
\end{proof}

\begin{lemma}\label{lem:ordered_matching_by_strict_priority}
In the three cases of Lemma~\ref{lem:lower_bounds_for_paired_marker_class_sizes} use the following parameters, taking $h>2^{33.2}$ in II.
\[
\begin{array}{c|c|c|c|c|c}
  &R&C&\delta&L&\text{density}\\\hline
 \mathrm I&2^{16}&2^{30}&2^{-10}&2^{40}&.28\\
 \mathrm{II}&2^{20}&2^{34}&2^{-12}&2^{46}&.978\\
 \mathrm{III}&2^{24}&2^{44}&2^{-12}&2^{56}&.515
\end{array}
\]
Take $R$ rounds with $C D^h$ paths each, independently uniform in I and III. In II draw fresh families as in Lemma~\ref{lem:path_incidence_in_independent_families} in every round and sample paths independently conditional on them as there. Attach an independent uniform partial permutation of domain size one on $L$ copies to each occurrence. Add a register with $2^{R+20}$ positions. In round $j=1,\ldots,R$ attach to every path the additional shift by $g(j):=2^R-2^{R-j}$ without wrap.
The expected density of an ordered matching on words, copies and register positions exceeds the indicated value. A matched source reaches its matched target by a unique occurrence, and every other reachable matched target is later.
\end{lemma}
\begin{proof}
First omit the register. Use the retirement and comparison proof of Lemma~\ref{lem:random_path_rounds_on_marker_copies}, discarding class pairs with $X$ or $Y$ above $128$ in I and III and above $64$ in II. In the notation there the fourth moments of row and column sums under uniform words are at most $405$. Indeed each position contributes a fourth moment at most $1+6(D-1)/J+8D^2/J^2$. Expanding around the mean one of the normalized binomial count, the third central moment is $(D-1)(D-2)/J^2$ and the fourth is at most $3(D-1)^2/J^2+D^3/J^3$. Taking the product gives the bound since $h(D-1)/J\le1$ and $h\ge2^{21}$. Thus the class loss is at most $810/64^4$.

Compare retirements to the same deterministic update as in Lemma~\ref{lem:random_path_rounds_on_marker_copies} with the surviving matrix $P$. Its nonexpansion applies since $128\delta<1$. The expected error due to sampling edge counts on both sides over all rounds is at most $2R\delta/\sqrt C$ in I and III, by the same variance argument with domain fraction $1/L=\delta/C$.
In II, condition on the fresh families and use the corresponding surviving matrix $P'$ for this variance estimate, then average, since $\E[P']=P$. The discrepancy of the two mean updates costs at most $2R\delta 2^{-50}$ by Lemma~\ref{lem:path_incidence_in_independent_families}, applied to the previous available fractions extended by zeros on discarded classes.

Here is a bound on all collision errors together. In I and III, conditionally on the past, a single still available vertex has degree $d$ with mean $m\le\delta X$ on the source side, and $\E[d(d-1)]\le m^2$ by independence. Its retirement probability is at least $(1-128\delta)m$. Thus $\E[d(d-1)]$ is at most $\delta X/(1-128\delta)$ times this probability. Summing over rounds and averaging over vertices costs at most $\delta/(1-128\delta)$ since a vertex retires at most once and the original mean of $X$ is one. The target side is identical. This bounds both the discrepancy from replacing counts by retirements and the loss of nonisolated edges as in Lemma~\ref{lem:random_path_rounds_on_marker_copies}.

In II the same estimate holds for vertices with fresh row sum $X'\le128$ conditional on the families. To avoid a variable weight across rounds, on $X'\le128$ use instead
\[
 \E[d(d-1)]\le \frac{\delta X}{1-128\delta}\Pr[d>0]+\frac{\delta |X'-X|}{1-128\delta}.
\]
On $X'>128$ charge all incident edges for both discrepancies, bounded in expectation by $\delta X'$. Since the initial cutoff in II is $64$, $X'\le2|X'-X|$ on this event. Use Lemma~\ref{lem:path_incidence_in_independent_families} on the indicator of retained columns and symmetrically for rows. The combined extra discrepancy over both sides, rounds and both charges is at most $8R\delta 2^{-50}$.

The shortfall in the deterministic iteration is at most $1/(R\delta)$ by the reciprocal argument in Lemma~\ref{lem:random_path_rounds_on_marker_copies}. Thus it suffices to subtract
\[
 \frac{810}{64^4}+\frac{2R\delta}{\sqrt C}+10R\delta 2^{-50}
 +\frac{4\delta}{1-128\delta}+\frac1{R\delta}+2^{-20}
\]
from the bounds of Lemma~\ref{lem:lower_bounds_for_paired_marker_class_sizes}. The last term covers restricting the initial register position to omit the last $2^R$ positions. These subtractions give the table.

Replicate each selected edge on every remaining initial register position with its prescribed shift. Order pairs by increasing target register position minus half the shift of the matched edge, breaking ties arbitrarily. A competing edge of round $j$ from a matched source of round $a$ to a matched target of round $b$ has $j>\min(a,b)$ by retirement, unless it is the matched occurrence itself. Then $g(j)>(g(a)+g(b))/2$. Thus the second target is strictly later, and the matched transition is unique.
\end{proof}

\begin{lemma}\label{lem:routing_cost_for_terminal_sparse_maps}
With $\ell_\sigma\ge38$ and $d$ as in Lemma~\ref{lem:pattern_registers_for_shared_sparse_maps}, put $\kappa:=8700$.
The route uses two binary subset changes of width at most $4096d^2$.
\begin{enumerate}
\item[(a)] If $d<2^{21}$, use four assignments of two Fourier changes of width at most $(2.26d)^2d^2$ and $2^{12}$ other gates per working entry.
\item[(b)] If $2^{21}\le d\le2^{33.2}$, use two Fourier changes and at most $2^{57}$ other gates per working entry, with working volume ratio at most $3.6$. The width is at most $.5001d^4$ for $\ell_\sigma<2^{22}$ or $1371d^3$ otherwise.
\item[(c)] If $d>2^{33.2}$, use four shared sums of total relative volume at most $4.004$ as in Lemma~\ref{lem:terminal_cost_of_shared_phase_products} and at most $2^{69}$ other gates per working entry, with working volume ratio at most $1.024$. Put
\[
 \gamma:=16\lceil .748d/(16\kappa)\rceil,\qquad
 m:=7\gamma/16,\qquad \beta_{\rm pair}:=\lceil685.5d\kappa^2/m\rceil .
\]
Here $.748d/\kappa\le \gamma\le .749d/\kappa$ and $\gamma>840000$.
\end{enumerate}
In each case count the endpoint maps and corrections of Lemma~\ref{lem:pattern_registers_for_shared_sparse_maps} separately.
\end{lemma}
\begin{proof}
Follow the proof of Lemma~\ref{lem:pattern_route} with one-bit slots and radix-$\ell$ colors, using the matching densities below for the numbers of assignments.
The number of indexed paths is at most $2^{54+d}$, allowed in Lemma~\ref{lem:pattern_registers_for_shared_sparse_maps}. In (b) and (c) attach to each middle translation the partial permutation and register shift of Lemma~\ref{lem:ordered_matching_by_strict_priority}, on extra labels independent of the counters, slots and colors. Use a counter set for every path and every pattern $\sigma$ on its incident edge colors.
Test agreement with $\sigma$ for the write and agreement with $\sigma+1$ for the erasure modulo $\ell$.
Conflicting rows share a color, hence cannot act oppositely on that set.
Add one to all selected colors in the middle and restore them at the matched target by subtraction.
The cancellation outside the path and ordering by decreasing slot weight are unchanged.
On the diagonal the designated set receives exactly the required root word since its pattern is the actual input on the selected colors.
The slot multiplier $(-1)^{\#_1(\omega_\pi)}{\bf1}_{\omega_\pi\in\mathcal I}$ for the chosen set $\mathcal I$ of words cancels the inverse subset signs individually.
Invert the binary subset change by conjugating with weight signs. The two subset changes use the supplied batches.

In (a) use one family with $\lceil9d/4\rceil$ allowed slots per row.
The overlap moment for $2^d$ independent paths is at most $(1+4/(9d))^d<1.56$ and coincidence probability at most $2^{-2d}$. The estimate of Lemma~\ref{lem:terminal_priority} gives density above $1/4$. Four assignments suffice. The two Fourier changes on all colors leave a diagonal map between them. With one color per conflict and choice of one allowed slot at each endpoint, using a single slot for a loop, the number of colors is at most $d^2(2.26d)^2$.

For (b) and (c) use Lemma~\ref{lem:ordered_matching_by_strict_priority} at $h=d$, cases I and II respectively. Break ties at the same slot weight by the order on matched labels there. The additional labels are unchanged by the subsets and counter permutations. Thus the cancellation stays valid. On the diagonal the matched occurrence is unique, and the output addresses are reindexed to the input labels of the pairs. Use $256$ sets of copies. The number of assignments is at most $\lceil256/.28\rceil$ or $\lceil256/.978\rceil$, respectively, padding the last assignment with zeros.
In (b) use all $d$ allowed slots per row. With the same coloring, at most $d(d+1)/2$ conflicts in the first range and $1371d$ in the second give the asserted widths. Between the two Fourier changes the map at fixed slot word and color frequency acts on the extra labels. It has at most $RL=2^{56}$ entries per row, since for each round the register shift is fixed and the ordinary label has size $L$. Combine all coefficients of each entry in advance.

In (c) use $4096d$ slots per row. There are $2^\gamma$ families across all the rounds, with disjoint colors, at most $1371d\kappa^2$ per family. At a fixed slot word each family acts by a sum of translations on its own colors with matrix coefficients on the extra labels. Thus the middle map is the sum of local Fourier conjugates of diagonals, composed by Lemma~\ref{lem:sum_of_walsh_conjugates} or Lemma~\ref{lem:positive_ternary_conjugate}. Here diagonal refers to the color coordinates. The entries may also depend on the slot word. The identities still apply because all kernel operators and private controls are the identity on the extra labels, and each identity is linear in the local diagonals. In particular the double commutator uses only that the kernels on one family commute with the local diagonals of other families. Each application of the combined diagonal $\Lambda$ below costs at most $RL=2^{66}$ gates per entry by the same fixed-shift count as in (b). The former identity uses only inverses of powers of two and the latter requires only a primitive cube root.
We give a four-call computation of the double commutator in both characteristics. In the notation of the respective proofs take $X=Y$ in odd characteristic and take $X,Y$ with their private bits in characteristic two. Write $\Lambda$ for the local diagonal sum. Then $\operatorname{comm}_X(Y)$ is scalar, being zero in odd characteristic and a sum of identities in characteristic two. Restore the conjugations and diagonal term from the cited formulas after computing $\operatorname{comm}_X(\operatorname{comm}_Y(\Lambda))$.

Take $1024$ further ordered labels and a temporary last position, and let $J$ be the shift to the next position, zero on the last. Write $D:=I+J\Lambda$. Its inverse is computed in increasing order by $v_j\gets v_j-\Lambda v_{j-1}$, using the updated preceding value. Evaluate
\[
 \operatorname{comm}_X(Y)-\operatorname{comm}_X(DYD^{-1})
 =J\operatorname{comm}_X(\operatorname{comm}_Y(\Lambda))+O(J^2).
\]
Indeed the linear term of $DYD^{-1}$ is $\Lambda Y-Y\Lambda$. The right side is a polynomial in the nilpotent shift with no constant term. Set the last input to zero. Use the first $1024$ input positions and the last $1024$ output positions. The term linear in $J$ gives the required diagonal and higher powers are strictly lower triangular in position order. The inner verification factors precede this order, so the calculation applies on their common diagonal, and the new order precedes the outer routing labels. The scalar commutator needs no shared call. The second commutator uses two applications each of $X,Y$. The four calls have total relative volume $4\cdot1025/1024\le4.004$. In the two orders for the second commutator, $D$ and its inverse together use four applications of $\Lambda$ per position. Including the separate diagonal and all signs, scalings and additions gives fewer than $2^{69}$ other gates per working entry.

Each shared sum has at most $2^\gamma$ phase products, with a private rise or fall per term in characteristic two and identity controls otherwise. Pad odd sets as there. Each phase can use $m=7\gamma/16$ paired columns of length $\beta_{\rm pair}\le685.6d\kappa^2/m$ by zero padding.
\end{proof}

\begin{lemma}\label{lem:tagged_paths_for_thirty_letter_markers}
For $\gamma>840000$ a multiple of $16$, put $w:=37\gamma/8$, $R':=\lceil w/10\rceil$ and $\tau:=\lfloor \gamma/300\rfloor$.
In each of $w$ slots give each of $R'$ rows a marker of alphabet size thirty.
There are $30^w2^\tau$ indexed paths with tags of $4\tau$ bits, each raising one marker from zero to one per slot.
More than $.998$ of source words have an assigned path, unique among paths of its tag entering its target.
Frequencies of each marker value in every slot at both assigned endpoints are at most $1.15/30$.
At every word with frequencies at most $1.16/30$, prescribing at most two allowed values per slot admits at most $2.45^w$ paths choosing allowed values throughout.
\end{lemma}
\begin{proof}
Sample paths and tags independently and uniformly, with independent slot choices.
For two paths with $U$ agreements, the probability at a uniform source that the first acts and the second acts backwards at its target is $30^{U-2w}$. Indeed a shared marker is tested just once and the remaining tests involve distinct markers. Since
$\E[30^U]=(1+29/R')^w\le\exp(290)<2^{420}$,
the expected fraction of sources with any such pair of distinct indices having equal tags is below $2^{420-2\tau}$ by the union bound.

For a uniform word, except on a fraction at most
$60w\exp(-R'(.14)^2/90)<10^{-6}$,
all frequencies differ from $1/30$ by at most $.14/30$ by the multiplicative binomial tail bound. Changing one marker per slot at an endpoint increases a frequency by at most $1/R'<.01/30$.
For each slot $i$ let $x_i$ be thirty times the zero-frequency minus one. These independent centered variables have total variance $29w/R'\le290$. Thus $\sum_i x_i^2$ has expectation at most $290$ and variance at most one. Indeed expanding the fourth moment of the sum of $R'$ centered indicators scaled by $30/R'$ gives
\[
 \sum_i\E[x_i^4]\le w(30^2\cdot29/(R')^3+3(29/R')^2)<1.
\]
The fourth moment of $\sum_i x_i$ is thus at most $1+3\cdot290^2$ by independence. By Markov's and Chebyshev's inequalities, outside a further fraction at most
\[
 \frac{1+3\cdot290^2}{(\tau/8)^4}+\frac{1}{(\tau/8-290)^2}<.001
\]
both $|\sum_i x_i|$ and $\sum_i x_i^2$ are at most $\tau/8$. Since $\ln(1+x_i)\ge x_i-x_i^2$ on the retained words, a random path acts there with probability at least $30^{-w}\exp(-\tau/4)$. The probability all samples fail is at most $\exp(-2^\tau\exp(-\tau/4))<10^{-6}$.

For the last assertion a fixed test has count $Z$ of mean at most $2^\tau(2.32)^w\le2.33^w$. Its moment $\E[2^Z]\le\exp(2.33^w)$ by independence. The chance any test fails is at most
\[
 30^{R'w+2w}\exp(2.33^w)2^{-2.45^w}<10^{-6}.
\]
Charging total loss if this happens and averaging gives the required sample.
\end{proof}

\begin{lemma}\label{lem:strict_priority_matching_for_thirty_letters}
Let $w>10^7$ be even and $R:=37.5w$. In the setting of Lemma~\ref{lem:ordered_matching_by_strict_priority} take $w$ slots of $R$ markers, each with $30$ values. Sample $256\cdot30^w$ independent uniform paths. The strict priority rule of that lemma retains expected fraction above $.334$.
\end{lemma}
\begin{proof}
Put $\theta:=30^{-w}$, $L:=256/\theta$. Condition on a sampled path, a uniform source admitting it and its target. At each slot other than the first let $Z_i,O_i$ count the zeros of the source and the ones of the target there, including the selected row in both counts. Put
\[
 A:=\prod_{i=2}^w 30Z_i/R,\qquad B:=\prod_{i=2}^w30O_i/R,
 \qquad P:=(A+B)/2 .
\]
Condition now on priority $j$ and the data used above outside the first slot. Averaging the remaining markers there, the probability that a competing sample of priority at most $j$ hits either endpoint is at most
$2\theta P(j+29)/R$ by a union bound. Indeed the selected row contributes one and the other $j-1$ rows each contribute $1/30$ to either count. Before averaging, the competing samples are conditionally independent. By convexity the expected retained fraction is at least
\[
 \frac{256}R\sum_{j=1}^R\E[(1-2\theta P(j+29)/R)_+^{L-1}].
\]
For fixed $P$ compare the decreasing sum with the integral from zero to one, losing at most $256\cdot30/R$. As $2\theta P\le 2/30$, the integral including the factor $256$ is
\[
 \frac{1-(1-2\theta P)^L}{2P}
 \ge\frac{1}{2(P+1/512)},
\]
using $1+t\le\exp(t)$.

Set $U_i:=15(Z_i+O_i)/R$ and $W:=\prod_{i=2}^w U_i^{-1}$. The two counts are exchangeable and the slots are independent. Thus $\E[W^2P]=\E[W]$. Also $Z_i+O_i=2+X$ for $X\sim\operatorname{Bin}(R-1,1/15)$. By the binomial theorem
\[
 \begin{aligned}
 \E[1/(X+1)]&=15(1-(14/15)^R)/R,\\
 \E[1/((X+1)(X+2))]&\le225/(R(R+1)).
 \end{aligned}
\]
Consequently $\E[U_i^{-2}]\le1$ and
$\E[U_i^{-1}]\ge 1-(14/15)^R-15/(R+1)$ by subtraction. It follows that $\E[W^2]\le1$ and $\E[W]\ge(1-.4/w)^{w-1}\ge\exp(-.4)>.67$. Cauchy--Schwarz now gives a retained fraction in expectation of at least
\[
 \frac{\E[W]^2}{2\E[W^2(P+1/512)]}
 -\frac{256\cdot30}{R}
 \ge \frac{.67^2}{2(.67+1/512)}-\frac{256\cdot30}{37.5\cdot10^7}>.334 .
\]
\end{proof}

\begin{lemma}\label{lem:terminal_cost_of_shared_phase_products}
In the setting of Lemma~\ref{lem:routing_cost_for_terminal_sparse_maps}, consider a shared sum of at most $2^\gamma$ phase products as in Lemma~\ref{lem:shared_computation_of_walsh_multipliers} or~\ref{lem:positive_ternary_share}.
Each has one of the indicated partial permutations and $m$ phases with paired lists of length $\beta_{\rm pair}$.
Put $w:=37\gamma/8$, $R:=37.5w$, $R':=\lceil w/10\rceil$, $\xi:=Rw\beta_{\rm pair}$ and $\xi':=R'w\beta_{\rm pair}$.
A triangular batch uses the following costs per entry.
\begin{enumerate}
\item[(a)] At most $1.946$ times the cost of four sparse calls of logarithmic sparsity at most $31\gamma$ and four Fourier changes of width $36\xi$.
\item[(b)] At most $1.005$ times the cost of four sparse calls each at logarithmic sparsities at most $39\gamma$ and $55\gamma$, eight Fourier changes of width $36\xi'$ and six of width $R'm\beta_{\rm pair}$.
\end{enumerate}
There are at most $2^{24}$ other gates per entry.
\end{lemma}
\begin{proof}
Use the digit and joint rank calculation of Lemma~\ref{lem:cyclic_digit_rank_and_cell_count}. Each path selects a row in each of $w$ slots. At fixed data frequency the original phase list consists of $m$ scalars $\upsilon_j$ of order dividing $\ell$. Use the signs specified by each tuple in the direct operators and the cell conjugations.
Use the direct polynomial from that lemma in the operators $\mathcal B_j=\upsilon_j^\epsilon(I-\mathcal R_j)$ with $\epsilon=1$ or $-1$ according to the sign on the first list, using those signed lists in $\mathcal R_j$ as well, giving the desired product times the identity plus a correction. For each error label, called a tuple below, the error after removing the phase product has the form
\[
 T^{-1}(P Q\otimes I)T
\]
where $T$ is a tensor of digit-controlled cell operators $\mathcal S_a$ from Lemma~\ref{lem:digit_construction_for_cyclic_phases}, with $a$ the digit value, and $P,Q$ are scalar digit matrices.

For the direct polynomial give each of $R$ rows per slot a marker with thirty values. Use case III of Lemma~\ref{lem:ordered_matching_by_strict_priority} with $h=w$, including the extra copy and register labels in the direct marker space. Attach each extra partial permutation and shift to the shift side alone, commuting with all character factors.
Apply the two frequency tests of Lemma~\ref{lem:terminal_balanced} with alphabet size $30$ and cutoffs $1.009/30,1.010/30$. Since $w>3.8\cdot10^6$ and $R=37.5w$, the expected losses are bounded by
\[
 120w\exp(-R(.009)^2/90),\qquad
 30^{Rw+2w}\exp(2^{68}\cdot2.02^w)2^{-2.03^w},
\]
each below $10^{-6}$. The first uses the multiplicative binomial tail on both endpoints. The second counts all $2^{68}30^w$ sampled paths, even ignoring the extra label tests, using independence of their marker choices. Thus fix a matching of density above $.5149$ with both tests. Use $256$ sets of copies and at most $\lceil256/.5149\rceil\le1.946\cdot256$ assignments. Attach the marker rises $0\to1$ and retain the ordered pairs. By Lemma~\ref{lem:terminal_reversal} the direct calculation is triangular with a known path at each diagonal label. Below, direct marker words include the extra labels.

Use a separate marker register on just the first $R'$ rows of each slot for the correction, with the paths and tags of Lemma~\ref{lem:tagged_paths_for_thirty_letter_markers}.
Distribute the same $256$ sets of copies over at most $\lceil256/.998\rceil\le1.005\cdot256$ assignments on the retained sources, leaving all direct markers available as labels. For each input label permute the rows of digits and cells within each slot so the path specified by that direct diagonal label goes to the assigned path on the separate markers. These are wire permutations, undone at output. The two registers of marker words are independent. More precisely, the direct assignments order the pairs of a direct marker word and a copy number, identically for every separate marker word. In the correction, every direct marker word is retained, and the copy numbers and separate marker words alone are distributed among the new assignments. This leaves the original direct label recoverable from the assigned source and the direct marker word.
Use full marker rises on compression by $QT$, now assigning disjoint intervals of the entire digit address on the $R'$ rows in all slots to the path tag, list and tuple. Each interval holds the rank index and all $w(R'-1)$ untouched digits in row order. The injection exists by Lemma~\ref{lem:cyclic_digit_rank_and_cell_count}, since $4\tau<.015\gamma$ and the sum of rank ratios over all lists and error labels is below $2^{-.015\gamma}$. The intervals are common to all paths. In particular the tag can be read without knowing the path.

At each target retain the tags of assigned paths entering it. Each retained target and tag identifies a unique path among all samples, hence a unique source. At the packed labels apply the original product $\prod_j \upsilon_j$ using the original lists in the six changes of Lemma~\ref{lem:packing_products_of_walsh_signs}, with controlled lists in the first $m$ slots. Only one direction per row is needed in each change, giving width $R'm\beta_{\rm pair}$.
Use full falls for expansion by $T^{-1}P$, requiring the tag of the path as well as its list and tuple interval. By the same uniqueness the only path acting backwards on a retained label is the assigned one. This gives the correction exactly on every designated input label. In particular it is diagonal in the order used for the direct polynomial. All assignments may share the same inner ordered factors, since their different placements and path permutations are outside the sums.

In the direct polynomial label each selected slot by inactivity or by the nonzero cyclic difference of the transition, at most $28$ choices together. Within a fixed direct tuple this determines the monomial. For each of the $28$ labels take a distinct intermediate marker value $c$.
Split each indexed term into a shift factor and a character factor using one intermediate state per cyclic difference. For an edge from digit $z$ to $a$ set $d'=p_z-p_a$. The shift factor changes the digit, includes the edge scalar and shifts the cell address $x$ by $d'\mu$, where $\lambda,\mu$ are the paired lists. It acts on both marker moves $0\to c$ and $c\to1$. The character factor fixes the digit and multiplies by
$\psi(\lambda,(d')^{\mathsf T}\mathcal K x)$.
Use this character at digit $z$ on $0\to c$ and at digit $a$ on $c\to1$. This is unambiguous since each difference is a matching between source and target digits. An inactive slot uses both moves with identity digit and cell operations.

On the same row distinct labels give zero in either order. At the same label the character on the source and on the target of any given shift uses the same direction. It is unchanged by any shift along that direction since the skew form vanishes there. Thus all shift factors commute with all character factors at fixed data frequency, including across lists. In their own product they give exactly the desired marked transition by Lemma~\ref{lem:digit_construction_for_cyclic_phases}.

At compression prescribe the entire incoming digit word on the selected rows, or at expansion prescribe the outgoing word. Put the corresponding column of $Q$ or row of $P$, the label placement and the shifts in one factor. Take the character factor independently of the actual digit, using the prescribed value. For the prescribed digit $a$ the direction is $p_a$ for compression and $-p_a$ for expansion. The same rule applies to unused slots with zero lists.
Use the two marker moves above or their reverses, now choosing $c$ by the class of $a$ in Lemma~\ref{lem:cyclic_digit_rank_and_cell_count}. Across terms, distinct classes give zero in both orders. In the same class all indicated shifts preserve all these characters by the vanishing skew form. Since the character factor does not read the digit, even the simultaneous placement of all packed digits commutes with it. Unchosen marker and cell rows are fixed. The reindexing of untouched digits occurs only on the shift side and does not affect any character. Put the original control and list coefficient on the shift side of the direct calculation and of compression only.

For odd $p$ use Lemma~\ref{lem:grouped_walsh_operations_with_marker_rises}. In characteristic two use the rise and fall identity of Lemma~\ref{lem:positive_ternary_share}. This gives four sparse calls for each of the three sums. Each order uses a Fourier change on all the cells of the relevant marker register and its inverse on the shift side, padding each row to $36$ cells. In this basis the shifts become characters of $\mu$. Thus both kinds of sparse calls use translations on the color data.

Project at every intermediate address to the second frequency test for the corresponding markers. For the direct polynomial this follows from the first test at either matched endpoint as in Lemma~\ref{lem:triangular_sparse_maps_with_signed_translations}. At compression use the input test and at expansion the output test of Lemma~\ref{lem:tagged_paths_for_thirty_letter_markers}. In all cases at most one marker per slot changes, so no intended product is lost. The pairing is applied before these restrictions, with projections inserted only on the corresponding reachable intermediate words in each order.
For the direct polynomial a prescribed label allows at most two marker values per slot in either direction, hence at most $2.03^w$ paths per label word. Both degrees are thus at most $2^{3.6\gamma}(28\cdot2.03)^w$.
At either end the character sum similarly allows $73^w$ prescribed words per path and list-tuple pair and at most $2.45^w$ paths for each prescription. For the shift sums at the ends allow all $30^w2^\tau$ paths. Fixing the full-word endpoint and path forces the prescribed word, leaving at most $73^w$ ranks. Fixing the packed endpoint forces the rank once the path and pair are given, leaving at most $73^w$ full selected words. Untouched digits undergo just the specified reindexing. This gives the bound $2^{3.6\gamma+\tau}(73\cdot30)^w$. The three degree bounds imply logarithmic sparsities at most $31\gamma,39\gamma,55\gamma$ respectively since $\gamma>840000$.

For the induction in Lemma~\ref{lem:triangular_sparse_maps_over_working_fields} take markers, digits and cells as ordinary addresses, including the packed labels replacing digit addresses. The cells are read in the changed basis on the shift side and retained in their original basis on the character side. The color coordinates are shared data. Selection bits and any private bits from Lemma~\ref{lem:positive_ternary_conjugate} are binary data. The signed flips contribute affine signs. A rise or fall is a flip with a weight depending on one bit, so any term tests at most two such bits. All degree bounds were obtained before any bit tests.
Even counting all paths the bits for each pairing number below $2^{100\gamma}$, and $24Rw+146\xi$ bounds the ordinary log side. Ten other gates per change or pairing and the diagonal operations fit the stated allowance.
\end{proof}

\begin{lemma}\label{lem:cyclic_digit_rank_and_cell_count}
For Lemma~\ref{lem:terminal_cost_of_shared_phase_products} one can use a digit of side $D\le73$ with at most $27$ nonzero supported cyclic differences and a partition into at most $28$ classes on which the skew matrix vanishes. The cell calculations use only $36$ cells per row, with $p_a$ for the direction of digit $a$.
There is a direct polynomial approximating the product of $m$ phases with an error given by a sum of terms each of the form of that product times a conjugated scalar digit matrix. The sum of their relative ranks over all lists and labels is below $2^{-.015\gamma}$.
There are fewer than $2^{3.6\gamma}$ list and label pairs for either the direct polynomial or the error. Each label fixes columns and signs of lists on the slots. A direct monomial uses one transition per active slot and is specified within its label by a subset of slots.
\end{lemma}
\begin{proof}
For $p=2$ let $D=73$, with $U$ the cyclic shift by one. Set $A:=\sum_{j\in S}U^j$ for
\[
 \begin{aligned}
 S:={}&\{0,9,17,18,25,27,33,34,35,36,41,45,49,50,\\
 &\phantom{\{}53,54,57,59,61,63,65,66,67,68,69,70,71,72\}.
 \end{aligned}
\]
The periodic indicator $f$ of $S$ satisfies $f(i+9)=f(i)+f(i+1)$ modulo two by the list, so the rows span dimension at most nine.
The diagonal is one and $S\cap(-S)=\{0\}$ modulo $73$.
Take an alternating matrix $\mathcal K$ over the ternary address field with entries $c_{u-v}$ indexed modulo $73$. Put $c_j=1$ for $j\in S\setminus\{0\}$ and $c_{-j}=-c_j$. Complete it by
\[
 (c_{11},c_{13},c_{15},c_{21},c_{22},c_{26},c_{29},c_{30},c_{31})
 =(-1,-1,-1,0,0,1,-1,0,-1).
\]
This form has rank at most $36$. Indeed the polynomial of the first column is divisible together with $X^{73}-1$ by the degree-$37$ polynomial with coefficients in increasing order
\[
 (1,0,0,0,0,1,0,2,0,2,1,1,2,2,2,0,2,0,1,2,0,1,0,1,1,1,2,2,1,0,1,0,2,0,0,0,0,2).
\]
These two short divisions may be checked by eliminating the coefficient in degree $i$ for $i=73,\ldots,37$ by subtracting twice that coefficient times $X^{i-37}$ times the listed polynomial. Both leave zero. The columns are cyclic shifts, so all lie in its ideal of dimension $36$ modulo $X^{73}-1$.
For the classes use $\{0\}$ and the following triples, whose differences lie in $\{\pm21,\pm22,\pm30\}$.
\[
\begin{aligned}
 &(64,42,21),(65,43,22),(56,34,13),(33,12,55),(26,4,47),(25,68,46),\\
 &(24,3,54),(57,35,5),(66,36,14),(1,44,23),(32,2,53),(67,45,15),\\
 &(41,11,63),(16,59,37),(50,20,71),(58,28,7),(49,27,6),(72,51,29),\\
 &(8,60,38),(17,69,39),(48,18,70),(40,19,62),(10,61,31),(9,52,30).
\end{aligned}
\]
Pass to the quotient by the radical, padding to $36$ coordinates. Denote the descended form again by $\mathcal K$ and the image of $e_a$ by $p_a$. All pairings are preserved. Each $p_a$ is nonzero, as is $p_z-p_a$ on every supported off-diagonal edge by its nonzero pairing with $p_a$.
For odd $p$ take $D=28$ and use the all-ones matrix $A$ with skew matrix one above and minus one below the diagonal, using singleton classes. Both orientations give one modulo two. Take $p_a=e_a$ padded to length $36$.
In either case use $p_a$ throughout Lemma~\ref{lem:digit_construction_for_cyclic_phases} in place of a unit direction. Each nonzero direction extends to a basis over the address field $\mathbf F_\ell$. Indeed $\mathcal R$ is the conjugate of $A\otimes I$ by the digit-controlled $\mathcal S_a$ on the cells, the diagonal blocks of $\mathcal B=\upsilon(I-\mathcal R)$ vanish and each supported transition has phase cancellation by the prescribed skew entry. The character is constant along the shift direction.

Use the strictly increasing list of lengths
\[
 1,3,7,15,\quad 7k/2-1,\ 4k-1 \qquad(k=8,16,\ldots).
\]
For a length $n$ let $a$ be the largest power of two at most $n$. At one column write $\upsilon_0$ for its phase. We construct an approximation $M_n$ to $\upsilon_0 I$ on $n$ consecutive slots. In characteristic two choose $\epsilon\in\{1,-1\}$ with $\epsilon a=1$ modulo three and use lists $\epsilon\lambda,\mu$ throughout the block. Sum over the $a$-subsets the products of the corresponding $\upsilon_0^\epsilon(I-\mathcal R)$.
The coefficient of a fixed erasure monomial of degree $j$ up to $n-a$ after factoring out the phase equals $\binom{n-j}{a-j}$ modulo two. This is one at $j=0$ and zero otherwise. Indeed $(1+x)^{n-j}=(1+x^a)(1+x)^{n-j-a}$ in characteristic two, and $n-j-a<a-j$.
In odd characteristic use the polynomial of Lemma~\ref{lem:polynomial_for_cyclic_phase_lists} on $n=2i+1$ slots, namely the single block $M_i$ from its proof. Its error starts above degree $i\ge n-a$.

In either case $E_n:=M_n-\upsilon_0 I$ has the form of the phase times a conjugated scalar digit matrix, since all those erasures use the same lists throughout the block. Its relative rank on the digits is at most
\[
 r_n:=\Pr[\operatorname{Bin}(n,9/73)>n-a].
\]
Indeed the scalar matrix is a sum of tensors of $A$ and $I$ with more than $n-a$ factors $A$. In a basis starting with $\operatorname{im}A$ its image is contained in the span of tensors using this initial set on more than $n-a$ positions. Here $\operatorname{rank} A/D\le9/73$.

Use $\Delta_1:=M_1$ and $\Delta_n:=M_n-M_{n^-}$ for the preceding length $n^-$, embedding the shorter block by identities. For a list of $m$ columns sum the products of successive $\Delta_n$ of total length at most $w$, with unused slots left unchanged. Each product has at most $2^m$ choices of block polynomials before the monomial expansion. Once these are fixed a subset of positions specifies the monomial.

To bound the error, with $t$ slots remaining use all lengths at most $t$ on the current column. For $t>0$ their differences sum to $M_n$ for the largest such length. Hence the error is $E_n$ times the exact remaining phases, plus a sum over lengths $j\le t$ of $\Delta_j$ times the corresponding suffix error on $t-j$ slots. With no slots and a nonempty suffix the error is minus the exact product, and with no columns it is zero. For these error terms keep $\Delta_1$ and use $E_j-E_{j^-}$ for every longer difference, recording the two choices separately. Thus each term is the phase product times a conjugated scalar digit matrix, including when consecutive lengths use different signs. The rank ratios multiply on disjoint slots.

Put $z:=2^{1/3}$ and
\[
 G:=z+\sum_{n>1}z^n(r_n+r_{n^-})<2^{1.2},
\]
where the sum runs over the listed lengths. For the numerical bound the partial sums through $7,31,127,255$ are below $1.84,2.17,2.26,2.261$ respectively, by substituting
\[
 r_n=73^{-n}\sum_{i=n-a+1}^n\binom ni9^i64^{n-i},\qquad z<1.259922 .
\]
For $k\ge128$ we have
\[
 r_{2k-1}\le2^{-1.209k},\qquad r_{7k/2-1}\le2^{-1.46k}.
\]
Increase the trial counts by one and use the exponential moment bound at $64/9$ and $16/3$ for thresholds $k$ and $3k/2$, respectively. Thus the contributions at $7k/2-1,4k-1$ sum to less than $2^{-.04k}+2^{-.29k}+2^{-.12k}+2^{-k}$, in total below $.030$ by summing over the dyadic $k$.

At a stopping column with $t>0$ slots the contribution to the relative rank multiplied by $z^t$ is at most $G$, by the summand for the next length after $n$. For $t=0$ the same holds. Each preceding column costs at most another factor $G$ by the difference expansion. Thus the sum of relative ranks over all lists and errors is at most
\[
 2^\gamma z^{-w}m G^m<2^{-.015\gamma}.
\]
Finally the number of direct or error labels, before monomial or digit expansion, is at most $2^\gamma(m+1)2^m\binom{w+m}m<2^{3.6\gamma}$. Record the number of completed columns, their lengths padded with zeros, and the choices in each difference. The bound uses $\binom{w+m}m\le(w+m)^{w+m}/(w^w m^m)$.
\end{proof}

\subsection{Numerical triangular batches}

\begin{lemma}\label{lem:transfer_graph_for_commuting_involutions}
Over every field, for each integer $h\ge2$ there is an integer $r^2$ with $h/128\le r\le h$ such that the product of $r^2$ commuting involutions can be obtained by a transfer matrix on the data and at most $2^{10}r^2$ occupied control bits, with extra states of relative dimension below $.00001$. Its transfers are a sum of at most $2^h$ weighted partial permutations of the control and state labels times products of at most $h$ of the involutions.

More generally, let a forward transfer matrix have input and output dimension $n$ and state dimension $a\le n$. Suppose its triangular batch on all $n+a$ entries costs $w$ per entry. Allow a linear map $P$ on the state preserving each position, initially the identity. With maximum gate weight $M$, summing the transfers over all paths with $P$ applied at each intermediate position costs at most
\[
 (1+a/n)w+(\operatorname{cost}(P)+a)/n+M
\]
per entry on a triangular batch with $(2n)^4$ times as many copies, counting the occupied controls separately.
\end{lemma}
\begin{proof}
Use the graph in the proof of Lemma~\ref{lem:choosing_block_length_for_involution_products} before the sweeps with $Q=h$. For $h\le2^{14}$ this is just one transfer of the product itself. Otherwise keep the initial addresses as inputs, the final addresses as outputs and the marked internal addresses as states. The internal marked fractions sum to less than $4\cdot10^{-6}$. Form the matrix of transfers from one mark to the next. That proof and Lemma~\ref{lem:mixed_lengths} give at most $2^h$ strings including endpoints before expanding any involution into private transitions. Each string specifies a partial permutation and a fixed product. Every path has a unique list of marked visits. The grouping identities hold in every characteristic by Lemma~\ref{lem:positive_shorten}.

The internal transfers are strictly forward in position order, so the state recurrence is nilpotent even with $P$. Apply the proof of Lemma~\ref{lem:terminal_companion}. Its companion polynomial $(z-1)^{(2n)^4}$ splits over the prime field, the state sums use prime-field gates and the finite geometric inverse uses only nilpotence. The same triangular circuit is used at every step. In its verification basis each diagonal block runs the exact recurrence, with the companion order following this copy order.
\end{proof}

\begin{lemma}\label{lem:perfect_matching_for_input_prefixes_and_suffixes}
For $m\ge2^{32}$ use $m$ input vertices, $m$ output vertices, $m$ auxiliary vertices and $2m$ equation vertices. There is a bipartite multigraph of variables versus equations with three sockets per input and output, eight per auxiliary variable and three ordinary and four auxiliary sockets per equation, with the following property. Retain all auxiliaries, any $r$ outputs and either the first or the last $m-r$ inputs, for any $0\le r\le m$. The retained graph has a perfect matching.
\end{lemma}
\begin{proof}
Match sockets of the two types independently and uniformly to the corresponding equation sockets.

It suffices to obtain both of the following properties.
\begin{enumerate}
\item Every set of $k\leq .44m$ equations has at least $k$ auxiliary neighbors.
\item Every set of $l\leq1.56m$ variables in some retained graph has at least $l$ equation neighbors.
\end{enumerate}
Indeed, in a retained graph, a violation of Hall's condition by $l>1.56m$ remaining variables would give $k:=2m-l+1$ equations with at most $k-1$ auxiliary neighbors.
Here $k\leq\lceil.44m\rceil$, so we prove the first property also up to this rounded endpoint.

For $k,l\leq\sqrt m$ the respective failure sums are bounded by
\[
 \sum_{1\leq k\leq\sqrt m}\binom{2m}k\binom mk(k/m)^{4k}
 +\sum_{1\leq l\leq\sqrt m}\binom{3m}l\binom{2m}l(l/(2m))^{3l}
 <1/4.
\]
The powers bound sampling without replacement and each term is at most $(20/\sqrt m)^k$ or $(20/\sqrt m)^l$ by $\binom ab\leq(ea/b)^b$.

Write $H=H_2$ for binary entropy.
Use $2^{aH(b/a)}/(a+1)\leq\binom ab\leq2^{aH(b/a)}$, obtained by taking a largest term in the binomial distribution of mean $b$.
For $k>\sqrt m$ set $t:=k/(2m)\leq.2201$.
Confinement to $k$ fixed auxiliary neighbors and a union bound give failure probability at most
\[
 \binom{2m}k\binom mk\frac{\binom{8k}{4k}}{\binom{8m}{4k}}
 \leq(8m+1)2^{mg(t)},\quad
 g(t):=-6H(t)+H(2t)+16t .
\]
Here $g(t)/t$ increases since $tg'(t)-g(t)=\log((1-2t)/(1-t)^6)>0$, using $(1-t)^6\leq(1+6t)^{-1}<1-2t$.
Thus $g(t)<-.2t$ by substitution at $.2201$.

For $l>\sqrt m$ choose $z$ auxiliary variables among the $l$ variables.
Put $i:=l-z$. The ordinary sets number at most
\[
 2\sum_{x=0}^i\binom mx\binom{m-x}{i-x}=2^{i+1}\binom mi.
\]
Indeed for $x$ outputs the input vertices all lie in a prefix or suffix of size at most $m-x$. Put $u:=i/m=2t(1-p)\le1$ with $p,t$ as below.
Confinement to $l$ equations requires $8z\leq4l$.
With $p:=z/l$ and $t:=l/(2m)\leq.78$ the failure probability for this pair of sizes is at most
\[
 \binom{2m}l2^{i+1}\binom mi\binom mz
 \frac{\binom{3l}{3(l-z)}\binom{4l}{8z}}
 {\binom{6m}{3(l-z)}\binom{8m}{8z}}
 \leq 2(8m+1)^2 2^{m(f(t,p)+D(u))},
\]
where
\[
 f(t,p):=2H(t)-4H(t(1-p))-7H(2tp)+t(6H(p)+8H(2p)),\quad
 D(u):=H(u)+u-2H(u/2).
\]
Again $f(t,p)/t$ increases in $t$, since
\[
 (\ln2)(tf_t-f)\geq2\ln(1-t)+4t(1-p)+14tp>0.
\]
Here $-\ln(1-x)\geq x$ and $\ln(1-t)+2t$ is concave and positive at $.78$, vanishing at zero.
For $t\le.78$ the function is concave in $p$ since
\[
 \frac{p\ln2}{2t} f_{pp}
 =\frac{2p}{(1-p)(1-t(1-p))}+\frac7{1-2tp}
 -\frac3{1-p}-\frac8{1-2p}<0
\]
for $0<p<1/2$, using $1-t(1-p)\geq p$.
Also $D(0)=0$ and $D'(u)=\log((1-u)/(1-u/2))$, so $D$ is nonpositive and concave. For $a\le t\le b$ we therefore have
\[
 \frac{f(t,p)+D(u)}{t}\le W(p):=\frac{f(b,p)}b+\frac{D(2a(1-p))}a ,
\]
omitting the second term when $a=0$. The right side is concave in $p$ on its domain. At the respective triples
\[
 (a,b,p_0)=(0,.64,.1952),\quad (.64,.72,.2787),\quad (.72,.78,.3266)
\]
substitution gives $W(p_0)<-.17,-.63,-.38$ respectively and $|W'(p_0)|<.01$. The tangent bounds give $f(t,p)+D(u)<-.1t$, including endpoints by continuity.

The two remaining failure sums are together at most $(20m)^5 2^{-.025\sqrt m}<1/4$, proving existence.
\end{proof}

\begin{lemma}\label{lem:unique_recovery_over_laurent_series}
In Lemma~\ref{lem:perfect_matching_for_input_prefixes_and_suffixes} give the $14m$ edges distinct weights $T^{2^j}$ for $0\le j<14m$ and set the weighted sum at each equation to zero over the Laurent series field $K((T))$. For each retained set the other variables determine all retained variables uniquely. In particular the outputs are a fixed linear function of the inputs. Each solve can be written using one shift and sign per nonpivot socket, with every walk in the resulting equations having total shift at least $-2^{14m}$.
\end{lemma}
\begin{proof}
Among perfect matchings of the retained graph choose the one minimizing the sum of edge exponents. All matching sums are distinct by binary expansion, including for parallel edges. This proves nonsingularity by the determinant expansion. Taking $r=m$ defines the map from inputs to outputs.

In each equation solve for its matched variable by dividing through by the matched monomial. Each other socket gives a directed edge from its variable to the matched one, of sign minus and shift equal to its exponent less the matched exponent. Any directed simple cycle has strictly positive total shift, since changing the matching along it would otherwise contradict uniqueness or minimality. This includes loops coming from parallel edges. Remove cycles from any walk. On the remaining simple path the matched exponents subtracted are distinct, so their sum is below $2^{14m}$. This proves the lower bound also for every subwalk. Moreover as the length increases the shift tends to infinity, since each removed simple cycle contributes at least one and has length at most $2m$. Consequently repeated substitution gives a well-defined Laurent series for each unknown, as a sum over walks starting at prescribed variables. It satisfies the equations and hence is the unique solution.
\end{proof}

\begin{lemma}\label{lem:private_bit_weight_thresholds}
Let $m\ge2^{32}$ and take commuting linear maps $\Omega_i$ over the prime field on a common data space of side $N$. Suppose each costs at most $W\le100$ gates per entry. Give each a private bit and put
\[
 S_i:=I+\partial_i^+\Omega_i,\qquad Z:=\prod_{i=1}^m S_i.
\]
In the column basis of $Z$ let $\Theta_\rho$ project onto the words with at least $\rho$ private ones. The direct sum over $1\le \rho\le m$ costs at most $20.51+W/2$ gates per entry on a triangular batch of at most $2^{40m}$ copies. Outside the given maps only additions, subtractions and signs are needed.
\end{lemma}
\begin{proof}
Use the code of Lemma~\ref{lem:unique_recovery_over_laurent_series} over the Laurent series field. Put $L:=2^{16}m$ and take shifts $1-m\le \delta\le L-1$. As in Lemma~\ref{lem:triangular_batches_for_subset_thresholds} split the inputs at times $1\le t\le L$ using
\[
 a_{i,t}=b_{i,t}+c_{i,t},\qquad
 (\mathcal B_\delta)_i=b_{i,\delta+i},\qquad
 (\mathcal C_\delta)_i=c_{i,\delta+m+1-i}.
\]
The lists have zero inputs at nonpositive times and extra variables after time $L$. Encode each list by the same code. At position $i$ require its output to lie in the image for the first list and the kernel for the second list of the projection
\[
 \Lambda_i:=Z{\bf1}_{\text{bit }i=1}Z^{-1}
 =\begin{pmatrix}0&0\\-\Omega_i&I\end{pmatrix}.
\]
The identity follows since the other factors commute with the bit test and $S_i$.

In the column basis of $Z$ at a word of weight $w$, the first list has $m-w$ prescribed zero outputs and the second has $w$. Thus the first $w$ inputs of $\mathcal B_\delta$ and the last $m-w$ inputs of $\mathcal C_\delta$ are free, respectively, by Lemma~\ref{lem:perfect_matching_for_input_prefixes_and_suffixes}. In each case all free positions precede the remaining ones in time. Consequently at every actual time $c_{i,t}$ is already determined by earlier times if $i\le w$, and $b_{i,t}$ is so determined otherwise. Splitting specifies the free input. Thus the map to $b$ on the actual times is uniquely determined and lower triangular in time with diagonal $\bigoplus_i \Theta_i$.

We now solve in physical coordinates, in order of increasing private weight. At a word of weight $w$ the first list has prescribed zeros on positions whose bit is zero. In the second list, at each position with bit one prescribe $\Omega_i$ of that output at the word obtained by clearing bit $i$. These values are available by the word order. Again use the indicated free inputs of the two lists. Set them to zero outside the actual times, and use the splitting equations successively at actual times. Solve each list as soon as its free inputs are known. Initially ignore the zero constraints on determined inputs at nonpositive times. The resulting calculation is unique by the two successive orders, first on words, then on times.

To justify the boundary, construct a solution of all the equations in the column basis in increasing word order. At nonpositive times put the free entries equal to zero. All determined entries at such times are then zero by homogeneity and the strict time order within each list. At actual times use splitting as above. At later times choose each free entry to make the corresponding physical free entry zero. This is possible because $Z$ is unit lower triangular on words, and the free positions for the current word in the two descriptions are the same. No splitting equation is imposed there. The resulting physical solution obeys even the free boundary prescriptions of our calculation. By uniqueness for the calculation with the determined boundary constraints omitted, those constraints hold automatically.

Take $d:=2^{32m}$ copies at each time as coefficients of powers $0,\ldots,d-1$ of $T$. It suffices to keep every coefficient in the common range
\[
 -A\le j<d+A,\qquad A:=2^{20m}.
\]
Indeed the number of separate list solves on any dependency path is at most $2(m+1)(L+m)$, since the weight can increase only $m$ times and at each word each list is solved once. All other steps preserve exponents. Thus every subwalk has shift at least $-2(m+1)(L+m)2^{14m}>-A$ by Lemma~\ref{lem:unique_recovery_over_laurent_series}. A walk from a supplied coefficient to a requested one stays in the indicated range by applying this to its prefix and suffix at each vertex. Within a solve the finite coefficient graph has no directed cycle since a cycle would have zero shift. We can therefore evaluate it in a topological order with out-of-range wires zero. This computes exactly the requested coefficients. The diagonal in time is independent of $T$, so taking the coefficient label after time gives the claimed triangular batch, with $Ld<2^{40m}$ copies.

Store wires up to sign, using addition or subtraction for each sum of two signed wires and tracking the sign. For a fixed word, time and exponent these signs are common to the whole data vector, so they pass through the linear $\Omega_i$. Each equation with $k$ sockets left after removing prescribed zeros needs at most $k-2$ gates, since one socket is the pivot. Count the four auxiliary sockets even at the boundary, using zero wires where necessary. Thus each solve costs at most $10m$ per coefficient and data coordinate. In the first list omit the three sockets of every prescribed zero output, saving $1.5m$ on average over words. In the second charge the prescribed output calculations at most $mW/2$ on average. Splitting and correcting final signs together cost at most two per actual input entry. Outside the supplied exponent interval the splitting right side vanishes, so only a signed wire is needed. The total per entry is at most
\[
 2+(1+m/L)(1+2A/d)(18.5+W/2)<20.51+W/2.
\]
\end{proof}

\begin{lemma}\label{lem:triangular_prime_radix_and_subset_transforms}
Let $K_p:=\mathbf F_p$ and $\ell:=2$ for odd $p$, and $K_2:=\mathbf F_4$ and $\ell:=3$ for $p=2$. At every integral width $y\ge1$ the transform $D_\ell^{\otimes y}$ and binary subset summation have triangular batches over $K_p$ with the costs of Lemma~\ref{lem:triangular_sparse_maps_over_working_fields}, of cost at most $2^{37.04}\sqrt y$ per entry on at most $\operatorname{tow}_2((1+y)^{256})$ copies.
\end{lemma}
\begin{proof}
Set $B:=2^{37.04}$. For $y<2^{72.4}$ use one binary operation per digit and entry in the binary cases. In the ternary case use the two-coordinate computation below on the entire tensor, with at most $5y/3+12$ gates per entry counting the endpoint changes. This is within $B\sqrt y$ since $(5/3)2^{36.2}+12<B$. Otherwise induct on $y$. Put
\[
 m:=\lfloor y/36\rfloor,\qquad \ell_0:=2^{-34.54}\sqrt y>3,\qquad
 \ell_{\rm cut}:=\lceil \ell_0\rceil,\qquad Q:=\ell_{\rm cut}-1 .
\]
Use $m$ groups of thirty-six digits. Treat the remaining digits directly.

Write $U$ for the required one-digit map. Pair the thirty-six digits in each group and use the product $\Omega_i$ of the eighteen involutions $(U\otimes U^{-1})P$, with $P$ the exchange. A product of the $\Omega_i$ gives the desired tensor up to monomial maps on input and output. Indeed for Fourier use reflection and scaling on the inverse digit, and for binary subset summation its inverse is obtained by conjugating with a sign. In the binary cases each $\Omega_i$ costs at most $37$ prime-field gates per entry, including the combined scaling.

For ternary Fourier in characteristic two use one shared binary coordinate for the representation of $\mathbf F_4$ on the basis $1,\omega$ with $\omega$ the primitive cube root. Use the represented $\Omega_i$ on this coordinate throughout. They are commuting binary involutions since representation preserves products. Inversion on a digit uses reflection. The forward transform of three inputs $a_t+\omega b_t$ for $t=0,1,2$ takes ten binary gates. Put
\[
 A:=a_1+a_2,\quad B':=b_1+b_2,\quad C:=a_0+B',\quad D:=b_0+A .
\]
The three output pairs are
\[
 (a_0+A,b_0+B'),\qquad(C+a_2,D+b_1),\qquad(C+a_1,D+b_2)
\]
by $\omega^2=1+\omega$. Thus a group costs $36\cdot10/6=60$ gates per entry. Over $K_2$ diagonalize the multiplication matrix of $\omega$ at the two ends. This gives the original scalar and its conjugate throughout the represented product, so the second copy is corrected by reflection. These endpoint basis changes cost at most twelve weighted gates per entry. The common data side $N$ in all cases is at most $2\cdot3^y\le2^{100(m+1)}$.

Give each group one private bit and use the notation of Lemma~\ref{lem:private_bit_weight_thresholds}. Write $S$ for the flip of all private bits and $D$ for the product of the signs on zero in those bits. Put $A:=ZD$. The two by two block on a single bit is $\mathcal B(\Omega_i)$ in Lemma~\ref{lem:marked_paths_for_commuting_involutions}. By that lemma and Lemma~\ref{lem:positive_shorten}, $A^2=I$ and $(SA)^3=\prod_i\Omega_i$, tensored with the identity on the private bits. Thus
\[
 (SA)^2 S D=(SA)^3 A D=(\prod_i\Omega_i)Z .
\]
On ordering the private words by increasing weight, $Z$ has identity diagonal and is lower triangular since every nonidentity term raises at least one bit. Consequently two applications of $Z$ suffice for a triangular batch. Count the private bits as ordered copies, with ties broken arbitrarily, and put this order after all orders used in the two applications. Only the complete displayed composition needs to preserve this final triangularity. All signs of a stage combine into a single diagonal.

To apply $Z$ use the $\ell_{\rm cut}$ offsets of Theorem~\ref{thm:triangular_walsh_batch_bound} on private weights. In each interval retain just the entries with both weights in it. For an interval ending before $\rho$, the omitted tail of a column starting there lies in the span of columns of weight at least $\rho$ by triangularity. Hence subtracting $\Theta_\rho$ of the truncated column restores the original column. The last interval needs no correction. Use each $\rho$ once across the offsets, padding with zeros. The truncated outputs in a copy occupy disjoint intervals. From their union subtract the corrections one at a time, at cost including Lemma~\ref{lem:private_bit_weight_thresholds} with $W=60$ of at most $51.51m/\ell_{\rm cut}$ per entry.

Let $\widehat{\partial}_i^+$ agree with $\partial_i^+$ except that it vanishes on moves crossing a cut. The operators $\widehat{\partial}_i^+\Omega_i$ commute since all moves increase private weight by one and the $\Omega_i$ commute. Each squares to zero. Split the coordinates into $r^2$ groups as in Lemma~\ref{lem:transfer_graph_for_commuting_involutions} with parameter $Q$, of size at most $b:=\lceil m/r^2\rceil$. The products of $I+\widehat{\partial}_i^+\Omega_i$ within these groups become commuting involutions on attaching the signs of the corresponding private weight parities as in Lemma~\ref{lem:positive_shorten}. Restore the combined sign afterwards.

Each transfer term makes at most $Q$ insertions among at most $Qb$ coordinates since all surviving transitions stay within a weight interval containing at most $\ell_{\rm cut}$ levels. For each insertion there are at most $2\cdot3^{36}$ transitions in either direction, including the shared coordinate. The direct sum over offsets thus has both degrees at most
\[
 1+2^Q(2\cdot3^{36})^Q\sum_{j\le Q}\binom{Qb}j
 \le1+2^Q(2\cdot3^{36})^Q b^Q\exp(Q).
\]
Here $b\le 1+2^{14}y/(36Q^2)\le2^{79.67}$ since $2\ell_0/3\le Q<\ell_0$.

Apply Lemma~\ref{lem:triangular_sparse_maps_over_working_fields}. Its parameter $\ell_\sigma$ is at most $141.2Q$, using $Q\ge3$ and
$79.67+2+36\log3+\log(\exp(1))+3/3<141.2$. All supplied widths are below $y/2$, since $2^{49}\cdot141.2^2\cdot2^{-69.08}<1/2$. The sparse cost by induction is at most $2^{25.37}(141.2Q)B$ per transfer entry. The identity state action costs nothing. The companion additions, endpoint maps, signs, scalings and remaining digits together cost below $1000$ per entry, covered by $.01m/\ell_{\rm cut}$ since $m/\ell_{\rm cut}>10^6$ by $y\ge2^{72.4}$. Using $Q<\ell_0\le \ell_{\rm cut}$ and counting both applications, the total cost divided by $B\sqrt y$ is therefore at most
\[
 2((51.52/36)2^{34.54-37.04}+1.001\cdot141.2\cdot2^{25.37-34.54})<1.
\]

The transfer side is below $2^{2^{12}y}$ including offsets, private bits, controls and states since $r^2\le y$. The companions, threshold copies, controls and offsets together use fewer than $2^{20}y^2$ bits apart from sparse batches. The total copy count is bounded by
\[
 2^{2^{20}y^2}
 \operatorname{tow}_2((2^{13}y)^{12})^{3}
 \operatorname{tow}_2((1+y/2)^{256})^{3\cdot 2^{y+200}},
\]
using $\ell_\sigma^2\le y$. Taking two logarithms gives at most $(1+y/2)^{256}+y+210+3\log y<(1+y)^{256}$. Sparse factors precede the companion, threshold, offset and control labels. After taking the companion and threshold diagonals each application of $Z$ restores its auxiliary controls, and the last private diagonal gives $\prod_i\Omega_i$ as shown above.
\end{proof}

\begin{lemma}\label{lem:weighted_triangular_sparse_matrices}
Let $u\ge 2^{105}$ and $F:=\mathbf F_p(\zeta_\varpi)$ for $\varpi=\ell^e$, $e\ge1$, with $\ell$ as in Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms}. Give weight $\varpi$ to gates and output scalings outside the prime field. A matrix over $F$ of side $N\le2^{2^{22}u}$ and logarithmic sparsity $\ell_\sigma\le2^{13.5}\sqrt u$ in the notation of Lemma~\ref{lem:triangular_sparse_maps_over_working_fields} has a triangular batch of weighted cost at most
\[
 2^{62.41}\ell_\sigma+2^{38}\varpi
\]
per entry on at most $\operatorname{tow}_2((1+u)^{512}/2)$ copies.
\end{lemma}
\begin{proof}
For $\ell_\sigma<38$ evaluate directly. Otherwise use Lemma~\ref{lem:triangular_sparse_maps_over_working_fields} and Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms} with $B=2^{37.04}$. In the outermost use of Lemma~\ref{lem:pattern_registers_for_shared_sparse_maps} charge all endpoint maps and corrections at weight $\varpi$. These cost below $2^{38}\varpi$.
All other operations can be performed over the prime field in odd characteristic.

In characteristic two the diagonal blocks of the middle map and the two slot changes of the outer route are binary, since the middle map sums translations with binary coefficients. Realize them over $\mathbf F_4$ before descent. Represent each wire in the binary basis $1,\zeta_3$ to compute on two independent labels. A binary gate requires two additions. Any other gate uses at most six, since each output coordinate is a sum of at most four inputs. Nontrivial scalings take at most two binary gates. Thus the cost per label is at most the weighted cost already charged in Lemma~\ref{lem:triangular_sparse_maps_over_working_fields}, giving $2^{62.41}\ell_\sigma$ per entry.

The verification basis on each ordered factor is represented on the same two labels by the ordinary multiplication matrices. These matrices commute, so the represented changes of basis on distinct ordered factors commute. The binary middle and slot maps on each diagonal block act independently on the two labels. Extend the represented circuit to $F$ and repeat all other outer operations identically on both labels, including the corrections. This gives a triangular batch with the claimed weights.

All supplied widths satisfy $v\le2^{49}\ell_\sigma^2\le 2^{79}u$. Including the possible doubling, the number of copies is at most
\[
 2 \operatorname{tow}_2((2^{23}u)^{12})
 \operatorname{tow}_2((1+2^{79}u)^{256})^{2^{\ell_\sigma^2+200}} .
\]
Its double logarithm is at most $(1+2^{79}u)^{256}+\ell_\sigma^2+203<(1+u)^{512}/2$.
\end{proof}

\begin{lemma}\label{lem:forward_involution_graph_on_the_diagonal}
For $g\ge2^{28000}$ pad a list of $g$ commuting involutions to integral length $r^2$, with $r\le1.002\sqrt g$. There is a forward transfer graph as in Lemma~\ref{lem:transfer_graph_for_commuting_involutions} giving their product on the triangular diagonal of its occupied controls, in an ordinary basis. It uses fewer than $2r^2$ control bits and internal state fraction below $.031$. There are at most $2^{64r}$ transfer terms, each with at most $3.2r$ basic factors.
\end{lemma}
\begin{proof}
Choose $i$ so $256\le g/2^{27(i-1)}<256\cdot2^{27}$, so $i\ge1000$. Put $L:=\lceil g/2^{27(i-1)}\rceil$ and $v:=r^2:=L2^{27(i-1)}$. Then $r\le\sqrt{257/256}\sqrt g$.
Use the grouping graph of Lemma~\ref{lem:terminal_lengths}(a) with one instruction per block at the top, then subdivisions into $128$ parts with blocks of $2^{20}$ at every further level. Keep its three lists at lower levels, using Lemma~\ref{lem:positive_shorten}. At the top use the two lists $(SA)^2 SD$ of Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms}. Restrict the top bits at both endpoints to the same $2^{v-2}$ strings of weight within $.17r$ of $v/2$. There are enough by the central mass and ratio estimates of Lemma~\ref{lem:terminal_band}, since
\[
 2(.17-2^{-50})\cdot .7978(1-2\cdot.1701^2)>1/4.
\]
Order these labels by increasing weight. This restriction preserves triangularity and the diagonal because the two-list identity holds before restriction.

The first list starts and the second ends in this band, since the flips complement the weights. Throughout the first list discard top addresses below the band, and throughout the second discard those above it. This preserves every contributing path by monotonicity. There are $n_j:=2\cdot384^{j-1}$ nodes at each depth $1\le j\le i$, and depth $i+1+k$ has at most $2\cdot384^{i-1}L2^{20k}$ nodes for $0\le k\le i$ during expansion, so take $n_j:=2^{36}2^{15j}$ thereafter. Indeed $384\cdot2^{20}\le2^{30}$. The graph has fewer than $v^3$ positions since even $10\sum_{j=1}^{2i+1}n_j<v^3$ by $v\ge256\cdot2^{27(i-1)}$. The private bits number fewer than $v\sum_{k\ge0}(384/2^{27})^k<2v$ control bits.

Take $t_1:=1.42$, $t_2:=2.38$, $t_j:=2.3\sqrt j$ thereafter. Mark the endpoints. At depth one test only for upward deviation at least $t_1r$ immediately before the intervening flip. At every deeper node test the nonempty inherited sets and those of its parent for downward deviation on entry and upward deviation on exit, marking at $t_j$ times the square root of the set size. Thus depth two uses six one-sided tests per node. The tail estimate $.21\exp(-2t^2)/t$ of Lemma~\ref{lem:terminal_lengths} applies at $t_1,t_2$ by the same central mass and ratio proof, since all tested sets there have sizes divisible by $2^{100}$. Allowing a factor four for the endpoint restriction, the internal fraction is at most
\[
 4(\frac{.21}{t_1}\exp(-2t_1^2)+6n_2\frac{.21}{t_2}\exp(-2t_2^2)
 +\sum_{j\ge3}8j n_j\exp(-10.58j))<.031 .
\]
Sum the first series through ten with geometric tail ratio $1/4$. From $i+1$ the ratio is below $.84$ and the sum below $2^{-100}$.

Consider a segment between consecutive marks. Write $H_l$ for its number of rises at level $l$. The inherited set of this level at depth $j\ge l$ has size at most
$v2^{-27(l-1)}128^{l-j}$, since the subsequent subdivisions into $L$ and $2^{20}$ parts also shrink by at least $128$. Apply the boundary count of Lemma~\ref{lem:terminal_short_top} with
\[
 T:=t_2+\sum_{j\ge2}128^{(1-j)/2}(t_j+t_{j+1}) .
\]
If the intervening flip is internal, each list uses at most $(.17+t_1)r$ rises at level one. Otherwise, within the first list count up to the last complete depth-two child strictly inside the segment. The lower band cutoff and the parent test on exit give at most $(.17+t_2)r$ rises there. Use the reverse count in the second list. A remaining boundary portion costs at most $(T-t_2)r$ apart from two possible entry rises. Indeed at depth $j$ count complete children up to the last internal exit using the test there on the parent and the lower test at entry to the node. Descend on the remaining boundary. Reversing uses the upper test on exit and the lower test at the first internal entry. If there is no complete child at depth two, follow both boundaries, descending until they separate. A portion with two internal child tests uses their difference on the parent set. These estimates give
\[
 H_1\le2+r\max\{.34+2t_1,.17+T,2(T-t_2)\}<3.19r .
\]
At higher levels, count $2t_l$ standard deviations on each complete list, and at most two boundary chains with two tests per depth as in Lemma~\ref{lem:terminal_short_top}. Thus
\[
 \sum_{l=2}^i H_l\le2i+r\sum_{l\ge2}
 (4(3\sqrt{128/2^{20}})^{l-1}t_l+
 4\cdot2^{-27(l-1)/2}\sum_{k\ge0}128^{-k/2}t_{l+k+1})<.336r .
\]
For both bounds sum through ten with tail ratio $1/4$ and use $2i<.0001r$.

There are at most $H_1+1$ basic instructions and fewer than $353000r$ nonbasic ones, since $2^{20}(.336+.0001)+.01<353000$ and $n_iL<.01r$. As in Lemma~\ref{lem:terminal_lengths} the rise positions specify the decisions, and the two endpoints, signs and termination use fewer than $.1r$ further bits. Thus $3.526\log(353001\exp(1)/3.526)+.1<64$ proves the term count. Each term still acts by a partial permutation on the controls and states times the indicated product.
\end{proof}

\begin{lemma}\label{lem:triangular_decomposition_with_common_digits}
Let $\varrho_0:=6\cdot128^k$ with integer $k\ge1000$, $\varrho:=\varrho_0\log\ell$, and $2\le n=\ell^m\le2^\varrho$. A matrix on $n$ coordinates has the decomposition of Lemma~\ref{lem:matrix_decomposition_with_a_shared_register} on the triangular diagonal of $4\varrho_0$ private bits in an ordinary basis, with a common register of $\varrho_0$ radix-$\ell$ digits. At heights $\lambda=1,3/2,2,5/2,\ldots,\varrho_0$, retaining the entire common register, the intermediate relative sizes are at most $p_\lambda$ with
\[
 \sum_\lambda p_\lambda 2^{2.75\lambda}<2^{6.8}.
\]
Consider up to $3.2r$ such applications on distinct external factors with the same $\varrho_0$, for any $r\ge1$. At prescribed heights of total at most $31.5r$ one may record the external choices in either direction, including the union over common values, using at most
\[
 22.74r\sqrt{3.2\cdot31.5\varrho}\text{ bits}.
\]
This applies to either part in each application, or to both together when between them only the common register and unrelated factors can change.
\end{lemma}
\begin{proof}
Identify the matrix address $x$ with $m$ digits and write $y$ for the first $m$ digits of the common register. Swap $x,y$, apply the matrix on $y$ and swap back. Each swap uses, in order,
\[
 y\gets x+y,\qquad x\gets y-x,\qquad y\gets y-x
\]
in the digit vector space. Only the middle operation changes an external address. It is a product of $m$ commuting involutions, each depending on one common digit. Pad to length $v:=\varrho_0$ with identities.

Use the construction of Lemma~\ref{lem:terminal_whole} with two lists per grouping as in Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms}. Group first into blocks of six and thereafter into blocks of $128$. At level $j=1,\ldots,k+1$ there are $2^j$ lists per graph of $n_j:=v/(6\cdot128^{j-1})$ instructions each. Thus each graph uses at most $\sum_j 2^{j-1}n_j<2v$ private bits. Both graphs together need fewer than $v^3$ positions by counting at most $2^{k+1}$ roots per graph and at most $128$ children per expansion.
Use separate private registers for all groupings, shared by the two lists within a grouping. At the first five levels restrict the endpoints of each grouping to the same $2^{n_j-3}$ strings of weight within $.08\sqrt{n_j}$ of half. Indeed the central mass and ratio calculation of Lemma~\ref{lem:terminal_band} gives
$2(.08-2^{-50})\cdot.7978(1-2\cdot.0801^2)>1/8$. Each of these $n_j$ is even and exceeds $2^{100}$.

Order the private factors from deeper to shallower levels, with increasing weight within each factor. At any grouping, first take the diagonal of the complete deeper substitutions. The two-list formula then applies to commuting involutions on all older coordinates by Lemma~\ref{lem:positive_shorten}. Endpoint restriction is a coordinate projection and injection in this private basis, outside its two lists. It preserves triangularity with the required diagonal. No diagonal is taken inside a partially traversed grouping. Thus the full graph for each middle update, before splitting by height, is triangular with the required diagonal, including on arbitrary values of the common register.

In each of the first five levels test only for upward deviation immediately before the flip between the two lists. Deeper down test each list on entry for downward deviation and on exit for upward deviation. For deviation $d$ in the indicated direction, replacing negative deviations by zero, use value $d^2/n_j-2(j-1)$. Round the maximum test value strictly up to the next multiple of $1/2$, taking $\lambda$ to be this height or one, whichever is larger. At height one use the initial cut and require every test value below one. Otherwise cut at the first attainment of a test value at least $t:=\lambda-1/2$, requiring this and all later values to be below $\lambda$. This partitions the complete trajectories as in Lemma~\ref{lem:terminal_whole}. We have $\lambda\le v$ by $d\le n_j/2$.

Put $p_1:=1$. A later cut at level $j$ costs at most $\exp(-2t-4(j-1))$ of unrestricted labels by the one-sided tail bound of Lemma~\ref{lem:marked_paths_for_commuting_involutions}. At the first five levels for $t<100$ include another factor $.21/\sqrt t$. Indeed apply the proof of Lemma~\ref{lem:terminal_lengths} with $n=n_j\ge2^{100}$ and $1\le u:=\sqrt{t+2(j-1)}<11$. At $k':=\lceil u\sqrt n\rceil$ its bound is
\[
 \frac{.8}{\sqrt n}\exp(-2(k')^2/(n+2k'))\frac{n/2+k'+1}{2k'+1}
 \le\frac{.21}{\sqrt t}\exp(-2u^2),
\]
since $2u^2-2(k')^2/(n+2k')\le4u^2 k'/n<.001$.
Only one graph and at most $\min(j,5)$ endpoint restrictions are open. The two graphs give respective sums of coefficients at the first five levels and the rest of at most
\[
 16\sum_{i=0}^4 (16\exp(-4))^i<22.59,\qquad
 8\cdot8^5\frac{(2\exp(-4))^5}{1-2\exp(-4)}<.018 .
\]
Thus take $p_\lambda:=(4.75/\sqrt t+.018)\exp(-2t)$ for $t<100$, and $24\exp(-2t)$ otherwise. The moment bound follows by summing through $t=99.5$ and using
\[
 \begin{aligned}
 &2^{2.75}+\sum_{i=2}^{199}(4.75\sqrt{2/i}+.018)\exp(-i)2^{1.375(i+1)}\\
 &\qquad +\frac{24\exp(-200)2^{1.375\cdot201}}{1-2^{1.375}/\exp(1)}<109<2^{6.8}.
 \end{aligned}
\]

Discard cut addresses without an admissible private trajectory on each side. Every remaining partial trajectory extends to a complete one in the private decisions, which are independent of the data and common register. In one graph at height $\lambda$ each tested deviation is at most $\sqrt{n_j(\lambda+2(j-1))}$. At the first five levels, the first list starts and the second ends within $.08\sqrt{n_j}$ of half. By complementation at the intervening flip, their combined number of rises in one grouping is at most
$\sqrt{n_j}(.16+2\sqrt{\lambda+2(j-1)})$. For deeper groupings the two tests per list give $4\sqrt{n_j(\lambda+2(j-1))}$ instead.

Sum over the applications, separately for each of the two graphs. Put $H:=31.5/3.2$, $Z:=3.2r\sqrt{vH}$. By Cauchy--Schwarz the sum of $\sqrt{\lambda+2(j-1)}$ is at most $3.2r\sqrt{H+2(j-1)}$. Thus the total number of level-$j$ rises is at most $a_jZ$ where
\[
 a_j:=\frac{(2/\sqrt{128})^{j-1}}{\sqrt6}
 \begin{cases}
 .16/\sqrt H+2\sqrt{1+2(j-1)/H},&j\le5,\\
 4\sqrt{1+2(j-1)/H},&j>5 .
 \end{cases}
\]
Summing through ten and bounding the tail with ratio $1/4$ gives
$6a_1<5.03$, $\sum_j a_j<1.04$ and $128\sum_{j\ge2}a_j<25.65$. Hence the totals for basic and nonbasic instructions are at most $5.03Z$ and $25.70Z$ respectively, using $2^{k+1}<.01\sqrt v$.

Record all rise decisions in succession as in Lemma~\ref{lem:terminal_whole}. With the cuts and starting addresses fixed, reaching a prescribed endpoint determines where the next trajectory starts in this record. For both parts together use the same traversal since the private labels agree at the cut. In either direction padding the record by zeros therefore gives an injection. By the binomial sum bound the decisions need at most $1.04Z\log(25.71\exp(1)/1.04)<6.33Z$ bits. Each basic instruction allows at most $\ell$ external choices, even allowing arbitrary common values at each visit. Including cuts and both graphs costs at most
\[
 2(6.33+5.03\log\ell)Z+3\cdot3.2r\log v<22.74r\sqrt{3.2\cdot31.5\varrho}
\]
bits by substitution at $\ell=2,3$.
\end{proof}

\begin{lemma}\label{lem:weighted_triangular_batches_at_terminal_widths}
In the weighted model of Theorem~\ref{thm:positive_weight}, at every width $u\ge1$ with $\varpi=\ell^e\le u^{1/4}$ there is a triangular batch of cost at most $2^{70.31}\sqrt u$ per entry on at most $\operatorname{tow}_2((1+u)^{512})$ copies.
\end{lemma}
\begin{proof}
For $u<2^{92}$ apply each axis directly by radix stages as below. A digit and its diagonal cost at most $\ell\varpi$ per entry, giving at most $2u\varpi$ in weighted units since $\ell\le2\log\ell$. Since $2\sqrt u\varpi\le2u^{3/4}<2^{70}$, this is within the required bound.
For $2^{92}\le u<\operatorname{tow}_2(24)$ use the synchronized radix stages of Theorem~\ref{thm:positive_weight}. The numbers $y_j$ of active digits satisfy $\sum_j y_j\le u$, and $e\le(\log u)/4\le2^{22}$. Use Lemma~\ref{lem:triangular_prime_radix_and_subset_transforms} for each digit tensor, with conjugate roots handled by permuting digit indices. 

In characteristic two one can charge at most six prime-field gates per gate of that lemma and four extra gates of weight $\varpi$ per entry for a whole digit tensor. Indeed represent multiplication by $\mathbf F_4$ in its two-dimensional binary basis. Over $F$ all these matrices are simultaneously diagonalized by the same invertible matrix of side two, giving the original scalar and its square, since multiplication by a primitive cube root has those distinct eigenvalues. Apply this fixed basis change at input and output to use just the first component, with the other initialized to zero. The represented computation in that basis is the direct sum of the given circuit and its conjugate, including on the verification factors, so the retained component realizes the original triangular batch. The binary gate count follows since each of two outputs is a sum of at most four inputs. Counting also the stage diagonals, the cost in both characteristics is at most
\[
 6\cdot2^{37.04}\sqrt{eu}+5e\varpi\le2^{61}\sqrt u
\]
by Cauchy--Schwarz and $\varpi\le u^{1/4}$. Use distinct verification factors, repeating identically on other labels. The copy count is at most $\operatorname{tow}_2((1+u)^{256})^e$, within the stated bound.

Otherwise pair equal cyclic axes. On a pair of equal Fourier matrices $T$ use the involution $(T\otimes T^{-1})P$ with $P$ the swap. This gives the required pair after swapping inputs and reflecting and scaling the second output, since $T^2$ is reflection times the order. Remaining single axes cost at most $\varpi\sum_{i=1}^e\ell^i\le2\varpi^2$. Their total width is at most $(1+\log\varpi)^2\le u/2$.

Take the largest $\varrho_0$ of Lemma~\ref{lem:triangular_decomposition_with_common_digits} with $\varrho=\varrho_0\log\ell\le u^{1/3}/16$. Then $\varrho>2^{-11}u^{1/3}$. Group consecutive pairs greedily up to width $\varrho$. All groups except possibly the last have width above $\varrho-2\log\varpi$, giving $u/(2\varrho)\le g\le1.001u/\varrho$ groups. In particular $g\ge2^{28000}$. Use Lemma~\ref{lem:forward_involution_graph_on_the_diagonal} with the group products, so
\[
 32\varrho\le r<2^{17}\varrho,\qquad r\sqrt \varrho\le1.003\sqrt u.
\]
In each transfer term cancel repeated involutions in pairs. This leaves at most $3.2r$ distinct group factors.

Use the prefix construction of Lemma~\ref{lem:sparse_reduction_of_small_matrix_products} with Lemma~\ref{lem:triangular_decomposition_with_common_digits}. Reserve one common register and $4\varrho_0$ private bits per group on all addresses. Choose one order of the groups and use it on every product, possible since the original involutions commute. In each product expand the current factor by height with the remaining suffix between its two maps. The exact suffix fixes the common register and the external labels of the expanded factors. Stop a prefix as soon as its sum of heights exceeds $31.4r$, including a crossing at the last factor. The final sum of heights is at most $31.4r+\varrho\le31.5r$. The stopped volume relative to the original transfer dimension is at most
\[
 2^{64r-2.75\cdot31.4r}\sum_{1\le j\le3.2r}2^{6.8j}
 \le 2^{-.4r}\le 2^{-3\varrho}.
\]
Relative sizes multiply on disjoint external labels with the common register counted just once.

Keep completed terms as single transfers. For each stopped prefix insert its intermediate space as a new state between source and destination, restricting to the domain of its partial control permutation. The prefix maps give two transfers and the suffix is the state action at the new position. Separate endpoint pairs within this state using the unique destination at each source. The order is still forward. Original internal states have identity action. All new state actions together cost at most $\varpi$ per input entry, since $1.031\cdot3.2r2^\varrho2^{-3\varrho}\le1$. With $n$ the input dimension including occupied coordinates, the enlarged state dimension is below $.032n$.

Counting compositions of the doubled height and the initial term index gives at most $2^{128r}$ prefixes, including completed terms. Indeed compositions of positive integers through $63r$ number at most $2^{63r}$ altogether, allowing the empty composition. In a stopped prefix each factor occurs once in each of the two transfers. In a completed term its two maps surround operations on other factors and the common register, so the combined bound in Lemma~\ref{lem:triangular_decomposition_with_common_digits} applies. By the aggregate bound of Lemma~\ref{lem:triangular_decomposition_with_common_digits} the logarithmic sparsity of the enlarged matrix is at most
\[
 5+128r+\varrho+22.74r\sqrt{3.2\cdot31.5\varrho}\le2^{7.85}\sqrt u.
\]
The inequality uses $r\sqrt \varrho\le1.003\sqrt u$, $\varrho\ge2^{100}$ and $32\varrho\le r$. Here the constant covers the three transfer types and rounding, and $\varrho$ counts the common register at the other endpoint. This holds in both directions. Since $\log n\le u+2r^2+\varrho+4\varrho_0g$, the enlarged side is at most $2^{2^{22}u}$.

Apply Lemmas~\ref{lem:weighted_triangular_sparse_matrices} and~\ref{lem:transfer_graph_for_commuting_involutions}. First take the sparse and then the companion diagonal. This gives the full path sum of the enlarged graph. To verify its remaining diagonal, order all private factors of Lemma~\ref{lem:triangular_decomposition_with_common_digits} ahead of the controls of Lemma~\ref{lem:forward_involution_graph_on_the_diagonal}, with later groups preceding earlier groups. Within each group use the order of Lemma~\ref{lem:triangular_decomposition_with_common_digits}. For each original transfer term argue backwards from its last group. At any fixed prefix and chosen heights, a stopped suffix is exact and leaves every private register untouched. Otherwise the suffix is triangular in the preceding private factors, by induction, with the exact suffix on their diagonal. The two surrounding maps act identically on those factors. Thus on this diagonal one may use the exact suffix for every height of the current group, whether stopped or continued. The exact suffix is independent of the common register, the current data group and its private labels. It therefore commutes past the two maps. Summing all heights now recovers the complete two-swap calculation before taking its private diagonal. This proves triangularity and the desired diagonal for the transfer, even though the separate height maps need not themselves be triangular. Sums and products over paths preserve these conclusions. On the resulting diagonal the original graph of Lemma~\ref{lem:forward_involution_graph_on_the_diagonal} acts, so taking its control diagonal last gives the required group product.

Including the unpaired axes and endpoint permutations and scalings, the cost per entry is at most
\[
 1.032(2^{70.26}\sqrt u+2^{38}\varpi)+2\varpi^2+5\varpi+1\le2^{70.31}\sqrt u.
\]
The companion and occupied registers together add at most $2^{26}u$ bits to the logarithm of the copy count from Lemma~\ref{lem:weighted_triangular_sparse_matrices}, giving the stated bound. On the diagonal all occupied coordinates are restored. All circuit choices are independent of the input values.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\appendix

\section*{Acknowledgements and AI Disclosure}

From roughly 2015 to 2017, the first author of this paper worked with Eric Price to try to develop an $o(N \log N)$-time FFT algorithm but was unsuccessful despite many attempts. The first author would like to thank Eric Price for teaching a lot of backgrounds and ideas in the area of Fast Fourier transform while the author was a Ph.D. student at UT-Austin.

In early October 2026, the first author resumed working on this FFT problem after reading two OpenAI papers~\cite{o26a, o26b}.

The AI tools used in this paper were GPT 5.6 Sol, GPT 6.0 Astra, and GPT 6.2 Astra, and Claude code 5.0. This paper’s $O(N \sqrt{ \log N})$ results (Theorem~\ref{thm:main_informal}, Theorem~\ref{thm:positive_informal}) were completed on December 2, 2026. The title, abstract, and Section~\ref{sec:introduction} of this paper were written by the human authors. Some of the ideas for improving the bound came from the first author's other papers on bin-packing hardness \cite{s26_bp} and the proof of the KLS conjecture \cite{sz26_kls}. Some of the ideas from the first author and Eric Price's notes which records all of the failed attempts. Several lemma statements are suggested by the authors, and then the authors use the AI tools to prove it.

All of the proofs have been carefully verified by the authors and different AI models. All of the proofs have been carefully rewritten by the authors. The authors take full responsibility for the correctness of the proofs in this work.

\section*{Independent and Concurrent Work}

The authors believe that the optimal constant for FFT should be quite small so that this algorithm could be very practical in the future. The authors originally planned to release this draft after obtaining the optimal constant, as in the Kadison--Singer problem \cite{sy26_ks}. Recently, the authors became aware of Alman's result \cite{a26} and therefore decided to release this manuscript. Our Theorem~\ref{thm:main_informal} covers four settings, namely, (i) Fourier transforms on finite abelian groups over $\mathbb{C}$, (ii) Walsh–Hadamard transforms with rational coefficients, (iii) Fourier transforms on finite abelian groups $G$ over arbitrary fields of characteristic zero containing a primitive root of unity of order $\exp(G)$, and (iv) polynomial multiplication over arbitrary fields of characteristic zero. Alman’s Theorem 1.1 establish (i). This is the special case of (iii) with $K=\mathbb{C}$. Alman’s Theorem 1.2 establishes (ii). This is the special case of (iii) with $G=(\mathbb Z/2\mathbb Z)^m$ and $K=\mathbb Q$.

Alman’s result addresses none of the two settings in our Theorem~\ref{thm:positive_informal}, Fourier transforms and polynomial multiplication in positive characteristic.

\end{document}